\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{graphicx}
\usepackage{placeins}
\usepackage{xcolor}
\usepackage[margin=30mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{bookmarksdepth=2}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\M}{\mathcal M_{+++}}
\newcommand{\Z}{\mathcal Z}
\newcommand{\dd}{\,d}
\newcommand{\Dt}{\mathop{\mathrm D_t}\nolimits}
\newcommand{\Pin}{P_{\mathrm{in}}}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\Leb}{Leb}
\DeclareMathOperator{\dist}{dist}

\title{Era statistics for the vacuum Bianchi IX flow}
\author{Yi-kun Li}
\address{State Key Laboratory of Radio Astronomy and Technology,
Xinjiang Astronomical Observatory, CAS, 150 Science 1-Street,
Urumqi 830011, China}
\address{College of Astronomy and Space Science,
University of Chinese Academy of Sciences, No.1 Yanqihu East Road,
Beijing 101408, China}
\email{\href{mailto:liyikun@xao.ac.cn}{liyikun@xao.ac.cn}}
\urladdr{\href{https://orcid.org/0009-0003-4143-2141}{0009-0003-4143-2141}}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
We prove the Gauss statistical law for eras of the exact vacuum Bianchi IX flow with zero cosmological constant. Eras are defined by transverse events along the solution, and their lengths count curvature transitions. Along almost every trajectory, the era phases have the Gauss distribution and every finite block of era lengths has its Gauss frequency. The tail decays inversely with era length; the limiting truncated mean grows logarithmically with the cutoff, while the full mean diverges. One invariant Borel exceptional set is null on every smooth transverse section and in the four-dimensional constraint manifold. The proof combines estimates for exact return branches with absolute continuity of their coding measure. Transverse contraction controls the accumulated phase error within each era, uniformly over unbounded era lengths and arbitrarily unequal small curvature variables. A density with strictly expanding section flux then forces almost every recurrent orbit to enter a statistical set on a small section.
\end{abstract}
\maketitle
\makeatletter
\begingroup
\renewcommand{\emailaddrname}{\textit{Corresponding author}}
\renewcommand{\urladdrname}{\textit{ORCID}}
\@setaddresses
\endgroup
\global\let\addresses\@empty
\makeatother
\clearpage
\setcounter{tocdepth}{2}
\begingroup
\linespread{0.93}\selectfont
\tableofcontents
\endgroup
\clearpage
\section{Introduction}
\label{sec:introduction}

The vacuum Bianchi IX equations describe a spatially homogeneous universe
whose anisotropic geometry undergoes repeated transitions as a singularity
is approached. In the description of Belinskii, Khalatnikov and
Lifshitz~\cite{BKL}, these transitions are organized into eras. Each era
contains a finite number of epochs, and the succession of eras is governed
by continued fractions. The statistical theory developed by Khalatnikov,
Lifshitz, Khanin, Shchur and Sinai~\cite{KLKSS} predicts that the inverse
era parameter has density
\[
  \frac{1}{\log 2}\frac{1}{1+x},\qquad 0<x<1.
\]
Establishing this law for the differential equations requires control of
both individual trajectories and the measure of the initial data that
produce them.

We prove this statistical law for eras defined by transverse events of the
exact vacuum Bianchi IX flow. The exceptional initial data form one
invariant Borel set that is null on every smooth transverse section
and in the four-dimensional phase space.
The result includes the frequencies of all finite blocks of era lengths,
their tail distribution, and the divergence of their arithmetic mean.
Thus arbitrarily long eras occur along a typical trajectory, and their
contribution prevents the mean number of transitions per era from
settling to a finite value. Joint frequencies also retain correlations
between successive eras.
Theorem~\ref{thm:main} gives the precise statement after the event convention
has been specified.

The main difficulty occurs near the three Taub points of the Kasner
circle. An era may contain arbitrarily many transitions. The two small
curvature variables may have arbitrarily different sizes, and the time
between successive transitions need not remain bounded. Estimates on a
fixed compact part of the Kasner circle therefore do not control the
statistical problem. Moreover, closeness to the Mixmaster attractor does
not determine how initial volume is distributed among the possible
symbolic itineraries. Both issues enter the proof.

\subsection{Relation to earlier work}

Ringstr\"om's attractor theorem~\cite{Ringstrom} established the approach of
generic Bianchi IX solutions to the union of the vacuum type I and type II
states. Brehm~\cite{Brehm} developed estimates near the Taub spaces and
proved further results on attraction and particle horizons. We use the
consequence of his IX classification that every positive-wall solution
outside the Taub subspaces has vanishing pairwise curvature products.
This input is stated in Proposition~\ref{prop:attractor}.

The passage from attraction to asymptotic statistics has been articulated
by Heinzle and Uggla~\cite{HU}. Their formulation separates the dynamics
of the Kasner map from assertions about the exact Bianchi IX equations.
Liebscher, H\"arterich, Webster and Georgi~\cite{LHWG} constructed families
of solutions approaching a periodic heteroclinic cycle, with a method
extending to chains uniformly separated from the Taub points.
B\'eguin~\cite{Beguin} obtained nonperiodic shadowing families for
Kasner points in closed forward-invariant sets without periodic points.
Reiterer and Trubowitz~\cite{RT} treated chains with unbounded continued
fraction digits subject to a growth condition. B\'eguin and
Dutilleul~\cite{BD} subsequently obtained a precise geometric description
of shadowing families and proved that their union has positive
four-dimensional Lebesgue measure. Their Theorems~1.5 and~1.9 establish
this measure statement for unions of shadowing families over sets of
Kasner parameters of positive measure.

Our result determines era statistics on a set of full transverse measure
in the exact IX phase space. The proof estimates the distribution of
actual era itineraries directly. The local comparison with continued
fractions is combined with a global argument that brings almost every
orbit into a statistical set on a fixed section. This also makes it
possible to choose the exceptional set independently of the initial
section and the observation function.

The sampling convention matters. Damour and Lecian~\cite{DL} analyze
invariant measures and correlations for cosmological billiards, including
the effects of retaining or identifying the spatial axis labels. Here each
era receives equal weight, and the recorded scalar quantities are
unchanged by an overall renaming of the axes. We define these quantities
at specified crossings of the exact solution, so the statistical
statement includes the existence and ordering of the events being counted.

\subsection{The mechanism of the proof}

The proof has three main tasks: transfer Gauss statistics to perturbed
returns, construct complete era returns with estimates uniform near
Taub, and bring almost every initial condition into their statistical
domain. The first task separates comparison of observations from
control of the measure of initial data.

For the comparison, if an era has length
$k$ and terminal phase $y$, its initial phase is close to
$g_k(y)=(k+y)^{-1}$. Two consecutive ideal inverse branches contract by at
least a factor of four. Consequently, an error tending to zero in the
inverse recurrence produces an asymptotically identical Gauss orbit.
Section~\ref{sec:comparison} establishes this comparison while keeping the
digits fixed. Continuous observations can then be transferred without
crossing the discontinuities of the forward Gauss map.

To control the measure of the coding, we use suitable curves
of small transverse amplitude. The exact era branches have summable
distortion and summable losses of parameter length. For every finite word,
the measure of the initial points carrying that word is bounded by a
constant times the length of its Gauss cylinder. This bound passes to
Borel sets of codes and makes the coding measure absolutely continuous.
Birkhoff's theorem, first applied to the countable family of cylinders,
then supplies one typical set for all the desired observations.
Sections~\ref{sec:gauss-statistics} and~\ref{sec:coding-measure} develop
these measure estimates and the statistical transfer.

Sections~\ref{sec:curvature-cores}--\ref{sec:terminal-connections}
give the local estimates. They are organized around the loss of
transverse amplitude through each curvature core.
That loss controls the phase error and its derivative. Summing the losses
over an era avoids a bound that grows with the number of cores. A
terminal connection produces a smaller amplitude for the next era, so
the estimates can be iterated even when the era lengths are unbounded.
Section~\ref{sec:complete-era-returns} combines the passages into actual
era returns and applies the statistical transfer.

To reach general initial data, we use radial families on small sections
near the Taub points, constructed in
Sections~\ref{sec:small-section-entrance}--\ref{sec:slow-passage}.
Their returns reach the local statistical construction. Angular families
complete the coverage near zero shear in
Section~\ref{sec:angular-coverage}. The points left outside these
entrance selections have finite flux for a density equivalent to the
natural section density. The first return strictly increases this flux.
Section~\ref{sec:flux-and-capture} proves that almost every recurrent
point eventually leaves the excluded set.

Recurrence follows from a separate use of the local statistics.
They exclude almost every trajectory that eventually stays away from
all Taub points. The attractor input and deep Taub visits then give the
section crossings needed for capture. Transport of the resulting null
sets along the flow produces one invariant exceptional set, valid on
every transverse section. These global steps and the final
proof of Theorem~\ref{thm:main} occupy
Section~\ref{sec:global-era-statistics}.

All results and proofs in this article have been formalized in Lean~4;
see \hyperref[sec:data-availability]{\textcolor{blue}{Data availability}}.

\section{The exact flow and the statistical theorem}
\label{sec:flow}

\subsection{The normalized vacuum equations}

We use the normalization of Brehm~\cite[Section~2.2]{Brehm}.
The variable $t$ increases towards the past singularity on the expanding
branch. Write $p=\Sigma_+$ and $s=\Sigma_-$ for the normalized shear
variables, and $N_1,N_2,N_3$ for the curvature variables. Set
\begin{align}
 Q&=N_1^2+N_2^2+N_3^2-2(N_1N_2+N_2N_3+N_3N_1),\notag\\
 S^2&=p^2+s^2,\qquad G=S^2+Q,\notag\\
 \M&=\{(p,s,N_1,N_2,N_3)\in\R^5:G=1,\ N_i>0\}.
 \label{eq:phase-space}
\end{align}
The equations are
\begin{equation}
\begin{aligned}
 p'&=Qp-2N_1^2+N_2^2+N_3^2+N_1N_2-2N_2N_3+N_1N_3,\\
 s'&=Qs+\sqrt3(-N_2^2+N_3^2+N_1N_2-N_1N_3),\\
 N_1'&=(-S^2+2p)N_1,\\
 N_2'&=(-S^2-p+\sqrt3s)N_2,\\
 N_3'&=(-S^2-p-\sqrt3s)N_3.
\end{aligned}
\label{eq:normalized-flow}
\end{equation}
These are the Hubble-normalized equations for vacuum Bianchi IX with
zero cosmological constant. The reduction from the spacetime equations
to this system is described in~\cite[Appendix~A.4]{Brehm}. We denote its
maximal flow by $\phi_t$ and the maximal interval through $q$ by $I(q)$.

\begin{lemma}[Forward existence]
\label{lem:forward}
The flow preserves $\M$. Every $q\in\M$ has $[0,\infty)\subset I(q)$.
For $t\geq0$,
\begin{equation}
 0<N_i(\phi_tq)\leq N_i(q)e^t.
 \label{eq:wall-bound}
\end{equation}
\end{lemma}

\begin{proof}
Differentiating $G$ using~\eqref{eq:normalized-flow} gives $G'=0$.
Each curvature equation has the form $N_i'=\lambda_i N_i$, so
\[
 N_i(t)=N_i(0)\exp\left(\int_0^t\lambda_i(u)\dd u\right)
\]
on the interval of existence. Positivity is preserved. The three rates
can be written
\begin{align*}
 \lambda_1&=1-(p-1)^2-s^2,\\
 \lambda_2&=1-(p+1/2)^2-(s-\sqrt3/2)^2,\\
 \lambda_3&=1-(p+1/2)^2-(s+\sqrt3/2)^2.
\end{align*}
Thus $\lambda_i\leq1$, which proves~\eqref{eq:wall-bound} as long as the
solution exists. On every bounded positive time interval the curvature
variables are bounded. The constraint gives
\[
 p^2+s^2=1-Q\leq1+2(N_1N_2+N_2N_3+N_3N_1),
\]
so the shear variables are bounded as well. A solution of the smooth
polynomial vector field cannot have a finite maximal endpoint while
remaining in a bounded subset of $\R^5$. This proves forward existence.
\end{proof}

The Kasner circle is the zero-curvature boundary
$N_1=N_2=N_3=0$, $p^2+s^2=1$. Its three Taub points are
\[
 T_1=(-1,0),\qquad
 T_2=(1/2,-\sqrt3/2),\qquad
 T_3=(1/2,\sqrt3/2).
\]
When regarded as points of $\R^5$, their three curvature coordinates are
zero. Axis permutations act simultaneously on $(N_1,N_2,N_3)$ and on
the shear components
\[
 \sigma_1=-2p,\qquad \sigma_2=p-\sqrt3s,\qquad
 \sigma_3=p+\sqrt3s.
\]
Two generators, which will also specify the event convention, are
\begin{align}
 \mathsf S(p,s,N_1,N_2,N_3)
   &=(p,-s,N_1,N_3,N_2),\notag\\
 \mathsf C(p,s,N_1,N_2,N_3)
   &=\left(\frac{-p+\sqrt3s}{2},
       \frac{-\sqrt3p-s}{2},N_2,N_3,N_1\right).
 \label{eq:axis-actions}
\end{align}
Both preserve the constraint and commute with the flow, as follows by
substitution in~\eqref{eq:normalized-flow}.

The first Taub subspace is
$\mathcal T_1=\{q\in\M:s=0,\ N_2=N_3\}$; the other two are obtained by
cyclic permutation. Put $\mathcal T=\bigcup_{i=1}^3\mathcal T_i$ and
\[
 \delta_i=2\sqrt{N_jN_k},\qquad \{i,j,k\}=\{1,2,3\}.
\]

\begin{proposition}[Decay of the curvature products]
\label{prop:attractor}
For every $q\in\M\setminus\mathcal T$ and each $i=1,2,3$,
\begin{equation}
 \delta_i(\phi_tq)\longrightarrow0\qquad(t\longrightarrow\infty).
 \label{eq:attractor-input}
\end{equation}
In particular, $N_j(\phi_tq)N_k(\phi_tq)\to0$ whenever $j\ne k$.
\end{proposition}

\begin{proof}
Brehm's global IX classification~\cite[Theorem~3, p.~45]{Brehm}
places every initial point outside $\mathcal T$ in the attracting class.
After a finite time, his local attractor theorem applies. Equation~(6.2c)
of that theorem~\cite[Theorem~2, p.~44]{Brehm} is
\eqref{eq:attractor-input}. A finite shift of time does not alter this
limit. The last assertion follows from $\delta_i^2=4N_jN_k$.
\end{proof}

\subsection{Coordinates for a curvature core}

In an ordered axis frame with $A=1+p>0$, define
\begin{equation}
 M=\frac{\sqrt3s}{A},\qquad
 (U,V,W)=\frac{\sqrt3}{A}(N_1,N_2,N_3),\qquad
 \dd\tau=A\dd t.
 \label{eq:projective-coordinates}
\end{equation}
The variable $\tau$ is used for local estimates. All arrival times in the
main theorem refer to $t$. The constraint yields the inverse formula
\begin{equation}
 \begin{split}
 D&=3+M^2+U^2+(V-W)^2-2U(V+W),\qquad A=\frac6D,\\
 (p,s,N_1,N_2,N_3)&=
 \left(A-1,\frac{AM}{\sqrt3},\frac{AU}{\sqrt3},
       \frac{AV}{\sqrt3},\frac{AW}{\sqrt3}\right).
 \end{split}
 \label{eq:projective-inverse}
\end{equation}
The inverse has $G=1$ whenever $D\ne0$, and $D>0$ corresponds to $A>0$.
For example, substituting~\eqref{eq:projective-coordinates} into $D$
gives $D=6/(1+p)$ directly from $G=1$.

Write $C=U(V+W-U)$. Quotient differentiation in
\eqref{eq:normalized-flow}, followed by division by $A$, gives
\begin{equation}
\begin{aligned}
 \dot M&=-V^2+W^2+U(V-W)-MC,\\
 \dot U&=\tfrac12\bigl(1-M^2-(V-W)^2+U^2\bigr)U,\\
 \dot V&=(M-1-C)V,\\
 \dot W&=(-M-1-C)W.
\end{aligned}
\label{eq:projective-flow}
\end{equation}
Dots denote $\tau$ derivatives throughout the paper. These identities use the constraint in
the curvature equations; the equation for $M$ follows without it.
The time change is increasing on the coordinate domain, so it preserves
the order and crossing direction of its events.

Two identities explain the usefulness of these coordinates. If
$E=(M-1)^2+V^2$, then
\begin{equation}
 \begin{aligned}
  \dot E&=-2CE+2(M-1)(U-W)^2,\\
  \frac{d}{d\tau}(VW)&=-2(1+C)VW.
 \end{aligned}
 \label{eq:energy-identities}
\end{equation}
They follow by differentiating with~\eqref{eq:projective-flow}. On the
single-wall boundary $U=W=0$, the first identity makes $E$ constant.
For positive small $U,W$, it identifies the terms that change the core
radius. The later estimates retain these terms and control their
accumulated effect through an entire era.

We write $\Dt=d/dt$ for differentiation in the original normalized
time and use $\delta$ for tangent variations. The local estimates also
use an increasing angle or a growing wall as an independent variable.
The derivative conventions are summarized here:
\begin{center}
\begin{tabular}{@{}ll@{}}
Independent variable & Derivative convention\\[3pt]
Normalized time $t$ & $\Dt$ or $d/dt$; primes in~\eqref{eq:normalized-flow}\\
Projective time $\tau$ & An overdot\\
Core angle or local wall clock & A prime after the clock is specified\\
Radial family parameter $\rho$ & A prime along the specified family
\end{tabular}
\end{center}
\subsection{Events and complete eras}
\label{subsec:events}

We now define the observations whose statistics are studied. A core starts
at an upward crossing of $V=1$ and ends at its first subsequent return to
$V=1$, with downward crossing there. Between these two events $V>1$ and
the projective coordinate domain remains valid. At the exit set
\[
 R=\sqrt{(M-1)^2+1}.
\]
There are two kinds of connection to the next core.
If $R>4$, change the ordered frame by $\mathsf S$; in projective
coordinates this replaces $(M,U,V,W)$ by $(-M,U,W,V)$.
If $2<R<4$, change the frame by $\mathsf C$ in
\eqref{eq:axis-actions}. In either case the next entrance is the first
subsequent $V=1$ event in the new frame, and its crossing is upward.
We call the first connection a reflection and the second a terminal
connection.

\begin{definition}[Complete era]
\label{def:era}
A complete era begins at the core entrance following a terminal
connection. It consists of successive cores joined by reflections,
up to and including the first core followed by a terminal connection.
Its length $K$ is the number of cores it contains. At its initial
entrance define
\begin{equation}
 \kappa=\sqrt{(M-1)^2+1},\qquad
 \widehat u=\kappa/2,\qquad x=2/\kappa.
 \label{eq:era-observables}
\end{equation}
\end{definition}

The coordinates $(\kappa,u,w)$ at an entrance record its radius and
its two small walls. Here $u$ and $w$ are the entrance values of $U$
and $W$, while the era parameter is $\widehat u=\kappa/2$.
The statistics concern $K$ and $x=1/\widehat u$. The wall amplitudes
$u,w$ control the errors in their return law. All these radii and
phases are dimensionless coordinates of the normalized state.

The existence assertion below includes every event in this definition.
The constructed tail avoids $R=2,4$, and its first era has a preceding
terminal connection on the same trajectory. At each constructed entrance the
projective state has the form
\begin{equation}
  (M,U,V,W)=\left(1+\sqrt{\kappa^2-1},u,1,w\right),
  \qquad \kappa>2,\quad u,w>0.
  \label{eq:core-entry}
\end{equation}
The identity $K=\lfloor\widehat u\rfloor$ will be a consequence of the
return estimates; $K$ is defined by counting events.
Figure~\ref{fig:era-events} shows the ordering of these events.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/era-events.pdf}
\caption{An era of three cores and the beginning of the next era.
Each schematic profile uses its own ordered frame, with entrance and
exit marked at $V=1$. The connections use $\mathsf S$ for $R>4$ and
$\mathsf C$ for $2<R<4$. A terminal connection precedes $t_m$.
The bracket counts the cores of the era, and $t_{m+1}$ marks the
following era entrance. Spacing along $t$ indicates event order.}
\label{fig:era-events}
\end{figure}
\FloatBarrier

\subsection{The statistical law}

A smooth transverse section is a three-dimensional smooth submanifold
of $\M$ whose tangent space is complementary to the flow direction.
A set is null on such a section if its intersection with the section
has measure zero for every smooth positive density. Equivalently, its
inverse image has three-dimensional Lebesgue measure zero in every
local section chart. We use the corresponding coordinate definition
for null sets in the four-dimensional manifold $\M$.

Let $\nu$ be the probability measure on $(0,1)$ given by
\begin{equation}
 \dd\nu(x)=\frac{\dd x}{\log2\,(1+x)}.
 \label{eq:gauss-measure}
\end{equation}
For a positive integer $k$ put $g_k(x)=(k+x)^{-1}$. For a finite word
$\mathbf b=(b_0,\ldots,b_{r-1})$ of positive integers, its Gauss cylinder
is the open interval
\[
 I_{\mathbf b}=g_{b_0}\circ\cdots\circ g_{b_{r-1}}((0,1)).
\]
On irrational points this is precisely the set with the indicated
initial continued fraction digits. The rational points have zero
$\nu$ measure.

\begin{samepage}
\begin{theorem}[Era statistics]
\label{thm:main}
There is a set $\Z\subset\M$, null in every regular coordinate chart
and on every smooth transverse section, such that each
$q\in\M\setminus\Z$ admits an infinite sequence of successive complete
eras. Their entrance times $t_m(q)$ are positive, strictly increasing,
and tend to infinity. Writing $K_m(q)$ and $x_m(q)$ for their lengths
and phases, at each entrance we have
\begin{equation}
 K_m=\lfloor\widehat u_m\rfloor,\qquad
 \widehat u_m>1,\qquad x_m=1/\widehat u_m\in(0,1).
 \label{eq:count-floor}
\end{equation}
For every such $q$, the following limits hold for all
$f\in C([0,1])$, all finite positive words $\mathbf b$, and all positive
integers $k,R$:
\begin{align}
 \frac1n\sum_{m=0}^{n-1} f(x_m)
   &\longrightarrow\int_0^1 f(x)\dd\nu(x),\label{eq:phase-law}\\
 \frac1n\#\{m<n:(K_m,\ldots,K_{m+r-1})=\mathbf b\}
   &\longrightarrow\nu(I_{\mathbf b}),
   \label{eq:block-law}\\
 \frac1n\#\{m<n:K_m=k\}
   &\longrightarrow\frac1{\log2}
       \log\frac{(k+1)^2}{k(k+2)},\label{eq:digit-law}\\
 \frac1n\#\{m<n:K_m\geq k\}
   &\longrightarrow\frac{\log(1+1/k)}{\log2},\label{eq:tail-law}\\
 \frac1n\sum_{m=0}^{n-1}\min(K_m,R)
   &\longrightarrow\frac{\log(R+1)}{\log2},\label{eq:truncated-law}\\
 \frac1n\sum_{m=0}^{n-1}K_m&\longrightarrow+\infty.
   \label{eq:infinite-mean}
\end{align}
The set $\Z$ can be chosen Borel, containing $\mathcal T$, and invariant
throughout each maximal existence interval:
\[
  \phi_tq\in\Z\quad\Longleftrightarrow\quad q\in\Z,
  \qquad q\in\M,\quad t\in I(q).
\]
The ordered frames $a_m(q)$ and entrance times $t_m(q)$ can be chosen
as Borel functions on $\M\setminus\Z$. Their corresponding lengths
$K_m(q)$ and phases $x_m(q)$ are also Borel functions.
This one exceptional set applies to all sections, densities, observation
functions, words, and thresholds above.
\end{theorem}
\end{samepage}

The theorem samples eras with equal weight. The divergent mean
in~\eqref{eq:infinite-mean} counts cores per era.
The invariant exceptional set also permits every finite change of the
time origin within $I(q)$.

\begin{corollary}[Two observable consequences]
\label{cor:consequences}
For each trajectory and era sequence in Theorem~\ref{thm:main}, the
frequency of adjacent eras each containing one core is
$\log(10/9)/\log2$. If $p_{\geq k}$ denotes the limit
in~\eqref{eq:tail-law}, then
\begin{equation}
 \lim_{k\to\infty}k p_{\geq k}=\frac1{\log2}.
 \label{eq:tail-coefficient}
\end{equation}
\end{corollary}

\begin{proof}
The interval $I_{(1,1)}$ is $(1/2,2/3)$, so
\[
 \nu(I_{(1,1)})=\frac{\log(5/3)-\log(3/2)}{\log2}
 =\frac{\log(10/9)}{\log2}.
\]
For the second assertion use
\[
 \frac1{k+1}\leq\log(1+1/k)\leq\frac1k
\]
and squeeze $kp_{\geq k}$ between $k/((k+1)\log2)$ and $1/\log2$.
\end{proof}

The adjacent unit-era frequency differs from the square of the
single-era frequency in~\eqref{eq:digit-law}; the joint law therefore
records dependence between consecutive lengths. Long eras have a tail
of order $k^{-1}$. They become rarer as the threshold increases, yet
their contribution makes the arithmetic mean diverge. The frequency
limit is taken at each fixed threshold before $k$ tends to infinity.

\section{Continued fractions and statistical transfer}
\label{sec:statistical-transfer}

The statistical argument needs two properties of the exact returns:
their phases follow perturbed inverse Gauss branches, and the measure
of each finite itinerary is controlled by its Gauss cylinder.
We first prove what these properties imply. This identifies the value,
derivative and measure estimates that the subsequent dynamics must provide.

\subsection{Inverse branches and phase comparison}
\label{sec:comparison}

The statistical argument uses two descriptions of an era sequence.
Its digits count the actual cores. Its phase is measured at the actual
entrance. The digits determine an exact continued fraction, while the
phase satisfies a perturbed inverse recurrence. The following estimates
compare these objects with constants independent of the digits.

Write $\mathcal D=\N_{\geq1}^{\N_0}$ for the space of positive digit
sequences, with its product Borel structure, and let $\theta$ be the
left shift. For a finite word $\mathbf b=(b_0,\ldots,b_{r-1})$ put
$G_{\mathbf b}=g_{b_0}\circ\cdots\circ g_{b_{r-1}}$, with
$G_\varnothing$ the identity.

\begin{lemma}[Contraction of inverse branches]
\label{lem:contraction}
For $a,b\geq1$ and $x,y\geq0$,
\begin{align}
 |g_a(x)-g_a(y)|&\leq|x-y|,\notag\\
 |g_a(g_b(x))-g_a(g_b(y))|&\leq\tfrac14|x-y|.
 \label{eq:pair-contraction}
\end{align}
Consequently, for a positive word of length $r$,
\begin{equation}
 |G_{\mathbf b}(x)-G_{\mathbf b}(y)|
   \leq4^{-\lfloor r/2\rfloor}|x-y|.
 \label{eq:word-contraction}
\end{equation}
\end{lemma}

\begin{proof}
The difference for a single branch is
\[
 g_a(x)-g_a(y)=\frac{y-x}{(a+x)(a+y)}.
\]
For two branches,
\[
 g_a(g_b(x))=\frac{b+x}{a(b+x)+1},
\]
and their difference at $x,y$ is
\[
 \frac{x-y}{(a(b+x)+1)(a(b+y)+1)}.
\]
The first denominator is at least $1$, and each factor in the last
denominator is at least $2$. This proves~\eqref{eq:pair-contraction}.
Pairing successive branches proves~\eqref{eq:word-contraction}, with
one unpaired nonexpanding branch when $r$ is odd.
\end{proof}

\begin{proposition}[The code of a positive digit sequence]
\label{prop:code}
For $\mathbf a=(a_0,a_1,\ldots)\in\mathcal D$ the limit
\begin{equation}
 c(\mathbf a)=\lim_{r\to\infty}G_{(a_0,\ldots,a_{r-1})}(0)
 \label{eq:code}
\end{equation}
exists, lies in $(0,1)\setminus\mathbb Q$, and is Borel as a function
of $\mathbf a$. It satisfies
\begin{equation}
 c(\theta^m\mathbf a)=g_{a_m}(c(\theta^{m+1}\mathbf a)),\qquad
 T^m c(\mathbf a)=c(\theta^m\mathbf a),
 \label{eq:code-recurrence}
\end{equation}
where $T(x)=\{1/x\}$. If two sequences agree in their first $r$ digits,
their codes differ by at most $4^{-\lfloor r/2\rfloor}$.
\end{proposition}

\begin{proof}
Each branch maps $[0,1]$ into $[0,1]$. If $s\geq r$, the approximant
of length $s$ is obtained by applying $G_{(a_0,\ldots,a_{r-1})}$ to a
point of $[0,1]$. Its distance from the approximant of length $r$ is
at most $4^{-\lfloor r/2\rfloor}$ by Lemma~\ref{lem:contraction}.
The approximants are therefore Cauchy and their limit belongs to $[0,1]$.
Passing to the limit through the first branch gives
$c(\mathbf a)=g_{a_0}(c(\theta\mathbf a))$.
This first shows that every code is positive. Applying this positivity
to the shifted sequence shows that every code is strictly smaller than
one. Hence
\[
 1/c(\mathbf a)=a_0+c(\theta\mathbf a),
\]
so its integer part is $a_0$ and its fractional part is
$c(\theta\mathbf a)$. Iteration gives~\eqref{eq:code-recurrence}.

If $c(\mathbf a)$ were rational, each of its iterates under $T$ would
be rational and strictly between zero and one. For a reduced rational
$p/q\in(0,1)$, the reduced denominator of $T(p/q)=\{q/p\}$ is at most
$p<q$. This would give an infinite strictly decreasing sequence of
positive denominators, a contradiction.

Every finite approximant in~\eqref{eq:code} depends on finitely many
discrete coordinates and is Borel. Its pointwise limit is Borel. Finally,
each code with prefix $\mathbf b$ is $G_{\mathbf b}$ of its tail code;
\eqref{eq:word-contraction} gives the claimed bound.
\end{proof}

Fix $\mathbf a\in\mathcal D$ and a phase sequence $y_m\in[0,1]$.
Define its inverse recurrence error by
\begin{equation}
 e_m=|y_m-g_{a_m}(y_{m+1})|.
 \label{eq:inverse-error}
\end{equation}
The trajectory fixes the digit sequence $\mathbf a$ used in this comparison.

\begin{proposition}[Comparison with the prescribed code]
\label{prop:phase-comparison}
Let $z_m=c(\theta^m\mathbf a)$. For every $m\geq0$,
\begin{equation}
 |y_m-z_m|\leq
 \sum_{j=0}^\infty4^{-j}(e_{m+2j}+e_{m+2j+1}).
 \label{eq:phase-comparison}
\end{equation}
If $e_m\to0$, then $y_m-T^m c(\mathbf a)\to0$. If instead the
stronger condition $\sum_m e_m<\infty$ holds, then
\begin{equation}
 \sum_{m=0}^\infty|y_m-T^m c(\mathbf a)|
 \leq\frac83\sum_{m=0}^\infty e_m.
 \label{eq:summable-comparison}
\end{equation}
\end{proposition}

\begin{proof}
Use~\eqref{eq:code-recurrence}, insert the two intermediate inverse
branches, and apply Lemma~\ref{lem:contraction}. The triangle inequality
gives
\[
 |y_m-z_m|\leq e_m+e_{m+1}+\tfrac14|y_{m+2}-z_{m+2}|.
\]
Iterating this inequality $l$ times yields
\[
 |y_m-z_m|\leq
 \sum_{j=0}^{l-1}4^{-j}(e_{m+2j}+e_{m+2j+1})
 +4^{-l}|y_{m+2l}-z_{m+2l}|.
\]
Both phase sequences belong to $[0,1]$, so the last absolute value is
at most one. Also $e_m\leq1$, and the series is dominated by
$2\sum_j4^{-j}$. Letting $l\to\infty$ proves
\eqref{eq:phase-comparison}.

If $e_m\to0$, the right side is bounded by
$(8/3)\sup_{k\geq m}e_k$, which tends to zero.
For summable errors, nonnegativity permits interchange of the two sums.
For each $j$, both shifted sums of errors are at most $\sum_m e_m$.
Thus
\[
 \sum_m\sum_j4^{-j}(e_{m+2j}+e_{m+2j+1})
 \leq2\left(\sum_j4^{-j}\right)\sum_m e_m
 =\frac83\sum_m e_m.
\]
This proves~\eqref{eq:summable-comparison}.
\end{proof}

\begin{corollary}
\label{cor:continuous-transfer}
Under the hypotheses of Proposition~\ref{prop:phase-comparison}, suppose
$e_m\to0$. Then for every $f\in C([0,1])$,
\begin{equation}
 \frac1n\sum_{m=0}^{n-1}
 \bigl(f(y_m)-f(T^m c(\mathbf a))\bigr)\longrightarrow0.
 \label{eq:continuous-transfer}
\end{equation}
\end{corollary}

\begin{proof}
The function $f$ is uniformly continuous on $[0,1]$.
Proposition~\ref{prop:phase-comparison} therefore implies
$f(y_m)-f(T^m c(\mathbf a))\to0$. The Ces\`aro averages of this
sequence tend to zero.
\end{proof}

The role of the two comparisons is now explicit. Phase estimates transfer
continuous observations to the exact code. Frequencies of digit blocks
are observations of the code itself, since its digits are the prescribed
$a_m$. To deduce almost everywhere statements for physical initial data,
the next issue is the measure carried by this coding. In particular,
the Birkhoff typical set must have full measure for the codes produced
by the actual return branches.

\subsection{Gauss statistics on one typical set}
\label{sec:gauss-statistics}

Gauss cylinders connect finite itineraries with distributions of
infinite codes. Their distortion bounds give both a comparison of
measures and a proof of ergodicity. We then place all the statistical
conclusions on one Borel set.

Write $J=(0,1)$ and $J_*=J\setminus\mathbb Q$, and denote Lebesgue
measure by $\lambda$. Throughout this subsection, a word has positive integer
entries. Its length is denoted by $|\mathbf b|$, and the empty word is
allowed. We extend the Gauss map to $\R$ by
$T(x)=\{1/x\}$ for $x\ne0$ and $T(0)=0$. It is Borel, and maps $J_*$
into itself.

\subsubsection{Cylinder geometry and comparison of measures}

Fix a sequence $\mathbf a\in\mathcal D$. For its prefix of length $n$
write $G_n=g_{a_0}\circ\cdots\circ g_{a_{n-1}}$, and define
\begin{equation}
 q_{-1}=0,\qquad q_0=1,\qquad
 q_{n+1}=a_nq_n+q_{n-1}.
 \label{eq:denominator-recurrence}
\end{equation}
These denominators give both the length and the distortion of a cylinder.

\begin{lemma}
\label{lem:cylinder-density}
For $n\geq0$ and $x\geq0$,
\begin{equation}
 G_n'(x)=\frac{(-1)^n}{(q_n+q_{n-1}x)^2},\qquad
 \lambda(I_{(a_0,\ldots,a_{n-1})})
   =\frac1{q_n(q_n+q_{n-1})}.
 \label{eq:cylinder-length}
\end{equation}
Consequently, for every word $\mathbf b$ and $x\in[0,1]$,
\begin{equation}
 \frac12\lambda(I_{\mathbf b})\leq |G_{\mathbf b}'(x)|
 \leq2\lambda(I_{\mathbf b}).
 \label{eq:cylinder-density}
\end{equation}
Moreover, for $x,y\geq0$,
\begin{equation}
 \left|\log|G_{\mathbf b}'(x)|-\log|G_{\mathbf b}'(y)|\right|
 \leq2|x-y|.
 \label{eq:log-prefix-lipschitz}
\end{equation}
\end{lemma}

\begin{proof}
Induction in~\eqref{eq:denominator-recurrence} gives
$q_n\geq1$ and $0\leq q_{n-1}\leq q_n$. Put
$D_n(x)=q_n+q_{n-1}x$. The recurrence is equivalent to
\[
 D_{n+1}(x)=(a_n+x)D_n(g_{a_n}(x)).
\]
Since $G_{n+1}=G_n\circ g_{a_n}$, the derivative formula follows by
the chain rule, starting from $G_0(x)=x$.
Each branch is injective, and hence so is $G_n$. Integrating its absolute
derivative on $J$ gives the cylinder length. In fact,
\[
 \frac{d}{dx}\frac{x}{q_n(q_n+q_{n-1}x)}
   =\frac1{(q_n+q_{n-1}x)^2}.
\]
For $x\in[0,1]$, the derivative divided by the cylinder length lies
between $q_n/(q_n+q_{n-1})$ and $(q_n+q_{n-1})/q_n$. These bounds
imply~\eqref{eq:cylinder-density}. Finally,
\[
 \frac{d}{dx}\log|G_n'(x)|
   =-\frac{2q_{n-1}}{q_n+q_{n-1}x}
\]
has absolute value at most $2$ on $[0,\infty)$. The mean value theorem
proves~\eqref{eq:log-prefix-lipschitz}.
\end{proof}

Every $z\in J_*$ has a code. Indeed, all its iterates remain in $J_*$.
Taking $a_m=\lfloor1/T^mz\rfloor$ gives
$T^mz=g_{a_m}(T^{m+1}z)$. Proposition~\ref{prop:phase-comparison}, with
zero errors, yields $z=c(\mathbf a)$.

Two intersecting cylinders have comparable words: one word is a prefix
of the other. To see this, for $x\in J$ the first digit of $g_k(x)$ is
$\lfloor1/g_k(x)\rfloor=k$. Thus intersecting nonempty words have the
same first digit. Cancel its inverse branch and repeat. In particular,
the cylinders of a fixed length are pairwise disjoint, and their union
contains $J_*$. They have total Lebesgue measure one. Also,
\begin{equation}
 c(\mathbf a)\in I_{\mathbf b}
 \quad\Longleftrightarrow\quad
 (a_0,\ldots,a_{|\mathbf b|-1})=\mathbf b.
 \label{eq:code-cylinder}
\end{equation}

\begin{lemma}[Cylinder domination]
\label{lem:cylinder-domination}
Let $\mu$ and $\xi$ be Borel measures on $\R$, with $\xi$ outer regular.
Suppose that $\mu(\R\setminus J_*)=0$ and
\[
 \mu(I_{\mathbf b})\leq\xi(I_{\mathbf b})
 \qquad\text{for every nonempty word }\mathbf b.
\]
Then $\mu\leq\xi$.
\end{lemma}

\begin{proof}
Let $O\subset\R$ be open. Take all nonempty words $\mathbf b$ such that
$I_{\mathbf b}\subset O$, but no nonempty proper prefix has this
property. Their cylinders are pairwise disjoint by comparability.
They cover $O\cap J_*$: for $z=c(\mathbf a)\in O$, the cylinders of its
successive prefixes contain $z$ and have diameter at most
$4^{-\lfloor n/2\rfloor}$. Some cylinder is therefore contained in $O$,
and there is a first nonempty prefix with this property.
Writing $\mathcal W(O)$ for these words, countable subadditivity gives
\[
 \mu(O)\leq\sum_{\mathbf b\in\mathcal W(O)}\mu(I_{\mathbf b})
 \leq\sum_{\mathbf b\in\mathcal W(O)}\xi(I_{\mathbf b})
 =\xi\!\left(\bigcup_{\mathbf b\in\mathcal W(O)}I_{\mathbf b}\right)
 \leq\xi(O).
\]
For a Borel set $A$, take the infimum over open supersets of $A$ and use
outer regularity of $\xi$.
\end{proof}

The useful feature of this argument is that the covering cylinders can
have different lengths. A bound at every finite depth consequently
controls arbitrary Borel sets without a limiting boundary estimate.

\begin{corollary}[Distribution of codes]
\label{cor:code-domination}
Let $(X,\mu)$ be a measure space and let
$\mathbf a:X\to\mathcal D$ be measurable. If $C\geq0$ and
\begin{equation}
 \mu\{q:(a_0(q),\ldots,a_{r-1}(q))=\mathbf b\}
 \leq C\lambda(I_{\mathbf b})
 \label{eq:prefix-mass-bound}
\end{equation}
for every nonempty word $\mathbf b$ of length $r$, then
\begin{equation}
 (c\circ\mathbf a)_*\mu\leq C\lambda|_J.
 \label{eq:code-domination}
\end{equation}
In particular the distribution of codes is absolutely continuous.
\end{corollary}

\begin{proof}
The map $c\circ\mathbf a$ is measurable and takes its values in $J_*$.
By~\eqref{eq:code-cylinder}, its pushforward satisfies the cylinder
bounds of Lemma~\ref{lem:cylinder-domination}, with
$\xi=C\lambda|_J$.
\end{proof}

\subsubsection{Ergodicity and a common typical set}

The density in~\eqref{eq:gauss-measure} is strictly positive and satisfies
\begin{equation}
 \frac1{2\log2}\leq\frac1{\log2\,(1+x)}\leq\frac1{\log2}
 \qquad(0\leq x\leq1).
 \label{eq:gauss-density-bounds}
\end{equation}
Its primitive is $\log(1+x)/\log2$. Thus $\nu$ is a probability,
has the same null sets as $\lambda|_J$, and gives no mass to rational
points. For $0\leq a\leq b\leq1$,
\begin{equation}
 \nu((a,b))=\frac{\log(1+b)-\log(1+a)}{\log2}.
 \label{eq:gauss-interval}
\end{equation}

\begin{proposition}
\label{prop:gauss-ergodic}
The Gauss map preserves $\nu$ and is ergodic with respect to $\nu$.
\end{proposition}

\begin{proof}
Write $w(x)=1/(\log2\,(1+x))$. For $k\geq1$ and $x\in J$,
\[
 w(g_k(x))|g_k'(x)|
 =\frac1{\log2}\left(\frac1{k+x}-\frac1{k+1+x}\right).
\]
Summing over $k$ telescopes to $w(x)$. For a Borel set $A\subset J$,
the sets $g_k(A)$ are disjoint and their union agrees with $T^{-1}A$
on $J$ up to rational points. Change of variables in each branch and
monotone convergence therefore give
\[
 \nu(T^{-1}A)=\sum_{k\geq1}\nu(g_k(A))
 =\int_A\sum_{k\geq1}w(g_k(x))|g_k'(x)|\dd x=\nu(A).
\]
Since $\nu$ and its image under $T$ are concentrated on $J$, this proves
invariance for every Borel set in $\R$.

For ergodicity, let $E\subset\R$ be Borel with $T^{-1}E=E$, and put
$B=E\cap J$. Invariance of membership, applied successively to inverse
branches, gives
$G_{\mathbf b}(B)=I_{\mathbf b}\cap E$.
Lemma~\ref{lem:cylinder-density} and change of variables imply
\[
 \lambda(I_{\mathbf b}\cap E)
   \geq\tfrac12\lambda(I_{\mathbf b})\lambda(B).
\]
Apply Lemma~\ref{lem:cylinder-domination} to
$\mu=\tfrac12\lambda(B)\lambda|_J$ and $\xi=\lambda|_B$.
The latter is a finite Borel measure on $\R$, hence outer regular.
It follows that
\[
 \tfrac12\lambda(B)\lambda|_J\leq\lambda|_B.
\]
Evaluating this inequality on $E^c$ yields
$\lambda(B)\lambda(J\setminus E)=0$. Thus $E$ is null or conull in
$J$ for Lebesgue measure, and hence for $\nu$ by
\eqref{eq:gauss-density-bounds}. This is ergodicity.
\end{proof}

We use Birkhoff's pointwise ergodic theorem in the following form.
For an ergodic measure-preserving map $F$ of a probability space
$(X,\mu)$ and a real integrable function $f$,
\begin{equation}
 \frac1N\sum_{m=0}^{N-1}f(F^mq)\longrightarrow\int_X f\dd\mu
 \quad\text{for }\mu\text{-almost every }q.
 \label{eq:birkhoff-input}
\end{equation}
See~\cite[Corollary~10.1.2, p.~89]{Walkden}.
Here it is applied to the countable family of cylinder indicators.

Let $\mathcal B$ consist of the points $z\in\R$ such that, for every
word $\mathbf b$,
\begin{equation}
 \frac1N\sum_{m=0}^{N-1}\ind_{I_{\mathbf b}}(T^mz)
 \longrightarrow\nu(I_{\mathbf b}).
 \label{eq:cylinder-typical}
\end{equation}
Each convergence condition is Borel. Proposition~\ref{prop:gauss-ergodic}
and~\eqref{eq:birkhoff-input} show that $\nu(\mathcal B)=1$, since the
indicators are bounded and there are only countably many words.
Moreover, $T^{-1}\mathcal B=\mathcal B$: shifting an average of an
indicator changes it by at most $1/N$.

We next pass from cylinder indicators to all continuous functions on
$[0,1]$ on this same set. The following elementary observation controls
the infinitely many cylinders at a fixed depth. If probability masses
$p_N(i)$ on a countable set converge pointwise to probability masses
$p(i)$, then
\begin{equation}
 \sum_i|p_N(i)-p(i)|
   =2-2\sum_i\min(p_N(i),p(i))\longrightarrow0.
 \label{eq:discrete-l1}
\end{equation}
Indeed, the summands in the last sum converge to $p(i)$ and are bounded
by the summable sequence $p(i)$. Dominated convergence proves the limit.

\begin{proposition}
\label{prop:typical-statistics}
If $\mathbf a\in\mathcal D$ and $z=c(\mathbf a)\in\mathcal B$, then
all six limits~\eqref{eq:phase-law}--\eqref{eq:infinite-mean} hold with
$K_m=a_m$ and $x_m=T^mz$.
\end{proposition}

\begin{proof}
The block frequencies follow from~\eqref{eq:code-cylinder}, the shift
identity~\eqref{eq:code-recurrence}, and the definition of $\mathcal B$.
For continuous observations, fix a depth $r$ and write
\[
 p_N(\mathbf b)=\frac1N\#\{m<N:T^mz\in I_{\mathbf b}\},\qquad
 p(\mathbf b)=\nu(I_{\mathbf b}),\qquad |\mathbf b|=r.
\]
The depth $r$ cylinders partition $J_*$, so these are probability masses.
They converge pointwise by~\eqref{eq:cylinder-typical}, hence in
$\ell^1$ by~\eqref{eq:discrete-l1}.

For each cylinder take the representative
$\xi_{\mathbf b}=G_{\mathbf b}(0)\in[0,1]$.
Every point of that cylinder is within $4^{-\lfloor r/2\rfloor}$ of
its representative. If $f\in C([0,1])$, choose $r$ sufficiently large
that the oscillation of $f$ over this distance is at most $\varepsilon$.
Then
\begin{equation}
 \left|\frac1N\sum_{m<N}f(T^mz)-\int f\dd\nu\right|
 \leq2\varepsilon+
 \|f\|_\infty\sum_{|\mathbf b|=r}|p_N(\mathbf b)-p(\mathbf b)|.
 \label{eq:continuous-cylinder-approximation}
\end{equation}
The two approximation errors come from replacing $f$ by its representative
value in the empirical average and in the integral. Let $N\to\infty$,
then $\varepsilon\to0$. This proves the continuous observation law.

For one digit, $I_{(k)}=(1/(k+1),1/k)$.
Formula~\eqref{eq:gauss-interval} gives
\[
 \nu(I_{(k)})=\frac1{\log2}\log\frac{(k+1)^2}{k(k+2)}.
\]
At a fixed threshold $k$ the tail indicator is one minus the sum of the
first $k-1$ digit indicators. Its frequency is therefore
\[
 1-\sum_{j=1}^{k-1}\nu(I_{(j)})
 =\nu((0,1/k))=\frac{\log(1+1/k)}{\log2}.
\]
Finally, the identity
$\min(a_m,R)=\sum_{k=1}^R\ind_{\{a_m\geq k\}}$ gives the truncated
mean. The limiting sum telescopes:
\[
 \sum_{k=1}^R\frac{\log(1+1/k)}{\log2}
   =\frac{\log(R+1)}{\log2}.
\]
The average of $a_m$ is bounded below by every truncated average.
Given any real bound, first take $R$ for which the last expression exceeds
that bound, and then take $N$ large. This proves divergence of the full
mean to $+\infty$.
\end{proof}

Finite-cylinder approximation applies to every continuous observation
on the same set $\mathcal B$. A sequence with code in $\mathcal B$ cannot have
bounded digits: any omitted digit has a strictly positive prescribed
frequency. Equivalence of $\nu$ and $\lambda|_J$ thus shows that the
set of codes with bounded digits is Lebesgue null.

\begin{corollary}[Statistical transfer]
\label{cor:statistical-transfer}
Let $(X,\mu)$ be a measure space, let $\mathbf a:X\to\mathcal D$ be
measurable, and let $y_m(q)\in[0,1]$ for $\mu$-almost every $q$ and all
$m$. Suppose that
\[
 (c\circ\mathbf a)_*\mu\ll\lambda|_J,\qquad
 |y_m(q)-g_{a_m(q)}(y_{m+1}(q))|\longrightarrow0
 \quad\text{for }\mu\text{-almost every }q.
\]
Then, on one set of full $\mu$ measure, all six
limits~\eqref{eq:phase-law}--\eqref{eq:infinite-mean} hold with
$K_m=a_m(q)$ and $x_m=y_m(q)$.
\end{corollary}

\begin{proof}
Absolute continuity puts the code in $\mathcal B$ for almost every $q$.
Intersect with the full measure set on which the phase conditions hold.
Proposition~\ref{prop:typical-statistics} gives every digit statistic;
Corollary~\ref{cor:continuous-transfer} gives the continuous observation
law for the phases $y_m(q)$.
\end{proof}

\subsection{Measure estimates for perturbed inverse branches}
\label{sec:coding-measure}

The exact return branches will be defined only on part of each phase
interval. Some initial points may cease to admit a controlled return.
We need to estimate both the distribution of the codes that continue
indefinitely and the measure of the points that are lost. The relevant
estimates depend on the errors in one branch and on the length excluded
from its domain. They do not require a bound on the digits.

\subsubsection{Compositions and distortion}

Let $I_0\subset J$ be open. For every finite word $\mathbf b$ and every
positive integer $k$, let $D_{\mathbf b,k}\subset J$ be open and let
$h_{\mathbf b,k}$ be a differentiable, injective map on this domain,
with nonzero derivative. For a fixed $\mathbf b$, assume that the images
$h_{\mathbf b,k}(D_{\mathbf b,k})$ are pairwise disjoint as $k$ varies.
The maps may depend on the whole preceding word.

Define the admissible terminal domains $K_{\mathbf b}$ and compositions
$H_{\mathbf b}$ recursively by
\begin{align}
 K_\varnothing&=I_0,& H_\varnothing&=\mathrm{id},\notag\\
 K_{\mathbf b k}&=D_{\mathbf b,k}\cap
      h_{\mathbf b,k}^{-1}(K_{\mathbf b}),&
 H_{\mathbf b k}&=H_{\mathbf b}\circ h_{\mathbf b,k}.
 \label{eq:actual-compositions}
\end{align}
Here $\mathbf b k$ denotes the word obtained by appending $k$.
The set of initial points carrying a finite word is
$C_{\mathbf b}=H_{\mathbf b}(K_{\mathbf b})$.
Every intermediate point of this composition lies in its prescribed
domain. In particular $K_{\mathbf b}\subset J$.

The sets $K_{\mathbf b}$ are open, and $H_{\mathbf b}$ is continuous
and injective on $K_{\mathbf b}$. The images $C_{\mathbf b}$ are Borel.
Children lie in their parent and siblings are disjoint:
\begin{equation}
 C_{\mathbf b k}\subset C_{\mathbf b},\qquad
 C_{\mathbf b k}\cap C_{\mathbf b l}=\varnothing\quad(k\ne l).
 \label{eq:actual-nesting}
\end{equation}
These assertions follow inductively from~\eqref{eq:actual-compositions}.
For Borelness one may use that a continuous injection on a Borel subset
of $\R$ has Borel image. For disjointness, apply injectivity of
$H_{\mathbf b}$ to the disjoint branch images.

Set
\begin{equation}
 E_n=\bigcup_{|\mathbf b|=n}C_{\mathbf b},\qquad
 S=\bigcap_{n\geq0}E_n.
 \label{eq:surviving-phases}
\end{equation}
Thus $E_0=I_0$ and $E_{n+1}\subset E_n$. Each $x\in S$ lies in a
unique cell at each depth. The resulting nested words define a sequence
$\mathbf a(x)\in\mathcal D$, and
\begin{equation}
 \{x\in S:(a_0(x),\ldots,a_{r-1}(x))=\mathbf b\}
   =S\cap C_{\mathbf b}.
 \label{eq:actual-prefix-fiber}
\end{equation}
It follows that $S$, the digit sequence, and the code
$\psi(x)=c(\mathbf a(x))$ are Borel.

For $x\in S$, let $y_n(x)$ be the unique point of
$K_{(a_0(x),\ldots,a_{n-1}(x))}$ mapped to $x$ by its composition.
Injectivity gives $y_0(x)=x$ and the exact recurrence
\begin{equation}
 y_n(x)=h_{(a_0(x),\ldots,a_{n-1}(x)),a_n(x)}(y_{n+1}(x)).
 \label{eq:actual-inverse-recurrence}
\end{equation}
All these phases lie in $J$.

Suppose that $d_n,e_n\geq0$ and that, for $|\mathbf b|=n$ and
$t\in D_{\mathbf b,k}$,
\begin{align}
 |h_{\mathbf b,k}(t)-g_k(t)|&\leq d_n,\notag\\
 \left|\log\frac{|h_{\mathbf b,k}'(t)|}{|g_k'(t)|}\right|&\leq e_n.
 \label{eq:local-branch-errors}
\end{align}
Put
\begin{equation}
 L_n=\sum_{j=0}^{n-1}e_j+2\sum_{j=1}^{n-1}d_j,\qquad L_0=0.
 \label{eq:prefix-distortion-budget}
\end{equation}

\begin{proposition}[Distortion on the actual domains]
\label{prop:actual-distortion}
For $|\mathbf b|=n$ and $t\in K_{\mathbf b}$,
\begin{equation}
 \left|\log\frac{|H_{\mathbf b}'(t)|}{|G_{\mathbf b}'(t)|}\right|
 \leq L_n.
 \label{eq:actual-distortion}
\end{equation}
In particular, for every Borel set $A\subset K_{\mathbf b}$,
\begin{equation}
 \lambda(H_{\mathbf b}(A))
 \leq e^{L_n}\lambda(G_{\mathbf b}(A))
 \leq2e^{L_n}\lambda(I_{\mathbf b})\lambda(A).
 \label{eq:actual-image-bound}
\end{equation}
\end{proposition}

\begin{proof}
Write $\ell_{\mathbf b}=\log|G_{\mathbf b}'|$ and
$R_{\mathbf b}=\log|H_{\mathbf b}'|-\ell_{\mathbf b}$.
All derivatives are nonzero on the domains under consideration, by the
chain rule. For a word $\mathbf b$ of length $n$, abbreviate
$h=h_{\mathbf b,k}$ and $g=g_k$. At $t\in K_{\mathbf b k}$,
\begin{align*}
 R_{\mathbf b k}(t)
 &=R_{\mathbf b}(h(t))
   +\ell_{\mathbf b}(h(t))-\ell_{\mathbf b}(g(t))
   +\log\frac{|h'(t)|}{|g'(t)|}.
\end{align*}
The first term is evaluated at $h(t)\in K_{\mathbf b}$.
Both $h(t)$ and $g(t)$ are positive, so
\eqref{eq:log-prefix-lipschitz} bounds the middle difference by $2d_n$.
When $\mathbf b$ is empty this difference is zero, since
$\ell_\varnothing=0$. The last term is bounded by $e_n$.
Induction proves~\eqref{eq:actual-distortion}, including the absence of
a $d_0$ term.

Exponentiating gives
$|H_{\mathbf b}'|\leq e^{L_n}|G_{\mathbf b}'|$.
The one-dimensional change of variables formula for injective
differentiable maps, applied on $A$, gives the first inequality
in~\eqref{eq:actual-image-bound}. Integrating the upper bound in
\eqref{eq:cylinder-density} gives the second.
\end{proof}

\subsubsection{The coding measure and the mass that remains}

Assume from now on that
\begin{equation}
 L=\sum_{j=0}^\infty e_j+2\sum_{j=1}^\infty d_j<\infty.
 \label{eq:total-distortion-budget}
\end{equation}
Then $L_n\leq L$ and $d_n\to0$. Define the excluded part of the terminal
domain by
\begin{equation}
 A_{\mathbf b}=K_{\mathbf b}\setminus
      \bigcup_{k\geq1}h_{\mathbf b,k}(D_{\mathbf b,k}).
 \label{eq:stopped-domain}
\end{equation}
This is the set from which the next controlled branch cannot be taken.

\begin{theorem}
\label{thm:branch-measure}
Under~\eqref{eq:local-branch-errors} and
\eqref{eq:total-distortion-budget},
\begin{equation}
 \psi_*(\lambda|_S)\leq e^L\lambda|_J.
 \label{eq:survivor-code-domination}
\end{equation}
If $\lambda(A_{\mathbf b})\leq\ell_n$ whenever $|\mathbf b|=n$, where
$\ell_n\geq0$ and $\sum_n\ell_n<\infty$, then
\begin{equation}
 \lambda(I_0\setminus S)\leq2e^L\sum_{n=0}^\infty\ell_n.
 \label{eq:total-stopping-loss}
\end{equation}
For every Borel $I\subset\R$ the restricted coding measure has a
nonnegative integrable density $\rho_I$ such that
\begin{equation}
 \psi_*(\lambda|_{I\cap S})=\rho_I\lambda,
 \qquad 0\leq\rho_I\leq e^L\quad\lambda\text{-almost everywhere},
 \qquad \int_\R\rho_I\dd\lambda=\lambda(I\cap S).
 \label{eq:coding-density-mass}
\end{equation}
\end{theorem}

\begin{proof}
Apply the first inequality of~\eqref{eq:actual-image-bound} to
$A=K_{\mathbf b}\subset J$. It gives
\[
 \lambda(C_{\mathbf b})\leq e^L\lambda(I_{\mathbf b}).
\]
Together with~\eqref{eq:actual-prefix-fiber}, these are the hypotheses
of Corollary~\ref{cor:code-domination}. This proves
\eqref{eq:survivor-code-domination}.

For the loss estimate, injectivity of $H_{\mathbf b}$ gives the exact
identity
\[
 H_{\mathbf b}(A_{\mathbf b})
   =C_{\mathbf b}\setminus\bigcup_{k\geq1}C_{\mathbf b k}.
\]
Every point of $I_0\setminus S$ has a first depth at which it fails to
continue. Consequently,
\[
 I_0\setminus S
   =\bigcup_{n\geq0}\ \bigcup_{|\mathbf b|=n}
       H_{\mathbf b}(A_{\mathbf b}).
\]
At a fixed depth, the second inequality of
\eqref{eq:actual-image-bound} yields
\[
 \sum_{|\mathbf b|=n}\lambda(H_{\mathbf b}(A_{\mathbf b}))
 \leq2e^L\ell_n\sum_{|\mathbf b|=n}\lambda(I_{\mathbf b})
 =2e^L\ell_n.
\]
Summing over depths proves~\eqref{eq:total-stopping-loss}.

Restriction of the initial measure can only decrease its pushforward.
Thus the measure in~\eqref{eq:coding-density-mass} is also dominated by
$e^L\lambda$ and is finite, since $S\subset J$.
The Radon--Nikodym theorem gives its density. The domination implies
$\rho_I\leq e^L$ almost everywhere by integration on measurable sets.
Its integral is the total mass of the pushforward, which equals
$\lambda(I\cap S)$.
\end{proof}

The last equality preserves the mass of the initial data that remain.
It will allow statistical estimates along different curves to be
integrated without renormalizing each curve separately.

\begin{corollary}[Statistics and restricted loss]
\label{cor:branch-statistics}
Under the hypotheses and stopping bounds of Theorem~\ref{thm:branch-measure},
there is a Borel set $S_{\mathrm{stat}}\subset S$ with
$\lambda(S\setminus S_{\mathrm{stat}})=0$ such that, for every
$x\in S_{\mathrm{stat}}$, all six statistical limits in
Theorem~\ref{thm:main} hold for the digits $a_m(x)$ and phases $y_m(x)$.
For every Borel $I\subset\R$,
\begin{equation}
 \lambda\bigl((I\cap I_0)\setminus S_{\mathrm{stat}}\bigr)
 \leq\min\left\{\lambda(I),\ 2e^L\sum_{n\geq0}\ell_n\right\}.
 \label{eq:restricted-statistical-loss}
\end{equation}
If $D\geq0$ and $\omega$ is a nonnegative measurable density with $\omega\leq D$
on $I_0$, the corresponding bound is
\begin{equation}
 \int_{(I\cap I_0)\setminus S_{\mathrm{stat}}}\omega\dd\lambda
 \leq\min\left\{\int_I\omega\dd\lambda,
                 \ 2De^L\sum_{n\geq0}\ell_n\right\}.
 \label{eq:weighted-statistical-loss}
\end{equation}
\end{corollary}

\begin{proof}
Take $S_{\mathrm{stat}}=S\cap\psi^{-1}(\mathcal B)$, with the inverse
image understood on $S$. It is Borel. The coding domination and the
full Lebesgue measure of $\mathcal B$ in $J$ show that its complement in
$S$ is null. Equation~\eqref{eq:actual-inverse-recurrence} and the value
bound in~\eqref{eq:local-branch-errors} give
\[
 |y_m(x)-g_{a_m(x)}(y_{m+1}(x))|\leq d_m\longrightarrow0.
\]
Apply Proposition~\ref{prop:typical-statistics} and
Corollary~\ref{cor:continuous-transfer}. The loss in a restricted initial
set is bounded both by its own measure and by the total loss in
\eqref{eq:total-stopping-loss}. Adding the null set
$S\setminus S_{\mathrm{stat}}$ does not change either bound.
For the weighted version, integrate $\omega\leq D$ on the lost part
of $I_0$; the other bound follows from inclusion in $I$.
\end{proof}

\subsubsection{Errors controlled by transverse amplitude}

The bounds needed from the dynamics can now be stated quantitatively.
The terminal connection will decrease the transverse amplitude enough
to use the sequence
\begin{equation}
 B_0=B,\qquad B_{m+1}=B_m^{4/3},\qquad
 B_m=B^{(4/3)^m}.
 \label{eq:era-amplitude-sequence}
\end{equation}
The branch value error will be of order $B_m$, its logarithmic
derivative error of order $\sqrt{B_m}$, and the excluded length of
order $B_m^\eta$, for a fixed $\eta>0$. The following consequence of
Theorem~\ref{thm:branch-measure} records how these estimates will be used.

\begin{lemma}
\label{lem:amplitude-sums}
Suppose $0<B\leq1$, $\eta>0$, and $B^\eta<1/160$.
For every $p\geq\eta$ and $k\geq0$,
\begin{equation}
 \sum_{m=k}^\infty B_m^p\leq2B_k^p.
 \label{eq:amplitude-tail-sum}
\end{equation}
\end{lemma}

\begin{proof}
The sequence $B_m$ is positive and at most $B$. Also
$B^{\eta/3}<1/2$, since its cube is less than $1/160<1/8$.
Using $p\geq\eta$ and $B\leq1$ gives
\[
 B_{m+1}^p=B_m^p B_m^{p/3}
 \leq B_m^p B^{p/3}\leq\tfrac12 B_m^p.
\]
Iteration from $k$ and summation of the geometric series prove the claim.
\end{proof}

\begin{corollary}
\label{cor:amplitude-statistics}
Fix $0<\eta\leq1/2$ and $C_v,C_i\geq0$. There is $B_*>0$, with
$B_*<1$, such that the following holds for $0<B\leq B_*$.
Suppose the branches of this subsection satisfy
\eqref{eq:local-branch-errors} with
\[
 d_m=C_vB_m,\qquad e_m=C_i\sqrt{B_m},
 \qquad \lambda(A_{\mathbf b})\leq10B_{|\mathbf b|}^\eta.
\]
Then their coding measure satisfies
\begin{equation}
 \psi_*(\lambda|_S)\leq2\lambda|_J.
 \label{eq:amplitude-code-bound}
\end{equation}
There is a Borel $S_{\mathrm{stat}}\subset S$ on which all six statistical
limits hold and, for every Borel $I\subset\R$,
\begin{equation}
 \lambda\bigl((I\cap I_0)\setminus S_{\mathrm{stat}}\bigr)
 \leq\min\{\lambda(I),80B^\eta\}.
 \label{eq:amplitude-statistical-loss}
\end{equation}
For a nonnegative measurable density $\omega\leq D$ on $I_0$, where
$D\geq0$, the weighted loss is at most
$\min\{\int_I\omega\dd\lambda,80DB^\eta\}$.
If $I_0=J$, then $\lambda(S_{\mathrm{stat}})>1/2$.
\end{corollary}

\begin{proof}
Choose $B_*<1$ so that, for $0<B\leq B_*$,
\begin{equation*}
 B^\eta<\frac1{160},\qquad
 2C_i\sqrt B+4C_vB^{4/3}\leq\log2.
\end{equation*}
Such a choice is possible because all the powers are positive.
Lemma~\ref{lem:amplitude-sums}, used with $p=1/2,1,\eta$, gives
\begin{align*}
 L&=\sum_{m\geq0}C_i\sqrt{B_m}
       +2\sum_{m\geq1}C_vB_m
       \leq2C_i\sqrt B+4C_vB^{4/3}\leq\log2,\\
 \sum_{m\geq0}10B_m^\eta&\leq20B^\eta.
\end{align*}
In the first line the value error starts at $m=1$, as in
\eqref{eq:total-distortion-budget}. Thus $e^L\leq2$, and
Theorem~\ref{thm:branch-measure} and Corollary~\ref{cor:branch-statistics}
give the coding and loss estimates. The errors $d_m$ tend to zero, so
the same corollary supplies all the statistical limits.
When $I_0=J$, its measure is one and the loss is at most
$80B^\eta<1/2$.
\end{proof}

The dependence on $B$ in~\eqref{eq:amplitude-statistical-loss} will be
retained when the initial curves are integrated into a transverse
section. We now establish the estimates for the exact flow that lead
to these branch bounds.

\section{Passage through a curvature core}
\label{sec:curvature-cores}

A core is the part of a curvature transition between the upward and
downward crossings of the active wall. Its transverse contraction
controls the error accumulated before the next core. We establish the
actual passage, its ordinary initial-data derivatives, and the invariant
directions needed to iterate curves of entrance states.

\subsection{Core coordinates and the first return}
\label{sec:core-passage}

An angular coordinate turns the core passage into an interval on which
the transverse decay can be integrated explicitly. We use it to prove
finite arrival at the outgoing section and to compare the radius drift
with the loss in the small walls. All estimates refer to the exact
equations~\eqref{eq:projective-flow}.

\subsubsection{Coordinates and estimates along the core}

For $V>0$, set
\begin{equation}
 R=\sqrt{(M-1)^2+V^2},\qquad
 z=\operatorname{arsinh}\frac{1-M}{V},\qquad P=VW.
 \label{eq:core-angle-coordinates}
\end{equation}
Then
\begin{equation}
 M=1-R\tanh z,\qquad V=\frac R{\cosh z},\qquad W=\frac PV.
 \label{eq:core-angle-inverse}
\end{equation}
The product $P$ will decrease when $P\geq0$ and
$C=U(V+W-U)\geq0$. Define
\[
 d=1-\frac{(U-W)^2}{R^2}.
\]
Differentiation with respect to the projective time $\tau$ gives
\begin{equation}
 \dot R=-CR-\tanh z\,(U-W)^2,
 \qquad \dot z=Rd,\qquad \dot P=-2(1+C)P.
 \label{eq:core-angle-clock}
\end{equation}
In particular $z$ is a time coordinate wherever $d>0$. In that coordinate
the equations for $(R,U,P)$ become
\begin{align}
 \frac{dR}{dz}
   &=\frac{-C-\tanh z\,(U-W)^2/R}{d},\notag\\
 \frac{dU}{dz}
   &=\frac{U}{d}\left(-\frac R2+\tanh z+\frac W{\cosh z}
                          +\frac{U^2-W^2}{2R}\right),\notag\\
 \frac{dP}{dz}&=-\frac{2(1+C)P}{Rd}.
 \label{eq:core-angle-system}
\end{align}
To verify~\eqref{eq:core-angle-clock}, differentiate $R^2$ using
\eqref{eq:energy-identities}. For $z$, direct differentiation yields
\[
 \dot z=\frac{(M-1)\dot V-V\dot M}{RV}
       =R-\frac{(U-W)^2}{R}.
\]
The equation for $P$ is already in~\eqref{eq:energy-identities}.
Dividing by $Rd$ and substituting~\eqref{eq:core-angle-inverse} gives
\eqref{eq:core-angle-system}.

On the single active wall $U=W=0$, the radius is constant, say $R=\kappa$,
and $z$ increases at speed $\kappa$ in projective time. The entrance and
exit at $V=1$ occur at $z=-\operatorname{arcosh}\kappa$ and
$z=\operatorname{arcosh}\kappa$. Thus the active wall follows the explicit
profile $V=\kappa/\cosh z$. The same coordinate will control the nearby
nonlinear passage without making its duration a multiplier in every
error estimate.

Fix $\kappa\geq6$, and put $\varepsilon_0=10^{-4}$.
Consider the closed region
\begin{equation}
 |R^2-\kappa^2|\leq\frac18,\qquad V\geq1,
 \qquad 0\leq U\leq\frac{\varepsilon_0}{\kappa},
 \qquad 0\leq P\leq\frac{\varepsilon_0}{\kappa}.
 \label{eq:core-closed-region}
\end{equation}
Since $W=P/V$, both small walls are at most
$\varepsilon_0/\kappa\leq1/60000$. In this region,
\begin{equation}
 \frac{99}{100}\kappa\leq R\leq\frac{101}{100}\kappa,
 \qquad \frac{999}{1000}\leq d\leq1,
 \qquad C\geq0.
 \label{eq:core-elementary-bounds}
\end{equation}
The radius bounds follow by squaring, and the bounds for $d$ follow
from $|U-W|\leq\varepsilon_0/\kappa$. Also $V+W-U>0$, which gives
the sign of $C$.

Two further estimates keep the coordinates and their clock regular.
The denominator $D$ from~\eqref{eq:projective-inverse} satisfies
\begin{equation}
 2\leq D\leq2\kappa^2,\qquad
 \frac3{\kappa^2}\leq A=\frac6D\leq3,
 \qquad \frac{dz}{dt}=ARd\geq\frac1\kappa.
 \label{eq:core-chart-clock}
\end{equation}
For the lower bound, complete the square:
\[
 D=3+M^2+(V-U-W)^2-4UW\geq2.
\]
For the upper bound, use
\[
 D=R^2+2(M-1)+4+(U-W)^2-2V(U+W)
\]
together with $|M-1|\leq R$ and~\eqref{eq:core-elementary-bounds}.
The bounds for $A$ and $ARd$ follow immediately.
Furthermore $\cosh z=R/V\leq101\kappa/100$, so
\begin{equation}
 |z|\leq\log(4\kappa).
 \label{eq:core-angle-range}
\end{equation}
Here we used $e^{|z|}\leq2\cosh z$.

We call $U$ the strong transverse wall because of its rapid contraction;
$V$ is the active wall crossing the core. The strong wall $U$ and the
product $P$ decrease throughout any passage contained in
\eqref{eq:core-closed-region}. More precisely,
\begin{equation}
 \frac{dU}{dz}\leq-\frac\kappa4 U,
 \qquad \frac{dP}{dz}\leq0,
 \qquad \dot U\leq-\frac{\kappa^2}{10}U,
 \qquad \dot P\leq-2P.
 \label{eq:core-wall-rates}
\end{equation}
These inequalities also hold when a wall vanishes. For the first,
the logarithmic numerator in~\eqref{eq:core-angle-system} is bounded by
\[
 -\frac R2+1+W+\frac{U^2}{2R}\leq-\frac{3\kappa}{10}.
\]
It is negative, and division by $0<d\leq1$ gives the asserted bound.
For the projective-time estimate, rewrite the coefficient of $U$ as
\[
 \frac{\dot U}{U}
 =-\frac{R^2}{2}-(M-1)+VW+\frac{U^2-W^2}{2}
 \leq-\frac{\kappa^2}{10}
\]
when $U>0$, and multiply by $U$ to include $U=0$.
The two estimates for $P$ follow from $C\geq0$.

\begin{lemma}[Radius drift]
\label{lem:core-radius-drift}
Suppose a solution of~\eqref{eq:core-angle-system} lies in
\eqref{eq:core-closed-region} for $a\leq z\leq b$, and
$R(a)=\kappa$, $V(a)=1$. Write $u=U(a)$ and $w=P(a)=W(a)$.
Then
\begin{equation}
 |R(b)-\kappa|\leq\frac{16}{\kappa}(u+w^2),
 \qquad |R(b)^2-\kappa^2|<\frac1{16}.
 \label{eq:core-radius-drift}
\end{equation}
\end{lemma}

\begin{proof}
The first two inequalities in~\eqref{eq:core-wall-rates} imply
\[
 U(z)\leq u e^{-\kappa(z-a)/4},\qquad P(z)\leq w.
\]
Since $(\log\operatorname{sech}z)'=-\tanh z\leq1$ and
$\cosh a=\kappa$, we also have
\[
 V(z)\leq\frac{11}{10}e^{z-a},\qquad
 W(z)\leq w,\qquad W(z)\leq\frac{w\cosh z}{R(z)}.
\]
The radius equation and $C\geq0$ give
\begin{equation}
 \left|\frac{dR}{dz}\right|
 \leq\frac1{999/1000}
      \left(UV+UW+\frac{U^2}{R}+\frac{W^2}{R}\right).
 \label{eq:core-radius-integrand}
\end{equation}
Indeed $(U-W)^2\leq U^2+W^2$ and
$C=UV+UW-U^2\leq UV+UW$.

We estimate the four integrals separately. Using $R\geq9\kappa/10$
and $\kappa/4-1\geq\kappa/12$,
\begin{align}
 \int_a^b UV\dd z&\leq\frac{14u}{\kappa},&
 \int_a^b UW\dd z&\leq\frac{4uw}{\kappa},\notag\\
 \int_a^b\frac{U^2}{R}\dd z&\leq\frac{3u^2}{\kappa^2},&
 \int_a^b\frac{W^2}{R}\dd z&\leq\frac{4w^2}{\kappa}.
 \label{eq:core-four-integrals}
\end{align}
The first three bounds follow by integration of the exponential
majorants, with decay rates $\kappa/12$, $\kappa/4$ and $\kappa/2$.
For the last one, observe that
\[
 \int_a^b\cosh^2z\dd z
 \leq[\sinh z\cosh z]_a^b
 \leq\cosh^2a+\cosh^2b
 \leq2(11\kappa/10)^2.
\]
The first inequality follows by differentiating $\sinh z\cosh z$;
the second uses $|\sinh z|\leq\cosh z$.
Combining this with $W^2/R\leq w^2\cosh^2z/(9\kappa/10)^3$
proves the fourth estimate.

Integrate~\eqref{eq:core-radius-integrand} and use
\eqref{eq:core-four-integrals}. Since $u,w\leq1/60000$,
\[
 \frac{14u/\kappa+4uw/\kappa+3u^2/\kappa^2+4w^2/\kappa}
      {999/1000}
 \leq\frac{16}{\kappa}(u+w^2).
\]
This proves the radius estimate. Multiplying it by
$R(b)+\kappa\leq201\kappa/100$ gives
\[
 |R(b)^2-\kappa^2|
 \leq\frac{804}{25}(u+w^2)<\frac1{16},
\]
which strictly improves the assumed energy bound.
\end{proof}

The endpoint estimate for $\cosh^2z$ is useful for every initial segment
of the crossing. It retains the smallness of the weak wall even when
the angle interval is long.

\subsubsection{The return and its amplitude loss}

We allow $U$ or $W$ to vanish when establishing local estimates.
The forward-existence proof of Lemma~\ref{lem:forward} applies unchanged
on $G=1$ with nonnegative curvature variables: the exponential formula
preserves their signs and all finite-time bounds remain valid.

\begin{proposition}[Large-radius core passage]
\label{prop:large-core-passage}
Let $\kappa\geq6$ and $0\leq u,w\leq\varepsilon_0/\kappa$.
The projective initial state
\begin{equation}
 (M,U,V,W)=(1+\sqrt{\kappa^2-1},u,1,w)
 \label{eq:large-core-entrance}
\end{equation}
lifts by~\eqref{eq:projective-inverse} to a constrained solution of
\eqref{eq:normalized-flow}. It has a first positive time $t_*$ at which
$V=1$. The projective chart remains regular on $[0,t_*]$, and
$V>1$ on $(0,t_*)$. At the exit, $M<1$ and $dV/dt<0$.
The solution lies in~\eqref{eq:core-closed-region} throughout this interval,
and its exit values satisfy
\begin{equation}
 |R_* -\kappa|\leq\frac{16}{\kappa}(u+w^2),\qquad
 U_*\leq e^{-\kappa/40}u,\qquad
 W_*\leq e^{-1/(2\kappa)}w.
 \label{eq:large-core-exit}
\end{equation}
With $\tau(0)=0$ and $\tau_* =\int_0^{t_*}A(t)\dd t$,
\begin{equation}
 \frac1{4\kappa}\leq\tau_*\leq\frac{4\log(4\kappa)}\kappa,
 \qquad t_*\leq2\kappa\log(4\kappa).
 \label{eq:large-core-duration}
\end{equation}
\end{proposition}

\begin{proof}
The initial state has $R=\kappa$ and $D\geq2$, so the inverse
coordinate map is defined and gives $G=1$, $A>0$.
On $V=1$, the region~\eqref{eq:core-closed-region} implies
\[
 |M-1|\geq\frac{3\kappa}{4},\qquad
 0\leq C=U(1+W-U)\leq\frac1{1000}.
\]
Hence the sign of $\dot V=M-1-C$ is positive on the incoming branch
$M>1$ and negative on the outgoing branch $M<1$; its absolute value
is at least $\kappa/2$. In particular the initial crossing is upward.

Follow the normalized solution while it lies in
\eqref{eq:core-closed-region}, also imposing
$A\geq3/(2\kappa^2)$. These closed conditions hold on an initial
interval. The upper faces for $U$ and $P$ point strictly inward by
\eqref{eq:core-wall-rates}; their zero faces are invariant.
Lemma~\ref{lem:core-radius-drift} improves the energy bound to $1/16$,
and~\eqref{eq:core-chart-clock} improves the lower bound for $A$ to
$3/\kappa^2$. Consequently a finite endpoint of this interval can only
occur at $V=1$. If $V>1$ there, continuity and the inward inequalities
extend the interval. The normalized solution itself exists at every
positive time, so no other finite endpoint is possible.

Such an interval cannot persist indefinitely. Indeed,
\eqref{eq:core-chart-clock} and~\eqref{eq:core-angle-range} give, at
every time in it,
\[
 \frac t\kappa\leq z(t)-z(0)\leq2\log(4\kappa).
\]
There is therefore a finite return to $V=1$ with the stated bound on
$t_*$. At any return approached from $V\geq1$ the left derivative of
$V$ is nonpositive. The incoming sign alternative is excluded, so this
return is on $M<1$ and is strictly downward. An earlier interior touch
of $V=1$ would likewise be followed immediately by $V<1$, contradicting
the closed-region condition. Thus $t_*$ is the first return and
$V>1$ before it.

The radius estimate is Lemma~\ref{lem:core-radius-drift} at the exit.
To estimate the projective duration, use $\dot z=Rd\geq\kappa/2$
and~\eqref{eq:core-angle-range} for the upper bound. For the lower bound,
the phase changes by at least $\kappa$ between the two crossings.
The factorization
\[
 -\dot M=(V+W-U)(V-W+MU)
\]
gives $V^2/2\leq-\dot M\leq2V^2\leq4\kappa^2$ in the region.
To check this, $|M|\leq6\kappa/5$ and the wall bounds place each of
the two factors between $9V/10$ and $11V/10$.
Integrating $-\dot M\leq4\kappa^2$ yields $\tau_*\geq1/(4\kappa)$.
Finally~\eqref{eq:core-wall-rates} gives
\[
 U_*\leq u e^{-\kappa^2\tau_*/10},\qquad
 P_*\leq w e^{-2\tau_*}.
\]
At the exit $P_*=W_*$ because $V_*=1$. Substitution of the lower
duration bound proves both contractions in~\eqref{eq:large-core-exit}.
\end{proof}

Although the contraction of the weak wall in~\eqref{eq:large-core-exit}
approaches one as $\kappa\to\infty$, its loss has exactly the scale
needed for the radius error. The following elementary estimate makes
this relation precise.

\begin{lemma}[Amplitude loss]
\label{lem:amplitude-loss}
Let $c,p>0$, $\kappa\geq2$, and $0\leq b\leq e^{-c/\kappa}a$,
where $a\geq0$. Then
\begin{equation}
 \frac{a^p}{\kappa}
 \leq\frac{1+pc/2}{pc}(a^p-b^p).
 \label{eq:one-core-loss}
\end{equation}
Consequently, if nonnegative amplitudes $a_0,\ldots,a_n$ and
intermediate values $b_0,\ldots,b_{n-1}$ satisfy
\[
 a_{j+1}\leq b_j\leq e^{-c/\kappa_j}a_j,\qquad
 \kappa_j\geq2\quad(0\leq j<n),
\]
then
\begin{equation}
 \sum_{j=0}^{n-1}\frac{a_j^p}{\kappa_j}
 \leq\frac{1+pc/2}{pc}(a_0^p-a_n^p).
 \label{eq:finite-core-loss}
\end{equation}
\end{lemma}

\begin{proof}
Put $v=pc/\kappa$. Raising the contraction inequality to the power $p$
gives $b^p\leq e^{-v}a^p$. Since $(1+v)e^{-v}\leq1$,
\[
 v a^p\leq(1+v)(a^p-b^p)
          \leq(1+pc/2)(a^p-b^p).
\]
Divide by $pc$ to obtain~\eqref{eq:one-core-loss}.
For the finite sequence, use $b_j^p\geq a_{j+1}^p$ and sum.
The differences telescope.
\end{proof}

For the large cores just constructed, both small walls, and therefore
their sum, contract by at least $e^{-1/(2\kappa)}$:
$\kappa/40\geq1/(2\kappa)$ for $\kappa\geq6$.
Thus~\eqref{eq:finite-core-loss} applies with $c=1/2$ whenever the
connections between cores do not increase the chosen amplitude.
For $p=1$ and $p=1/2$ its constants are respectively $5/2$ and $9/2$.
These are the two powers that control the accumulated phase error and
the accumulated logarithmic derivative error. The next estimates concern
derivatives of the actual return and the connections between successive
cores; their amplitude dependence will allow the same summation.

\subsection{Variation of the core return}
\label{sec:core-variation}

The passage estimates control the position of an orbit. To control the
measure carried by a family of orbits, we also need the derivative of
its phase at the exit. Two features of the core equations make this
possible. The strong transverse direction remains strongly contracting
throughout the passage, and the coefficients that change the radius
retain the small transverse amplitudes. We compare orbits at the same
angle $z$ and then account for the motion of the two section crossings.

Write the return from Proposition~\ref{prop:large-core-passage} as
\[
 \mathcal R(\kappa,u,w)=(R_*,U_*,W_*).
\]
Since $V=1$ at both crossings, the transverse coordinate $P=VW$
agrees with $W$ there. Thus both the entrance and the exit are
parametrized by the coordinates $(R,U,P)$.

\begin{proposition}[Derivative of the exit radius]
\label{prop:large-core-radius-derivative}
The first return time and $\mathcal R$ are locally $C^1$ at every
entrance with $\kappa\geq6$ and $0\leq u,w\leq\varepsilon_0/\kappa$.
There is an absolute constant $C_*$ such that, for every
$v=(v_\kappa,v_u,v_w)\in\R^3$,
\begin{equation}
 |D\mathcal R_R(\kappa,u,w)v-v_\kappa|
 \leq C_*\left\{\frac{|v_u|}{\kappa}
       +\frac{u+w}{\kappa}
          \bigl(|v_\kappa|+\kappa|v_u|+|v_w|\bigr)\right\}.
 \label{eq:large-core-radius-derivative}
\end{equation}
The assertion includes entrances at which either transverse wall is zero.
\end{proposition}

The dependence on the direction $v$ is useful. Variation of the strong
wall contributes at order $|v_u|/\kappa$, while all other contributions
contain a transverse amplitude. We first establish this estimate along
the passage, with the angle held fixed.

\subsubsection{Variation at a fixed angle}

Let $Y=(R,U,P)$ and denote the right-hand side of
\eqref{eq:core-angle-system} by $F(z,Y)$. Along a reference orbit,
let $\eta=\delta Y$ and $\zeta=\delta z$ be variations at fixed
original time. Set
\begin{equation}
 \xi=\eta-\zeta F(z,Y).
 \label{eq:fixed-angle-variation}
\end{equation}
This is the variation after the change in the angle has been removed.
It satisfies
\begin{equation}
 \frac{d\xi}{dz}=J(z,Y)\xi,\qquad J=D_YF.
 \label{eq:core-variational-equation}
\end{equation}
Indeed, with $q=dz/dt=ARd>0$, the original-time equations are
$dY/dt=qF$ and $dz/dt=q$. Their variations give
\[
 \frac{d\eta}{dt}=\delta q\,F+q(F_z\zeta+J\eta),\qquad
 \frac{d\zeta}{dt}=\delta q,\qquad
 \frac{dF}{dt}=q(F_z+JF).
\]
Substitution into~\eqref{eq:fixed-angle-variation} yields
$d\xi/dt=qJ\xi$, proving~\eqref{eq:core-variational-equation}.
The same calculation shows that adding a multiple of the flow vector
to a variation leaves $\xi$ unchanged. This will allow us to recover
the derivative at the moving exit.

For a fixed entrance radius $\kappa$, use the weighted variation
\begin{equation}
 X=S_\kappa\xi=(\xi_R,\kappa\xi_U,\xi_P),\qquad
 B=S_\kappa J S_\kappa^{-1}.
 \label{eq:core-weighted-variation}
\end{equation}
Here $\kappa$ is the radius of the reference entrance and is held
constant in the linear equation $X'=BX$. This weighting balances
the influence of the strong wall on the radius against its contraction.
All vector norms in this subsection are supremum norms.

\begin{lemma}[Coefficients of the variational equation]
\label{lem:core-variational-coefficients}
Throughout the region~\eqref{eq:core-closed-region}, put
$m=\varepsilon_0/\kappa$. The radius row satisfies
\begin{equation}
 |B_{RR}|\leq8m,\qquad
 \left|B_{RU}+\frac V\kappa\right|\leq\frac{8m}\kappa,
 \qquad |B_{RP}|\leq\frac{8m}{V}.
 \label{eq:core-radius-row-rough}
\end{equation}
The transverse rows satisfy
\begin{align}
 B_{UU}&\leq-\frac\kappa4,&
 |B_{UR}|&\leq2\kappa U,& |B_{UP}|&\leq4U,\notag\\
 B_{PP}&\leq-\frac1\kappa,&
 |B_{PR}|&\leq\frac{8P}{\kappa^2},&
 |B_{PU}|&\leq\frac{8P}{\kappa}.
 \label{eq:core-transverse-rows}
\end{align}
The following refinement keeps the amplitudes in the radius row:
\begin{align}
 |B_{RR}|&\leq8\left(U+\frac{W^2}{\kappa^2}\right),\notag\\
 \left|B_{RU}+\frac V\kappa\right|
   &\leq\frac{8(U+W)}\kappa,\qquad
 |B_{RP}|\leq\frac8V\left(U+\frac W\kappa\right).
 \label{eq:core-radius-row-amplitudes}
\end{align}
\end{lemma}

\begin{proof}
We give the coefficient calculations, since the negative diagonal
terms and the powers of the small walls will both be used.
At a fixed angle put $s=\operatorname{sech}z$, $c=-\tanh z$ and
$\delta=U-W$. Then $V=Rs$, $W=P/V$, and
\[
 a=-\frac R2-c+sW+\frac{U^2-W^2}{2R},\qquad
 g=-C+\frac{c\delta^2}{R},\qquad
 F=\left(\frac gd,\frac{Ua}d,-\frac{2P(1+C)}{Rd}\right).
\]
In particular $W_R=-W/R$ and $W_P=1/V$. Differentiation gives
\begin{align*}
 C_R&=U(s-W/R),& C_U&=V-2U+W,& C_P&=U/V,\\
 d_R&=2\delta(U-2W)/R^3,& d_U&=-2\delta/R^2,&
 d_P&=2\delta/(VR^2),\\
 a_R&=-\tfrac12-sW/R+(3W^2-U^2)/(2R^2),&
 a_U&=U/R,& a_P&=(1-W/V)/R.
\end{align*}
For the radius numerator,
\begin{align*}
 g_R&=-U(s-W/R)+c\delta(3W-U)/R^2,\\
 g_U&=-V+2U-W+2c\delta/R,\qquad
 g_P=-U/V-2c\delta/(RV).
\end{align*}
We use $R\geq5$, $1\leq V\leq R$, $0\leq U,W\leq m$,
$Rm\leq1/1000$, and~\eqref{eq:core-elementary-bounds}.
These give
\begin{gather}
 0\leq C\leq\frac1{100},\quad |a|\leq R,\quad
 |g|\leq2Rm,\quad |C_R|\leq U,\quad |C_U|\leq2R,\notag\\
 |d_R|\leq\frac m{R^2},\quad |d_U|\leq\frac{2m}{R^2},\quad
 |d_P|\leq\frac{2m}{VR^2},\quad
 |a_R|\leq\frac34,\quad |a_P|\leq\frac1R.
 \label{eq:core-auxiliary-bounds}
\end{gather}
For example $|\delta|\leq m$, $|U-2W|\leq2m$ and
$4m/R\leq1$ give the first bound for the derivatives of $d$.
The remaining bounds follow directly from the displayed derivatives.
In applying the quotient rule we shall use
\begin{equation}
 \left|\frac{x}{d}-\frac{y}{d^2}\right|
 \leq\frac32|x|+2|y|,
 \qquad d\geq\frac{999}{1000}.
 \label{eq:core-quotient-estimate}
\end{equation}

For the rough radius bounds, the numerator derivatives obey
\[
 |g_R|\leq2m,\qquad |g_U+V|\leq3m,\qquad |Vg_P|\leq2m.
\]
Also $V(1-d)\leq m$, and each of
$|gd_R|$, $|gd_U|$, $|Vgd_P|$ is at most $m/10$.
The radius row consists of
\[
 B_{RR}=\frac{g_R}{d}-\frac{gd_R}{d^2},\qquad
 B_{RU}=\frac1\kappa\left(\frac{g_U}{d}-\frac{gd_U}{d^2}\right),
 \qquad B_{RP}=\frac{g_P}{d}-\frac{gd_P}{d^2}.
\]
For its middle entry, combine $g_U+Vd=g_U+V-V(1-d)$ before
using~\eqref{eq:core-quotient-estimate}. This proves
\eqref{eq:core-radius-row-rough}.

The two diagonal entries have the exact forms
\begin{align}
 B_{UU}&=
   a\,\frac{R^2+U^2-W^2}{R^2d^2}+\frac{U^2}{Rd},\notag\\
 B_{PP}&=
   -\frac{2(1+C)}R\,
       \frac{R^2-U^2+W^2}{R^2d^2}-\frac{2UW}{Rd}.
 \label{eq:core-signed-diagonals}
\end{align}
Both fractions with denominator $R^2d^2$ are at least $99/100$.
Since $a\leq-3\kappa/10$, $U^2/(Rd)\leq1/100$, and
$R\leq101\kappa/100$, the asserted negative diagonal bounds follow.
For the off-diagonal entries of the strong row, the quotient rule gives
\[
 B_{UR}=\kappa U\left(\frac{a_R}{d}-\frac{ad_R}{d^2}\right),
 \qquad
 B_{UP}=\kappa U\left(\frac{a_P}{d}-\frac{ad_P}{d^2}\right).
\]
The two parenthesized expressions have absolute values at most $2$
and $2/R$, respectively, by~\eqref{eq:core-auxiliary-bounds} and
\eqref{eq:core-quotient-estimate}. Use $\kappa/R\leq3/2$.
For the weak row, write
\begin{align*}
 B_{PR}&=\frac P{R^2}\left\{
       \frac{2(1+C)-2RC_R}{d}
       +\frac{2(1+C)Rd_R}{d^2}\right\},\\
 B_{PU}&=\frac P\kappa\left\{
       -\frac{2C_U}{Rd}+\frac{2(1+C)d_U}{Rd^2}\right\}.
\end{align*}
The numerator bounds for the two terms in braces are respectively
$(3,1/10)$ and $(4,1/10)$. Applying
\eqref{eq:core-quotient-estimate} and
$\kappa^2/R^2\leq3/2$ proves~\eqref{eq:core-transverse-rows}.

To retain the amplitudes in the radius row, use
\[
 |\delta|\,|U-2W|\leq4mU+2W^2,\qquad
 |\delta|\,|3W-U|\leq5mU+3W^2.
\]
These inequalities follow by replacing the absolute differences by
$U+W$, $U+2W$ and $U+3W$, and then using $U^2,UW\leq mU$.
They give the sharper bounds
\begin{align*}
 |g_R|&\leq2U+3W^2/R^2,&
 |g_U+Vd|&\leq4(U+W),&
 |Vg_P|&\leq2(U+W/R),\\
 |gd_R|&\leq(U+W^2/R^2)/10,&
 |gd_U|&\leq(U+W/R)/10,&
 |Vgd_P|&\leq(U+W/R)/10.
\end{align*}
For the middle numerator, $\delta^2\leq m(U+W)$ controls
$V(1-d)$. For the products with derivatives of $d$, multiply the
two preceding quadratic bounds by $|g|\leq2Rm$; in particular
\[
 |gd_R|\leq\frac{16m^2}{R^2}U+
                         8m\frac{W^2}{R^2},\qquad
 |gd_U|\leq\frac{4m}{R}U+4m\frac WR.
\]
Their coefficients are at most $1/10$, and $Vd_P=-d_U$.
One last application of~\eqref{eq:core-quotient-estimate}, with
$\kappa/R,\kappa^2/R^2\leq3/2$, proves
\eqref{eq:core-radius-row-amplitudes}.
\end{proof}

The negative entries in~\eqref{eq:core-signed-diagonals} prevent a
large growth factor. More precisely, the sum of the diagonal entry
and the absolute values of the off-diagonal entries in each row obeys
\begin{align}
 B_{RR}+|B_{RU}|+|B_{RP}|&\leq2\operatorname{sech}z+24m,\notag\\
 |B_{UR}|+B_{UU}+|B_{UP}|&\leq0,\notag\\
 |B_{PR}|+|B_{PU}|+B_{PP}&\leq0.
 \label{eq:core-signed-row-bounds}
\end{align}
For the first row use $V/\kappa\leq2\operatorname{sech}z$ and
$V\geq1$. The other two follow from $U,P\leq m$ and
\eqref{eq:core-transverse-rows}.

\begin{lemma}[Uniform growth of the weighted variation]
\label{lem:core-variation-growth}
On every interval $[\alpha,\beta]$ in the core region,
every solution of~\eqref{eq:core-variational-equation} satisfies
\begin{equation}
 \|S_\kappa\xi(\beta)\|_\infty
 \leq K\|S_\kappa\xi(\alpha)\|_\infty,
 \qquad K=\exp(2\pi+48\varepsilon_0).
 \label{eq:core-variation-growth}
\end{equation}
\end{lemma}

\begin{proof}
If the signed row sums of a matrix $B$ are at most $\rho$, then for
sufficiently small $h\geq0$,
\[
 \|X+hBX\|_\infty\leq(1+h\rho)\|X\|_\infty.
\]
Indeed $1+hB_{ii}\geq0$ for every $i$, so the diagonal term can be
estimated with its sign intact. Applied to $X'=BX$, this inequality
and the first-order remainder give the upper right slope bound
$D^+\|X\|_\infty\leq\rho\|X\|_\infty$.
Multiplication by $\exp(-\int\rho)$ and scalar comparison imply
\[
 \|X(\beta)\|_\infty
 \leq\|X(\alpha)\|_\infty
       \exp\left(\int_\alpha^\beta\rho(z)\dd z\right).
\]
Take $\rho(z)=2\operatorname{sech}z+24m$ in
\eqref{eq:core-signed-row-bounds}. A primitive is
\[
 H(z)=2\arctan(\sinh z)+24mz.
\]
By~\eqref{eq:core-angle-range},
\[
 H(\beta)-H(\alpha)
 \leq2\pi+48m\log(4\kappa)
 \leq2\pi+48\varepsilon_0.
\]
The last inequality uses $\log(4\kappa)\leq\kappa$ for
$\kappa\geq6$, which follows from
$e^\kappa\geq1+\kappa+\kappa^2/2\geq4\kappa$.
\end{proof}

\subsubsection{Integrated decay and the radius component}

The uniform bound controls the entire variation. The radius estimate
requires more information about the strong component, whose forcing
decays together with $U$. Let $\alpha$ be the entrance angle, so that
$\cosh\alpha=\kappa$, and suppose $\|X(z)\|_\infty\leq Q$
on an initial segment $[\alpha,\beta]$. Write $x=X_U$ and
$x_0=x(\alpha)$. By~\eqref{eq:core-transverse-rows},
\[
 x'=B_{UU}x+h,\qquad B_{UU}\leq-\kappa/4,\qquad
 |h|\leq3\kappa UQ.
\]
Multiply this equation by $e^{\kappa(z-\alpha)/4}$.
The new damping coefficient is $B_{UU}+\kappa/4\leq0$, and the
absolute value of its forcing is at most $3\kappa uQ$, since
$U(z)\leq u e^{-\kappa(z-\alpha)/4}$.
The scalar comparison argument used above therefore gives
\begin{equation}
 |x(z)|\leq e^{-\kappa(z-\alpha)/4}
       \bigl(|x_0|+3\kappa uQ(z-\alpha)\bigr).
 \label{eq:core-strong-variation}
\end{equation}
There is no division by $U$ in this estimate.

Two integrals of~\eqref{eq:core-strong-variation} will be used:
\begin{align}
 \int_\alpha^\beta\frac{|x(z)|}{\cosh z}\dd z
   &\leq\frac{12|x_0|+432uQ}{\kappa^2},\notag\\
 \int_\alpha^\beta|x(z)|\dd z
   &\leq\frac{4|x_0|+48uQ}{\kappa}.
 \label{eq:core-strong-variation-integrals}
\end{align}
For the first, use
$\operatorname{sech}(\alpha+s)\leq e^s/\kappa$ and
$\kappa/4-1\geq\kappa/12$. Both estimates then follow from
\[
 \int_0^L e^{-cs}(A+Bs)\dd s\leq\frac Ac+\frac B{c^2}
 \qquad(A,B,L\geq0,\ c>0).
\]
The same endpoint estimate for $\cosh^2$ used in
Lemma~\ref{lem:core-radius-drift} gives, with $\gamma=(101/99)^2$,
\begin{align}
 \int_\alpha^\beta U\dd z&\leq\frac{4u}{\kappa},&
 \int_\alpha^\beta\frac1{V^2}\dd z&\leq2\gamma,\notag\\
 \int_\alpha^\beta\frac W{\kappa V}\dd z
   &\leq\frac{2\gamma w}{\kappa},&
 \int_\alpha^\beta W^2\dd z&\leq2\gamma w^2.
 \label{eq:core-amplitude-integrals}
\end{align}
Here $P(z)\leq w$, $R\geq99\kappa/100$, and the two endpoint
values of $\cosh z$ are at most $101\kappa/100$. These facts prove
the inverse-wall integral; the last two bounds follow from $W=P/V$.

\begin{lemma}[Drift of a radial variation]
\label{lem:core-radial-variation}
Under the preceding assumptions,
\begin{equation}
 |\xi_R(\beta)-\xi_R(\alpha)|
 \leq256\left\{\frac{|x_0|}{\kappa^2}
                         +\frac{(u+w)Q}{\kappa}\right\}.
 \label{eq:core-radial-variation}
\end{equation}
\end{lemma}

\begin{proof}
The refined radius row~\eqref{eq:core-radius-row-amplitudes} yields
\begin{equation}
 |\xi_R'|
 \leq\left(16U+\frac{8W^2}{\kappa^2}
                         +\frac{8W}{\kappa V}\right)Q
      +\frac{2|x|}{\cosh z}+\frac{|x|}{\kappa}.
 \label{eq:core-radial-variation-integrand}
\end{equation}
Indeed $V/\kappa\leq2\operatorname{sech}z$, $1/V\leq1$, and
$8(U+W)\leq1$. Integrating with
\eqref{eq:core-strong-variation-integrals} and
\eqref{eq:core-amplitude-integrals} bounds the result by
\[
 \frac{28|x_0|}{\kappa^2}
 +\left(\frac{64}{\kappa}+\frac{912}{\kappa^2}\right)uQ
 +\frac{16\gamma w^2Q}{\kappa^2}
 +\frac{16\gamma wQ}{\kappa}.
\]
Use $\kappa\geq6$, $w\leq\kappa$ and $\gamma<2$ to obtain
\eqref{eq:core-radial-variation}.
\end{proof}

\subsubsection{The two moving crossings}

We now identify the derivatives just estimated with derivatives of
the actual first return. The vector field and coordinate changes are
smooth on a neighborhood of the compact crossing segment. At the
exit $dV/dt<0$, so the implicit function theorem gives a locally $C^1$
crossing time near $t_*$. This crossing remains the first positive
return. To see this, choose small intervals about $0$ and $t_*$ on
which the corresponding crossings are unique by transversality.
On the intervening compact interval the reference solution has
$V>1$, uniformly separated from $1$. Continuous dependence preserves
this separation for nearby entrance data. At the entrance the
crossing time stays exactly zero because the incoming section is
$V=1$. Thus no earlier positive crossing can appear.
The same compactness argument preserves the flow domain and $A>0$
up to the moving return time. It also supplies a local $C^1$
extension when an entrance wall is zero.

For the entrance parametrization~\eqref{eq:large-core-entrance},
$Y=(\kappa,u,w)$ and $z=\alpha=-\operatorname{arcosh}\kappa$.
Consequently the initial value of the variation at fixed angle is
\begin{equation}
 \xi(\alpha)=v+\frac{v_\kappa}{\sqrt{\kappa^2-1}}
                               F(\alpha,\kappa,u,w).
 \label{eq:core-incoming-variation}
\end{equation}
At the entrance, the equations imply
\[
 |F_R|\leq2(u+w^2/\kappa),\qquad
 |F_U|\leq2\kappa u,\qquad |F_P|\leq4w/\kappa.
\]
The first bound follows from~\eqref{eq:core-radius-integrand} with
$V=1$; the other two follow from $|a|\leq\kappa$,
$C\leq1/100$ and $d\geq999/1000$.
Since $\sqrt{\kappa^2-1}\geq\kappa/2$,
\begin{align}
 |\xi_R(\alpha)-v_\kappa|
   &\leq4(u/\kappa+w^2/\kappa^2)|v_\kappa|,\notag\\
 |\kappa\xi_U(\alpha)|
   &\leq\kappa|v_u|+4\kappa u|v_\kappa|,\notag\\
 |\xi_P(\alpha)-v_w|
   &\leq8w|v_\kappa|/\kappa^2.
 \label{eq:core-incoming-bounds}
\end{align}
In particular, if
\[
 Q_0=|v_\kappa|+\kappa|v_u|+|v_w|,
\]
then $\|S_\kappa\xi(\alpha)\|_\infty\leq2Q_0$.
Lemma~\ref{lem:core-variation-growth} therefore gives the uniform
bound $Q=2KQ_0$ for use in~\eqref{eq:core-radial-variation}.

At the exit put $r=R_*$, $c_*=-\tanh z_*$ and
$f_*=F_R(z_*,Y_*)$. A variation tangent to $V=1$ satisfies
\[
 \delta R+r c_*\delta z=0,
 \qquad \xi_R=\delta R-f_*\delta z.
\]
The first identity is the differential of $V=R/\cosh z$ on that
section. Eliminating $\delta z$ gives
\begin{equation}
 D\mathcal R_Rv=\sigma\,\xi_R(z_*),\qquad
 \sigma=\frac{c_*}{c_*+f_*/r}.
 \label{eq:core-exit-projection}
\end{equation}
The change in the exit time adds a multiple of the flow vector and
hence does not change the projected variation in
\eqref{eq:fixed-angle-variation}.

At this crossing $c_*\leq-1/2$, $C\geq0$ and $\tanh z_*>0$.
Thus $f_*\leq0$, and
\[
 |f_*|\leq2(U_*+W_*^2/r),\qquad
 0<\sigma\leq1,\qquad
 |\sigma-1|\leq\frac{2|f_*|}{r}
                    \leq8(u/\kappa+w^2/\kappa^2).
\]
The last estimate uses $U_*\leq u$, $W_*\leq w$ and
$r\geq99\kappa/100$. The exit projection therefore preserves the
amplitude dependence of the interior estimate.

\begin{proof}[Proof of Proposition~\ref{prop:large-core-radius-derivative}]
Local $C^1$ regularity and first-return persistence were proved above.
Since $0<\sigma\leq1$, equation~\eqref{eq:core-exit-projection} gives
\begin{align*}
 |D\mathcal R_Rv-v_\kappa|
 &\leq |\xi_R(z_*)-\xi_R(\alpha)|
       +|\xi_R(\alpha)-v_\kappa|
       +|\sigma-1|\,|v_\kappa|\\
 &\leq256\left\{\frac{|\kappa\xi_U(\alpha)|}{\kappa^2}
                    +\frac{(u+w)2KQ_0}{\kappa}\right\}
       +12(u/\kappa+w^2/\kappa^2)|v_\kappa|.
\end{align*}
Use~\eqref{eq:core-incoming-bounds}, $|v_\kappa|\leq Q_0$ and
$w^2/\kappa^2\leq w/\kappa$. The right-hand side is at most
\[
 \frac{256|v_u|}{\kappa}
       +(1040+512K)\frac{(u+w)Q_0}{\kappa}.
\]
Taking $C_*=1040+512K$ proves the proposition.
\end{proof}

The preceding estimate becomes small along families whose tangent
directions satisfy
\begin{equation}
 v_\kappa=1,\qquad |v_u|\leq\sqrt u,\qquad |v_w|\leq\sqrt w.
 \label{eq:core-square-root-directions}
\end{equation}
This choice permits unequal wall sizes and allows either wall to vanish.

\begin{corollary}
\label{cor:large-core-phase-direction}
For every entrance in Proposition~\ref{prop:large-core-radius-derivative}
and every direction satisfying~\eqref{eq:core-square-root-directions},
\begin{equation}
 |D\mathcal R_Rv-1|\leq C_1\frac{\sqrt{u+w}}\kappa,
 \qquad C_1=5C_*.
 \label{eq:core-phase-direction-error}
\end{equation}
There is an absolute $\varepsilon_1\in(0,\varepsilon_0]$ such that
if $0\leq u,w\leq\varepsilon_1/\kappa$, then
\begin{equation}
 \frac34\leq D\mathcal R_Rv\leq\frac54,\qquad
 |\log(D\mathcal R_Rv)|\leq2C_1\frac{\sqrt{u+w}}\kappa.
 \label{eq:core-phase-logarithm}
\end{equation}
\end{corollary}

\begin{proof}
Put $b=u+w$. Then $b\leq1$ and $\kappa b\leq2\varepsilon_0\leq2$.
Hence
\[
 b(1+\kappa|v_u|+|v_w|)\leq4\sqrt b,\qquad
 |v_u|\leq\sqrt b.
\]
Substitution into~\eqref{eq:large-core-radius-derivative} proves
\eqref{eq:core-phase-direction-error}. Choose
$\varepsilon_1\leq\min\{\varepsilon_0,(4C_1)^{-2}\}$.
Since $b\leq\varepsilon_1$, the error in
\eqref{eq:core-phase-direction-error} is at most $1/4$.
Finally, if $|t-1|\leq e\leq1/4$, then $t\geq1/2$ and
$1/t\leq1+2e$. The elementary inequalities
$1-1/t\leq\log t\leq t-1$ give $|\log t|\leq2e$.
Apply this with $t=D\mathcal R_Rv$ and
$e=C_1\sqrt b/\kappa$.
\end{proof}

The two scales now agree with the losses from
Lemma~\ref{lem:amplitude-loss}: phase displacement is bounded by
a constant times $(u+w)/\kappa$, and logarithmic phase distortion
by a constant times $\sqrt{u+w}/\kappa$. Their sums over many cores
can therefore be controlled by the decrease in the corresponding
powers of the transverse amplitude. To apply this observation along
successive returns, the transverse derivative must also preserve the
directions~\eqref{eq:core-square-root-directions} after normalization
by the new radial component. This requires the derivative estimates
for the two wall multipliers.

\subsection{Transverse contraction and invariant directions}
\label{sec:core-multipliers}

The weak transverse wall contracts by a factor approaching one as
$\kappa\to\infty$. Its derivative must therefore be controlled on
the same scale as this small loss. The variation of the strong wall
$U$ enters the weak-wall equation. Integrating the decay of this
variation supplies an additional inverse power of the radius in
the weak multiplier estimate.

\subsubsection{Positive multipliers and their derivatives}

For the angle system~\eqref{eq:core-angle-system}, define
\begin{equation}
 L_U=\frac ad,\qquad L_P=-\frac{2(1+C)}{Rd},\qquad
 a=-\frac R2+\tanh z+\frac W{\cosh z}
                         +\frac{U^2-W^2}{2R}.
 \label{eq:core-logarithmic-rates}
\end{equation}
Thus $U'=L_U\,U$ and $P'=L_P\,P$, where primes denote angle derivatives.
For an entrance $Y_0=(\kappa,u,w)$, let $z_-(Y_0)$ and $z_+(Y_0)$
be its entrance and first-exit angles. Write
$Y_*=\mathcal R(Y_0)$ and set
\begin{equation}
 \lambda_j(Y_0)=\exp\left(
      \int_{z_-(Y_0)}^{z_+(Y_0)}L_j(z,Y(z;Y_0))\dd z\right),
 \qquad j\in\{U,P\}.
 \label{eq:core-positive-multipliers}
\end{equation}
The scalar equations give
\begin{equation}
 U_*=u\lambda_U,\qquad W_*=w\lambda_P.
 \label{eq:core-multiplier-formula}
\end{equation}
The second identity uses $P=W$ at both crossings. The factors are
strictly positive, including at entrances with a zero wall.

These factors and their logarithms are locally $C^1$. To see this
directly in the original time, write the integral in
\eqref{eq:core-positive-multipliers} as
\[
 \int_0^{t_*(Y_0)} q(t;Y_0)L_j(z(t;Y_0),Y(t;Y_0))\dd t,
 \qquad q=\frac{dz}{dt}=ARd.
\]
The integrand is jointly $C^1$ on a neighborhood of the compact
crossing segment, and $t_*$ is locally $C^1$ by
Proposition~\ref{prop:large-core-radius-derivative}. Differentiation
of this moving-endpoint integral proves the claim. Only $R$, $V$ and
$d$ occur as denominators in the rates, and all three stay positive.

The proof of~\eqref{eq:core-wall-rates} bounds the coefficients
themselves, even when the corresponding wall is zero. In projective
time they are at most $-\kappa^2/10$ and $-2$.
Integrating these inequalities and using
$\tau_*\geq1/(4\kappa)$ gives
\begin{equation}
 0<\lambda_U\leq e^{-\kappa/40},\qquad
 0<\lambda_P\leq e^{-1/(2\kappa)}.
 \label{eq:core-multiplier-contraction}
\end{equation}

\begin{proposition}[Logarithmic derivatives of the wall multipliers]
\label{prop:core-log-multiplier-derivatives}
For $\kappa\geq6$ and $0\leq u,w\leq\varepsilon_0/\kappa$, put
$Q_0=|v_\kappa|+\kappa|v_u|+|v_w|$. Then
\begin{align}
 |D\log\lambda_U(Y_0)v|
   &\leq A_U\log(4\kappa)Q_0,\notag\\
 |D\log\lambda_P(Y_0)v|
   &\leq A_P\frac{\log(4\kappa)}{\kappa^2}Q_0,
 \label{eq:core-log-multiplier-derivatives}
\end{align}
where $A_U=20K+4$, $A_P=118K+8$, and $K$ is the constant in
\eqref{eq:core-variation-growth}.
\end{proposition}

\begin{proof}
At fixed angle, the two rates satisfy the following bounds on the
core region. We use them first to estimate the multiplier derivatives
and verify their coefficients at the end of the proof:
\begin{gather}
 |L_U|\leq2\kappa,\qquad |L_P|\leq4/\kappa,\notag\\
 \begin{array}{c|ccc}
       & |\partial_R| & |\partial_U| & |\partial_P|\\ \hline
 L_U   & 2 & 4\varepsilon_0/\kappa^2 & 4/\kappa\\
 L_P   & 8/\kappa^2 & 8 & 8\varepsilon_0/\kappa^2
 \end{array}
 \label{eq:core-log-rate-bounds}
\end{gather}
The entries in the array are upper bounds for the indicated derivatives.

Let $\xi$ be the variation at fixed angle corresponding to $v$, and
put $X=S_\kappa\xi$, $x=X_U$ and $Q=2KQ_0$. The preceding subsection
gives $\|X\|_\infty\leq Q$ throughout the passage. Consequently
\begin{equation}
 |D_YL_U\xi|\leq3Q,\qquad
 |D_YL_P\xi|\leq\frac{9Q}{\kappa^2}
                            +\frac8\kappa|x|.
 \label{eq:core-log-rate-variation}
\end{equation}
The strong component is kept separately in the second estimate.
By~\eqref{eq:core-strong-variation-integrals},
\[
 \frac8\kappa\int_{z_-}^{z_+}|x|\dd z
 \leq\frac{32|x(z_-)|+384uQ}{\kappa^2}
 \leq\frac{33Q}{\kappa^2}.
\]
The last step uses $|x(z_-)|\leq Q$ and $u\leq1/60000$.
Since $z_+-z_-\leq2\log(4\kappa)$, integration of
\eqref{eq:core-log-rate-variation} gives
\begin{equation}
 |I_U|\leq6\log(4\kappa)Q,\qquad
 |I_P|\leq51\frac{\log(4\kappa)}{\kappa^2}Q,
 \quad
 I_j=\int_{z_-}^{z_+}D_YL_j\xi\dd z.
 \label{eq:core-log-integral-bounds}
\end{equation}
Here $1\leq\log(4\kappa)$ absorbs the constant term in the weak
estimate.

It remains to include the moving angles. The exact derivative formula is
\begin{equation}
 D\log\lambda_j(Y_0)v
 =I_j+L_j(z_+,Y_*)\,Dz_+(Y_0)v
          -L_j(z_-,Y_0)\,Dz_-(Y_0)v.
 \label{eq:core-moving-multiplier-derivative}
\end{equation}
One can verify this formula before changing time. Let
$\zeta=\delta z$ and $\eta=\delta Y$ be variations at fixed original
time, so that $\xi=\eta-\zeta F$. The chain rule yields
\[
 \delta(qL_j)=qD_YL_j\xi+\frac{d}{dt}(L_j\zeta).
\]
Integrate this identity from $0$ to $t_*$. The derivative of the
upper time endpoint contributes $q_*L_j(z_+,Y_*)Dt_*v$;
together with $L_j(z_+,Y_*)\zeta(t_*)$ it is exactly
$L_j(z_+,Y_*)Dz_+v$. The lower boundary term is $-L_j(z_-,Y_0)Dz_-v$.
This proves~\eqref{eq:core-moving-multiplier-derivative}.

The entrance angle derivative and the exit tangency calculation give
\begin{equation}
 |Dz_-v|\leq\frac{2Q_0}{\kappa},\qquad
 |Dz_+v|\leq\frac{2Q}{\kappa}.
 \label{eq:core-moving-angle-bounds}
\end{equation}
For the second bound, the notation in~\eqref{eq:core-exit-projection}
gives $Dz_+v=-\xi_R(z_+)/(r c_*+f_*)$.
Since $r c_*=M_*-1\leq-3\kappa/4$ and $f_*\leq0$, its denominator
has absolute value at least $3\kappa/4$.
Thus the two boundary contributions have total absolute value at most
$4Q+4Q_0$ for $L_U$, and $(8Q+8Q_0)/\kappa^2$ for $L_P$.
Combine these bounds with~\eqref{eq:core-log-integral-bounds},
use $1\leq\log(4\kappa)$, and substitute $Q=2KQ_0$.
The resulting constants are $20K+4$ and $118K+8$.

\emph{Verification of the coefficient bounds.}
Put $m=\varepsilon_0/\kappa$. In terms of the current radius $R$,
the bounds underlying~\eqref{eq:core-log-rate-bounds} are
\[
 \begin{array}{c|ccc}
       & |\partial_R| & |\partial_U| & |\partial_P|\\ \hline
 L_U   & 2 & 7m/(2R) & 2/R\\
 L_P   & 5/R^2 & 6 & 7m/(2R).
 \end{array}
\]
The quotient rule gives $(L_U)_i=a_i/d-ad_i/d^2$. For the weak rate, set
$n=-2(1+C)/R$. Then $(L_P)_i=n_i/d-nd_i/d^2$, with
\[
 n_R=\frac{2(1+C)}{R^2}-\frac{2C_R}{R},\qquad
 n_U=-\frac{2C_U}{R},\qquad n_P=-\frac{2C_P}{R}.
\]
The auxiliary bounds~\eqref{eq:core-auxiliary-bounds} for
$a$, $C$, $d$ and their derivatives give
\begin{align*}
 (|a_R|,|a_U|,|a_P|)&\leq(3/4,m/R,1/R),\\
 (|ad_R|,|ad_U|,|ad_P|)&\leq(m/R,2m/R,2m/R),\\
 (|n_R|,|n_U|,|n_P|)&\leq(3/R^2,4,2m/R),\\
 (|nd_R|,|nd_U|,|nd_P|)&\leq(1/R^2,1,m/R),
\end{align*}
where vector inequalities are componentwise. Applying
\[
 \left|\frac{x}{d}-\frac{y}{d^2}\right|
       \leq\frac{11}{10}(|x|+|y|)
       \qquad(d\geq999/1000)
\]
proves the radius-dependent bounds. Converting them using
$\kappa/R\leq10/9$ and $\kappa^2/R^2\leq3/2$ proves
\eqref{eq:core-log-rate-bounds}. The rate bounds themselves follow
from $|a|\leq R$ and $0\leq C\leq1/100$.
\end{proof}

\subsubsection{An invariant cone}

For $Y_0=(\kappa,u,w)$ define the forward radial cone
\begin{equation}
 \mathcal C(Y_0)=\left\{v:\ v_\kappa\geq0,
       \ |v_u|\leq\sqrt u\,v_\kappa,
       \ |v_w|\leq\sqrt w\,v_\kappa\right\}.
 \label{eq:core-radial-cone}
\end{equation}
Every nonzero vector in this cone has $v_\kappa>0$. We may therefore
normalize it by $v_\kappa=1$, as in
\eqref{eq:core-square-root-directions}. At the exit the cone is defined
in the same way using $(R_*,U_*,W_*)$.

\begin{proposition}[Preservation with a quantitative margin]
\label{prop:large-core-cone}
There is an absolute $\varepsilon_c\in(0,\varepsilon_0]$ such that
for $\kappa\geq6$ and $0\leq u,w\leq\varepsilon_c/\kappa$,
the derivative of the core return maps $\mathcal C(Y_0)$ into
$\mathcal C(\mathcal R(Y_0))$. More precisely, if
$v\in\mathcal C(Y_0)$ and $v_\kappa=1$, write
$d=D\mathcal R(Y_0)v=(d_R,d_U,d_W)$. Then
\begin{align}
 d_R&>0,& |d_R-1|&\leq\frac1{32\kappa},\notag\\
 |d_U|&\leq\left(1-\frac1{16\kappa}\right)\sqrt{U_*}\,d_R,&
 |d_W|&\leq\left(1-\frac1{16\kappa}\right)\sqrt{W_*}\,d_R.
 \label{eq:large-core-cone-margin}
\end{align}
\end{proposition}

\begin{proof}
Write $v=(1,a,b)$, $Q_0=1+\kappa|a|+|b|$ and
$\ell_j=D\log\lambda_j(Y_0)v$. Differentiating
\eqref{eq:core-multiplier-formula} gives
\begin{equation}
 d_U=\lambda_U(a+u\ell_U),\qquad
 d_W=\lambda_P(b+w\ell_P).
 \label{eq:core-transverse-product-derivative}
\end{equation}
If $0\leq u,w\leq\varepsilon/\kappa$ and $\varepsilon\leq1$,
the bounds on $a,b$ imply
\begin{equation}
 \sqrt u\,Q_0\leq3\sqrt\varepsilon,\qquad
 \sqrt w\,Q_0\leq3\sqrt\varepsilon,\qquad
 \sqrt u+(u+w)Q_0\leq7\sqrt\varepsilon.
 \label{eq:core-cone-size}
\end{equation}
For example,
$\sqrt u\,Q_0\leq\sqrt u+\kappa u+\sqrt{uw}$,
where each term is at most $\sqrt\varepsilon$.
For the weak component use
$\kappa\sqrt{uw}\leq\varepsilon$ and $w\leq\varepsilon$.
Multiplying these first two estimates by $\sqrt u$ and $\sqrt w$
proves the last one, since $\varepsilon\leq\sqrt\varepsilon$.

Choose $\varepsilon_c>0$, at most $\varepsilon_0$, so small that
\begin{equation*}
 7C_*\sqrt{\varepsilon_c}\leq\frac1{32},\qquad
 38400A_U\sqrt{\varepsilon_c}\leq\frac1{32},\qquad
 3A_P\sqrt{\varepsilon_c}\leq\frac1{32}.
\end{equation*}
All constants here are independent of $\kappa$.
Set $e=1/(32\kappa)$ and $L=\log(4\kappa)$.
Proposition~\ref{prop:large-core-radius-derivative} and
\eqref{eq:core-cone-size} imply $|d_R-1|\leq e$, so
$d_R\geq1-e>0$.

The square roots of both multipliers are bounded by $1-4e$.
Indeed,
\begin{equation*}
 \sqrt{\lambda_U}\leq e^{-\kappa/80}
       \leq e^{-1/(4\kappa)},\qquad
 \sqrt{\lambda_P}\leq e^{-1/(4\kappa)}\leq1-4e.
\end{equation*}
The last inequality follows from
$e^{-x}\leq(1+x)^{-1}\leq1-x/2$ for $0\leq x\leq1$.
The strong multiplier also satisfies
\begin{equation}
 \kappa^2e^{-\kappa/80}\leq12800,
 \qquad e^{-\kappa/80}L\leq\frac{12800}{\kappa}.
 \label{eq:core-strong-exponential-bound}
\end{equation}
The first estimate follows from $e^x\geq x^2/2$ with $x=\kappa/80$;
the second uses $L\leq\kappa$.

Proposition~\ref{prop:core-log-multiplier-derivatives} and
\eqref{eq:core-cone-size} now give
\begin{align*}
 \sqrt{\lambda_U}\sqrt u\,|\ell_U|
  &\leq3A_U\sqrt{\varepsilon_c}\,e^{-\kappa/80}L
    \leq\frac{38400A_U\sqrt{\varepsilon_c}}\kappa\leq e,\\
 \sqrt{\lambda_P}\sqrt w\,|\ell_P|
  &\leq\frac{3A_PL\sqrt{\varepsilon_c}}{\kappa^2}
    \leq\frac{3A_P\sqrt{\varepsilon_c}}\kappa\leq e.
\end{align*}
For either wall, the product derivative in
\eqref{eq:core-transverse-product-derivative} has the bound
\begin{equation}
 |\lambda(a_0+j\ell)|
 \leq\sqrt{j\lambda}
       \left(\sqrt\lambda+\sqrt\lambda\sqrt j\,|\ell|\right)
 \quad\text{if } |a_0|\leq\sqrt j, j\geq0.
 \label{eq:core-wall-cone-inequality}
\end{equation}
This follows by the triangle inequality and
$j=(\sqrt j)^2$; it includes $j=0$.
The parenthesis is at most $1-3e$. Finally,
\[
 1-3e\leq(1-2e)(1-e)\leq(1-2e)d_R.
\]
Use $1-2e=1-1/(16\kappa)$ and
\eqref{eq:core-multiplier-formula} to obtain
\eqref{eq:large-core-cone-margin}. Homogeneity gives the assertion
for every vector of the cone.
\end{proof}

The margin in~\eqref{eq:large-core-cone-margin} tends to zero with
$1/\kappa$, just as the weak-wall loss does. It is nevertheless
uniform relative to that loss: the same entrance threshold works for
arbitrarily large radii.

For a family almost tangent to the radial direction, the following
refinement retains its actual slope and measures the slope generated
from an initially radial family.

\begin{corollary}
\label{cor:large-core-narrow-cone}
Under the entrance assumptions of Proposition~\ref{prop:large-core-cone},
let $0\leq\theta\leq1$ and
\[
 v=(1,a,b),\qquad |a|\leq\theta\sqrt u,
                       \qquad |b|\leq\theta\sqrt w.
\]
Put
\[
 S=\frac{\sqrt{u+w}\log(4\kappa)}{\kappa^2},\qquad
 C_2=2(1+12800A_U+2A_P),\qquad d=D\mathcal R(Y_0)v.
\]
Then $d_R\geq3/4$, the radial estimate
\eqref{eq:core-phase-direction-error} holds, and
\begin{equation}
 |d_U|\leq C_2(\theta+S)\sqrt{U_*}\,d_R,\qquad
 |d_W|\leq C_2(\theta+S)\sqrt{W_*}\,d_R.
 \label{eq:large-core-narrow-cone}
\end{equation}
\end{corollary}

\begin{proof}
The direction belongs to the cone, so the radial conclusions follow
from Proposition~\ref{prop:large-core-cone} and
Corollary~\ref{cor:large-core-phase-direction}.
Write $\varepsilon=\varepsilon_c$, $L=\log(4\kappa)$,
$E=e^{-\kappa/80}$ and $Q_0=1+\kappa|a|+|b|$.
Keeping $\theta$ in the calculation of~\eqref{eq:core-cone-size}
gives
\begin{equation*}
 \sqrt u\,Q_0\leq\sqrt u+2\varepsilon\theta,\qquad
 \sqrt w\,Q_0\leq\sqrt w+2\varepsilon\theta.
\end{equation*}
The logarithmic derivative estimates therefore imply
\[
 \sqrt u\,|\ell_U|\leq A_UL(\sqrt u+2\varepsilon\theta),
 \qquad
 \sqrt w\,|\ell_P|\leq\frac{A_PL}{\kappa^2}
                                    (\sqrt w+2\varepsilon\theta).
\]
By~\eqref{eq:core-strong-exponential-bound},
\begin{align*}
 EL\sqrt u&\leq12800S,&
 2\varepsilon EL&\leq12800,\\
 L\sqrt w/\kappa^2&\leq S,&
 2\varepsilon L/\kappa^2&\leq2.
\end{align*}
For the second estimate in the first row, use
$2\varepsilon L\leq2\kappa\leq\kappa^2$.
Together with $\sqrt{\lambda_U}\leq E\leq1$ and
$\sqrt{\lambda_P}\leq1$, these bounds yield
\begin{align*}
 \sqrt{\lambda_U}\theta+
       \sqrt{\lambda_U}\sqrt u\,|\ell_U|
   &\leq(1+12800A_U)\theta+12800A_US,\\
 \sqrt{\lambda_P}\theta+
       \sqrt{\lambda_P}\sqrt w\,|\ell_P|
   &\leq(1+2A_P)\theta+A_PS.
\end{align*}
Both right-hand sides are at most
$(1+12800A_U+2A_P)(\theta+S)$.
The product estimate~\eqref{eq:core-wall-cone-inequality}, with its
first $\sqrt\lambda$ term replaced by $\theta\sqrt\lambda$, then
bounds $|d_U|$ and $|d_W|$ by this factor times $\sqrt{U_*}$ and
$\sqrt{W_*}$, respectively. Since $2d_R\geq1$, this is
\eqref{eq:large-core-narrow-cone}.
\end{proof}

For positive walls, division by $\sqrt{U_*}d_R$ and
$\sqrt{W_*}d_R$ expresses~\eqref{eq:large-core-narrow-cone}
as a bound on the normalized slopes of the image family. In
particular a radial tangent, for which $\theta=0$, acquires a slope
of order $\sqrt{u+w}\log(4\kappa)/\kappa^2$.

\subsection{Uniform core returns}
\label{sec:core-uniform}

The large-radius estimates control cores arbitrarily close to a Taub
point. The remaining radii form a compact interval, where the exact
single-wall orbits provide a family of transverse crossings. Their
wall multipliers are strictly less than one. We first preserve these
properties in a common neighborhood, and then combine the two ranges
in one return estimate.

\subsubsection{The single-wall family and its neighborhood}

For $\kappa>1$, put $h=\operatorname{arcosh}(\kappa)/\kappa$.
With projective time centered at the maximum of $V$, the single-wall
orbit from Section~\ref{sec:core-passage} is
\begin{equation}
 (M,U,V,W)(\tau)
   =\left(1-\kappa\tanh(\kappa\tau),\,0,\,
                    \frac{\kappa}{\cosh(\kappa\tau)},\,0\right).
 \label{eq:reference-core-pulse}
\end{equation}
Its two crossings of $V=1$ are at $\tau=-h$ and $\tau=h$,
and $V>1$ between them. The projective derivatives of $V$ there
are $\sqrt{\kappa^2-1}$ and $-\sqrt{\kappa^2-1}$.
Along this orbit,
\[
 D=\kappa^2+4-2\kappa\tanh(\kappa\tau)>0,
 \qquad \frac{dt}{d\tau}=\frac D6.
\]
Thus these are also transverse crossings for the original flow.
The original time elapsed between them is
\begin{equation}
 T_0(\kappa)
       =\frac{(\kappa^2+4)\operatorname{arcosh}\kappa}{3\kappa}.
 \label{eq:reference-core-time}
\end{equation}
Indeed, a primitive of $D/6$ is
$(\kappa^2+4)\tau/6-\log\cosh(\kappa\tau)/3$, and the logarithmic
terms cancel at $\pm h$.

For an entrance $Y=(\kappa,u,w)$, use the same embedding
\[
 (M,U,V,W)=(1+\sqrt{\kappa^2-1},u,1,w)
\]
as before. Denote its first positive return time to $V=1$ by
$T(Y)$, and its returned radius and walls by
$\mathcal R(Y)=(R_*,U_*,W_*)$. Equivalently, $T(Y)$ is the infimum
of the positive times in the maximal flow domain at which $V=1$;
in all domains considered below this infimum is attained.

\begin{lemma}[A common neighborhood of the bounded cores]
\label{lem:compact-core-regularity}
There are $\delta>0$ and $B>0$ such that, for
\begin{equation}
 2\leq\kappa\leq6,\qquad |u|,|w|\leq\delta,
 \label{eq:compact-core-box}
\end{equation}
the first return exists, the projective chart remains regular on
$[0,T(Y)]$, and
\[
 V(t)>1\quad(0<t<T(Y)),\qquad \frac{dV}{dt}(T(Y))<0.
\]
Both $T$ and $\mathcal R$ are $C^2$ on a neighborhood of this box,
and their first and second derivatives are bounded there by $B$
after possibly decreasing $\delta$. All operator norms in this
section use the maximum norm on $\R^3$.
\end{lemma}

\begin{proof}
Fix first $\kappa>1$ and $Z=(\kappa,0,0)$. The explicit orbit
\eqref{eq:reference-core-pulse} lies in the projective chart throughout
its finite crossing segment. Smooth dependence of the original flow
and the implicit function theorem at its downward crossing give a
local $C^2$ exit time near $Z$.

This exit is the first return. At the entrance, transversality makes
$t=0$ the only nearby crossing for all nearby initial points of the
section. At the exit, transversality makes the constructed event the
only nearby crossing. On a closed interval between these two event
neighborhoods, the reference orbit has $V>1$, with a positive minimum
gap from the section. Continuity preserves this gap for nearby
entrances. These three intervals exclude an earlier return. The sign
of $V-1$ is positive throughout the intervening open interval by
continuity, and the exit derivative remains negative. Compactness of
the reference segment also preserves the flow domain and $A>0$ up to
the moving exit.

Consequently $T$ agrees locally with the implicit exit time, and
$\mathcal R$ is $C^2$ by composition with the flow and the radius
coordinates. These local functions agree wherever their neighborhoods
overlap, since each is the first positive return. The segment
\[
 \{(\kappa,0,0):2\leq\kappa\leq6\}
\]
is compact. A closed neighborhood of sufficiently small positive
width lies in the union of the regular neighborhoods just constructed.
The first and second derivatives of $T$ and $\mathcal R$ are continuous
there and hence bounded. Choose a smaller box
\eqref{eq:compact-core-box} inside this neighborhood. This proves
both the uniform bounds and the asserted regularity around the box.
\end{proof}

The transverse derivatives on the reference segment can be computed
without solving the full variational equation. The equations for the
two transverse components of a variation are
\[
 \dot\xi_U=
   \left(-\frac{\kappa^2}{2}+\kappa\tanh(\kappa\tau)\right)\xi_U,
 \qquad
 \dot\xi_W=(-2+\kappa\tanh(\kappa\tau))\xi_W.
\]
For a coefficient $-r+\kappa\tanh(\kappa\tau)$, a positive
fundamental solution is $e^{-r\tau}\cosh(\kappa\tau)$. Its ratio
between $h$ and $-h$ is $e^{-2rh}$. A change of time in a variation
adds a multiple of the vector field; on the single-wall orbit that
field has zero $U$ and $W$ components. The exit-time correction has
the same property. Therefore the actual return derivative satisfies
\begin{align}
 D\mathcal R_U(Z)v&=m_U(\kappa)v_u,
 &m_U(\kappa)&=e^{-\kappa\operatorname{arcosh}\kappa},\notag\\
 D\mathcal R_W(Z)v&=m_W(\kappa)v_w,
 &m_W(\kappa)&=e^{-4\operatorname{arcosh}(\kappa)/\kappa}.
 \label{eq:compact-reference-multipliers}
\end{align}
Both multipliers belong to $(0,1)$. Moreover,
\begin{equation}
 \mathcal R(\kappa,0,0)=(\kappa,0,0),\qquad
 D\mathcal R(\kappa,0,0)e_R=e_R,
 \quad e_R=(1,0,0).
 \label{eq:compact-reference-radial}
\end{equation}
The second identity follows by differentiating the first along the
reference segment.

The invariant hyperplanes $u=0$ and $w=0$ give
$\mathcal R_U(\kappa,0,w)=0$ and
$\mathcal R_W(\kappa,u,0)=0$. On the box of
Lemma~\ref{lem:compact-core-regularity}, define
\begin{equation}
 \begin{split}
 \mu_U(\kappa,u,w)&=\int_0^1
                 \partial_u\mathcal R_U(\kappa,su,w)\dd s,\\
 \mu_W(\kappa,u,w)&=\int_0^1
                 \partial_w\mathcal R_W(\kappa,u,sw)\dd s.
 \end{split}
 \label{eq:compact-wall-factors}
\end{equation}
The coordinate segments in these integrals remain in the box.
The fundamental theorem of calculus and differentiation under the
integral give $C^1$ factors satisfying
\begin{equation}
 U_*=u\mu_U(Y),\qquad W_*=w\mu_W(Y).
 \label{eq:compact-wall-factorization}
\end{equation}
This representation includes zero and signed wall coordinates.
The identities hold locally around each point of the box, since its
coordinate segments remain in a neighborhood of regular returns.
At $Z=(\kappa,0,0)$ the factors equal the multipliers
in~\eqref{eq:compact-reference-multipliers}.

Let $q_0$ be the maximum of $m_U$ and $m_W$ over $[2,6]$.
It satisfies $0<q_0<1$. Taking $q=(1+q_0)/2$ and reducing the box,
compactness and continuity give constants $L>0$ such that
\begin{equation}
 0<\mu_U,\mu_W\leq q<1,\qquad
 \|D\log\mu_U\|,\|D\log\mu_W\|\leq L.
 \label{eq:compact-factor-bounds}
\end{equation}
For the derivative bounds, first choose a closed neighborhood on
which the factors remain positive and $C^1$, and then bound the
continuous derivatives of their logarithms there. Thus the same
neighborhood supports both the factorization and the bounds.

We also need the phase errors to vanish with the walls. Set
$Z=(\kappa,0,0)$. Apply the mean-value bound on the convex box to
$\mathcal R$ and $D\mathcal R$, using the first and second derivative
bounds of Lemma~\ref{lem:compact-core-regularity}. After enlarging $B$,
\begin{equation}
 \begin{split}
 \|\mathcal R(Y)-Z\|&\leq B(|u|+|w|),\\
 \|D\mathcal R(Y)-D\mathcal R(Z)\|&\leq B(|u|+|w|),
 \qquad \|D\mathcal R(Y)\|\leq B.
 \end{split}
 \label{eq:compact-linear-errors}
\end{equation}
Now suppose $u,w\geq0$, $u+w\leq1$, and
$v=(1,a,b)$ belongs to the cone~\eqref{eq:core-radial-cone}.
Since $\|v-e_R\|\leq\sqrt{u+w}$, the radial identity
\eqref{eq:compact-reference-radial} implies
\begin{align*}
 |D\mathcal R_R(Y)v-1|
 &\leq |D\mathcal R_R(Y)e_R-1|
                    +|D\mathcal R_R(Y)(v-e_R)|\\
 &\leq B(u+w)+B\sqrt{u+w}
 \leq2B\sqrt{u+w}.
\end{align*}
Using $\kappa\leq6$ in this inequality and
\eqref{eq:compact-linear-errors}, we obtain
\begin{equation}
 |R_*-\kappa|\leq C_b\frac{u+w}{\kappa},\qquad
 |D\mathcal R_R(Y)v-1|\leq C_b\frac{\sqrt{u+w}}{\kappa},
 \quad C_b=12B.
 \label{eq:compact-phase-errors}
\end{equation}

\begin{lemma}[Strict cone preservation for bounded radii]
\label{lem:compact-core-cone}
There are $\delta_c>0$ and $\sigma\in(0,1)$ such that, if
$2\leq\kappa\leq6$, $0\leq u,w\leq\delta_c$, and
$v=(1,a,b)\in\mathcal C(Y)$, then $d=D\mathcal R(Y)v$ satisfies
\begin{equation}
 d_R>0,\qquad
 |d_U|\leq\sigma\sqrt{U_*}\,d_R,\qquad
 |d_W|\leq\sigma\sqrt{W_*}\,d_R.
 \label{eq:compact-cone-margin}
\end{equation}
\end{lemma}

\begin{proof}
Put $s=\sqrt q$ and $e=(1-s)/4$, so $0<e<1/4$.
By continuity of $D\mathcal R$, its radial column satisfies
$|D\mathcal R_R(Y)e_R-1|\leq e$ throughout a sufficiently small
common box. Keep the bounds $B$ and $L$ above, and choose
$\delta_c\leq1$ small enough that
\[
 (1+B+L)\sqrt{\delta_c}\leq e.
\]
Then $\|v\|\leq1$, $\|v-e_R\|\leq\sqrt{\delta_c}$, and
\[
 |d_R-1|\leq2e,\qquad d_R\geq1-2e>0.
\]
For either wall write $j$ for its amplitude, $a_0$ for the
corresponding component of $v$, and $\mu$ for its factor. Put
$\ell=D\log\mu(Y)v$. The factorization gives the returned component
as $\mu(a_0+j\ell)$, with $|a_0|\leq\sqrt j$. Moreover,
\[
 |\ell|\leq L,\qquad \sqrt j\,|\ell|\leq e,
 \qquad \sqrt\mu\leq s<1.
\]
The product estimate~\eqref{eq:core-wall-cone-inequality} bounds this
component by $\sqrt{j\mu}(s+e)$. Finally,
\[
 s+e=1-3e\leq(1-e)(1-2e)\leq(1-e)d_R.
\]
Taking $\sigma=1-e$ proves the lemma, including at a zero wall.
\end{proof}

\subsubsection{One estimate for all radii}

The compact and large-radius constructions identify the same return.
Indeed, both give the first positive crossing of $V=1$ along the
original flow. Their local exit functions therefore agree on a
neighborhood of every entrance where both apply. Their derivatives
agree there as well, including at the common endpoint $\kappa=6$.

\begin{proposition}[Uniform core estimates]
\label{prop:uniform-core-estimates}
There are constants $\varepsilon\in(0,10^{-4}]$, $C_0>0$ and
$c_0\in(0,1/2]$ such that, for
\begin{equation}
 \kappa\geq2,\qquad 0\leq u,w\leq\frac\varepsilon\kappa,
 \label{eq:uniform-core-domain}
\end{equation}
the actual first return $T$ and $\mathcal R$ are locally $C^1$.
The flow and the projective chart remain regular throughout the
crossing, with $V>1$ in its interior and $dV/dt<0$ at its exit.
Writing $b=u+w$, one has
\begin{equation}
 |R_*-\kappa|\leq C_0\frac b\kappa,\qquad
 0\leq U_*\leq e^{-c_0/\kappa}u,\qquad
 0\leq W_*\leq e^{-c_0/\kappa}w.
 \label{eq:uniform-core-value}
\end{equation}
An output wall is positive exactly when its input wall is positive.
For every $v\in\mathcal C(Y)$ with $v_\kappa=1$, put
$d=D\mathcal R(Y)v$. Then
\begin{gather}
 \frac34\leq d_R\leq\frac54,\qquad
 |d_R-1|\leq C_0\frac{\sqrt b}{\kappa},\qquad
 |\log d_R|\leq C_0\frac{\sqrt b}{\kappa},
 \label{eq:uniform-core-phase}\\
 |d_U|\leq\sqrt{U_*}\,d_R,\qquad
 |d_W|\leq\sqrt{W_*}\,d_R.
 \label{eq:uniform-core-cone}
\end{gather}
\end{proposition}

\begin{proof}
Take $\varepsilon$ smaller than every wall threshold used in the
compact construction and in Proposition~\ref{prop:large-core-cone}.
For $2\leq\kappa\leq6$, the bounds
$u,w\leq\varepsilon/\kappa$ then place the entrance in each compact
box. For $\kappa\geq6$, the large-radius results apply directly.
The preceding uniqueness argument supplies one locally $C^1$ map
and one locally $C^1$ return time on the resulting domain.

For the wall contraction, let
\[
 c_0=\min\{1/2,-2\log q\}>0.
\]
Since $\log q<0$ and $\kappa\geq2$,
$\kappa\log q\leq2\log q\leq-c_0$, whence
$q\leq e^{-c_0/\kappa}$. This proves the compact part of the wall
estimate by~\eqref{eq:compact-wall-factorization}.
In the large-radius range the weak multiplier is at most
$e^{-1/(2\kappa)}$, while
$e^{-\kappa/40}\leq e^{-1/(2\kappa)}$ for $\kappa\geq6$.
Thus~\eqref{eq:core-multiplier-contraction} gives the same bound.
The positive factors in both constructions also give the assertion
about positivity.

In the large-radius value estimate, $w^2\leq w$ reduces
Proposition~\ref{prop:large-core-passage} to
$|R_*-\kappa|\leq16b/\kappa$. Combine this with
\eqref{eq:compact-phase-errors} and
Corollary~\ref{cor:large-core-phase-direction}. There is one $C>0$
such that both the value error and the ordinary radial derivative
error have the bounds $Cb/\kappa$ and $C\sqrt b/\kappa$,
respectively, in the full range. The two cone results give
\eqref{eq:uniform-core-cone} on this same domain.

Finally decrease $\varepsilon$ so that
$\varepsilon\leq(4C)^{-2}$. Since $b\leq2\varepsilon/\kappa
\leq\varepsilon$, the radial derivative error is at most $1/4$.
Hence $3/4\leq d_R\leq5/4$, and the logarithmic inequality used in
Corollary~\ref{cor:large-core-phase-direction} gives
$|\log d_R|\leq2|d_R-1|$. Taking $C_0=2C$ proves all the estimates.
\end{proof}

Both the phase error and its logarithmic derivative can now be compared
with the wall loss. For any finite chain whose connecting passages
do not increase the wall sum, Lemma~\ref{lem:amplitude-loss} applies
with $c=c_0$, and with $p=1$ or $p=1/2$ for the two errors.
To use this comparison for a complete era, we next determine how the
exact connecting passages change the radius, the two walls and the
transverse directions.

\section{Reflections at large radius}
\label{sec:large-reflections}

After a nonterminal core the two active axes exchange roles.
At large radius the resulting connection may take a long time.
The estimates below retain the small wall factors throughout that
interval, so that both the phase error and its derivatives remain
controlled by transverse amplitude.

\subsection{Passage to the growing wall}
\label{sec:connection-passage}

We use the growing wall as a clock throughout the connection. A phase
function relating the radii of the adjacent cores on their single-wall
boundaries then makes the accumulated error proportional to the small
wall amplitudes, uniformly in the waiting time.

\subsubsection{The growing wall as a clock}

Keep the frame of the preceding core during the connection and set
$m=-M$. Consider the initial state
\begin{equation}
 (M,U,V,W)(0)=(-\mu,u,1,w),\qquad
 \mu\geq4,\quad 0\leq u\leq\frac{\varepsilon_0}{\mu},
 \quad 0<w\leq\varepsilon_0,
 \label{eq:connection-entry}
\end{equation}
where $\varepsilon_0=10^{-4}$ as before. The next entrance occurs
when $W$ first reaches one. After the reflection
$(M,U,V,W)\mapsto(-M,U,W,V)$, this becomes an upward crossing of
the new active wall. Equivariance under this fixed reflection makes
the result identical to changing the frame at the preceding core exit.

Write
\begin{equation}
 C=U(V+W-U),\qquad q=m-1-C,\qquad
 a=\frac{1-m^2-(V-W)^2+U^2}{2}.
 \label{eq:connection-rates}
\end{equation}
On an interval where $W>0$ and $q>0$, the variable
$\ell=\log(W/w)$ has derivatives
\begin{equation}
 \frac{d\ell}{d\tau}=q,\qquad
 \frac{d\ell}{dt}=Aq.
 \label{eq:connection-clock}
\end{equation}
The projective equations become
\begin{equation}
 \begin{aligned}
 m'&=\frac{V^2-W^2-U(V-W)-mC}{q},&
 U'&=\frac aq U,\\
 V'&=\frac{-m-1-C}{q}V,& W'&=W,
 \end{aligned}
 \label{eq:connection-clock-system}
\end{equation}
where primes now mean $d/d\ell$. In particular $W=we^\ell$, so the
target $W=1$ is reached at the prescribed clock value
$L=\log(1/w)$ whenever the passage exists.

We control every initial segment in the closed region
\begin{equation}
 |m-\mu|\leq\frac12,\qquad
 0\leq U\leq\varepsilon_0,\qquad 0\leq V,W\leq1.
 \label{eq:connection-region}
\end{equation}
The elementary bounds needed below are
\begin{gather}
 -U^2\leq C\leq2U,\qquad
 \frac\mu2\leq q\leq\mu,\qquad
 a\leq-\frac{\mu^2}{4},\qquad a+m+1+C<0,
 \label{eq:connection-elementary-rates}\\
 0<3+m^2-4U\leq D\leq2\mu^2,
 \qquad A\geq\frac3{\mu^2},\qquad Aq\geq\frac1\mu.
 \label{eq:connection-chart-bounds}
\end{gather}
For the first line, use $\mu-1/2\leq m\leq\mu+1/2$ and
$U\leq10^{-4}$. In particular $m\geq7\mu/8$ gives the stated
bound on $a$, and $m\geq7/2$ gives the negative ratio rate.
For the second line, expand $D$ in~\eqref{eq:projective-inverse}:
the term $(V-W)^2$ is nonnegative, while
$-2U(V+W)\geq-4U$. The upper bound follows from
$m^2\leq(\mu+1/2)^2$ and $|V-W|\leq1$.
The two clock bounds then follow from $A=6/D$ and $q\geq\mu/2$.

\begin{lemma}[Decay and finite integrals before arrival]
\label{lem:connection-prefix}
Suppose an initial segment from~\eqref{eq:connection-entry} remains
in~\eqref{eq:connection-region}, with $V,W>0$. At every clock value
$s\geq0$ in this segment,
\begin{align}
 U&\leq V,& C&\geq0,\notag\\
 U(s)&\leq u e^{-\mu s/2},&
 V(s)&\leq e^{-(1+2/\mu)s},\notag\\
 V(s)W(s)&\leq w e^{-2s/\mu},& W(s)&=we^s.
 \label{eq:connection-prefix-decay}
\end{align}
Moreover,
\begin{align}
 \int_0^s\frac{V^2}{q}\dd\ell&\leq\frac1{2\mu},&
 \int_0^s\frac{W^2}{q}\dd\ell&\leq\frac1\mu,\notag\\
 \int_0^s\frac Uq\dd\ell&\leq\frac{4u}{\mu^2},&
 \int_0^s\frac{(VW)^2}{q}\dd\ell&\leq\frac{w^2}{4},
 \label{eq:connection-integral-bounds}
\end{align}
and the phase band improves to
\begin{equation}
 |m(s)-\mu|\leq\frac{3/2+12u}{\mu}<\frac12.
 \label{eq:connection-band-improvement}
\end{equation}
\end{lemma}

\begin{proof}
The ratio equation is
\[
 \left(\frac UV\right)'
       =\frac{a+m+1+C}{q}\frac UV.
\]
Its coefficient is negative by~\eqref{eq:connection-elementary-rates}.
Since $U(0)/V(0)=u\leq1$, it follows that $U\leq V$, and hence
$C\geq0$.
With this ordering the rates satisfy
\begin{equation*}
 \frac aq\leq-\frac\mu2,\qquad
 \frac{-m-1-C}{q}=-1-\frac{2(1+C)}q
                      \leq-1-\frac2\mu.
\end{equation*}
To check the first inequality, multiply by $2q>0$. The required
numerator is
\[
 1-m^2-(V-W)^2+U^2+\mu(m-1-C)
 \leq1-\mu+U^2+\frac m2<0.
\]
Here $\mu-m\leq1/2$, $C\geq0$, and $m\leq\mu+1/2$ were used.
The scalar differential inequalities give the two wall bounds in
\eqref{eq:connection-prefix-decay}. The product equation is
\[
 (VW)'=-\frac{2(1+C)}q VW\leq-\frac2\mu VW,
\]
which gives the product bound as well.

For the integrals, retain the exact clock denominator in the
dissipation inequalities:
\begin{align*}
 (V^2)'&\leq-\frac{2\mu V^2}{q},&
 (1-W^2)'&\leq-\frac{\mu W^2}{q},\\
 U'&\leq-\frac{\mu^2U}{4q},&
 ((VW)^2)'&\leq-\frac{4(VW)^2}{q}.
\end{align*}
The first uses $-m-1-C\leq-\mu$, the second uses $2q\geq\mu$,
and the last uses $C\geq0$. Integrate each inequality and discard
its nonnegative terminal value. The initial values are $1$,
$1-w^2\leq1$, $u$ and $w^2$, respectively. This proves
\eqref{eq:connection-integral-bounds}.

Finally, the numerator of $m'$ has absolute value at most
$V^2+W^2+3\mu U$. Indeed, $|V-W|\leq1$, $0\leq C\leq2U$, and
$1+2m\leq3\mu$. Integrating and using the first three bounds in
\eqref{eq:connection-integral-bounds} gives
\eqref{eq:connection-band-improvement}. Its strict inequality follows
from $\mu\geq4$ and $u\leq10^{-4}$.
\end{proof}

The integrals in~\eqref{eq:connection-integral-bounds} are projective
time integrals, written using $d\tau=d\ell/q$. Their bounds have no
factor $L$. This is essential when $w$ is much smaller than the other
initial quantities.

\begin{proposition}[First arrival at the growing wall]
\label{prop:long-connection-arrival}
For every input~\eqref{eq:connection-entry}, the original flow has a
first positive time $T_c$ at which $W=1$. Up to that time it remains
in~\eqref{eq:connection-region}, with $A\geq3/\mu^2$.
The wall $V$ is strictly decreasing and $W$ strictly increasing;
there is exactly one time in $(0,T_c)$ at which $V=W$.
The exit is transverse, with $dW/dt>0$.

Put $L=\log(1/w)$, and let $\tau_c$ be the elapsed projective time.
Then
\begin{equation}
 \frac L\mu\leq\tau_c\leq\frac{2L}\mu,
 \qquad 0<T_c\leq\mu L.
 \label{eq:connection-duration}
\end{equation}
After reflection, the two transverse walls are
$u_+=U(T_c)$ and $w_+=V(T_c)$, and they satisfy
\begin{equation}
 0\leq u_+\leq u e^{-\mu L/2},\qquad
 0<w_+\leq w e^{-2L/\mu}.
 \label{eq:connection-output-decay}
\end{equation}
Here $u_+>0$ if and only if $u>0$. The time $T_c$ and the returned
state are locally $C^2$ functions of $(\mu,u,w)$, also at $u=0$.
\end{proposition}

\begin{proof}
The denominator is positive at the entrance by
\eqref{eq:connection-chart-bounds}. Lift the initial state to the
normalized constraint surface and use its forward flow.
At any unfinished segment in the proposed region, positivity of $V,W$
persists by their multiplicative equations. The strong wall cannot
cross its upper boundary because $a<0$ there; its zero boundary is
invariant. The old active wall points strictly into $V<1$, since
$-m-1-C<0$ throughout the region. Initially $W<1$, so continuity
gives a first short segment with the required bounds.

For continuation in the original coordinates, include the closed
condition $A\geq3/(2\mu^2)$. Within the region it improves to
$A\geq3/\mu^2$ by~\eqref{eq:connection-chart-bounds}. The phase
condition improves strictly by Lemma~\ref{lem:connection-prefix}.
Thus, as long as $W<1$, none of these boundaries can terminate the
passage. The original constrained flow exists at every finite forward
time by Lemma~\ref{lem:forward}; the positive lower bound on $A$
keeps the projective coordinates defined. Applying the same local
continuation argument at a finite endpoint extends the segment unless
$W=1$ there.

There must be such a finite endpoint. Otherwise
\eqref{eq:connection-chart-bounds} and
\eqref{eq:connection-clock} give
\[
 \frac t\mu\leq\log\frac{W(t)}w\leq L
\]
for arbitrarily large $t$, a contradiction. This also proves
$T_c\leq\mu L$. Since $q$ lies between $\mu/2$ and $\mu$,
integrating $d\tau=d\ell/q$ from $0$ to $L$ proves the other
duration bounds.

The rates of $V$ and $W$ have strict opposite signs. Hence the hit is
the first one, and $V-W$ decreases from $1-w>0$ to $V(T_c)-1<0$,
giving one and only one equality $V=W$. At the hit,
$dW/dt=Aq>0$. Substitution of $s=L$ in
\eqref{eq:connection-prefix-decay} gives
\eqref{eq:connection-output-decay}; the sign statements follow from
wall sign preservation.

To obtain local regularity, apply the implicit function theorem to
the actual equation $W(t;\mu,u,w)=1$ at its transverse hit.
The flow and the event are $C^2$ on a neighborhood of the whole
finite segment. The derivative $dW/dt$ is positive on this segment
and remains positive on a neighborhood of it, while the initial
value remains below one. The nearby implicit hit is therefore still
the first hit, with the intervening flow in the same chart. Composition
with the flow gives the $C^2$ returned state. This argument also
provides a local extension through $u=0$.
\end{proof}

\subsubsection{Phase change across the connection}

The band estimate~\eqref{eq:connection-band-improvement} bounds $m$
throughout the passage, but it does not yet give an error that vanishes
with both incoming walls. The appropriate quantity combines the
radii of the two adjacent cores. Set
\begin{equation}
 H(a,b)=\sqrt{a^2+b^2},\qquad
 J(m,V,W)=H(m+1,V)+H(m-1,W)-m.
 \label{eq:connection-matching-phase}
\end{equation}
For $m>1$,
\begin{equation}
 J(m,V,0)=H(m+1,V)-1,\qquad
 J(m,0,W)=H(m-1,W)+1.
 \label{eq:connection-phase-boundaries}
\end{equation}
The first expression is the preceding core radius minus one; the
second is the reflected core radius plus one. Thus a small change of
$J$ gives a decrement close to two between the physical core radii.

Write $\rho_+=H(m+1,V)$, $\rho_-=H(m-1,W)$, and define
\begin{align}
 S&=\frac{m+1}{\rho_+}+\frac{m-1}{\rho_-}-1,\notag\\
 B&=mS+\frac{V^2}{\rho_+}+\frac{W^2}{\rho_-},\qquad
 K_\pm=\frac1{\rho_\pm(\rho_\pm+m\pm1)}.
 \label{eq:connection-phase-coefficients}
\end{align}
Direct differentiation in projective time gives the exact identity
\begin{equation}
 \dot J=(VW)^2(K_+-K_-)-US(V-W)-CB.
 \label{eq:connection-phase-cancellation}
\end{equation}
To verify its cancellation, use
\[
 H(a,b)-a=\frac{b^2}{H(a,b)+a},\qquad
 1-\frac a{H(a,b)}=\frac{b^2}{H(a,b)(H(a,b)+a)}
 \quad(a>0).
\]
Before this substitution, the terms in $\dot J$ independent of $U$
are
\[
 V^2\left(\frac{m-1}{\rho_-}-1\right)
       +W^2\left(1-\frac{m+1}{\rho_+}\right).
\]
The two identities turn their sum into $(VW)^2(K_+-K_-)$.
The remaining terms are precisely $-US(V-W)-CB$.

In~\eqref{eq:connection-region}, these coefficients satisfy
\begin{equation}
 \frac34\leq S\leq1,\qquad 0\leq B\leq2\mu,
 \qquad 0\leq K_\pm\leq\frac2{\mu^2},
 \quad |K_+-K_-|\leq\frac4{\mu^2}.
 \label{eq:connection-phase-coefficient-bounds}
\end{equation}
Indeed, if $a\geq2$ and $0\leq b\leq1$, then
$7/8\leq a/H(a,b)\leq1$, which gives the bounds on $S$.
Also $V^2/\rho_+\leq1$ and $W^2/\rho_-\leq1$, so
$B\leq m+2\leq2\mu$. For the kernels use
$m\pm1\geq\mu/2$ and $H(a,b)\geq a$; their denominators are at
least $\mu^2/2$.

Since $|C|\leq2U$ and $|V-W|\leq1$, the derivative identity yields
\begin{equation}
 |\dot J|\leq5\mu U+\frac4{\mu^2}(VW)^2.
 \label{eq:connection-matching-rate-bound}
\end{equation}
Consequently the last two integrals in
\eqref{eq:connection-integral-bounds} give, for every completed
initial segment,
\begin{equation}
 |J(m(s),V(s),W(s))-J(\mu,1,w)|
       \leq\frac{20u}{\mu}+\frac{w^2}{\mu^2}.
 \label{eq:connection-matching-drift}
\end{equation}
The interaction of the two walls is controlled by the integral of
$(VW)^2$, whose initial value is $w^2$. Its contribution stays small
even when the clock interval becomes long.

\begin{proposition}[The radius decrement]
\label{prop:connection-radius-decrement}
For the passage in Proposition~\ref{prop:long-connection-arrival},
put $m_*=m(T_c)$ and
\[
 r_-=H(\mu+1,1),\qquad r_+=H(m_*-1,1).
\]
These are the preceding core exit radius and the next core entrance
radius after reflection. They satisfy
\begin{equation}
 |r_+-(r_--2)|\leq\frac{24(u+w^2)}\mu.
 \label{eq:connection-radius-decrement}
\end{equation}
\end{proposition}

\begin{proof}
Let $v_*=V(T_c)$. By~\eqref{eq:connection-output-decay},
$0<v_*\leq w$. The two endpoint defects
\[
 e_-=H(\mu-1,w)-(\mu-1),\qquad
 e_+=H(m_*+1,v_*)-(m_*+1)
\]
belong to $[0,w^2/\mu]$. This follows from the identity for
$H(a,b)-a$, since $\mu-1$ and $m_*+1$ are at least $\mu/2$.
Expanding~\eqref{eq:connection-matching-phase} at the two ends gives
\[
 r_+-r_-+2
       =J(m_*,v_*,1)-J(\mu,1,w)+e_--e_+.
\]
Apply~\eqref{eq:connection-matching-drift} and the defect bounds.
The absolute value is at most
$20u/\mu+w^2/\mu^2+2w^2/\mu$, which is bounded by the right-hand
side of~\eqref{eq:connection-radius-decrement}.
\end{proof}

To express the result directly in core coordinates, take a downward
exit with radius $R\geq11/2$ and walls $u,w$. Its state is
\[
 (M,U,V,W)=(1-\sqrt{R^2-1},u,1,w),\qquad
 \mu=\sqrt{R^2-1}-1.
\]
Then $\mu\geq4$, $R/2\leq\mu<R$, and $r_-=R$.
If $0\leq u\leq\varepsilon_0/R$ and
$0<w\leq\varepsilon_0/R$, all the entrance hypotheses above hold.
Define the reflection map by
\begin{equation}
 \mathcal F(R,u,w)=(r_+,u_+,w_+).
 \label{eq:long-reflection-map}
\end{equation}
It is locally $C^2$, and its core entrance embedding is exactly
$(m_*,U(T_c),1,V(T_c))$. Here $m_*>1$, so the positive entrance
branch of the radius coordinates is the correct one. The estimates give
\begin{equation}
 |\mathcal F_R(R,u,w)-(R-2)|\leq48\frac{u+w}{R},\qquad
 0\leq u_+\leq u,\qquad 0<w_+\leq w.
 \label{eq:long-reflection-values}
\end{equation}
The value error is now measured by the same wall amplitudes as in the
core estimate. To control repeated reflections, we also need its
derivative along the transverse cone. The next estimates keep the
cancellation in~\eqref{eq:connection-phase-cancellation} when the
entrance and the logarithmic clock interval vary.

\subsection{Variations across long connections}
\label{sec:connection-variation}

The matching phase also controls nearby orbits. Its usefulness at the
level of derivatives comes from two facts: its rate retains a small
wall factor, and the transverse linear equation has bounded growth
throughout a connection, however long the waiting time. We first
establish these facts in coordinates adapted to the phase. We then
treat variations of the entrance phase and of the two incoming walls.
The growing wall requires separate attention because it changes the
length of the logarithmic clock interval.

Throughout this subsection the entrance satisfies
\eqref{eq:connection-entry}, with $u>0$ as well as $w>0$. All three
walls are therefore positive on the finite passage. We use $s$ for
the clock $\ell$, write $L=\log(1/w)$, and retain $P=VW$.
The quantities $S,B,\rho_\pm$ are those in
\eqref{eq:connection-phase-coefficients}.

\subsubsection{The phase coordinates and the actual variation}

Since $\partial_mJ=S\geq3/4$, the variables
$(J,\log U,\log V,\log W)$ form local coordinates. In these
coordinates the equation is
\begin{equation}
 J'=G,\qquad (\log U)'=f,\qquad (\log V)'=g,\qquad
 (\log W)'=1,
 \label{eq:connection-log-coordinate-system}
\end{equation}
where
\begin{equation}
 f=\frac aq,\qquad g=-1-\frac{2(1+C)}q,\qquad
 G=U\alpha+P^2\beta,
 \label{eq:connection-log-rates}
\end{equation}
and the cancellation in~\eqref{eq:connection-phase-cancellation} gives
\begin{equation}
 \alpha=-\frac{S(V-W)+(V+W-U)B}{q},\qquad
 \beta=\frac{K_+-K_-}{q}.
 \label{eq:connection-factored-rate}
\end{equation}

We identify the variations in this equation with derivatives of the
original flow. Let $Y=(m,U,V,W)$, let $F(Y)$ denote the right-hand
side of~\eqref{eq:connection-clock-system}, and let $\eta$ be a
variation of $Y$ at fixed original time. For an entrance direction
$v=(v_\mu,v_u,v_w)$, put $\zeta=v_w/w$ and
\begin{equation}
 \xi=\eta-\left(\frac{\eta_W}{W}-\zeta\right)F(Y).
 \label{eq:connection-relative-clock-variation}
\end{equation}
This compares orbits at the same value of $\log(W/w)$. In particular,
$\xi_W=\zeta W$, and its initial value is
$(v_\mu,v_u,0,v_w)$.

For completeness, set $h=Aq=d\ell/dt$. The original equation is
$dY/dt=hF$. Its variation gives
$d\eta/dt=\delta h\,F+hDF\eta$. Also
$d(\eta_W/W)/dt=\delta h$, by varying $d\log W/dt=h$.
Differentiating~\eqref{eq:connection-relative-clock-variation}
therefore cancels the $\delta h$ term and yields
$d\xi/dt=hDF\xi$. The strictly increasing clock gives
$\xi'=DF\xi$ on the entire passage.

Write the induced variation in the phase coordinates as
\begin{equation}
 Z=\delta J=S\xi_m+\frac V{\rho_+}\xi_V
                        +\frac W{\rho_-}\xi_W,
 \qquad x=\frac{\xi_U}{U},\qquad y=\frac{\xi_V}{V}.
 \label{eq:connection-phase-variation}
\end{equation}
Its initial values are
\begin{equation}
 (Z,x,y,\zeta)(0)=
 \left(S(\mu,1,w)v_\mu+\frac w{H(\mu-1,w)}v_w,
              \frac{v_u}{u},0,\frac{v_w}{w}\right).
 \label{eq:connection-variation-entry}
\end{equation}
Thus the logarithmic wall variations may be large at the entrance.
Their coefficients in the phase equation will retain the corresponding
small wall amplitudes.

To specify these coefficients, introduce differentiation at fixed
values of the other phase coordinates:
\begin{equation}
 \begin{aligned}
 \mathcal D_J&=S^{-1}\partial_m,&
 \mathcal D_U&=U\partial_U,\\
 \mathcal D_V&=V\partial_V+e_V\partial_m,&
 \mathcal D_W&=W\partial_W+e_W\partial_m,
 \end{aligned}
 \qquad
 e_V=-\frac{V^2}{\rho_+S},\quad
 e_W=-\frac{W^2}{\rho_-S}.
 \label{eq:connection-coordinate-derivatives}
\end{equation}
For any function $h$, write $h_J=\mathcal D_Jh$ and similarly for
the other three subscripts. The exact variational equation is
\begin{equation}
 \begin{pmatrix}Z\\x\\y\end{pmatrix}'=
 \begin{pmatrix}
 G_J&G_U&G_V&G_W\\ f_J&f_U&f_V&f_W\\ g_J&g_U&g_V&g_W
 \end{pmatrix}
 \begin{pmatrix}Z\\x\\y\\\zeta\end{pmatrix},
 \qquad \zeta'=0.
 \label{eq:connection-variational-system}
\end{equation}

\begin{lemma}[Coefficients retaining the wall amplitudes]
\label{lem:connection-variation-coefficients}
In the region~\eqref{eq:connection-region}, the phase row satisfies
\begin{align}
 |G_J|&\leq64\left(\frac U{\mu^2}+\frac{P^2}{\mu^4}\right),&
 |G_U|&\leq32U,\notag\\
 |G_V|&\leq32\left(UV+\frac{P^2}{\mu^3}\right),&
 |G_W|&\leq32\left(UW+\frac{P^2}{\mu^3}\right).
 \label{eq:connection-phase-row}
\end{align}
The two amplitude rows satisfy
\begin{align}
 |f_J|&\leq32,& |f_U|&\leq32U,\notag\\
 |f_V|&\leq32\left(\frac{V^2+P}{\mu}+UV\right),&
 |f_W|&\leq32\left(\frac{W^2+P}{\mu}+UW\right),
 \label{eq:connection-strong-row}\\
 |g_J|&\leq\frac{64}{\mu^2},&
 |g_U|&\leq\frac{64U}{\mu},\notag\\
 |g_V|&\leq64\left(\frac{V^2}{\mu^3}+\frac{UV}{\mu}\right),&
 |g_W|&\leq64\left(\frac{W^2}{\mu^3}+\frac{UW}{\mu}\right).
 \label{eq:connection-weak-row}
\end{align}
\end{lemma}

\begin{proof}
The coordinate derivatives have
\begin{equation}
 S^{-1}\leq\frac43,\qquad
 |e_V|\leq\frac{3V^2}{\mu},\qquad
 |e_W|\leq\frac{3W^2}{\mu}.
 \label{eq:connection-inverse-phase-bounds}
\end{equation}
Here $\rho_+\geq\mu$ and $\rho_-\geq5\mu/8$.
We also have $q\geq\mu/2$, $|1+C|\leq2$, $|f|\leq2\mu$,
$|m+f|\leq4\mu$, and $|V+W-2U|\leq3$.
For a variation $(Z,x,y,\zeta)$, put
\[
 \delta m=S^{-1}Z+e_Vy+e_W\zeta,\qquad
 \delta C=U(V+W-2U)x+UVy+UW\zeta.
\]
The quotient rule gives
\begin{align*}
 \delta f&=\frac{-(m+f)\delta m-(V-W)(Vy-W\zeta)
                         +U^2x+f\delta C}{q},\\
 \delta g&=\frac{2(1+C)\delta m-2m\delta C}{q^2}.
\end{align*}
Substitution of~\eqref{eq:connection-inverse-phase-bounds} gives
\eqref{eq:connection-strong-row}--\eqref{eq:connection-weak-row}.
For example, the numerator of $f_V$ has absolute value at most
$12V^2+V(V+W)+2\mu UV$; division by $q$ gives
$26V^2/\mu+2P/\mu+4UV$, within the stated bound.
The weak wall columns are bounded in the same calculation by
$48V^2/\mu^3+16UV/\mu$ and its $W$ counterpart.

For the phase row, differentiating the factored expression
\eqref{eq:connection-factored-rate} preserves the cancellation.
Let $\mathcal K=K_+-K_-$. The elementary kernel
$k(a,b)=[H(a,b)(H(a,b)+a)]^{-1}$ has derivatives
\[
 k_a=-H^{-3},\qquad
 k_b=-\frac{b(2H+a)}{H^3(H+a)^2}.
\]
For $a\geq d>0$, these imply
$0\leq k\leq1/(2d^2)$, $|k_a|\leq d^{-3}$ and
$|bk_b|\leq3b^2/(4d^4)$. Applying these bounds at the two
arguments, and then using~\eqref{eq:connection-coordinate-derivatives},
gives
\[
 |\mathcal K|\leq\frac3{\mu^2},\quad
 |\partial_m\mathcal K|\leq\frac9{\mu^3},\quad
 |\mathcal K_J|\leq\frac{12}{\mu^3},\quad
 |\mathcal K_V|\leq\frac{32V^2}{\mu^4},\quad
 |\mathcal K_W|\leq\frac{32W^2}{\mu^4}.
\]
Indeed, each wall derivative consists of
$e_V\partial_m\mathcal K$ or $e_W\partial_m\mathcal K$ and one
kernel wall derivative, bounded respectively by $27r^2/\mu^4$
and $5r^2/\mu^4$. Since
\[
 (q_J,q_U,q_V,q_W)
  =\bigl(S^{-1},-U(V+W-2U),e_V-UV,e_W-UW\bigr),
\]
the quotient $\beta=\mathcal K/q$ satisfies
\begin{align*}
 |\beta|&\leq\frac6{\mu^3},&
 |\beta_J|&\leq\frac{40}{\mu^4},&
 |\beta_U|&\leq\frac{36U}{\mu^4},\\
 |\beta_V|&\leq\frac{100V^2}{\mu^5}+\frac{12UV}{\mu^4},&&
 |\beta_W|&\leq\frac{100W^2}{\mu^5}+\frac{12UW}{\mu^4}.
\end{align*}

The phase derivative of $\alpha$ needs one further cancellation.
The identity
\[
 B=J-\frac{m+1}{\rho_+}+\frac{m-1}{\rho_-}
\]
gives
\begin{gather*}
 S_m=\frac{V^2}{\rho_+^3}+\frac{W^2}{\rho_-^3},\qquad
 B_m=S-\frac{V^2}{\rho_+^3}+\frac{W^2}{\rho_-^3},\\
 0\leq S_m\leq\frac{9(V^2+W^2)}{2\mu^3},\qquad
 |B_m-1|\leq\frac{3(V^2+W^2)}{\mu^2}.
\end{gather*}
Moreover,
\[
 B-m=\frac{V^2(\rho_++1)}{\rho_+(\rho_++m+1)}
       +\frac{W^2(\rho_--1)}{\rho_-(\rho_-+m-1)}.
\]
Both terms are nonnegative, and their sum is at most
$8(V^2+W^2)/(5\mu)\leq4/5$. It follows that $0\leq B-q\leq2$.
Set
\[
 N_0=S(V-W)+(V+W-U)(B-q).
\]
Then $|N_0|\leq6$, $|(N_0)_m/S|\leq20/\mu^2$, and
\[
 \alpha=-(V+W-U)-\frac{N_0}{q},\qquad
 \alpha_J=-\frac{(N_0)_m}{qS}+\frac{N_0}{q^2S}.
\]
Consequently $|\alpha_J|\leq40/\mu^3+32/\mu^2\leq48/\mu^2$.

For the other columns, let $N=S(V-W)+(V+W-U)B$, so
$\alpha=-N/q$. Differentiation of the displayed formulas for $S,B$
gives, for $r=V,W$,
\[
 |S_r|,|B_r|\leq\frac{5r^2}{\mu^2},\qquad
 |N|\leq4\mu,\quad |N_U|\leq\frac32\mu U,\quad
 |N_r|\leq3\mu r.
\]
For clarity, the wall derivatives of $B$ are
\[
 B_V=\frac{(m+1)V^2}{\rho_+^3}+e_V(B_m-S),\qquad
 B_W=-\frac{(m-1)W^2}{\rho_-^3}+e_W(B_m-S).
\]
The quotient rule now yields
\begin{equation}
 |\alpha|\leq8,\qquad |\alpha_U|\leq16U,
 \qquad |\alpha_V|\leq16V,\qquad |\alpha_W|\leq16W.
 \label{eq:connection-strong-phase-factor-bounds}
\end{equation}
Finally,
\[
 G_J=U\alpha_J+P^2\beta_J,\qquad
 G_U=U\alpha_U+U\alpha+P^2\beta_U,
\]
and $G_r=U\alpha_r+P^2\beta_r+2P^2\beta$ for $r=V,W$.
The phase column is bounded by $48U/\mu^2+40P^2/\mu^4$.
For a wall column, the last two terms have sum at most
$32P^2/\mu^3$, using $\mu\geq4$ and $U,V,W\leq1$.
Together with~\eqref{eq:connection-strong-phase-factor-bounds},
these prove~\eqref{eq:connection-phase-row}.
\end{proof}

\subsubsection{Bounded transverse growth}

The phase column of the weak amplitude equation is of order $\mu^{-2}$,
whereas that of the strong equation is bounded independently of $\mu$.
Set $X=(x,\mu^2y)$, with the maximum norm on $\R^2$, and write
\begin{equation}
 X'=TX+Zc+\zeta d,\qquad
 T=\begin{pmatrix}f_U&f_V/\mu^2\\ \mu^2g_U&g_V\end{pmatrix},
 \quad c=\binom{f_J}{\mu^2g_J},\quad
 d=\binom{f_W}{\mu^2g_W}.
 \label{eq:connection-weighted-system}
\end{equation}
The coefficient bounds give $\|c\|\leq64$ and bound each
absolute row sum of $T$ by
\[
 r(s)=64\left(2\mu U+\frac{V^2}{\mu^3}+\frac P{\mu^3}\right).
\]
Its integral is controlled by the decreasing quantity
\begin{equation}
 \mathcal E(s)=64\left(4U+\frac{V^2}{2\mu^3}
                               +\frac P{2\mu^2}\right).
 \label{eq:connection-transverse-potential}
\end{equation}
In fact $U'\leq-\mu U/2$, $V'\leq-V$, and
$P'\leq-2P/\mu$ imply $\mathcal E'\leq-r$. At the entrance,
\[
 0\leq\mathcal E(0)\leq\frac{2533}{5000}<\log2.
\]
The last comparison follows, for example, from
$2533/5000<2/3$ and $e^{2/3}<2$.

\begin{lemma}[Growth on every subinterval]
\label{lem:connection-transverse-growth}
If $X'=TX+b$ on $[s,t]\subset[0,L]$, with continuous forcing
$b$, then
\begin{equation}
 \|X(t)\|\leq2\left(\|X(s)\|+\int_s^t\|b(r)\|\dd r\right).
 \label{eq:connection-transverse-growth}
\end{equation}
\end{lemma}

\begin{proof}
The right upper derivative of the maximum norm is at most
$r\|X\|+\|b\|$. This follows by an Euler step in each component,
as in the core variation estimate; the diagonal term can retain its
sign, and its signed row sum is bounded by the absolute row sum.
Multiplication by $e^{\mathcal E}$, using
$\mathcal E'\leq-r$, gives
\[
 \|X(t)\|\leq e^{\mathcal E(s)-\mathcal E(t)}\|X(s)\|
       +\int_s^t e^{\mathcal E(r)-\mathcal E(t)}\|b(r)\|\dd r.
\]
The nonnegative function $\mathcal E$ is decreasing and
$e^{\mathcal E(0)}<2$, proving the result.
\end{proof}

The bound is independent of $L$. The phase equation couples back to
$X$, but its total effect is small. To quantify it, the zero and first
clock moments of the amplitudes suffice:
\begin{equation}
 \begin{aligned}
 \int_0^s U\dd r&\leq\frac{2u}{\mu},&
 \int_0^s rU\dd r&\leq\frac{4u}{\mu^2},\\
 \int_0^s P^2\dd r&\leq\frac{\mu w^2}{4},&
 \int_0^s rP^2\dd r&\leq\frac{\mu^2w^2}{16}.
 \end{aligned}
 \label{eq:connection-clock-moments}
\end{equation}
Indeed, if $h'\leq-ch$ and $h\geq0$, integration gives
$\int_0^s h\leq h(0)/c$. Differentiating $(1+cr)h(r)$ gives
an upper bound $-c^2rh(r)$, so
$\int_0^s rh(r)\dd r\leq h(0)/c^2$.
Apply this to $U$ with $c=\mu/2$, and to $P^2$ with $c=4/\mu$.

For $\zeta=0$, the phase row in
Lemma~\ref{lem:connection-variation-coefficients} gives
\begin{equation}
 |Z'|\leq A_0|Z|+B_0\|X\|,
 \quad A_0=64\left(\frac U{\mu^2}+\frac{P^2}{\mu^4}\right),
 \quad B_0=64\left(U+\frac{P^2}{\mu^5}\right).
 \label{eq:connection-phase-feedback-inequality}
\end{equation}
Here the transverse row bound is
$|G_U|+|G_V|/\mu^2\leq B_0$; keeping the factor $32$ in the
two wall columns proves this bound directly.
Define
\begin{equation}
 k(s)=A_0(s)+128sB_0(s),\qquad
 \Lambda=\frac{128u}{\mu^3}+\frac{32768u}{\mu^2}
                         +\frac{528w^2}{\mu^3}.
 \label{eq:connection-feedback-integral}
\end{equation}
The four moments give $\int_0^s k\leq\Lambda$ for every $s\leq L$.
Moreover $\Lambda\leq1/16$, by $\mu\geq4$,
$u\leq1/40000$ and $w^2\leq10^{-8}$.

We will repeatedly use the following elementary absorption argument.
Suppose that, on a compact interval, every bound $|Z|\leq Q$ implies
$|Z'|\leq e+kQ$, where $e,k\geq0$ and $\int k\leq\Lambda<1$.
Choose $Q=\max|Z|$ on this interval and integrate up to a point
where the maximum is attained. Then
\begin{equation}
 \max|Z|\leq\frac{|Z(0)|+\int e}{1-\Lambda},\qquad
 |Z(s)-Z(0)|\leq\int e+
       \Lambda\frac{|Z(0)|+\int e}{1-\Lambda}.
 \label{eq:connection-feedback-absorption}
\end{equation}
In our application $(1-\Lambda)^{-1}\leq16/15$.

\subsubsection{Entrance derivatives and the moving arrival}

\begin{proposition}[Two parameter responses]
\label{prop:connection-phase-strong-responses}
Let $(Z_\mu,x_\mu,y_\mu)$ and $(Z_u,x_u,y_u)$ denote the
fixed-clock variations induced respectively by the ordinary entrance
directions $(1,0,0)$ and $(0,1,0)$. Put $S_0=S(\mu,1,w)$.
For every $0\leq s\leq L$,
\begin{equation}
 \begin{gathered}
 |Z_\mu(s)|\leq\frac{16}{15},\qquad
 |Z_\mu(s)-S_0|\leq\frac{16}{15}\Lambda,\\
 \|(x_\mu,\mu^2y_\mu)(s)\|\leq\frac{2048}{15}s,
 \end{gathered}
 \label{eq:connection-phase-response}
\end{equation}
\begin{equation}
 |Z_u(s)|\leq\frac{70}{\mu},\qquad
 \left\|(x_u,\mu^2y_u)(s)-(u^{-1},0)\right\|
       \leq256+\frac{8960s}{\mu}.
 \label{eq:connection-strong-response}
\end{equation}
\end{proposition}

\begin{proof}
In the phase direction $X(0)=0$ and $\zeta=0$.
Lemma~\ref{lem:connection-transverse-growth} gives
\[
 \|X(s)\|\leq128\int_0^s|Z(r)|\dd r.
\]
If $|Z|\leq Q$ on the interval, this is at most $128sQ$.
Equation~\eqref{eq:connection-phase-feedback-inequality} now gives
$|Z'|\leq kQ$. Apply~\eqref{eq:connection-feedback-absorption}
with $e=0$, and use $0<S_0\leq1$. This proves
\eqref{eq:connection-phase-response}.

For the strong direction $Z(0)=0$, $\zeta=0$ and
$X(0)=(u^{-1},0)$. Subtract this constant vector before estimating
the transverse equation. Its extra forcing satisfies
\[
 \|T(u^{-1},0)\|\leq64\mu U/u.
\]
By~\eqref{eq:connection-clock-moments} and the factor two in
\eqref{eq:connection-transverse-growth},
\begin{equation}
 \|X(s)-(u^{-1},0)\|
      \leq256+128\int_0^s|Z(r)|\dd r.
 \label{eq:connection-shifted-strong-response}
\end{equation}
The constant entry vector contributes only $G_U/u$ to $Z'$, so
\[
 |Z'|\leq32U/u+A_0|Z|+B_0\|X-(u^{-1},0)\|.
\]
For $|Z|\leq Q$, the right-hand side is bounded by $e_u+kQ$,
where
\[
 e_u=32U/u+16384\left(U+P^2/\mu^5\right).
\]
Its integral is at most
\[
 \frac{64}{\mu}+\frac{32768u}{\mu}
                    +\frac{4096w^2}{\mu^4}\leq\frac{65}{\mu}.
\]
Absorption gives $|Z|\leq(16/15)(65/\mu)\leq70/\mu$.
Substitution into~\eqref{eq:connection-shifted-strong-response}
proves the second assertion.
\end{proof}

The singular entry derivative $u^{-1}$ has thus remained in the
strong logarithmic component. Its influence on the phase was
integrated against the decaying wall $U$.

The direction $(0,0,1)$ has $\zeta=1/w$ and
$Z(0)=w/H(\mu-1,w)\leq2w/\mu$. In this direction a large
direct forcing appears in $x$. We integrate that forcing explicitly
before estimating how it influences $y$ and $Z$.

We first record the needed mixed integrals, all in the logarithmic
clock:
\begin{equation}
 \begin{aligned}
 \int_0^s W^2\dd r&\leq\frac{W(s)^2}{2},&
 \int_0^s UW\dd r&\leq\frac{4uw}{\mu},\\
 \int_0^s UW^2\dd r&\leq uw,&
 \int_0^s P\dd r&\leq\frac{\mu w}{2},\\
 \int_0^s P^2W^2\dd r&\leq\frac{w^2W(s)^2}{2}.&&
 \end{aligned}
 \label{eq:connection-growing-moments}
\end{equation}
The first follows from $(W^2)'=2W^2$. The second follows from
$(UW)'\leq-\mu UW/4$, and the fourth from $P'\leq-2P/\mu$.
For the third, $(UW^2)'\leq0$, so its integral is at most $uw^2s$.
Since $W$ is increasing and $W'=W$,
$ws\leq\int_0^sW\dd r=W(s)-w\leq1$.
For the last inequality, use $P\leq w$ and the first bound.
These arguments include the endpoint $\mu=4$, where $UW^2$ need
not have a strictly negative decay rate.

Define the primitive
\begin{equation}
 F_w(s)=\frac1w\int_0^s f_W(r)\dd r.
 \label{eq:connection-growing-primitive}
\end{equation}
The strong row and~\eqref{eq:connection-growing-moments} give
\begin{equation}
 |F_w(s)|\leq32\left(1+\frac{W(s)^2}{\mu w}\right),\qquad
 \int_0^s64\mu U|F_w|\dd r\leq6144u.
 \label{eq:connection-growing-primitive-bounds}
\end{equation}
For the first inequality, the integral of $|f_W|/w$ is at most
$16W(s)^2/(\mu w)+16+128u/\mu$.
For the second, insert the first bound and use
$\int U\leq2u/\mu$ and $\int UW^2\leq uw$.

The residual $\widetilde X=X-(F_w,0)$ starts at zero and solves
\[
 \widetilde X'=T\widetilde X+T(F_w,0)
                 +\left(0,\frac{\mu^2g_W}{w}\right)+Zc.
\]
Its three forcing terms have norm at most
$64\mu U|F_w|$, $64(W^2/\mu+\mu UW)/w$, and $64|Z|$.
Their integrals, together with
Lemma~\ref{lem:connection-transverse-growth}, give
\begin{equation}
 \|\widetilde X(s)\|\leq12800u+
       \frac{64W(s)^2}{\mu w}+128\int_0^s|Z(r)|\dd r.
 \label{eq:connection-growing-residual}
\end{equation}
Indeed, the middle forcing has integral at most
$256u+32W(s)^2/(\mu w)$, while the first contributes at most
$6144u$ before the factor two.

\begin{proposition}[Response to the growing wall]
\label{prop:connection-growing-response}
For the fixed-clock variation $(Z_w,x_w,y_w)$ in the ordinary
direction $(0,0,1)$, and every $0\leq s\leq L$,
\begin{align}
 |Z_w(s)|&\leq\frac{8000(u+w)}{\mu},\notag\\
 |x_w(s)|&\leq32+12800u+\frac{96W(s)^2}{\mu w}
                             +\frac{1024000s(u+w)}{\mu},\notag\\
 |y_w(s)|&\leq\frac1{\mu^2}
       \left(12800u+\frac{64W(s)^2}{\mu w}
                             +\frac{1024000s(u+w)}{\mu}\right).
 \label{eq:connection-growing-response}
\end{align}
\end{proposition}

\begin{proof}
For a bound $|Z|\leq Q$, put $q_w=W^2/(\mu w)$.
Equations~\eqref{eq:connection-growing-primitive-bounds} and
\eqref{eq:connection-growing-residual} give
\[
 |x|\leq32(1+q_w)+(12800u+64q_w+128sQ),\qquad
 |y|\leq\frac{12800u+64q_w+128sQ}{\mu^2}.
\]
Apply the phase row separately to these two contributions to $x$.
The result is $|Z'|\leq e_w+kQ$, with the same $k$ as before and
\begin{align*}
 e_w={}&1024U(1+q_w)
       +64\left(U+\frac{P^2}{\mu^5}\right)(12800u+64q_w)\\
       &+\frac{32}{w}\left(UW+\frac{P^2}{\mu^3}\right).
\end{align*}
The last term is the direct contribution $G_W/w$.
Expansion and the moments in
\eqref{eq:connection-clock-moments} and
\eqref{eq:connection-growing-moments} yield
\begin{equation*}
 \int_0^s e_w\dd r\leq
 \frac{u(7296+1638400u+204800w^2/\mu^3)
               +w(2048/\mu^5+8/\mu)}{\mu}.
\end{equation*}
In detail, the four expanded terms before the direct contribution
are bounded by
\[
 \frac{2048u+1638400u^2}{\mu},\quad
 \frac{5120u}{\mu},\quad
 \frac{204800uw^2}{\mu^4},\quad
 \frac{2048w}{\mu^6}.
\]
The direct contribution has integral at most
$128u/\mu+8w/\mu^2$. Adding $|Z(0)|\leq2w/\mu$ gives a
total at most $7500(u+w)/\mu$: here $u\leq1/40000$,
$w\leq10^{-4}$ and $\mu\geq4$ suffice.
Equation~\eqref{eq:connection-feedback-absorption} proves the
phase bound $|Z|\leq8000(u+w)/\mu$.
Substituting it into the primitive and residual bounds proves the
two amplitude assertions.
\end{proof}

The arrival is at $W=1$, or $s=L(p)$ for $p=(\mu,u,w)$.
Since $DL(p)v=-v_w/w=-\zeta$, differentiation at this moving
endpoint gives
\begin{equation}
 D(J_*,\log u_+,\log w_+)(p)v
       =(Z,x,y)(L)-\zeta(G,f,g)_*.
 \label{eq:connection-moving-arrival}
\end{equation}
Here $J_*=J(m_*,V_*,1)$, $u_+=U_*$, and $w_+=V_*$.
This identity also follows directly from the original-time event:
varying $W(T_c;p)=1$ removes $(\eta_W/W)F$ from the fixed-time
variation. Comparing with
\eqref{eq:connection-relative-clock-variation} leaves exactly
$-\zeta F$. Thus~\eqref{eq:connection-moving-arrival} is the
derivative of the actual first arrival established in
Proposition~\ref{prop:long-connection-arrival}.

\begin{corollary}[Derivatives of the returned amplitudes]
\label{cor:connection-log-amplitude-derivatives}
The ordinary parameter derivatives of the two returned logarithmic
amplitudes satisfy
\begin{align}
 |\partial_\mu\log u_+|&\leq137L,&
 |\partial_\mu\log w_+|&\leq\frac{137L}{\mu^2},\notag\\
 |\partial_u\log u_+|&\leq9000\left(\frac1u+\frac L\mu\right),&
 |\partial_u\log w_+|&\leq\frac{9000(1+L)}{\mu^2},\notag\\
 |\partial_w\log u_+|&\leq\frac{32\mu}{w},&
 |\partial_w\log w_+|&\leq\frac{1+32/\mu}{w}.
 \label{eq:connection-log-amplitude-derivatives}
\end{align}
\end{corollary}

\begin{proof}
For the first two parameter directions $\zeta=0$, so
Proposition~\ref{prop:connection-phase-strong-responses} applies
directly at $s=L$.
Use $2048/15<137$, $u\leq1$ and $\mu\geq1$ to obtain the
first four bounds.

For the growing direction, $W(L)=1$ and $wL\leq1$.
The amplitude bounds in~\eqref{eq:connection-growing-response}
then imply
\[
 |x_w(L)|\leq\frac{16\mu}{w},\qquad
 |y_w(L)|\leq\frac{200}{\mu^3w}.
\]
To check the constants, multiply the first proposed bound by $\mu w$
and the second by $\mu^3w$. The resulting numerators are
\begin{gather*}
 32\mu w+12800\mu uw+96+1024000wL(u+w),\\
 12800\mu uw+64+1024000wL(u+w).
\end{gather*}
Use $\mu uw\leq10^{-8}$, $u+w\leq1/8000$ and $wL\leq1$;
these are at most $16\mu^2$ and $200$, respectively.
Finally $|f_*|\leq2\mu$ and $|g_*|\leq1+8/\mu$.
The endpoint correction in~\eqref{eq:connection-moving-arrival}
therefore gives
\[
 |\partial_w\log u_+|\leq\frac{18\mu}{w}
                                    \leq\frac{32\mu}{w},\qquad
 |\partial_w\log w_+|\leq
           \frac{1+8/\mu+200/\mu^3}{w}
                                    \leq\frac{1+32/\mu}{w}.
\]
\end{proof}

The large logarithmic derivatives are paired with the exponential
decay of the returned walls in~\eqref{eq:connection-output-decay}.
For the radial derivative, we next convert the matching-phase
variation back to the radius of the next core. This conversion must
retain the small endpoint defects, just as in the value estimate.

\subsection{The differential of a long reflection}
\label{sec:connection-cone}

The matching phase differs from the radial phase by a constant on
each single-wall boundary. At the actual entrance and exit, the
remaining wall produces a small norm defect. The same defects enter
the derivative, where their wall factors are essential: they absorb
the large logarithmic derivatives from the preceding subsection. We
first recover the radial derivative, then combine it with transverse
contraction to show that a long connection preserves the square-root
cone.

Retain the connection parameters $p=(\mu,u,w)$, with
$\mu\geq4$, $0<u\leq10^{-4}/\mu$ and $0<w\leq10^{-4}$.
Write $L=\log(1/w)$ and
\begin{equation}
 r_-=H(\mu+1,1),\qquad r_+=H(m_*-1,1),\qquad
 \Delta(p)=r_+-r_-+2.
 \label{eq:connection-phase-error-definition}
\end{equation}
The output in core coordinates is $\mathcal C(p)=(r_+,u_+,w_+)$.

\subsubsection{The endpoint factors}

The exponential bounds~\eqref{eq:connection-output-decay} give
three useful endpoint estimates:
\begin{equation}
 \frac{u_+}{w}\leq\frac{8u}{\mu},\qquad
 w_+^2\leq w^2,\qquad (1+L)w_+^2\leq\mu w^2.
 \label{eq:connection-endpoint-envelopes}
\end{equation}
Here is a direct verification that also explains the loss of one
radial power in the last estimate. The inequality
$(1+x)e^{-x}\leq1$, valid for $x\geq0$, implies
$xe^{-x}\leq1$. Since $L\geq1/2$ and $\mu\geq4$,
\[
 \frac{u_+}{w}\leq u e^{-\mu L/2+L}
       \leq u e^{-\mu L/4}\leq\frac{8u}{\mu}.
\]
Also $w_+^2\leq w^2e^{-4L/\mu}$. Multiplying by $1+L$ and
using $1+L\leq\mu(1+4L/\mu)$ proves the last assertion in
\eqref{eq:connection-endpoint-envelopes}.

The moving-clock term in the phase derivative is small for the same
reason. At the exit $W=1$, the phase-rate bound
\eqref{eq:connection-matching-rate-bound}, divided by $q\geq\mu/2$,
yields
\[
 |G_*|\leq10u_++\frac{8w_+^2}{\mu^3}.
\]
Consequently
\begin{equation}
 \frac{|G_*|}{w}\leq\frac{80u+8w}{\mu}
                   \leq\frac{100(u+w)}{\mu}.
 \label{eq:connection-phase-clock-correction}
\end{equation}

To convert to the radius, put $v_*=w_+$ and define
\begin{equation}
 \chi=\frac{\mu+1}{r_-},\qquad
 \sigma=\frac{(m_*-1)/r_+}{S(m_*,v_*,1)},\qquad
 \omega=\frac{v_*^2}{H(m_*+1,v_*)}.
 \label{eq:connection-endpoint-factors}
\end{equation}
The input radius has derivative $Dr_-v=\chi v_\mu$.
At the output, differentiating $J_*=J(m_*,v_*,1)$ gives
\[
 DJ_*v=S_*Dm_*v+\frac{v_*^2}{H(m_*+1,v_*)}
                                      D\log w_+v.
\]
Eliminating $Dm_*v$ from $Dr_+v=((m_*-1)/r_+)Dm_*v$ thus gives
the exact identity
\begin{equation}
 D\Delta(p)v=\sigma\bigl(\widehat Z_v-\omega\widehat y_v\bigr)
                                  -\chi v_\mu,
 \quad \widehat Z_v=DJ_*v,\quad
 \widehat y_v=D\log w_+v.
 \label{eq:connection-phase-error-differential}
\end{equation}
The hats distinguish actual arrival derivatives from the fixed-clock
variations of Section~\ref{sec:connection-variation}.

The factors in~\eqref{eq:connection-endpoint-factors} satisfy
\begin{equation}
 0\leq\sigma\leq\frac43,\qquad
 |\sigma-1|\leq\frac{4v_*^2}{\mu^2},\qquad
 0\leq\omega\leq\frac{v_*^2}{\mu},\qquad
 |S_0-\chi|\leq\frac{2w^2}{\mu^2},
 \label{eq:connection-endpoint-factor-bounds}
\end{equation}
where $S_0=S(\mu,1,w)$. Indeed, the ratio-defect identity used in
the phase cancellation gives
\begin{equation}
 \sigma-1=
  \frac{v_*^2 K_+(m_*,v_*,1)}{S(m_*,v_*,1)},\qquad
 S_0-\chi=-w^2K_-(\mu,1,w).
 \label{eq:connection-factor-defects}
\end{equation}
Now use $S\geq3/4$, $K_\pm\leq2/\mu^2$ and
$H(m_*+1,v_*)\geq\mu$. These formulas retain the square of
the small endpoint wall even when the waiting time is arbitrarily
large.

\begin{proposition}[Derivative of the radial error]
\label{prop:connection-phase-error-derivatives}
For $\mu\geq4$, $0\leq u\leq10^{-4}/\mu$ and
$0<w\leq10^{-4}$, the actual first-arrival error in
\eqref{eq:connection-phase-error-definition} satisfies
\begin{equation}
 \begin{aligned}
 |\partial_\mu\Delta|&\leq\frac{50000(u+w^2)}{\mu^2},&
 |\partial_u\Delta|&\leq\frac{50000}{\mu},\\
 |\partial_w\Delta|&\leq\frac{50000(u+w)}{\mu}.&&
 \end{aligned}
 \label{eq:connection-phase-error-derivatives}
\end{equation}
\end{proposition}

\begin{proof}
First assume $u>0$. For $i=\mu,u,w$, write
$\widehat Z_i=\partial_iJ_*$ and
$\widehat y_i=\partial_i\log w_+$. The phase and strong-wall
responses in Proposition~\ref{prop:connection-phase-strong-responses}
have no clock correction. They give
\begin{equation}
 |\widehat Z_\mu|\leq\frac{16}{15},\qquad
 |\widehat Z_\mu-S_0|\leq\frac{35000(u+w^2)}{\mu^2},\qquad
 |\widehat Z_u|\leq\frac{70}{\mu}.
 \label{eq:connection-arrival-phase-responses}
\end{equation}
For the middle estimate, multiply the expression for $\Lambda$ in
\eqref{eq:connection-feedback-integral} by $16/15$ and use
$\mu^{-3}\leq\mu^{-2}/4$. In the growing-wall direction,
Proposition~\ref{prop:connection-growing-response} and the
actual clock correction~\eqref{eq:connection-phase-clock-correction}
give
\begin{equation*}
 |\widehat Z_w|\leq\frac{8100(u+w)}{\mu}.
\end{equation*}

The weak logarithmic derivatives enter multiplied by $v_*^2/\mu$.
Equations~\eqref{eq:connection-log-amplitude-derivatives} and
\eqref{eq:connection-endpoint-envelopes} imply
\begin{equation}
 \frac{v_*^2}{\mu}|\widehat y_\mu|
       \leq\frac{137w^2}{\mu^2},\qquad
 \frac{v_*^2}{\mu}|\widehat y_u|
       \leq\frac{9000w^2}{\mu^2},\qquad
 \frac{v_*^2}{\mu}|\widehat y_w|
       \leq\frac{9w}{\mu}.
 \label{eq:connection-weighted-weak-responses}
\end{equation}
For the first two bounds, use
\[
 |Y|\leq\frac{C(1+L)}{\mu^2}
 \quad\Longrightarrow\quad
 \frac{v_*^2}{\mu}|Y|\leq\frac{Cw^2}{\mu^2}.
\]
For the third, $1+32/\mu\leq9$ and $v_*^2\leq w^2$ suffice.

In the radial direction, expand the exact formula as
\[
 \partial_\mu\Delta=(\widehat Z_\mu-S_0)
       +(\sigma-1)\widehat Z_\mu
       -\sigma\omega\widehat y_\mu+(S_0-\chi).
\]
Its absolute value is at most
\begin{equation*}
 |\widehat Z_\mu-S_0|
  +\frac{4v_*^2}{\mu^2}|\widehat Z_\mu|
  +\frac43\frac{v_*^2}{\mu}|\widehat y_\mu|
  +\frac{2w^2}{\mu^2}.
\end{equation*}
The second term is at most $5w^2/\mu^2$. Substitution of
\eqref{eq:connection-arrival-phase-responses} and
\eqref{eq:connection-weighted-weak-responses} proves the first
bound in~\eqref{eq:connection-phase-error-derivatives}.
For the other two directions the last term of
\eqref{eq:connection-phase-error-differential} is zero, so
\[
 |\partial_i\Delta|\leq\frac43
       \left(|\widehat Z_i|+\frac{v_*^2}{\mu}|\widehat y_i|\right),
 \qquad i=u,w.
\]
The remaining estimates follow from the same bounds, using
$w^2/\mu^2\leq1/\mu$ in the strong direction.

At $u=0$, the actual return is locally $C^2$ by
Proposition~\ref{prop:long-connection-arrival}; the two norms
defining $\Delta$ are smooth there. Apply the positive-wall
estimates to
\[
 p_n=\left(\mu,\frac{10^{-4}}{\mu(n+1)},w\right),
 \qquad n\geq0.
\]
They tend to $(\mu,0,w)$ within the admissible region. Continuity
of $D\Delta$ and of the right-hand sides proves all three bounds
on this boundary.
\end{proof}

The derivative estimates also retain the actual amplitude on a
square-root direction. If
\begin{equation}
 \chi v_\mu=1,\qquad |v_u|\leq\sqrt u,
                 \qquad |v_w|\leq\sqrt w,
 \label{eq:connection-unit-phase-direction}
\end{equation}
then $|v_\mu|\leq2$, since $\chi\geq7/8$.
Linearity and~\eqref{eq:connection-phase-error-derivatives} give
\begin{equation}
 |D\Delta(p)v|\leq\frac{50000}{\mu}
   \left(\frac{2(u+w^2)}{\mu}+\sqrt u+(u+w)\sqrt w\right)
 \leq\frac{150000\sqrt{u+w}}{\mu}.
 \label{eq:connection-phase-cone-amplitude}
\end{equation}
For the last step put $b=u+w\leq1$. Each of the three terms
in parentheses is at most $\sqrt b$, using $b\leq\sqrt b$,
$w^2\leq w$ and $\mu\geq4$.
If instead the size is expressed through
$u\leq\varepsilon/\mu$, $w\leq\varepsilon\leq1$, the same
parenthesis is at most $4\sqrt\varepsilon$. In this form,
\begin{equation}
 |D\Delta(p)v|\leq\frac{200000\sqrt\varepsilon}{\mu}.
 \label{eq:connection-phase-cone-threshold}
\end{equation}
Indeed, its first term is at most $\sqrt\varepsilon$, its
second at most $\sqrt\varepsilon$, and its last at most
$2\sqrt\varepsilon$.

\subsubsection{An invariant cone through the connection}

Choose $\varepsilon_\ell>0$ so that
\begin{equation}
 \varepsilon_\ell\leq10^{-4},\qquad
 \sqrt{\varepsilon_\ell}\leq10^{-6},\qquad
 \varepsilon_\ell\leq e^{-256}.
 \label{eq:long-connection-cone-threshold}
\end{equation}
For example, the minimum of $10^{-12}$ and $e^{-256}$ has
these properties. The small threshold supplies a lower bound on
the waiting length, while the estimates remain uniform as both
$\mu$ and $L$ become unbounded.

\begin{proposition}[The connection cone]
\label{prop:long-connection-cone}
Suppose that
\[
 \mu\geq4,\qquad 0<u\leq\varepsilon_\ell/\mu,
                    \qquad0<w\leq\varepsilon_\ell.
\]
For a direction~\eqref{eq:connection-unit-phase-direction}, put
$d=D\mathcal C(p)v=(d_r,d_u,d_w)$ and
$\gamma=1-e^{-L/(2\mu)}$. Then
\begin{align}
 d_r&\geq\frac34,& |d_r-1|&\leq\frac1{4\mu},
 \label{eq:long-connection-radial-margin}\\
 |d_u|&\leq\frac13\sqrt{u_+}\,d_r,&
 |d_w|&\leq(1-\gamma/2)\sqrt{w_+}\,d_r.
 \label{eq:long-connection-cone-margins}
\end{align}
In particular the cone
$|v_u|\leq\sqrt u\,|\chi v_\mu|$,
$|v_w|\leq\sqrt w\,|\chi v_\mu|$ is mapped into the
corresponding square-root cone at the output.
\end{proposition}

\begin{proof}
The physical differential has components
\begin{equation}
 d_r=1+D\Delta(p)v,\qquad
 d_u=u_+D\log u_+(p)v,\qquad
 d_w=w_+D\log w_+(p)v.
 \label{eq:connection-physical-differential}
\end{equation}
The first follows by differentiating $r_+=r_--2+\Delta$;
the others use positivity of the returned walls.
Equation~\eqref{eq:connection-phase-cone-threshold} gives
$|d_r-1|\leq1/(4\mu)$, hence $d_r\geq3/4$.

Let $\ell_u=D\log u_+(p)v$ and $\ell_w=D\log w_+(p)v$.
The six amplitude derivatives and $|v_\mu|\leq2$ imply
\begin{align}
 |\ell_u|&\leq274L+9000\left(\frac1u+\frac L\mu\right)\sqrt u
                                      +\frac{32\mu}{w}\sqrt w,
 \notag\\
 |\ell_w|&\leq\frac{274L}{\mu^2}
        +\frac{9000(1+L)}{\mu^2}\sqrt u
        +\frac{1+32/\mu}{w}\sqrt w.
 \label{eq:connection-cone-log-rows}
\end{align}
The wall decay supplies
\begin{equation}
 \sqrt{u_+}\leq\sqrt u\,e^{-\mu L/4},\qquad
 \sqrt{w_+}\leq\sqrt w\,e^{-L/\mu}.
 \label{eq:connection-square-root-decay}
\end{equation}
We estimate these products before dividing by the radial derivative.

For the strong wall, set $E=e^{-\mu L/4}$.
Multiplying its row in~\eqref{eq:connection-cone-log-rows} by
$\sqrt u E$ gives
\begin{equation*}
 \sqrt{u_+}|\ell_u|\leq
 274\sqrt u\,LE+9000E+9000\frac u\mu LE
       +32\sqrt u\,\mu e^{(-\mu/4+1/2)L}.
\end{equation*}
Here $w=e^{-L}$ was used in the last term. Since $L\geq256$,
we have $E\leq w$, $LE\leq1$, and
\[
 \mu e^{(-\mu/4+1/2)L}\leq\mu e^{-\mu/8}\leq8.
\]
The first inequality uses $\mu\geq4$ and $L\geq1$; the
second again follows from $xe^{-x}\leq1$.
As $\sqrt u\leq\sqrt{\varepsilon_\ell}$,
$E\leq\varepsilon_\ell\leq\sqrt{\varepsilon_\ell}$ and
$u/\mu\leq\sqrt{\varepsilon_\ell}$, the four terms sum to at
most $20000\sqrt{\varepsilon_\ell}$. Thus
\begin{equation}
 \sqrt{u_+}|\ell_u|\leq\frac14\leq\frac13d_r.
 \label{eq:connection-strong-cone-margin}
\end{equation}

For the weak wall, $u\leq1$ bounds the first two terms of its
logarithmic row by $10000(1+L)/\mu^2$. Consequently
\[
 \sqrt{w_+}|\ell_w|
 \leq e^{-L/\mu}
       \left(1+\frac{32}{\mu}
                   +\frac{10000(1+L)\sqrt w}{\mu^2}\right).
\]
The threshold gives $40000\sqrt w\leq1$. Together with
$\mu\geq4$ and $L\geq256$, this implies
\[
 \frac{32}{\mu}+\frac{10000(1+L)\sqrt w}{\mu^2}
 \leq\frac{32}{\mu}+\frac{1+L}{4\mu^2}
 \leq\frac L{4\mu}.
\]
The last inequality is $128\mu+1+L\leq\mu L$.
Using $1+x\leq e^x$ now gives
\begin{equation}
 \sqrt{w_+}|\ell_w|
       \leq e^{-L/\mu}(1+L/(4\mu))
       \leq e^{-3L/(4\mu)}\leq e^{-L/(2\mu)}=1-\gamma.
 \label{eq:connection-weak-cone-product}
\end{equation}

It remains to compare this last bound with $d_r$.
For $0\leq x\leq1$,
$e^{-x}\leq(1+x)^{-1}\leq1-x/2$.
Apply this with $x=2/\mu$ and use $L\geq4$ to obtain
\begin{equation}
 \frac1\mu\leq\gamma\leq1,
 \qquad d_r\geq1-\frac\gamma4.
 \label{eq:connection-weak-gap}
\end{equation}
It follows that
\[
 (1-\gamma/2)d_r
    \geq(1-\gamma/2)(1-\gamma/4)\geq1-\gamma.
\]
Equations~\eqref{eq:connection-physical-differential},
\eqref{eq:connection-strong-cone-margin} and
\eqref{eq:connection-weak-cone-product} prove both margins.

For a general cone direction with $\chi v_\mu\ne0$, divide
by $\chi v_\mu$ to reduce to the unit direction just treated,
then use linearity and absolute values. If $\chi v_\mu=0$,
the cone inequalities force $v=0$. This proves the full cone
assertion, including both orientations.
\end{proof}

The strong component has a fixed margin. The weak margin retains
its dependence on $L/\mu$ and can become small at large radius.
Its comparison with the radial error in
\eqref{eq:connection-weak-gap} is what allows the same cone to
pass through the whole unbounded range.

For later control of families, it is useful to know how much slope
a radial direction acquires. This follows from the same amplitude
derivatives without repeating the variational argument.

\begin{corollary}[Slope of a narrower direction]
\label{cor:long-connection-narrow-cone}
Under the hypotheses of Proposition~\ref{prop:long-connection-cone},
let $0\leq\theta\leq1$, $\chi v_\mu=1$ and
\[
 |v_u|\leq\theta\sqrt u,\qquad
 |v_w|\leq\theta\sqrt w.
\]
Put $d=D\mathcal C(p)v$ and
\[
 S_\ell=\frac{\sqrt u+(1+L)\sqrt w}{\mu^2}.
\]
Then $d_r\geq3/4$ and
\begin{equation}
 \max\left\{\frac{|d_u|}{\sqrt{u_+}\,d_r},
             \frac{|d_w|}{\sqrt{w_+}\,d_r}\right\}
       \leq30000(\theta+S_\ell).
 \label{eq:long-connection-narrow-cone}
\end{equation}
\end{corollary}

\begin{proof}
First consider the radial direction $v^0=(\chi^{-1},0,0)$.
Its logarithmic responses are bounded by $274L$ and
$274L/\mu^2$. For $L\geq1$,
\begin{equation}
 Le^{-\mu L/4}\leq\frac{64}{\mu^2}.
 \label{eq:connection-radial-exponential}
\end{equation}
To see this, let $E_0=e^{-\mu L/8}$. The elementary exponential
inequality gives $\mu LE_0\leq8$; since $L\geq1$, also
$\mu E_0\leq8$. Multiplication proves
\eqref{eq:connection-radial-exponential}.
Combining the logarithmic derivatives with
\eqref{eq:connection-square-root-decay} therefore gives
\begin{equation}
 \begin{aligned}
 |D\mathcal C_u(p)v^0|&\leq
           \frac{17536\sqrt u}{\mu^2}\sqrt{u_+},\\
 |D\mathcal C_w(p)v^0|&\leq
           \frac{274L\sqrt w}{\mu^2}\sqrt{w_+}.
 \end{aligned}
 \label{eq:connection-radial-wall-responses}
\end{equation}
Both coefficients are at most $20000S_\ell$.

For any unit-phase direction in the full cone,
Proposition~\ref{prop:long-connection-cone} gives
$d_r\leq2$ and hence
$|d_u|\leq2\sqrt{u_+}$, $|d_w|\leq2\sqrt{w_+}$.
If $\theta>0$, write
\[
 v=\theta z+(1-\theta)v^0,\qquad
 z=v^0+\theta^{-1}(v-v^0).
\]
The vector $z$ is in that full cone and has unit input phase.
Linearity and~\eqref{eq:connection-radial-wall-responses} imply,
for either output wall $j=u,w$,
\[
 |d_j|\leq(2\theta+20000S_\ell)\sqrt{j_+}.
\]
For $\theta=0$ the same assertion follows directly from $v=v^0$.
Finally $d_r\geq3/4$ and
$2\theta+20000S_\ell\leq30000(\theta+S_\ell)d_r$.
The output walls are positive, so division proves
\eqref{eq:long-connection-narrow-cone}.
\end{proof}

We can now express the estimates in the radius used at successive
cores. The reflection map $\mathcal F$ was defined in
\eqref{eq:long-reflection-map}; its input is the downward core
exit $(R,u,w)$, and its output is the next upward core entrance.

\begin{corollary}[Long reflection in core coordinates]
\label{cor:long-reflection-estimates}
There exists $\varepsilon_\ell>0$ such that, for
\[
 R\geq\frac{11}{2},\qquad
 0<u\leq\frac{\varepsilon_\ell}{R},\qquad
 0<w\leq\frac{\varepsilon_\ell}{R},
\]
the actual reflection time and map $\mathcal F=(R_+,u_+,w_+)$
are locally $C^2$. The value estimates are
\begin{equation}
 |R_+-(R-2)|\leq\frac{48(u+w)}R,
 \qquad0<u_+\leq u,\qquad0<w_+\leq w.
 \label{eq:long-reflection-values-complete}
\end{equation}
For every $v=(1,a,b)$ with $|a|\leq\sqrt u$ and
$|b|\leq\sqrt w$, the differential $d=D\mathcal F(R,u,w)v$
satisfies
\begin{equation}
 \begin{aligned}
 d_R&\geq\frac12,&
 |d_R-1|&\leq\frac{300000\sqrt{u+w}}R,\\
 |d_u|&\leq\sqrt{u_+}\,d_R,&
 |d_w|&\leq\sqrt{w_+}\,d_R.
 \end{aligned}
 \label{eq:long-reflection-differential}
\end{equation}
\end{corollary}

\begin{proof}
Choose the threshold in~\eqref{eq:long-connection-cone-threshold}.
The coordinate change
\[
 (R,u,w)\longmapsto p=(\sqrt{R^2-1}-1,u,w)
\]
has $\mu\geq4$ and $R/2\leq\mu<R$ on this range.
Thus $u\leq\varepsilon_\ell/\mu$ and
$w\leq\varepsilon_\ell$, as required for the connection.
The first arrival and its local $C^2$ dependence were proved in
Proposition~\ref{prop:long-connection-arrival}. By reflection
equivariance, its output is the next positive entrance, as in
\eqref{eq:long-reflection-map}. The value estimates follow from
\eqref{eq:long-reflection-values} and positivity of the walls.

The coordinate differential leaves the two wall components
unchanged and sends a unit radial input to a vector with
$\chi v_\mu=1$, because $H(\mu+1,1)=R$.
The chain rule therefore identifies $d$ with the differential
in Proposition~\ref{prop:long-connection-cone}. Its radial lower
bound is at least $3/4$, and both transverse margins are at most
one. The error bound follows from
\eqref{eq:connection-phase-cone-amplitude} and
\[
 \frac{150000\sqrt{u+w}}{\mu}
       \leq\frac{300000\sqrt{u+w}}R.
\]
\end{proof}

The connection now has the same form of phase control as the core:
a value error proportional to the incoming amplitude, a derivative
error proportional to its square root, and preservation of the same
cone. To use this control throughout an era, the reflection estimates
must also cover the remaining bounded range of exit radii. There
the waiting time can still be long, so the small growing wall must
remain part of the estimates.

\section{Reflections at bounded radius}
\label{sec:bounded-reflections}

The bounded range completes the reflection estimates down to the
terminal threshold. Here a finite outgoing passage and a possibly long
incoming passage are joined through the single-wall geometry.
The stable boundary phase organizes their derivatives; the final result
combines this range with the large-radius estimate.

\subsection{Outgoing and incoming passages}
\label{sec:compact-connection-passage}

At bounded exit radii, the outgoing part of a connection belongs to
a compact family of finite orbit segments. Its endpoint can be chosen
where the departing wall has a fixed small height $\eta$. After
reflection, the next wall is still small and must grow to height one.
In the projective clock, this second passage takes a time of order
$\log(1/v)$, where $v$ is the initial height of the growing wall.
We first estimate that passage, retaining the
decay accumulated during the wait, and then join it to the finite
outgoing segment.

\subsubsection{Arrival from a small active wall}

Use the projective coordinates in the incoming frame, so that $V$
is the growing wall. Write the initial point as $y=(m,u,v,w)$ and put
\[
 k=H(m-1,v),\qquad \varepsilon_0=10^{-4}.
\]
The radius $k$ labels this incoming passage. A dot denotes projective
time and $t$ denotes the original normalized time.

\begin{proposition}[Incoming passage]
\label{prop:incoming-passage}
Suppose
\begin{equation}
 k\geq\frac74,\qquad m\geq1,\qquad
 0\leq u,w\leq\varepsilon_0,\qquad0<v<1.
 \label{eq:incoming-domain}
\end{equation}
There is a first positive time $T_{\rm in}(y)$ at which $V=1$.
The projective chart remains regular up to that time, $V$ is strictly
increasing, and the arrival is transverse with $M>1$. The arrival
time and state $\mathcal P(y)$ are locally $C^2$ in all four ordinary
initial coordinates, including at $u=0$ or $w=0$.

Set $L=\log(1/v)$ and use $s=\log(V/v)$ along the passage. For
$0\leq s\leq L$,
\begin{align}
 0\leq U(s)&\leq u e^{-(1+k/3)s},&
 0\leq W(s)&\leq w e^{-(1+1/k)s},
 \label{eq:incoming-decay}\\
 |\rho(s)-k|&\leq\frac{12}{k}
                  \bigl[u(v+w)+u^2+w^2\bigr]<\frac{k}{200},&
 \rho&=H(M-1,V).
 \label{eq:incoming-drift}
\end{align}
The durations in the two time variables satisfy
\begin{equation}
 T_{\rm in}(y)\leq\frac{2(k+1)^2}{k}L,
 \qquad \frac{L}{2k}\leq\tau_{\rm in}\leq\frac{2L}{k}.
 \label{eq:incoming-time}
\end{equation}
At arrival the wall bounds become
\begin{equation}
 \mathcal P_U(y)\leq u v^{1+k/3},\qquad
 \mathcal P_W(y)\leq w v^{1+1/k}.
 \label{eq:incoming-output}
\end{equation}
Each output wall is positive exactly when its input wall is positive.
If in addition $k\leq4$, then
\begin{equation}
 \mathcal P_U(y)\leq u v^{19/12},\qquad
 \mathcal P_W(y)\leq w v^{13/9}.
 \label{eq:incoming-compact-powers}
\end{equation}
\end{proposition}

\begin{proof}
We first work on any initial segment in the closed region
\begin{equation}
 M\geq1,\qquad |\rho-k|\leq\frac{k}{100},\qquad
 0\leq U,W\leq\varepsilon_0,\qquad0\leq V\leq1.
 \label{eq:incoming-region}
\end{equation}
Along the actual orbit, $V$ remains positive by its multiplicative
equation and the assumption $v>0$.
The identity $\rho^2=(M-1)^2+V^2$, together with $k\geq7/4$,
gives
\begin{equation}
 \frac45k\leq M-1\leq\frac{101}{100}k.
 \label{eq:incoming-phase-band}
\end{equation}
For the lower bound, square both sides and use
$(99k/100)^2-1\geq(4k/5)^2$; the upper bound follows from
$M-1\leq\rho$.

Recall $C=U(V+W-U)$ and put
\[
 q=M-1-C,\qquad
 a=\tfrac12\bigl(1-M^2-(V-W)^2+U^2\bigr).
\]
Since $-U^2\leq C\leq2U$, the numerical margins in
\eqref{eq:incoming-phase-band} imply
\begin{equation}
 \frac34k\leq q\leq\frac{21}{20}k.
 \label{eq:incoming-clock-speed}
\end{equation}
In particular, $ds/d\tau=q>0$. The two decreasing walls obey
\begin{equation}
 \frac a q\leq-\left(1+\frac k3\right),\qquad
 \frac{-M-1-C}{q}\leq-\left(1+\frac1k\right).
 \label{eq:incoming-clock-rates}
\end{equation}
Here the identities that retain the needed signs are
\begin{align*}
 \frac a q
 &=-\frac{M+1}{2}
       +\frac{-(V-W)^2+U^2-(M+1)C}{2q},\\
 \frac{-M-1-C}{q}&=-1-\frac{2(1+C)}q.
\end{align*}
For the first remainder, $C\geq-U^2$ and $M+2\leq4q$ give
an upper bound $2U^2$. Thus the first rate is at most
$-1-2k/5+2\varepsilon_0^2\leq-1-k/3$.
For the second rate,
$2(1+C)/q\geq2(1-\varepsilon_0^2)/((21/20)k)\geq1/k$.
Integrating the scalar inequalities proves
\eqref{eq:incoming-decay} on every such segment. A zero wall
remains zero by its multiplicative equation, so these estimates
also hold on the boundary.

The radial equation, obtained from~\eqref{eq:energy-identities}, is
\begin{equation*}
 \dot\rho=-C\rho+\frac{M-1}{\rho}(U-W)^2.
\end{equation*}
In the present region,
$\rho/q\leq2$, $0\leq(M-1)/\rho\leq1$, and $1/q\leq2/k$.
Also $|C|\leq U(V+W)+U^2$ and $(U-W)^2\leq U^2+W^2$.
Consequently
\begin{equation*}
 \left|\frac{d\rho}{ds}\right|
       \leq4\left[U(V+W)+U^2+\frac{W^2}{k}\right].
\end{equation*}
The time-dependent terms in this bound are integrable uniformly
in the length of the passage. Indeed, $V=ve^s$ and
\eqref{eq:incoming-decay} give
\[
 U(V+W)+U^2+\frac{W^2}{k}
 \leq\bigl[u(v+w)+u^2\bigr]e^{-ks/3}
                         +\frac{w^2}{k}e^{-2s}.
\]
Integration from zero to any current clock value yields
\begin{equation}
 |\rho(s)-k|
 \leq\frac{12}{k}\bigl[u(v+w)+u^2\bigr]+
                  \frac{2w^2}{k}
 \leq\frac{12}{k}\bigl[u(v+w)+u^2+w^2\bigr].
 \label{eq:incoming-integrated-drift}
\end{equation}
The bracket is at most $\varepsilon_0+3\varepsilon_0^2$.
Since $12(\varepsilon_0+3\varepsilon_0^2)<(7/4)^2/200$,
this improves the radius band strictly to~\eqref{eq:incoming-drift}.

We next show that the actual solution reaches the section while
these estimates hold. On~\eqref{eq:incoming-region},
\begin{equation}
 0<D\leq6(k+1)^2,\qquad A=\frac6D\geq\frac1{(k+1)^2}.
 \label{eq:incoming-chart-bound}
\end{equation}
For positivity, use $D\geq3+M^2-2U(V+W)>0$.
For the upper bound, drop the negative cross terms in $D$, use
$M\leq2(k+1)$ and $U,V,W\leq1$, and obtain
$D\leq4(k+1)^2+6\leq6(k+1)^2$.
Thus the projective chart is regular initially. The normalized
solution exists for all positive time by the proof of
Lemma~\ref{lem:forward}, which also applies when a wall is zero.

Continue the initial segment in the closed region with the additional
condition $A\geq1/[2(k+1)^2]$. At an endpoint before $V=1$,
\eqref{eq:incoming-integrated-drift} puts the radius strictly inside
its allowed band, and~\eqref{eq:incoming-phase-band} puts $M$ strictly
above one. The upper faces $U=\varepsilon_0$ and $W=\varepsilon_0$
point inward by~\eqref{eq:incoming-clock-rates}; zero walls are
invariant. Finally~\eqref{eq:incoming-chart-bound} improves the
additional chart condition. Continuity and these strict margins
extend the segment whenever $V<1$.

An indefinitely long segment with $V<1$ is impossible, because
\begin{equation*}
 \frac{ds}{dt}=Aq\geq\frac{k}{2(k+1)^2}.
\end{equation*}
The clock starts at zero and is less than $L$ before arrival.
This proves existence of a first arrival and the original-time
bound in~\eqref{eq:incoming-time}. Strict positivity of $AqV$
proves monotonicity and transversality. Integrating
$d\tau=ds/q$ and using~\eqref{eq:incoming-clock-speed} gives
the projective-time bounds. Substituting $s=L$ into
\eqref{eq:incoming-decay} proves~\eqref{eq:incoming-output}.
The multiplicative equations give positivity of every wall that
was initially positive.

For local regularity, fix one such finite passage. Its flow domain,
positive chart and positive derivative $dV/dt$ persist on the compact
segment for nearby initial points and nearby endpoint times.
The implicit function theorem gives a local $C^2$ solution of the
arrival equation. Since initially $V<1$ and its derivative remains
positive up to that event, this solution is still the first arrival.
Composition with the flow gives the $C^2$ arrival state. This argument
takes place in an ordinary open neighborhood in $\R^4$, so it also
covers zero initial $U$ or $W$.

Finally suppose $k\leq4$. Then $q\leq21/5$, and
\[
 \frac{2(1+C)}q\geq\frac{2(1-\varepsilon_0^2)}{21/5}
                    \geq\frac49.
\]
The weak-wall rate in~\eqref{eq:incoming-clock-rates} improves
to $-13/9$, while the strong-wall rate is at most $-19/12$
because $k\geq7/4$. Integrating to $s=L$ proves
\eqref{eq:incoming-compact-powers}.
\end{proof}

\subsubsection{A finite outgoing segment}

Return now to the frame of the preceding core. Its downward exit is
\begin{equation}
 y_-(R,u,w)=(1-\sqrt{R^2-1},u,1,w),\qquad
                    \frac{31}{8}\leq R\leq6.
 \label{eq:compact-outgoing-entry}
\end{equation}
The interval extends below the reflection threshold $R=4$, providing
a neighborhood in which the returning maps can be differentiated.
Fix a height $0<\eta\leq1/8$. Let $S_\eta$ be the first positive
time at which the old wall $V$ reaches $\eta$, and let
$y_\eta=(M_\eta,U_\eta,\eta,W_\eta)$ denote the state there.
The axis reflection acts in these coordinates by
\[
 \mathsf S(M,U,V,W)=(-M,U,W,V).
\]
Thus $\mathsf S y_\eta$ is an entrance for
Proposition~\ref{prop:incoming-passage} once its walls and radius
lie in the stated range.

\begin{lemma}[The outgoing segment and its reflected entrance]
\label{lem:compact-outgoing-tail}
For each fixed $\eta\in(0,1/8]$ there are $\delta>0$ and $B>0$
such that, on
\begin{equation}
 \frac{31}{8}\leq R\leq6,\qquad |u|,|w|\leq\delta,
 \label{eq:compact-tail-box}
\end{equation}
the first arrival at $V=\eta$ exists, its whole segment lies in the
projective chart, and
\[
 \frac{dV}{dt}<0,\qquad |W|<\frac12
                    \quad\hbox{on }[0,S_\eta].
\]
The time and state are $C^2$ on a neighborhood of this box. There
are positive $C^2$ factors $B_U,B_W$ such that
\begin{equation}
 \mathsf S y_\eta=(-M_\eta,uB_U,wB_W,\eta).
 \label{eq:compact-tail-factors}
\end{equation}
For $j=U,W$ they satisfy
\begin{equation}
 B_j+B_j^{-1}+\|D\log B_j\|+\|D^2\log B_j\|\leq B.
 \label{eq:compact-tail-factor-bounds}
\end{equation}
With $k_\eta=H(-M_\eta-1,W_\eta)$, one has
\begin{gather}
 -M_\eta-1\geq\frac74,\qquad
 \frac74\leq k_\eta\leq4-\frac{\eta^2}{24}<4,
 \label{eq:compact-tail-radius-range}\\
 \left|k_\eta-\left(\sqrt{R^2-\eta^2}-2\right)\right|
       \leq B(|u|+|w|)\leq\frac{\eta^2}{24}.
 \label{eq:compact-tail-radius-error}
\end{gather}
The norms in~\eqref{eq:compact-tail-factor-bounds} are induced by
the maximum norm on the three entrance parameters.
\end{lemma}

\begin{proof}
On the single-wall orbit~\eqref{eq:reference-core-pulse}, with
$\kappa=R$, this segment runs from
$\tau=\operatorname{arcosh}(R)/R$ to
$\tau=\operatorname{arcosh}(R/\eta)/R$. Its endpoint is
\begin{equation*}
 y_\eta(R,0,0)=(1-\sqrt{R^2-\eta^2},0,\eta,0).
\end{equation*}
The reference $V$ is strictly decreasing throughout, its derivative
is negative at the endpoint, and $D>0$. The segment is finite in
original time as well. Smooth dependence and the implicit function
theorem therefore give a $C^2$ first arrival near each $(R,0,0)$.
Negativity of $dV/dt$ on the compact segment ensures that the nearby
arrival is still the first one. It also persists up to the moving
endpoint, as do the chart condition and $|W|<1/2$.

The reference parameter interval is compact. As in
Lemma~\ref{lem:compact-core-regularity}, take a closed neighborhood
inside the open set of these regular first arrivals. The time, state
and their first two derivatives are bounded there. Restricting to a
smaller box~\eqref{eq:compact-tail-box} and applying the mean-value
bound along its wall directions gives
\begin{equation}
 \|y_\eta(R,u,w)-y_\eta(R,0,0)\|\leq B_0(|u|+|w|)
 \label{eq:compact-tail-state-error}
\end{equation}
for some $B_0>0$.

The positive factors can be defined directly from the normalized
wall equations. If $x$ is the normalized initial point associated
with~\eqref{eq:compact-outgoing-entry}, set
\begin{equation}
 B_j=\exp\left(\log A(0)-\log A(S_\eta)
                 +\int_0^{S_\eta}\lambda_{i(j)}(\phi_t x)\dd t\right),
 \qquad i(U)=1,\quad i(W)=3,
 \label{eq:compact-tail-factor-formula}
\end{equation}
where the rates $\lambda_i$ are those in the proof of
Lemma~\ref{lem:forward}. Multiplying the exact normalized wall
formula by $\sqrt3/A(S_\eta)$ gives~\eqref{eq:compact-tail-factors},
including for zero or signed walls. The logarithms of the factors
are $C^2$: the finite moving integral may be written as
$S_\eta\int_0^1\lambda_{i(j)}(\phi_{aS_\eta}x)\dd a$ and
differentiated twice on a neighborhood of the compact segment.
The factors are positive, so compactness bounds their inverses and
the derivatives of their logarithms. This proves
\eqref{eq:compact-tail-factor-bounds} after enlarging $B$.

Put $r_0=\sqrt{R^2-\eta^2}-2$. The reference radius has the bounds
\begin{equation}
 \frac{15}{8}-\frac{8\eta^2}{31}
       \leq r_0\leq4-\frac{\eta^2}{12}.
 \label{eq:compact-tail-reference-range}
\end{equation}
Indeed, with $b=\sqrt{R^2-\eta^2}$,
\[
 R-b=\frac{\eta^2}{R+b},\qquad
 \frac{\eta^2}{2R}\leq R-b\leq\frac{\eta^2}{R},
\]
and $31/8\leq R\leq6$. The state estimate
\eqref{eq:compact-tail-state-error} bounds both
$|(-M_\eta-1)-r_0|$ and $|W_\eta|$ by $B_0(|u|+|w|)$.
For $r_0\geq0$ the norm inequality
\[
 |H(a,b)-r_0|\leq|a-r_0|+|b|
\]
therefore gives $|k_\eta-r_0|\leq2B_0(|u|+|w|)$.
Take $B\geq2B_0$ and then $\delta\leq\eta^2/(48B)$.
Both $k_\eta$ and $-M_\eta-1$ differ from $r_0$ by at most
$\eta^2/24$. Equation~\eqref{eq:compact-tail-reference-range}
and $\eta\leq1/8$ now give~\eqref{eq:compact-tail-radius-range}
and~\eqref{eq:compact-tail-radius-error}. The lower bound on
$-M_\eta-1$ also makes $k_\eta$ a $C^2$ function on a neighborhood
of the box.
\end{proof}

\subsubsection{The actual reflection and its wall loss}

The two segments now fit on one exact orbit. The lower radius bound
in~\eqref{eq:compact-tail-radius-range} permits the incoming passage;
the upper bound gives the fixed powers in
\eqref{eq:incoming-compact-powers}.

\begin{proposition}[Existence and wall decay at bounded radii]
\label{prop:compact-reflection-passage}
Fix $0<\eta\leq\varepsilon_0$. There are $\varepsilon>0$ and $C_\eta>0$
such that, for
\begin{equation}
 \frac{31}{8}\leq R\leq6,\qquad 0<u,w\leq\varepsilon,
 \label{eq:compact-reflection-passage-domain}
\end{equation}
the exact orbit from~\eqref{eq:compact-outgoing-entry} has a first
positive arrival at the old wall $W=1$. Reflecting at that time
gives a state $(M_+,u_+,1,w_+)$ with $M_+>1$. Its time and state,
and hence its core coordinates $\mathcal F=(H(M_+-1,1),u_+,w_+)$,
are locally $C^2$. Moreover,
\begin{equation}
 0<u_+\leq C_\eta u w^{19/12}\leq u,\qquad
 0<w_+\leq C_\eta w^{13/9}\leq w.
 \label{eq:compact-reflection-wall-powers}
\end{equation}
The map and time agree locally with the composition of the two
passages just constructed.
\end{proposition}

\begin{proof}
Let $B$ and $\delta$ be given by
Lemma~\ref{lem:compact-outgoing-tail}. Decrease the input threshold
so that
\[
 \varepsilon\leq\delta,\qquad B\varepsilon\leq\varepsilon_0,
 \qquad B\varepsilon\leq\frac12.
\]
Then the reflected entrance
\[
 y_e=\mathsf S y_\eta=(-M_\eta,uB_U,wB_W,\eta)
\]
has radius $k_\eta\in[7/4,4)$, first coordinate greater than one,
strong wall in $(0,\varepsilon_0]$, growing wall in $(0,1/2]$,
and weak wall equal to $\eta\leq\varepsilon_0$.
Proposition~\ref{prop:incoming-passage} applies. The total time and
the reflected final state are
\begin{equation}
 T=S_\eta+T_{\rm in}(y_e),\qquad
 y_+=\mathcal P(y_e).
 \label{eq:compact-reflection-composition}
\end{equation}
Flow uniqueness and reflection equivariance identify this state with
the reflection of the original orbit at time $T$.

This is the first arrival at the old wall $W=1$. During the first
segment $|W|<1/2$. During the second segment, the same coordinate
is the new $V$ and remains below one until its first arrival.
The final derivative of this coordinate is positive, and
\eqref{eq:incoming-phase-band} gives $M_+>1$.
The two constituent first arrivals remain valid in full
neighborhoods of the given input and of $y_e$. Shrink the input
neighborhood so that its reflected endpoints lie in the latter
neighborhood. The same first-arrival argument applies throughout
this neighborhood, identifying the actual map with
\eqref{eq:compact-reflection-composition}. The $C^2$ assertion
follows by composition. Taking the core radius is $C^2$ as well,
since its final active wall equals one.

The compact incoming powers and $B_U,B_W\leq B$ give
\[
 u_+\leq (uB_U)(wB_W)^{19/12}
          \leq B^{1+19/12}u w^{19/12},\qquad
 w_+\leq\eta(wB_W)^{13/9}
          \leq\eta B^{13/9}w^{13/9}.
\]
Choose $C_\eta=B^{1+19/12}+\eta B^{13/9}$ and reduce
$\varepsilon$ once more so that
\[
 C_\eta\varepsilon^{19/12}\leq1,
 \qquad C_\eta\varepsilon^{4/9}\leq1.
\]
These inequalities prove the two nonincrease statements in
\eqref{eq:compact-reflection-wall-powers}. Positivity follows from
the positive finite factors and the multiplicative equations during
the incoming passage.
\end{proof}

The powers in~\eqref{eq:compact-reflection-wall-powers} quantify
the wall loss accumulated during a possibly long wait at bounded
radius. They will also control the transverse derivatives after
multiplication by the output walls. The radial estimates require
finer information: the incoming drift bound
\eqref{eq:incoming-drift} still contains the fixed height $\eta$.
We therefore next retain the cancellation between the outgoing
segment and the incoming passage in their common radial phase.

\subsection{Phase along the stable boundary}
\label{sec:stable-boundary-phase}

During the incoming passage, the two decaying walls move the shear
coordinate even before the growing wall becomes appreciable. The
endpoint of this boundary motion provides a useful phase. Its level
sets collect boundary orbits approaching the same Kasner state.
We construct this phase directly from the flow, prove its smoothness,
and use it to match the two parts of a bounded-radius connection.
It is an auxiliary coordinate for the connection estimates. Its
comparison with the radius at the next entrance will recover the
observable era phase.

\subsubsection{The limiting Kasner coordinate}

On the invariant boundary $V=0$, write $y=(m,u,w)$. The vector field
in projective time is
\begin{equation}
 f(y)=\left(
 mu^2-(m+1)uw+w^2,\quad
 \frac{1-m^2-w^2+u^2}{2}u,\quad
 -(m+1+uw-u^2)w\right).
 \label{eq:stable-boundary-field}
\end{equation}
Its expression in the original normalized time is
\begin{equation}
 g(y)=\frac6{D(y)}f(y),\qquad
 D(y)=3+m^2+(u-w)^2.
 \label{eq:stable-original-field}
\end{equation}
In particular, the projective denominator is positive throughout this
boundary. Signed walls will be allowed in the construction, so that
the resulting differentiability statements hold in open sets.

\begin{proposition}[The stable phase]
\label{prop:stable-phase-limit}
Fix $c\geq2$, put $K=c+1$, and suppose that
\begin{equation}
 |m-c|\leq\frac1{40},\qquad |u|,|w|\leq\frac1{200}.
 \label{eq:stable-initial-box}
\end{equation}
The solution $(M(t),U(t),W(t))$ of~\eqref{eq:stable-original-field}
exists for all $t\geq0$ and remains in
\begin{equation}
 |M-c|\leq\frac1{10},\qquad |U|,|W|\leq\frac1{100}.
 \label{eq:stable-band}
\end{equation}
There is a limit
\[
 P(m,u,w)=\lim_{t\to\infty}M(t),
 \qquad U(t),W(t)\longrightarrow0.
\]
For every $t\geq0$,
\begin{equation}
 |P(m,u,w)-M(t)|
 \leq\frac8K\bigl(|U(t)|+|W(t)|\bigr)^2.
 \label{eq:stable-phase-tail}
\end{equation}
The value of $P$ is unchanged by restarting this boundary orbit.
In particular, $P(m,0,0)=m$.
\end{proposition}

\begin{proof}
Let $a=(1-M^2-W^2+U^2)/2$ and $b=-(M+1+UW-U^2)$ be the
two wall rates in projective time. Throughout~\eqref{eq:stable-band},
\begin{equation*}
 \frac{5K}{8}\leq M\leq K,\qquad
 \frac aK\leq-\frac K8,\qquad \frac bK\leq-\frac14,
 \qquad D\leq2K^2.
\end{equation*}
These follow by substitution, using $K\geq3$ and the two wall bounds.
Set
\[
 \xi(t)=K\int_0^t\frac6{D(M(r),U(r),W(r))}\dd r.
\]
The multiplicative wall equations give, on any initial interval in
the band,
\begin{equation}
 |U(t)|\leq |u|e^{-K\xi(t)/8},\qquad
 |W(t)|\leq |w|e^{-\xi(t)/4}.
 \label{eq:stable-boundary-decay}
\end{equation}
The first equation of~\eqref{eq:stable-boundary-field} gives
\[
 \left|\frac{dM}{d\xi}\right|
 \leq U^2+2|U||W|+\frac{W^2}K
 \leq (u^2+2|u||w|)e^{-K\xi/8}
       +\frac{w^2}K e^{-\xi/2}.
\]
Integrating proves
\begin{equation*}
 |M(t)-m|\leq\frac8K(|u|+|w|)^2<\frac1{40}.
\end{equation*}
Thus $|M-c|<1/20$ and the wall bounds improve to $1/200$.
Also $A=6/D\geq3/K^2$. To apply continuation in the original
normalized variables, include $A\geq3/(2K^2)$ in the closed
conditions. All conditions improve strictly. The proof of
Lemma~\ref{lem:forward} also covers signed curvature variables:
$|N_i(t)|\leq |N_i(0)|e^t$, and the constraint bounds the shear
using the absolute values of the products $N_iN_j$. Hence the
normalized solution continues for all positive time; the lower
bound for $A$ keeps its projective coordinates regular. The band
therefore holds globally.

We now have $\xi(t)\geq3t/K$, so both walls tend to zero.
The same integral estimate, begun at any time $t_0$, yields
\[
 |M(t)-M(t_0)|
 \leq\frac8K\bigl(|U(t_0)|+|W(t_0)|\bigr)^2,
 \qquad t\geq t_0.
\]
It makes $M(t)$ Cauchy at infinity and proves
\eqref{eq:stable-phase-tail}. Flow uniqueness identifies a
restarted orbit with the time translate of the original one.
Their first coordinates have the same limit. The zero-wall orbit
is constant, giving the last assertion.
\end{proof}

\subsubsection{Smooth dependence of the limiting phase}

The limit must be differentiated with respect to its initial state.
For this purpose we keep $c$, and therefore $K$, fixed and use
\begin{equation}
 Y(s;y)=(M(Ks;y),U(Ks;y),W(Ks;y)),\qquad
 \frac{dY}{ds}=K g(Y).
 \label{eq:stable-fixed-rescaling}
\end{equation}
This is a fixed rescaling of the original time. In particular, varying
$y$ leaves the elapsed original time $Ks$ unchanged.
The preceding decay estimates become
\begin{equation}
 \begin{gathered}
 |Y_u(s)|\leq|u|e^{-3Ks/8},\qquad
 |Y_w(s)|\leq|w|e^{-3s/4},\\
 B(s):=|Y_u(s)|+|Y_w(s)|\leq b_0e^{-s/2},
 \end{gathered}
 \label{eq:stable-rescaled-decay}
\end{equation}
where $b_0=|u|+|w|\leq1/100$.
All norms below are supremum norms and their induced operator norms.
For a direction $h=(h_m,h_u,h_w)$, write $h_s=(h_u,h_w)$.

\begin{lemma}[Differential estimates on the boundary]
\label{lem:stable-differential-coefficients}
On~\eqref{eq:stable-band}, put $\beta=|u|+|w|$ and
$\mathcal A=K Dg(y)$. Then
\begin{align}
 |\mathcal A_{mm}|&\leq64\beta^2,&
 |\mathcal A_{mu}|,|\mathcal A_{mw}|&\leq64\beta,
 \notag\\
 |\mathcal A_{um}|&\leq64|u|,&
 |\mathcal A_{wm}|&\leq64|w|,
 \label{eq:stable-center-coupling}\\
 \mathcal A_{uu}+|\mathcal A_{uw}|&\leq-3K/16,&
 \mathcal A_{ww}+|\mathcal A_{wu}|&\leq-3/8.
 \label{eq:stable-dissipative-rows}
\end{align}
Every full signed row sum of $\mathcal A$ is at most $256\beta$.
Moreover,
\begin{equation}
 \|K D^2g(y)[h,z]\|
 \leq1024\left(\beta\|h\|\|z\|
       +\|h_s\|\|z\|+\|h\|\|z_s\|\right).
 \label{eq:stable-hessian-bound}
\end{equation}
\end{lemma}

\begin{proof}
The polynomial Jacobian is
\[
 Df=\begin{pmatrix}
 u^2-uw&2mu-(m+1)w&-(m+1)u+2w\\
 -mu&(1-m^2-w^2+3u^2)/2&-uw\\
 -w&(2u-w)w&-(m+1+2uw-u^2)
 \end{pmatrix}.
\]
The denominator satisfies $K^2\leq3D$ and $K\leq D$, while
\[
 |f_m/D|\leq\beta^2,\qquad
 |f_u/D|\leq|u|,\qquad |f_w/D|\leq|w|,
 \qquad dD=(2m,2(u-w),2(w-u)).
\]
Insert these bounds into
\begin{equation}
 \mathcal A_{ij}
 =\frac{6K}{D}\left((Df)_{ij}-\frac{f_i}{D}\partial_jD\right).
 \label{eq:stable-jacobian-factor}
\end{equation}
The center row of $Df$ is bounded by
$(\beta^2,2K\beta,2K\beta)$, and its center column below the
diagonal by $(K|u|,|w|)$. This gives
\eqref{eq:stable-center-coupling}.
For the stable rows, direct substitution in the displayed matrix gives
\[
 (Df)_{uu}+|(Df)_{uw}|+4\beta^2\leq-K^2/16,
 \qquad
 (Df)_{ww}+|(Df)_{wu}|+4\beta^2\leq-K/8.
\]
The two rational corrections in each stable row of
\eqref{eq:stable-jacobian-factor} contribute at most $4\beta^2$
inside the parentheses. Since $D\leq2K^2$, this proves
\eqref{eq:stable-dissipative-rows}. Both stable row sums are at most
$-1/4$. Adding the center column, and using $\beta\leq1$, proves
the bound for the full rows.

To estimate the Hessian, retain the distinction between center and
stable directions. Differentiating the matrix above gives
\[
 \|D^2f[h,z]\|\leq12K\|h\|\|z\|,
 \qquad
 D^2f[(h_m,0,0),(z_m,0,0)]=(0,-u h_mz_m,0).
\]
For the first bound, the sums of the absolute coefficient bounds in
the three rows are at most $12K$, $9K$, and $10K$, respectively.
Splitting each direction into its center and stable parts therefore
gives, with
\[
 R_0=\beta\|h\|\|z\|,\qquad
 S_0=\|h_s\|\|z\|+\|h\|\|z_s\|,
\]
the sharper bound $\|D^2f[h,z]\|\leq R_0+12K S_0$.
We also have
\begin{gather*}
 \|g\|\leq6\beta,\qquad
 |dD[h]|\leq6K\|h\|,\qquad
 |D^2D[h,z]|\leq10\|h\|\|z\|,\\
 \|\mathcal A h\|\leq64\beta\|h\|+36K\|h_s\|.
\end{gather*}
Here $D^2D[h,z]=2h_mz_m+2(h_u-h_w)(z_u-z_w)$.
For the last bound, the center column is controlled by
\eqref{eq:stable-center-coupling}; each wall column of $Dg$ is
bounded by $18$, using $|(Df)_{ij}|\leq2D$ for $j=u,w$ in
\eqref{eq:stable-jacobian-factor}.

Twice differentiating the product identity $D(y)g(y)=6f(y)$ gives
\begin{equation}
\begin{split}
 K D^2g[h,z]={}&\frac{6K}{D}D^2f[h,z]
 -\frac{dD[h]}D\mathcal A z
 -\frac{dD[z]}D\mathcal A h
 -\frac{D^2D[h,z]}D K g.
\end{split}
\label{eq:stable-hessian-factor}
\end{equation}
Using $K/D\leq1$ and $K^2/D\leq3$, the four terms are bounded by
\begin{gather*}
 6R_0+216S_0,\qquad
 384R_0+648\|h\|\|z_s\|,\\
 384R_0+648\|h_s\|\|z\|,\qquad 60R_0.
\end{gather*}
Their sum is at most $834R_0+864S_0$, which proves
\eqref{eq:stable-hessian-bound}.
\end{proof}

\begin{proposition}[Regularity of the stable phase]
\label{prop:stable-phase-regularity}
The function $P$ is $C^2$ on each open box
\[
 \Omega_c=\{(m,u,w):|m-c|<1/40,\ |u|,|w|<1/200\},
 \qquad c\geq2.
\]
Set $b_0=|u|+|w|$ and $E=e^{512b_0}$. On this box,
\begin{align}
 |DP(y)h-h_m|
 &\leq256b_0\|h_s\|+66000b_0^2E\|h\|,
 \label{eq:stable-phase-differential}\\
 \|D^2P(y)\|&\leq40000E^3.
 \label{eq:stable-phase-hessian}
\end{align}
For $m\geq2$, we also have $DP(y)f(y)=0$ and
$DP(m,0,0)h=h_m$.
\end{proposition}

\begin{proof}
Every finite-time map in~\eqref{eq:stable-fixed-rescaling} is $C^2$.
Write $J_h(s)=D_yY(s;y)h$. Its variational equation is
\[
 J_h'=\mathcal A(Y)J_h,\qquad J_h(0)=h.
\]
The signed row comparison used in
Lemma~\ref{lem:core-variation-growth}, together with
\eqref{eq:stable-rescaled-decay}, yields
\begin{equation}
 \|J_h(s)\|\leq
 \exp\left(\int_0^s256b_0e^{-r/2}\dd r\right)\|h\|
 \leq E\|h\|.
 \label{eq:stable-first-growth}
\end{equation}
The stable block has row sums at most $-1/4$. Its forcing by the
center component has norm at most $64b_0E\|h\|e^{-s/2}$.
Multiplying by $e^{s/4}$ and integrating gives
\begin{equation}
 \|(J_h(s))_s\|
 \leq\bigl(\|h_s\|+256b_0E\|h\|\bigr)e^{-s/4}
 \leq4E\|h\|e^{-s/4}.
 \label{eq:stable-first-decay}
\end{equation}
In the center row, keep the amplitudes in
\eqref{eq:stable-center-coupling}. They give
\[
 |(J_h)_m'|\leq64B^2|(J_h)_m|+128B\|(J_h)_s\|
 \leq Q_1(y,h)e^{-s/2},
\]
where
\[
 Q_1(y,h)=128b_0\|h_s\|+33000b_0^2E\|h\|.
\]
Consequently, for $t\geq a\geq0$,
\begin{equation}
 |(J_h(t))_m-(J_h(a))_m|
 \leq2Q_1(y,h)e^{-a/2}.
 \label{eq:stable-first-tail}
\end{equation}
Since $b_0\leq1/100$ and $E<e^6$, the linear maps
$D_yY_m(s;y)$ converge uniformly on $\Omega_c$ in operator norm.

We next control their derivatives. Put
$H_{h,z}(s)=D_y^2Y(s;y)[h,z]$. Differentiating the flow equation
once more gives
\[
 H_{h,z}'=\mathcal A(Y)H_{h,z}
             +K D^2g(Y)[J_h,J_z],\qquad H_{h,z}(0)=0.
\]
By~\eqref{eq:stable-hessian-bound},
\eqref{eq:stable-first-growth}, and
\eqref{eq:stable-first-decay}, its forcing obeys
\begin{equation}
 \|K D^2g(Y)[J_h,J_z]\|
 \leq10000E^2\|h\|\|z\|e^{-s/4}.
 \label{eq:stable-second-forcing}
\end{equation}
The three terms in~\eqref{eq:stable-hessian-bound} contribute at most
$E^2$, $4E^2$, and $4E^2$, respectively, after removal of the common
factor $\|h\|\|z\|e^{-s/4}$. Since $9\cdot1024<10000$, this proves
the forcing bound.
The homogeneous growth on every subinterval is at most $E$.
The forced signed row estimate therefore gives
\begin{equation}
 \|H_{h,z}(s)\|\leq40000E^3\|h\|\|z\|.
 \label{eq:stable-second-growth}
\end{equation}
The center row has absolute row sum at most $192B$. Combining
this with~\eqref{eq:stable-second-forcing} yields
\[
 |(H_{h,z})_m'|
 \leq Q_2(y)\|h\|\|z\|e^{-s/4},\qquad
 Q_2(y)=192b_0(40000E^3)+10000E^2.
\]
Thus
\begin{equation*}
 |(H_{h,z}(t))_m-(H_{h,z}(a))_m|
 \leq4Q_2(y)\|h\|\|z\|e^{-a/4}.
\end{equation*}
The second derivatives of $Y_m(s;\cdot)$ also converge uniformly
on $\Omega_c$.

These uniform limits identify the derivatives of the limiting phase.
Take the finite-time functions
$F_n(y)=Y_m(n;y)$ and let $L_1$ be the uniform limit of $DF_n$.
For a line segment in the convex box $\Omega_c$,
\[
 F_n(z)-F_n(y)=\int_0^1
 DF_n(y+\theta(z-y))(z-y)\dd\theta.
\]
Pass to the limit using $F_n\to P$ and uniform convergence of
$DF_n$. The resulting identity and continuity of $L_1$ imply
$DP=L_1$. Apply the same argument to the operator-valued functions
$DF_n$ and their uniformly convergent derivatives $D^2F_n$.
It follows that $DP$ is $C^1$ and that its derivative is the second
limit. Taking $a=0$ in~\eqref{eq:stable-first-tail} proves
\eqref{eq:stable-phase-differential};
\eqref{eq:stable-second-growth} proves
\eqref{eq:stable-phase-hessian}.

At an interior point the boundary orbit remains in $\Omega_c$
for sufficiently small positive time. Differentiate the invariance
from Proposition~\ref{prop:stable-phase-limit} at time zero.
This gives $DP(y)g(y)=0$, and hence $DP(y)f(y)=0$.
The zero-wall differential follows from
\eqref{eq:stable-phase-differential} with $b_0=0$.
\end{proof}

\subsubsection{The phase formula and its wall dependence}

The stable phase has a useful approximation in which the weak wall
is kept exactly. Define
\begin{equation}
 P_0(m,u,w)=H(m+1,w)-1
       +\frac{m}{m^2-1}u^2-\frac2{m+1}uw.
 \label{eq:stable-corrected-phase}
\end{equation}
The first term is the endpoint phase on the plane $u=0$.
The two quadratic corrections cancel the leading motion produced
by the strong wall.

\begin{proposition}[Boundary phase expansion]
\label{prop:stable-phase-expansion}
Under~\eqref{eq:stable-initial-box},
\begin{equation}
 |P(m,u,w)-P_0(m,u,w)|
 \leq\frac{1024}{K^3}|u|(|u|+|w|)^3.
 \label{eq:stable-quartic-remainder}
\end{equation}
In particular,
\begin{equation}
 P(m,0,w)=H(m+1,w)-1.
 \label{eq:stable-weak-phase}
\end{equation}
\end{proposition}

\begin{proof}
Put $\ell=m+1$, $d=m^2-1$, and $\sigma=H(m+1,w)$.
Differentiation along~\eqref{eq:stable-boundary-field} gives
\begin{equation}
 DP_0 f=r_4u^4+r_3u^3w+r_2u^2w^2+r_1uw^3,
 \label{eq:stable-quartic-identity}
\end{equation}
where
\begin{align*}
 r_4&=-\frac{2m}{d^2},&
 r_3&=\frac{2(3m-1)}{d^2},\\
 r_2&=-\frac{m^2+1}{d^2}-\frac m d
              +\frac{\sigma+1}{\sigma(\sigma+\ell)},&
 r_1&=\frac2{\ell^2}+\frac1\ell-\frac1{\sigma+\ell}.
\end{align*}
To see the cancellation, first differentiate $\sigma$:
\[
 D\sigma f=m u^2-(m+1)uw
       +\frac{\sigma+1}{\sigma(\sigma+\ell)}u^2w^2
       -\frac1{\sigma+\ell}uw^3.
\]
This uses $\sigma-\ell=w^2/(\sigma+\ell)$ and
$1-\ell/\sigma=w^2/[\sigma(\sigma+\ell)]$.
The derivatives of the two rational quadratic terms in
\eqref{eq:stable-corrected-phase} cancel the first two terms
and give~\eqref{eq:stable-quartic-identity}.

For $m\geq3/2$, the inequalities
\[
 \frac1d\leq\frac2\ell,\qquad
 \frac m d\leq\frac3\ell,\qquad
 \frac{m^2+1}d\leq3,\qquad \sigma\geq\ell
\]
bound $|r_4|,|r_3|,|r_2|,|r_1|$ by
$12/\ell,36/\ell,11/\ell,4/\ell$, respectively.
All four are therefore at most $64/\ell$.
On~\eqref{eq:stable-band}, $\ell\geq K/2$, and hence
\[
 |DP_0 f|\leq\frac{128}K |u|(|u|+|w|)^3.
\]
Along the boundary orbit, the sum of the wall magnitudes does not
increase, while~\eqref{eq:stable-boundary-decay} retains the
faster factor $|U|\leq|u|e^{-K\xi/8}$. Since
$d\xi=K A\dd t$, integration gives
\begin{align*}
 &|P_0(M(t),U(t),W(t))-P_0(m,u,w)|\\
 &\qquad\leq\frac{128}{K^2}|u|(|u|+|w|)^3
             \int_0^{\xi(t)}e^{-Kx/8}\dd x
 \leq\frac{1024}{K^3}|u|(|u|+|w|)^3.
\end{align*}
As $t\to\infty$, the left-hand phase converges to
$P_0(P(m,u,w),0,0)=P(m,u,w)$. This proves
\eqref{eq:stable-quartic-remainder}; setting $u=0$ proves
\eqref{eq:stable-weak-phase}.
\end{proof}

Extend $P$ to four coordinates by ignoring $V$, and define
\begin{equation}
 \widehat\rho(M,U,V,W)=H(P(M,U,W)-1,V).
 \label{eq:stable-entrance-radius}
\end{equation}
For $M\geq2$ and $|U|,|W|<1/200$, the stable phase is $C^2$.
Its boundary invariance removes all terms without an active wall
from its derivative along the full projective field:
\begin{equation}
 \dot P
 =UV\bigl((1-M)P_M+W(P_U-P_W)\bigr)
       -V^2\bigl(P_M+(U/2)P_U\bigr).
 \label{eq:stable-active-phase-rate}
\end{equation}
Indeed, subtract the boundary field~\eqref{eq:stable-boundary-field}
from the $M,U,W$ components of~\eqref{eq:projective-flow}.
The differences are
\[
 (-V^2+(1-M)UV,\quad UVW-UV^2/2,\quad-UVW).
\]
Applying $DP$ and using $DPf=0$ proves
\eqref{eq:stable-active-phase-rate}. For $V>0$ the radial differential is
\begin{equation}
 D\widehat\rho[h]
 =\frac{(P-1)DP[h_M,h_U,h_W]+Vh_V}{\widehat\rho}.
 \label{eq:stable-entrance-differential}
\end{equation}
The same formula applies whenever the defining radicand is positive.

Recall the finite outgoing endpoint
$y_\eta=(M_\eta,U_\eta,\eta,W_\eta)$ from
Lemma~\ref{lem:compact-outgoing-tail}. Its reflected entrance is
$(-M_\eta,U_\eta,W_\eta,\eta)$. We associate to this endpoint
the phase
\begin{equation}
 F_\eta(R,u,w)
 =H\bigl(P(-M_\eta,U_\eta,\eta)-1,W_\eta\bigr).
 \label{eq:compact-finite-phase}
\end{equation}

\begin{proposition}[Cancellation of the fixed section height]
\label{prop:compact-reference-phase}
Fix $0<\eta\leq10^{-4}$. On a signed neighborhood of
$[31/8,6]\times\{(0,0)\}$, the function $F_\eta$ is $C^2$.
There are $\delta>0$ and $C_\eta<\infty$ such that, for
$R\in[31/8,6]$ and $|u|,|w|\leq\delta$,
\begin{equation}
 |F_\eta|+\|DF_\eta\|+\|D^2F_\eta\|\leq C_\eta.
 \label{eq:compact-finite-phase-bounds}
\end{equation}
On the reference line,
\begin{equation}
 F_\eta(R,0,0)=R-2,\qquad
 \partial_R F_\eta(R,0,0)=1.
 \label{eq:compact-reference-phase}
\end{equation}
\end{proposition}

\begin{proof}
For $u=w=0$, the reflected finite endpoint is
\[
 (\sqrt{R^2-\eta^2}-1,0,0,\eta).
\]
Its first coordinate is greater than two, even for $R\geq7/2$.
By~\eqref{eq:stable-weak-phase},
\[
 P(\sqrt{R^2-\eta^2}-1,0,\eta)
 =H(\sqrt{R^2-\eta^2},\eta)-1=R-1.
\]
Substitution in~\eqref{eq:compact-finite-phase} gives $F_\eta=R-2$.
The finite endpoint is $C^2$ in a full neighborhood, as established
in Lemma~\ref{lem:compact-outgoing-tail}. At each reference point
the composition defining $P$ lies in its $C^2$ domain, and the
radicand defining $F_\eta$ equals $(R-2)^2>0$. The composition is
therefore $C^2$ locally. Compactness of the reference segment
provides a uniform signed neighborhood and a bound for its first
two derivatives, proving~\eqref{eq:compact-finite-phase-bounds}.
The reference identity holds on an open interval around every
$R\in[31/8,6]$, so it may be differentiated there.
\end{proof}

The ordinary reflected radius at the finite endpoint is
$\sqrt{R^2-\eta^2}-2$ on the reference line.
Following the stable boundary to its Kasner endpoint replaces this
quantity by exactly $R-2$. Thus the fixed section height has been
absorbed into the phase before the incoming passage is estimated.
The factors $UV$ and $V^2$ in~\eqref{eq:stable-active-phase-rate}
will allow the remaining phase change to be integrated as the
active wall grows.

We first compute the differential of $P$ on the weak-wall plane.
The transverse derivative on this plane contributes to the linear
response of the outgoing phase.

\begin{lemma}[The weak-wall differential]
\label{lem:stable-weak-differential}
If $m\geq2$ and $|w|<1/200$, then, for every direction
$h=(h_m,h_u,h_w)$,
\begin{equation}
 DP(m,0,w)h
 =\frac{(m+1)h_m+w(h_w-2h_u)}{H(m+1,w)}.
 \label{eq:stable-weak-differential}
\end{equation}
\end{lemma}

\begin{proof}
Use the fixed rescaling~\eqref{eq:stable-fixed-rescaling}, with
$c=m$, and let $Y(s)=(M(s),0,W(s))$ be the orbit from $(m,0,w)$.
For its initial variation $J(s)=D_yY(s;y)h$, consider
\begin{equation*}
 L(s)=(M(s)+1)J_m(s)+W(s)\bigl(J_w(s)-2J_u(s)\bigr).
\end{equation*}
This quantity is constant. To verify it, put
$\ell=(m+1,-2w,w)$ on $u=0$. The boundary field and its
Jacobian there are
\[
 f=(w^2,0,-(m+1)w),\qquad
 Df=\begin{pmatrix}
 0&-(m+1)w&2w\\
 0&(1-m^2-w^2)/2&0\\
 -w&-w^2&-(m+1)
 \end{pmatrix}.
\]
Along this field,
\[
 \dot\ell=(w^2,2(m+1)w,-(m+1)w),\qquad
 \dot\ell+\ell Df=0,\qquad \ell f=0.
\]
The derivative of $g=Af$ is $Dg=A Df+f\,dA$.
The last identity removes the $dA$ term, so the same conservation
holds for the original flow and for its fixed rescaling. Thus
\[
 L(s)=L(0)=(m+1)h_m+w(h_w-2h_u).
\]
As $s\to\infty$, $M(s)\to P(m,0,w)$, $W(s)\to0$,
and $J_m(s)\to DP(m,0,w)h$. The whole variation is bounded by
\eqref{eq:stable-first-growth}, so both products with $W(s)$
vanish. Consequently
\[
 (P(m,0,w)+1)DP(m,0,w)h=(m+1)h_m+w(h_w-2h_u).
\]
Now use~\eqref{eq:stable-weak-phase}, whose right-hand norm is
strictly positive.
\end{proof}

The term $-2wh_u$ in~\eqref{eq:stable-weak-differential} measures
the response to a strong wall introduced transversely to the
weak-wall plane. A related linear invariant carries this response
through the finite outgoing segment.

\begin{proposition}[Strong-wall response of the finite phase]
\label{prop:finite-phase-strong-response}
For $R\in[31/8,6]$ and $0<\eta\leq10^{-4}$,
\begin{equation}
 \partial_u F_\eta(R,0,0)=-\frac2R.
 \label{eq:finite-phase-strong-response}
\end{equation}
\end{proposition}

\begin{proof}
Write $X$ for the full projective vector field in
\eqref{eq:projective-flow}, and let
$Z(\tau)=(M(\tau),0,V(\tau),0)$ be the reference pulse
\eqref{eq:reference-core-pulse} with radius $R$.
An initial-state variation of the original flow, evaluated at the
original times corresponding to this pulse, satisfies
\begin{equation}
 \dot\xi=DX(Z)\xi+a(\tau)X(Z),\qquad
 a(\tau)=-\frac{dD(Z)\xi}{D(Z)}.
 \label{eq:finite-reference-clock-variation}
\end{equation}
Indeed, the original field is $AX$, and multiplication of its
variational equation by $dt/d\tau=1/A$ gives
$DX\xi+(dA\xi/A)X$. Since $A=6/D$, this is
\eqref{eq:finite-reference-clock-variation}.

For every such variation,
\begin{equation*}
 I(\tau)=(M-1)\xi_M+V\xi_V-2V\xi_U
\end{equation*}
is constant. The coefficient row is
$\lambda=(M-1,-2V,V,0)$. On the reference pulse,
\[
 \dot M=-V^2,\qquad \dot V=(M-1)V,
 \qquad \dot\lambda+\lambda DX=0,\qquad \lambda X=0.
\]
The two row identities follow by differentiating
\eqref{eq:projective-flow} at $U=W=0$. They imply $\dot I=0$
even with the tangent forcing in
\eqref{eq:finite-reference-clock-variation}.

Vary $u$ in the downward entry
$y_-(R,u,0)=(1-\sqrt{R^2-1},u,1,0)$, keeping $R$ fixed.
The initial variation is $e_U=(0,1,0,0)$, so $I=-2$.
Let
\[
 z=y_\eta(R,0,0),\qquad
 v=\partial_u y_\eta(R,0,0)
\]
be the actual endpoint and its derivative. The latter is the
fixed-time variation plus $\partial_u S_\eta$ times the original
vector field at $z$. Since $\lambda X=0$, this endpoint correction
also disappears from the invariant. We obtain
\begin{equation*}
 (z_M-1)v_M+\eta(v_V-2v_U)=-2.
\end{equation*}

The stable point after reflection is $(-z_M,0,\eta)$.
Its variation is $(-v_M,v_U,v_V)$.
Let $q$ be the derivative of $P$ in this direction.
Lemma~\ref{lem:stable-weak-differential} gives
\[
 \bigl(P(-z_M,0,\eta)+1\bigr)q
 =(z_M-1)v_M+\eta(v_V-2v_U)=-2.
\]
The reference value is $P=R-1$, so $q=-2/R$.
Finally $F_\eta=H(P-1,W_\eta)$, with $W_\eta=0$ and
$P-1=R-2>0$ at this endpoint. Differentiating this norm gives
$\partial_u F_\eta=q$, as asserted.
\end{proof}

On the plane $u=0$, the energy of the outgoing segment changes
quadratically in the initial weak wall. Retaining this factor through
the two radial norms will also control the radial derivative.

For $Y=(R,u,w)$ in a neighborhood of the reference segment, let
$b_W(Y,t)$ be the positive wall factor from
\eqref{eq:compact-tail-factor-formula}, with $S_\eta$ replaced by
$t$. Thus
\[
 W(t;Y)=w b_W(Y,t),\qquad b_W(Y,S_\eta(Y))=B_W(Y).
\]
The factor is jointly $C^2$ in $Y$ and $t$ around the finite
orbit segment. Define
\begin{align}
 r_\eta(Y)&=H(M_\eta(Y)-1,\eta),\notag\\
 I_\eta(Y)&=\int_0^{S_\eta(Y)}
       2A(t;Y)(M(t;Y)-1)b_W(Y,t)^2\dd t,\notag\\
 Q_\eta(Y)&=
 \frac{I_\eta(Y)\left(1-\dfrac4{r_\eta(Y)+R}\right)+B_W(Y)^2}
      {F_\eta(Y)+R-2}.
 \label{eq:finite-weak-coefficient}
\end{align}
All three functions are $C^2$ on a sufficiently small signed
neighborhood. For $r_\eta$ the radicand is positive because
$\eta>0$. For $I_\eta$, write the moving integral over $[0,1]$
and differentiate the finite flow and wall factor twice. The two
denominators in $Q_\eta$ are positive near the reference line,
where $r_\eta=R$ and $F_\eta=R-2$.

\begin{lemma}[Quadratic weak-wall factorization]
\label{lem:finite-weak-factorization}
After reducing the signed neighborhood if necessary,
\begin{equation}
 F_\eta(R,0,w)=R-2+w^2Q_\eta(R,0,w).
 \label{eq:finite-weak-factorization}
\end{equation}
In particular, $\partial_w F_\eta(R,0,0)=0$. There are
$\delta>0$ and $B_\eta>0$ such that
\begin{equation}
 |\partial_R F_\eta(R,0,w)-1|\leq B_\eta w^2
 \quad\text{for }31/8\leq R\leq6,\quad |w|\leq\delta.
 \label{eq:finite-weak-radial-bound}
\end{equation}
\end{lemma}

\begin{proof}
The plane $U=0$ is invariant. On it,
\eqref{eq:energy-identities} in original time gives
\[
 \frac d{dt}\bigl((M-1)^2+V^2\bigr)
       =2A(M-1)W^2.
\]
Substitute $W=w b_W$ and integrate from the downward core exit
to $V=\eta$. The initial energy is $R^2$, so
\begin{equation}
 r_\eta^2=R^2+w^2I_\eta.
 \label{eq:finite-weak-energy}
\end{equation}
At the reflected endpoint, the exact weak-wall formula
\eqref{eq:stable-weak-phase} gives
\[
 P(-M_\eta,0,\eta)=r_\eta-1,
 \qquad F_\eta^2=(r_\eta-2)^2+w^2B_W^2.
\]
Here the neighborhood has been chosen so that $-M_\eta>2$.
Rationalizing~\eqref{eq:finite-weak-energy} first yields
$r_\eta-R=w^2I_\eta/(r_\eta+R)$. Hence
\begin{align*}
 \bigl(F_\eta-(R-2)\bigr)\bigl(F_\eta+R-2\bigr)
 &=r_\eta^2-R^2-4(r_\eta-R)+w^2B_W^2\\
 &=w^2\left[I_\eta\left(1-\frac4{r_\eta+R}\right)+B_W^2\right].
\end{align*}
Division by $F_\eta+R-2$ proves
\eqref{eq:finite-weak-factorization}.

This identity holds on an open neighborhood in the two variables
$(R,w)$, so both of its partial derivatives can be taken there.
The $w$ derivative vanishes at $w=0$, and
\[
 \partial_R F_\eta(R,0,w)
       =1+w^2\partial_R Q_\eta(R,0,w).
\]
The derivative of $Q_\eta$ is continuous. Compactness of the
reference segment provides a common closed strip on which it is
bounded, giving~\eqref{eq:finite-weak-radial-bound}.
\end{proof}

We can now gather the finite phase estimates in the form needed for
the incoming passage. In particular, the weak-wall square survives
radial differentiation.

\begin{proposition}[Expansion of the finite outgoing phase]
\label{prop:finite-phase-expansion}
Fix $0<\eta\leq10^{-4}$. There are $\delta>0$ and $C_\eta>0$
such that, for
\[
 31/8\leq R\leq6,\qquad |u|,|w|\leq\delta,
\]
the same finite outgoing map is defined and $F_\eta$ is $C^2$.
With $b=|u|+|w|$,
\begin{align}
 \left|F_\eta(R,u,w)-\left(R-2-\frac{2u}{R}\right)\right|
       &\leq C_\eta b^2,\label{eq:finite-phase-expansion}\\
 |\partial_R F_\eta(R,u,w)-1|
       &\leq C_\eta(|u|+w^2),\label{eq:finite-phase-radial-bound}\\
 \left|\partial_u F_\eta(R,u,w)+\frac2R\right|
       +|\partial_w F_\eta(R,u,w)|
       &\leq C_\eta b.\label{eq:finite-phase-wall-bound}
\end{align}
\end{proposition}

\begin{proof}
Choose a closed convex box contained in the common signed
neighborhood of the preceding results. Let $A_\eta$ bound
$\|D^2F_\eta\|$ on this box. The derivative is then Lipschitz:
\begin{equation}
 \|DF_\eta(Y)-DF_\eta(Z)\|\leq A_\eta\|Y-Z\|.
 \label{eq:finite-phase-gradient-lipschitz}
\end{equation}
The reference value and all three partial derivatives have now
been computed:
\[
 F_\eta(R,0,0)=R-2,\qquad
 DF_\eta(R,0,0)=(1,-2/R,0).
\]
Set $Z=(R,0,0)$ and $Y=(R,u,w)$. Applying
\eqref{eq:finite-phase-gradient-lipschitz} to the unit wall
directions proves~\eqref{eq:finite-phase-wall-bound} with
constant $2A_\eta$. To obtain the value estimate, subtract the
linear functional $DF_\eta(Z)$ from $F_\eta$. Its derivative
at any point of the segment from $Z$ to $Y$ has norm at most
$A_\eta\|Y-Z\|$. The mean-value bound therefore gives
\[
 |F_\eta(Y)-F_\eta(Z)-DF_\eta(Z)(Y-Z)|
       \leq A_\eta\|Y-Z\|^2\leq A_\eta b^2,
\]
which is~\eqref{eq:finite-phase-expansion}.

For the radial derivative, compare instead with
$Z_w=(R,0,w)$. The distance to this point is $|u|$, so
\eqref{eq:finite-phase-gradient-lipschitz} and
\eqref{eq:finite-weak-radial-bound} give
\[
 |\partial_R F_\eta(Y)-1|
       \leq A_\eta|u|+B_\eta w^2.
\]
Taking $C_\eta=2A_\eta+B_\eta+1$ proves all three estimates.
\end{proof}

The coefficient $-2/R$ is independent of the section height.
On $u=0$, the weak wall contributes only at quadratic order to the
phase and its radial derivative. These are properties of the finite
outgoing phase. Its comparison with the radius at the next core
will use~\eqref{eq:stable-active-phase-rate} during the intervening
growth of $V$.

\subsection{Differential bounds for the stable phase}
\label{sec:stable-phase-derivatives}

The finite outgoing segment has now been matched to the stable phase.
To follow that phase through the incoming segment, we need its response
to both shear and wall variations. These responses have different
orders in the wall amplitudes. They also become smaller as the Kasner
parameter increases. The following estimates retain both effects.
Here $D_s$ denotes differentiation in the two wall coordinates $(u,w)$,
with their supremum norm.

\begin{proposition}[Refined phase derivatives]
\label{prop:stable-refined-derivatives}
There is a universal constant $C>0$ such that, for
$m\geq2$, $|u|,|w|<1/200$, $\ell=m+1$, and $b=|u|+|w|$,
\begin{align}
 |P_m-1|&\leq C\frac{b^2}{\ell^2},&
 \|D_sP\|&\leq C\frac b\ell,
 \label{eq:stable-refined-first}\\
 |P_{mm}|&\leq C\frac{b^2}{\ell^3},&
 \|D_sP_m\|&\leq C\frac b{\ell^2},&
 \|D_s^2P\|&\leq\frac C\ell.
 \label{eq:stable-refined-second}
\end{align}
All derivatives are evaluated at $(m,u,w)$.
\end{proposition}

We prove the proposition by differentiating the residual integral for
$P-P_0$. The strong wall in that residual decays on the scale $K^{-1}$
of the rescaled time~\eqref{eq:stable-fixed-rescaling}. Its first two
variations retain this decay, which supplies an additional factor
$K^{-1}$ after integration. Throughout this subsection, $C$ denotes a
positive universal constant whose value may increase between estimates.

\subsubsection{Variations retaining the wall amplitudes}

Fix $c\geq2$, put $K=c+1$, and take $y=(m,u,w)\in\Omega_c$.
As in the preceding subsection, $K$ is fixed when the initial state varies.
Write $Y(s)=Y(s;y)$, $J_h(s)=D_yY(s;y)h$, and
$H_{h,z}(s)=D_y^2Y(s;y)[h,z]$. For $b=|u|+|w|$ define
\begin{align*}
 \omega_b(h)&=b\|h\|+\|h_s\|,\\
 \nu_b(h,z)&=b\|h\|\|z\|
       +\|h_s\|\|z\|+\|h\|\|z_s\|.
\end{align*}
The first expression records that a pure shear variation forces the
walls only through their existing amplitudes. The elementary relation
\begin{equation}
 b\nu_b(h,z)\leq\omega_b(h)\omega_b(z)
 \label{eq:stable-input-product}
\end{equation}
will preserve that distinction in the second derivative of the residual.

\begin{lemma}[Weighted boundary variations]
\label{lem:stable-weighted-variations}
For every $s\geq0$ and all directions $h,z$,
\begin{align}
 \|J_h(s)\|&\leq C\|h\|,&
 \|(J_h(s))_s\|&\leq C\omega_b(h)e^{-s/4},
 \label{eq:stable-weighted-first}\\
 |(J_h(s))_u|&\leq C\omega_b(h)e^{-3Ks/16},
 \label{eq:stable-fast-first}\\
 \|H_{h,z}(s)\|&\leq C\nu_b(h,z),&
 |(H_{h,z}(s))_u|&\leq\frac C K\nu_b(h,z)e^{-3Ks/32}.
 \label{eq:stable-weighted-second}
\end{align}
\end{lemma}

\begin{proof}
Set $E=e^{512b}\leq e^6$. The two bounds in
\eqref{eq:stable-weighted-first} follow directly from
\eqref{eq:stable-first-growth} and~\eqref{eq:stable-first-decay}.
To retain the faster decay of the strong component, use its scalar
variational equation. On~\eqref{eq:stable-band}, the Jacobian
formula~\eqref{eq:stable-jacobian-factor} gives
\begin{equation}
 \mathcal A_{uu}\leq-\frac{3K}{16},\qquad
 |\mathcal A_{uw}|\leq18|u|(|u|+|w|),\qquad
 |\mathcal A_{um}v_m+\mathcal A_{uw}v_w|
       \leq96|u|\|v\|.
 \label{eq:stable-strong-row}
\end{equation}
The second inequality uses the factor $u$ in both
$(Df)_{uw}=-uw$ and $f_u$; the last also uses
\eqref{eq:stable-center-coupling}.
Thus the forcing of $(J_h)_u$ has magnitude at most
$96|u|E\|h\|e^{-3Ks/8}$. Scalar comparison yields
\begin{equation}
 |(J_h(s))_u|
 \leq\left(|h_u|+\frac{512}{K}|u|E\|h\|\right)e^{-3Ks/16}.
 \label{eq:stable-strong-first-explicit}
\end{equation}
Since $|u|\leq b$ and $K\geq3$, this proves
\eqref{eq:stable-fast-first}.

For the full second variation, first suppose that $h_s=z_s=0$.
The stable first variations in~\eqref{eq:stable-first-decay} then
carry the factor $b$. Substitution in
\eqref{eq:stable-hessian-bound}, using
$|Y_u|+|Y_w|\leq b e^{-s/2}$, bounds the second-order forcing by
\[
 \|K D^2g(Y)[J_h,J_z]\|
       \leq CbE^2\|h\|\|z\|e^{-s/4}.
\]
The homogeneous growth on every subinterval is at most $E$, and
$H_{h,z}(0)=0$. Integration therefore gives
$\|H_{h,z}\|\leq CbE^3\|h\|\|z\|$ for these two center inputs.
For general inputs, decompose $h=h_c+h_s^0$ and $z=z_c+z_s^0$,
where the superscript denotes inclusion of the stable pair in
$\R^3$. Bilinearity gives
\[
 H_{h,z}=H_{h_c,z_c}+H_{h_s^0,z}+H_{h_c,z_s^0}.
\]
Apply the improved bound to the first term and
\eqref{eq:stable-second-growth} to the other two. This proves
the first bound in~\eqref{eq:stable-weighted-second}.

The strong component of the Hessian has more structure than its
full norm. Put $\beta=|u|+|w|$. On the same band,
\begin{equation}
\begin{split}
 |(K D^2g(y)[h,z])_u|\leq C\bigl(&|u|\|h\|\|z\|
       +|h_m||z_u|+|h_u||z_m|\\
       &+\beta(|h_u|\|z\|+\|h\||z_u|)\bigr).
\end{split}
\label{eq:stable-strong-hessian-structure}
\end{equation}
For completeness, its polynomial part is
\[
\begin{split}
 (D^2f[h,z])_u={}&-u h_mz_m-m(h_mz_u+h_uz_m)+3u h_uz_u\\
                 &-w(h_uz_w+h_wz_u)-u h_wz_w.
\end{split}
\]
In the quotient terms of~\eqref{eq:stable-hessian-factor}, use
\[
 |dD[h]|\leq2K|h_m|+4\beta\|h\|,\qquad
 |(\mathcal A z)_u|\leq96|u|\|z\|+18K|z_u|,
 \qquad |g_u|\leq6|u|.
\]
Together with $K/D\leq1$, $K^2/D\leq3$, and the bound for $D^2D$,
these inequalities give~\eqref{eq:stable-strong-hessian-structure}.
In particular, each term contains either the strong wall or a
strong component of a direction.

Insert $Y,J_h,J_z$ in this estimate. Equations
\eqref{eq:stable-rescaled-decay} and
\eqref{eq:stable-strong-first-explicit} give
\[
 |(K D^2g(Y)[J_h,J_z])_u|
       \leq C\nu_b(h,z)e^{-3Ks/16}.
\]
For example, $\|h\|\omega_b(z)$ and
$\omega_b(h)\|z\|$ are each bounded by $\nu_b(h,z)$.
The off-diagonal linear forcing of $(H_{h,z})_u$ is bounded by
$96|Y_u|\|H_{h,z}\|$, so it obeys the same estimate.
Use the diagonal bound in~\eqref{eq:stable-strong-row} with the
weaker decay rate $3K/32$. The total forcing decays at twice that
rate and the initial value is zero. Its convolution with the
scalar decay is at most
\[
 C\nu_b(h,z)e^{-3Ks/32}
       \int_0^s e^{-3Kr/32}\dd r
 \leq\frac C K\nu_b(h,z)e^{-3Ks/32}.
\]
This proves the remaining bound.
\end{proof}

\subsubsection{Differentiating the residual integral}

Let $r_4,r_3,r_2,r_1$ be the four coefficients in
\eqref{eq:stable-quartic-identity}. In the fixed time scale used here,
the residual is
\begin{equation}
 \begin{aligned}
 S_K(y)&=\frac{6K}{D(y)}DP_0(y)f(y)=uG_K(y),\\
 G_K&=\frac{6K}{D}(r_4u^3+r_3u^2w+r_2uw^2+r_1w^3).
 \end{aligned}
 \label{eq:stable-scaled-residual}
\end{equation}
The coefficient bounds must hold after differentiation as well.
A reciprocal coordinate makes their uniformity in $K$ transparent.

\begin{lemma}[Residual coefficients]
\label{lem:stable-residual-coefficients}
On~\eqref{eq:stable-band}, every coefficient $(6K/D)r_i$ is $C^2$,
and its value, first derivative norm, and second derivative norm
are bounded by $C/K^2$.
\end{lemma}

\begin{proof}
Use the reciprocal coordinate $x=(m+1)^{-1}$ and put
$\varrho=H(1,xw)$. The coefficients have the form
$r_i(m,w)=x\phi_i(x,w)$, where
\begin{align*}
 \phi_4&=-\frac{2(1-x)x^2}{(1-2x)^2},&
 \phi_3&=\frac{2(3-4x)x^2}{(1-2x)^2},\\
 \phi_2&=-\frac{x((1-x)^2+x^2)}{(1-2x)^2}
          -\frac{1-x}{1-2x}
          +\frac{\varrho+x}{\varrho(\varrho+1)},&
 \phi_1&=2x+1-\frac1{\varrho+1}.
\end{align*}
These identities follow by substituting
$m=x^{-1}-1$ and $H(m+1,w)=(m+1)H(1,xw)$ in the coefficients.
All four profiles are smooth on a neighborhood of
$[0,2/5]\times[-1,1]$: their denominators stay positive there.
Their first two derivatives are therefore uniformly bounded.
Since $m\geq3/2$ on the band and
\[
 \partial_m x=-x^2,\qquad \partial_m^2x=2x^3,
\]
the product and chain rules give
\[
 |r_i|+\|Dr_i\|+\|D^2r_i\|
       \leq\frac C{m+1}\leq\frac{2C}K.
\]
The derivatives here may also be taken in $(m,u,w)$, as $r_i$
does not depend on $u$.

For $q_K=6K/D$, direct differentiation gives
\[
 Dq_K[h]=-q_K\frac{dD[h]}D,\qquad
 D^2q_K[h,z]=q_K\left(
       2\frac{dD[h]dD[z]}{D^2}-\frac{D^2D[h,z]}D\right).
\]
The band estimates give $q_K\leq18/K$,
$|dD[h]|/D\leq6\|h\|$, and
$|D^2D[h,z]|/D\leq10\|h\|\|z\|$.
Hence $q_K$ and its first two derivatives are bounded by $C/K$.
The product rule proves the assertion.
\end{proof}

Define the residual along a boundary orbit by
\[
 q(s,y)=S_K(Y(s;y))=\frac d{ds}P_0(Y(s;y)).
\]
Here $q$ is a scalar function; the time scale $K$ remains fixed.
Its decay and the decay of its derivatives can now be estimated
in the same integrable expression.

\begin{samepage}
\begin{lemma}[Differentiable residual tails]
\label{lem:stable-residual-tails}
For every $a\geq0$, the function
\[
 T_a(y)=P(y)-P_0(Y(a;y))
\]
is $C^2$ on $\Omega_c$. Its derivatives are obtained by
differentiating
\begin{equation}
 T_a(y)=\int_a^\infty q(s,y)\dd s
 \label{eq:stable-tail-integral}
\end{equation}
under the integral sign. Moreover,
\begin{align}
 |T_a(y)|&\leq\frac C{K^3}|u|b^3e^{-Ka/16},\notag\\
 |DT_a(y)h|&\leq\frac C{K^3}b^3\omega_b(h)e^{-Ka/16},
 \label{eq:stable-differentiated-tail}\\
 |D^2T_a(y)[h,z]|&\leq\frac C{K^3}
       b^2\omega_b(h)\omega_b(z)e^{-Ka/16}.\notag
\end{align}
\end{lemma}
\end{samepage}

\begin{proof}
Write $\beta=|Y_u|+|Y_w|\leq b$. Product differentiation of
the cubic expression $G_K$ in~\eqref{eq:stable-scaled-residual}
gives, for arbitrary directions $v,z$,
\begin{align*}
 |G_K(Y)|&\leq\frac C{K^2}\beta^3,\\
 |DG_K(Y)v|&\leq\frac C{K^2}
       (\beta^3\|v\|+3\beta^2\|v_s\|),\\
 |D^2G_K(Y)[v,z]|&\leq\frac C{K^2}\bigl(
       \beta^3\|v\|\|z\|
       +3\beta^2(\|v\|\|z_s\|+\|v_s\|\|z\|)
       +6\beta\|v_s\|\|z_s\|\bigr).
\end{align*}
The three contributions correspond to differentiating a coefficient
twice, once, or not at all. Lemma~\ref{lem:stable-residual-coefficients}
bounds each coefficient and its derivatives by the same $C/K^2$.
With the weighted variation bounds, these imply
\begin{align*}
 |DG_K(Y)J_h|&\leq\frac C{K^2}b^2\omega_b(h),\\
 |D^2G_K(Y)[J_h,J_z]|&\leq\frac C{K^2}
       b\omega_b(h)\omega_b(z),\\
 |DG_K(Y)H_{h,z}|&\leq\frac C{K^2}b^2\nu_b(h,z).
\end{align*}
In the last line we used $b\leq1$ and
$\|(H_{h,z})_s\|\leq\|H_{h,z}\|$.

Put $Q(s)=e^{-Ks/16}$. The stronger decay rates already proved
give $|Y_u|\leq|u|Q$, $|(J_h)_u|\leq C\omega_b(h)Q$, and
$|(H_{h,z})_u|\leq C\nu_b(h,z)Q$.
The exact product and chain rules for $q=Y_uG_K(Y)$ are
\begin{align*}
 D_yq[h]={}&(J_h)_uG_K(Y)+Y_uDG_K(Y)J_h,\\
 D_y^2q[h,z]={}&(H_{h,z})_uG_K(Y)
        +(J_h)_uDG_K(Y)J_z+(J_z)_uDG_K(Y)J_h\\
        &+Y_u\bigl(D^2G_K(Y)[J_h,J_z]+DG_K(Y)H_{h,z}\bigr).
\end{align*}
Thus
\begin{align}
 |q(s,y)|&\leq\frac C{K^2}|u|b^3Q(s),\notag\\
 |D_yq(s,y)h|&\leq\frac C{K^2}b^3\omega_b(h)Q(s),
 \label{eq:stable-residual-jet-decay}\\
 |D_y^2q(s,y)[h,z]|&\leq\frac C{K^2}
       b^2\omega_b(h)\omega_b(z)Q(s).\notag
\end{align}
For the terms containing $H_{h,z}$, the required conversion is
$b^3\nu_b(h,z)\leq b^2\omega_b(h)\omega_b(z)$,
which is~\eqref{eq:stable-input-product}. This step also covers
$b=0$ without division by an amplitude.

Integrating the finite-time identity for $P_0(Y)$ and using
$P_0(Y(s;y))\to P(y)$ proves~\eqref{eq:stable-tail-integral}.
For differentiation, note that $q$ and its first two initial-state
derivatives are continuous in $(s,y)$ on every finite time interval.
Since $b\leq1$ and $\omega_b(h)\leq2\|h\|$, all three operator
bounds in~\eqref{eq:stable-residual-jet-decay} have the common
integrable majorant $C K^{-2}e^{-Ks/16}$, uniformly for
$y\in\Omega_c$. Dominated differentiation, applied twice on this
open box, therefore identifies the first two derivatives of the
improper integral.
Finally,
\[
 \int_a^\infty e^{-Ks/16}\dd s=\frac{16}K e^{-Ka/16}.
\]
Integrating the three bounds gives
\eqref{eq:stable-differentiated-tail}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:stable-refined-derivatives}]
Let $R=P-P_0$. Take $a=0$ in
Lemma~\ref{lem:stable-residual-tails}. At a given point with $m\geq2$,
choose $c=m$, so $K=\ell=m+1$. The differentiation has already
been performed with $K$ fixed on $\Omega_c$; we now evaluate those
estimates at the chosen initial point. We obtain
\begin{align}
 |DR(y)h|&\leq\frac C{\ell^3}b^3
       (b\|h\|+\|h_s\|),\notag\\
 |D^2R(y)[h,z]|&\leq\frac C{\ell^3}b^2
       (b\|h\|+\|h_s\|)(b\|z\|+\|z_s\|).
 \label{eq:stable-remainder-derivatives}
\end{align}

It remains to differentiate the explicit approximation.
Put $\sigma=H(\ell,w)$,
$\alpha=m/(m^2-1)$, and $\gamma=-2/\ell$. Then
\[
 DP_0=\left(
 \frac\ell\sigma+\alpha'u^2+\gamma'uw,\quad
 2\alpha u+\gamma w,\quad \frac w\sigma+\gamma u\right),
\]
and the distinct Hessian entries are
\begin{align*}
 (P_0)_{mm}&=\frac{w^2}{\sigma^3}+\alpha''u^2+\gamma''uw,&
 (P_0)_{mu}&=2\alpha'u+\gamma'w,\\
 (P_0)_{mw}&=-\frac{\ell w}{\sigma^3}+\gamma'u,&
 (P_0)_{uu}&=2\alpha,\\
 (P_0)_{uw}&=\gamma,&
 (P_0)_{ww}&=\frac{\ell^2}{\sigma^3}.
\end{align*}
The partial-fraction identity
\[
 \alpha=\frac12\left(\frac1{m-1}+\frac1{m+1}\right)
\]
and $m+1\leq3(m-1)$ give
\[
 |\alpha|\leq\frac2\ell,\quad
 |\alpha'|\leq\frac5{\ell^2},\quad
 |\alpha''|\leq\frac{28}{\ell^3},\qquad
 |\gamma^{(j)}|=\frac{2j!}{\ell^{j+1}}\quad(0\leq j\leq2).
\]
Using $\sigma\geq\ell$ and
$1-\ell/\sigma=w^2/[\sigma(\sigma+\ell)]$ now yields
\begin{align*}
 |(P_0)_m-1|&\leq8b^2/\ell^2,&
 \|D_sP_0\|&\leq9b/\ell,\\
 |(P_0)_{mm}|&\leq33b^2/\ell^3,&
 \|D_s(P_0)_m\|&\leq15b/\ell^2,&
 \|D_s^2P_0\|&\leq9/\ell.
\end{align*}
For a center direction, $\omega_b(h)=b\|h\|$; for a stable
direction, $\omega_b(h)\leq2\|h\|$.
Thus~\eqref{eq:stable-remainder-derivatives} contributes at most
$Cb^4/\ell^3$ and $Cb^3/\ell^3$ to the two first-derivative bounds,
and $Cb^4/\ell^3$, $Cb^3/\ell^3$, and $Cb^2/\ell^3$ to the
three second-derivative bounds. Since $b\leq1$ and $\ell\geq1$,
these are absorbed by the stated bounds for $P_0$.
\end{proof}

The phase is therefore close to the shear coordinate in a way that
also controls its differential. In the incoming passage, these
amplitude factors accompany the $UV$ and $V^2$ terms in
\eqref{eq:stable-active-phase-rate}. They will allow the phase
variation to be estimated through the long interval before the
active wall reaches the next core.

\subsection{Phase transport into the next core}
\label{sec:entrance-phase-transport}

The stable phase absorbs the shear motion caused by the two decaying
walls. During the incoming passage, its remaining motion is coupled
to the active wall. We now estimate this motion up to the actual
arrival at $V=1$. The useful quantities are the products $UV$ and
$VW$: although $V$ grows, both products decay, and their integrals
control the accumulated phase error.

Retain the incoming map $\mathcal P$ and the notation of
Proposition~\ref{prop:incoming-passage}. Thus $y=(m,u,v,w)$ satisfies
\eqref{eq:incoming-domain}, $k=H(m-1,v)$, and $L=\log(1/v)$.
Write
\[
 r(y)=\widehat\rho(y)=H(P(m,u,w)-1,v),\qquad
 \rho_+(y)=H(\mathcal P_M(y)-1,1).
\]
The first quantity is the stable radial phase at entry, and the second
is the radius at the next core entrance.

\begin{proposition}[Incoming phase error]
\label{prop:incoming-phase-value}
There is a universal constant $C>0$ such that
\begin{equation}
 |\rho_+(y)-r(y)|
 \leq\frac Ck\left[uv+(vw)^2(1+e^{-2L/k})\right]
 \leq\frac{2C}k\left[uv+v^2(u+w)^2\right].
 \label{eq:incoming-physical-phase-value}
\end{equation}
The estimate includes $u=0$ and $w=0$ and holds for the same locally
$C^2$ first-arrival map $\mathcal P$.
\end{proposition}

We first describe the radial coordinate in which this phase can be
varied. The coefficient estimates below also prepare the differential
analysis of the arrival map. The constant $C$ will be universal and
may increase from one estimate to the next.

\subsubsection{A radial coordinate adapted to the boundary}

For the local estimates, fix $k\geq7/4$ and let
$y=(M,U,V,W)$ belong to~\eqref{eq:incoming-region}, with $V>0$.
Set
\begin{equation}
 \chi=P(M,U,W)-1,\qquad r=H(\chi,V),\qquad
 b=U+W,\qquad q=M-1-U(V+W-U).
 \label{eq:entrance-phase-notation}
\end{equation}
Subscripts on $P$ always denote its ordinary derivatives in
$(M,U,W)$. The reference parameter $k$ labels the region and is held
fixed in the estimates; the new radial variable is $r$.

\begin{lemma}[Radial coordinates]
\label{lem:entrance-radial-chart}
At every such point the map
\[
 (M,U,V,W)\longmapsto(r,U,V,W)
\]
has a $C^2$ local inverse, which preserves the last three coordinates.
In the inverse coordinates, the first coordinate has derivatives
\begin{equation}
 M_r=\frac r{\chi P_M},\qquad
 M_U=-\frac{P_U}{P_M},\qquad
 M_V=-\frac V{\chi P_M},\qquad
 M_W=-\frac{P_W}{P_M}.
 \label{eq:entrance-inverse-columns}
\end{equation}
They satisfy
\begin{equation}
 \frac23\leq M_r\leq8,\qquad
 |M_U|+|M_W|\leq\frac{Cb}k,\qquad
 |M_V|\leq\frac{4V}k.
 \label{eq:entrance-inverse-bounds}
\end{equation}
\end{lemma}

\begin{proof}
The phase band~\eqref{eq:incoming-phase-band} gives $M>2$.
Since $b\leq1/5000$, the explicit estimates
\eqref{eq:stable-phase-tail} and~\eqref{eq:stable-phase-differential}
give
\[
 |P-M|\leq\frac{8b^2}{M+1}\leq\frac1{100},\qquad
 |P_M-1|\leq66000b^2e^{512b}\leq\frac12.
\]
For the last inequality one may use $e^{512b}\leq2$.
Combining these bounds with the phase band and $0<V\leq1$ yields
\begin{equation}
 \frac k2\leq\chi\leq\frac{3k}2,\qquad
 \frac k2\leq r\leq2k,\qquad
 \frac12\leq P_M\leq\frac32.
 \label{eq:entrance-stable-radius-band}
\end{equation}
Indeed, $\chi\leq r$ and $r^2=\chi^2+V^2$ give the radius bounds.
The ordinary $M$ derivative is
\[
 \partial_M r=\frac{\chi P_M}r\in[1/8,3/2].
\]
The coordinate change is $C^2$ by
Proposition~\ref{prop:stable-phase-regularity}. Its triangular
Jacobian is invertible, so the inverse function theorem gives the
claimed local inverse. Solving the differential of
$r^2=(P-1)^2+V^2$ proves~\eqref{eq:entrance-inverse-columns}.
The radial and active-wall bounds follow from
\eqref{eq:entrance-stable-radius-band}. For the two other columns,
use Proposition~\ref{prop:stable-refined-derivatives} and
$M+1\geq k/2$. Two local inverses agree on a neighborhood of
their common base point, so these derivatives do not depend on
the chosen inverse.
\end{proof}

In what follows, $\partial_r,\partial_U,\partial_V,\partial_W$
denote derivatives in this radial chart. We use $d$ for a differential
in the ordinary coordinates and $D_z$ for a differential in
$z=(r,U,V,W)$. This distinction matters for the cancellations below.
The boundary estimates, transferred using $M+1\geq k/2$, read
\begin{align}
 |P-M|&\leq Cb^2/k,& |P_M-1|&\leq Cb^2/k^2,&
 |P_U|+|P_W|&\leq Cb/k,\notag\\
 |P_{MM}|&\leq Cb^2/k^3,&
 |P_{MU}|+|P_{MW}|&\leq Cb/k^2.
 \label{eq:entrance-projection-scales}
\end{align}
The full norms of $dP$ and $d^2P$ are uniformly bounded.

\subsubsection{The exact radial drift}

The cancellation of the boundary motion is expressed by two scalar
coefficients. Define
\begin{align}
 F&=\chi-(M-1)P_M,\notag\\
 N&=M-1-U(W-U)-\chi P_M,\notag\\
 E&=\chi\left[F+W(P_U-P_W)-\frac V2P_U\right],
 \label{eq:entrance-radial-numerators}\\
 \mathcal A&=-\frac rq+\frac E{rq},&
 \mathcal B&=\frac N{rq}.
 \label{eq:entrance-radial-coefficients}
\end{align}
The denominators are positive by
\eqref{eq:incoming-clock-speed} and
\eqref{eq:entrance-stable-radius-band}.
Along an actual incoming orbit, with $s=\log(V/v)$,
\begin{equation}
 \frac{dr}{ds}=G,\qquad
 G=UV\mathcal A+V^2\mathcal B.
 \label{eq:entrance-stable-radial-equation}
\end{equation}
To verify this identity, insert~\eqref{eq:stable-active-phase-rate}
in the following expression, where a dot denotes projective time:
\[
 \frac{dr}{ds}=\frac{\chi\dot P+V^2q}{rq}.
\]
The coefficient of $V^2$ is $N/(rq)$ after removing the term
$-UV^3$. The numerator of the remaining $UV$ coefficient is
\[
 \chi\bigl((1-M)P_M+W(P_U-P_W)\bigr)-V^2-\frac{\chi V}2P_U.
\]
Using $r^2=\chi^2+V^2$, this equals $-r^2+E$, which gives
\eqref{eq:entrance-radial-coefficients}.

\begin{proposition}[Radial coefficient bounds]
\label{prop:entrance-radial-coefficients}
The coefficients are $C^1$ in every local radial chart, and
\begin{align}
 |\mathcal A|+\|D_z\mathcal A\|&\leq C,&
 |\partial_r\mathcal A|&\leq C/k^2,
 \label{eq:entrance-strong-coefficient-bounds}\\
 |\mathcal B|&\leq Cb^2/k^2,&
 |\partial_r\mathcal B|&\leq Cb^2/k^3,&
 |\partial_U\mathcal B|+|\partial_W\mathcal B|&\leq Cb/k^2.
 \label{eq:entrance-weak-coefficient-bounds}
\end{align}
These bounds hold on the full region under consideration, including
zero stable walls.
\end{proposition}

\begin{proof}
All expressions involve at most first derivatives of the $C^2$
function $P$ and positive denominators, so they are $C^1$ on an
ordinary open neighborhood of each point.

Start with the weak numerator. The identity
\[
 N=-(P-M)-U(W-U)-\chi(P_M-1)
\]
and~\eqref{eq:entrance-projection-scales} imply $|N|\leq Cb^2$.
Its ordinary partial derivatives are
\begin{align*}
 N_M&=1-P_M^2-\chi P_{MM},\\
 N_U&=2U-W-P_MP_U-\chi P_{MU},\\
 N_W&=-U-P_MP_W-\chi P_{MW},\qquad N_V=0.
\end{align*}
Since $1-P_M^2=-(P_M-1)(P_M+1)$, they satisfy
\begin{equation*}
 |N_M|\leq Cb^2/k^2,\qquad |N_U|+|N_W|\leq Cb.
\end{equation*}
The inverse columns~\eqref{eq:entrance-inverse-columns} therefore give
\[
 |\partial_r N|\leq Cb^2/k^2,\qquad
 |\partial_U N|+|\partial_W N|\leq Cb.
\]
Here and below an ordinary numerator is regarded as a function of
the radial chart when a $\partial$ is used.
Likewise, $\partial_r q=M_r$, and the other clock columns are
\begin{equation*}
 \partial_Uq=M_U-(V+W-2U),\qquad
 \partial_Vq=M_V-U,\qquad
 \partial_Wq=M_W-U.
\end{equation*}
In particular, $\|D_zq\|\leq C$.
For a direction $h$ in the radial chart, quotient differentiation gives
\begin{equation*}
 D_z\mathcal B[h]=\frac{D_zN[h]}{rq}
       -\mathcal B\left(\frac{h_r}r+\frac{D_zq[h]}q\right).
\end{equation*}
Use $r,q\geq k/2$ in this formula. The value bound is $Cb^2/k^2$.
For the radial column, the first term is at most $Cb^2/k^4$ and
the second at most $Cb^2/k^3$. For a stable-wall column they are
at most $Cb/k^2$ and $Cb^2/k^3$. Since $k\geq1$ and $b\leq1$,
these prove~\eqref{eq:entrance-weak-coefficient-bounds}.

For the strong coefficient, the useful ordinary-coordinate estimates are
\begin{equation}
 |F|\leq Cb^2/k,\qquad
 |E|\leq C(Vb+b^2),\qquad
 |E_M|\leq C(Vb+b^2)/k.
 \label{eq:entrance-strong-remainder-bounds}
\end{equation}
The first follows from
$F=(P-M)-(M-1)(P_M-1)$. For the third, the derivative
$F_M=-(M-1)P_{MM}$ retains the cancellation of the two first-order
terms. In full,
\[
\begin{split}
 E_M={}&P_M\left[F+W(P_U-P_W)-\frac V2P_U\right]\\
 &+\chi\left[-(M-1)P_{MM}
       +W(P_{MU}-P_{MW})-\frac V2P_{MU}\right].
\end{split}
\]
The bracket in the definition of $E$ is bounded by
$C(Vb+b^2)/k$, and the second bracket here by
$C(Vb+b^2)/k^2$. With $\chi\leq2k$ and $P_M\leq3/2$, this
proves the other two estimates in
\eqref{eq:entrance-strong-remainder-bounds}.
Consequently $|E|\leq C$ and
$|\partial_rE|=|E_M M_r|\leq C/k$.

The leading quotient $-r/q$ has the exact radial identity
\begin{equation*}
 r\partial_rq-q
   =\frac F{P_M}+\frac{V^2}{\chi P_M}+U(V+W-U).
\end{equation*}
Indeed, substitute $\partial_rq=r/(\chi P_M)$ and
$r^2=\chi^2+V^2$. The right side is bounded by
$C(V^2/k+UV+b^2)\leq C$.
Differentiating~\eqref{eq:entrance-radial-coefficients} gives
\begin{equation*}
\begin{split}
 \partial_r\mathcal A={}&\frac{r\partial_rq-q}{q^2}
       +\frac{\partial_rE}{rq}
       -\frac E{rq}\left(\frac1r+\frac{\partial_rq}q\right).
\end{split}
\end{equation*}
The three terms are bounded by $C/k^2$, $C/k^3$, and $C/k^3$,
respectively. The value bound $|\mathcal A|\leq C$ follows from
$r/q\leq4$ and $|E|/(rq)\leq C/k^2$.

To control all remaining columns, a coarse bound suffices.
The uniform bounds on $dP,d^2P$ imply
$\|dF\|\leq Ck$. The bracket defining $E$ is bounded by $C$,
and its ordinary differential by $Ck$. Hence
$\|dE\|\leq Ck^2$. The inverse chart has bounded differential
by~\eqref{eq:entrance-inverse-bounds}, so
$\|D_zE\|\leq Ck^2$ as well. For an arbitrary radial-chart
direction $h$,
\[
 D_z\mathcal A[h]
 =\frac{rD_zq[h]-qh_r}{q^2}
       +\frac{D_zE[h]}{rq}
       -\frac E{rq}\left(\frac{h_r}r+\frac{D_zq[h]}q\right).
\]
The bounds $r,q\asymp k$, $\|D_zq\|\leq C$, and $|E|\leq C$
give $|D_z\mathcal A[h]|\leq C\|h\|$. This completes the proof.
\end{proof}

The distinction between the two coefficients now gives useful bounds
for the drift and its derivatives.

\begin{corollary}[Drift estimates]
\label{cor:entrance-drift-bounds}
In the radial chart,
\begin{align}
 |G|&\leq C\left(UV+\frac{(VW)^2}{k^2}\right),&
 |\partial_rG|&\leq C\left(\frac{UV}{k^2}
                         +\frac{(VW)^2}{k^3}\right),
 \label{eq:entrance-drift-radial-bounds}\\
 |U\partial_UG|&\leq CUV,&
 |W\partial_WG|&\leq C\left(UVW+\frac{(VW)^2}{k^2}\right).
 \label{eq:entrance-drift-wall-bounds}
\end{align}
For a positive wall the weighted derivative is its logarithmic
derivative; the displayed expressions also make sense when a wall
vanishes.
\end{corollary}

\begin{proof}
First use $G=UV\mathcal A+V^2\mathcal B$ and
Proposition~\ref{prop:entrance-radial-coefficients}, which give
\[
 |G|\leq C(UV+V^2b^2/k^2),\qquad
 |\partial_rG|\leq C(UV/k^2+V^2b^2/k^3).
\]
Since $U,W,V\leq1$,
\[
 b^2\leq3U+W^2,\qquad V^2U\leq UV.
\]
Substitution proves~\eqref{eq:entrance-drift-radial-bounds}.
For the wall derivatives, use the exact formulas
\begin{align*}
 \partial_UG&=V\mathcal A+UV\partial_U\mathcal A
                                  +V^2\partial_U\mathcal B,\\
 \partial_WG&=UV\partial_W\mathcal A+V^2\partial_W\mathcal B.
\end{align*}
Multiply by $U$ or $W$, respectively. The first line is bounded
by $C(UV+U^2V+UV^2b/k^2)\leq CUV$.
In the second, split $Wb=UW+W^2$ and use
$UV^2W/k^2\leq UVW$. This proves
\eqref{eq:entrance-drift-wall-bounds} without dividing by either wall.
\end{proof}

We return to the actual orbit from $y=(m,u,v,w)$.
The products in~\eqref{eq:entrance-drift-radial-bounds}
have simple dissipation inequalities in $s=\log(V/v)$:
\begin{equation}
 (UV)'\leq-\frac k3UV,\qquad
 ((VW)^2)'\leq-\frac2k(VW)^2.
 \label{eq:entrance-product-dissipation}
\end{equation}
These follow by adding the active logarithmic rate $1$ to each
of the two rates in~\eqref{eq:incoming-clock-rates}.
Their zeroth and first moments obey, for every $0\leq S\leq L$,
\begin{align}
 \int_0^S UV\dd s&\leq\frac{3uv}k,&
 \int_0^S sUV\dd s&\leq\frac{9uv}{k^2},\notag\\
 \int_0^S(VW)^2\dd s&\leq\frac k2(vw)^2,&
 \int_0^S s(VW)^2\dd s&\leq\frac{k^2}4(vw)^2.
 \label{eq:entrance-product-moments}
\end{align}
For example, the first product is bounded by $uv e^{-ks/3}$;
integrating that exponential and $s$ times it proves the first row.
The second row follows with decay rate $2/k$.
These are also the corresponding integrals along the normalized
flow with $\dd s=Aq\dd t$, since that clock is strictly increasing
throughout the passage.

Integrating~\eqref{eq:entrance-stable-radial-equation} with the
first bound in~\eqref{eq:entrance-drift-radial-bounds} gives
\begin{equation}
 |r(Y(S))-r(y)|\leq\frac Ck\left[uv+(vw)^2\right],
 \qquad 0\leq S\leq L.
 \label{eq:entrance-phase-integrated-drift}
\end{equation}
Here $Y(S)$ is the state at logarithmic clock value $S$.
To convert the endpoint to the core radius, we need the
difference between the two radial coordinates.

\begin{lemma}[Radius correction]
\label{lem:entrance-radius-correction}
On~\eqref{eq:incoming-region}, with $V>0$, put
$J=r-\rho$, where $\rho=H(M-1,V)$. Then $J$ is $C^2$ locally and
\begin{equation}
 |J|\leq Cb^2/k,\qquad
 |\partial_rJ|\leq Cb^2/k^2,\qquad
 |\partial_UJ|+|\partial_WJ|\leq Cb/k.
 \label{eq:entrance-radius-correction-bounds}
\end{equation}
\end{lemma}

\begin{proof}
Set $a=M-1>0$. Rationalization gives
\[
 r-\rho=\frac{(\chi-a)(\chi+a)}{r+\rho},\qquad
 |r-\rho|\leq|\chi-a|=|P-M|.
\]
This proves the value bound, while positivity of $r,\rho$ gives
local $C^2$ regularity. By~\eqref{eq:entrance-inverse-columns},
\begin{equation*}
 \partial_rJ=1-\frac{ar}{\rho\chi P_M},\qquad
 \partial_UJ=\frac{aP_U}{\rho P_M},\qquad
 \partial_WJ=\frac{aP_W}{\rho P_M}.
\end{equation*}
Let $\delta=Cb^2/k$ bound both $|r-\rho|$ and $|a-\chi|$.
Since $a\leq\rho$ and $\chi\geq k/2$,
\[
 |ar-\rho\chi|
 =|a(r-\rho)+\rho(a-\chi)|\leq2\rho\delta,
 \qquad
 \left|\frac{ar}{\rho\chi}-1\right|\leq\frac{4\delta}k.
\]
Finally,
\[
 1-\frac{ar}{\rho\chi P_M}
 =\frac{(P_M-1)-(ar/(\rho\chi)-1)}{P_M}.
\]
Use $P_M\geq1/2$ and~\eqref{eq:entrance-projection-scales} to
obtain the radial derivative bound. The wall bounds follow from
$a/\rho\leq1$, $1/P_M\leq2$, and the same projection estimates.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:incoming-phase-value}]
At the first arrival $S=L$, write $U_+,W_+$ for the two stable walls
and put $\omega=e^{-2L/k}$. The decay estimates
\eqref{eq:incoming-output} give
\[
 U_+^2\leq u^2v^{2+2k/3}\leq uv,\qquad
 W_+^2\leq w^2v^{2+2/k}=(vw)^2\omega.
\]
Thus
\begin{equation*}
 (U_++W_+)^2\leq2\left[uv+(vw)^2\omega\right].
\end{equation*}
The endpoint remains in the same region. Apply
Lemma~\ref{lem:entrance-radius-correction} there and combine it
with~\eqref{eq:entrance-phase-integrated-drift} at $S=L$.
The identity
\[
 \rho_+(y)-r(y)
   =r(\mathcal P(y))-r(y)-J(\mathcal P(y))
\]
proves the first inequality in
\eqref{eq:incoming-physical-phase-value}. Since $0<\omega\leq1$
and $w^2\leq(u+w)^2$, the second follows.
All estimates were obtained on the actual passage of
Proposition~\ref{prop:incoming-passage}; its first-arrival property
and local $C^2$ regularity therefore apply to this same map.
\end{proof}

At fixed incoming shear and stable walls, the phase error tends to zero
with the height of the entering active wall, even though the passage
time diverges. The first moments in~\eqref{eq:entrance-product-moments}
will also control the additional time factors produced by variations
of this passage.

\subsection{Variations of the incoming passage}
\label{sec:entrance-variation}

The phase error is small because its rate contains decaying wall
products. Its derivative also depends on how the walls respond to a
change of the incoming phase. We estimate that response at equal
values of $s=\log(V/v)$. The strong and weak logarithmic wall
variations have different radial scales; weighting the latter by
$k^2$ makes their coupling uniformly integrable.

Fix an incoming point $y=(m,u,v,w)$ as in
Proposition~\ref{prop:incoming-passage}, and choose the local inverse
$\Psi$ of Lemma~\ref{lem:entrance-radial-chart}. In the input coordinates
$z=(r,u,v,w)$, define
\begin{equation}
 Q(z)=r\bigl(\mathcal P(\Psi(z))\bigr),\qquad
 \ell_U(z)=\log\mathcal P_U(\Psi(z)),\qquad
 \ell_W(z)=\log\mathcal P_W(\Psi(z)).
 \label{eq:entrance-return-observables}
\end{equation}
Thus $Q$ is the stable radial phase evaluated at the actual arrival.
The parameter $k=H(m-1,v)$ and the weight $k^2$ are fixed at the
reference input throughout differentiation.
All vector norms below are maximum norms, with the induced operator
norms on differentials.

\begin{proposition}[Three arrival columns]
\label{prop:entrance-three-columns}
There are universal constants $C>0$ and $0<\varepsilon\leq10^{-4}$
such that, for every input satisfying
\[
 k\geq7/4,\qquad m\geq1,\qquad
 0<u,w\leq\varepsilon,\qquad 0<v<1,
\]
the functions in~\eqref{eq:entrance-return-observables} are locally
$C^2$. At $z=(r(y),u,v,w)$, with $L=\log(1/v)$, they satisfy
\begin{align}
 |\partial_rQ-1|&\leq\frac C{k^2}\bigl[uv+(vw)^2\bigr],
 &|\partial_uQ|&\leq\frac{Cv}k,\notag\\
 |\partial_wQ|&\leq\frac Ck(uv+v^2w),
 \label{eq:entrance-three-phase-columns}
\end{align}
and
\begin{align}
 |\partial_r\ell_U|+k^2|\partial_r\ell_W|&\leq CL,\notag\\
 |\partial_u\ell_U-1/u|+k^2|\partial_u\ell_W|&\leq C,\notag\\
 |\partial_w\ell_U|+k^2|\partial_w\ell_W-1/w|&\leq C.
 \label{eq:entrance-three-wall-columns}
\end{align}
\end{proposition}

The wall derivatives retain the logarithmic singularity of their
initial amplitudes. After that term is removed, the two wall columns
are uniformly bounded, even as $v$ tends to zero. The radial column
grows at most with the logarithmic waiting length.

\subsubsection{Comparison at equal clock values}

Write $f_{\rm p}$ for the projective vector field
in~\eqref{eq:projective-flow}, and put
\[
 \mathcal V=\frac{f_{\rm p}}q,\qquad
 \Dt\gamma=A f_{\rm p}(\gamma),\qquad
 A=\frac6D,\qquad q=M-1-U(V+W-U).
\]
The vector field
$\mathcal V$ describes the same orbit in the clock $s$, and
$\mathcal V_V=V$.
Let $\gamma(t;y)$ be the actual flow starting at $y$, and let
$J_h(t)=D_y\gamma(t;y)h$ be its variation at fixed original time.
Set
\begin{equation}
 \zeta=\frac{h_v}{v},\qquad
 \xi_h(t)=J_h(t)
       -\left(\frac{(J_h)_V(t)}{V(t)}-\zeta\right)\mathcal V(\gamma(t)).
 \label{eq:entrance-clock-projection}
\end{equation}
Then
\begin{equation}
 (\xi_h)_V=\zeta V,\qquad \xi_h(0)=h,\qquad
 \frac{d\xi_h}{ds}=D\mathcal V(\gamma)\xi_h.
 \label{eq:entrance-clock-variation}
\end{equation}
For the differential identity, let
$\lambda=(J_h)_V/V-\zeta$ and $a=Aq$.
Since the original vector field is $a\mathcal V$ and its $V$
component is $aV$, differentiation gives
$\Dt\lambda=da[J_h]$. Consequently
\[
 \Dt\xi_h
 =D(a\mathcal V)J_h-\Dt\lambda\,\mathcal V
                    -\lambda D\mathcal V(a\mathcal V)
 =aD\mathcal V\,\xi_h.
\]
Division by the positive clock speed $a$ proves
\eqref{eq:entrance-clock-variation}.

This projection is the derivative of nearby actual trajectories.
At any point of the passage, the equation
\[
 \log V(\gamma(t;\widetilde y))-\log\widetilde v=s
\]
has a locally $C^2$ solution for $t$, because its time derivative
is $Aq>0$. Implicit differentiation and the chain rule give exactly
\eqref{eq:entrance-clock-projection}. The resulting local branches
agree wherever they overlap.

For a direction $d=(d_r,d_u,d_v,d_w)$ in the input radial chart,
take $h=D\Psi(z)d$. The inverse chart preserves the three walls, so
$\zeta=d_v/v$. The arrival clock $L=\log(1/v)$ has derivative
$-d_v/v$, and hence
\begin{equation}
 D(\mathcal P\circ\Psi)(z)d
    =\xi_h(L)-\frac{d_v}{v}\mathcal V(\mathcal P(y)).
 \label{eq:entrance-arrival-clock-correction}
\end{equation}
In this formula and below, the variation is evaluated using the
clock $s$. In particular, the correction vanishes for the three
directions considered in Proposition~\ref{prop:entrance-three-columns}.

\subsubsection{The weighted wall equation}

Assume $d_v=0$ and $u,w>0$. Positivity of the walls allows us to set
\begin{equation}
 X=\frac{(\xi_h)_U}{U},\qquad
 Y=\frac{(\xi_h)_W}{W},\qquad
 Z=dr(\gamma)[\xi_h],\qquad
 \mathbf x=(X,k^2Y).
 \label{eq:entrance-variation-variables}
\end{equation}
Their initial values are
\[
 X_0=d_u/u,\qquad Y_0=d_w/w,\qquad Z_0=d_r.
\]
The stable logarithmic rates in the clock $s$ are
\begin{equation}
 \alpha=\frac{1-M^2-(V-W)^2+U^2}{2q},\qquad
 \beta=-1-\frac{2(1+\mathcal C)}q,\qquad
 \mathcal C=U(V+W-U).
 \label{eq:entrance-log-rates}
\end{equation}
Thus $U'=\alpha U$ and $W'=\beta W$.
All partial derivatives of these rates in the next formulas are
in the local coordinates $(r,U,V,W)$. Differentiating the two
logarithmic equations gives
\begin{equation}
 \mathbf x'=B\mathbf x+\mathbf b Z,\qquad
 B=\begin{pmatrix}
 U\partial_U\alpha&(W/k^2)\partial_W\alpha\\
 k^2U\partial_U\beta&W\partial_W\beta
 \end{pmatrix},
 \qquad
 \mathbf b=\binom{\partial_r\alpha}{k^2\partial_r\beta}.
 \label{eq:entrance-weighted-wall-system}
\end{equation}
The derivatives defining these coefficients are independent of the
choice of local inverse, so the coefficients are continuous along
the full passage.

\begin{lemma}[Wall response]
\label{lem:entrance-wall-response}
There is a universal constant $T>0$ such that, for
$0\leq a\leq b\leq L$,
\begin{equation}
\begin{split}
 |X(b)-X(a)|+k^2|Y(b)-Y(a)|
 \leq T\left[u|X(a)|+w|Y(a)|
                         +\int_a^b|Z(s)|\dd s\right].
\end{split}
\label{eq:entrance-wall-response}
\end{equation}
\end{lemma}

\begin{proof}
We first record the coefficient bounds that make the estimate
independent of $L$. In ordinary coordinates,
\begin{align*}
 d\alpha&=\frac{-M\,dM-(V-W)(dV-dW)+U\,dU-\alpha\,dq}{q},
 \\
 d\beta&=\frac{2(1+\mathcal C)\,dM-2M\,d\mathcal C}{q^2},
 \\
 d\mathcal C&=(V+W-2U)\,dU+U(dV+dW),\qquad
 dq=dM-d\mathcal C.
\end{align*}
On the incoming region, $M\leq3k$, $q\geq k/2$,
$|1+\mathcal C|\leq2$, and $|\alpha|\leq12k$.
The first formula therefore gives $\|d\alpha\|\leq180$.
Composing with~\eqref{eq:entrance-inverse-columns} bounds all radial
chart derivatives of $\alpha$ by a universal constant.
For $\beta$, the same inverse columns give
\begin{align*}
 |\partial_r\beta|&\leq128/k^2,\\
 |\partial_U\beta|&\leq C(U+W)/k^3+48(V+U+W)/k,\\
 |\partial_W\beta|&\leq C(U+W)/k^3+24U/k.
\end{align*}
Indeed, the three numerators are respectively
$2(1+\mathcal C)M_r$,
$2(1+\mathcal C)M_U-2M(V+W-2U)$, and
$2(1+\mathcal C)M_W-2MU$.
The estimates for $M_r,M_U,M_W$ and $q^2\geq k^2/4$
give the displayed constants and scales.

It follows that $\|\mathbf b\|\leq C$ and
\begin{align}
 |B_{11}|&\leq CU,&
 |B_{12}|&\leq CW/k^2,\notag\\
 |B_{21}|&\leq CkU(V+U+W),&
 |B_{22}|&\leq C\left(\frac{UW}k+\frac{W(U+W)}{k^3}\right).
 \label{eq:entrance-wall-matrix-bounds}
\end{align}
Let $c_1,c_2$ be the sums of the absolute values in the two
columns of $B$. Their integrals satisfy
\begin{equation}
 \int_a^b c_1\dd s\leq C_0u,\qquad
 \int_a^b c_2\dd s\leq C_0w/k^2
 \quad(0\leq a\leq b\leq L).
 \label{eq:entrance-wall-column-integrals}
\end{equation}
To see this, the decay in~\eqref{eq:incoming-decay} gives
$\int_0^L U\dd s\leq3u/k$ and
$\int_0^L W\dd s\leq w$, while $W\leq w$.
Using $U,V,W\leq1$, the two envelopes in
\eqref{eq:entrance-wall-matrix-bounds} obey
\begin{align*}
 \int_0^L[U+kU(V+U+W)]\dd s
      &\leq(1+3k)\frac{3u}k\leq12u,\\
 \int_0^L\left[\frac W{k^2}+\frac{UW}k
                      +\frac{W(U+W)}{k^3}\right]\dd s
      &\leq\frac wk\frac{3u}k
                  +\left(\frac1{k^2}+\frac2{k^3}\right)w
       \leq\frac{6w}{k^2}.
\end{align*}
Nonnegativity gives the same bounds on every subinterval.

For completeness, apply a scalar growth estimate to the change
$\mathbf h(s)=\mathbf x(s)-\mathbf x(a)$. It satisfies
\[
 \mathbf h'=B\mathbf h+B\mathbf x(a)+\mathbf b Z,\qquad
 \mathbf h(a)=0.
\]
In the maximum norm, every row sum of absolute values of $B$
is at most $c_1+c_2$, and
\[
 \|B\mathbf x(a)\|
     \leq c_1|X(a)|+c_2 k^2|Y(a)|.
\]
Multiplication by the scalar integrating factor therefore gives
\[
 \|\mathbf h(b)\|
 \leq e^{\int_a^b(c_1+c_2)\dd s}
       \int_a^b\bigl[c_1|X(a)|+c_2k^2|Y(a)|
                                      +C|Z|\bigr]\dd s.
\]
This comparison also follows at zeros of a component by taking
upper one-sided derivatives of the absolute values.
The exponent is at most $2C_0$, since $u,w\leq1$ and $k\geq1$.
Substitute~\eqref{eq:entrance-wall-column-integrals} and use
$|h_1|+|h_2|\leq2\|\mathbf h\|$ to obtain
\eqref{eq:entrance-wall-response}.
\end{proof}

\subsubsection{Closing the phase estimate}

The radial equation $r'=G$ gives a scalar companion to
\eqref{eq:entrance-weighted-wall-system}:
\begin{equation}
 Z'=a_0Z+a_1X+a_2Y,\qquad
 a_0=\partial_rG,\quad a_1=U\partial_UG,\quad a_2=W\partial_WG.
 \label{eq:entrance-phase-variation}
\end{equation}
This identity follows by differentiating $dr[\mathcal V]=G$.
The $C^2$ regularity of $r$ justifies the two derivatives, and
$(\xi_h)_V=0$ removes the active column.
Corollary~\ref{cor:entrance-drift-bounds} gives
\begin{equation}
\begin{split}
 |a_0|&\leq C\left(\frac{UV}{k^2}+\frac{(VW)^2}{k^3}\right),
 \qquad |a_1|\leq CUV,\\
 |a_2|&\leq C\left(UVW+\frac{(VW)^2}{k^2}\right).
\end{split}
\label{eq:entrance-phase-variation-coefficients}
\end{equation}

\begin{lemma}[Phase response at fixed clock]
\label{lem:entrance-phase-response}
There are universal $K,F>0$ such that, after reducing the allowed
stable amplitudes to a universal $\varepsilon>0$, the following holds.
Put
\begin{align}
 A_0&=u|X_0|+w|Y_0|,\notag\\
 I_0&=uv|X_0|+\bigl[uvw+(vw)^2\bigr]|Y_0|,\notag\\
 B_0&=KI_0/k,\qquad
 \Lambda=F\bigl[uv+(vw)^2\bigr]/k^2.
 \label{eq:entrance-response-inputs}
\end{align}
Then $0\leq\Lambda\leq1/2$, and for $0\leq s\leq L$,
\begin{align}
 |Z(s)-Z_0|&\leq2B_0+2\Lambda|Z_0|,\notag\\
 |Z(s)|&\leq(1+2\Lambda)|Z_0|+2B_0,\notag\\
 |X(s)-X_0|+k^2|Y(s)-Y_0|
     &\leq T\bigl[A_0+2s(|Z_0|+B_0)\bigr].
 \label{eq:entrance-fixed-clock-response}
\end{align}
Here $T$ is the constant of Lemma~\ref{lem:entrance-wall-response}.
\end{lemma}

\begin{proof}
The moments~\eqref{eq:entrance-product-moments} and $W\leq w$
give the three integral bounds
\begin{align}
 \int_0^L|a_1|\dd s&\leq Cuv/k,\notag\\
 \int_0^L|a_2|\dd s&\leq C\bigl[uvw+(vw)^2\bigr]/k,\notag\\
 \int_0^L\left[|a_0|
       +s\left(|a_1|+\frac{|a_2|}{k^2}\right)\right]\dd s
       &\leq C\bigl[uv+(vw)^2\bigr]/k^2.
 \label{eq:entrance-phase-integral-bounds}
\end{align}
The last integral is at most a universal constant times
\[
 \frac{3uv}{k^3}+\frac{(vw)^2}{2k^2}
       +\left(1+\frac w{k^2}\right)\frac{9uv}{k^2}
       +\frac{(vw)^2}{4k^2}.
\]
Thus the linear growth in $s$ allowed by the wall response is
still integrable in the phase equation.

The inhomogeneous terms from the initial wall data also preserve
their amplitudes. More precisely,
\begin{equation}
 A_0\left[uv+\frac{uvw+(vw)^2}{k^2}\right]\leq3I_0.
 \label{eq:entrance-initial-mixing}
\end{equation}
To verify this, write $b_0=uv$ and $j=uvw+(vw)^2$.
Then $b_0\leq v$, $j\leq2v$,
$u(b_0+j/k^2)\leq3b_0$, and
$w(b_0+j/k^2)\leq wb_0+wj\leq2j$.
Multiplication by $|X_0|$ and $|Y_0|$ proves
\eqref{eq:entrance-initial-mixing}.
It follows from~\eqref{eq:entrance-phase-integral-bounds} that
\begin{align}
 \int_0^L\biggl[
 |a_1|(|X_0|+TA_0)
 +|a_2|\left(|Y_0|+\frac{TA_0}{k^2}\right)
 \biggr]\dd s&\leq B_0,\notag\\
 \int_0^L\left[|a_0|
        +Ts\left(|a_1|+\frac{|a_2|}{k^2}\right)\right]\dd s
        &\leq\Lambda
 \label{eq:entrance-response-integrals}
\end{align}
for universal choices of $K$ and $F$.
Choose
$\varepsilon\leq\min(10^{-4},1/(4F))$.
Since $uv\leq\varepsilon$ and $(vw)^2\leq\varepsilon$,
this makes $\Lambda\leq1/2$.

Fix $S\leq L$ and let
$M_S=\max_{0\leq s\leq S}|Z(s)|$.
Lemma~\ref{lem:entrance-wall-response} gives, on $[0,S]$,
\[
 |X(s)|\leq|X_0|+T(A_0+sM_S),\qquad
 |Y(s)|\leq|Y_0|+\frac T{k^2}(A_0+sM_S).
\]
Insert these two inequalities in~\eqref{eq:entrance-phase-variation}
and integrate. By~\eqref{eq:entrance-response-integrals},
\[
 |Z(s)-Z_0|\leq B_0+\Lambda M_S,\qquad
 M_S\leq|Z_0|+B_0+\Lambda M_S.
\]
Therefore
$M_S\leq(|Z_0|+B_0)/(1-\Lambda)\leq2(|Z_0|+B_0)$.
Substituting this bound into the first inequality, and using
$2\Lambda B_0\leq B_0$, proves the first two lines of
\eqref{eq:entrance-fixed-clock-response}.
The wall response with $a=0$ gives the last line.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:entrance-three-columns}]
The arrival map is locally $C^2$ by
Proposition~\ref{prop:incoming-passage}. The radial coordinate is
$C^2$, and the positive output walls remain positive on a
neighborhood of the given input. This proves the asserted regularity.

For any direction $d$ with $d_v=0$, set
\[
 J_0=v|d_u|+(uv+v^2w)|d_w|,\qquad H_0=uv+(vw)^2.
\]
The initial values in~\eqref{eq:entrance-variation-variables} give
$A_0=|d_u|+|d_w|$ and $I_0=J_0$.
At $s=L$, equation~\eqref{eq:entrance-arrival-clock-correction}
identifies $Z(L)$ with $DQ[d]$, and $X(L),Y(L)$ with
$D\ell_U[d],D\ell_W[d]$. Hence
\begin{align}
 |DQ[d]-d_r|
   &\leq\frac{2K}kJ_0+\frac{2F}{k^2}H_0|d_r|,
 \label{eq:entrance-ordinary-phase-response}\\
 |D\ell_U[d]-d_u/u|+k^2|D\ell_W[d]-d_w/w|
   &\leq T\left[|d_u|+|d_w|
                  +2L\left(|d_r|+\frac KkJ_0\right)\right].
 \label{eq:entrance-ordinary-wall-response}
\end{align}
Apply these inequalities to the three coordinate directions.
The phase bounds follow immediately. For the radial wall column,
$J_0=0$ and $d_r=1$, giving $2TL$.
For the strong wall column, $J_0=v$ and
$Lv\leq1$, so its remainder is at most $T(1+2K)$.
For the weak wall column, $J_0=uv+v^2w$ and
$LJ_0\leq2$, giving a remainder at most $T(1+4K)$.
Here $Lv\leq1$ follows by writing $v=e^{-L}$ and using
$L\leq e^L$; the second bound follows from $u,w,v\leq1$.
A common larger constant proves
\eqref{eq:entrance-three-phase-columns} and
\eqref{eq:entrance-three-wall-columns}.
\end{proof}

Flow transport determines the fourth column from the three already
estimated. Moving the input along its orbit preserves the arrival
state. In differential form,
\begin{equation}
 D\mathcal P(y)\mathcal V(y)=0.
 \label{eq:entrance-return-flow-kernel}
\end{equation}
Indeed, the differential of a flow transports its vector field to
the vector field at the endpoint. In the derivative of a transverse
event map, the change of arrival time subtracts precisely this
endpoint vector. The positive change of clock preserves the identity.

For any differentiable scalar observable $p$ at the arrival, let
$F_p=p\circ\mathcal P\circ\Psi$.
The radial coordinates of $\mathcal V(y)$ are
$(G_0,u\alpha_0,v,w\beta_0)$, where
$G_0=G(y)$, $\alpha_0=\alpha(y)$ and $\beta_0=\beta(y)$.
Equation~\eqref{eq:entrance-return-flow-kernel} gives
\begin{equation}
 v\,\partial_vF_p
   =-DF_p[d_*],\qquad d_*=(G_0,u\alpha_0,0,w\beta_0).
 \label{eq:entrance-active-transport}
\end{equation}
The direction on the right has zero active component, so the
mixed response estimates~\eqref{eq:entrance-ordinary-phase-response}
and~\eqref{eq:entrance-ordinary-wall-response} apply to it.

\begin{proposition}[The active arrival column]
\label{prop:entrance-active-column}
On the domain of Proposition~\ref{prop:entrance-three-columns},
after enlarging its universal constant if necessary,
\begin{equation}
 |\partial_vQ|\leq C(u+vw^2).
 \label{eq:entrance-active-phase-column}
\end{equation}
With $H_0=uv+(vw)^2$, the logarithmic wall derivatives satisfy
\begin{equation}
 |v\partial_v\ell_U+\alpha_0|
       +k^2|v\partial_v\ell_W+\beta_0|
       \leq C(ku+w+LH_0).
 \label{eq:entrance-active-wall-response}
\end{equation}
In particular,
\begin{equation}
 |\partial_v\ell_U|\leq Ck/v,\qquad
 |\partial_v\ell_W|\leq C/v.
 \label{eq:entrance-active-wall-columns}
\end{equation}
\end{proposition}

\begin{proof}
The initial drift bound in~\eqref{eq:entrance-drift-radial-bounds}
gives $|G_0|\leq C_1H_0$. Also
$|\alpha_0|\leq12k$ and $|\beta_0|\leq9$ by
\eqref{eq:entrance-log-rates} and the incoming bounds.
For the direction $d_*$, the quantities entering the mixed
response obey
\begin{align}
 |(d_*)_u|+|(d_*)_w|&\leq12ku+9w,\notag\\
 J_*:=v|(d_*)_u|+(uv+v^2w)|(d_*)_w|
     &\leq12kuv+9uvw+9v^2w^2\leq21kH_0.
 \label{eq:entrance-transport-weights}
\end{align}
Since $H_0\leq2$ and $k\geq1$,
\eqref{eq:entrance-ordinary-phase-response} yields
\[
 |DQ[d_*]-G_0|
       \leq42KH_0+4F|G_0|,
 \qquad |DQ[d_*]|\leq C_2H_0.
\]
Apply~\eqref{eq:entrance-active-transport} with $p=r$ and divide
by $v>0$. The identity $H_0/v=u+vw^2$ proves
\eqref{eq:entrance-active-phase-column}.

For the walls, $(d_*)_u/u=\alpha_0$ and
$(d_*)_w/w=\beta_0$. Equations
\eqref{eq:entrance-ordinary-wall-response} and
\eqref{eq:entrance-transport-weights} give
\[
 |D\ell_U[d_*]-\alpha_0|
       +k^2|D\ell_W[d_*]-\beta_0|
 \leq T\bigl[12ku+9w+2L(C_1+21K)H_0\bigr].
\]
The transport identity for each logarithmic observable proves
\eqref{eq:entrance-active-wall-response}, including its signs.
Finally $Lv\leq1$ implies
$LH_0\leq u+w\leq2$, and hence
$ku+w+LH_0\leq4k$.
The first term of~\eqref{eq:entrance-active-wall-response} is
therefore at most $4Ck$; the second, after division by $k^2$,
is at most $4C$.
Adding $|\alpha_0|\leq12k$ or $|\beta_0|\leq9$ and dividing
by $v$ proves~\eqref{eq:entrance-active-wall-columns}.
\end{proof}

The two propositions estimate every input direction of the stable
radial phase and both wall amplitudes at the same arrival.
The physical core radius is obtained from this phase by subtracting
the endpoint radius correction of
Lemma~\ref{lem:entrance-radius-correction}.

\subsection{The radius at the next core}
\label{sec:entrance-physical-radius}

The stable radial coordinate controls the passage through a long
incoming segment. At the next core, the return map is expressed in
the core radius $\rho=H(M-1,V)$. The difference between these
two radii is quadratic in the output walls. Retaining those walls
in the chain rule makes the conversion uniform in the waiting time.

Use the input coordinates and arrival map of
Section~\ref{sec:entrance-variation}, and define
\begin{equation}
 F(z)=\rho\bigl(\mathcal P(\Psi(z))\bigr),\qquad
 z=(r,u,v,w).
 \label{eq:entrance-physical-return}
\end{equation}
All derivatives below are in these input coordinates, with
$k=H(m-1,v)$ fixed at the reference point.

\begin{proposition}[Physical arrival estimates]
\label{prop:entrance-physical-bounds}
There are universal constants $C>0$ and
$0<\varepsilon\leq10^{-4}$ such that, if
\[
 k\geq7/4,\qquad m\geq1,\qquad
 0<u,w\leq\varepsilon,\qquad 0<v<1,
\]
then $F$ is locally $C^2$. At $z=(r(y),u,v,w)$, put
$L=\log(1/v)$ and $\omega=e^{-2L/k}$. Then
\begin{align}
 |F-r|&\leq\frac Ck\bigl[uv+v^2w^2(1+\omega)\bigr],
 \label{eq:entrance-physical-value}\\
 |\partial_rF-1|
   &\leq\frac C{k^2}
       \bigl[uv+v^2w^2\{1+(1+L/k)\omega\}\bigr],
 \label{eq:entrance-physical-radial}\\
 |\partial_uF|&\leq Cv/k,\qquad
 |\partial_vF|\leq C(u+vw^2),\notag\\
 |\partial_wF|&\leq\frac Ck\bigl[uv+v^2w(1+\omega)\bigr].
 \label{eq:entrance-physical-walls}
\end{align}
\end{proposition}

Write $U_+=\mathcal P_U(y)$, $W_+=\mathcal P_W(y)$ and
$b_+=U_++W_+$. The decay estimates give
\begin{equation}
 U_+\leq uv\,a,\qquad W_+\leq wv\,c,\qquad
 a=e^{-kL/3},\quad c=e^{-L/k},\quad c^2=\omega.
 \label{eq:entrance-terminal-decay}
\end{equation}
Both $a$ and $c$ belong to $(0,1]$. The elementary inequalities
$xe^{-x}\leq1$ and $(1+x)e^{-x}\leq1$, for $x\geq0$, imply
\begin{equation}
 La\leq3/k,\qquad (1+L/k)\omega\leq1.
 \label{eq:entrance-terminal-clock}
\end{equation}
These bounds absorb the waiting length in radial derivatives.
The other columns require the wall amplitudes to remain visible.

\begin{lemma}[Endpoint products]
\label{lem:entrance-terminal-products}
Set $S=v^2w^2\omega$. For the positive inputs of
Proposition~\ref{prop:entrance-physical-bounds},
\begin{align}
 b_+^2&\leq2(uv+S),&
 kLb_+U_+&\leq6uv,\notag\\
 (L/k)b_+W_+&\leq3uv+(L/k)S,&
 b_+U_+&\leq2uv,\notag\\
 b_+W_+&\leq w(uv+v^2w\omega),&
 b_+&\leq2v.
 \label{eq:entrance-terminal-products}
\end{align}
\end{lemma}

\begin{proof}
All initial amplitudes are at most one. Equation
\eqref{eq:entrance-terminal-decay} gives
$U_+^2\leq uv$, $W_+^2\leq S$, and $U_+,W_+\leq v$.
This proves the first and last estimates.
Since $U_+,W_+\leq1$, it also gives
\[
 b_+U_+\leq2uv\,a,\qquad
 b_+W_+\leq uv\,a+S.
\]
Multiplication by $kL$ or $L/k$, followed by
\eqref{eq:entrance-terminal-clock} and $k\geq1$, proves the
two estimates containing $L$. Dropping $a\leq1$ gives
$b_+U_+\leq2uv$.
Finally $W_+\leq w$, so
$U_+W_+\leq uvw$ and
$b_+W_+\leq uvw+S=w(uv+v^2w\omega)$.
\end{proof}

Let $J=r-\rho$ be the correction from
Lemma~\ref{lem:entrance-radius-correction}, and set
\[
 E=J\circ\mathcal P\circ\Psi.
\]
The identity $F=Q-E$ holds on a neighborhood of the input.
For a direction $d$, let
$\xi=D(\mathcal P\circ\Psi)[d]$ be the actual endpoint variation.
The output active wall is identically one, hence $\xi_V=0$.
In endpoint radial coordinates the remaining components of $\xi$
are
\[
 DQ[d],\qquad U_+D\ell_U[d],\qquad W_+D\ell_W[d].
\]
The correction bounds therefore yield
\begin{equation}
 |DE[d]|\leq T\left[
       \frac{b_+^2}{k^2}|DQ[d]|
       +\frac{b_+}{k}
          \bigl(U_+|D\ell_U[d]|+W_+|D\ell_W[d]|\bigr)
                       \right]
 \label{eq:entrance-terminal-correction}
\end{equation}
for a universal $T>0$. The output remains in the incoming region
with reference radius $k$, so this is the same $k$ as in the
input estimates.

\begin{proof}[Proof of Proposition~\ref{prop:entrance-physical-bounds}]
Choose a common constant $A\geq1$ for the phase and logarithmic
wall estimates in Propositions~\ref{prop:entrance-three-columns}
and~\ref{prop:entrance-active-column}. Decrease $\varepsilon$ to
their common threshold. The regularity of the actual arrival and
the positivity of its radius give the stated $C^2$ regularity.
The value estimate is Proposition~\ref{prop:incoming-phase-value}.
It remains to convert the four derivative columns.

For the radial column, put $H=uv+(vw)^2\leq2$. Then
\[
 |Q_r|\leq1+2A,\qquad
 |(\ell_U)_r|\leq AL,\qquad
 |(\ell_W)_r|\leq AL/k^2.
\]
Using Lemma~\ref{lem:entrance-terminal-products} in
\eqref{eq:entrance-terminal-correction}, we obtain
\begin{align*}
 |E_r|
 &\leq\frac T{k^2}
       \left[2(1+2A)(uv+S)+A\{9uv+(L/k)S\}\right]\\
 &\leq\frac{T(2+13A)}{k^2}
                     \bigl[uv+(1+L/k)S\bigr].
\end{align*}
Adding $|Q_r-1|\leq AH/k^2$ proves
\eqref{eq:entrance-physical-radial}.

For the wall columns, define
\[
 J_0=uv+v^2w(1+\omega),\qquad K_0=u+vw^2.
\]
The endpoint products imply
\begin{gather*}
 \frac{b_+^2}{k^2}\leq4,\qquad
 b_+^2\leq4v,\qquad b_+^2\leq2J_0,\\
 \frac{b_+U_+}{u}\leq2v,\qquad
 \frac{b_+W_+}{w}\leq J_0,\qquad
 \frac{b_+U_+}{v}\leq2u,\qquad
 \frac{b_+W_+}{v}\leq K_0.
\end{gather*}
For example, $b_+^2\leq4v^2\leq4v$ follows from
$b_+\leq2v$, and $b_+^2\leq2J_0$ follows from
$w^2\leq w$. The final inequality follows from
$b_+W_+\leq uvw+v^2w^2\omega$ using $w,\omega\leq1$.
The divisions are legitimate because $u,v,w>0$.

The logarithmic estimates, with their singular initial terms
retained, read
\begin{align*}
 |(\ell_U)_u|&\leq1/u+A,&
 |(\ell_W)_u|&\leq A/k^2,\\
 |(\ell_U)_w|&\leq A,&
 |(\ell_W)_w|&\leq1/w+A/k^2,\\
 |(\ell_U)_v|&\leq Ak/v,&
 |(\ell_W)_v|&\leq A/v.
\end{align*}
For the strong column, the second term inside the brackets of
\eqref{eq:entrance-terminal-correction} is at most
\[
 \frac1k\left(\frac{b_+U_+}{u}+A b_+^2\right)
       \leq(2+4A)\frac vk.
\]
For the weak column it is at most
\[
 \frac1k\left(\frac{b_+W_+}{w}+A b_+^2\right)
       \leq(1+2A)\frac{J_0}k.
\]
For the active column it is at most
\[
 A\left(\frac{b_+U_+}{v}+\frac{b_+W_+}{kv}\right)
       \leq A(2u+K_0)\leq3AK_0.
\]
The first term in the correction has the same respective scales:
$|Q_u|\leq Av/k$, $|Q_w|\leq AJ_0/k$ and
$|Q_v|\leq AK_0$, while $b_+^2/k^2\leq4$.
Thus, with $B=T(2+8A)$,
\[
 |E_u|\leq Bv/k,\qquad
 |E_w|\leq BJ_0/k,\qquad
 |E_v|\leq BK_0.
\]
Since $DF=DQ-DE$, addition of the corresponding phase bounds
proves~\eqref{eq:entrance-physical-walls}.
A common enlargement of $C$ includes the value and radial bounds.
\end{proof}

One useful consequence expresses the estimates without a waiting
factor. Since $(1+L/k)\omega\leq1$ and $u+w\leq1$, a universal
constant $B$ gives
\begin{equation}
\begin{split}
 |F-r|+|F_r-1|&\leq Bv(u+v),\\
 |F_u|&\leq Bv,\qquad |F_v|\leq B(u+v).
\end{split}
\label{eq:entrance-compact-phase-bounds}
\end{equation}
Indeed, $uv+v^2w^2\leq v(u+v)$, $k\geq1$ and
$u+vw^2\leq u+v$. These bounds are adapted to composition with
the finite outgoing segment: its new growing wall is proportional
to the old weak wall.

\subsection{The connection phase at bounded radii}
\label{sec:compact-connection-phase}

The finite outgoing phase has the first-order expansion
$R-2-2u/R$. The incoming estimates now show that this expansion
also describes the radius at the next core entrance. The remaining
error contains the old weak wall as a factor, because that wall
becomes the growing wall of the incoming passage.

For the actual reflection of
Proposition~\ref{prop:compact-reflection-passage}, denote the
next core radius by $R_+(R,u,w)$. Choose the intermediate height
$\eta$ sufficiently small and then hold it fixed. Its reflected
entrance, in radial coordinates, is
\begin{equation}
 z_\eta(R,u,w)
     =\bigl(F_\eta(R,u,w),\,uB_U(R,u,w),\,
                         wB_W(R,u,w),\,\eta\bigr).
 \label{eq:compact-radial-entrance}
\end{equation}
Here $F_\eta$ is the finite outgoing phase and $B_U,B_W$ are the
positive factors from Lemma~\ref{lem:compact-outgoing-tail}.

\begin{lemma}[Error through the incoming segment]
\label{lem:compact-incoming-error}
There exists $\delta>0$ such that, for every fixed
$0<\eta\leq\delta$, there are $\varepsilon>0$ and $C_\eta>0$
with the following property. For
\[
 31/8\leq R\leq6,\qquad 0<u,w\leq\varepsilon,
\]
the actual reflection is defined and the function
$E_\eta=R_+-F_\eta$ is locally $C^2$. It satisfies
\begin{align}
 |E_\eta|+|\partial_RE_\eta|
     &\leq C_\eta w(u+w),\notag\\
 |\partial_uE_\eta|&\leq C_\eta w,\qquad
 |\partial_wE_\eta|\leq C_\eta(u+w).
 \label{eq:compact-incoming-error}
\end{align}
\end{lemma}

\begin{proof}
Take $\delta$ at most the universal stable-wall threshold in
Proposition~\ref{prop:entrance-physical-bounds}.
For fixed $\eta$, compactness of the finite outgoing family gives
a common signed neighborhood on which $F_\eta,B_U,B_W$ are
$C^2$, the two factors are positive, and
\[
 \|DF_\eta\|,\quad B_U,\quad B_W,\quad
 \|DB_U\|,\quad\|DB_W\|\leq A_\eta
\]
for some $A_\eta\geq1$. The bounds follow from the finite phase
regularity and~\eqref{eq:compact-tail-factor-bounds}.
Reduce the input threshold so that $u+w\leq1$,
$uB_U\leq\delta$, and $wB_W\leq1/2$.
The reflected entrance has $k_\eta\geq7/4$ and first coordinate
greater than one. The physical incoming estimates therefore apply.

At any given input choose its local incoming radial chart, and
write $F$ for the physical arrival radius in that chart.
The composition of actual first-arrival maps holds on a
neighborhood, so
\begin{equation*}
 R_+=F\circ z_\eta,\qquad
 E_\eta=F\circ z_\eta-F_\eta
\end{equation*}
there. This also proves the $C^2$ assertion.
In~\eqref{eq:entrance-compact-phase-bounds}, substitute the
incoming amplitudes
$\widetilde u=uB_U$, $\widetilde v=wB_W$ and
$\widetilde w=\eta$. With $b=u+w$, the result is
\begin{align*}
 |E_\eta|+|F_r-1|&\leq B A_\eta^2 wb,\\
 |F_u|&\leq B A_\eta w,\qquad
 |F_v|\leq B A_\eta b.
\end{align*}
The derivatives of $F$ here are evaluated at $z_\eta$.

For $h=(h_R,h_u,h_w)$, the chain rule gives the exact identity
\begin{equation*}
\begin{split}
 DE_\eta[h]={}&(F_r-1)DF_\eta[h]\\
 &+F_u\bigl(B_Uh_u+u\,DB_U[h]\bigr)\\
 &+F_v\bigl(B_Wh_w+w\,DB_W[h]\bigr).
\end{split}
\end{equation*}
The fourth coordinate of $z_\eta$ is constant.
Each of the three terms containing a derivative of
$F_\eta,B_U,B_W$ is bounded, for any unit coordinate direction,
by a constant depending on $\eta$ times $wb$.
For example, the latter two are at most
$BA_\eta^2wu$ and $BA_\eta^2bw$.
In the radial direction these are all the terms.
In the $u$ direction there is in addition $F_uB_U$, bounded
by $BA_\eta^2w$; in the $w$ direction there is
$F_vB_W$, bounded by $BA_\eta^2b$.
Use $b,w\leq1$ and enlarge the common constant to obtain
\eqref{eq:compact-incoming-error}.
\end{proof}

\begin{proposition}[Expansion of the actual connection phase]
\label{prop:compact-connection-phase}
There are $\varepsilon>0$ and $C>0$ such that, for
$31/8\leq R\leq6$ and $0<u,w\leq\varepsilon$, the same actual
reflection is locally $C^2$ and its next core radius satisfies
\begin{align}
 \left|R_+(R,u,w)-\left(R-2-\frac{2u}{R}\right)\right|
     &\leq C(u+w)^2,\label{eq:compact-phase-expansion}\\
 |\partial_RR_+-1|&\leq C(u+w^2),
 \label{eq:compact-phase-radial}\\
 \left|\partial_uR_++\frac2R\right|+|\partial_wR_+|
     &\leq C(u+w).
 \label{eq:compact-phase-walls}
\end{align}
\end{proposition}

\begin{proof}
Fix one height $\eta$ allowed by
Lemma~\ref{lem:compact-incoming-error}, and take a common
input threshold with Proposition~\ref{prop:finite-phase-expansion}.
The identity $R_+=F_\eta+E_\eta$ and $w(u+w)\leq(u+w)^2$
give~\eqref{eq:compact-phase-expansion}.
For the radial derivative, use the stronger finite estimate
$|\partial_RF_\eta-1|\leq C_\eta(u+w^2)$ and observe that
\[
 w(u+w)=uw+w^2\leq u+w^2.
\]
This proves~\eqref{eq:compact-phase-radial}.
The two wall derivatives follow by adding
\eqref{eq:finite-phase-wall-bound} to the corresponding bounds
in~\eqref{eq:compact-incoming-error}.
The constant is fixed once $\eta$ has been chosen.
\end{proof}

Thus the first-order strong-wall response survives the entire
connection. The expansion has no linear weak-wall term, and the
radial derivative retains the more precise scale $u+w^2$.
These distinctions will matter when the phase estimate is combined
with the contraction of the two output walls.

\subsection{Cone control and uniform reflections}
\label{sec:reflection-uniform}

The phase estimate controls how a connection changes the radial
parameter. To carry a family of orbits through the connection,
we also need its transverse slope. The powers of the small growing
wall in~\eqref{eq:compact-reflection-wall-powers} provide enough
decay to absorb both the logarithmic waiting length and the
singular derivatives of the initial amplitudes. We first prove this
at bounded radii, then combine the result with the long reflection.

For now let $31/8\leq R\leq6$ and fix an intermediate height
$\eta$ small enough for the incoming estimates. Write
\[
 \mathcal F(R,u,w)=(R_+,u_+,w_+),\qquad b=u+w.
\]
All wall amplitudes are positive. The directions considered below
are the normalized vectors in the radial cone
\eqref{eq:core-radial-cone}:
\begin{equation}
 h=(1,\xi,\zeta),\qquad
 |\xi|\leq\sqrt u,\qquad |\zeta|\leq\sqrt w.
 \label{eq:compact-reflection-directions}
\end{equation}
We decrease the wall threshold as needed, always uniformly in $R$.
Constants may depend on the fixed height $\eta$.

\begin{lemma}[Logarithmic wall response]
\label{lem:compact-reflection-logs}
For sufficiently small positive $u,w$, the actual output walls
satisfy, in every direction~\eqref{eq:compact-reflection-directions},
\begin{align}
 |D\log u_+[h]|
  &\leq C_\eta\left(1+|\log w|+\frac1{\sqrt u}
                                      +\frac1{\sqrt w}\right),
 \notag\\
 |D\log w_+[h]|
  &\leq C_\eta\left(1+|\log w|+\frac1{\sqrt w}\right).
 \label{eq:compact-reflection-log-bounds}
\end{align}
\end{lemma}

\begin{proof}
Recall the reflected entrance coordinates
\[
 z_\eta=(F_\eta,\widetilde u,\widetilde v,\eta),
 \qquad \widetilde u=uB_U,\quad \widetilde v=wB_W,
\]
from~\eqref{eq:compact-radial-entrance}. The finite factors,
their inverses, and the differentials of their logarithms are
uniformly bounded on a fixed neighborhood of the reference
segment. The same is true of $DF_\eta$ and $DB_U$.
Since $u,w\leq1$, every direction in
\eqref{eq:compact-reflection-directions} has maximum norm one.
It follows that, for $d=Dz_\eta[h]$, there is $A_\eta\geq1$ such that
\begin{align}
 |d_r|,\ |d_u|&\leq A_\eta,\qquad d_w=0,\notag\\
 |d_u|&\leq\widetilde u
                    \left(A_\eta+\frac1{\sqrt u}\right),&
 |d_v|&\leq\widetilde v
                    \left(A_\eta+\frac1{\sqrt w}\right).
 \label{eq:compact-entrance-tangent}
\end{align}
For the relative bounds, differentiate the factored coordinates:
\[
 d_u=B_U\bigl(\xi+u\,D\log B_U[h]\bigr),\qquad
 d_v=B_W\bigl(\zeta+w\,D\log B_W[h]\bigr).
\]
Then use $\sqrt u=u/\sqrt u$ and
$\sqrt w=w/\sqrt w$. The separate absolute bound on $d_u$
follows directly from $d_u=B_U\xi+u\,DB_U[h]$.

The incoming waiting length satisfies
\begin{equation}
 0\leq L_\eta=\log(1/\widetilde v)
       \leq A_\eta+|\log w|.
 \label{eq:compact-entrance-log-length}
\end{equation}
Indeed, $-\log B_W\leq B_W^{-1}$, and the inverse factor is
bounded. The entrance has $7/4\leq k_\eta<4$.
Apply Propositions~\ref{prop:entrance-three-columns}
and~\ref{prop:entrance-active-column} in its radial chart.
For a universal $B>0$, the columns used in this composition obey
\begin{align*}
 |(\ell_U)_r|&\leq BL_\eta,&
 |(\ell_U)_u-1/\widetilde u|&\leq B,&
 |(\ell_U)_v|&\leq4B/\widetilde v,\\
 |(\ell_W)_r|&\leq BL_\eta,&
 |(\ell_W)_u|&\leq B,&
 |(\ell_W)_v|&\leq B/\widetilde v.
\end{align*}
The coordinate $w$ in this chart equals the fixed height $\eta$,
so its column makes no contribution.

The actual composition holds on a neighborhood of the input.
Its chain rule identifies
$D\log u_+[h]=D\ell_U[d]$ and
$D\log w_+[h]=D\ell_W[d]$. Thus
\begin{align*}
 |D\log u_+[h]|
 &\leq BA_\eta L_\eta
       +\frac{|d_u|}{\widetilde u}+B|d_u|
       +4B\frac{|d_v|}{\widetilde v},\\
 |D\log w_+[h]|
 &\leq BA_\eta L_\eta+B|d_u|
       +B\frac{|d_v|}{\widetilde v}.
\end{align*}
Substitution of~\eqref{eq:compact-entrance-tangent}
and~\eqref{eq:compact-entrance-log-length} proves the result.
In particular, the weak output uses the absolute bound on $d_u$;
its estimate has no inverse power of $u$.
\end{proof}

\begin{lemma}[Transverse response]
\label{lem:compact-reflection-weighted-walls}
After reducing the input threshold if necessary, there is
$C_\eta>0$ such that
\begin{equation}
 |Du_+[h]|\leq C_\eta b^{19/24}\sqrt{u_+},\qquad
 |Dw_+[h]|\leq C_\eta b^{2/9}\sqrt{w_+}
 \label{eq:compact-weighted-wall-bounds}
\end{equation}
for every direction~\eqref{eq:compact-reflection-directions}.
\end{lemma}

\begin{proof}
For $0<w\leq1$,
\begin{equation*}
 \sqrt w(1+|\log w|)\leq2.
\end{equation*}
To prove this, set $s=\sqrt w$. The inequality
$\log s\geq1-1/s$ gives
$s(1-2\log s)\leq2-s\leq2$.
The wall decay of Proposition~\ref{prop:compact-reflection-passage}
gives, with a fixed $A_\eta>0$,
\begin{equation}
 \sqrt{u_+}\leq\sqrt{A_\eta}\sqrt u\,w^{19/24},\qquad
 \sqrt{w_+}\leq\sqrt{A_\eta}\,w^{13/18}.
 \label{eq:compact-output-square-roots}
\end{equation}

For the strong wall, the factor in
\eqref{eq:compact-reflection-log-bounds} has the decomposition
\begin{align*}
 &\sqrt u\,w^{19/24}
      \left(1+|\log w|+\frac1{\sqrt u}+\frac1{\sqrt w}\right)
 \\
 &\qquad=\sqrt u\,w^{7/24}
             \bigl[\sqrt w(1+|\log w|)+1\bigr]+w^{19/24}
 \\
 &\qquad\leq3\sqrt u\,w^{7/24}+w^{19/24}
       \leq4b^{19/24}.
\end{align*}
The last step uses
$\sqrt u\,w^{7/24}\leq b^{1/2}b^{7/24}$ and $w\leq b$.
For the weak wall the corresponding calculation is
\begin{align*}
 w^{13/18}\left(1+|\log w|+\frac1{\sqrt w}\right)
 &=w^{2/9}\bigl[\sqrt w(1+|\log w|)+1\bigr]\\
 &\leq3w^{2/9}\leq3b^{2/9}.
\end{align*}
Multiply the logarithmic response bounds by the appropriate
square root in~\eqref{eq:compact-output-square-roots}.
Since $Du_+=u_+D\log u_+$ and $Dw_+=w_+D\log w_+$,
one further multiplication by the output square root proves
\eqref{eq:compact-weighted-wall-bounds}.
\end{proof}

These estimates are uniform over the ratio of the two incoming
walls. In particular, the exponent $2/9$ in the weak output
comes from $13/18-1/2$: the available wall decay exceeds the
square-root singularity of its input derivative.

The phase derivative has a positive lower bound on the same
directions. This supplies the normalization needed to compare
input and output slopes.

\begin{proposition}[Strict cone preservation at bounded radii]
\label{prop:compact-reflection-cone}
There are $\varepsilon>0$ and $C>0$ such that, for
$31/8\leq R\leq6$ and $0<u,w\leq\varepsilon$, the actual
reflection is locally $C^2$, and for every
$h$ in~\eqref{eq:compact-reflection-directions}, with
$d=D\mathcal F[h]$,
\begin{align}
 d_R&\geq\tfrac12,&
 |d_R-1|&\leq C(\sqrt u+w\sqrt w),\notag\\
 |d_u|&\leq Cb^{2/9}\sqrt{u_+}\,d_R,&
 |d_w|&\leq Cb^{2/9}\sqrt{w_+}\,d_R,
 \label{eq:compact-reflection-cone}\\
 Cb^{2/9}&<\tfrac12.&&\notag
\end{align}
Consequently the radial cone is strictly preserved.
\end{proposition}

\begin{proof}
Let $P$ be a common constant for the phase bounds of
Proposition~\ref{prop:compact-connection-phase}.
For $u,w\leq1$, those bounds give
\[
 |(R_+)_R-1|\leq P(u+w^2),\qquad
 |(R_+)_u|\leq1+2P,\qquad |(R_+)_w|\leq P(u+w),
\]
where $2/R\leq1$ was used in the strong column.
The differential on $h=(1,\xi,\zeta)$ therefore satisfies
\begin{align}
 |d_R-1|
 &\leq P(u+w^2)+(1+2P)\sqrt u+P(u+w)\sqrt w\notag\\
 &\leq(4P+1)(\sqrt u+w\sqrt w).
 \label{eq:compact-phase-cone-error}
\end{align}
Here $u\leq\sqrt u$, $w^2\leq w\sqrt w$, and
$u\sqrt w\leq\sqrt u$.
Put $K=4P+1$ and choose the threshold so that
\[
 \varepsilon\leq\tfrac12,\qquad
 \sqrt\varepsilon\leq\frac1{4K}.
\]
Then $\sqrt u+w\sqrt w\leq2\sqrt\varepsilon$, and
\eqref{eq:compact-phase-cone-error} implies $d_R\geq1/2$.

Let $W$ be the constant in
Lemma~\ref{lem:compact-reflection-weighted-walls}.
Since $b\leq1$ and $19/24>2/9$, both transverse estimates
are bounded by $Wb^{2/9}$ times the respective output square
root. Choose $C\geq\max(K,2W)$.
The lower bound on $d_R$ gives $W\leq Cd_R$, which proves
the two slope estimates in~\eqref{eq:compact-reflection-cone}.
Finally reduce $\varepsilon$ so that
$C(2\varepsilon)^{2/9}<1/2$.
For a nonzero vector of the full radial cone, division by
its positive radial component reduces to
\eqref{eq:compact-reflection-directions}; homogeneity gives
the asserted strict preservation.
\end{proof}

The connection is now controlled across the whole reflection
range. We state the result in the same coordinates as the
uniform core return. The arrival time is measured in the original
normalized time $t$.

\begin{theorem}[Uniform reflection estimates]
\label{thm:uniform-reflection}
There are constants $C>0$ and $0<\varepsilon\leq10^{-4}$
such that, for
\begin{equation}
 R\geq31/8,\qquad
 0<u,w\leq\varepsilon/R,
 \label{eq:uniform-reflection-domain}
\end{equation}
the exact orbit from
$(1-\sqrt{R^2-1},u,1,w)$ has a first positive arrival
at the old wall $W=1$. Its time $T$ and the reflected return
$\mathcal F(R,u,w)=(R_+,u_+,w_+)$ are locally $C^2$.
The reflected arrival state is
$(1+\sqrt{R_+^2-1},u_+,1,w_+)$, and
\begin{equation}
 |R_+-(R-2)|\leq\frac{C(u+w)}R,\qquad
 0<u_+\leq u,\qquad0<w_+\leq w.
 \label{eq:uniform-reflection-values}
\end{equation}
For every $h$ in~\eqref{eq:compact-reflection-directions},
write $d=D\mathcal F[h]$. Then
\begin{align}
 d_R&\geq\tfrac12,&
 |d_R-1|&\leq\frac{C\sqrt{u+w}}R,\notag\\
 |\log d_R|&\leq\frac{C\sqrt{u+w}}R,&
 |d_u|&\leq\sqrt{u_+}\,d_R,\qquad
 |d_w|\leq\sqrt{w_+}\,d_R.
 \label{eq:uniform-reflection-derivatives}
\end{align}
\end{theorem}

\begin{proof}
First put the estimates for bounded radii in the stated form.
Fix a height $\eta$ allowed by the preceding results, and take
a common threshold for their existence, phase, wall and cone
estimates. Restrict it further so that $b=u+w\leq1$.
With $P$ denoting the constant in
Proposition~\ref{prop:compact-connection-phase}, its expansion gives
\[
 |R_+-(R-2)|\leq P b^2+2u/R\leq(P+1)b.
\]
As $R\leq6$, this is at most $6(P+1)b/R$.
Likewise
\[
 \sqrt u+w\sqrt w\leq2\sqrt b
 \quad\Longrightarrow\quad
 |d_R-1|\leq 12K\sqrt b/R
\]
for a suitable constant $K$ from
Proposition~\ref{prop:compact-reflection-cone}.
Its transverse factor is less than $1/2$, hence at most one.
The wall nonincrease is
\eqref{eq:compact-reflection-wall-powers}.
The value, additive derivative and cone bounds therefore hold
on $[31/8,6]$, with some constants $\varepsilon_c,C_c>0$.

On $R\geq11/2$, Corollary~\ref{cor:long-reflection-estimates}
gives the same conclusions with threshold
$\varepsilon_\ell/R$ and error constant at most $300000$.
Both constructions describe the first arrival at the old
$W=1$ section. The arrival remains valid on neighborhoods,
so uniqueness identifies their times and maps there, including
on the overlapping interval. Their differentials thus belong
to this single reflection map.

Take
\[
 \varepsilon=\min(\varepsilon_c,\varepsilon_\ell,10^{-4}),
 \qquad C_0=\max(C_c,300000).
\]
For $R\geq11/2$ use the long estimate.
For $31/8\leq R<11/2$, the hypothesis
$u,w\leq\varepsilon/R$ implies $u,w\leq\varepsilon_c$,
and the estimate for bounded radii applies.
This proves the value and additive derivative estimates with
constant $C_0$, together with the regularity and cone assertions.
At the actual arrival the reflected shear satisfies $M_+>1$
and the active wall equals one. Solving
$R_+^2=(M_+-1)^2+1$ yields the stated reconstruction.

Finally, for every $a\geq1/2$,
\begin{equation}
 |\log a|\leq2|a-1|.
 \label{eq:positive-log-error}
\end{equation}
Indeed, $1/a-1\leq2|a-1|$, while
$1-1/a\leq\log a\leq a-1$.
Apply~\eqref{eq:positive-log-error} to $a=d_R$
and replace $C_0$ by $C=2C_0$.
\end{proof}

Core passages and reflections now preserve the same radial
cone. Their phase errors are controlled by the amplitudes, and
their derivative errors by the square roots of those amplitudes.
The logarithmic estimate is suited to successive passages,
because logarithms turn the product of radial derivatives into
a sum. To close an era, it remains to estimate the final connection,
where the change of frame differs from a reflection.

\section{The terminal connection}
\label{sec:terminal-connections}

At the last core of an era, a cyclic change of axes replaces the
reflection. The new reciprocal radius is the bounded phase that enters
the next inverse branch. We determine this phase and its derivatives,
together with the transverse contraction needed at the next entrance.

\subsection{Passage across the cyclic change of axes}
\label{sec:terminal-passage}

Write the terminal exit radius as
\[
 R_0=2+2\alpha,\qquad 0<\alpha\leq1.
\]
The new projective denominator is of order $\alpha^2$. To enter the
next core with small transverse walls, we follow the departing wall
down to a height
\begin{equation}
 h=\eta\alpha^J,\qquad
 L=\log(1/h)=\log(1/\eta)+J\log(1/\alpha).
 \label{eq:terminal-height}
\end{equation}
Here $\eta$ and the integer $J$ will be chosen once. The outgoing
segment can become long as $\alpha$ tends to zero, but its wall
rates have size $\alpha$ apart from integrable terms. This permits
uniform control before changing frames.

\subsubsection{Descent to the auxiliary section}

Start at the downward core exit
\begin{equation}
 y_-(R_0,u,w)=(1-\sqrt{R_0^2-1},u,1,w).
 \label{eq:terminal-entry}
\end{equation}
We allow signed $u,w$ in this first passage. This will give ordinary
smooth dependence at points where a wall vanishes. Denote the first
arrival at $V=h$ by $S_h$, and the state there by $y_h$.

\begin{lemma}[Uniform outgoing passage]
\label{lem:terminal-outgoing}
Fix $0<\eta<1$ and an integer $J\geq1$. There are constants
$B\geq2$ and $\varepsilon>0$ such that, if
\begin{equation}
 0<\alpha\leq1,\qquad 0<b\leq\varepsilon\alpha^J,\qquad
 |u|+|w|\leq b,
 \label{eq:terminal-outgoing-domain}
\end{equation}
the actual orbit from~\eqref{eq:terminal-entry} reaches $V=h$
for the first time at $S_h>0$. Throughout this segment,
\begin{gather}
 A\geq\frac18,\qquad M<0,\qquad
 \frac74<\rho<\frac{17}{4},\qquad h\leq V\leq1,
 \quad \rho=H(M-1,V),
 \label{eq:terminal-outgoing-region}\\
 |U|+|W|\leq\frac{Bb}{2},\qquad
 |\rho-R_0|\leq40Bb,\qquad
 \rho>2+\alpha,\qquad |U|\leq\frac V2.
 \label{eq:terminal-outgoing-bounds}
\end{gather}
There are positive wall multipliers $B_U(t),B_W(t)$ with
\begin{equation}
 U(t)=uB_U(t),\qquad W(t)=wB_W(t),\qquad
 \frac2B\leq B_U(t),B_W(t)\leq\frac B2.
 \label{eq:terminal-outgoing-multipliers}
\end{equation}
The departing wall is strictly decreasing and
\begin{equation}
 0<S_h\leq16L.
 \label{eq:terminal-outgoing-time}
\end{equation}
For each such passage, holding its numerical height $h$ fixed,
the arrival time and state are $C^2$ on a neighborhood of
$(R_0,u,w)$.
\end{lemma}

\begin{proof}
Use the decreasing wall as a clock, $\sigma=-\log V$. On the
downward branch set
\[
 g=\sqrt{\rho^2-V^2}=1-M,\qquad q_-=g+C,\qquad C=U(V+W-U).
\]
Then $d\sigma/d\tau=q_-$ and $V=e^{-\sigma}$. The energy identity
and the two transverse equations give
\begin{align}
 \frac{d\rho}{d\sigma}
   &=\frac{-C\rho-g(U-W)^2/\rho}{q_-},\notag\\
 \frac{dU}{d\sigma}&=a_U U,\qquad
 a_U=\frac{2g-\rho^2+2VW-W^2+U^2}{2q_-},\notag\\
 \frac{dW}{d\sigma}&=a_W W,\qquad
 a_W=\frac{g-2-C}{q_-}.
 \label{eq:terminal-outgoing-field}
\end{align}
On the region
\begin{equation}
 \frac74\leq\rho\leq\frac{17}{4},\qquad
 |U|,|W|\leq\frac1{100},\qquad 0\leq V\leq1,
 \label{eq:terminal-clock-region}
\end{equation}
one has $1<g\leq\rho$ and $q_-\geq1/2$. The latter follows from
$|C|\leq |U|V+(|U|+|W|)^2$. At zero transverse walls the rates
are
\begin{align}
 a_U^0&=-\frac{\rho-2}{2}
             -\frac{\rho V^2}{2g(\rho+g)},\notag\\
 a_W^0&=\frac{\rho-2}{\rho}
             -\frac{2V^2}{\rho g(\rho+g)}.
 \label{eq:terminal-boundary-rates}
\end{align}
These identities use $\rho-g=V^2/(\rho+g)$. In particular,
\begin{equation}
 |a_U^0|+|a_W^0|
       \leq10\bigl(\alpha+|\rho-R_0|+V^2\bigr).
 \label{eq:terminal-boundary-rate-bound}
\end{equation}
For example, the two fractions involving $V^2$ in
\eqref{eq:terminal-boundary-rates} are at most $5V^2$ and
$2V^2$, respectively, and
$|\rho-2|\leq|\rho-R_0|+2\alpha$.

Put $\beta=|U|+|W|$. The differences from the boundary rates are
\[
 a_U-a_U^0=\frac{2VW-W^2+U^2-2Ca_U^0}{2q_-},
 \qquad
 a_W-a_W^0=-\frac{C(1+a_W^0)}{q_-}.
\]
On~\eqref{eq:terminal-clock-region},
$|a_U^0|\leq20$, $|a_W^0|\leq7$, and hence
\begin{align}
 \left|\frac{d\rho}{d\sigma}\right|
       &\leq20\bigl(|U|V+\beta^2\bigr),\notag\\
 |a_j-a_j^0|&\leq100(\beta V+\beta^2),
                       \qquad j=U,W.
 \label{eq:terminal-perturbation-rates}
\end{align}
For the first inequality, use $g/\rho\leq1$,
$(U-W)^2\leq\beta^2$, $\rho\leq5$ and $q_-\geq1/2$.
The other two follow directly from the displayed difference formulas.

We now close these estimates uniformly over the full clock interval.
The elementary inequality $x e^{-x}\leq e^{-1}$ for $x\geq0$
gives
\begin{align}
 \alpha L&\leq K:=\log(1/\eta)+J e^{-1},\notag\\
 \alpha^J(1+L)&\leq Q:=1+\log(1/\eta)+e^{-1}.
 \label{eq:terminal-clock-budgets}
\end{align}
Set $B=2\exp(10K+6)$. On any existing prefix $0\leq\sigma\leq T\leq L$
assume, in addition to~\eqref{eq:terminal-clock-region},
\begin{equation}
 \beta\leq Bb,\qquad |\rho-R_0|\leq80Bb.
 \label{eq:terminal-bootstrap-region}
\end{equation}
Integrating~\eqref{eq:terminal-boundary-rate-bound} and
\eqref{eq:terminal-perturbation-rates}, using
$\int_0^T e^{-\sigma}\dd\sigma\leq1$ and
$\int_0^T e^{-2\sigma}\dd\sigma\leq1/2$, yields
\begin{align*}
 \left|\int_0^T a_j\dd\sigma\right|
   &\leq10\alpha T+800BbT+100(Bb)^2T+100Bb+5,\\
 |\rho(T)-R_0|&\leq20\bigl[Bb+(Bb)^2T\bigr].
\end{align*}
Choose a constant $\delta>0$, depending on $B$, so small that
$b(1+T)\leq\delta$ makes the first right-hand side at most
$10K+6$ and the second at most $40Bb$. For instance,
\[
 \delta\leq\frac1{900B+100B^2+1}
\]
suffices. Define
$\Lambda_j(T)=\exp(\int_0^T a_j\dd\sigma)$.
The scalar equations give $U(T)=u\Lambda_U(T)$ and
$W(T)=w\Lambda_W(T)$ in this clock, including for signed or zero
inputs. Thus~\eqref{eq:terminal-bootstrap-region} improves to
\[
 \frac2B\leq\Lambda_j(T)\leq\frac B2,\qquad
 \beta(T)\leq\frac{Bb}{2},\qquad
 |\rho(T)-R_0|\leq40Bb.
\]
Take $\varepsilon Q\leq\delta$ and
$B\varepsilon\leq\min(1/1000,\eta)$. Equations
\eqref{eq:terminal-outgoing-domain} and
\eqref{eq:terminal-clock-budgets} ensure all the preceding smallness
conditions. They also give
\begin{equation*}
 Bb\leq\frac{\alpha}{1000},\qquad Bb\leq h.
\end{equation*}
The improved bounds put $\rho$ strictly between $7/4$ and $17/4$
and both walls strictly below $1/100$. Continuity therefore extends
the improved bounds over every existing prefix. Their last two
consequences in~\eqref{eq:terminal-outgoing-bounds} follow from
$\rho\geq2+2\alpha-40Bb$ and $V\geq h\geq Bb$.

To prove arrival at the lower section, return to the normalized flow.
It exists for all positive time also for signed initial walls on $G=1$:
the proof of Lemma~\ref{lem:forward} bounds $|N_i(t)|$ by
$|N_i(0)|e^t$ and then bounds the shear using absolute values of
the curvature products. Continue the orbit in the closed region
given by $M\leq0$, \eqref{eq:terminal-clock-region},
$h\leq V\leq1$ and $A\geq1/16$. In this region,
\begin{equation*}
 0<D\leq48,\qquad A=\frac6D\geq\frac18.
\end{equation*}
Indeed, $-5\leq M<0$ follows from the radius and active-wall bounds.
In~\eqref{eq:projective-inverse} the cross term has absolute
value at most one, while $U^2\leq1$ and $(V-W)^2\leq4$.
These bounds give both positivity of $D$ and its stated upper bound.

On every prefix of this region, the clock is strictly increasing and
its inverse converts the actual orbit into
\eqref{eq:terminal-outgoing-field}. Thus all the improved estimates
already proved apply. Before $V=h$, each boundary condition has a
strict margin, except $V=1$, where $dV/dt=-Aq_-V<0$ points inward.
The region can therefore be continued until the lower section is
reached. Moreover,
\[
 \frac{d\sigma}{dt}=Aq_-\geq\frac1{16}.
\]
As long as $V>h$ one has $\sigma<L$, so the segment cannot last
longer than $16L$. This proves existence, strict decrease, first
arrival and~\eqref{eq:terminal-outgoing-time}.
The multipliers in original time are
$B_j(t)=\Lambda_j(-\log V(t))$, giving
\eqref{eq:terminal-outgoing-multipliers}.

Finally fix $h$ at its value for the given input. On this finite
segment the chart is positive and $dV/dt<0$. These properties
persist on a neighborhood of the segment and its moving endpoint.
The implicit function theorem gives a $C^2$ arrival time, and
strict decrease identifies it with the first arrival. Composing
with the flow gives the $C^2$ arrival state, including for zero or
signed transverse walls.
\end{proof}

\subsubsection{The cyclic change of frame}

The normalized permutation $\mathsf C$ in~\eqref{eq:axis-actions}
has the following projective expression:
\begin{align}
 \mathcal H&=(M+1)^2+U^2+V^2+W^2-2UV-2UW-2VW,\notag\\
 \mathsf C_p(M,U,V,W)
   &=\left(1-\frac{4(M+1)}{\mathcal H},
             \frac{4V}{\mathcal H},
             \frac{4W}{\mathcal H},
             \frac{4U}{\mathcal H}\right).
 \label{eq:terminal-projective-cycle}
\end{align}
Substitution in~\eqref{eq:projective-coordinates} gives
\begin{equation}
 A_{\rm new}=\frac{A\mathcal H}{4}.
 \label{eq:terminal-cycle-clock}
\end{equation}
Thus $\mathcal H>0$ ensures that both frames describe the same
orbit in valid charts. The permutation commutes with the flow in
original time; the two projective clocks have the ratio displayed
in~\eqref{eq:terminal-cycle-clock}.

The small denominator can be estimated directly along the whole
outgoing segment. For $M=1-g$ and $g=\sqrt{\rho^2-V^2}$,
\begin{equation}
 \mathcal H=(\rho-2)^2+\frac{4V^2}{\rho+g}
                         +(U-W)^2-2V(U+W).
 \label{eq:terminal-cycle-split}
\end{equation}
This identity separates the radial scale from the wall error.

\begin{lemma}[Cyclic entrance estimates]
\label{lem:terminal-cycle-entrance}
Fix $0<\eta\leq1/100$ and an integer $J\geq2$. There are
$C_*>0$ and $\varepsilon>0$ such that, if
\begin{equation}
 0<\alpha\leq1,\qquad
 0<b\leq\varepsilon\alpha^{2J},\qquad |u|+|w|\leq b,
 \label{eq:terminal-cycle-domain}
\end{equation}
the outgoing segment of Lemma~\ref{lem:terminal-outgoing} satisfies
\begin{equation}
 \mathcal H>\frac{39}{10}\alpha^2+\frac25V^2,\qquad
 |V_{\rm new}|\leq\frac{2C_*b}{\alpha^2}\leq\frac1{5000}.
 \label{eq:terminal-cycle-prefix}
\end{equation}
At its endpoint write
$z=\mathsf C_p y_h=(m_e,u_e,v_e,w_e)$ and
$k=H(m_e-1,v_e)$. Then
\begin{gather}
 \frac{399}{100}\alpha^2<\mathcal H(y_h)
                         <\frac{401}{100}\alpha^2,
 \label{eq:terminal-cycle-end-denom}\\
 \frac{19}{10\alpha}<m_e-1<\frac{21}{10\alpha},
 \qquad \frac{19}{10\alpha}<k<\frac{11}{5\alpha},
 \label{eq:terminal-cycle-end-radius}\\
 \frac{\eta}{2}\alpha^{J-2}\leq u_e\leq2\eta\alpha^{J-2},
 \qquad |v_e|,|w_e|\leq\frac{2C_*b}{\alpha^2}.
 \label{eq:terminal-cycle-end-walls}
\end{gather}
For positive input walls, $v_e$ and $w_e$ are positive.
The cyclic chart remains positive throughout the outgoing segment.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:terminal-outgoing} and take $C_*=40B$.
After decreasing $\varepsilon$, its estimates apply and, with
$E=C_*b$, give
\[
 |\rho-R_0|\leq E,\qquad |U|+|W|\leq E,\qquad
 E\leq\frac{\alpha^2}{10000}\leq\frac{\alpha}{10000}.
\]
Here $\alpha^{2J}\leq\alpha^J$ ensures the previous smallness
condition, and $\alpha^{2J}\leq\alpha^2$ gives the new one.
In~\eqref{eq:terminal-cycle-split},
$\rho+g\leq9$ and $\rho-2\geq(199/100)\alpha$.
The inequality $2VE\leq V^2/100+100E^2$ therefore yields
\[
 \mathcal H\geq
  \left(\frac{199}{100}\right)^2\alpha^2
       -100\left(\frac{\alpha}{10000}\right)^2
       +\left(\frac49-\frac1{100}\right)V^2
  >\frac{39}{10}\alpha^2+\frac25V^2.
\]
The wall formula in~\eqref{eq:terminal-projective-cycle} implies
$|4W/\mathcal H|\leq2E/\alpha^2\leq1/5000$.
Together with~\eqref{eq:terminal-cycle-clock}, this proves
the assertions along the segment.

At $V=h$ we have $V\leq\alpha/100$. Now
$\rho+g\geq3$ and
\[
 \frac{19999}{10000}\alpha\leq\rho-2
                        \leq\frac{20001}{10000}\alpha.
\]
The part of $\mathcal H$ involving the two transverse walls
has absolute value at most
\[
 E^2+2VE\leq
       \left(\frac{\alpha}{10000}\right)^2
          +2\frac{\alpha}{100}\frac{\alpha}{10000}.
\]
The remaining correction $4V^2/(\rho+g)$ lies between zero
and $4\alpha^2/(3\cdot10000)$. Substitution in
\eqref{eq:terminal-cycle-split} proves
\eqref{eq:terminal-cycle-end-denom}.

At the same endpoint,
\begin{equation}
 \frac{199}{100}\alpha<g-2<\frac{201}{100}\alpha.
 \label{eq:terminal-cycle-gap}
\end{equation}
The upper bound follows from $g\leq\rho$. For the lower bound,
the preceding lower bound for $\rho$ and $V\leq\alpha/100$
give
$\rho^2-V^2>(2+(199/100)\alpha)^2$ by expansion.
Since $g\geq0$, taking square roots proves it.
As $m_e-1=4(g-2)/\mathcal H$, equations
\eqref{eq:terminal-cycle-end-denom} and
\eqref{eq:terminal-cycle-gap} give the first pair of bounds in
\eqref{eq:terminal-cycle-end-radius}. The second follows from
\[
 m_e-1\leq H(m_e-1,v_e)\leq m_e-1+|v_e|,
 \qquad |v_e|\leq1/5000,\quad \alpha\leq1.
\]
Finally $u_e=4h/\mathcal H$ gives its two bounds, and
$v_e=4W_h/\mathcal H$, $w_e=4U_h/\mathcal H$ give the others.
Their positivity follows from
\eqref{eq:terminal-outgoing-multipliers}.
\end{proof}

The purpose of the exponent $J$ is now explicit. Suppose the
incoming estimates require its two decreasing walls to be small
even after multiplication by $k^q$, where $q\in\N$. Choose
\begin{equation}
 J\geq q+2,\qquad 0<\varepsilon_{\rm in}\leq10^{-4},\qquad
 0<\eta\leq\min\left(\frac1{100},
                    \frac{\varepsilon_{\rm in}}{4(11/5)^q}\right).
 \label{eq:terminal-entrance-choices}
\end{equation}
The next result records both this smallness and the actual event
that it makes possible.

\subsubsection{Arrival at the next core}

\begin{proposition}[The actual terminal passage]
\label{prop:terminal-first-arrival}
For the choices in~\eqref{eq:terminal-entrance-choices}, there is
$\varepsilon>0$ such that every positive pair $u,w$ satisfying
\eqref{eq:terminal-cycle-domain} has the following properties.
The cyclic endpoint $z=(m_e,u_e,v_e,w_e)$ is an incoming point with
\begin{gather}
 m_e>2,\qquad k>\frac74,\qquad 0<v_e<\frac12,\notag\\
 0<u_e,w_e\leq\varepsilon_{\rm in},\qquad
 u_e k^q,\ w_e k^q\leq\frac{\varepsilon_{\rm in}}2.
 \label{eq:terminal-entrance-smallness}
\end{gather}
For the exact flow starting at the cyclic permutation of the
normalized state associated with~\eqref{eq:terminal-entry}, the time
and state
\begin{equation}
 T_h=S_h+T_{\rm in}(z),\qquad y_+=\mathcal P(z)
 \label{eq:terminal-composition}
\end{equation}
give its first positive arrival at the new $V=1$. The new chart
is positive up to that time, the new $V$ is less than one before
arrival, and the final crossing is upward with $M_+>1$.
For each input, the two expressions in
\eqref{eq:terminal-composition}, with $h$ held fixed, are locally
$C^2$ functions of $(R,u,w)$ at $(R_0,u,w)$.

If $\eta$ is replaced by another value satisfying
\eqref{eq:terminal-entrance-choices}, then on a common input domain
the resulting total time and final state are unchanged.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:terminal-cycle-entrance} and put
\[
 d=\frac{\varepsilon_{\rm in}}{4(11/5)^q}.
\]
Decrease the input threshold so that $C_*\varepsilon\leq d$.
The endpoint bounds give
\begin{align*}
 u_e k^q&\leq2\eta(11/5)^q\alpha^{J-q-2}
                                  \leq\frac{\varepsilon_{\rm in}}2,\\
 w_e k^q&\leq2d(11/5)^q\alpha^{2J-q-2}
                                  \leq\frac{\varepsilon_{\rm in}}2.
\end{align*}
Both exponents are nonnegative. Since $k>1$, these inequalities
also imply the unweighted wall bounds. The remaining entrance
conditions follow from
\eqref{eq:terminal-cycle-prefix} and
\eqref{eq:terminal-cycle-end-radius}.
Thus Proposition~\ref{prop:incoming-passage} applies to $z$.

The original-time flow commutes with $\mathsf C$.
Consequently its cyclic state at time $S_h$ is exactly $z$, and
flow uniqueness identifies the continuation from $z$ with the
same normalized orbit. It reaches $y_+$ at time $T_h$.
During $[0,S_h]$, the new chart is positive and the new active wall
is at most $1/5000$ by~\eqref{eq:terminal-cycle-prefix}.
During the incoming segment, that wall is strictly increasing
and stays below one until its first arrival. This proves that
$T_h$ is the first positive event for the whole orbit. Its
transversality and $M_+>1$ follow from the incoming passage.

For fixed $h$, Lemma~\ref{lem:terminal-outgoing} gives $C^2$
dependence of $S_h$ and $y_h$. The rational map $\mathsf C_p$ is
smooth wherever $\mathcal H\ne0$, and
$\mathcal H(y_h)>0$ here. The incoming arrival time and state
are $C^2$ on an ordinary neighborhood of $z$. Composition proves
the stated local regularity.

Finally, for two admissible values $\eta_1,\eta_2$, choose the
smaller of their input thresholds. Both constructions give the
first positive arrival of the same cyclic orbit at the same
section. Uniqueness of this first time gives equality of the
total times, and flow uniqueness gives equality of the final states.
\end{proof}

The terminal passage therefore admits a decomposition adapted to
any admissible auxiliary height. The radius bounds show how an
exit with $R_0-2=2\alpha$ feeds an incoming radius of order
$\alpha^{-1}$. To determine the era map quantitatively, we next
estimate the phase and derivatives accumulated in this passage,
retaining the wall factors through the cyclic denominator.

\subsection{Differentiation of the terminal passage}
\label{sec:terminal-variation}

The auxiliary height separates two parts of a single orbit. Its
choice can therefore be held fixed when differentiating the full
terminal return. We first establish this local independence,
including ordinary neighborhoods of the initial data. We then
estimate the outgoing derivatives. Although the outgoing clock
interval grows like $\log(1/\alpha)$, its integrated Jacobian is
bounded. First derivatives consequently remain bounded, while
second derivatives grow at most linearly in the clock length.

Write $Y=(R,u,w)$ for the downward-exit parameters. Make the height
dependence in Section~\ref{sec:terminal-passage} explicit by setting
$z(h,Y)=\mathsf C_p y_h(Y)$ and
\begin{equation}
 \begin{aligned}
  \mathcal T(h,Y)&=S_h(Y)+T_{\rm in}(z(h,Y)),\\
  \mathcal E(h,Y)&=\mathcal P(z(h,Y)).
 \end{aligned}
 \label{eq:terminal-height-maps}
\end{equation}
All the time variables in this definition are original normalized
times.

\subsubsection{Local independence of the section height}

\begin{lemma}[The height can be held fixed]
\label{lem:terminal-height-freezing}
At every positive-wall input in
Proposition~\ref{prop:terminal-first-arrival}, put
$Y_0=(2+2\alpha,u,w)$ and $h_0=\eta\alpha^J$.
The functions $\mathcal T$ and $\mathcal E$ are jointly $C^2$
near $(h_0,Y_0)$. On a neighborhood of that point,
\begin{equation}
 \mathcal T(h,Y)=\mathcal T(h_0,Y),\qquad
 \mathcal E(h,Y)=\mathcal E(h_0,Y).
 \label{eq:terminal-local-height-independence}
\end{equation}
In particular, their height derivatives vanish.
For any function $a$ continuous at $Y_0$ with $a(Y_0)=h_0$,
the maps $\mathcal T(a(Y),Y)$ and $\mathcal E(a(Y),Y)$ agree
near $Y_0$ with their fixed-height versions and are $C^2$ there.
\end{lemma}

\begin{proof}
Consider first the outgoing event equation
$V(\phi_t x(Y))-h=0$, where $x(Y)$ is the normalized state
corresponding to $y_-(Y)$. Its time derivative is strictly negative
at $t=S_{h_0}(Y_0)$. The implicit function theorem, with $(h,Y)$
as parameters, gives a jointly $C^2$ event time. The chart and
strict negativity of $dV/dt$ persist on the whole compact segment,
including a small extension beyond its endpoints. For nearby
$(h,Y)$, they therefore persist up to the moving event time.
The event is still the first arrival at $V=h$. Hence this local
implicit time equals $S_h(Y)$, and its state is jointly $C^2$.

The cyclic denominator is positive at the endpoint. Moreover, all
incoming conditions hold there with strict margins. In particular,
\eqref{eq:terminal-entrance-smallness} and $k^q\geq1$ give
\[
 0<u_e,w_e\leq\varepsilon_{\rm in}/2<10^{-4},
 \qquad 0<v_e<1,\qquad k>7/4,\qquad m_e>1.
\]
They persist near $(h_0,Y_0)$. The rational cyclic map and the
incoming arrival are thus $C^2$ throughout a smaller neighborhood,
which proves joint regularity in~\eqref{eq:terminal-height-maps}.

We also need to identify these nearby compositions as physical
first arrivals. Along the original outgoing segment, the cyclic
chart is positive and its active wall is less than one.
These are open conditions on a compact segment. By continuity of
the flow and of $S_h(Y)$, they continue to hold up to the nearby
moving endpoint. The incoming segment then stays below its own
arrival section until its first crossing. The proof of
Proposition~\ref{prop:terminal-first-arrival} applies to every
point of this neighborhood. Thus $\mathcal T(h,Y)$ and
$\mathcal T(h_0,Y)$ are both the first positive arrival time of
the same cyclic orbit at $V=1$. They are equal, and their states
are equal as well. This proves~\eqref{eq:terminal-local-height-independence}.

For fixed $Y_0$ the two functions are locally constant in $h$,
so their height derivatives vanish. Finally,
$Y\mapsto(a(Y),Y)$ is continuous at $Y_0$ and takes that point
to $(h_0,Y_0)$. Equation~\eqref{eq:terminal-local-height-independence}
therefore holds along this graph near $Y_0$. The fixed-height
functions are $C^2$, giving the last assertion without any
differentiability requirement on $a$.
\end{proof}

For the choice used in the terminal passage,
$a(R,u,w)=\eta((R-2)/2)^J$. The lemma identifies its derivatives
with those computed at fixed numerical height. The same local
identity also gives zero derivative with respect to the logarithmic
height $\ell$ when $h=e^{-\ell}$.

Uniform estimates over a range of heights follow by stopping one
longer outgoing segment earlier. This avoids choosing a different
initial neighborhood for each height.

\begin{lemma}[Uniformity above a lower height]
\label{lem:terminal-height-uniform}
Fix $0<\eta_0\leq1/100$ and $J\geq2$.
The constants $C_*$ and $\varepsilon$ in
Lemma~\ref{lem:terminal-cycle-entrance} can be chosen to work
simultaneously for every $\eta\in[\eta_0,1/100]$.
If $q+2\leq J$ and $0<\varepsilon_{\rm in}\leq10^{-4}$ are
also fixed, then one input threshold gives all the conclusions
of Proposition~\ref{prop:terminal-first-arrival} for every
\begin{equation}
 \eta_0\leq\eta\leq
 \min\left(\frac1{100},
              \frac{\varepsilon_{\rm in}}{4(11/5)^q}\right).
 \label{eq:terminal-height-interval}
\end{equation}
The local height independence of
Lemma~\ref{lem:terminal-height-freezing} holds at each such
input and height.
\end{lemma}

\begin{proof}
Construct the outgoing segment down to
$h_0=\eta_0\alpha^J$. Its strictly decreasing active wall crosses
each $h=\eta\alpha^J$ with $\eta\geq\eta_0$ and $\eta<1$
exactly once no later than that endpoint. The intermediate value theorem
gives the crossing, and strict decrease proves its first-arrival
property. Thus
\begin{equation*}
 S_{\eta\alpha^J}(Y)\leq S_{\eta_0\alpha^J}(Y).
\end{equation*}
All estimates along the longer segment apply up to the earlier
endpoint. Reduce $\varepsilon$ so that $C_*\varepsilon\leq1/10000$.
Then, with the fixed constant $C_*$ from that segment,
\[
 |\rho-R_0|\leq C_*b,\qquad |U|+|W|\leq C_*b,\qquad
 C_*b\leq\alpha^{2J}/10000.
\]
At the earlier endpoint, $V=\eta\alpha^J\leq\alpha/100$.
The algebra in Lemma~\ref{lem:terminal-cycle-entrance}
therefore gives exactly the same denominator and radius bounds,
and the same wall bounds with this value of $\eta$.

For the weighted incoming walls, reduce $\varepsilon$ so that
$C_*\varepsilon\leq\varepsilon_{\rm in}/[4(11/5)^q]$.
The proof of~\eqref{eq:terminal-entrance-smallness} is then uniform
over~\eqref{eq:terminal-height-interval}. The entire cyclic
outgoing segment still has active wall at most $1/5000$,
since it is a subsegment of the longer one. Composition with the
incoming passage gives the actual first arrival. The strict
margins used in Lemma~\ref{lem:terminal-height-freezing} hold
at each input, proving its local conclusion as well.
\end{proof}

\subsubsection{The Jacobian along the outgoing segment}

Let $Y=(\rho,U,W)$ and regard $V$ as a prescribed clock value.
Write the vector field in~\eqref{eq:terminal-outgoing-field} as
\[
 f_V(Y)=\bigl(f,a_U U,a_W W\bigr),\qquad
 f=\frac{-C\rho-g(U-W)^2/\rho}{q_-}.
\]
All derivatives in these estimates hold $V$ fixed. Norms on
$\R^3$ are maximum norms, with their induced operator norms.

\begin{lemma}[An integrable Jacobian]
\label{lem:terminal-jacobian}
On the signed region~\eqref{eq:terminal-clock-region},
with $\beta=|U|+|W|$,
\begin{equation}
 \|D_Y f_V\|\leq |a_U|+|a_W|+2048(V+\beta).
 \label{eq:terminal-jacobian-norm}
\end{equation}
The field and its first two state derivatives are uniformly
bounded on this region, including at $V=0$.
\end{lemma}

\begin{proof}
The small factors in the radial row and in the off-diagonal
wall entries are visible before taking norms. Put
$c_U=V+W-2U$. Quotient differentiation gives
\begin{align*}
 \partial_\rho f
   &=\frac{-C-(1/g-g/\rho^2)(U-W)^2-f\rho/g}{q_-},\\
 \partial_U f
   &=\frac{-c_U\rho-2g(U-W)/\rho-fc_U}{q_-},\\
 \partial_W f
   &=\frac{-U\rho+2g(U-W)/\rho-fU}{q_-}.
\end{align*}
The corresponding rate derivatives are
\begin{align*}
 \partial_\rho a_U&=\frac{\rho/g-\rho-a_U\rho/g}{q_-},&
 \partial_\rho a_W&=\frac{(1-a_W)\rho/g}{q_-},\\
 \partial_U a_U&=\frac{U-a_Uc_U}{q_-},&
 \partial_U a_W&=-\frac{(1+a_W)c_U}{q_-},\\
 \partial_W a_U&=\frac{V-W-a_UU}{q_-},&
 \partial_W a_W&=-\frac{(1+a_W)U}{q_-}.
\end{align*}
To bound them, use $q_-\geq1/2$, $g\geq1$,
$1\leq\rho\leq5$, $g/\rho\leq1$, $\rho/g\leq5$,
and
\[
 |c_U|\leq V+2\beta,\qquad
 |1/g-g/\rho^2|\leq2.
\]
Equation~\eqref{eq:terminal-perturbation-rates} and
$\beta\leq1/50$ give $|f|\leq1$ and $|a_U|,|a_W|\leq32$.
Keeping the sharper bound
$|f|\leq20(|U|V+\beta^2)$ in the radial derivative gives
\begin{align}
 |\partial_\rho f|&\leq256(|U|V+\beta^2),&
 |\partial_U f|&\leq32(V+\beta),&
 |\partial_W f|&\leq16\beta,\notag\\
 |\partial_\rho a_j|&\leq512,&
 |\partial_U a_j|,\ |\partial_W a_j|
       &\leq256(V+\beta),&& j=U,W.
 \label{eq:terminal-gradient-bounds}
\end{align}
For example, the three numerator terms in $\partial_\rho f$
are bounded by $H$, $2\beta^2$ and $100H$, respectively,
where $H=|U|V+\beta^2$. Division by $q_-\geq1/2$
gives the stated $256H$. The other bounds follow from the same
displayed formulas: the radial $U$ numerator is at most
$6V+14\beta$, and the radial $W$ numerator at most $8\beta$;
the rate numerators are bounded by $256$ in the radial direction
and $128(V+\beta)$ in either wall direction.

The Jacobian entries in a wall row retain the factor of that wall:
\[
 D(a_UU)[\xi]=U\,Da_U[\xi]+a_U\xi_U,\qquad
 D(a_WW)[\xi]=W\,Da_W[\xi]+a_W\xi_W.
\]
Since $H\leq V+\beta$ and $V+\beta\leq2$,
the sum of absolute values in the radial row is at most
$512(V+\beta)$, while each rate gradient has row sum at most
$1536$. Each wall row is consequently bounded by
$|a_j|+1536\beta$. Taking the maximum of the three row sums proves
\eqref{eq:terminal-jacobian-norm}.

For the second derivatives, consider the compact box
\[
 7/4\leq\rho\leq17/4,\qquad
 |U|,|W|\leq1/100,\qquad0\leq V\leq1.
\]
On it, $\rho^2-V^2$ is bounded away from zero, $\rho>0$,
and $q_-\geq1/2$. The formulas defining $f_V$ are therefore
smooth on a neighborhood of the box. Their derivatives through
order two are continuous there and have a finite common bound.
\end{proof}

Fix $\eta_0\in(0,1)$ and $J\geq1$, and set
$L_0=\log(1/\eta_0)+J\log(1/\alpha)$. For the outgoing orbit
constructed at this lowest height, denote its clock state by
$Y(\sigma)$ and its state Jacobian by
$L_Y(\sigma)=D_Y f_{e^{-\sigma}}(Y(\sigma))$.
The pointwise bounds~\eqref{eq:terminal-boundary-rate-bound}
and~\eqref{eq:terminal-perturbation-rates} give, for $T\leq L_0$,
\begin{align}
 \int_0^T |a_j|\dd\sigma
   &\leq\mathcal R(T),\notag\\
 \mathcal R(T)
   &=10\alpha T+800BbT+100(Bb)^2T+100Bb+5.
 \label{eq:terminal-absolute-rate-integral}
\end{align}
Here $B$ is chosen using $\eta_0$ as in
Lemma~\ref{lem:terminal-outgoing}. Integrating
\eqref{eq:terminal-jacobian-norm} now yields
\begin{equation}
 \int_0^T\|L_Y(\sigma)\|\dd\sigma
       \leq2\mathcal R(T)+2048(1+BbT).
 \label{eq:terminal-integrated-jacobian}
\end{equation}
With the same smallness bounds as before,
$\mathcal R(T)\leq10K+6$, where
$K=\log(1/\eta_0)+J/e$. Reducing the input threshold if necessary
also gives $bT\leq1$. Thus the right-hand side is at most
\begin{equation}
 B_*=2(10K+6)+2048(1+B),
 \label{eq:terminal-jacobian-budget}
\end{equation}
uniformly in $\alpha$, the signed wall inputs, and the duration
$T\leq L_0$.

For fixed $h$, express the outgoing state in its radius and two
small walls:
\begin{equation}
 E_h(Y)=\bigl(H(M_h-1,h),U_h,W_h\bigr).
 \label{eq:terminal-outgoing-radius-map}
\end{equation}
The active wall has the fixed value $h$ at this event.

\begin{proposition}[First and second outgoing derivatives]
\label{prop:terminal-outgoing-derivatives}
Fix $0<\eta_0<1$ and $J\geq1$. There are $C>0$ and
$\varepsilon>0$ such that, for
\begin{equation}
 0<\alpha\leq1,\qquad
 0<b\leq\varepsilon\alpha^J,\qquad |u|+|w|\leq b,
 \label{eq:terminal-variation-domain}
\end{equation}
and every $\eta\in[\eta_0,1)$, the map $E_h$, with
$h=\eta\alpha^J$ held fixed, is $C^2$ near $Y_0=(2+2\alpha,u,w)$.
At this input,
\begin{equation}
 \|DE_h(Y_0)\|\leq C,\qquad
 \|D^2E_h(Y_0)\|\leq C\log(1/h).
 \label{eq:terminal-outgoing-two-bounds}
\end{equation}
More generally, the outgoing state at any fixed clock value
$0\leq\sigma\leq L_0$ has these bounds with $\log(1/h)$ replaced
by $\sigma$.
\end{proposition}

\begin{proof}
We first construct the clock family from the actual flow.
Along the segment down to $\eta_0\alpha^J$, the functions
$A,V,q_-$ are positive and $M<1$. Extend the compact segment
slightly in original time. Smooth dependence gives a common open
interval and a neighborhood of $Y_0$ on which these strict
conditions persist. The map
\[
 (Y,t)\longmapsto (Y,-\log V(\phi_t x(Y)))
\]
has positive time derivative $Aq_-$. The inverse function theorem
gives a joint $C^2$ inverse time $t=t(Y,\sigma)$.
For each nearby $Y$, the clock is strictly increasing on the
common interval, so the local inverses agree wherever they overlap.
At $Y_0$, the extended interval has clock image containing
$[0,L_0]$ in its interior. This remains true after restricting
the initial neighborhood, so the inverses cover that entire
clock interval for every nearby input.

In radius and wall coordinates the resulting actual family,
denoted by $\Phi(Y,\sigma)$, satisfies
\begin{equation}
 \Phi(Y,0)=Y,\qquad
 \partial_\sigma\Phi(Y,\sigma)
       =f_{e^{-\sigma}}(\Phi(Y,\sigma)).
 \label{eq:terminal-actual-clock-family}
\end{equation}
For every fixed $h\in[\eta_0\alpha^J,1)$,
strict monotonicity and persistence of the first arrival identify
\begin{equation}
 E_h(Y)=\Phi(Y,\log(1/h))
 \label{eq:terminal-outgoing-clock-identification}
\end{equation}
on a neighborhood of $Y_0$. This is an equality of local
functions, so it identifies their first and second derivatives.

For an input direction $\xi$, put
$X(\sigma)=D_Y\Phi(Y_0,\sigma)[\xi]$. Differentiating
\eqref{eq:terminal-actual-clock-family} gives
\begin{equation*}
 X'=L_Y X,\qquad X(0)=\xi.
\end{equation*}
The estimate needed also applies to a forced equation
$X'=L_YX+P$. A signed row sum of a three-dimensional matrix
is bounded by $3\|L_Y\|$. As in
Lemma~\ref{lem:core-variation-growth}, the upper right derivative
of $\|X\|$ is therefore at most $3\|L_Y\|\|X\|+\|P\|$.
Multiply by the integrating factor
\[
 \exp\left(-3\int_a^t\|L_Y(s)\|\dd s\right).
\]
Integration, together with $\int_a^t\|L_Y\|\leq B_*$, gives
\begin{equation}
 \|X(t)\|\leq e^{3B_*}
       \left(\|X(a)\|+\int_a^t\|P(s)\|\dd s\right),
       \qquad 0\leq a\leq t\leq L_0.
 \label{eq:terminal-forced-variation}
\end{equation}
In particular,
\[
 \|D_Y\Phi(Y_0,\sigma)[\xi]\|
                    \leq e^{3B_*}\|\xi\|.
\]

For two input directions $\xi,\zeta$, let
$X=D_Y\Phi[\xi]$, $Z=D_Y\Phi[\zeta]$, and
$Q=D_Y^2\Phi[\xi,\zeta]$, all evaluated along the reference
clock orbit. The second variation satisfies
\begin{equation}
 Q'=L_YQ+D_Y^2 f_{e^{-\sigma}}(Y(\sigma))[X,Z],
 \qquad Q(0)=0.
 \label{eq:terminal-second-variation}
\end{equation}
This identity follows by differentiating the integral equation
for the first variation with respect to its input. On each
compact clock interval the first-variation integrand is $C^1$
in that input and has continuous derivatives. Differentiation
under the finite integral is therefore valid and gives
\eqref{eq:terminal-second-variation}.

Let $C_2$ bound the state Hessian in
Lemma~\ref{lem:terminal-jacobian}. The forcing in
\eqref{eq:terminal-second-variation} is bounded by
$C_2e^{6B_*}\|\xi\|\|\zeta\|$. Applying
\eqref{eq:terminal-forced-variation} once more gives
\[
 \|Q(\sigma)\|\leq
       C_2e^{9B_*}\sigma\|\xi\|\|\zeta\|.
\]
Taking operator norms and using
\eqref{eq:terminal-outgoing-clock-identification} proves the
result, with $C\geq\max(e^{3B_*},C_2e^{9B_*})$.
The argument takes place in ordinary initial coordinates and
allows signed or zero walls.
\end{proof}

\subsubsection{The incoming phase at terminal scales}

The incoming portion of a terminal connection has a large radius
$k\gtrsim\alpha^{-1}$. Its weak wall is smaller than its strong
wall once the old input is sufficiently small. These two facts
simplify the estimates of
Proposition~\ref{prop:entrance-physical-bounds}.

\begin{lemma}[Terminal incoming phase]
\label{lem:terminal-incoming-phase}
There are constants $A_1\geq1$ and $0<\delta\leq10^{-4}$ with
the following property. For an incoming point $y=(m,u,v,w)$
satisfying
\[
 \begin{gathered}
  0<\alpha\leq1,\qquad k=H(m-1,v)\geq\max(7/4,1/\alpha),\\
  m\geq1,\qquad 0<w\leq u\leq\delta,\qquad0<v<1,
 \end{gathered}
\]
write its stable radial coordinates as $z=(r,u,v,w)$ and use the
physical arrival function $F$ of~\eqref{eq:entrance-physical-return}.
At $z$,
\begin{align}
 |F-r|&\leq A_1\alpha uv,&
 |\partial_rF-1|&\leq A_1uv,\notag\\
 |\partial_uF|&\leq A_1\alpha v,&
 |\partial_vF|&\leq A_1u,\notag\\
 |\partial_wF|&\leq A_1\alpha uv.
 \label{eq:terminal-incoming-phase-bounds}
\end{align}
The function $F$ is locally $C^2$.
\end{lemma}

\begin{proof}
Let $s=u+w$. By
\eqref{eq:entrance-terminal-clock}, both $\omega$ and
$(1+L/k)\omega$ are at most one. Enlarging the constant in
Proposition~\ref{prop:entrance-physical-bounds} gives its
following common bounds:
\begin{align*}
 |F-r|&\leq C(uv+v^2s^2)/k,&
 |\partial_rF-1|&\leq C(uv+v^2s^2)/k^2,\\
 |\partial_uF|&\leq C(v+v^2s)/k,&
 |\partial_vF|&\leq C(u+vs^2),\\
 |\partial_wF|&\leq C(uv+v^2s)/k.
\end{align*}
Here $w\leq u\leq1$ implies $s\leq2u$ and $s^2\leq4u$,
while $v^2\leq v$. Consequently the four numerators in these
bounds are at most $5uv$, $3v$, $5u$ and $3uv$, respectively.
Use $1/k\leq\alpha$ in the value and two decreasing-wall
columns, and $1/k^2\leq1$ in the radial column. Taking
$A_1=5C+1$ proves~\eqref{eq:terminal-incoming-phase-bounds}.
The $C^2$ conclusion is the one for the same physical arrival
function in Proposition~\ref{prop:entrance-physical-bounds}.
\end{proof}

The ordering $w_e\leq u_e$ required by this lemma holds uniformly
on a terminal height interval. Indeed, fix
$0<\eta_0\leq\delta_1:=\min(\delta/4,1/1000)$ and $J\geq2$.
Lemma~\ref{lem:terminal-height-uniform}, with
$q=0$ and $\varepsilon_{\rm in}=\delta$, puts every cyclic
endpoint with $\eta\in[\eta_0,\delta_1]$ in the same incoming
domain. Decrease the old input threshold further so that
$C_*\varepsilon\leq\eta_0/4$. Then
\begin{equation}
 w_e\leq\frac{\eta_0}{2}\alpha^{2J-2}
      \leq\frac{\eta}{2}\alpha^{J-2}\leq u_e.
 \label{eq:terminal-incoming-wall-order}
\end{equation}
Also~\eqref{eq:terminal-cycle-end-radius} gives $k>1/\alpha$.
Thus every one of these actual cyclic endpoints satisfies
\eqref{eq:terminal-incoming-phase-bounds}, with one constant
$A_1$. These estimates retain the growing-wall factor $v_e$.
To obtain derivatives in the original exit parameters, the
remaining step is to control the cyclic entrance coordinates
and their stable radial phase.

\subsection{Phase after the terminal connection}
\label{sec:terminal-phase-value}

A terminal exit of radius $R_0=2+2\alpha$ leads to a new core
whose radius is close to $2/\alpha$. The cyclic entrance already
has this scale, but its ordinary radius still depends on the
auxiliary height. The stable phase removes that dependence
exactly on the reference orbit. Comparing at the same height
then gives the phase error for a perturbed orbit.

We first record the resulting value and wall estimates. Retain
the actual terminal arrival $\mathcal E(h,Y)$ from
\eqref{eq:terminal-height-maps}, and write
\[
 Y=(2+2\alpha,u,w),\qquad h=\eta\alpha^J,\qquad
 y_+=\mathcal E(h,Y),\qquad \kappa=H(M_+-1,1).
\]

\begin{proposition}[The next core and its phase]
\label{prop:terminal-phase-value}
Fix $0<\varepsilon_{\rm in}\leq10^{-4}$ and integers
$q\geq16$, $J\geq q+2$. Choose
\begin{equation}
 0<\eta\leq
 \min\left(\frac1{100},
        \frac{\varepsilon_{\rm in}}{4(11/5)^q}\right).
 \label{eq:terminal-value-height}
\end{equation}
There are $C\geq1$ and $\varepsilon>0$ such that, whenever
\begin{equation}
 0<\alpha\leq1,\qquad
 0<u,w,\qquad u+w\leq b\leq\varepsilon\alpha^{2J},
 \label{eq:terminal-value-domain}
\end{equation}
the actual first arrival of
Proposition~\ref{prop:terminal-first-arrival} satisfies
\begin{align}
 \kappa&\geq\frac1\alpha,&
 \left|\kappa-\frac2\alpha\right|
     &\leq\frac{Cb}{\alpha^2},&
 \left|\frac2\kappa-\alpha\right|&\leq Cb,
 \label{eq:terminal-value-bounds}\\
 0<U_+&\leq\frac{\varepsilon_{\rm in}}{\kappa^{16}},&
 0<W_+&\leq\frac{\varepsilon_{\rm in}}{\kappa^{16}}.
 \label{eq:terminal-core-wall-budget}
\end{align}
If $Cb<1-\alpha$, then $2/\kappa<1$ and $\kappa>2$.
\end{proposition}

The last condition ensures that the arrival lies in the core
domain for the next era. The wall estimates will carry a
radius-dependent smallness condition through successive eras.

\subsubsection{The reference phase}

On the boundary with only the strong wall present, the stable
system~\eqref{eq:stable-boundary-field} reduces to
\[
 \dot m=mu^2,\qquad
 \dot u=\frac{1-m^2+u^2}{2}u,\qquad w=0.
\]
Its conserved quantity is
\begin{equation}
 I(m,u)=\frac{1+m^2+u^2}{m},\qquad
 \lambda_+(I)=\frac{I+\sqrt{I^2-4}}2.
 \label{eq:terminal-strong-invariant}
\end{equation}

\begin{lemma}[The strong-wall boundary limit]
\label{lem:terminal-strong-limit}
For $m\geq2$ and $|u|\leq1/200$,
\begin{equation}
 P(m,u,0)=\lambda_+(I(m,u)).
 \label{eq:terminal-strong-projection}
\end{equation}
For $0<\alpha\leq1$ and $0\leq v\leq\alpha^2/400$, set
\[
 R_0=2+2\alpha,\qquad
 y_0=\bigl(1-\sqrt{R_0^2-v^2},0,v,0\bigr),\qquad
 z_0=\mathsf C_p y_0.
\]
Then
\begin{equation}
 P((z_0)_M,(z_0)_U,0)=1+\frac2\alpha,\qquad
 \widehat\rho(z_0)=\frac2\alpha.
 \label{eq:terminal-reference-radius}
\end{equation}
\end{lemma}

\begin{proof}
The derivative of $I$ along the displayed two-dimensional
system vanishes:
\[
 \left(1-\frac{1+u^2}{m^2}\right)mu^2
 +\frac{2u}{m}\frac{1-m^2+u^2}{2}u=0.
\]
The same identity holds in original time, since the time change
multiplies both components by the same positive factor.
Proposition~\ref{prop:stable-phase-limit} keeps $m(t)>1$
and gives $(m(t),u(t))\to(P,0)$ with $P>1$. Passing to the
limit in $I$ yields
\[
 P^2-I(m,u)P+1=0.
\]
Moreover,
$I(m,u)-2=((m-1)^2+u^2)/m>0$. The two roots are positive,
their product is one, and exactly one exceeds one. This proves
\eqref{eq:terminal-strong-projection}.

For the cyclic reference point, put
$g_0=\sqrt{R_0^2-v^2}$ and
\[
 \mathcal H_0=(2-g_0)^2+v^2=R_0^2+4-4g_0.
\]
The cyclic formula gives
\begin{equation*}
 m_0=\frac{R_0^2-4}{\mathcal H_0},\qquad
 u_0=\frac{4v}{\mathcal H_0},\qquad v_0=w_0=0.
\end{equation*}
Since $v\leq\alpha/100$, the endpoint algebra in the proof of
Lemma~\ref{lem:terminal-cycle-entrance} gives
\[
 1.99\alpha<g_0-2<2.01\alpha,\qquad
 3.99\alpha^2<\mathcal H_0<4.01\alpha^2.
\]
It follows that $m_0-1>1.9/\alpha$ and
$0\leq u_0\leq2v/\alpha^2\leq1/200$.
Thus~\eqref{eq:terminal-strong-projection} applies.

The identity $g_0^2+v^2=R_0^2$ gives
\[
 \mathcal H_0^2+(R_0^2-4)^2+16v^2
     =\bigl(2(R_0^2-4)+16\bigr)\mathcal H_0.
\]
Substitution into~\eqref{eq:terminal-strong-invariant} therefore
gives
\begin{equation}
 I(m_0,u_0)=2+\frac{16}{R_0^2-4},\qquad
 \lambda_+(I(m_0,u_0))=\frac{R_0+2}{R_0-2}
                     =1+\frac2\alpha.
 \label{eq:terminal-reference-invariant}
\end{equation}
For the second equality, the displayed fraction exceeds one and
satisfies the defining quadratic, so it is the upper root.
Since $v_0=0$, the stable radial phase is $P(m_0,u_0,0)-1$,
which proves~\eqref{eq:terminal-reference-radius}.
\end{proof}

On the actual outgoing orbit with $u=w=0$, the radius is constant:
the radial equation in~\eqref{eq:terminal-outgoing-field} has
zero right-hand side. Thus its state at $V=h$ is exactly the
point $y_0$ above with $v=h$. For $J\geq2$ and
$\eta\leq1/400$, the reference stable radius is consequently
$2/\alpha$ at every chosen height $h=\eta\alpha^J$.

We shall use the stable phase on the signed strip
\begin{equation}
 \mathcal S=\{(m,u,w):m\geq2,\ |u|,|w|\leq1/400\}.
 \label{eq:terminal-stable-strip}
\end{equation}
There is a constant $L\geq1$ such that
\begin{equation}
 \|DP\|\leq L,\qquad
 |P(X)-P(X_0)|\leq L\|X-X_0\|,\qquad X,X_0\in\mathcal S.
 \label{eq:terminal-stable-lipschitz}
\end{equation}
Here and below the finite-dimensional norms are maximum norms.
Indeed, \eqref{eq:stable-phase-differential} bounds $DP$
independently of $m$ whenever $|u|+|w|<1/100$. Integrate this
bound along the line segment joining $X_0$ to $X$, which stays
in $\mathcal S$. This argument also includes its zero-wall faces.

\begin{lemma}[Stable radius at the cyclic entrance]
\label{lem:terminal-stable-comparison}
Suppose
\begin{equation}
 \begin{gathered}
  0<\alpha\leq1,\qquad 0\leq E\leq\alpha^2/10000,\qquad
  |\rho-(2+2\alpha)|\leq E,\\
  |U|+|W|\leq E,\qquad 0\leq v\leq\alpha^2/1000.
 \end{gathered}
 \label{eq:terminal-comparison-domain}
\end{equation}
For $y=(1-\sqrt{\rho^2-v^2},U,v,W)$,
\begin{equation}
 \left|\widehat\rho(\mathsf C_p y)-\frac2\alpha\right|
       \leq\frac{42LE}{\alpha^2}.
 \label{eq:terminal-stable-comparison}
\end{equation}
In particular, for fixed $0<\eta\leq1/1000$ and $J\geq2$,
there are $C\geq1$ and $\varepsilon>0$ such that
\begin{equation}
 \left|\widehat\rho(\mathsf C_p y_h(Y))-\frac2\alpha\right|
       \leq\frac{Cb}{\alpha^2}
 \label{eq:terminal-actual-stable-comparison}
\end{equation}
whenever $0<\alpha\leq1$, $0<b\leq\varepsilon\alpha^{2J}$,
$|u|+|w|\leq b$, $Y=(2+2\alpha,u,w)$ and $h=\eta\alpha^J$.
\end{lemma}

\begin{proof}
Set $R_0=2+2\alpha$, $g=\sqrt{\rho^2-v^2}$ and
$g_0=\sqrt{R_0^2-v^2}$. Denote the two cyclic denominators
by $\mathcal H$ and $\mathcal H_0$, comparing $y$ with the
zero-wall point $y_0$ at this same $v$. The elementary endpoint
bounds from the proof of
Lemma~\ref{lem:terminal-cycle-entrance} give
\[
 \mathcal H,\mathcal H_0\geq3.9\alpha^2,\qquad
 0<g-2<3\alpha,\qquad 0<g_0-2<3\alpha.
\]
Rationalizing the square roots gives
\[
 (g-g_0)(g+g_0)=(\rho-R_0)(\rho+R_0).
\]
Here $g+g_0\geq3$ and $\rho+R_0\leq9$, so
$|g-g_0|\leq3E$. Also,
\[
 \mathcal H-\mathcal H_0
  =(g-g_0)(g+g_0-4)+(U-W)^2-2v(U+W).
\]
The first term is at most $18\alpha E$ in absolute value.
The remaining terms are at most $E^2+2vE\leq\alpha E$.
Consequently
\begin{equation*}
 |g-g_0|\leq3E,\qquad
 |\mathcal H-\mathcal H_0|\leq20\alpha E.
\end{equation*}

To compare a cyclic quotient, use
\begin{equation*}
 \frac n{\mathcal H}-\frac{n_0}{\mathcal H_0}
 =\frac{n-n_0}{\mathcal H}
  +\frac{n_0(\mathcal H_0-\mathcal H)}
          {\mathcal H\mathcal H_0}.
\end{equation*}
If $|n-n_0|\leq12E$ and $|n_0|\leq12\alpha$, the two terms
are at most $4E/\alpha^2$ and $30E/\alpha^2$, respectively.
Thus their sum is at most $40E/\alpha^2$.
This applies to $n=4(g-2)$, $n_0=4(g_0-2)$ and to
$n=n_0=4v$. Writing $z=\mathsf C_p y=(m_e,u_e,v_e,w_e)$,
we obtain
\begin{equation*}
 |m_e-m_0|,\ |u_e-u_0|\leq40E/\alpha^2,\qquad
 |v_e|,\ |w_e|\leq2E/\alpha^2.
\end{equation*}

Both $(m_e,u_e,w_e)$ and $(m_0,u_0,0)$ lie in
$\mathcal S$: the shear coordinates exceed two, while
\[
 |u_e|,\ |u_0|\leq2v/\alpha^2\leq1/400,\qquad
 |w_e|\leq2E/\alpha^2\leq1/400.
\]
Equations~\eqref{eq:terminal-stable-lipschitz} and
\eqref{eq:terminal-reference-radius} therefore give
\[
 |P(m_e,u_e,w_e)-(1+2/\alpha)|
       \leq40LE/\alpha^2.
\]
The norm inequality
$|H(a,c)-d|\leq|a-d|+|c|$ for $d\geq0$, applied with
$a=P(m_e,u_e,w_e)-1$ and $d=2/\alpha$, proves
\eqref{eq:terminal-stable-comparison}, since $L\geq1$.

For the actual endpoint, the outgoing estimates give
$|\rho-R_0|\leq C_*b$ and $|U|+|W|\leq C_*b$.
Choose $\varepsilon$ so that
$C_*\varepsilon\leq1/10000$. Then
$E=C_*b\leq\alpha^2/10000$, while
$v=h=\eta\alpha^J\leq\alpha^2/1000$.
Equation~\eqref{eq:terminal-stable-comparison} applies, proving
the last assertion with $C=42LC_*$.
\end{proof}

\subsubsection{The actual next core}

\begin{proof}[Proof of Proposition~\ref{prop:terminal-phase-value}]
Proposition~\ref{prop:terminal-first-arrival} supplies an
admissible incoming endpoint
\[
 z=\mathsf C_p y_h(Y)=(m_e,u_e,v_e,w_e).
\]
Since $\eta\leq\varepsilon_{\rm in}/4\leq1/40000$,
Lemma~\ref{lem:terminal-stable-comparison} applies there.
Put $k=H(m_e-1,v_e)$ and $r=\widehat\rho(z)$.

The incoming phase bound~\eqref{eq:incoming-physical-phase-value}
implies
\begin{equation}
 |\kappa-r|\leq Dv_e
 \label{eq:terminal-active-value-bound}
\end{equation}
with a universal $D>0$. Indeed, $u_e+w_e\leq1$,
$u_e\leq1$, $0<v_e<1$, and $k\geq1$, so
\[
 u_ev_e+v_e^2(u_e+w_e)^2\leq2v_e.
\]
Since $v_e\leq2C_*b/\alpha^2$, adding
\eqref{eq:terminal-active-value-bound} to
\eqref{eq:terminal-actual-stable-comparison} gives
$|\kappa-2/\alpha|\leq Cb/\alpha^2$ after increasing $C$.

Reduce $\varepsilon$ so that $C\varepsilon\leq1$.
Then $Cb\leq\alpha$, and the lower bound in the last estimate
gives $\kappa\geq1/\alpha>0$. The identity
\begin{equation*}
 \frac2\kappa-\alpha
   =-\frac{\alpha}{\kappa}\left(\kappa-\frac2\alpha\right)
\end{equation*}
and $\alpha/\kappa\leq\alpha^2$ prove the bounded phase
estimate in~\eqref{eq:terminal-value-bounds}.
If $Cb<1-\alpha$, its upper bound gives $2/\kappa<1$,
hence $\kappa>2$.

For the walls, the incoming radius control and decay give
\begin{equation}
 \frac{99}{100}k\leq\kappa\leq\frac{101}{100}k,\qquad
 0<U_+\leq u_e,\qquad0<W_+\leq w_e.
 \label{eq:terminal-incoming-power-transfer}
\end{equation}
The weighted entrance estimates
\eqref{eq:terminal-entrance-smallness} state
$u_e k^q,w_e k^q\leq\varepsilon_{\rm in}/2$.
As $k\geq1$ and $q\geq16$,
\[
 \kappa^{16}
 \leq(101/100)^{16}k^{16}
 \leq2k^{16}\leq2k^q.
\]
Multiplying the two wall bounds in
\eqref{eq:terminal-incoming-power-transfer} by this inequality
proves~\eqref{eq:terminal-core-wall-budget}.
Positivity follows from the positive wall multipliers along
the same finite orbit.
\end{proof}

The phase comparison above uses finite differences at a common
height. For the differential analysis we also need the ordinary
cyclic coordinates and their stable radial correction. Define
\begin{equation}
 \begin{aligned}
  Z_h(Y)&=\mathsf C_p y_h(Y)=(m_e,u_e,v_e,w_e),\\
  \widehat Z_h(Y)&=
       \bigl(\widehat\rho(Z_h(Y)),u_e,v_e,w_e\bigr).
 \end{aligned}
 \label{eq:terminal-cyclic-entrance-maps}
\end{equation}
In all derivatives of these maps, $h$ is held fixed.

\begin{proposition}[Cyclic entrance derivatives]
\label{prop:terminal-entrance-derivatives}
Fix $0<\eta_0\leq1/1000$ and $J\geq2$.
There are $C\geq1$ and $\varepsilon>0$ such that, for
\begin{equation}
 \begin{gathered}
  \eta_0\leq\eta\leq1/1000,\qquad0<\alpha\leq1,\\
  0<b\leq\varepsilon\alpha^{2J},\qquad |u|+|w|\leq b,
 \end{gathered}
 \label{eq:terminal-cyclic-derivative-domain}
\end{equation}
the maps $Z_h$ and $\widehat Z_h$ are $C^2$ near
$Y=(2+2\alpha,u,w)$, where $h=\eta\alpha^J$. At this point,
\begin{align}
 \|DZ_h\|,\ \|D\widehat Z_h\|&\leq C/\alpha^2,
 \label{eq:terminal-cyclic-derivative-bounds}\\
 \|D\log(\mathcal H\circ y_h)\|&\leq C/\alpha.
 \label{eq:terminal-cyclic-log-denominator}
\end{align}
The estimates include signed and zero old walls.
\end{proposition}

\begin{proof}
At fixed height, reconstruct the full outgoing state from
the radius map $E_h$ of~\eqref{eq:terminal-outgoing-radius-map}:
\[
 (\rho,U,W)\longmapsto
       (1-\sqrt{\rho^2-h^2},U,h,W).
\]
For $\rho\geq7/4$ and $|h|\leq1$, the norm of this derivative
is at most two, since $\rho/\sqrt{\rho^2-h^2}\leq2$.
The reconstruction agrees with $y_h$ on an initial
neighborhood: $M_h<1$ and the first-arrival identity persist
there. Proposition~\ref{prop:terminal-outgoing-derivatives}
therefore gives
\begin{equation}
 \|Dy_h(Y)\|\leq2C_0
 \label{eq:terminal-full-tail-derivative}
\end{equation}
with one $C_0$ for the whole height interval.

At the endpoint, the uniform geometry gives
\begin{equation*}
 \mathcal H\geq3.9\alpha^2,\qquad
 |M+1|\leq3\alpha,\qquad |U|+|V|+|W|\leq3\alpha.
\end{equation*}
Write the four cyclic components as $c_i+N_i/\mathcal H$,
where $c=(1,0,0,0)$ and
\[
 N=\bigl(-4(M+1),4V,4W,4U\bigr).
\]
For each ordinary coordinate $j$,
\[
 |N_i|\leq12\alpha,\qquad
 |\partial_jN_i|\leq4,\qquad
 |\partial_j\mathcal H|\leq6\alpha.
\]
The last bound follows directly from
\[
 d\mathcal H
  =2(M+1)dM+2(U-V-W)dU
      +2(V-U-W)dV+2(W-U-V)dW.
\]
Quotient differentiation yields
\[
 |\partial_j(\mathsf C_p)_i|
 \leq\frac4{3.9\alpha^2}
       +\frac{72}{3.9^2\alpha^2}
 \leq\frac6{\alpha^2}.
\]
Summing the four entries in each row, and differentiating the
logarithm of the positive denominator, gives
\begin{equation*}
 \|D\mathsf C_p\|\leq24/\alpha^2,\qquad
 \|D\log\mathcal H\|\leq24\alpha/\mathcal H\leq7/\alpha.
\end{equation*}
Together with~\eqref{eq:terminal-full-tail-derivative}, these
prove the bound for $Z_h$ and
\eqref{eq:terminal-cyclic-log-denominator}.

It remains to apply the stable radial coordinate change.
On $\mathcal S$, \eqref{eq:stable-phase-tail} gives
$|P-m|\leq1/100$, hence $\chi=P-1>0$. For arbitrary signed $v$,
put $r=H(\chi,v)$. Then
\begin{equation*}
 dr=\frac{\chi\,dP+v\,dv}{r},\qquad
 \chi/r\leq1,\qquad |v|/r\leq1.
\end{equation*}
Equation~\eqref{eq:terminal-stable-lipschitz} bounds the
derivative of $(m,u,v,w)\mapsto(r,u,v,w)$ by $L+1$.
This map is locally $C^2$ because $P$ is $C^2$ and $r>0$.

At the actual cyclic endpoint, the estimates of
Lemma~\ref{lem:terminal-height-uniform} give
$m_e>2$, $|u_e|\leq2\eta\leq1/400$ and
$|w_e|\leq2C_*b/\alpha^2\leq1/400$, after decreasing
$\varepsilon$. Thus the signed radial bound applies.
Composition proves~\eqref{eq:terminal-cyclic-derivative-bounds}
for $\widehat Z_h$ and its $C^2$ regularity.
\end{proof}

One consequence is useful when varying the phase while keeping
a numerical height fixed. For $J\geq2$, choose $\eta>0$ with
$2\eta\leq1/1000$ and set $h=\eta\alpha_0^J$, where
$\alpha_0>0$. If
\begin{equation}
 0<\alpha\leq1,\qquad
 \left|\log\frac{\alpha}{\alpha_0}\right|<\frac{\log2}{J},
 \qquad
 0<b\leq\varepsilon\alpha_0^{2J+1},\qquad |u|+|w|\leq b,
 \label{eq:terminal-fixed-height-phase-interval}
\end{equation}
then the conclusions of
Proposition~\ref{prop:terminal-entrance-derivatives} hold at
$Y=(2+2\alpha,u,w)$ with the same fixed $h$, after choosing
$C,\varepsilon$ depending only on $\eta,J$.
Indeed, exponentiating the logarithmic inequality gives
\[
 \frac{\alpha_0^J}{2}<\alpha^J<2\alpha_0^J,\qquad
 \frac\eta2<\eta_{\rm eff}:=\frac{\eta\alpha_0^J}{\alpha^J}
                 <2\eta.
\]
Also $\alpha_0\leq2\alpha$, so
$\alpha_0^{2J+1}\leq8\alpha^{2J+1}\leq8\alpha^{2J}$.
Apply the proposition with lower coefficient $\eta/2$ and
effective coefficient $\eta_{\rm eff}$, reducing its input
threshold by a factor of eight. The identity
$h=\eta_{\rm eff}\alpha^J$ leaves the numerical height unchanged.

These coordinate estimates account for the singular change of
scale at the terminal cycle. To estimate the bounded phase
derivative close to its reference value $1/2$, we next retain
the cancellation in~\eqref{eq:terminal-reference-invariant}
before taking norms.

\subsection{Radial variation of the terminal boundary phase}
\label{sec:terminal-single-phase}

The cyclic coordinates have derivatives of order $\alpha^{-2}$,
but their contribution to the bounded phase is much smaller.
The single-wall invariant makes this cancellation explicit.
To preserve it along the outgoing passage, we first refine the
radial derivative of that passage: its radius changes almost by
translation, while each wall response retains its own amplitude.

Using $I$ and $\lambda_+$ from~\eqref{eq:terminal-strong-invariant},
define
\begin{equation}
 \vartheta(m,u)=\frac{2}{\lambda_+(I(m,u))-1},\qquad m>1.
 \label{eq:terminal-single-bounded-phase}
\end{equation}
In the domain of Lemma~\ref{lem:terminal-strong-limit}, this is
$2/(P(m,u,0)-1)$. At the actual cyclic entrance
$Z_h(Y)=(m_e,u_e,v_e,w_e)$, put
\begin{equation}
 \psi_h(Y)=\vartheta(m_e,u_e),\qquad Y=(R,u,w).
 \label{eq:terminal-single-composed-phase}
\end{equation}
Thus $\psi_h$ retains the actual entrance shear and strong wall,
and evaluates their single-wall phase. The weak wall and the
subsequent incoming passage will be included in the phase
correction below.

\begin{proposition}
\label{prop:terminal-single-composition}
Fix $0<\eta_0\leq1/100$ and an integer $J\geq2$.
There are $C\geq1$ and $\varepsilon>0$, depending only on
$\eta_0,J$, with the following property. If
\begin{equation}
 \eta_0\leq\eta\leq1/100,\quad 0<\alpha\leq1,\quad
 0<b\leq\varepsilon\alpha^{2J},\quad |u|+|w|\leq b,
 \label{eq:terminal-single-composition-domain}
\end{equation}
then, at $Y_0=(2+2\alpha,u,w)$ and the fixed numerical height
$h=\eta\alpha^J$, the function $\psi_h$ is $C^2$ near $Y_0$ and
\begin{equation}
 |\psi_h(Y_0)-\alpha|
   +|\partial_R\psi_h(Y_0)-1/2|\leq Cb,
 \qquad \|D\psi_h(Y_0)\|\leq C.
 \label{eq:terminal-single-composition-bounds}
\end{equation}
The estimates allow signed and zero old walls.
\end{proposition}

\subsubsection{The outgoing radial response}

Recall the radius map
$E_h(Y)=(\rho_h,U_h,W_h)$ from
\eqref{eq:terminal-outgoing-radius-map} and set $L=\log(1/h)$.
All norms below are maximum norms and their induced operator
norms.

\begin{lemma}
\label{lem:terminal-fine-outgoing}
Fix $0<\eta_0<1$ and an integer $J\geq1$. There are
$C\geq1$ and $\varepsilon>0$ such that, whenever
\[
 \eta_0\leq\eta<1,\quad 0<\alpha\leq1,\quad
 0<b\leq\varepsilon\alpha^J,\quad |u|+|w|\leq b,
\]
the fixed-height map $E_h$ at $Y_0=(2+2\alpha,u,w)$ is $C^2$,
and
\begin{align}
 \|DE_h\|&\leq C,&
 |\partial_R\rho_h-1|
     &\leq C\bigl(|u|+b^2(1+L)^2\bigr),
       \label{eq:terminal-fine-radial}\\
 |U_h|&\leq C|u|,& |W_h|&\leq C|w|,
       \label{eq:terminal-fine-wall-values}\\
 |\partial_R U_h|&\leq C|u|/\alpha,&
 |\partial_R W_h|&\leq C|w|/\alpha.
       \label{eq:terminal-fine-wall-columns}
\end{align}
All derivatives are evaluated at $Y_0$, with $h=\eta\alpha^J$
held fixed.
\end{lemma}

\begin{proof}
Use the actual clock family $\Phi(Y,s)$ of
\eqref{eq:terminal-actual-clock-family}, constructed first up
to the lowest height $\eta_0\alpha^J$. Every height in the
statement corresponds to a shorter interval $0\leq s\leq L$.
For the two wall rates in~\eqref{eq:terminal-outgoing-field},
define
\begin{equation}
 \ell_j(Y,s)=\int_0^s
       a_j(e^{-r},\Phi(Y,r))\dd r,
       \qquad j\in\{U,W\}.
 \label{eq:terminal-wall-rate-integrals}
\end{equation}
On a common initial neighborhood, the scalar wall equations
give
\begin{equation*}
 \Phi_j(Y,s)=Y_j e^{\ell_j(Y,s)},\qquad
 D_Y\Phi_j[d]=e^{\ell_j}d_j+\Phi_j D_Y\ell_j[d].
\end{equation*}
Here $Y_U=u$ and $Y_W=w$. The integral defining $\ell_j$ is
$C^1$ in $Y$: the joint clock family is $C^2$, and
differentiation is under a finite integral with continuous
integrand and derivative. Consequently these identities also
hold at zero walls.

The absolute rate integrals
\eqref{eq:terminal-absolute-rate-integral}, the first-variation
bound in Proposition~\ref{prop:terminal-outgoing-derivatives},
and the rate gradients~\eqref{eq:terminal-gradient-bounds}
give one $K\geq1$ such that, along the whole reference segment,
\begin{equation}
 \|D_Y\Phi\|\leq K,\qquad
 K^{-1}\leq e^{\ell_j}\leq K,\qquad
 \|D_Y\ell_U\|+\|D_Y\ell_W\|\leq Ks.
 \label{eq:terminal-fine-multiplier-bounds}
\end{equation}
For the last inequality, each differentiated integrand has
norm at most $1536\|D_Y\Phi\|$; enlarge $K$ to absorb the
two resulting constants.

Let $\xi(s)=D_Y\Phi(Y_0,s)[e_R]$, where $e_R=(1,0,0)$.
The factor identities and~\eqref{eq:terminal-fine-multiplier-bounds}
imply
\begin{equation}
 \begin{gathered}
 |U(s)|\leq K|u|,\qquad |U(s)|+|W(s)|\leq Kb,
 \qquad |\xi_\rho(s)|\leq K,\\
 |\xi_U(s)|\leq K^2|u|s,\qquad
 |\xi_W(s)|\leq K^2|w|s.
 \end{gathered}
 \label{eq:terminal-radial-wall-response}
\end{equation}
The radial row of the variational equation has no constant
term in the old walls. In fact,
\eqref{eq:terminal-gradient-bounds}, with $v=e^{-s}$ and
$\beta=|U|+|W|$, yields
\[
 |\xi_\rho'|
 \leq256(|U|v+\beta^2)|\xi_\rho|
       +32(v+\beta)|\xi_U|+16\beta|\xi_W|.
\]
Substitution of~\eqref{eq:terminal-radial-wall-response} gives
\begin{equation*}
 |\xi_\rho'(s)|\leq512K^3
       \bigl(|u|(1+s)e^{-s}+b^2(1+s)\bigr).
\end{equation*}
Since $\xi_\rho(0)=1$,
\[
 |\xi_\rho(s)-1|
   \leq512K^3\bigl(2|u|+b^2s(1+s)\bigr).
\]
We used $\int_0^s(1+r)e^{-r}\dd r\leq2$ and
$\int_0^s(1+r)\dd r\leq s(1+s)$.

At the endpoint, $E_h(Y)=\Phi(Y,L)$ on an ordinary
neighborhood of $Y_0$, by
\eqref{eq:terminal-outgoing-clock-identification}. Thus the
last bound proves~\eqref{eq:terminal-fine-radial}; the factor
identity proves~\eqref{eq:terminal-fine-wall-values}.
Finally,
\[
 \alpha L\leq \log(1/\eta_0)+J/e
\]
turns the last two bounds in
\eqref{eq:terminal-radial-wall-response} into
\eqref{eq:terminal-fine-wall-columns}. Increasing $C$ gives
all conclusions with the same constants.
\end{proof}

\subsubsection{The invariant in outgoing coordinates}

Consider an outgoing point
$(1-g,U,v,W)$, where $g=\sqrt{\rho^2-v^2}$. Introduce
\begin{equation}
 \begin{aligned}
 H_0&=(2-g)^2+v^2,&
 \Delta&=(U-W)^2-2v(U+W),\\
 \mathcal H&=H_0+\Delta,&
 N&=\rho^2-4+\Delta,\\
 e&=\Delta\left(1+\frac{N}{H_0}\right),&
 X&=\sqrt{\rho^2+e}.
 \end{aligned}
 \label{eq:terminal-single-radical-data}
\end{equation}
The cyclic denominator is $\mathcal H$, and its shear and
strong-wall coordinates are
\begin{equation}
 m_e=N/\mathcal H,\qquad u_e=4v/\mathcal H.
 \label{eq:terminal-single-cyclic-pair}
\end{equation}
The following identities express their invariant without
separately differentiating these two singular quotients:
\begin{align}
 \mathcal H^2+N^2+16v^2
     &=2\mathcal H N+16H_0,
       \label{eq:terminal-single-polynomial}\\
 \rho^2+e&=4+\frac{\mathcal H N}{H_0}.
       \label{eq:terminal-single-radical-identity}
\end{align}
To check the first, use $N=\mathcal H-4(2-g)$; the second
follows by expanding $(H_0+\Delta)(\rho^2-4+\Delta)$.
If $g>2$ and $H_0,\mathcal H$ are positive, then
$N=\mathcal H+4(g-2)>0$, $m_e>1$, and $X>2$. Moreover,
\[
 I(m_e,u_e)=2+\frac{16H_0}{\mathcal H N}
          =2+\frac{16}{X^2-4}.
\]
The upper root is $(X+2)/(X-2)$. Therefore
\begin{equation}
 \vartheta(m_e,u_e)=s_v(\rho,U,W),\qquad
 s_v(\rho,U,W):=\frac{\sqrt{\rho^2+e}-2}{2}.
 \label{eq:terminal-single-radical-phase}
\end{equation}
At $U=W=0$ the defect $\Delta$ vanishes and
$s_v=(\rho-2)/2$, independently of $v$.

\begin{lemma}
\label{lem:terminal-single-radical-bounds}
Suppose
\begin{equation}
 \begin{gathered}
 0<\alpha\leq1,\qquad
 |\rho-(2+2\alpha)|\leq\alpha/10000,\\
 |U|+|W|\leq\beta\leq\alpha/10000,
 \qquad 0\leq v\leq\alpha/100.
 \end{gathered}
 \label{eq:terminal-single-radical-region}
\end{equation}
Then $s_v$ is $C^2$ near $(\rho,U,W)$, with $v$ held fixed,
and
\begin{align}
 |s_v-(\rho-2)/2|&\leq23\beta(v+\beta)/\alpha,
       \label{eq:terminal-single-radical-value}\\
 |\partial_\rho s_v-1/2|
     &\leq1024\beta(v+\beta)/\alpha^2,
       \label{eq:terminal-single-radical-radial}\\
 |\partial_U s_v|+|\partial_W s_v|
     &\leq1024(v+\beta)/\alpha.
       \label{eq:terminal-single-radical-walls}
\end{align}
\end{lemma}

\begin{proof}
The algebraic gap and denominator estimates used in the proof
of Lemma~\ref{lem:terminal-cycle-entrance}, with the bounds in
\eqref{eq:terminal-single-radical-region}, give
\begin{equation}
 \begin{gathered}
 2<\rho\leq5,\qquad 2<g\leq5,\qquad H_0\geq\alpha^2,\\
 |\Delta|\leq2\beta(v+\beta)\leq\alpha^2/1000,
 \qquad |N|\leq22\alpha,\qquad \mathcal H>0.
 \end{gathered}
 \label{eq:terminal-single-scalar-geometry}
\end{equation}
In particular, $1.99\alpha<g-2<2.01\alpha$ and
$H_0=(g-2)^2+v^2\geq\alpha^2$.
The estimate for $\Delta$ follows from
$|U-W|,|U+W|\leq\beta$, and
$\rho^2-4\leq(3\alpha)7$ gives the bound on $N$.
Also $N=\mathcal H+4(g-2)>0$, so
\eqref{eq:terminal-single-radical-identity} gives $X>2$.
All square roots and denominators are consequently smooth
on a neighborhood.

For the derivative in $\rho$, let
\[
 H_{0,\rho}=2(g-2)\rho/g,\qquad |H_{0,\rho}|\leq20\alpha.
\]
Differentiating~\eqref{eq:terminal-single-radical-data}, while
keeping $v$ fixed, gives
\begin{equation}
 \begin{aligned}
 e_\rho&=\Delta\left(\frac{2\rho}{H_0}
                     -\frac{NH_{0,\rho}}{H_0^2}\right),\\
 e_\Delta&=1+\frac{\rho^2-4+2\Delta}{H_0},\\
 d\Delta&=(2(U-W)-2v)dU+(-2(U-W)-2v)dW,\\
 ds_v&=\frac{(2\rho+e_\rho)d\rho+e_\Delta d\Delta}{4X}.
 \end{aligned}
 \label{eq:terminal-single-radical-differential}
\end{equation}
The scalar estimates in
\eqref{eq:terminal-single-scalar-geometry} imply
\begin{equation}
 |e|\leq\frac{46\beta(v+\beta)}\alpha,\qquad
 |e_\rho|\leq\frac{900\beta(v+\beta)}{\alpha^2},\qquad
 |e_\Delta|\leq\frac{24}\alpha.
 \label{eq:terminal-single-error-coefficients}
\end{equation}
Indeed, the factors multiplying $\Delta$ in $e$ and
$e_\rho$ are at most $23/\alpha$ and $450/\alpha^2$:
\[
 1+\frac{22\alpha}{\alpha^2}\leq\frac{23}\alpha,
 \qquad
 \frac{10}{\alpha^2}
       +\frac{22\alpha\,20\alpha}{\alpha^4}
          =\frac{450}{\alpha^2}.
\]
Adding one more $\Delta$ gives
$|\rho^2-4+2\Delta|\leq23\alpha$, which proves the
last bound in~\eqref{eq:terminal-single-error-coefficients}.

Since $(X-\rho)(X+\rho)=e$ and $X,\rho>2$, we have
$|X-\rho|\leq|e|$. This proves
\eqref{eq:terminal-single-radical-value}. For the radial
derivative, retain the subtraction before estimating:
\[
 \partial_\rho s_v-\frac12
       =\frac{\rho-X}{2X}+\frac{e_\rho}{4X}.
\]
Equation~\eqref{eq:terminal-single-error-coefficients} and
$\alpha\leq1$ bound this by
$1024\beta(v+\beta)/\alpha^2$.
Finally $|\Delta_U|+|\Delta_W|\leq4(v+\beta)$.
The last line of~\eqref{eq:terminal-single-radical-differential}
then proves~\eqref{eq:terminal-single-radical-walls}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:terminal-single-composition}]
Choose the constants in Lemma~\ref{lem:terminal-fine-outgoing}
and in the uniform terminal geometry. Reduce $\varepsilon$
so that both apply and $\varepsilon\leq1$.
Write
\[
 z=E_h(Y_0)=(\rho,U,W),\qquad \beta=|U|+|W|.
\]
For a constant $B\geq1$ depending only on $\eta_0,J$,
\begin{equation*}
 |\rho-(2+2\alpha)|\leq Bb,\qquad
 \beta\leq Bb,\qquad Bb\leq\alpha/10000.
\end{equation*}
Also $h\leq\alpha/100$, so
Lemma~\ref{lem:terminal-single-radical-bounds} applies at $z$.
The strict inequalities used in
\eqref{eq:terminal-single-radical-phase} persist on an initial
neighborhood. There the actual outgoing state satisfies
$M_h<1$ and is reconstructed from $E_h$ with $V=h$.
Hence
\begin{equation}
 \psi_h=s_h\circ E_h
 \quad\hbox{on a neighborhood of }Y_0.
 \label{eq:terminal-single-local-composition}
\end{equation}
This identity proves $C^2$ regularity and identifies the
ordinary derivatives of the two sides.

Because $J\geq2$, we have $b\leq\alpha^2$ and
$h\leq\alpha^2$. Thus
$h+\beta\leq(1+B)\alpha^2$. The radical estimates give
constants $C_1,C_2$ with
\begin{equation}
 |s_{h,\rho}(z)-1/2|\leq C_1b,\qquad
 |s_{h,U}(z)|+|s_{h,W}(z)|\leq C_2\alpha.
 \label{eq:terminal-single-composition-coefficients}
\end{equation}
They also give
\[
 |\psi_h(Y_0)-\alpha|
 \leq\frac{23\beta(h+\beta)}\alpha
           +\frac12|\rho-(2+2\alpha)|\leq C_3b.
\]

For the radial derivative put $d=DE_h(Y_0)[e_R]$ and
$\overline L=1+\log(1/\eta_0)+J/e$. The fine outgoing bounds
give
\[
 |d_\rho|\leq A,\qquad
 |d_U|+|d_W|\leq Ab/\alpha,
\]
with a uniform $A\geq1$. Moreover,
$\alpha(1+L)\leq\overline L$, and therefore
\[
 b^2(1+L)^2\leq\overline L^{\,2}b,\qquad
 |d_\rho-1|\leq A(1+\overline L^{\,2})b.
\]
The first inequality uses $b\leq\alpha^2$.
Apply the chain rule in~\eqref{eq:terminal-single-local-composition}
and subtract the reference derivative:
\begin{align*}
 |\partial_R\psi_h-1/2|
 &\leq |s_{h,\rho}-1/2|\,|d_\rho|
       +\tfrac12|d_\rho-1|\\
 &\quad+(|s_{h,U}|+|s_{h,W}|)(|d_U|+|d_W|)
 \leq C_4b.
\end{align*}
In particular, the factor $\alpha$ in the wall derivative
of the radical compensates for the factor $1/\alpha$ in
the outgoing wall response.

Finally~\eqref{eq:terminal-single-composition-coefficients}
bounds $\|Ds_h(z)\|$ by a uniform constant, since
$b,\alpha\leq1$. Combining this with $\|DE_h\|\leq A$
proves the operator bound in
\eqref{eq:terminal-single-composition-bounds}. Increase $C$
to cover the sum of the value and radial errors.
\end{proof}

The cancellation has now been retained through the actual
outgoing segment. To obtain the bounded phase of the next
core, the remaining comparison is between this single-wall
phase, the full stable projection at $Z_h$, and the subsequent
incoming arrival.

\subsection{The physical phase at the terminal return}
\label{sec:terminal-physical-phase}

We now compare the single-wall phase with the phase of the
actual next core. There are two corrections. The first restores
the weak stable wall and the active wall at the cyclic entrance.
The second follows that entrance through its incoming passage.
Both retain wall factors that compensate for the singular
derivatives of the cyclic coordinates.

Write the ordinary and stable radial entrance coordinates as
\[
 Z_h=(m_e,u_e,v_e,w_e),\qquad
 \widehat Z_h=(r_h,u_e,v_e,w_e),
\]
and let $\kappa_h$ be the radius at the actual first arrival of
Proposition~\ref{prop:terminal-first-arrival}. Define
\begin{equation}
 Q_h=\frac2{\kappa_h},\qquad
 \Xi_h=\frac2{r_h}-\psi_h,\qquad
 \Psi_h=\frac2{\kappa_h}-\frac2{r_h}.
 \label{eq:terminal-two-phase-corrections}
\end{equation}
Thus
\begin{equation}
 Q_h=\psi_h+\Xi_h+\Psi_h
     =\frac2{r_h}+\Psi_h.
 \label{eq:terminal-physical-phase-decompositions}
\end{equation}
The first decomposition preserves the reference radial
derivative $1/2$. The second will give a uniform bound on the
two wall derivatives.

\begin{proposition}[The terminal phase]
\label{prop:terminal-physical-phase}
There is $0<\delta\leq1/40000$ such that, for each
$0<\eta_0\leq\delta$ and integer $J\geq4$, there are
$C\geq1$ and $\varepsilon>0$ with the following property.
Suppose
\begin{equation}
 \eta_0\leq\eta\leq\delta,\quad 0<\alpha\leq1,\quad
 0<b\leq\varepsilon\alpha^{2J},\quad
 u,w>0,\quad u+w\leq b.
 \label{eq:terminal-physical-phase-domain}
\end{equation}
At $Y_0=(2+2\alpha,u,w)$ and fixed $h=\eta\alpha^J$, the
physical phase $Q_h$ is locally $C^2$ and satisfies
\begin{align}
 |Q_h(Y_0)-\alpha|+|\partial_RQ_h(Y_0)-1/2|&\leq Cb,
       \label{eq:terminal-physical-phase-radial}\\
 |\partial_uQ_h(Y_0)|+|\partial_wQ_h(Y_0)|&\leq C.
       \label{eq:terminal-physical-phase-walls}
\end{align}
The constants are uniform over the indicated height interval.
\end{proposition}

\subsubsection{Wall factors at the cyclic entrance}

The ordinary derivative bound for $Z_h$ loses the amplitude
of an individual wall. To keep that amplitude, use the
outgoing multipliers before applying the cyclic map.

\begin{lemma}
\label{lem:terminal-cyclic-wall-factors}
Fix $0<\eta_0\leq1/1000$ and $J\geq2$. There are
$C\geq1$ and $\varepsilon>0$ such that, for
$\eta_0\leq\eta\leq1/1000$, $0<\alpha\leq1$ and
$|u|+|w|\leq b\leq\varepsilon\alpha^{2J}$ with $b>0$,
the entrance at fixed $h=\eta\alpha^J$ has the form
\begin{equation}
 u_e=\frac{4h}{\mathcal H(y_h)},\qquad
 v_e=w\mathcal B_W,\qquad w_e=u\mathcal B_U.
 \label{eq:terminal-cyclic-wall-factors}
\end{equation}
The factors $\mathcal B_U,\mathcal B_W$ are positive and
locally $C^2$, including at signed or zero old walls, and
\begin{align}
 \mathcal B_j&\leq C/\alpha^2,&
 \mathcal B_j^{-1}&\leq C\alpha^2,
       \label{eq:terminal-cyclic-factor-size}\\
 \|D\log\mathcal B_j\|&\leq C/\alpha,&
 \|D\log u_e\|&\leq C/\alpha.
       \label{eq:terminal-cyclic-factor-derivative}
\end{align}
In particular,
\begin{equation}
 |\partial_R z_i|\leq C|z_i|/\alpha,
 \qquad z=Z_h(Y_0),\quad i\in\{u,v,w\}.
 \label{eq:terminal-cyclic-radial-walls}
\end{equation}
\end{lemma}

\begin{proof}
Let $B_j$ denote the outgoing wall multiplier evaluated at
the arrival at $V=h$. The exact cyclic formulas give
$\mathcal B_j=4B_j/\mathcal H(y_h)$ and
\eqref{eq:terminal-cyclic-wall-factors}.
These factors are $C^2$ in the initial data. Indeed, if
$N_j'=\gamma_jN_j$ in original normalized time, the
projective multiplier has the expression
\[
 B_j=\exp\left(\log A(0)-\log A(S_h)
                    +\int_0^{S_h}\gamma_j(\phi_t x(Y))\dd t\right).
\]
The event time and flow are $C^2$ on a neighborhood of this
finite segment, the endpoint values of $A$ are positive, and
the moving integral is $C^2$. One may see the last assertion
by writing it as $S_h\int_0^1\gamma_j(\phi_{sS_h}x(Y))\dd s$.

On the same neighborhood,
$B_j=\exp\ell_j(Y,\log(1/h))$, where $\ell_j$ is
defined in~\eqref{eq:terminal-wall-rate-integrals}.
Equation~\eqref{eq:terminal-fine-multiplier-bounds} and
$\alpha\log(1/h)\leq\log(1/\eta_0)+J/e$ imply
\[
 C_0^{-1}\leq B_j\leq C_0,\qquad
 \|D\log B_j\|\leq C_0/\alpha.
\]
Combine these with
$3.99\alpha^2<\mathcal H<4.01\alpha^2$ and
\eqref{eq:terminal-cyclic-log-denominator}. The identities
\[
 D\log\mathcal B_j=D\log B_j-D\log\mathcal H,
 \qquad D\log u_e=-D\log\mathcal H
\]
prove~\eqref{eq:terminal-cyclic-factor-size}--\eqref{eq:terminal-cyclic-factor-derivative}.
In the second identity $h$ is fixed.
Finally, differentiating~\eqref{eq:terminal-cyclic-wall-factors}
in $R$ gives~\eqref{eq:terminal-cyclic-radial-walls}; the
old wall coordinates are constant in this direction.
\end{proof}

\subsubsection{Restoring the weak wall and the active wall}

First consider an arbitrary entrance $y=(m,a,v,c)$ with
$m\geq2$ and $|a|,|c|\leq10^{-4}$. Put
\begin{equation}
 \begin{aligned}
 \chi&=P(m,a,c)-1,& q&=P(m,a,0)-1,& r&=H(\chi,v),\\
 E_0&=P(m,a,c)-P(m,a,0),&
 E&=|c|(|a|+|c|)+v^2.
 \end{aligned}
 \label{eq:terminal-stable-correction-data}
\end{equation}
Here $q$ is the single-wall radius. The decomposition
\begin{equation}
 r-q=E_0+\frac{v^2}{r+\chi}
 \label{eq:terminal-stable-correction-split}
\end{equation}
separates the removed weak wall from the active-wall square.

\begin{lemma}
\label{lem:terminal-stable-correction-direction}
Suppose $\alpha>0$, $m+1\geq1/\alpha$, and a direction
$d=(d_m,d_a,d_v,d_c)$ satisfies, for some $D\geq0$,
\begin{equation}
 \|d\|\leq D/\alpha^2,\qquad
 |d_a|\leq D|a|/\alpha,\quad
 |d_v|\leq D|v|/\alpha,\quad
 |d_c|\leq D|c|/\alpha.
 \label{eq:terminal-stable-correction-direction}
\end{equation}
There is a universal constant $C$ such that
\begin{align}
 |r-q|&\leq C\alpha E,& |D(r-q)[d]|&\leq CDE,
       \label{eq:terminal-stable-radius-correction}\\
 \left|\frac2r-\frac2q\right|&\leq C\alpha^3E,&
 \left|D\left(\frac2r-\frac2q\right)[d]\right|
       &\leq CD\alpha^2E.
       \label{eq:terminal-stable-reciprocal-correction}
\end{align}
These are ordinary derivatives of locally $C^2$ functions.
\end{lemma}

\begin{proof}
Write $\ell=m+1$ and $s=|a|+|c|$.
Integrate the derivatives of $P$ along $(m,a,tc)$,
$0\leq t\leq1$. Proposition~\ref{prop:stable-refined-derivatives}
gives
\begin{align}
 |E_0|&\leq C|c|s/\ell,&
 |(E_0)_m|&\leq C|c|s/\ell^2,\notag\\
 |(E_0)_a|&\leq C|c|/\ell,&
 |(E_0)_c|&\leq Cs/\ell.
 \label{eq:terminal-removed-wall-derivatives}
\end{align}
For the middle two bounds, apply the fundamental theorem of
calculus to $P_m$ and $P_a$ along this segment, using the
mixed and stable Hessian estimates. The last bound is the
first derivative of $P$ itself. All points of the segment
have total wall amplitude at most $s$.

The bound~\eqref{eq:stable-phase-tail} gives
$|P-m|\leq1/100$ at these inputs, and hence
\begin{equation}
 \chi,q\geq\ell/4\geq1/(4\alpha),\qquad
 r\geq\chi>0,
 \label{eq:terminal-stable-correction-lower}
\end{equation}
since $m\geq2$. Equation~\eqref{eq:terminal-stable-correction-split}
now proves the first value estimate. To differentiate it,
use $r^2=\chi^2+v^2$. After subtracting $D\chi[d]$ from
$Dr[d]$, the exact formula is
\begin{equation}
 D(r-q)[d]=DE_0[d]+\frac{v d_v}{r}
          -\frac{v^2DP[d]}{r(r+\chi)}.
 \label{eq:terminal-stable-correction-differential}
\end{equation}
The four bounds in~\eqref{eq:terminal-removed-wall-derivatives},
together with~\eqref{eq:terminal-stable-correction-direction}
and $\ell^{-1}\leq\alpha$, give
$|DE_0[d]|\leq3CD|c|s$.
The uniform first derivative of $P$ gives
$|DP[d]|\leq C D/\alpha^2$. Since
$r^{-1},(r+\chi)^{-1}\leq4\alpha$, the last two terms in
\eqref{eq:terminal-stable-correction-differential} are bounded
by $4Dv^2$ and $16CDv^2$. This proves the derivative
estimate in~\eqref{eq:terminal-stable-radius-correction}.

For completeness, the reciprocal difference of two positive
functions $f,g$ satisfies, with $e=f-g$,
\begin{equation*}
 \frac2f-\frac2g=-\frac{2e}{gf},\qquad
 D\left(\frac2f-\frac2g\right)[d]
   =-\frac{2De[d]}{f^2}
     +\frac{2e(f+g)Dg[d]}{g^2f^2}.
\end{equation*}
If $\lambda>0$, $f,g\geq1/\lambda$ and
$|Dg[d]|\leq D_0/\lambda^2$, then
\begin{equation}
 \left|\frac2f-\frac2g\right|\leq2\lambda^2|e|,
 \qquad
 \left|D\left(\frac2f-\frac2g\right)[d]\right|
       \leq2\lambda^2|De[d]|+4D_0\lambda|e|.
 \label{eq:terminal-reciprocal-difference-bounds}
\end{equation}
Indeed, $(f+g)/(g^2f^2)=1/(g^2f)+1/(gf^2)\leq2\lambda^3$.
Apply this with $f=r$, $g=q$, $\lambda=4\alpha$ and a constant
$D_0$ bounded by a universal multiple of $D$.
The latter bound follows from the uniform derivative of
$P(m,a,0)$ and $\|d\|\leq D/\alpha^2$.
Equation~\eqref{eq:terminal-stable-radius-correction} gives
\eqref{eq:terminal-stable-reciprocal-correction}.
Positivity in~\eqref{eq:terminal-stable-correction-lower}
and the regularity of $P$ also prove the stated $C^2$ property.
\end{proof}

Apply the lemma to the cyclic entrance. Fix
$0<\eta_0\leq1/40000$, $J\geq2$, and
$\eta\in[\eta_0,1/40000]$. For sufficiently small
$b\leq\varepsilon\alpha^{2J}$, including signed old walls,
the geometry gives
\[
 m_e>2,\qquad m_e+1\geq1/\alpha,\qquad
 |u_e|,|w_e|\leq10^{-4}.
\]
Proposition~\ref{prop:terminal-entrance-derivatives} and
Lemma~\ref{lem:terminal-cyclic-wall-factors} show that
$d=\partial_RZ_h$ satisfies
\eqref{eq:terminal-stable-correction-direction} with a
constant $D$ depending only on $\eta_0,J$.
The identity $2/q=\vartheta(m_e,u_e)$ holds on an ordinary
neighborhood by Lemma~\ref{lem:terminal-strong-limit}.
The chain rule therefore identifies the composed reciprocal
correction with $\Xi_h$, including its derivative.

Put $N_0=|u|(h+b)+w^2$. The wall factors give
\[
 |u_e|\leq2h/\alpha^2,\qquad
 |v_e|\leq C|w|/\alpha^2,\qquad
 |w_e|\leq C|u|/\alpha^2.
\]
Consequently
\[
 |w_e|(|u_e|+|w_e|)+v_e^2\leq C N_0/\alpha^4.
\]
Equation~\eqref{eq:terminal-stable-reciprocal-correction}
now gives the useful amplitude estimates
\begin{equation}
 |\Xi_h|\leq C N_0/\alpha,\qquad
 |\partial_R\Xi_h|\leq C N_0/\alpha^2.
 \label{eq:terminal-stable-correction-old-walls}
\end{equation}
After reducing $\varepsilon$ to at most one, $b,h\leq\alpha^2$.
Thus $N_0\leq3b\alpha^2$, and
\begin{equation}
 |\Xi_h|+|\partial_R\Xi_h|\leq Cb.
 \label{eq:terminal-stable-correction-linear}
\end{equation}

\subsubsection{The actual incoming correction}

Return now to positive old walls. Let $\delta_{\rm in}$ be
the entrance threshold in Lemma~\ref{lem:terminal-incoming-phase}
and choose $\delta=\min(\delta_{\rm in}/4,1/40000)$.
By~\eqref{eq:terminal-incoming-wall-order}, that lemma applies
uniformly to all cyclic entrances with $\eta\leq\delta$,
after reducing the old input threshold.
In particular, $0<w_e\leq u_e\leq1$ and $0<v_e<1$.
At fixed height write
\begin{equation}
 \Theta_h=\kappa_h-r_h=F(\widehat Z_h)-r_h.
 \label{eq:terminal-incoming-radius-error}
\end{equation}
The equality holds on an initial neighborhood: the local
inverse of the stable radial coordinate takes
$\widehat Z_h$ back to the actual cyclic entrance, and
$F$ is its physical incoming arrival radius.

\begin{lemma}
\label{lem:terminal-incoming-reciprocal-error}
Fix $0<\eta_0\leq\delta$ and $J\geq2$.
For the positive inputs above, after choosing a sufficiently
small uniform $\varepsilon$, the functions $\Theta_h$ and
$\Psi_h$ are locally $C^2$ and
\begin{align}
 |\Theta_h|&\leq C\alpha u_ev_e,&
 |\partial_R\Theta_h|+|\partial_u\Theta_h|
      &\leq C u_ev_e/\alpha^2,\notag\\
 |\partial_w\Theta_h|&\leq C u_e/\alpha^2,
       \label{eq:terminal-incoming-radius-error-bounds}\\
 r_h,\kappa_h&\geq1/\alpha,&
 |\Psi_h|&\leq C\alpha^3u_ev_e,\notag\\
 |\partial_R\Psi_h|+|\partial_u\Psi_h|&\leq C u_ev_e,&
 |\partial_w\Psi_h|&\leq C u_e.
       \label{eq:terminal-incoming-reciprocal-bounds}
\end{align}
If $J\geq4$, these imply
\begin{align}
 |\Psi_h|&\leq Cw\alpha^{J-1},\notag\\
 |\partial_R\Psi_h|+|\partial_u\Psi_h|
     &\leq Cw\alpha^{J-4},&
 |\partial_w\Psi_h|&\leq C\alpha^{J-2}.
 \label{eq:terminal-incoming-reciprocal-powers}
\end{align}
\end{lemma}

\begin{proof}
For an input direction $d=(d_R,d_u,d_w)$,
differentiate the three wall factors:
\begin{equation*}
 \begin{aligned}
 Du_e[d]&=u_eD\log u_e[d],\\
 Dv_e[d]&=\mathcal B_Wd_w+v_eD\log\mathcal B_W[d],\\
 Dw_e[d]&=\mathcal B_Ud_u+w_eD\log\mathcal B_U[d].
 \end{aligned}
\end{equation*}
The chain rule in~\eqref{eq:terminal-incoming-radius-error}
therefore gives
\begin{equation*}
 \begin{aligned}
 D\Theta_h[d]={}&(F_r-1)Dr_h[d]+F_u u_eD\log u_e[d]\\
   &+F_v v_eD\log\mathcal B_W[d]
      +F_w w_eD\log\mathcal B_U[d]\\
   &+F_v\mathcal B_Wd_w+F_w\mathcal B_Ud_u.
 \end{aligned}
\end{equation*}
All derivatives of $F$ are evaluated at $\widehat Z_h$.
For a coordinate unit vector $d$, the first four terms
are bounded in absolute value by
\[
 C u_ev_e(\alpha^{-2}+1+\alpha^{-1}+w_e)
      \leq4C u_ev_e/\alpha^2.
\]
Here we used~\eqref{eq:terminal-incoming-phase-bounds},
$\|D\widehat Z_h\|\leq C/\alpha^2$, and
\eqref{eq:terminal-cyclic-factor-derivative}.
The last two terms retain different amplitudes:
\begin{equation*}
 |F_v\mathcal B_W|\leq C u_e/\alpha^2,
 \qquad |F_w\mathcal B_U|\leq C u_ev_e/\alpha.
\end{equation*}
For $d=e_R$ neither occurs; for $e_u$ only the second
occurs; for $e_w$ only the first occurs. This proves the
derivative bounds for $\Theta_h$. Its value bound is the
first estimate of Lemma~\ref{lem:terminal-incoming-phase}.
Local $C^2$ regularity follows from the same composition.

The lower bound for $r_h$ follows from
\eqref{eq:terminal-cycle-end-radius} and
$|P(m_e,u_e,w_e)-m_e|\leq1/100$:
\[
 r_h\geq P(m_e,u_e,w_e)-1
       >\frac{1.9}{\alpha}-\frac1{100}
       \geq\frac3{2\alpha}.
\]
Since $u_e\leq1$ and $v_e\leq Cb/\alpha^2$, the value
bound for $\Theta_h$ is at most $C'b/\alpha$.
Decreasing $\varepsilon$ so that $C'b\leq1/2$ gives
$\kappa_h=r_h+\Theta_h\geq1/\alpha$.
In particular, all reciprocal functions are locally $C^2$.

For each input coordinate $j$, the derivative of $r_h$
is at most $D_0/\alpha^2$. Apply
\eqref{eq:terminal-reciprocal-difference-bounds} with
$f=\kappa_h$, $g=r_h$ and $\lambda=\alpha$:
\[
 |\Psi_h|\leq2\alpha^2|\Theta_h|,\qquad
 |\partial_j\Psi_h|
      \leq2\alpha^2|\partial_j\Theta_h|
                      +4D_0\alpha|\Theta_h|.
\]
Equation~\eqref{eq:terminal-incoming-radius-error-bounds},
$\alpha\leq1$ and $v_e\leq1$ prove
\eqref{eq:terminal-incoming-reciprocal-bounds}.
Finally
\[
 u_e\leq2\eta\alpha^{J-2}\leq\alpha^{J-2},\qquad
 v_e\leq Cw/\alpha^2
\]
give $u_ev_e\leq Cw\alpha^{J-4}$. Substitution yields
\eqref{eq:terminal-incoming-reciprocal-powers}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:terminal-physical-phase}]
Choose a common input threshold for
Proposition~\ref{prop:terminal-single-composition},
\eqref{eq:terminal-stable-correction-linear}, and
Lemma~\ref{lem:terminal-incoming-reciprocal-error}.
The choice of $\delta$ also places every endpoint in the
incoming domain of Proposition~\ref{prop:terminal-first-arrival}
with $q=0$, so all three terms in
\eqref{eq:terminal-physical-phase-decompositions} refer to the
same physical first arrival.
Since $J\geq4$, $w\leq b$ and $0<\alpha\leq1$,
\eqref{eq:terminal-incoming-reciprocal-powers} gives
\[
 |\Psi_h|+|\partial_R\Psi_h|\leq Cb.
\]
Adding this to~\eqref{eq:terminal-stable-correction-linear}
and~\eqref{eq:terminal-single-composition-bounds} proves
\eqref{eq:terminal-physical-phase-radial}.

For the wall derivatives, use the second decomposition in
\eqref{eq:terminal-physical-phase-decompositions}.
As $r_h\geq1/\alpha$ and $\|Dr_h\|\leq C_0/\alpha^2$,
\[
 \left\|D\left(\frac2{r_h}\right)\right\|
       \leq2C_0.
\]
The two wall columns of $\Psi_h$ are bounded by
\eqref{eq:terminal-incoming-reciprocal-powers}, reducing
$\varepsilon$ to at most one if necessary. Their sum proves
\eqref{eq:terminal-physical-phase-walls}.
The local $C^2$ assertions proved above give the regularity
of $Q_h$.
\end{proof}

The auxiliary height may now follow the phase parameter.
For fixed $\eta,J$, set
\begin{equation}
 a(Y)=\eta\left(\frac{R-2}{2}\right)^J,\qquad
 Q(Y)=Q_{a(Y)}(Y).
 \label{eq:terminal-natural-bounded-phase}
\end{equation}
Define the corresponding time and state by
$T(Y)=\mathcal T(a(Y),Y)$ and
$\mathcal Y(Y)=\mathcal E(a(Y),Y)$, using
\eqref{eq:terminal-height-maps}.

\begin{corollary}
\label{cor:terminal-bounded-phase-direction}
For $0<\eta\leq\delta$ and $J\geq4$, there are
$C\geq1$ and $\varepsilon>0$ such that all positive inputs
with $0<\alpha\leq1$ and
$u+w\leq b\leq\varepsilon\alpha^{2J}$, $b>0$, have the
following properties at $Y_0=(2+2\alpha,u,w)$.
The functions $T,\mathcal Y,Q$ are locally $C^2$;
$T$ is the actual first positive arrival at the new $V=1$,
its crossing is upward, and $\mathcal Y$ is the state there.
Moreover,
\begin{equation}
 |Q(Y_0)-\alpha|\leq Cb.
 \label{eq:terminal-natural-phase-value}
\end{equation}
For every direction $d=(1,d_u,d_w)$ with
$|d_u|\leq\sqrt u$, $|d_w|\leq\sqrt w$,
\begin{equation}
 DQ(Y_0)[d]\geq\frac14,\qquad
 |2DQ(Y_0)[d]-1|\leq C\sqrt b,\qquad
 |\log(2DQ(Y_0)[d])|\leq C\sqrt b.
 \label{eq:terminal-natural-phase-direction}
\end{equation}
\end{corollary}

\begin{proof}
The height function $a$ is continuous and $a(Y_0)=\eta\alpha^J$.
Lemma~\ref{lem:terminal-height-freezing} identifies the time
and state with their fixed-height versions on an ordinary
neighborhood of $Y_0$. The same identity holds for their
radius and its reciprocal, which are positive there.
It proves the first-arrival statements, regularity, and
equality of the derivatives of $Q$ and $Q_h$ at this input.

Let $A$ be a common constant in
\eqref{eq:terminal-physical-phase-radial}--\eqref{eq:terminal-physical-phase-walls}.
For $b\leq1$, the directional derivative obeys
\[
 |2DQ[d]-1|
  \leq2Ab+2A\max(|d_u|,|d_w|)
  \leq4A\sqrt b.
\]
Reduce $\varepsilon$ further so that $4A\sqrt b\leq1/4$.
Then $2DQ[d]\geq1/2$, hence $DQ[d]\geq1/4$.
The elementary bound $|\log t|\leq2|t-1|$ for $t\geq1/2$
gives the logarithmic estimate. Increasing $C$ also includes
the value estimate inherited from
Proposition~\ref{prop:terminal-physical-phase}.
\end{proof}

The bounded phase therefore has a positive derivative on the
same square-root directions used in the core and reflection
estimates. To carry these directions through the whole
terminal return, we next estimate the two wall components of
its derivative.

\subsection{The terminal cone}
\label{sec:terminal-cone}

The terminal passage sends a radius close to two to a large
radius in the next core. Its radial derivative has size
$\alpha^{-2}$. To compare the transverse derivatives with this
scale, we retain the two logarithmic wall responses separately
and multiply each by the square root of its own output wall.
The decay during the incoming passage then controls both slopes,
even when the two input walls have very different sizes.

For the fixed-height passage, write
\[
 \mathcal R_h(Y)=(\kappa_h(Y),U_+(Y),W_+(Y)),\qquad
 Y=(R,u,w),
\]
where $U_+,W_+$ are the wall components of
$\mathcal E(h,Y)$. All derivatives with a subscript $h$ below
hold this height fixed. The radial cone at $Y$ is
\begin{equation}
 \mathcal K_Y=\{d:\ |d_u|\leq\sqrt u\,|d_R|,
                         \ |d_w|\leq\sqrt w\,|d_R|\}.
 \label{eq:terminal-radial-cone}
\end{equation}
Every nonzero vector in it can be divided by $d_R$ to give
a direction $d=(1,d_u,d_w)$ with
$|d_u|\leq\sqrt u$, $|d_w|\leq\sqrt w$.

\begin{theorem}[Terminal cone preservation]
\label{thm:terminal-cone}
There is $0<\delta\leq1/40000$ such that, for every
$0<\eta_0\leq\delta$ and integer $J\geq5$, there are
$C\geq1$ and $\varepsilon>0$ with the following property.
Suppose
\begin{equation}
 \eta_0\leq\eta\leq\delta,\qquad 0<\alpha\leq1,\qquad
 u,w>0,\qquad u+w\leq b\leq\varepsilon\alpha^{2J},
 \quad b>0.
 \label{eq:terminal-cone-domain}
\end{equation}
At $Y=(2+2\alpha,u,w)$ and $h=\eta\alpha^J$, the actual
return $\mathcal R_h$ is locally $C^2$ and has positive
output walls. For every normalized direction in
\eqref{eq:terminal-radial-cone}, put $p=D\kappa_h(Y)[d]$.
Then
\begin{equation}
 \begin{gathered}
 p<0,\qquad |p|\geq\frac{3}{4\alpha^2},\qquad
 |\alpha^2p+1|\leq C\sqrt b,\\
 \max\left\{
   \frac{|DU_+[d]|}{\sqrt{U_+}\,|p|},
   \frac{|DW_+[d]|}{\sqrt{W_+}\,|p|}
       \right\}\leq Cb^{7/24}<\frac12.
 \end{gathered}
 \label{eq:terminal-radial-cone-bounds}
\end{equation}
Thus $D\mathcal R_h$ maps every nonzero vector of
$\mathcal K_Y$ strictly inside the radial cone at its output,
with the radial orientation reversed.
\end{theorem}

We prove the radial bound first, then the two wall bounds.
Throughout the proof, constants may depend on $\eta_0,J$
but are independent of $\alpha,\eta,u,w$. Each smallness
condition is imposed by reducing the same positive
$\varepsilon$.

\subsubsection{Radius and wall responses}

The inversion $\kappa_h=2/Q_h$ converts the bounded phase
estimates into ordinary radius derivatives.

\begin{lemma}
\label{lem:terminal-radius-columns}
On the domain~\eqref{eq:terminal-cone-domain} with $J\geq4$,
after choosing $\delta$ and $\varepsilon$ small enough,
\begin{align}
 \left|\kappa_h-\frac2\alpha\right|
       &\leq\frac{Cb}{\alpha^2},&
 \left|(\kappa_h)_R+\frac1{\alpha^2}\right|
       &\leq\frac{Cb}{\alpha^3},\notag\\
 |(\kappa_h)_u|+|(\kappa_h)_w|
       &\leq\frac C{\alpha^2}.
 \label{eq:terminal-radius-columns}
\end{align}
The radius is positive and locally $C^2$.
\end{lemma}

\begin{proof}
Let $A\geq1$ be a common constant in
Proposition~\ref{prop:terminal-physical-phase}. Since
$\alpha^{2J}\leq\alpha$, we can require $Ab\leq\alpha/4$.
Then
\[
 \alpha/2\leq Q_h\leq2\alpha,\qquad
 D\kappa_h=-\frac{2DQ_h}{Q_h^2}.
\]
The value and wall estimates follow from
$|Q_h-\alpha|\leq Ab$ and $Q_h^{-2}\leq4/\alpha^2$.
For the radial column, subtract its reference value before
estimating:
\begin{equation*}
 -\frac{2(Q_h)_R}{Q_h^2}+\frac1{\alpha^2}
 =-\frac{2((Q_h)_R-1/2)}{Q_h^2}
   +\frac{(Q_h-\alpha)(Q_h+\alpha)}{\alpha^2Q_h^2}.
\end{equation*}
The two terms are bounded by $8Ab/\alpha^2$ and
$12Ab/\alpha^3$, respectively. Since $\alpha\leq1$,
their sum is at most $20Ab/\alpha^3$.
The value constant is $4A$ and the sum of the wall constants
is $8A$, so a single enlarged $C$ gives all three bounds.
Positivity and local regularity follow from those of $Q_h$.
\end{proof}

For a normalized cone direction, these columns give
\begin{align}
 |\alpha^2D\kappa_h[d]+1|
 &\leq\alpha^2|(\kappa_h)_R+\alpha^{-2}|
       +\alpha^2\bigl(|(\kappa_h)_u|+|(\kappa_h)_w|\bigr)
          \max(|d_u|,|d_w|)\notag\\
 &\leq Cb/\alpha+C\sqrt b
 \leq2C\sqrt b.
 \label{eq:terminal-radius-cone-error}
\end{align}
Here $b\leq\alpha^2$, after taking $\varepsilon\leq1$,
implies $b/\alpha\leq\sqrt b$. Requiring
$2C\sqrt b\leq1/4$ proves the negative sign and the lower
bound in~\eqref{eq:terminal-radial-cone-bounds}.

At the cyclic entrance use the notation
\[
 Z_h=(m_e,u_e,v_e,w_e),\qquad
 \widehat Z_h=(r_h,u_e,v_e,w_e),\qquad
 L=\log(1/v_e).
\]
The geometric bounds and the wall factors give
\begin{equation}
 \frac1\alpha\leq k=H(m_e-1,v_e)\leq\frac3\alpha,
 \qquad 0<v_e<1,
 \label{eq:terminal-log-entrance-domain}
\end{equation}
with $u_e,w_e$ in the domain of
Propositions~\ref{prop:entrance-three-columns}
and~\ref{prop:entrance-active-column}. This follows by taking
$\eta$ below one quarter of their wall threshold and then
using Proposition~\ref{prop:terminal-first-arrival} with $q=0$.

\begin{lemma}
\label{lem:terminal-log-wall-directions}
For $J\geq2$, uniformly on a domain of the form
\eqref{eq:terminal-cone-domain}, the output walls are positive
and locally $C^2$. In every normalized cone direction,
\begin{align}
 |D\log U_+[d]|&\leq
 C\left(\frac{1+L}{\alpha^2}
               +\frac1{\alpha\sqrt w}\right),\notag\\
 |D\log W_+[d]|&\leq
 C\left(L+\frac1\alpha+\frac1{\sqrt w}
                          +\frac1{\sqrt u}\right).
 \label{eq:terminal-output-log-directions}
\end{align}
\end{lemma}

\begin{proof}
The two passive coordinates at the entrance retain the
input wall as a factor:
\[
 v_e=w\mathcal B_W,\qquad w_e=u\mathcal B_U.
\]
By Lemma~\ref{lem:terminal-cyclic-wall-factors}, the factors
are positive and locally $C^2$, and their logarithmic
derivatives are bounded by $C/\alpha$. The same bound
holds for $D\log u_e$.
Since $b\leq1$, a normalized cone direction has maximum
norm at most one. Proposition~\ref{prop:terminal-entrance-derivatives}
and logarithmic differentiation therefore give
\begin{align*}
 |Dr_h[d]|&\leq C/\alpha^2,&
 |D\log u_e[d]|&\leq C/\alpha,\\
 |D\log v_e[d]|&\leq C/\alpha+1/\sqrt w,&
 |D\log w_e[d]|&\leq C/\alpha+1/\sqrt u.
\end{align*}
For example, $D\log v_e[d]=d_w/w+D\log\mathcal B_W[d]$.

Put $a=u_e$, $v=v_e$, $c=w_e$, and
$e=D\widehat Z_h[d]$. With a common $B\geq1$, the bounds
just proved read
\begin{align*}
 |e_r|&\leq B/\alpha^2,&
 |e_a|&\leq aB/\alpha,\\
 |e_v|&\leq v(B/\alpha+s),&
 |e_c|&\leq c(B/\alpha+t),
 \qquad s=1/\sqrt w,\quad t=1/\sqrt u.
\end{align*}
One further product is useful in the strong output row:
\begin{equation}
 ct=\mathcal B_U\sqrt u\leq B/\alpha^2.
 \label{eq:terminal-weak-factor-product}
\end{equation}
This uses $u\leq1$ and the upper factor bound. It is uniform
in the ratio $u/w$.

The local inverse of the entrance radial coordinates identifies
the terminal output with the incoming return on a neighborhood
of $Y$. Thus its logarithmic derivative is the incoming
logarithmic differential applied to $e$. Using
\eqref{eq:entrance-three-wall-columns}
and~\eqref{eq:entrance-active-wall-columns}, with a common
constant $A\geq1$, its two rows satisfy
\begin{align*}
 |D\log U_+[d]|\leq{}&
 AL|e_r|+(1/a+A)|e_a|
                +(Ak/v)|e_v|+A|e_c|,\\
 |D\log W_+[d]|\leq{}&
 (AL/k^2)|e_r|+(A/k^2)|e_a|
                +(A/v)|e_v|+(1/c+A/k^2)|e_c|.
\end{align*}
In the first row, the four terms are bounded by
\[
 \frac{ABL}{\alpha^2},\qquad
 \frac{2AB}{\alpha^2},\qquad
 \frac{3AB}{\alpha^2}+\frac{3As}{\alpha},\qquad
 \frac{2AB}{\alpha^2},
\]
respectively. Here $a,c\leq1$, $k\leq3/\alpha$, and
\eqref{eq:terminal-weak-factor-product} were used.
In the second row, $k^{-2}\leq\alpha^2$ gives the bounds
\[
 ABL,\qquad AB/\alpha,\qquad
 AB/\alpha+As,\qquad 2AB/\alpha+2At.
\]
Adding each row proves~\eqref{eq:terminal-output-log-directions}.
The regularity and positivity are those of the actual passage
and its multiplicative wall equations.
\end{proof}

The strong output row has no $u^{-1/2}$ term. Its dependence
on that input is multiplied by $w_e=u\mathcal B_U$ before
the estimate is taken. Keeping this factor is what allows
the strong and weak walls to be treated independently.

\subsubsection{Decay absorbs the logarithmic singularities}

The incoming wall estimates in Proposition~\ref{prop:incoming-passage}
and $k\geq7/4$ imply
\begin{equation}
 \sqrt{U_+}\leq\sqrt{u_e}\,v_e^{19/24},\qquad
 \sqrt{W_+}\leq\sqrt{w_e}\sqrt{v_e}.
 \label{eq:terminal-output-square-roots}
\end{equation}
Indeed $1+k/3\geq19/12$ and $1+1/k\geq1$.
The entrance estimates also give, with $A\geq1$,
\begin{align}
 \sqrt{u_e}&\leq\alpha^{(J-2)/2},&
 v_e&\leq Aw/\alpha^2,\notag\\
 \sqrt{v_e}&\leq A\sqrt w/\alpha,&
 \sqrt{w_e}&\leq A\sqrt u/\alpha.
 \label{eq:terminal-entrance-square-roots}
\end{align}
For the first inequality, use $u_e\leq2\eta\alpha^{J-2}$
and $2\eta\leq1$. The others follow directly from the
cyclic wall factors, enlarging $A$ to cover their square roots.

We first record the powers left by the strong output. For
$0<v\leq1$,
\begin{equation}
 v^{19/24}(1+|\log v|)\leq24v^{3/4}.
 \label{eq:terminal-log-power}
\end{equation}
To see this, put $t=v^{1/24}$. The elementary inequality
$1-1/t\leq\log t$ implies $t(1-\log t)\leq1$;
hence $t(1-24\log t)\leq24$.
Also, if $v\leq Aw/\alpha^2$ and $0\leq q\leq1$, then
\begin{equation}
 v^q\leq A\alpha^{-2q}w^q,
 \label{eq:terminal-wall-power}
\end{equation}
because $A^q\leq A$. With $\beta=(J-2)/2$, these two
inequalities yield
\begin{align}
 &\alpha^\beta\left[
 v^{19/24}(1+|\log v|)
       +\frac{\alpha v^{19/24}}{\sqrt w}\right]\notag\\
 &\hspace{12mm}\leq24A\left[
   \alpha^{(J-5)/2}w^{3/4}
       +\alpha^{J/2-19/12}w^{7/24}\right].
 \label{eq:terminal-strong-powers}
\end{align}
The second exponent of $w$ is $19/24-1/2=7/24$.

For the weak output, the four terms can be bounded without
comparing $u$ and $w$. From
\eqref{eq:terminal-entrance-square-roots}, $v_e\leq1$, and
$\sqrt{v_e}|\log v_e|\leq2$, we obtain
\begin{align}
 \alpha^2\sqrt{w_e}\sqrt{v_e}\,L
     &\leq2A\sqrt u,&
 \alpha\sqrt{w_e}\sqrt{v_e}
     &\leq A\sqrt u,\notag\\
 \frac{\alpha^2\sqrt{w_e}\sqrt{v_e}}{\sqrt w}
     &\leq A^2\sqrt u,&
 \frac{\alpha^2\sqrt{w_e}\sqrt{v_e}}{\sqrt u}
     &\leq A^2\sqrt w.
 \label{eq:terminal-weak-products}
\end{align}
Their sum is bounded by $4A^2(\sqrt u+\sqrt w)$.

We now combine these powers with the logarithmic derivatives.
For $J\geq4$, the radial lower bound already proved gives
$\alpha^2|p|\geq3/4$. For either positive output wall $x$,
\begin{equation}
 \frac{|Dx[d]|}{\sqrt x\,|p|}
   =\frac{\alpha^2\sqrt x\,|D\log x[d]|}
          {\alpha^2|p|}
   \leq2\alpha^2\sqrt x\,|D\log x[d]|.
 \label{eq:terminal-slope-conversion}
\end{equation}
The first row of~\eqref{eq:terminal-output-log-directions},
multiplied by $\alpha^2\sqrt{U_+}$ and estimated with
\eqref{eq:terminal-output-square-roots}
and~\eqref{eq:terminal-strong-powers}, therefore gives
\begin{equation}
 \frac{|DU_+[d]|}{\sqrt{U_+}\,|p|}
 \leq C\left[
   \alpha^{(J-5)/2}w^{3/4}
       +\alpha^{J/2-19/12}w^{7/24}\right].
 \label{eq:terminal-strong-slope}
\end{equation}
The second row, together with
\eqref{eq:terminal-output-square-roots}
and~\eqref{eq:terminal-weak-products}, gives
\begin{equation}
 \frac{|DW_+[d]|}{\sqrt{W_+}\,|p|}
       \leq C(\sqrt u+\sqrt w).
 \label{eq:terminal-weak-slope}
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:terminal-cone}]
Choose $\delta$ to satisfy the phase, entrance-column, and
wall-factor thresholds above. For $J\geq5$, the powers
of $\alpha$ in~\eqref{eq:terminal-strong-slope} are
nonnegative. As $u,w\leq b\leq1$,
\[
 w^{3/4}+w^{7/24}\leq2b^{7/24},\qquad
 \sqrt u+\sqrt w\leq2b^{7/24}.
\]
After enlarging $C$, both slopes are at most $Cb^{7/24}$.
Reduce $\varepsilon$ once more so that
$C\varepsilon^{7/24}<1/2$ and the radial error in
\eqref{eq:terminal-radius-cone-error} is at most $1/4$.
All thresholds are independent of the individual walls.
The actual-return regularity and positivity were established
in the preceding lemmas. Finally, the inequalities are
homogeneous in the direction, so the normalized conclusion
extends to every nonzero vector of $\mathcal K_Y$.
\end{proof}

The same cone estimate holds for the actual return when the
auxiliary height follows the input phase. With $a(Y)$ and
$\mathcal Y(Y)$ as in~\eqref{eq:terminal-natural-bounded-phase},
set
\[
 \kappa(Y)=H(\mathcal Y_M(Y)-1,\mathcal Y_V(Y)),\qquad
 \mathcal R(Y)=(\kappa(Y),\mathcal Y_U(Y),\mathcal Y_W(Y)).
\]

\begin{corollary}
\label{cor:terminal-natural-cone}
For fixed $0<\eta\leq\delta$ and $J\geq5$, there are
$C\geq1$ and $\varepsilon>0$ such that, whenever
$0<\alpha\leq1$ and $u,w>0$ satisfy
$u+w\leq b\leq\varepsilon\alpha^{2J}$, $b>0$,
the map $\mathcal R$ is locally $C^2$ at
$Y=(2+2\alpha,u,w)$. Its differential satisfies all the
cone estimates of Theorem~\ref{thm:terminal-cone} at that point.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:terminal-cone} with $\eta_0=\eta$.
After intersecting its amplitude threshold with that of
Lemma~\ref{lem:terminal-height-freezing}, the latter identifies
$\mathcal E(a(Z),Z)$ and $\mathcal E(h,Z)$ on a neighborhood
of $Y$, where $h=a(Y)=\eta\alpha^J$.
Consequently $\mathcal R$ and $\mathcal R_h$ agree there.
Their values and ordinary differentials agree, giving all
the stated estimates.
\end{proof}

The terminal passage therefore preserves the radial cones
used through the preceding core passages and reflections.
Its reversal of the radius is accompanied by a positive
bounded-phase derivative, as in
Corollary~\ref{cor:terminal-bounded-phase-direction}.
These two descriptions provide the radial orientation and
the transverse control needed to compose a complete era.

\section{Complete era returns and their statistics}
\label{sec:complete-era-returns}

The core and connection estimates now form an entire era return.
Their errors are summed against transverse losses, giving constants
independent of the number of cores. At each entrance we retain the
branches whose radii and wall amplitudes satisfy the estimates for
another return. Iterating this selection gives a set of entrances
with an infinite itinerary. The coding measure estimate then yields
the statistics of these itineraries in
Theorem~\ref{thm:era-graph-statistics}.
We recover their complete events in the original time and estimate
the measure left outside this construction along entrance families.

\subsection{Accumulated error and the terminal core}
\label{sec:era-accumulation}

A core followed by a reflection lowers the radius by approximately two.
Its radius error has the scale of the lost transverse amplitude, and
its logarithmic derivative error has the scale of the lost square root
of that amplitude. Applying Lemma~\ref{lem:amplitude-loss} to these two
powers controls the entire finite sequence and locates its terminal core.

Write $F$ for the core return of
Proposition~\ref{prop:uniform-core-estimates}, and retain
$\mathcal F$ for the reflection of
Theorem~\ref{thm:uniform-reflection}. Their composition
\begin{equation}
 G=\mathcal F\circ F
 \label{eq:core-reflection-composition}
\end{equation}
takes an upward core entrance to the next upward entrance,
in the reflected frame. Its elapsed original time is
$T_G(Y)=T_c(Y)+T_r(F(Y))$, where $T_c$ and $T_r$ are the
core and reflection times. We use the embeddings
\[
 \iota_\pm(r,u,w)=(1\pm\sqrt{r^2-1},u,1,w)
\]
for upward and downward core states. Denote by $\Phi_t$ the
original normalized flow expressed in projective coordinates,
on its regular coordinate domain.

\begin{lemma}
\label{lem:core-reflection-step}
There are constants $0<\varepsilon\leq10^{-4}$, $C>0$,
and $0<c\leq1/2$ with the following properties.
Let $Y=(r,u,w)$ satisfy
\begin{equation}
 r\geq2,\qquad 0<u,w\leq\varepsilon/r,
 \qquad b=u+w,
 \label{eq:core-reflection-input}
\end{equation}
and put $Z=F(Y)=(R,U,W)$. The core and its time are
locally $C^1$, and
\begin{equation}
 |R-r|\leq\min(1/8,Cb/r),\qquad
 0<U\leq e^{-c/r}u,\qquad0<W\leq e^{-c/r}w.
 \label{eq:core-reflection-core-bounds}
\end{equation}
If $R\geq31/8$, then $G(Y)=(r',u',w')$ and $T_G$ are
locally $C^1$, $T_G>0$, and
\begin{equation}
 \iota_+(G(Y))=\mathsf S\Phi_{T_G(Y)}(\iota_+(Y)).
 \label{eq:core-reflection-actual-orbit}
\end{equation}
Moreover,
\begin{align}
 |R-r|+|r'-(R-2)|&\leq Cb/r,&
 |r'-(r-2)|&\leq Cb/r,\notag\\
 3/2\leq r-r'&\leq5/2,&
 0<u'\leq U,&\qquad0<w'\leq W.
 \label{eq:core-reflection-step-values}
\end{align}
If $r'\geq2$, then $u',w'\leq\varepsilon/r'$.
For either $H=F$ or, when defined, $H=G$, every direction
$v=(1,v_u,v_w)$ with $|v_u|\leq\sqrt u$ and
$|v_w|\leq\sqrt w$ has image $d=DH(Y)[v]$ satisfying
\begin{equation}
 d_r>0,\qquad |\log d_r|\leq C\sqrt b/r,\qquad
 |d_u|\leq\sqrt{H_u(Y)}\,d_r,\quad
 |d_w|\leq\sqrt{H_w(Y)}\,d_r.
 \label{eq:core-reflection-step-cone}
\end{equation}
\end{lemma}

\begin{proof}
Let $K,c,\varepsilon_c$ be the constants for the uniform
core return, and let $L,\varepsilon_r$ be those for the
uniform reflection. Set $C=K+2L$. Choose
\[
 \varepsilon\leq
 \min\{\varepsilon_c,\varepsilon_r/2,10^{-4},1/(4K),1/C\}.
\]
Then $b\leq2\varepsilon/r\leq\varepsilon$. The core estimate
gives $|R-r|\leq K\varepsilon/r\leq1/8$, hence
\begin{equation*}
 r/2\leq R\leq2r.
\end{equation*}
Its walls do not increase, so
\[
 U,W\leq\varepsilon/r\leq\varepsilon_r/R.
\]
For $R\geq31/8$, the reflection is therefore defined.
Its radius error is at most $L(U+W)/R\leq2Lb/r$.
Adding the core error proves the first two estimates
in~\eqref{eq:core-reflection-step-values}. Their right-hand
side is at most $C\varepsilon/2\leq1/2$, which gives the
stated decrease in radius. The walls remain positive and
decrease through the reflection. When $r'\geq2$, the
inequality $r'<r$ gives
$u'\leq u\leq\varepsilon/r\leq\varepsilon/r'$, and
similarly for $w'$.

To identify the actual core endpoint, consider a downward
$V=1$ crossing with radius $R\geq2$ and $0\leq U,W\leq1/4$.
The crossing condition gives $M-1<U(1+W-U)\leq5/16$.
If $M\geq1$, this would give $0\leq M-1<5/16$, contrary
to $(M-1)^2+1=R^2\geq4$. Hence $M<1$, so the state is
$\iota_-(R,U,W)$. Our exit satisfies these bounds. Thus
$\iota_-(Z)=\Phi_{T_c(Y)}(\iota_+(Y))$,
and the reflected arrival is
$\iota_+(G(Y))=\mathsf S\Phi_{T_r(Z)}(\iota_-(Z))$.
The flow restart identity gives
\eqref{eq:core-reflection-actual-orbit}, with positive
elapsed time. Composition gives the local $C^1$ assertions.

It remains to combine the derivatives. Put $z=DF(Y)[v]$.
The core estimates give $z_r>0$ and place
$\widehat z=z/z_r$ in the normalized radial cone at $Z$.
Thus, with $q=D\mathcal F(Z)[\widehat z]$,
\[
 DG(Y)[v]=z_rq,\qquad q_r>0,
 \qquad |\log q_r|\leq L\sqrt{U+W}/R.
\]
The transverse inequalities are homogeneous. For the radial
component, positivity allows the logarithms to add:
\begin{align*}
 |\log(z_rq_r)|
 &\leq|\log z_r|+|\log q_r|\\
 &\leq K\sqrt b/r+2L\sqrt b/r=C\sqrt b/r.
\end{align*}
This proves~\eqref{eq:core-reflection-step-cone} for $G$;
the assertion for $F$ follows directly from the core estimate.
\end{proof}

Consider a finite sequence $Y_{j+1}=G(Y_j)$ and write
\begin{equation}
 Y_j=(r_j,u_j,w_j),\qquad F(Y_j)=(R_j,U_j,W_j),
 \qquad b_j=u_j+w_j,\quad B_j=U_j+W_j.
 \label{eq:era-prefix-notation}
\end{equation}
We shall use the constants
\begin{equation}
 A_p=\frac{1+pc/2}{pc}\quad(p>0),\qquad
 A=CA_1,\qquad D_0=CA_{1/2},
 \label{eq:era-loss-constants}
\end{equation}
where $C,c$ are from Lemma~\ref{lem:core-reflection-step}.

\begin{proposition}[Uniform control of a finite sequence]
\label{prop:core-reflection-prefix}
Suppose $Y_0$ satisfies~\eqref{eq:core-reflection-input} and
the first $n$ steps satisfy
\[
 r_j\geq2,\qquad R_j\geq31/8\quad(0\leq j<n).
\]
All the walls at $Y_0,\ldots,Y_n$ are positive, and
\begin{equation}
 \sum_{j=0}^{n-1}\frac{b_j^p}{r_j}
       \leq A_p(b_0^p-b_n^p)\qquad(p>0).
 \label{eq:era-prefix-power-sum}
\end{equation}
The accumulated radius error obeys
\begin{align}
 \sum_{j=0}^{n-1}
   \bigl(|R_j-r_j|+|r_{j+1}-(R_j-2)|\bigr)
       &\leq A(b_0-b_n),\notag\\
 |r_n-(r_0-2n)|&\leq A(b_0-b_n).
 \label{eq:era-prefix-radius-error}
\end{align}
The iterate $G^n$ is locally $C^1$ at $Y_0$. For every
normalized radial cone direction $v$ there, its differential
$d=D(G^n)(Y_0)[v]$ satisfies
\begin{equation}
 d_r>0,\qquad
 |\log d_r|\leq D_0(\sqrt{b_0}-\sqrt{b_n}),\qquad
 |d_u|\leq\sqrt{u_n}\,d_r,\quad
 |d_w|\leq\sqrt{w_n}\,d_r.
 \label{eq:era-prefix-differential}
\end{equation}
If also $r_n\geq2$, the last core is defined and
$\mathcal H_n=F\circ G^n$ and $T_c\circ G^n$ are locally
$C^1$ at $Y_0$. Its output walls are positive, $B_n\leq b_0$,
and
\begin{equation}
 |R_n-(r_0-2n)|\leq A(b_0-B_n).
 \label{eq:era-prefix-final-core-value}
\end{equation}
For $e=D\mathcal H_n(Y_0)[v]$,
\begin{equation}
 e_r>0,\qquad
 |\log e_r|\leq D_0(\sqrt{b_0}-\sqrt{B_n}),\qquad
 |e_u|\leq\sqrt{U_n}\,e_r,\quad
 |e_w|\leq\sqrt{W_n}\,e_r.
 \label{eq:era-prefix-final-core-differential}
\end{equation}
\end{proposition}

\begin{proof}
The amplitude bound in Lemma~\ref{lem:core-reflection-step}
propagates the input bound $u_j,w_j\leq\varepsilon/r_j$
whenever the next radius is at least two. Induction therefore
applies the lemma at every indicated step. In particular,
\begin{equation*}
 0<b_{j+1}\leq B_j\leq e^{-c/r_j}b_j.
\end{equation*}
Lemma~\ref{lem:amplitude-loss} now gives
\eqref{eq:era-prefix-power-sum}. Sum the first estimate
in~\eqref{eq:core-reflection-step-values} and use $p=1$
to obtain the first line of~\eqref{eq:era-prefix-radius-error}.
For the second line, sum the identity
\[
 r_{j+1}-(r_j-2)
       =(R_j-r_j)+(r_{j+1}-(R_j-2)).
\]
The left side telescopes to $r_n-(r_0-2n)$.

Each map $G$ is $C^1$ on a neighborhood of the point where
it is used. A finite sequence of compositions is consequently
$C^1$ near $Y_0$. To estimate its derivative, put
$d_j=D(G^j)(Y_0)[v]$, so $d_0=v$. Inductively $d_{j,r}>0$,
and $d_j/d_{j,r}$ lies in the normalized cone at $Y_j$.
If
\[
 q_j=DG(Y_j)[d_j/d_{j,r}],
\]
then $d_{j+1}=d_{j,r}q_j$. The cone inequalities propagate,
and
\[
 |\log d_{n,r}|
 \leq\sum_{j=0}^{n-1}|\log q_{j,r}|
 \leq C\sum_{j=0}^{n-1}\frac{\sqrt{b_j}}{r_j}
 \leq D_0(\sqrt{b_0}-\sqrt{b_n}).
\]
This proves~\eqref{eq:era-prefix-differential}, including
$n=0$, where the sum is empty and the derivative is the identity.

When $r_n\geq2$, the propagated amplitude bound also permits
the last core. Its loss satisfies
$B_n\leq e^{-c/r_n}b_n$. Applying
\eqref{eq:one-core-loss} to this last passage gives
\[
 \frac{b_n}{r_n}\leq A_1(b_n-B_n),\qquad
 \frac{\sqrt{b_n}}{r_n}
       \leq A_{1/2}(\sqrt{b_n}-\sqrt{B_n}).
\]
The first inequality bounds $|R_n-r_n|$ and extends the
radius telescope to $B_n$. The second extends the logarithmic
derivative bound: normalize the derivative of $G^n$ by its
positive radial component, apply the core estimate, and add
the two logarithms. This gives
\eqref{eq:era-prefix-final-core-value}
and~\eqref{eq:era-prefix-final-core-differential}.
Local regularity of the last core and its time gives the
remaining composition statements.
\end{proof}

The finite-sequence estimate also constructs the sequence.
A fixed margin from the endpoints of a radius interval
prevents a perturbed orbit from changing its number of
reflections.

\begin{proposition}[The terminal index]
\label{prop:core-itinerary}
There are $0<\varepsilon\leq10^{-4}$ and $K>0$ such that
the following holds for every integer $m\geq0$ and
$0<\beta<1/2$. Let $X=(r,u,w)$ satisfy
\begin{equation}
 0<u,w\leq\varepsilon/r,\qquad
 m+1+\beta\leq r/2\leq m+2-\beta,\qquad
 K(u+w)<\beta/2.
 \label{eq:core-itinerary-input}
\end{equation}
Then all $m+1$ cores at $Y_j=G^j(X)$, $0\leq j\leq m$,
exist. In the notation~\eqref{eq:era-prefix-notation},
\begin{align}
 r_j&>2+3\beta/2 &&(0\leq j\leq m),\notag\\
 R_j&>4+3\beta/2 &&(0\leq j<m),\notag\\
 2+3\beta/2&<R_m<4-3\beta/2.
 \label{eq:core-itinerary-ranges}
\end{align}
The $m$ intervening reflections are the actual positive-time
passages in~\eqref{eq:core-reflection-actual-orbit}.
For every $j\leq m$, $G^j$, $\mathcal H_j=F\circ G^j$,
and $T_c\circ G^j$ are locally $C^1$ at $X$, their core
output walls are positive, and
\begin{equation}
 B_j\leq b_0=u+w,\qquad
 |r_j-(r-2j)|+|R_j-(r-2j)|\leq Kb_0.
 \label{eq:core-itinerary-errors}
\end{equation}
For every normalized cone direction $v$ at $X$, put
$d=D\mathcal H_j(X)[v]$. Then
\begin{equation}
 d_r>0,\qquad |\log d_r|\leq K\sqrt{b_0},\qquad
 |d_u|\leq\sqrt{U_j}\,d_r,\quad
 |d_w|\leq\sqrt{W_j}\,d_r.
 \label{eq:core-itinerary-differential}
\end{equation}
Finally,
\begin{equation}
 \lfloor r/2\rfloor=m+1,\qquad
 \frac{3\beta}{4}<\alpha:=\frac{R_m-2}{2}
                         <1-\frac{3\beta}{4}.
 \label{eq:core-itinerary-terminal-phase}
\end{equation}
\end{proposition}

\begin{proof}
Use the amplitude threshold of
Proposition~\ref{prop:core-reflection-prefix} and put
$K=2A+D_0$, with~\eqref{eq:era-loss-constants}.
Suppose the first $j$ reflections have been constructed,
where $j\leq m$. The prefix estimate gives
\[
 |r_j-(r-2j)|\leq Ab_0<\beta/2.
\]
Since $r-2j\geq2+2\beta$, this shows
$r_j>2+3\beta/2$ and permits the next core.
The last-core estimate then gives
\[
 |R_j-(r-2j)|\leq Ab_0<\beta/2.
\]
For $j<m$, the reference radius is at least $4+2\beta$.
Thus $R_j>4+3\beta/2>31/8$, so the next reflection exists.
This closes the induction, starting from $j=0$ with an
empty reflection sequence.

At $j=m$, the reference radius lies in
$[2+2\beta,4-2\beta]$. The same error bound places $R_m$
in the interval in~\eqref{eq:core-itinerary-ranges}.
All the regularity, positivity, and cone statements follow
from Proposition~\ref{prop:core-reflection-prefix}.
The two radius errors sum to at most $2Ab_0\leq Kb_0$,
and the logarithmic error is at most $D_0\sqrt{b_0}\leq K\sqrt{b_0}$.
The input interval gives $m+1<r/2<m+2$, proving the floor
identity; dividing the final radius interval by two after
subtracting two gives the bounds on $\alpha$.
\end{proof}

The constants are independent of $m$. The entrance condition
scales the walls with $r$, while the accumulated error is
controlled by the amplitude lost along the actual sequence.

\subsection{Phase through an era}
\label{sec:era-phase}

The terminal connection closes the sequence constructed in
Proposition~\ref{prop:core-itinerary}. Its bounded phase
can be compared directly with the fractional part of the
initial half-radius. The comparison remains uniform in the
number of intervening reflections.

Fix $\eta,J$ in the terminal construction. Let $Q$, $T$,
and $\mathcal Y$ denote its bounded phase, elapsed time,
and four-coordinate output state at the natural auxiliary
height, as in~\eqref{eq:terminal-natural-bounded-phase}.
For a prescribed number $m$ of reflections, define
\begin{equation}
 \mathcal H_m=F\circ G^m,\qquad
 P_m=Q\circ\mathcal H_m,\qquad
 \mathcal Y_m=\mathcal Y\circ\mathcal H_m.
 \label{eq:era-phase-maps}
\end{equation}
Thus $\mathcal H_m$ is the last downward core state, and
$P_m$ is twice the reciprocal radius at the following
upward entrance. The time $T\circ\mathcal H_m$ measures
only the terminal connection; each preceding core and
reflection has its own positive elapsed time.

\begin{theorem}[The bounded era phase]
\label{thm:era-bounded-phase}
There is $0<\delta\leq1/40000$ such that, for each
$0<\eta\leq\delta$ and integer $J\geq4$, there are
$0<\varepsilon\leq10^{-4}$ and $C\geq1$ with the
following property. Suppose $m\in\N$, $0<\beta<1/2$, and
$X=(r,u,w)$ satisfy
\begin{gather}
 0<u,w\leq\varepsilon/r,\qquad
 b_0=u+w\leq\varepsilon(\beta/2)^{2J},\notag\\
 m+1+\beta\leq r/2\leq m+2-\beta,\qquad
 Cb_0<\beta/4.
 \label{eq:era-phase-domain}
\end{gather}
The $m+1$ cores and $m$ reflections exist, and their last
core has radius $2<R_m<4$. The subsequent terminal
connection has a first positive upward arrival at the new
$V=1$ section. The maps $\mathcal H_m,P_m,\mathcal Y_m$
and $T\circ\mathcal H_m$ are locally $C^1$ at $X$.
Writing $f=r/2-(m+1)$, one has
\begin{equation}
 \beta/2<P_m(X)<1-\beta/2,\qquad
 |P_m(X)-f|\leq Cb_0.
 \label{eq:era-phase-value}
\end{equation}
The next core radius is $\kappa_+=2/P_m(X)>2$, and
$\lfloor r/2\rfloor=m+1$. For every normalized radial
cone direction $v$ at $X$,
\begin{equation}
 DP_m(X)[v]>0,\qquad
 |\log(2DP_m(X)[v])|\leq C\sqrt{b_0}.
 \label{eq:era-phase-differential}
\end{equation}
\end{theorem}

\begin{proof}
Let $\varepsilon_k,K$ be the constants of
Proposition~\ref{prop:core-itinerary}, and let
$\varepsilon_t,A$ be those of
Corollary~\ref{cor:terminal-bounded-phase-direction}, with
$A\geq1$. Choose
\[
 \varepsilon=\min(\varepsilon_k,\varepsilon_t),\qquad
 C=K+A+1.
\]
The hypotheses imply $Kb_0<\beta/2$, so the core itinerary
is defined. Set
\[
 Z=\mathcal H_m(X)=(R,U,W),\qquad
 b=U+W,\qquad \alpha=(R-2)/2.
\]
Its terminal estimates give
\begin{equation}
 0<b\leq b_0,\qquad
 3\beta/4<\alpha<1-3\beta/4.
 \label{eq:era-terminal-input}
\end{equation}
In particular,
\[
 b\leq\varepsilon(\beta/2)^{2J}
            \leq\varepsilon_t\alpha^{2J}.
\]
At the last downward crossing, $R>2$ and
$0<U,W\leq b_0\leq10^{-4}$. The branch identification in
the proof of Lemma~\ref{lem:core-reflection-step} shows that
the actual state there is $\iota_-(Z)$.
The terminal passage therefore applies at this endpoint. It gives
the stated first arrival, its upward crossing, and locally
$C^2$ time and state as functions of $Z$.
Composing with the $C^1$ map $\mathcal H_m$ gives all
the regularity assertions at $X$.

The terminal phase estimate reads
\begin{equation}
 |P_m(X)-\alpha|\leq Ab\leq Ab_0.
 \label{eq:era-terminal-phase-error}
\end{equation}
As $Ab_0\leq Cb_0<\beta/4$, combining this with
\eqref{eq:era-terminal-input} gives the interval in
\eqref{eq:era-phase-value}. Also,
\[
 |\alpha-f|
   =\tfrac12|R-(r-2m)|\leq\tfrac K2 b_0.
\]
Adding this estimate to~\eqref{eq:era-terminal-phase-error}
gives $|P_m(X)-f|\leq(A+K/2)b_0\leq Cb_0$.
The output radius is positive and satisfies $P_m=2/\kappa_+$.
Since $0<P_m<1$, it follows that $\kappa_+>2$.
The floor identity comes from
Proposition~\ref{prop:core-itinerary}.

For the derivative, put $d=D\mathcal H_m(X)[v]$ and
$s=d_r$. By~\eqref{eq:core-itinerary-differential},
$s>0$, $|\log s|\leq K\sqrt{b_0}$, and
$\widehat d=d/s$ lies in the normalized cone at $Z$.
The terminal bounded phase satisfies
\[
 DQ(Z)[\widehat d]>0,\qquad
 |\log(2DQ(Z)[\widehat d])|\leq A\sqrt b.
\]
The chain rule and linearity give
\begin{equation*}
 2DP_m(X)[v]=s\,2DQ(Z)[\widehat d]>0.
\end{equation*}
Both factors are positive. Taking logarithms and using
$b\leq b_0$ yields
\[
 |\log(2DP_m(X)[v])|
 \leq K\sqrt{b_0}+A\sqrt b
 \leq C\sqrt{b_0},
\]
as required.
\end{proof}

The constructed segment contains $m+1$ successive cores and
ends at the entrance after its first terminal connection.
When its initial entrance also follows a terminal connection,
it is a complete era in Definition~\ref{def:era}, of length
$\lfloor r/2\rfloor$. The theorem identifies its output
phase and its derivative from the actual crossings.

The differential estimate is adapted to curves transverse
to the small wall directions. Let $U,W$ be $C^1$ near a
radius $r$ and consider the graph
\[
 \gamma(s)=(s,U(s),W(s)),\qquad
 |U'(r)|\leq\sqrt{U(r)},\quad
 |W'(r)|\leq\sqrt{W(r)}.
\]
Its tangent at $r$ is a normalized radial cone direction.

\begin{corollary}
\label{cor:era-graph-inverse}
Suppose $X=\gamma(r)$ satisfies
\eqref{eq:era-phase-domain}, with $u=U(r)$, $w=W(r)$.
Then $\varphi=P_m\circ\gamma$ is $C^1$ near $r$, has
$\varphi'(r)>0$, and admits a $C^1$ local inverse $g$ at
$\varphi(r)$. At the corresponding points,
\begin{equation}
 g(\varphi(r))=r,\qquad
 g'(\varphi(r))=\frac1{\varphi'(r)}>0,
 \label{eq:era-graph-inverse-derivative}
\end{equation}
and
\begin{equation}
 |\log(2\varphi'(r))|\leq C\sqrt{U(r)+W(r)},\qquad
 |\log(g'(\varphi(r))/2)|\leq C\sqrt{U(r)+W(r)}.
 \label{eq:era-graph-inverse-distortion}
\end{equation}
The identities $g\circ\varphi=\mathrm{id}$ and
$\varphi\circ g=\mathrm{id}$ hold on suitable open
neighborhoods of $r$ and $\varphi(r)$, respectively.
\end{corollary}

\begin{proof}
Differentiating the graph gives
\[
 \varphi'(r)=DP_m(X)[(1,U'(r),W'(r))].
\]
Theorem~\ref{thm:era-bounded-phase} supplies its positivity
and the first logarithmic bound. The one-dimensional inverse
function theorem gives the local inverse and
\eqref{eq:era-graph-inverse-derivative}. Finally,
\[
 g'(\varphi(r))/2=(2\varphi'(r))^{-1},
\]
so the two logarithmic errors have equal absolute value.
\end{proof}

The local inverse is therefore controlled by the same initial
amplitude as the forward phase, independently of the era
length. To obtain the interval branches used in the measure
argument, we next need the output wall estimates and a common
phase interval on which these local inverses join.

\subsection{Contraction of the era amplitude}
\label{sec:era-output}

At their endpoints, the core passages and reflections do not
increase either small wall. The terminal connection supplies a stronger
gain: their sum at the next entrance is bounded by a power
greater than one of their previous sum. This gain will
allow the phase and derivative errors to be summed over
successive eras. To obtain it uniformly near a terminal
phase of zero, we retain the radius in the strong-wall
equation during the incoming passage.

\begin{lemma}
\label{lem:incoming-refined-decay}
Under the hypotheses of Proposition~\ref{prop:incoming-passage},
the same first arrival satisfies
\begin{equation}
 \mathcal P_U(y)
 \leq u\exp\!\left(\frac{2w+3u^2}{k}\right)
                  v^{1+99k/200}.
 \label{eq:incoming-refined-output}
\end{equation}
In particular, if $k\geq19/10$, then
\begin{equation}
 \mathcal P_U(y)\leq e^{1/1000}u v^{19/10},
 \qquad \mathcal P_W(y)\leq wv.
 \label{eq:incoming-terminal-powers}
\end{equation}
\end{lemma}

\begin{proof}
Use the increasing clock $s=\log(V/v)$ on the passage,
and write
\[
 \begin{gathered}
 \rho=H(M-1,V),\qquad c=U(V+W-U),\qquad q=M-1-c,\\
 a=\tfrac12\bigl(1-M^2-(V-W)^2+U^2\bigr).
 \end{gathered}
\]
Thus $dU/ds=(a/q)U$. The region
\eqref{eq:incoming-region} and its clock bounds hold up
to the actual first arrival. The identity
\begin{equation}
 \frac aq=-1-\frac{\rho^2}{2(M-1)}
 +\frac{2VW-W^2+U^2-\bigl(2+\rho^2/(M-1)\bigr)c}{2q}
 \label{eq:incoming-arc-rate-identity}
\end{equation}
keeps the full radius in the negative term. Since
$0<M-1\leq\rho$ and $\rho\geq99k/100$,
\[
 \frac{\rho^2}{2(M-1)}\geq\frac\rho2\geq\frac{99k}{200}.
\]
For the remainder, the bounds
$M-1\geq4k/5$ and $\rho\leq101k/100$ give
\[
 \frac{\rho^2}{M-1}\leq\frac{32}{25}k,
 \qquad 3+\frac{\rho^2}{M-1}\leq4q.
\]
The second inequality uses $q\geq3k/4$ and $k\geq7/4$.
Together with $c\geq-U^2$, these estimates bound the
last term of~\eqref{eq:incoming-arc-rate-identity} by
\[
 \frac{VW}{q}+2U^2\leq\frac{2W}{k}+2U^2.
\]
Consequently
\begin{equation*}
 \frac aq\leq-\left(1+\frac{99k}{200}\right)
                       +\frac{2W}{k}+2U^2.
\end{equation*}

The previously established decay~\eqref{eq:incoming-decay}
controls the two error integrals without a factor of the
waiting length:
\begin{equation*}
 \int_0^s W(\ell)\dd\ell\leq w,
 \qquad
 \int_0^s U(\ell)^2\dd\ell\leq\frac{3u^2}{2k}.
\end{equation*}
Indeed, it is enough to use $W(\ell)\leq we^{-\ell}$
and $U(\ell)^2\leq u^2e^{-2k\ell/3}$.
Integrating the scalar equation for $U$ now gives, for
every $0\leq s\leq\log(1/v)$,
\[
 U(s)\leq u\exp\!\left(\frac{2w+3u^2}{k}\right)
                    e^{-(1+99k/200)s}.
\]
This also holds for $u=0$, by invariance of that wall.
At the first arrival $s=\log(1/v)$, this is
\eqref{eq:incoming-refined-output}.

On the incoming domain,
$(2w+3u^2)/k\leq1/1000$. If $k\geq19/10$, then
$1+99k/200\geq19/10$. Since $0<v<1$, the first bound
in~\eqref{eq:incoming-terminal-powers} follows.
The second follows from
$\mathcal P_W(y)\leq wv^{1+1/k}\leq wv$.
\end{proof}

Let $\mathcal Y$ be the actual terminal output at the
natural height, as in~\eqref{eq:terminal-natural-bounded-phase}.
The cyclic change of axes amplifies two incoming walls
by at most $\alpha^{-2}$. The following estimate shows
how the incoming decay compensates for this amplification
under the same smallness conditions.

\begin{proposition}
\label{prop:terminal-amplitude}
Fix $0<\eta\leq1/40000$ and an integer $J\geq20$.
There are $C\geq1$ and $0<\varepsilon\leq1$ such that,
for $0<\alpha\leq1$, $u,w>0$, and
\[
 u+w\leq b\leq\varepsilon\alpha^{2J},\qquad
 Y=(2+2\alpha,u,w),
\]
the two small walls at the next entrance satisfy
\begin{equation}
 \mathcal Y_U(Y)>0,\qquad \mathcal Y_W(Y)>0,\qquad
 \mathcal Y_U(Y)+\mathcal Y_W(Y)\leq Cb^{19/10}.
 \label{eq:terminal-amplitude}
\end{equation}
\end{proposition}

\begin{proof}
For this fixed $\eta$, choose a common amplitude threshold for the cyclic
geometry, the wall factors, and the first incoming
arrival. At $h=\eta\alpha^J$, let
$y_e=(m_e,u_e,v_e,w_e)$ be the cyclic entrance.
Lemma~\ref{lem:terminal-cycle-entrance},
Proposition~\ref{prop:terminal-first-arrival}, and
Lemma~\ref{lem:terminal-cyclic-wall-factors} give, with
$q=0$ and $\varepsilon_{\rm in}=10^{-4}$ in the
first-arrival proposition,
\begin{gather*}
 k=H(m_e-1,v_e)>\frac{19}{10\alpha}\geq\frac{19}{10},
 \qquad m_e>2,\qquad0<v_e<\tfrac12,\\
 0<u_e,w_e\leq10^{-4},\qquad
 u_e\leq2\eta\alpha^{J-2},\qquad
 v_e\leq\frac{Aw}{\alpha^2},\quad
 w_e\leq\frac{Au}{\alpha^2}
\end{gather*}
for a constant $A\geq1$.
Lemma~\ref{lem:incoming-refined-decay} therefore applies to
this actual entrance. At its first arrival,
\begin{equation}
 \mathcal Y_U(Y)\leq e^{1/1000}u_e v_e^{19/10},
 \qquad \mathcal Y_W(Y)\leq w_ev_e.
 \label{eq:terminal-amplitude-products}
\end{equation}
Both walls are positive by their multiplicative equations.
The state in~\eqref{eq:terminal-amplitude-products} is
$\mathcal Y(Y)$ because the natural height at this $Y$
is exactly $\eta\alpha^J$.

Shrink the threshold so that $\varepsilon\leq1$.
Since $J\geq20$, $0<\alpha\leq1$, and $2\eta\leq1$,
\begin{equation*}
 u_e\leq\alpha^4,\qquad b\leq\alpha^{40},\qquad
 b^{1/10}\leq\alpha^4.
\end{equation*}
It follows that
\begin{align*}
 u_e v_e^{19/10}
 &\leq A^{19/10}w^{19/10}\alpha^{1/5}
       \leq A^2b^{19/10},\\
 w_ev_e
 &\leq\frac{A^2uw}{\alpha^4}
       \leq\frac{A^2b^2}{\alpha^4}
       \leq A^2b^{19/10}.
\end{align*}
Insert these bounds into~\eqref{eq:terminal-amplitude-products}
and take $C=(e^{1/1000}+1)A^2$.
\end{proof}

Return to the era maps~\eqref{eq:era-phase-maps}, and
denote their two small output walls and radius by
\begin{equation}
 U_m^+=(\mathcal Y_m)_U,\qquad
 W_m^+=(\mathcal Y_m)_W,\qquad
 \kappa_m^+=H((\mathcal Y_m)_M-1,(\mathcal Y_m)_V).
 \label{eq:era-output-coordinates}
\end{equation}
All are functions of the initial core coordinates $X$.
On the era domain, $\kappa_m^+=2/P_m$.

\begin{theorem}[Amplitude and cone contraction through an era]
\label{thm:era-output}
The constants in Theorem~\ref{thm:era-bounded-phase} can
be chosen so that, for each $J\geq20$, the same domain
\eqref{eq:era-phase-domain} also has the following
properties. The maps $\mathcal Y_m$ and $\kappa_m^+$
are locally $C^1$, their small output walls are positive,
and
\begin{equation}
 U_m^+(X)+W_m^+(X)\leq Cb_0^{19/10},\qquad
 Cb_0^{7/24}<\tfrac12.
 \label{eq:era-output-amplitude}
\end{equation}
For every normalized radial cone direction $v$ at $X$,
put $p=D\kappa_m^+(X)[v]$. Then
\begin{equation}
 \begin{gathered}
 p<0,\\
 \max\left\{
  \frac{|DU_m^+(X)[v]|}{\sqrt{U_m^+(X)}\,|p|},
  \frac{|DW_m^+(X)[v]|}{\sqrt{W_m^+(X)}\,|p|}
 \right\}\leq Cb_0^{7/24}.
 \end{gathered}
 \label{eq:era-output-cone}
\end{equation}
The constants are independent of $m$ and of the ratio
of the two input walls.
\end{theorem}

\begin{proof}
Intersect the allowed ranges of $\eta$ in the bounded
phase and terminal cone estimates. For fixed $\eta,J$,
let $K$ be the core itinerary constant, $A$ the constant
of Corollary~\ref{cor:terminal-natural-cone}, and $B$
the constant of Proposition~\ref{prop:terminal-amplitude}.
Choose $C\geq K+A+B$ also large enough for
Theorem~\ref{thm:era-bounded-phase}. Choose $\varepsilon$
below all the corresponding amplitude thresholds and
so small that
\begin{equation}
 C\varepsilon^{7/24}<\tfrac12.
 \label{eq:era-output-threshold}
\end{equation}

For $Z=\mathcal H_m(X)=(R,U,W)$, set $b=U+W$ and
$\alpha=(R-2)/2$. The core itinerary and the domain give
\[
 0<b\leq b_0,\qquad 3\beta/4<\alpha<1-3\beta/4,
 \qquad b\leq\varepsilon(\beta/2)^{2J}
                         \leq\varepsilon\alpha^{2J}.
\]
Thus both terminal estimates apply at $Z$.
The terminal amplitude is at most $Bb^{19/10}$, which
is at most $Cb_0^{19/10}$. The actual terminal state
and radius are locally $C^2$ at $Z$, so their compositions
with $\mathcal H_m$ are locally $C^1$ at $X$.
Positivity is inherited from the terminal return.
Also $b_0\leq\varepsilon$, and hence
\eqref{eq:era-output-threshold} gives the second
inequality in~\eqref{eq:era-output-amplitude}.

To compare the cones, put $d=D\mathcal H_m(X)[v]$.
The core itinerary gives $s=d_r>0$ and a normalized
cone vector $\widehat d=d/s$ at $Z$. If
$p_t=D\kappa(Z)[\widehat d]$, then the terminal cone
estimate gives $p_t<0$ and
\[
 \frac{|D\mathcal Y_U(Z)[\widehat d]|}
      {\sqrt{\mathcal Y_U(Z)}\,|p_t|}
 \leq Ab^{7/24},\qquad
 \frac{|D\mathcal Y_W(Z)[\widehat d]|}
      {\sqrt{\mathcal Y_W(Z)}\,|p_t|}
 \leq Ab^{7/24}.
\]
By the chain rule, $p=sp_t<0$ and each output wall
derivative is $s$ times its terminal derivative in
direction $\widehat d$. This positive factor cancels
from each ratio. Finally $Ab^{7/24}\leq Cb_0^{7/24}$,
which proves~\eqref{eq:era-output-cone}.
\end{proof}

In particular, along a radial graph satisfying the input
cone bound, the output radius has negative derivative.
When the image is parametrized locally by that radius,
its two wall slopes satisfy the same square-root bounds
with a factor at most $Cb_0^{7/24}<1/2$. Thus the
class of graphs used to control the phase is preserved
with a strict margin at the next entrance.

\subsection{A common interval for the era branches}
\label{sec:era-intervals}

The local inverse in Corollary~\ref{cor:era-graph-inverse}
becomes an interval branch once the initial radius runs
across a prescribed era. The phase error controls its
two endpoints, while the positive derivative ensures
uniqueness throughout. These facts give a common output
interval for every radial graph in the same amplitude
range.

\begin{theorem}[The interval inverse]
\label{thm:era-interval-inverse}
Choose $\eta,J,\varepsilon,C$ as in
Theorem~\ref{thm:era-bounded-phase}. Let $m\in\N$,
$0<\beta<1/4$, and set
\begin{equation}
 a_-=2(m+1+\beta),\qquad
 a_+=2(m+2-\beta),\qquad I_m=[a_-,a_+].
 \label{eq:era-branch-radius-interval}
\end{equation}
Suppose $B>0$ satisfies
\begin{equation}
 Ba_+\leq\varepsilon,\qquad
 B\leq\varepsilon(\beta/2)^{2J},\qquad
 CB<\beta/4.
 \label{eq:era-interval-budget}
\end{equation}
Let $U,W$ be $C^1$ on a neighborhood of $I_m$ and
assume, for every $r\in I_m$,
\begin{equation}
 U(r),W(r)>0,\qquad U(r)+W(r)\leq B,\qquad
 |U'(r)|\leq\sqrt{U(r)},\quad
 |W'(r)|\leq\sqrt{W(r)}.
 \label{eq:era-interval-graphs}
\end{equation}
Write $\gamma(r)=(r,U(r),W(r))$ and
$\varphi=P_m\circ\gamma$. Then $\varphi$ is strictly
increasing on $I_m$, with
\begin{equation}
 \varphi(a_-)<2\beta,\qquad
 1-2\beta<\varphi(a_+).
 \label{eq:era-interval-endpoints}
\end{equation}
Its inverse $g$ on $\varphi(I_m)$ satisfies
$g(\varphi(r))=r$ for every $r\in I_m$.
For every $y\in[2\beta,1-2\beta]$, one has
\begin{equation}
 a_-<g(y)<a_+,\qquad \varphi(g(y))=y,
 \label{eq:era-interval-inverse-identities}
\end{equation}
and $g(y)$ is the unique radius in $I_m$ with this phase.
The inverse is $C^1$ near each such $y$, including the
endpoints of the retained interval, and
\begin{gather}
 g'(y)=\frac1{\varphi'(g(y))}>0,\notag\\
 \left|\frac{g(y)}2-(m+1+y)\right|\leq CB,
 \qquad \left|\log\frac{g'(y)}2\right|\leq C\sqrt B.
 \label{eq:era-interval-inverse-estimates}
\end{gather}
\end{theorem}

\begin{proof}
For $r\in I_m$, one has $0<r\leq a_+$ and hence
$Br\leq Ba_+\leq\varepsilon$. In particular,
\[
 0<U(r),W(r)\leq B\leq\varepsilon/r.
\]
The other conditions of~\eqref{eq:era-phase-domain}
follow from~\eqref{eq:era-interval-budget} and
\eqref{eq:era-interval-graphs}. Thus the actual era
phase is defined along the whole graph. By
Theorem~\ref{thm:era-bounded-phase} and the chain rule,
it is locally $C^1$ at every $r\in I_m$ and satisfies
\begin{gather}
 \left|\varphi(r)-\left(\frac r2-(m+1)\right)\right|
       \leq CB,\notag\\
 \varphi'(r)>0,\qquad
 |\log(2\varphi'(r))|\leq C\sqrt B.
 \label{eq:era-interval-pointwise}
\end{gather}

The mean value theorem makes $\varphi$ strictly increasing
on $I_m$. Continuity gives
\[
 \varphi(I_m)=[\varphi(a_-),\varphi(a_+)],
\]
so there is a unique inverse on this image. At the two
endpoints, the first bound
in~\eqref{eq:era-interval-pointwise} gives
\[
 \varphi(a_-)\leq\beta+CB<\tfrac54\beta<2\beta,
 \qquad
 \varphi(a_+)\geq1-\beta-CB
                    >1-\tfrac54\beta>1-2\beta.
\]
This proves~\eqref{eq:era-interval-endpoints} and places
the entire closed interval $[2\beta,1-2\beta]$ strictly
inside the open image
$(\varphi(a_-),\varphi(a_+))$.
Strict monotonicity then gives
\eqref{eq:era-interval-inverse-identities} and uniqueness.

For the ordinary differentiability assertion, fix such
a $y$ and put $r=g(y)$. Since $r\in(a_-,a_+)$ and
$\varphi'(r)>0$, the inverse function theorem supplies
a $C^1$ local inverse $j$ near $y$. By continuity,
shrink its neighborhood so that its values remain in
$(a_-,a_+)$ and its arguments remain in
$(\varphi(a_-),\varphi(a_+))$. Both $j$ and $g$ then
invert $\varphi$ inside $I_m$, where it is injective.
Hence $j=g$ on this ordinary open neighborhood of $y$,
and $g'(y)=1/\varphi'(g(y))>0$.
This argument also applies when $y=2\beta$ or
$y=1-2\beta$ because both endpoints lie in the open image.

Finally apply~\eqref{eq:era-interval-pointwise} at $r=g(y)$.
The value estimate follows from $\varphi(g(y))=y$ and
\[
 \frac{g(y)}2-(m+1+y)
   =-\left[y-\left(\frac{g(y)}2-(m+1)\right)\right].
\]
For the derivative, the reciprocal identity gives
\[
 \log\frac{g'(y)}2=-\log(2\varphi'(g(y))),
\]
which proves the last bound.
\end{proof}

The retained interval depends only on $\beta$.
The input radius interval depends on the era length,
but the inverse error and logarithmic derivative bounds
depend only on the common amplitude $B$.
Together with Theorem~\ref{thm:era-output}, this prepares
the choice of a phase margin and an amplitude scale
that can be propagated from one era to the next.

\subsection{Retained phases and inverse branches}
\label{sec:era-branches}

The amplitude now determines how much of the phase interval
we retain. Smaller walls permit both a smaller margin at
the ends of an era and a larger number of possible era
lengths. We choose these two restrictions together, so
that the length omitted from the initial phase interval
is controlled by the same margin.

Fix $0<\eta\leq\delta$ and $J\geq20$ in the common
parameter range of Theorems~\ref{thm:era-output}
and~\ref{thm:era-interval-inverse}. Choose
\begin{equation}
 0<\sigma<\frac1{2J},\qquad
 \beta=B^\sigma,\qquad N=\lfloor1/\beta\rfloor.
 \label{eq:era-margin-choice}
\end{equation}
The retained digits will be $1,\ldots,N$, corresponding
to $m=0,\ldots,N-1$ reflections.

\begin{lemma}
\label{lem:era-parameter-choice}
For every $\varepsilon>0$ and $C\geq0$, there is
$B_*\in(0,1)$ such that $0<B\leq B_*$ implies
\begin{gather}
 0<\beta<\frac1{160},\qquad
 B\leq\varepsilon(\beta/2)^{2J},\qquad
 CB<\beta/4,\notag\\
 B\,2(m+2-\beta)\leq\varepsilon
 \quad\hbox{whenever }m+1\leq1/\beta.
 \label{eq:era-parameter-bounds}
\end{gather}
In particular, the last inequality holds for every
$0\leq m<N$.
\end{lemma}

\begin{proof}
All the powers of $B$ in
\begin{equation*}
 4B^{1-\sigma}<\varepsilon,\qquad
 2^{2J}B^{1-2J\sigma}<\varepsilon,\qquad
 4CB^{1-\sigma}<1,\qquad B^\sigma<1/160
\end{equation*}
have positive exponents. They therefore hold below one
positive threshold, which we may take smaller than one.
The identities
\[
 B=B^{1-\sigma}\beta
   =B^{1-2J\sigma}\beta^{2J}
\]
give the terminal smallness and phase margin
in~\eqref{eq:era-parameter-bounds}.
If $(m+1)\beta\leq1$ and $0<\beta<1$, then
\[
 \beta\,2(m+2-\beta)
   =2\bigl((m+1)\beta+\beta-\beta^2\bigr)\leq4.
\]
Multiplication by $B^{1-\sigma}$ proves the radius
condition. Finally $m<N$ implies
$m+1\leq N\leq1/\beta$.
\end{proof}

We shall use graphs defined on every radius $r>2$.
Call
\[
 \Gamma(r)=(r,U(r),W(r))
\]
\emph{admissible at amplitude $B$} if $U,W$ are $C^1$
on $(2,\infty)$ and, throughout that interval,
\begin{equation}
 U,W>0,\qquad U+W\leq B,\qquad
 |U'|\leq\sqrt U,\quad |W'|\leq\sqrt W.
 \label{eq:admissible-era-graph}
\end{equation}
Lemma~\ref{lem:era-parameter-choice} places each
restriction of such a graph to $I_m$ in the domain of
Theorem~\ref{thm:era-interval-inverse}, for $m<N$.

For the moment, let $m,\beta,B$ and the graph satisfy
the hypotheses of Theorem~\ref{thm:era-interval-inverse}.
Write $\zeta_m$ for the radius inverse constructed there,
and put
\begin{equation}
 K_\beta=[2\beta,1-2\beta],\qquad
 h_m(y)=\frac2{\zeta_m(y)},\qquad
 \varphi_m=P_m\circ\Gamma.
 \label{eq:physical-inverse-branch}
\end{equation}
Thus $h_m$ maps the next entrance phase $y$ to the
initial phase $x=2/r$. Recall $g_n(y)=1/(n+y)$.

\begin{proposition}
\label{prop:era-gauss-branch}
The map $h_m$ is strictly decreasing on $K_\beta$.
For every $y\in K_\beta$, it is $C^1$ near $y$ and
\begin{gather}
 \frac1{m+2}<h_m(y)<\frac1{m+1},\qquad
 \varphi_m(2/h_m(y))=y,\qquad h_m'(y)<0,\notag\\
 |h_m(y)-g_{m+1}(y)|\leq\frac{CB}{(m+1)^2},\qquad
 \left|\log\frac{|h_m'(y)|}{|g_{m+1}'(y)|}\right|
       \leq5C\sqrt B.
 \label{eq:era-gauss-branch-estimates}
\end{gather}
Here $C$ is the constant in
Theorem~\ref{thm:era-interval-inverse}.
\end{proposition}

\begin{proof}
Set $n=m+1$ and $q(y)=\zeta_m(y)/2$. The interval
inverse gives
\begin{equation}
 n<q(y)<n+1,\qquad q'(y)>0,\qquad
 |q(y)-(n+y)|\leq E,\qquad |\log q'(y)|\leq D,
 \label{eq:era-half-radius-inverse}
\end{equation}
where $E=CB$ and $D=C\sqrt B$. In particular,
$h_m=1/q$ is locally $C^1$ and
\[
 h_m'(y)=-\frac{q'(y)}{q(y)^2}<0.
\]
Its range and its inverse identity follow from
\eqref{eq:era-half-radius-inverse} and
$2/h_m(y)=\zeta_m(y)$. The mean value theorem proves
strict decrease on the whole interval.

Since $q(y)\geq n\geq1$ and $y\geq0$,
\[
 |h_m(y)-g_n(y)|
 =\frac{|q(y)-(n+y)|}{q(y)(n+y)}
 \leq\frac E{n^2}.
\]
For the derivatives, the exact ratio is
\begin{equation}
 \frac{|h_m'(y)|}{|g_n'(y)|}
       =q'(y)\left(\frac{n+y}{q(y)}\right)^2.
 \label{eq:era-reciprocal-derivative}
\end{equation}
The positive factor $t=(n+y)/q(y)$ satisfies
$|t-1|\leq E/q(y)\leq E$. The phase margin gives
$E<\beta/4<1/4$; hence
$1-1/t\leq\log t\leq t-1$ implies $|\log t|\leq2E$.
Taking logarithms in~\eqref{eq:era-reciprocal-derivative}
therefore yields an error at most $D+4E$.
The input conditions imply $B\leq\varepsilon\leq10^{-4}$,
so $B\leq\sqrt B$ and $D+4E\leq5C\sqrt B$.
\end{proof}

For an admissible graph and the choices
\eqref{eq:era-margin-choice}, define its retained phases by
\begin{equation}
 \mathcal V_\Gamma(B)
   =\bigcup_{m=0}^{N-1}
       \bigl(h_m(1-2\beta),h_m(2\beta)\bigr).
 \label{eq:era-retained-phases}
\end{equation}
These are exactly the images of the open interval
$(2\beta,1-2\beta)$ under the retained inverse branches.

\begin{theorem}
\label{thm:era-retained-phases}
There are $C\geq1$ and $B_*\in(0,1)$, depending only
on $\eta,J,\sigma$, such that every graph admissible at
$0<B\leq B_*$ has the following properties.
One has $0<\beta<1/160$, and each $m<N$ admits the
inverse branch and all the estimates of
Proposition~\ref{prop:era-gauss-branch}.
Its closed image is
\begin{equation}
 h_m(K_\beta)
   =[h_m(1-2\beta),h_m(2\beta)].
 \label{eq:era-closed-branch-image}
\end{equation}
The open branch images are pairwise disjoint, and
\begin{equation}
 \lambda\bigl((0,1)\setminus\mathcal V_\Gamma(B)\bigr)
       \leq10B^\sigma.
 \label{eq:era-one-step-loss}
\end{equation}
The omitted set is Borel.
\end{theorem}

\begin{proof}
Choose $\varepsilon,C$ for the interval inverse and use
Lemma~\ref{lem:era-parameter-choice} to fix $B_*$.
Every $I_m$, $m<N$, lies in $(2,\infty)$, and the
admissible graph obeys all the required bounds there.
Proposition~\ref{prop:era-gauss-branch} therefore applies
with the same constants. Continuity and strict decrease
give both the closed image~\eqref{eq:era-closed-branch-image}
and its open-interval version.

Put $L_m=h_m(2\beta)$, $R_m=h_m(1-2\beta)$.
Each interval $(R_m,L_m)$ lies inside
$(1/(m+2),1/(m+1))$, so these intervals are disjoint
subsets of $(0,1)$. Their union is open.
It remains to estimate its total length.
For $n=m+1$, the elementary difference formula gives
\[
 |g_n(s)-g_n(t)|\leq\frac{|s-t|}{n^2},
 \qquad s,t\geq0.
\]
Apply this at $(s,t)=(2\beta,0)$ and
$(1-2\beta,1)$, and add the two endpoint errors from
\eqref{eq:era-gauss-branch-estimates}. With $E=CB$,
\begin{equation}
 L_m-R_m\geq
 \frac1{m+1}-\frac1{m+2}
       -\frac{4\beta+2E}{(m+1)^2}.
 \label{eq:era-branch-length}
\end{equation}
The sums in this inequality satisfy
\[
 \sum_{m=0}^{N-1}
    \left(\frac1{m+1}-\frac1{m+2}\right)
       =1-\frac1{N+1},\qquad
 \sum_{m=0}^{N-1}\frac1{(m+1)^2}\leq2.
\]
For the second bound, sum
$n^{-2}\leq2(n^{-1}-(n+1)^{-1})$ over $1\leq n\leq N$.
Disjointness and~\eqref{eq:era-branch-length} now give
\begin{equation*}
 \lambda\bigl((0,1)\setminus\mathcal V_\Gamma(B)\bigr)
       \leq\frac1{N+1}+8\beta+4E.
\end{equation*}
Since $N=\lfloor1/\beta\rfloor$, one has
$1/(N+1)<\beta$. Also $E<\beta/4$.
The right-hand side is therefore less than $10\beta$,
which proves~\eqref{eq:era-one-step-loss}.
\end{proof}

The estimate includes the tail of digits larger than $N$
and the gaps at both ends of every retained digit interval.
It uses only the branch endpoints; logarithmic derivative
control is reserved for the distortion of successive
compositions.

\subsection{Successor graphs}
\label{sec:era-successors}

The image of a retained era is a radial graph over a
closed interval of next radii. To repeat the same
construction, we extend its two small walls to all
radii while preserving their positivity and slope bounds.
The superlinear amplitude estimate leaves enough room
for this extension.

The cone inequality becomes especially simple after
taking square roots: $|U'|\leq\theta\sqrt U$ is equivalent
to $|(\sqrt U)'|\leq\theta/2$ when $U>0$.
This gives an explicit extension with a controlled
amplitude increase.

\begin{lemma}
\label{lem:positive-amplitude-extension}
Let $l<r$ and $0\leq\theta\leq1$. Suppose $u,w$ are
positive $C^1$ functions on $[l,r]$, with continuous
one-sided derivatives at its endpoints, and
\begin{equation}
 u+w\leq A,\qquad |u'|\leq\theta\sqrt u,\qquad
 |w'|\leq\theta\sqrt w.
 \label{eq:amplitude-extension-inputs}
\end{equation}
They admit positive $C^1$ extensions $\widetilde u,
\widetilde w$ to $\R$, agreeing with both values and
derivatives on $[l,r]$, such that
\begin{equation}
 \widetilde u+\widetilde w\leq\frac{25}{16}A,\qquad
 |\widetilde u'|\leq\theta\sqrt{\widetilde u},\qquad
 |\widetilde w'|\leq\theta\sqrt{\widetilde w}.
 \label{eq:amplitude-extension-bounds}
\end{equation}
\end{lemma}

\begin{proof}
Define
\[
 c(t)=\max(1-t,0),\qquad H(t)=\int_0^t c(s)\dd s.
\]
The function $H$ is $C^1$, with $H'=c$ and $H(0)=0$.
For $t\geq0$,
\[
 H(t)=
 \begin{cases}
  t-t^2/2,&0\leq t\leq1,\\
  1/2,&t\geq1,
 \end{cases}
 \qquad 0\leq H(t)\leq\tfrac12,\quad0\leq c(t)\leq1.
\]
Given an endpoint value $s>0$, a derivative $d$, and
an outward orientation $e\in\{-1,1\}$, put
\begin{equation}
 E_{s,d,e}(x)=s+eds\,H(ex/s).
 \label{eq:root-extension-formula}
\end{equation}
Here $x$ is the signed displacement from the endpoint,
so $ex\geq0$ on the exterior half-line. Direct
differentiation gives
\begin{equation}
 E_{s,d,e}(0)=s,\qquad
 E_{s,d,e}'(x)=d\,c(ex/s),\qquad E_{s,d,e}'(0)=d.
 \label{eq:root-extension-derivative}
\end{equation}
If $|d|\leq\theta/2$, then on this half-line
\begin{equation}
 (1-\theta/4)s\leq E_{s,d,e}(x)
       \leq(1+\theta/4)s,\qquad
 |E_{s,d,e}'(x)|\leq\theta/2.
 \label{eq:root-extension-size}
\end{equation}
Indeed, $|edsH(ex/s)|\leq\theta s/4$.
The lower bound is positive because $\theta\leq1$.

Apply this construction to $f=\sqrt u$.
On $[l,r]$ its derivative is the continuous function
$f'=u'/(2\sqrt u)$, whose absolute value is at most
$\theta/2$. Set
\begin{equation}
 \widetilde f(t)=
 \begin{cases}
 E_{f(l),f'(l),-1}(t-l),&t<l,\\
 f(t),&l\leq t\leq r,\\
 E_{f(r),f'(r),1}(t-r),&r<t.
 \end{cases}
 \label{eq:root-curve-extension}
\end{equation}
The values and one-sided derivatives agree at both
joining points by~\eqref{eq:root-extension-derivative}.
The derivative is continuous there, since $c$ is
continuous and $c(0)=1$. Thus $\widetilde f$ is positive
and $C^1$ on $\R$, with $|\widetilde f'|\leq\theta/2$.
Use the same formula for $g=\sqrt w$, obtaining
$\widetilde g$.

Define $\widetilde u=\widetilde f^2$ and
$\widetilde w=\widetilde g^2$. Squaring preserves their
values on $[l,r]$, and
$2f f'=u'$, $2g g'=w'$ there, including at the endpoints.
Everywhere on $\R$,
\[
 |\widetilde u'|
    =2\widetilde f|\widetilde f'|
       \leq\theta\widetilde f
       =\theta\sqrt{\widetilde u},
\]
and the same holds for $\widetilde w$.
On each exterior half-line, the two upper bounds
in~\eqref{eq:root-extension-size} refer to the same
endpoint. Therefore
\[
 \widetilde u+\widetilde w
       \leq(1+\theta/4)^2 A\leq\frac{25}{16}A.
\]
On $[l,r]$ the original bound is stronger.
\end{proof}

Use the input interval $I_m=[a_-,a_+]$ of
\eqref{eq:era-branch-radius-interval}. Along its graph,
write
\begin{equation}
 k(r)=\kappa_m^+(\Gamma(r)),\qquad
 u_0(r)=U_m^+(\Gamma(r)),\qquad
 w_0(r)=W_m^+(\Gamma(r)).
 \label{eq:era-output-curve}
\end{equation}
The next bounded phase is $\varphi_m(r)=2/k(r)$.
The retained phase interval corresponds to
\begin{equation}
 L_\beta=[l_\beta,r_\beta],\qquad
 l_\beta=\frac2{1-2\beta},\qquad r_\beta=\frac1\beta
 \label{eq:era-output-radius-window}
\end{equation}
in the next radius. Let $\xi_m$ be the inverse of $k$
on its full interval image, and reparametrize the two
wall functions there by
\begin{equation}
 u(t)=u_0(\xi_m(t)),\qquad
 w(t)=w_0(\xi_m(t)).
 \label{eq:era-radius-amplitudes}
\end{equation}
The next proposition verifies these definitions on the
whole interval needed for the retained phases.

\begin{proposition}
\label{prop:era-amplitude-extension}
For $J\geq20$, the constants $\varepsilon,C$ in the
interval and output estimates can be chosen so that
every graph satisfying
\eqref{eq:era-interval-budget}--\eqref{eq:era-interval-graphs}
has positive $C^1$ extensions $U^+,W^+$ of the
functions~\eqref{eq:era-radius-amplitudes} on $L_\beta$
to all of $\R$. These extensions are given by the
construction in Lemma~\ref{lem:positive-amplitude-extension}.
With $\theta=CB^{7/24}<1/2$, they satisfy
\begin{equation}
 U^++W^+\leq B^{4/3},\qquad
 |(U^+)'|\leq\theta\sqrt{U^+},\qquad
 |(W^+)'|\leq\theta\sqrt{W^+}.
 \label{eq:era-successor-bounds}
\end{equation}
For every $y\in K_\beta$,
\begin{gather}
 k(\zeta_m(y))=2/y,\qquad
 U^+(2/y)=u_0(\zeta_m(y)),\quad
 W^+(2/y)=w_0(\zeta_m(y)),\notag\\
 (U^+)'(2/y)=\frac{u_0'(\zeta_m(y))}{k'(\zeta_m(y))},
 \qquad
 (W^+)'(2/y)=\frac{w_0'(\zeta_m(y))}{k'(\zeta_m(y))}.
 \label{eq:era-successor-match}
\end{gather}
\end{proposition}

\begin{proof}
Take common constants for
Theorems~\ref{thm:era-output} and~\ref{thm:era-interval-inverse},
enlarging $C$ if necessary. Shrink $\varepsilon$ so that
\begin{equation*}
 C\varepsilon^{7/24}<\tfrac12,\qquad
 \frac{25}{16}C\varepsilon^{17/30}\leq1.
\end{equation*}
The hypotheses imply $B\leq\varepsilon$. At every
$r\in I_m$, the graph tangent is a normalized radial
cone vector. The chain rule and
Theorem~\ref{thm:era-output} therefore give
\begin{gather*}
 k'(r)<0,\qquad u_0(r),w_0(r)>0,\qquad
 u_0(r)+w_0(r)\leq CB^{19/10},\\
 |u_0'(r)|\leq\theta\sqrt{u_0(r)}\,|k'(r)|,\qquad
 |w_0'(r)|\leq\theta\sqrt{w_0(r)}\,|k'(r)|.
\end{gather*}
All three functions are locally $C^1$ on $I_m$.
The function $k$ is positive there, and is strictly
decreasing by the mean value theorem. Consequently it
has an inverse $\xi_m$ on $[k(a_+),k(a_-)]$.

The strict phase endpoint bounds
\eqref{eq:era-interval-endpoints}, together with
$\varphi_m=2/k$, give
\begin{equation*}
 k(a_+)<l_\beta<r_\beta<k(a_-).
\end{equation*}
The middle inequality follows from $\beta<1/4$.
In particular, $L_\beta$ lies strictly inside the image
of $k$. At every point of this window, its interval
inverse agrees near that point with the ordinary local
inverse, by injectivity of $k$. Thus $\xi_m$ is $C^1$
near $L_\beta$ and
\[
 \xi_m'(t)=\frac1{k'(\xi_m(t))}.
\]
The functions in~\eqref{eq:era-radius-amplitudes} are
positive and $C^1$ there, with
\begin{gather}
 u'(t)=\frac{u_0'(\xi_m(t))}{k'(\xi_m(t))},\qquad
 w'(t)=\frac{w_0'(\xi_m(t))}{k'(\xi_m(t))},\notag\\
 u(t)+w(t)\leq CB^{19/10},\qquad
 |u'(t)|\leq\theta\sqrt{u(t)},\quad
 |w'(t)|\leq\theta\sqrt{w(t)}.
 \label{eq:era-reparametrized-bounds}
\end{gather}
Their derivatives are continuous through the endpoints
of the window.

Apply Lemma~\ref{lem:positive-amplitude-extension} on
$L_\beta$, with $A=CB^{19/10}$, to define $U^+,W^+$.
It preserves the cone constant $\theta$ and gives
\[
 U^++W^+\leq\frac{25}{16}CB^{19/10}
   =\left(\frac{25}{16}CB^{17/30}\right)B^{4/3}
   \leq B^{4/3}.
\]
This proves~\eqref{eq:era-successor-bounds}.

Finally, $\varphi_m(\zeta_m(y))=y>0$ gives
$k(\zeta_m(y))=2/y$, and $y\in K_\beta$ implies
$2/y\in L_\beta$. Uniqueness of the radius inverse
then gives $\xi_m(2/y)=\zeta_m(y)$.
The extension preserves both values and derivatives
on the closed window, so
\eqref{eq:era-reparametrized-bounds} yields all the
identities in~\eqref{eq:era-successor-match}.
\end{proof}

We can now combine the retained phase intervals with
the successor graphs. The parameters $\eta,J,\sigma$
remain fixed as in~\eqref{eq:era-margin-choice}.

\begin{theorem}
\label{thm:era-curve-step}
There are $C\geq1$ and $B_*\in(0,1)$ such that every
graph $\Gamma$ admissible at amplitude $0<B\leq B_*$
has the following properties. Set $\beta=B^\sigma$ and
$N=\lfloor1/\beta\rfloor$. The retained inverse branches
$h_m$, $0\leq m<N$, satisfy
\eqref{eq:era-gauss-branch-estimates}; their open images
are disjoint and omit length at most $10B^\sigma$
from $(0,1)$.

For each such $m$ there is a successor graph
\[
 \Gamma_m^+(t)=(t,\widehat U_m(t),\widehat W_m(t))
\]
admissible at amplitude $B^{4/3}$, defined by the
extension in Proposition~\ref{prop:era-amplitude-extension}.
For $y\in K_\beta$, the actual era segment starting
at $\Gamma(2/h_m(y))$ has next core entrance
$\Gamma_m^+(2/y)$ in core coordinates.
It consists of $m+1$ successive cores, $m$ reflections,
and the following terminal connection. The two output
wall derivatives also satisfy
\eqref{eq:era-successor-match}.
\end{theorem}

\begin{proof}
Take the constants of Theorem~\ref{thm:era-retained-phases}
and Proposition~\ref{prop:era-amplitude-extension},
and enlarge $C$ to dominate both. Apply
Lemma~\ref{lem:era-parameter-choice} to the latter
proposition's input constants. Intersect the resulting
amplitude threshold with that of the retained-phase
theorem. All choices are independent of the graph and
of $m<N$.

The retained-phase theorem gives the branches,
disjointness, and omitted-length estimate. For each
branch, the parameter lemma verifies the interval
conditions for the extension proposition. Its positive
global extensions satisfy
$\widehat U_m+\widehat W_m\leq B^{4/3}$ and the square-root slope
bounds with a coefficient smaller than $1/2$.
They therefore define an admissible successor graph.
Since $2/h_m(y)=\zeta_m(y)$, the value and derivative
identities~\eqref{eq:era-successor-match} identify this
graph with the actual output for every retained $y$.
The count and order of the intervening events are those
of Theorem~\ref{thm:era-bounded-phase}.
\end{proof}

The successor graph agrees with the actual era image
over $L_\beta$. Its extension supplies a common radius
domain for choosing the following branches. The
intersections in~\eqref{eq:actual-compositions} retain
only the parts that are images of the preceding actual
segments.

\subsection{The selected return on the space of entrance states}
\label{sec:era-selected-return}

The estimates along a single graph will ultimately be integrated over
families of initial data. For this purpose the statistical set must be
defined on the space of entrance states, so that its intersections with
different graphs describe the same condition. We first express the
branch selection in these coordinates. The only additional coordinate
is an upper bound for the transverse amplitude.

Fix $\eta,J,\sigma$ in the range of
Theorem~\ref{thm:era-curve-step}. Let $B_{\mathrm{cap}}\in(0,1)$ be a
sufficiently small constant, to be chosen below. Write
$p=(b,X)=(b,r,u,w)\in\R\times\R^3$. For a positive integer $a$, define
the entrance set
\begin{equation}
 \begin{split}
 \mathcal U_a=\{(b,r,u,w):\;&0<b\leq B_{\mathrm{cap}},\quad
       a-1<\lfloor b^{-\sigma}\rfloor,\\
   &u,w>0,\quad u+w\leq b,\\
   &2(a+b^\sigma)\leq r\leq2(a+1-b^\sigma)\}.
 \end{split}
 \label{eq:era-selected-entrance}
\end{equation}
The index $a$ counts the cores in the return. In the notation of
\eqref{eq:era-output-coordinates}, put
\begin{align}
 \mathcal R_a(b,X)
   &=\bigl(b^{4/3},
       (\kappa_{a-1}^+(X),U_{a-1}^+(X),W_{a-1}^+(X))\bigr),\notag\\
 \mathcal V_a
   &=\{(b,X)\in\mathcal U_a:
       2b^\sigma<2/\kappa_{a-1}^+(X)<1-2b^\sigma\}.
 \label{eq:era-selected-return}
\end{align}
Only the restriction of $\mathcal R_a$ to $\mathcal V_a$ will be
iterated. The amplitude bound is updated by $b\mapsto b^{4/3}$, while
the other three coordinates are those of the actual next core
entrance.

\begin{proposition}
\label{prop:era-selected-borel}
The constant $B_{\mathrm{cap}}$ can be chosen so that all
$\mathcal U_a$ and $\mathcal V_a$ are Borel, the sets
$\mathcal V_a$ are pairwise disjoint, and
$\mathcal R_a:\mathcal V_a\to\R\times\R^3$ is Borel.
At every $(b,X)\in\mathcal U_a$, the three output coordinates in
\eqref{eq:era-selected-return} are $C^1$ functions of $X$ in an
ordinary neighborhood of $X$.
\end{proposition}

\begin{proof}
Choose the common constants $\varepsilon,C$ of the phase and output
estimates, and apply Lemma~\ref{lem:era-parameter-choice}.
For $(b,r,u,w)\in\mathcal U_a$, with $\beta=b^\sigma$, it gives
\[
 br\leq2b(a+1-\beta)\leq\varepsilon,\qquad
 u+w\leq b\leq\varepsilon(\beta/2)^{2J},\qquad
 C(u+w)\leq Cb<\beta/4.
\]
Here $a\leq\lfloor1/\beta\rfloor\leq1/\beta$.
Since $r>2$, each wall is at most $\varepsilon/r$.
Thus Theorems~\ref{thm:era-bounded-phase} and~\ref{thm:era-output}
apply at every point of $\mathcal U_a$, and give the asserted local
regularity and the actual return.

The inequalities in \eqref{eq:era-selected-entrance} are Borel
conditions: real powers are continuous for $b>0$, and the integer
part is a Borel function. On the Borel subspace $\mathcal U_a$, the
output state is continuous, by the local regularity just proved.
Its positive radius therefore gives a continuous output phase there.
The two strict phase inequalities define a Borel subset
$\mathcal V_a$ of $\mathcal U_a$, hence a Borel subset of the ambient
space. The same local regularity and continuity of $b^{4/3}$ make
the restricted return Borel.

Finally, two different indices cannot satisfy the radial inequalities
in \eqref{eq:era-selected-entrance} at the same point. If $a<c$,
then $c\geq a+1$ and
\[
 r/2\leq a+1-b^\sigma<c+b^\sigma\leq r/2,
\]
a contradiction. The entrance sets, and consequently their selected
subsets, are disjoint.
\end{proof}

The selection can be read equally from the actual return or from an
inverse branch. This equality will identify the histories in state
space with the cells used in the measure estimates.

\begin{lemma}
\label{lem:era-selection-image}
After decreasing $B_{\mathrm{cap}}$ if necessary, let
$0<B\leq B_{\mathrm{cap}}$ and let $\Gamma$ be admissible at amplitude
$B$. Set $\beta=B^\sigma$ and suppose
$a-1<\lfloor1/\beta\rfloor$. For $x\in(0,1)$,
\begin{equation}
 (B,\Gamma(2/x))\in\mathcal V_a
 \quad\Longleftrightarrow\quad
 x\in h_{a-1}\bigl((2\beta,1-2\beta)\bigr),
 \label{eq:era-selection-image}
\end{equation}
where $h_{a-1}$ is the branch of \eqref{eq:physical-inverse-branch}
for this graph.
\end{lemma}

\begin{proof}
Write $\phi=P_{a-1}\circ\Gamma$ and let $\zeta$ be its inverse from
Theorem~\ref{thm:era-interval-inverse}. If the state on the left is
selected, put $y=\phi(2/x)$. Then $y\in(2\beta,1-2\beta)$ and
$2/x$ belongs to the prescribed closed radial interval.
Uniqueness of the inverse on that interval gives
$\zeta(y)=2/x$, whence $h_{a-1}(y)=x$.

Conversely, if $x=h_{a-1}(y)$ with $2\beta<y<1-2\beta$, then
$2/x=\zeta(y)$ lies inside the radial interval and
$\phi(2/x)=y$. Admissibility of $\Gamma$ supplies the two positive
walls and their sum bound. These are precisely the entrance and
phase conditions in \eqref{eq:era-selected-return}.
\end{proof}

For a word $\mathbf a=(a_0,\ldots,a_{n-1})$, let
$\mathcal D_{\mathbf a}$ be the set of states on which these selected
returns can be made, and let $F_{\mathbf a}$ be their composition.
More precisely, set
\begin{align}
 \mathcal D_\varnothing&=\R\times\R^3,&
 F_\varnothing&=\mathrm{id},\notag\\
 \mathcal D_{\mathbf a a}
   &=\{p\in\mathcal D_{\mathbf a}:F_{\mathbf a}(p)\in\mathcal V_a\},
 &F_{\mathbf a a}&=\mathcal R_a\circ F_{\mathbf a}
       \quad\hbox{on }\mathcal D_{\mathbf a a}.
 \label{eq:era-forward-histories}
\end{align}
Thus every composition is evaluated only where the successive returns
are selected. For any two words $\mathbf a,\mathbf b$,
\begin{align}
 \mathcal D_{\mathbf a\mathbf b}
   &=\{p\in\mathcal D_{\mathbf a}:
                       F_{\mathbf a}(p)\in\mathcal D_{\mathbf b}\},
 \notag\\
 F_{\mathbf a\mathbf b}(p)
   &=F_{\mathbf b}(F_{\mathbf a}(p)).
 \label{eq:era-history-concatenation}
\end{align}
Both identities follow by induction on the second word. The first
coordinate of a composition of length $n$ is
\begin{equation}
 \bigl(F_{\mathbf a}(b,X)\bigr)_b=b^{(4/3)^n}
       \qquad ((b,X)\in\mathcal D_{\mathbf a},\ b\geq0).
 \label{eq:era-history-amplitude}
\end{equation}

Define the set of indefinitely continuing states by
\begin{equation}
 \mathcal S=\bigcap_{n\geq0}\ \bigcup_{|\mathbf a|=n}
                       \mathcal D_{\mathbf a}.
 \label{eq:era-state-survivors}
\end{equation}
The amplitude coordinate is part of this definition. In particular,
it specifies the increasingly small phase margins used in all later
returns.

\begin{proposition}
\label{prop:era-state-coding}
Every $\mathcal D_{\mathbf a}$ is Borel and
$F_{\mathbf a}:\mathcal D_{\mathbf a}\to\R\times\R^3$ is Borel.
The set $\mathcal S$ is Borel. Each $p\in\mathcal S$ has a unique
sequence of positive integers $\mathbf a(p)=(a_n(p))_{n\geq0}$ whose
prefix of length $n$ is an allowed history of $p$.
The following maps on $\mathcal S$ are Borel:
\[
 p\longmapsto\mathbf a(p),\qquad
 \chi(p)=c(\mathbf a(p)),\qquad
 p_n=F_{(a_0(p),\ldots,a_{n-1}(p))}(p),\qquad
 x_n(p)=\frac2{(p_n)_r}.
\]
They satisfy
\begin{equation}
 p_0=p,\qquad p_n\in\mathcal V_{a_n(p)},\qquad
 p_{n+1}=\mathcal R_{a_n(p)}(p_n).
 \label{eq:era-state-recurrence}
\end{equation}
If $p=(b,X)$, the first coordinate of $p_n$ is
$b^{(4/3)^n}$ and $0<x_n(p)<1$.
\end{proposition}

\begin{proof}
Suppose the Borel assertions hold for $\mathbf a$.
The inverse image of $\mathcal V_a$ under the restricted Borel map
$F_{\mathbf a}$ is Borel in $\mathcal D_{\mathbf a}$, hence in the
ambient space. On this inverse image $F_{\mathbf a}$ takes its
values in $\mathcal V_a$, so composition with the Borel restriction
of $\mathcal R_a$ proves the assertions for $\mathbf a a$.
Starting with the empty word proves the induction.
There are countably many finite words, so
\eqref{eq:era-state-survivors} is Borel.

Two allowed words of the same length must be equal. For nonempty
words, disjointness of the $\mathcal V_a$ gives equality of their
first digits; apply the same argument to the returned state and the
remaining words. A state in $\mathcal S$ has a word at every length,
and uniqueness makes these words compatible under truncation.
This defines $\mathbf a(p)$ and proves
\eqref{eq:era-state-recurrence}.

For a word $\mathbf b$ of length $n$, its prefix fiber is
\begin{equation}
 \{p\in\mathcal S:(a_0(p),\ldots,a_{n-1}(p))=\mathbf b\}
       =\mathcal S\cap\mathcal D_{\mathbf b}.
 \label{eq:era-state-prefix-fiber}
\end{equation}
In particular the fiber of the $n$th digit at $a$ is the countable
union of $\mathcal S\cap\mathcal D_{\mathbf b a}$ over
$|\mathbf b|=n$. This proves measurability of every digit and hence
of the sequence in the product of the discrete digit spaces.
The continued fraction coding map $c$ is Borel, so $\chi$ is Borel.

To prove measurability of $p_n$, extend each restricted map
$F_{\mathbf b}$ measurably to the ambient space, for example by a
constant off its Borel domain. The word of length $n$ is a Borel
map into a countable discrete space by
\eqref{eq:era-state-prefix-fiber}. Evaluating the corresponding
extension gives a Borel map, and on $\mathcal S$ its value is
$p_n$, independently of the extension. The amplitude identity follows
from \eqref{eq:era-history-amplitude}. Since
$p_n\in\mathcal V_{a_n(p)}$, its radius is greater than $2$.
Taking its reciprocal proves the last assertion and the Borelness
of $x_n$.
\end{proof}

Let $\mathcal B\subset\R$ be the common Gauss typical set in
\eqref{eq:cylinder-typical}. We shall use the single Borel set
\begin{equation}
 \mathcal S_{\mathrm{stat}}
     =\{p\in\mathcal S:\chi(p)\in\mathcal B\}.
 \label{eq:era-common-statistical-set}
\end{equation}
It depends on $\eta,J,\sigma,B_{\mathrm{cap}}$, but not on a
choice of initial graph. We now estimate its intersections with
all admissible graphs by identifying their finite histories.

\subsection{Iteration and statistics on entrance graphs}
\label{sec:era-tree-statistics}

The rapid decrease of the transverse amplitude makes the errors of
all later returns summable. The graphs constructed in
Section~\ref{sec:era-successors} let us apply the same return
estimate after every finite history. Their inverse branches then
fit the measure argument of Section~\ref{sec:coding-measure}.

Fix an admissible graph $\Gamma$ at amplitude $B$, where $B$ is
smaller than the thresholds of Theorem~\ref{thm:era-curve-step} and
Section~\ref{sec:era-selected-return}. Use the amplitude sequence
\eqref{eq:era-amplitude-sequence}, and put
\begin{equation}
 \beta_n=B_n^\sigma,\qquad N_n=\lfloor1/\beta_n\rfloor.
 \label{eq:era-tree-margins}
\end{equation}
Define $\Gamma_\varnothing=\Gamma$. If $|\mathbf a|=n$ and
$1\leq a\leq N_n$, let $\Gamma_{\mathbf a a}$ be the successor
graph for the branch with $a$ cores, as in
Theorem~\ref{thm:era-curve-step}. For the other digits take
\[
 \Gamma_{\mathbf a a}(r)
       =(r,B_{n+1}/2,B_{n+1}/2),\qquad r>2.
\]
The latter graphs are admissible at amplitude $B_{n+1}$; the
corresponding branches will have empty domains. Induction proves that
every $\Gamma_{\mathbf a}$ is admissible at amplitude $B_{|\mathbf a|}$.
Indeed $0<B_n\leq B<1$, so the same smallness threshold applies at
every depth.

For $|\mathbf a|=n$ define
\begin{equation}
 D_{\mathbf a,a}=
 \begin{cases}
 (2\beta_n,1-2\beta_n),&1\leq a\leq N_n,\\
 \varnothing,&a>N_n.
 \end{cases}
 \label{eq:era-tree-domains}
\end{equation}
On a nonempty domain, let $h_{\mathbf a,a}$ be the inverse phase
branch of $\Gamma_{\mathbf a}$ with $a$ cores. Empty domains
contribute no image or constraint. Theorem~\ref{thm:era-curve-step} gives,
for $y\in D_{\mathbf a,a}$,
\begin{align}
 |h_{\mathbf a,a}(y)-g_a(y)|&\leq CB_n/a^2\leq CB_n,\notag\\
 \left|\log\frac{|h_{\mathbf a,a}'(y)|}{|g_a'(y)|}\right|
       &\leq5C\sqrt{B_n}.
 \label{eq:era-tree-errors}
\end{align}
Each branch is $C^1$ with negative derivative, its image lies in
$(1/(a+1),1/a)$, and images with different digits are disjoint.
Thus these are branches of the kind considered in
Section~\ref{sec:coding-measure}, with root interval $(0,1)$.
Use $K_{\mathbf a},H_{\mathbf a},C_{\mathbf a}$ and $S$ for their
terminal domains, compositions, cells and surviving set, as defined
there.

The excluded terminal set $A_{\mathbf a}$ in
\eqref{eq:stopped-domain} is a subset of
$(0,1)\setminus\mathcal V_{\Gamma_{\mathbf a}}(B_n)$.
Indeed the union of the images of the nonempty domains in
\eqref{eq:era-tree-domains} is precisely the retained set
\eqref{eq:era-retained-phases} for $\Gamma_{\mathbf a}$.
Theorem~\ref{thm:era-retained-phases} therefore gives
\begin{equation}
 \lambda(A_{\mathbf a})\leq10B_{|\mathbf a|}^{\sigma}.
 \label{eq:era-tree-stopping}
\end{equation}
The intersections in \eqref{eq:actual-compositions} remain part of
this construction: a successor graph contributes only those points
whose entire preceding history lies in the actual branch domains.

For $x\in(0,1)$, set
\begin{equation}
 Z_{\mathbf a}(x)
       =\bigl(B_{|\mathbf a|},\Gamma_{\mathbf a}(2/x)\bigr).
 \label{eq:era-tree-state}
\end{equation}
The successor matching identities give the following two relations:
\begin{align}
 \mathcal R_a\bigl(Z_{\mathbf a}(h_{\mathbf a,a}(y))\bigr)
       &=Z_{\mathbf a a}(y)
                &&(y\in D_{\mathbf a,a}),\notag\\
 Z_{\mathbf a}(x)\in\mathcal V_a
       &\ \Longleftrightarrow\
          x\in h_{\mathbf a,a}(D_{\mathbf a,a})
                &&(x\in(0,1)).
 \label{eq:era-tree-one-step}
\end{align}
The first is Theorem~\ref{thm:era-curve-step}, including the identity
$B_{n+1}=B_n^{4/3}$ in the amplitude coordinate. For a retained digit,
the second is Lemma~\ref{lem:era-selection-image}. For an unretained
digit both sides are false, by the digit condition in
\eqref{eq:era-selected-entrance} and the empty branch domain.

\begin{proposition}
\label{prop:era-tree-realization}
For every finite word $\mathbf a$ and $y\in K_{\mathbf a}$,
\begin{equation}
 F_{\mathbf a}\bigl(Z_\varnothing(H_{\mathbf a}(y))\bigr)
       =Z_{\mathbf a}(y).
 \label{eq:era-tree-prefix-state}
\end{equation}
For $x\in(0,1)$,
\begin{align}
 Z_\varnothing(x)\in\mathcal D_{\mathbf a}
       &\ \Longleftrightarrow\ x\in C_{\mathbf a},\notag\\
 Z_\varnothing(x)\in\mathcal S
       &\ \Longleftrightarrow\ x\in S.
 \label{eq:era-tree-survival-identity}
\end{align}
On these corresponding surviving sets, the digits, continued fraction
codes and phases agree.
\end{proposition}

\begin{proof}
The prefix identity is immediate for the empty word. Suppose it
holds for $\mathbf a$. If $y\in K_{\mathbf a a}$, then
$y\in D_{\mathbf a,a}$ and
$h_{\mathbf a,a}(y)\in K_{\mathbf a}$. Since
$H_{\mathbf a a}=H_{\mathbf a}\circ h_{\mathbf a,a}$,
the induction hypothesis identifies the state after $\mathbf a$
with $Z_{\mathbf a}(h_{\mathbf a,a}(y))$.
The second identity in \eqref{eq:era-tree-one-step} says that this
state belongs to $\mathcal V_a$, so the next composition is defined.
The first identity then gives
\begin{align*}
 F_{\mathbf a a}
     \bigl(Z_\varnothing(H_{\mathbf a a}(y))\bigr)
 &=\mathcal R_a\bigl(Z_{\mathbf a}(h_{\mathbf a,a}(y))\bigr)\\
 &=Z_{\mathbf a a}(y).
\end{align*}

We prove the first equivalence in
\eqref{eq:era-tree-survival-identity} by the same induction.
It holds for the empty word. If
$Z_\varnothing(x)\in\mathcal D_{\mathbf a}$, the induction hypothesis
gives a unique $z\in K_{\mathbf a}$ with $H_{\mathbf a}(z)=x$.
The prefix identity then says
$F_{\mathbf a}(Z_\varnothing(x))=Z_{\mathbf a}(z)$.
The next digit $a$ is selected exactly when
$z\in h_{\mathbf a,a}(D_{\mathbf a,a})$.
Writing $z=h_{\mathbf a,a}(y)$, this is exactly the condition
$y\in K_{\mathbf a a}$ and
$x=H_{\mathbf a a}(y)$. This proves the equivalence for
$\mathbf a a$ in both directions. Taking the union at each depth
and then the intersection over depths gives the second equivalence.

Let $x\in S$ and put $p=Z_\varnothing(x)$. The unique allowed word
of length $n$ for $p$ is the word of the unique cell of depth $n$
containing $x$. Their digits and codes are therefore equal.
For that word $\mathbf a$, let $y_n(x)\in K_{\mathbf a}$ satisfy
$H_{\mathbf a}(y_n(x))=x$. Equation~\eqref{eq:era-tree-prefix-state}
gives
\[
 p_n=\bigl(B_n,\Gamma_{\mathbf a}(2/y_n(x))\bigr).
\]
Its radial coordinate is $2/y_n(x)>2$, so
$x_n(p)=2/(2/y_n(x))=y_n(x)$, as required.
\end{proof}

For fixed $B,\Gamma$, define
\begin{equation}
 G_{\Gamma,B}
   =\{x\in(0,1):(B,\Gamma(2/x))\in\mathcal S_{\mathrm{stat}}\}.
 \label{eq:era-curve-statistical-set}
\end{equation}
The equality of codes and surviving sets in
Proposition~\ref{prop:era-tree-realization} gives the exact identity
\begin{equation}
 G_{\Gamma,B}=\{x\in S:\psi(x)\in\mathcal B\}.
 \label{eq:era-typical-set-identity}
\end{equation}
Here $\psi$ is the code associated with the inverse branches, as in
Section~\ref{sec:coding-measure}. Thus the set on which the branch
measure argument gives statistics is the restriction of the same
Borel set of entrance states for every graph.

\begin{theorem}[Statistics on entrance graphs]
\label{thm:era-graph-statistics}
For the fixed parameters $\eta,J,\sigma$, there are constants
$0<B_*\leq B_{\mathrm{cap}}<1$ with the following properties.
The set $\mathcal S_{\mathrm{stat}}$ is Borel. For every
$0<B\leq B_*$ and every graph $\Gamma$ admissible at amplitude $B$,
$G_{\Gamma,B}$ is Borel,
\begin{equation}
 \lambda(G_{\Gamma,B})>\frac12,
 \qquad
 \lambda\bigl((I\cap(0,1))\setminus G_{\Gamma,B}\bigr)
       \leq\min\{\lambda(I),80B^\sigma\}
 \label{eq:era-graph-statistical-loss}
\end{equation}
for every Borel set $I\subset\R$.
For every $x\in G_{\Gamma,B}$, the selected returns starting at
$p=(B,\Gamma(2/x))$ continue indefinitely, and all six limits of
Theorem~\ref{thm:main} hold for their digits $a_n(p)$ and phases
$x_n(p)$.
\end{theorem}

\begin{proof}
First choose $B_{\mathrm{cap}}$ for
Proposition~\ref{prop:era-selected-borel} and
Lemma~\ref{lem:era-selection-image}. This fixes the Borel set
$\mathcal S_{\mathrm{stat}}$. Choose $B_*>0$ no greater than
$B_{\mathrm{cap}}$ and the graph iteration threshold, and small enough
that
\begin{equation*}
 B^\sigma<\frac1{160},\qquad
 10C\sqrt B+4CB^{4/3}\leq\log2
       \quad(0<B\leq B_*).
\end{equation*}
This is possible since all exponents are positive.
The geometric assumption $2J\sigma<1$, with $J\geq20$, implies
$0<\sigma<1/2$.

Equations~\eqref{eq:era-tree-errors} and
\eqref{eq:era-tree-stopping} are the hypotheses of
Corollary~\ref{cor:amplitude-statistics}, with exponent $\sigma$,
$C_v=C$ and $C_i=5C$. In particular,
\[
 \sum_{n\geq0}5C\sqrt{B_n}
       +2\sum_{n\geq1}CB_n
       \leq10C\sqrt B+4CB^{4/3}\leq\log2.
\]
The coding measure is bounded by $2\lambda|_{(0,1)}$, and the
total statistical loss is at most $80B^\sigma<1/2$.
Together with \eqref{eq:era-typical-set-identity}, these facts give
the Borel assertion and \eqref{eq:era-graph-statistical-loss}.

For $x\in G_{\Gamma,B}$, the same corollary gives all six limits
for the digits and phases of the inverse tree.
Proposition~\ref{prop:era-tree-realization} identifies them with
the actual selected digits and phases. It also supplies each finite
prefix of the sequence of returns.
\end{proof}

In particular the loss tends to zero with the initial amplitude,
uniformly over the admissible graph. The definition
\eqref{eq:era-common-statistical-set} retains the dependence on the
entrance state and its amplitude bound; this will allow the graph
estimates to be integrated over transverse families. Before doing so,
we relate the indefinitely continued returns to the original
normalized time and verify the ordering of their constituent events.

\subsection{Successive complete eras in the original time}
\label{sec:era-original-time}

The selected histories describe successive exact return states.
To interpret their digits as the lengths of complete eras, we now
follow the intervening events in the original normalized time $t$.
The finite return times add, with the axis frame changed at each
connection. For an infinite history these sums tend to infinity:
the shrinking transverse amplitude forces a positive, continuous
curvature product to tend to zero along the arrivals, which cannot
happen at a finite time.

Let $\mathcal N$ denote the inverse projective map in
\eqref{eq:projective-inverse}, and set
\[
 \mathcal E_\pm(X)=\mathcal N(\iota_\pm(X)).
\]
These are normalized states on the upward and downward core sections.
We retain $F,G,T_c,T_r,T_G$ from
Section~\ref{sec:era-accumulation}, and $T,\mathcal Y$ for the
terminal time and state from Section~\ref{sec:era-phase}.
All times in this subsection are measured in $t$.

For an input $X=(r,u,w)$ whose return has $m+1$ cores, define,
for $0\leq j\leq m$,
\begin{align}
 X_j&=G^j(X),& Z_j&=F(X_j),\notag\\
 s_j(X)&=\sum_{i=0}^{j-1}T_G(X_i),&
 e_j(X)&=s_j(X)+T_c(X_j),\notag\\
 \Theta_m(X)&=e_m(X)+T(Z_m).
 \label{eq:era-original-event-times}
\end{align}
Thus $s_j$ and $e_j$ are the entrance and exit times of the $j$th
core, measured from the first entrance. The total time $\Theta_m$
includes the terminal connection. Define also the next core coordinates
\begin{equation}
 X^+=(\kappa_m^+(X),U_m^+(X),W_m^+(X)).
 \label{eq:era-next-core-coordinates}
\end{equation}

\begin{proposition}
\label{prop:era-original-events}
The common thresholds can be chosen so that, whenever
$(b,X)\in\mathcal U_{m+1}$, the following statements hold.
All times in \eqref{eq:era-original-event-times} are defined,
$\Theta_m(X)>0$, and $\Theta_m$ is $C^1$ near $X$.
For $0\leq j\leq m$,
\begin{align}
 \mathcal E_+(X_j)
     &=\mathsf S^j\phi_{s_j(X)}\mathcal E_+(X),\notag\\
 \mathcal E_-(Z_j)
     &=\mathsf S^j\phi_{e_j(X)}\mathcal E_+(X),\notag\\
 \mathcal E_+(X^+)
     &=\mathsf C\mathsf S^m
                  \phi_{\Theta_m(X)}\mathcal E_+(X).
 \label{eq:era-original-endpoints}
\end{align}
In addition,
\begin{equation}
 \begin{gathered}
 s_j<e_j\quad(0\leq j\leq m),\qquad
 e_j<s_{j+1}\quad(0\leq j<m),\qquad
 e_m<\Theta_m,\\
 \#\{s_0,\ldots,s_m\}=m+1=\lfloor r/2\rfloor .
 \end{gathered}
 \label{eq:era-original-event-order}
\end{equation}
At $s_j$ the active wall in frame $\mathsf S^j$ crosses $V=1$
upward; $e_j$ is its first subsequent $V=1$ event and the crossing
there is downward. If $j<m$, the exit radius is greater than $4$,
and $s_{j+1}$ is the first subsequent $V=1$ event in frame
$\mathsf S^{j+1}$, with upward crossing. At $j=m$ the exit radius
lies in $(2,4)$, and $\Theta_m$ is the first subsequent $V=1$
event in frame $\mathsf C\mathsf S^m$, also with upward crossing.
Finally,
\begin{equation}
 \begin{gathered}
 \iota_+(X^+)=\mathcal Y(Z_m),\qquad \kappa_m^+(X)>2,\\
 U_m^+(X),W_m^+(X)>0,\qquad
 U_m^+(X)+W_m^+(X)\leq b^{4/3}.
 \end{gathered}
 \label{eq:era-upward-reconstruction}
\end{equation}
\end{proposition}

\begin{proof}
The parameter choice used in Proposition~\ref{prop:era-selected-borel}
places every point of $\mathcal U_{m+1}$ in the common domain of the
core itinerary, phase and output estimates. We make that choice with
the common constants of the core and reflection estimates as well.
In particular the positive wall sums at every entrance and exit are
at most $b$, all entrances have radius greater than $2$, all
nonterminal exits have radius greater than $4$, and the last exit
has radius in $(2,4)$.

Write $Z_j=(R_j,U_j,W_j)$. To obtain regularity of the reflection
times, let $\varepsilon_r$ be the smallness constant in
Theorem~\ref{thm:uniform-reflection}. Shrink the common entrance
constant to $\varepsilon\leq\varepsilon_r/4$.
The itinerary estimates give $R_j\leq2r$ and
$U_j,W_j\leq u+w$, whereas $(u+w)r\leq2\varepsilon$.
Consequently
\[
 U_jR_j,\ W_jR_j\leq4\varepsilon\leq\varepsilon_r.
\]
Thus $T_r$ is locally $C^1$ at every nonterminal exit.
The core times, the maps $F\circ G^j$, and the composed core times
are locally $C^1$ by Proposition~\ref{prop:core-itinerary}.
Theorem~\ref{thm:era-bounded-phase} gives the same regularity for
$T\circ\mathcal H_m$. Finite sums and compositions now prove the
assertion for $\Theta_m$.

Each entrance is an upward crossing. Indeed, at $r\geq2$ and
$0\leq u,w\leq1/4$, the projective rate is
\[
 \dot V=\sqrt{r^2-1}-u(1+w-u)>0,
\]
since $\sqrt{r^2-1}\geq1$ and $u(1+w)\leq5/16$.
The projective clock is positive, so this is also an upward
crossing in $t$. The first downward core return and its
identification with $\iota_-(Z_j)$ were proved in
Lemma~\ref{lem:core-reflection-step}.
The reflection theorem gives the first arrival at the old wall
$W=1$; the swap $\mathsf S$ makes this the new active wall $V$.
Its endpoint is the next upward core entrance.
The terminal theorem gives the corresponding first upward event
after the cycle $\mathsf C$.

For the terminal endpoint, Theorem~\ref{thm:era-output} and a further
decrease of $B_{\mathrm{cap}}$ give
\[
 U_m^++W_m^+\leq Cb^{19/10}\leq b^{4/3}\leq\tfrac14.
\]
The exponent difference is $19/10-4/3=17/30>0$.
At a unit active wall with two nonnegative walls at most $1/4$,
\[
 D=3+M^2+u^2+(1-w)^2-2u(1+w)>0,
\]
because $u(1+w)\leq5/16$. The normalized constraint therefore
reconstructs the physical state by \eqref{eq:projective-inverse}
with positive clock. Upward crossing implies
$M-1>u(1+w-u)\geq0$.
Hence $M=1+\sqrt{\kappa^2-1}$, which proves the first identity in
\eqref{eq:era-upward-reconstruction}. The positive walls and
$\kappa>2$ follow from the output and phase estimates.

It remains to place these local events on one normalized orbit.
The flow law and its equivariance under axis permutations give
\begin{equation}
 \phi_t(\mathsf A\phi_s q)=\mathsf A\phi_{s+t}q
       \qquad(s,t\geq0)
 \label{eq:era-frame-restart}
\end{equation}
for any ordered frame $\mathsf A$. The initial state is in $\M$,
so Lemma~\ref{lem:forward} makes all the times in this identity
available. Induction using the core-reflection endpoint identity
\eqref{eq:core-reflection-actual-orbit} gives the entrance formula
in \eqref{eq:era-original-endpoints}. The core return gives its
exit formula. Applying the terminal event at the last exit,
and then \eqref{eq:era-upward-reconstruction}, gives the final
formula.

Restarting also preserves first arrivals. If $T_0$ is the first
positive time at which the orbit through $y=\phi_s q$ meets a
specified section, then $s+T_0$ is its first meeting after $s$
on the orbit through $q$: an earlier meeting would, after
subtracting $s$, contradict the definition of $T_0$.
The event derivatives agree by \eqref{eq:era-frame-restart}.
Apply this observation at each entrance and exit in the appropriate
fixed frame. It proves all the stated first-event assertions.

Each core and each connection has positive duration. Thus
$e_j-s_j=T_c(X_j)>0$,
$s_{j+1}-e_j=T_r(Z_j)>0$, and
$\Theta_m-e_m=T(Z_m)>0$.
The entrance times are distinct, so their number is $m+1$.
The identity with $\lfloor r/2\rfloor$ follows from the entrance
margin in \eqref{eq:era-selected-entrance}. Since every earlier
exit has radius greater than $4$, the terminal core is the first
one with exit radius in $(2,4)$.
\end{proof}

The identities \eqref{eq:era-original-endpoints} use the normalized
flow through each change of frame. The projective coordinates are
needed only on the individual segments where their clock is
positive.

Let $p\in\mathcal S$, and write its successive states from
\eqref{eq:era-state-recurrence} as
$p_n=(B_n,X_n)$, with $p_0=(B,X_0)$ and digits $a_n=a_n(p)$.
Define
\begin{align}
 d_n(p)&=\Theta_{a_n-1}(X_n),&
 t_n(p)&=\sum_{j=0}^{n-1}d_j(p),\notag\\
 \mathsf A_0(p)&=\mathrm{id},&
 \mathsf A_{n+1}(p)
    &=\mathsf C\mathsf S^{a_n-1}\mathsf A_n(p).
 \label{eq:era-survivor-time-frame}
\end{align}
The frame maps take values in the six permutations generated by
$\mathsf S$ and $\mathsf C$.

\begin{proposition}
\label{prop:era-survivor-physical-orbit}
For sufficiently small common $B_{\mathrm{cap}}$, every
$p\in\mathcal S$ satisfies $d_n(p)>0$, $t_0(p)=0$, and
$t_{n+1}(p)>t_n(p)$. Its successive entrances lie on the same orbit:
\begin{equation}
 \mathcal E_+(X_n)
     =\mathsf A_n(p)\phi_{t_n(p)}\mathcal E_+(X_0).
 \label{eq:era-survivor-orbit}
\end{equation}
Each segment from $t_n$ to $t_{n+1}$ has the events of
Proposition~\ref{prop:era-original-events}, translated by $t_n$
and with the initial frame $\mathsf A_n$. Its last terminal
arrival is exactly the entrance at $t_{n+1}$.
\end{proposition}

\begin{proof}
The state $p_n$ belongs to $\mathcal V_{a_n}\subset\mathcal U_{a_n}$,
so Proposition~\ref{prop:era-original-events} applies at every $n$.
It gives the positive duration and
\[
 \mathcal E_+(X_{n+1})
    =\mathsf C\mathsf S^{a_n-1}
                  \phi_{d_n(p)}\mathcal E_+(X_n).
\]
Starting with $t_0=0$ and $\mathsf A_0=\mathrm{id}$,
induction with \eqref{eq:era-frame-restart} proves
\eqref{eq:era-survivor-orbit}. Positivity of $d_n$ gives strict
increase of $t_n$. The reconstruction identity
\eqref{eq:era-upward-reconstruction} identifies the entire
terminal state with the next entrance. The first-event assertions
are transported by the same restart argument as in the preceding
proposition.
\end{proof}

\begin{lemma}
\label{lem:core-wall-product}
Let $X=(r,u,w)$ with $r\geq2$, $u,w\geq0$ and
$u+w\leq b\leq1/4$. For the normalized curvature product
$P(q)=N_1(q)N_2(q)N_3(q)$ one has
\begin{equation}
 0\leq P(\mathcal E_+(X))\leq b^2.
 \label{eq:core-wall-product-bound}
\end{equation}
The function $P$ is unchanged by every axis permutation.
\end{lemma}

\begin{proof}
At $\iota_+(X)$, let $M=1+\sqrt{r^2-1}$. The denominator in
\eqref{eq:projective-inverse} becomes
\[
 D=4+M^2+(u-w)^2-2(u+w)\geq4.
\]
Thus $0<\lambda=6/(\sqrt3D)\leq1$, using
$\sqrt3\geq3/2$. The three normalized walls are
$\lambda u,\lambda,\lambda w$, and therefore
$P=\lambda^3uw\leq b^2$. They are nonnegative.
The invariance follows because axis permutations merely permute
these three walls.
\end{proof}

\begin{theorem}
\label{thm:era-no-accumulation}
For $B_{\mathrm{cap}}$ as above, with
$B_{\mathrm{cap}}\leq1/4$, every $p\in\mathcal S$ satisfies
\begin{equation}
 t_n(p)\longrightarrow+\infty.
 \label{eq:era-time-unbounded}
\end{equation}
\end{theorem}

\begin{proof}
The amplitude coordinates are
$B_n=B^{(4/3)^n}$ with $0<B\leq B_{\mathrm{cap}}<1$,
so $B_n\to0$. At each entrance the two positive small walls
have sum at most $B_n$. Lemma~\ref{lem:core-wall-product} and
the frame invariance of $P$, applied to
\eqref{eq:era-survivor-orbit}, give
\[
 0<P\bigl(\phi_{t_n(p)}\mathcal E_+(X_0)\bigr)
       \leq B_n^2\longrightarrow0.
\]
The increasing nonnegative sequence $t_n(p)$ either tends to
infinity or has a finite limit $T\geq0$.
In the latter case, Lemma~\ref{lem:forward} gives a well-defined
state $\phi_T\mathcal E_+(X_0)$ with three strictly positive
curvature variables. Continuity of the flow and of $P$ makes
the displayed sequence converge to its positive product at
time $T$, contradicting its limit zero.
\end{proof}

This argument is uniform in the entrance radii and the era lengths.
It uses the decrease of the transverse amplitude and positivity
on finite intervals of the normalized time.

\begin{proposition}
\label{prop:era-time-frame-borel}
For every $n$, the maps
$p\mapsto d_n(p)$, $p\mapsto t_n(p)$ and
$p\mapsto\mathsf A_n(p)$ are Borel on $\mathcal S$.
\end{proposition}

\begin{proof}
For a fixed digit $a$, Proposition~\ref{prop:era-original-events}
makes $\Theta_{a-1}(X)$ locally $C^1$ at every
$(b,X)\in\mathcal V_a$. Its restriction to the Borel set
$\mathcal V_a$ is therefore Borel.
Extend this restriction measurably to the whole entrance state
space, for example by zero off $\mathcal V_a$.
The family of extensions is jointly Borel in the positive integer
$a$ and the state, since the digit space is countable and discrete.
The maps $p\mapsto a_n(p)$ and $p\mapsto p_n$ are Borel by
Proposition~\ref{prop:era-state-coding}, and
$p_n\in\mathcal V_{a_n(p)}$. Evaluating the extension at this
pair therefore gives the actual Borel duration $d_n$.
The finite sum defining $t_n$ is Borel.

The frame assertion follows by induction in
\eqref{eq:era-survivor-time-frame}. Multiplication of the finite
frame group and the map $a\mapsto\mathsf C\mathsf S^{a-1}$
are Borel, so the Borel digit and the preceding Borel frame
give the next one.
\end{proof}

An initial core entrance need not have a terminal connection
immediately before it. Its first selected segment ends with such
a connection, so every later segment begins a complete era.
Discarding this initial segment preserves the statistical limits.

\begin{lemma}
\label{lem:era-statistics-finite-shift}
For any fixed $k\in\N$, the six statistical limits of
Theorem~\ref{thm:main} hold for sequences $(a_n,x_n)$ if and only
if they hold for $(a_{k+n},x_{k+n})$.
\end{lemma}

\begin{proof}
For a real sequence $u_j$, write
$A_n(u)=n^{-1}\sum_{j<n}u_j$. For $n>0$,
\begin{equation*}
 A_n\bigl((u_{k+j})_{j\geq0}\bigr)
    =\left(1+\frac{k}{n}\right)A_{k+n}(u)
       -\frac1n\sum_{j<k}u_j.
\end{equation*}
This identity and its rearrangement show that a finite Cesaro
limit is preserved in both directions, without any boundedness
assumption on $u$. Apply it to continuous phase observables,
the indicators of fixed digit blocks, single digits and tails,
and the truncated digits $\min(a_j,R)$.
For a block, the indicator in the shifted sequence is exactly
the original block indicator at the shifted starting index.
Finally the means of $a_j$ tend to infinity in both sequences
by their truncated lower bounds:
the limits $\log(R+1)/\log2$ tend to infinity as $R\to\infty$.
\end{proof}

\begin{corollary}
\label{cor:complete-eras-from-survivor}
Suppose $p=(B,X_0)\in\mathcal S$ has the six statistical limits
for its digits and phases. Let $q\in\M$, $s>0$ and an ordered
frame $\mathsf A$ satisfy
\begin{equation}
 \mathcal E_+(X_0)=\mathsf A\phi_s q.
 \label{eq:era-positive-restart}
\end{equation}
Then the orbit through $q$ has successive complete eras with
entrance times, states and frames
\begin{equation}
 \tau_n=s+t_{n+1}(p),\qquad
 Y_n=X_{n+1},\qquad
 \widehat{\mathsf A}_n=\mathsf A_{n+1}(p)\mathsf A.
 \label{eq:complete-era-sequence}
\end{equation}
Their lengths are $K_n=a_{n+1}(p)$, their phases are
$2/(Y_n)_r=x_{n+1}(p)$, and all six statistical limits hold.
The times are positive, strictly increasing and tend to infinity.
Each length counts distinct actual core entrances and satisfies
$K_n=\lfloor(Y_n)_r/2\rfloor$.
\end{corollary}

\begin{proof}
Equations~\eqref{eq:era-frame-restart} and
\eqref{eq:era-survivor-orbit} give
\[
 \mathcal E_+(X_j)
     =\mathsf A_j(p)\mathsf A\phi_{s+t_j(p)}q
       \qquad(j\geq0).
\]
The times $s+t_j(p)$ are positive, strictly increasing and
unbounded, by Proposition~\ref{prop:era-survivor-physical-orbit}
and Theorem~\ref{thm:era-no-accumulation}.
All core and connection events translate to these absolute times.
The segment from $s$ to $s+t_1(p)$ supplies a terminal connection
immediately preceding the entrance $Y_0=X_1$.
Every later segment ends at the next entrance.
By Proposition~\ref{prop:era-original-events}, all earlier
connections within each segment are reflections. These are
therefore successive complete eras in the sense of Definition~\ref{def:era}.

Within the $n$th era, the entrance times are
$\tau_n+s_j(Y_n)$, $0\leq j<a_{n+1}(p)$.
They are distinct by \eqref{eq:era-original-event-order}, and
their number equals the integer part of the entrance half-radius.
Lemma~\ref{lem:era-statistics-finite-shift}, with $k=1$, gives
the statistical conclusions.
\end{proof}

Theorem~\ref{thm:era-graph-statistics} supplies the statistical
histories required in this corollary on every admissible entrance
graph. Their common Borel definition, together with the Borel
times and frames, will also preserve measurability when the
initial entrance is chosen from a transverse family.

\subsection{Statistics in radial families}
\label{sec:era-radial-families}

To use the statistical set on a transverse section, we integrate
along curves arriving at core entrances. A lower bound for the
derivative of the entrance phase transfers the loss estimate to the
original curve coordinate. The common set
$\mathcal S_{\mathrm{stat}}$ then makes these estimates compatible
across a measurable family of curves.

Throughout this subsection, fix $\eta,J,\sigma$ and the constants
$B_*,B_{\mathrm{cap}}$ of
Theorem~\ref{thm:era-graph-statistics}. We write $\lambda$ for
Lebesgue measure on $\R$. All weights are nonnegative, and their
integrals may be infinite.

The following elementary estimate records the dependence on the
phase derivative and on a density.

\begin{lemma}
\label{lem:radial-weighted-loss}
Let $I=[a,b]$, let $c>0$, and suppose that $f:\R\to\R$ is
differentiable at every point of $I$, with
\[
 f'(\rho)\geq c,\qquad f(\rho)\in(0,1)
       \quad(\rho\in I).
\]
Let $G\subset(0,1)$ be Borel and suppose
$\lambda((0,1)\setminus G)\leq L$. For every Borel set
$A\subset I$ and every nonnegative Borel weight $\omega$ satisfying
$\omega\leq M$ on $A$, where $M\geq0$, the set
$A\setminus f^{-1}(G)$ is Borel and
\begin{equation}
 \int_{A\setminus f^{-1}(G)}\omega(\rho)\dd\rho
   \leq
   \min\left\{\int_A\omega(\rho)\dd\rho,\frac{M}{c}L\right\}.
 \label{eq:radial-weighted-loss}
\end{equation}
\end{lemma}

\begin{proof}
Continuity and the mean value theorem imply that $f$ is strictly
increasing on $I$. In particular it is injective there.
For a Borel set $E\subset I$, the one-dimensional change of
variables formula gives
\[
 \lambda(f(E))
     =\int_E|f'(\rho)|\dd\rho
     \geq c\,\lambda(E).
\]
Consequently, whenever $f(E)\subset H$,
\begin{equation}
 \lambda(E)\leq
   \min\left\{(b-a)_+,\frac1c\lambda(H)\right\},
 \qquad (b-a)_+=\max\{b-a,0\}.
 \label{eq:radial-deleted-length}
\end{equation}
The continuity of $f|_I$ shows that
$E=A\setminus f^{-1}(G)$ is Borel. Its image lies in
$(0,1)\setminus G$, so $\lambda(E)\leq L/c$. Thus
\[
 \int_E\omega\dd\rho\leq M\lambda(E)\leq\frac{M}{c}L.
\]
The other bound in \eqref{eq:radial-weighted-loss} follows from
$E\subset A$.
\end{proof}

Here differentiability at an endpoint of $I$ means ordinary
differentiability, as in the return estimates used below.

Suppose now that $\Gamma$ is admissible at amplitude
$0<B\leq B_*$ and that an entrance state $Y(\rho)$ has the
representation
\begin{equation}
 Y(\rho)=\Gamma(2/f(\rho)),\qquad \rho\in I,
 \label{eq:radial-entrance-representation}
\end{equation}
where $f$ satisfies the hypotheses of
Lemma~\ref{lem:radial-weighted-loss}. Define the excluded set
\begin{equation}
 F_I=\{\rho\in I:(B,Y(\rho))\notin
                       \mathcal S_{\mathrm{stat}}\}.
 \label{eq:radial-statistical-failure}
\end{equation}
This set records the points left outside the chosen statistical
entrance construction. Such a point may enter the statistical set
at a later return; the capture argument will use precisely this
possibility.
By \eqref{eq:era-curve-statistical-set} and
\eqref{eq:radial-entrance-representation},
\begin{equation}
 F_I=I\setminus f^{-1}(G_{\Gamma,B}).
 \label{eq:radial-failure-identity}
\end{equation}
This identity proves measurability even if $Y$ is only specified
on $I$.

\begin{corollary}
\label{cor:radial-statistics}
The set $F_I$ is Borel. For every Borel $A\subset I$ and every
nonnegative Borel weight $\omega\leq M$ on $A$,
\begin{equation}
 \int_{A\cap F_I}\omega(\rho)\dd\rho
   \leq
   \min\left\{\int_A\omega(\rho)\dd\rho,
                       \frac{80M}{c}B^\sigma\right\}.
 \label{eq:radial-statistical-loss}
\end{equation}
For every $\rho\in I\setminus F_I$, the selected digits and phases
starting at $(B,Y(\rho))$ satisfy all six limits of
Theorem~\ref{thm:main}.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:era-graph-statistics} gives
\[
 \lambda((0,1)\setminus G_{\Gamma,B})\leq80B^\sigma.
\]
Apply Lemma~\ref{lem:radial-weighted-loss} with
$G=G_{\Gamma,B}$ and use
\eqref{eq:radial-failure-identity}. For $\rho\notin F_I$,
$f(\rho)\in G_{\Gamma,B}$, and the same theorem gives the
statistical conclusion at
$(B,\Gamma(2/f(\rho)))=(B,Y(\rho))$.
\end{proof}

Let $\Lambda$ be a measurable space of labels, and equip $\R$
with its Borel $\sigma$-algebra. For each
$\ell\in\Lambda$, choose an interval
$I_\ell=[a_\ell,b_\ell]$, an amplitude
$B_\ell\in(0,B_*]$, and a graph $\Gamma_\ell$ admissible at
amplitude $B_\ell$. Assume that $\ell\mapsto B_\ell$ is
measurable. Let $D\subset\Lambda\times\R$ be measurable, with
$(\ell,\rho)\in D$ only if $\rho\in I_\ell$. An entrance family
$Y(\ell,\rho)$ is required to satisfy
\begin{equation}
 \begin{gathered}
   (\ell,\rho)\longmapsto(B_\ell,Y(\ell,\rho))
        \quad\hbox{is measurable on }D,\\
   Y(\ell,\rho)=\Gamma_\ell(2/f_\ell(\rho))
        \quad(\rho\in I_\ell),
 \end{gathered}
 \label{eq:radial-family-entrances}
\end{equation}
where each $f_\ell:\R\to\R$ is differentiable at every point
of $I_\ell$ and, for one constant $c>0$,
\begin{equation}
 f_\ell'(\rho)\geq c,\qquad
 f_\ell(\rho)\in(0,1)
       \quad(\ell\in\Lambda,\ \rho\in I_\ell).
 \label{eq:radial-family-slope}
\end{equation}
The graphs and phase functions are used separately on each fiber;
joint measurability is imposed on the entrance state in
\eqref{eq:radial-family-entrances}.

Define one excluded set in the full family by
\begin{equation}
 F=\{(\ell,\rho)\in D:
                (B_\ell,Y(\ell,\rho))\notin
                \mathcal S_{\mathrm{stat}}\}.
 \label{eq:radial-family-failure}
\end{equation}
For any $A\subset\Lambda\times\R$, write
$A_\ell=\{\rho:(\ell,\rho)\in A\}$.

\begin{theorem}[Integration over entrance families]
\label{thm:radial-family-statistics}
Under \eqref{eq:radial-family-entrances} and
\eqref{eq:radial-family-slope}, the set $F$ is measurable.
For every $(\ell,\rho)\in D\setminus F$, the selected returns
starting at $(B_\ell,Y(\ell,\rho))$ satisfy all six statistical
limits of Theorem~\ref{thm:main}.

Let $\mu$ be a $\sigma$-finite measure on $\Lambda$, let $A\subset D$ be
measurable, and let
$\omega:\Lambda\times\R\to[0,\infty]$ be measurable.
Suppose that $M:\Lambda\to[0,\infty)$ is measurable and
\[
 \omega(\ell,\rho)\leq M_\ell
       \quad((\ell,\rho)\in A).
\]
Put
\begin{equation}
 m_A(\ell)=\int_{A_\ell}\omega(\ell,\rho)\dd\rho,
 \qquad
 L_\ell=\frac{80M_\ell}{c}B_\ell^\sigma.
 \label{eq:radial-family-mass}
\end{equation}
Then
\begin{align}
 \int_{A\cap F}\omega\dd(\mu\times\lambda)
   &\leq\int_\Lambda\min\{m_A(\ell),L_\ell\}\dd\mu(\ell)
       \notag\\
   &\leq
     \min\left\{\int_A\omega\dd(\mu\times\lambda),
                         \int_\Lambda L_\ell\dd\mu(\ell)\right\}.
 \label{eq:radial-family-integral}
\end{align}
\end{theorem}

\begin{proof}
Since $\mathcal S_{\mathrm{stat}}$ is Borel, its complement has
a measurable inverse image under the restricted state map in
\eqref{eq:radial-family-entrances}. The domain $D$ is measurable,
so this inverse image is also measurable in
$\Lambda\times\R$. This is precisely $F$.

Fix $\ell$. The representation of $Y$ gives
\[
 F_\ell
   =D_\ell\setminus f_\ell^{-1}(G_{\Gamma_\ell,B_\ell}).
\]
If $(\ell,\rho)\in D\setminus F$, then
$f_\ell(\rho)\in G_{\Gamma_\ell,B_\ell}$.
Theorem~\ref{thm:era-graph-statistics} therefore supplies
the statistical conclusion for the stated entrance.

For the integral estimate, the section $A_\ell$ is Borel and lies
in $I_\ell$. Since $A\subset D$,
\begin{equation*}
 (A\cap F)_\ell
    =A_\ell\setminus f_\ell^{-1}
                          (G_{\Gamma_\ell,B_\ell}).
\end{equation*}
Corollary~\ref{cor:radial-statistics}, with weight
$\omega(\ell,\cdot)$ and bound $M_\ell$, gives
\begin{equation}
 \int_{(A\cap F)_\ell}\omega(\ell,\rho)\dd\rho
       \leq\min\{m_A(\ell),L_\ell\}.
 \label{eq:radial-family-fiber-bound}
\end{equation}

For a measurable set $E\subset\Lambda\times\R$,
the function $\ind_E\omega$ is measurable and nonnegative.
Both $\mu$ and Lebesgue measure are $\sigma$-finite. Tonelli's
theorem shows that the fiber integral is measurable and that
\begin{equation}
 \int_E\omega\dd(\mu\times\lambda)
     =\int_\Lambda
          \left(\int_{E_\ell}\omega(\ell,\rho)\dd\rho\right)
          \dd\mu(\ell).
 \label{eq:radial-family-tonelli}
\end{equation}
Apply this identity to $E=A\cap F$ and integrate
\eqref{eq:radial-family-fiber-bound}. This proves the first
inequality in \eqref{eq:radial-family-integral}. For the second,
the integrand is bounded both by $m_A(\ell)$ and by $L_\ell$.
Another application of \eqref{eq:radial-family-tonelli}, now
with $E=A$, completes the proof.
\end{proof}

The first bound in \eqref{eq:radial-family-integral} retains the
mass of every restricted fiber. In particular, integrability of
$M_\ell B_\ell^\sigma$ gives finite weighted mass of the excluded set.
This is the form needed for the section flux, whose density grows
near the boundary. We next construct
the entrance family from initial data on a fixed small section
and prove the amplitude and phase derivative estimates required
above.

\section{Transport from a small physical section}
\label{sec:small-section-entrance}

The next three sections construct a return from a small transverse
section near Taub to the entrance graphs of
Theorem~\ref{thm:era-graph-statistics}. Where shear dominates the two
weak walls, varying the shear supplies a radial parameter. The return
must preserve a nonzero phase derivative, control the transverse
slopes, and leave only a small measure of parameters outside the
statistical set. The resulting statement is
Theorem~\ref{thm:common-shear-statistical-loss}, extended to both shear
signs in Proposition~\ref{prop:signed-shear-return}.

The two wall orderings require different waiting times. We first let
the dominant wall decay and follow the orbit through the remaining
core to the next entrance. For the other ordering, an additional slow
interval reduces the wall that would otherwise be too large.
Both constructions use the same transverse event on their overlap.
Their measure bounds will be integrated against section flux in
Section~\ref{sec:flux-and-capture}. The purpose of that integration
is capture: a set of finite flux cannot retain a positive measure of
recurrent points under a strictly expanding return.

Initial-data derivatives are taken in the ambient coordinate charts.
On closed parameter intervals they are the restrictions of derivatives
on the open neighborhoods supplied by the flow and transverse event
maps. Prescribed waiting times are held fixed when differentiating
at a fixed scale; derivatives of arrival times are included when an
endpoint is defined by an event.

\subsection{The reference flow and its radial phase}
\label{sec:small-section-transport}

Fix the section $N_1=h$ near $T_1=(-1,0)$.
The orbit with vanishing transverse coordinates provides an explicit
linear transport for the shear and the two weak walls. Its transported
radial phase has a positive derivative on the initial families used below.

\subsubsection{Section coordinates and the reference orbit}

Write $Z=(s,n_2,n_3)\in\R^3$ and define
\begin{equation}
 \begin{split}
 \mathcal D_h(Z)&=1-s^2-Q(h,n_2,n_3),\\
 \Xi_h(Z)&=\bigl(-\sqrt{\mathcal D_h(Z)},s,h,n_2,n_3\bigr),
 \end{split}
 \label{eq:small-section-chart}
\end{equation}
where $Q$ is the curvature polynomial in
\eqref{eq:phase-space}. Wherever $\mathcal D_h>0$, this is a smooth
chart on the negative shear branch of the constraint with
$N_1=h$. The projection
\[
 \Pi(p,s,N_1,N_2,N_3)=(s,N_2,N_3)
\]
satisfies $\Pi\Xi_h(Z)=Z$. We use the maximum norm on these
three coordinates and its induced operator norm.

For $|h|\leq1/16$ and $\|Z\|\leq1/16$, direct estimates of the
three squares and three products in $Q$ give
\begin{equation}
 |Q(h,n_2,n_3)|\leq\frac9{256},\qquad
 \frac{246}{256}\leq\mathcal D_h(Z)\leq\frac{265}{256},
 \qquad
 \frac{15}{16}\leq\sqrt{\mathcal D_h(Z)}\leq\frac{17}{16}.
 \label{eq:small-section-box}
\end{equation}
On the constraint the logarithmic rate of $N_1$ is
$Q-1+2p$. Thus, at $\Xi_h(Z)$,
\begin{equation}
 -4<Q(h,n_2,n_3)-1-2\sqrt{\mathcal D_h(Z)}<-2.
 \label{eq:small-section-transverse}
\end{equation}
For $h>0$, the flow crosses the section towards decreasing $N_1$.
The signed coordinate neighborhood in
\eqref{eq:small-section-box} also provides ordinary derivatives
at points where either of the two small walls vanishes.

Set
\begin{equation}
 \begin{aligned}
 z(n)&=\sqrt{1-n^2},\\
 F(n)&=n^2-1-2z(n)=-z(n)(2+z(n)),\\
 b(n)&=n^2-1+z(n)=z(n)(1-z(n)).
 \end{aligned}
 \label{eq:small-section-reference-rates}
\end{equation}
The identities on the right hold for $n^2<1$.
The reference solution is
$q_h(t)=\phi_t\Xi_h(0)$. Denote its strong wall by $n_h(t)$.
Here this is also the dominant wall in amplitude. The word
``strong'' refers to decay, while ``dominant'' refers to size.

\begin{lemma}
\label{lem:small-section-reference-orbit}
For $0<h\leq1/16$, the reference solution exists for every
$t\geq0$ and has the form
\begin{equation}
 q_h(t)=\bigl(-z(n_h(t)),0,n_h(t),0,0\bigr),\qquad
 \Dt n_h=n_hF(n_h),\qquad
 0<n_h(t)\leq h e^{-2t}.
 \label{eq:small-section-reference-orbit}
\end{equation}
\end{lemma}

\begin{proof}
The wall equations preserve $N_2=N_3=0$. On this invariant set
the shear equation is $\Dt s=N_1^2s$, so $s=0$ is preserved as
well. The constraint reduces to $p^2+N_1^2=1$, which bounds the
solution and gives forward continuation. Moreover,
\[
 \Dt p=N_1^2(p-2)\leq0,
 \qquad p(t)\leq p(0)=-z(h)<0.
\]
The constraint therefore selects $p(t)=-z(N_1(t))$ throughout.
The multiplicative wall equation preserves $N_1>0$ and gives
$\Dt N_1=N_1F(N_1)$.

Since $z(h)\geq15/16$, we have $p(t)\leq-15/16$.
The original wall rate $-p^2+2p$ is consequently at most $-2$.
Multiplication by $e^{2t}$ shows that
$N_1(t)\leq h e^{-2t}$, proving the assertion.
\end{proof}

Define three smooth coefficients for $n^2<1$ by
\begin{equation}
 A(n)=\frac3{2+z(n)},\qquad
 C(n)=\frac{9(1+z(n))}{2(2+z(n))^2},\qquad
 K(n)=\frac{3\sqrt3\,n}{(2+z(n))^2}.
 \label{eq:small-section-coefficients}
\end{equation}
The linear map
\begin{equation}
 \mathcal T(n)(s,n_2,n_3)
   =\bigl(A(n)s+K(n)(n_2-n_3),C(n)n_2,C(n)n_3\bigr)
 \label{eq:small-section-transfer}
\end{equation}
will express the transverse variation in coordinates conserved
along the reference orbit. In particular, $\mathcal T(0)$ is the
identity.

To see why these coefficients arise, differentiate the exact vector
field at $(-z(n),0,n,0,0)$. Its three transverse components form
the closed system
\begin{equation}
 \Dt\xi=n^2\xi+\sqrt3\,n(\alpha-\beta),\qquad
 \Dt\alpha=b(n)\alpha,\qquad
 \Dt\beta=b(n)\beta.
 \label{eq:small-section-reference-variation}
\end{equation}
The variations of $p$ and $N_1$ do not enter these equations.
Thus \eqref{eq:small-section-reference-variation} is the
transverse part of the actual flow differential.

\begin{lemma}
\label{lem:small-section-conservation}
Along any solution of
$\Dt n=nF(n)$ and
\eqref{eq:small-section-reference-variation} with $n^2<1$,
the three components of
$\mathcal T(n)(\xi,\alpha,\beta)$ are constant.
\end{lemma}

\begin{proof}
Since $z'=-n/z$, differentiation of
\eqref{eq:small-section-coefficients} gives
\[
 A'=\frac{3n}{z(2+z)^2},\qquad
 C'=\frac{9n}{2(2+z)^3},\qquad
 K'=\frac{3\sqrt3\{z(2+z)+2n^2\}}{z(2+z)^3}.
\]
Using $n^2=1-z^2$, these formulas yield
\begin{equation}
 nFA'+n^2A=0,\qquad
 nFC'+bC=0,\qquad
 nFK'+\sqrt3\,nA+bK=0.
 \label{eq:small-section-cancellations}
\end{equation}
For example, the derivative of $A\xi+K(\alpha-\beta)$ is
\[
 (nFA'+n^2A)\xi
   +(nFK'+\sqrt3\,nA+bK)(\alpha-\beta)=0.
\]
The other two conserved quantities follow from the middle
identity in \eqref{eq:small-section-cancellations}.
\end{proof}

For a fixed time, let
\begin{equation}
 Y_h(t)=D_Z\bigl(\Pi\phi_t\Xi_h\bigr)(0).
 \label{eq:small-section-flow-differential}
\end{equation}
The chart is smooth in an ordinary neighborhood of zero, and the
flow is differentiable in its initial state. Differentiating
$\Pi\Xi_h=\mathrm{id}$ gives $Y_h(0)=\mathrm{id}$.
Equation~\eqref{eq:small-section-reference-variation} and
Lemma~\ref{lem:small-section-conservation} therefore give the
finite identity
\begin{equation}
 \mathcal T(n_h(t))Y_h(t)=\mathcal T(h),
       \qquad t\geq0.
 \label{eq:small-section-finite-transfer}
\end{equation}

\begin{proposition}
\label{prop:small-section-reference-transfer}
For $0<h\leq1/16$ and $t\geq0$,
\begin{equation}
 \|Y_h(t)\|\leq2,\qquad
 \|Y_h(t)-\mathcal T(h)\|\leq6h e^{-2t}.
 \label{eq:small-section-reference-tail}
\end{equation}
In particular, the transverse differential converges to
$\mathcal T(h)$ as $t\to\infty$.
For $0<a\leq1$, $q\geq0$ and
$T=(q/2)\log(1/a)$,
\begin{equation}
 0<n_h(T)\leq h a^q,\qquad
 \|Y_h(T)-\mathcal T(h)\|\leq6h a^q.
 \label{eq:small-section-reference-cutoff}
\end{equation}
\end{proposition}

\begin{proof}
For $0\leq n\leq1/16$, one has $1/2\leq z\leq1$ and
$1-z\leq n$. The identities
\[
 A-1=\frac{1-z}{2+z},\qquad
 C-1=\frac{(1-z)(2z+1)}{2(2+z)^2}
\]
and $3\sqrt3\leq(2+z)^2$ imply
\begin{equation}
 0\leq A(n)-1\leq n,\qquad
 0\leq C(n)-1\leq n,\qquad
 0\leq K(n)\leq n.
 \label{eq:small-section-coefficient-bounds}
\end{equation}
For the maximum norm, the first coordinate of
$(\mathcal T(n)-\mathrm{id})Z$ is bounded by
$n|s|+n|n_2-n_3|\leq3n\|Z\|$, and each remaining
coordinate is bounded by $n\|Z\|$. Hence
\begin{equation*}
 \|\mathcal T(n)-\mathrm{id}\|\leq3n,\qquad
 \|\mathcal T(n)\|\leq1+3n.
\end{equation*}

Put $n=n_h(t)$. Equation~\eqref{eq:small-section-finite-transfer}
can be rewritten as
\[
 Y_h(t)-\mathcal T(h)
      =(\mathrm{id}-\mathcal T(n))Y_h(t).
\]
It follows that
$\|Y_h(t)\|\leq1+3h+3n\|Y_h(t)\|$.
Since $h,n\leq1/16$, this implies $\|Y_h(t)\|\leq2$.
The same identity now gives
$\|Y_h(t)-\mathcal T(h)\|\leq6n$.
Apply \eqref{eq:small-section-reference-orbit} to obtain
\eqref{eq:small-section-reference-tail}. Finally
$e^{-2T}=a^q$ proves \eqref{eq:small-section-reference-cutoff}.
\end{proof}

\subsubsection{The transported radius along the nonlinear flow}

The limiting transverse transfer suggests the quadratic form
\begin{equation}
 \mathcal Q(n;s,v)=(A(n)s+K(n)v)^2+C(n)^2v^2.
 \label{eq:small-section-quadratic}
\end{equation}
For $n^2<1$, both $A(n)$ and $C(n)$ are positive, so
$\mathcal Q(n;s,v)>0$ unless $s=v=0$. At $n=0$ it is
$s^2+v^2$. For $0\leq n\leq1/16$, the coefficient bounds
also imply
\begin{equation}
 s^2+v^2\leq2\mathcal Q(n;s,v).
 \label{eq:small-section-quadratic-lower}
\end{equation}
Indeed, $A,C\geq1$ and $2K^2\leq1$, and
\[
 s^2+v^2
 \leq2(As+Kv)^2+(1+2K^2)v^2
 \leq2(As+Kv)^2+2C^2v^2.
\]

We now compute its drift on the exact flow. At a constrained state
$x=(p,s,n,N_2,N_3)$, set
\begin{equation}
 \begin{gathered}
 v=N_2-N_3,\qquad w=N_2+N_3,\qquad
 \Delta_Q=v^2-2nw,\\
 \Delta_z=-p-z(n),\qquad
 \Delta_F=\Delta_Q-2\Delta_z.
 \end{gathered}
 \label{eq:small-section-differences}
\end{equation}
Here $Q=n^2+\Delta_Q$. If $p<0$ and $n^2<1$, the constraint
gives the useful rationalized expression
\begin{equation}
 \Delta_z=-\frac{s^2+\Delta_Q}{-p+z(n)}.
 \label{eq:small-section-root-difference}
\end{equation}
The denominator is positive. The factor $n$ in the term $-2nw$
remains explicit.

Substitution into \eqref{eq:normalized-flow} yields
\begin{equation}
 \begin{aligned}
  \Dt n&=n(F+\Delta_F),\\
  \Dt s&=n^2s+\sqrt3\,nv+e_s,
      &e_s&=\Delta_Qs-\sqrt3\,wv,\\
  \Dt v&=bv+e_v,
      &e_v&=(\Delta_Q+\Delta_z)v+\sqrt3\,ws.
 \end{aligned}
 \label{eq:small-section-perturbed-equations}
\end{equation}
All rates are in the original normalized time.

\begin{proposition}
\label{prop:small-section-quadratic-drift}
Along an exact constrained solution with $n^2<1$, define
\[
 \mathcal R(n;s,v)
     =AK(s^2-v^2)+(K^2+C^2-A^2)sv.
\]
Then
\begin{equation}
 \begin{split}
 \frac{\dd}{\dd t}\mathcal Q(n;s,v)
  ={}&n\Delta_F\,\partial_n\mathcal Q(n;s,v)
       +2\Delta_Q\,\mathcal Q(n;s,v)\\
    &+2\Delta_zv\{AKs+(K^2+C^2)v\}
       +2\sqrt3\,w\mathcal R(n;s,v).
 \end{split}
 \label{eq:small-section-quadratic-drift}
\end{equation}
Moreover, $\mathcal R(0;s,v)=0$.
\end{proposition}

\begin{proof}
Write $U=As+Kv$ and $V=Cv$. The cancellations
\eqref{eq:small-section-cancellations}, applied to
\eqref{eq:small-section-perturbed-equations}, give
\begin{equation*}
 \Dt U=n\Delta_F(A's+K'v)+Ae_s+Ke_v,\qquad
 \Dt V=n\Delta_F C'v+Ce_v.
\end{equation*}
Differentiate $\mathcal Q=U^2+V^2$ using these two identities.
The terms involving $\Delta_F$ give
$n\Delta_F\partial_n\mathcal Q$. Those involving $\Delta_Q$
give $2\Delta_Q(U^2+C^2v^2)$, and the terms involving
$\Delta_z$ give $2\Delta_zv(KU+C^2v)$.
The remaining terms are
\[
 2\sqrt3\,w\{U(-Av+Ks)+C^2vs\}
       =2\sqrt3\,w\mathcal R(n;s,v).
\]
This proves \eqref{eq:small-section-quadratic-drift}.
At zero, $A=C=1$ and $K=0$, so $\mathcal R=0$.
\end{proof}

In particular, the terms $-\sqrt3\,wv$ and $\sqrt3\,ws$
in \eqref{eq:small-section-perturbed-equations} act as a
rotation of $(s,v)$. Their contribution to the transported
radius vanishes when $n=0$. Keeping this cancellation before
estimating the drift will preserve the small factor supplied
by the decaying wall.

Define the reference radial phase on the section by
\begin{equation}
 \Phi_h(Z)=\frac1{\sqrt3}
       \sqrt{\mathcal Q(h;s,n_2-n_3)}.
 \label{eq:small-section-reference-phase}
\end{equation}
This is the Euclidean radius formed from the shear and wall
difference after the limiting linear transfer, divided by
$\sqrt3$. We will compare it with the phase of the actual
entrance.

Fix $\varsigma\in\{-1,1\}$ and vary the shear while keeping both
small walls fixed:
\[
 Z_\varsigma(\rho)=(\varsigma\rho,n_2,n_3).
\]
For $a>0$, $0\leq\varepsilon\leq1/64$ and
$0\leq n_2,n_3\leq2\varepsilon a$, one has, for
$a\leq\rho\leq2a$,
\begin{equation}
 \|Z_\varsigma(\rho)\|\leq2a,\qquad
 \sqrt{\rho^2+(n_2-n_3)^2}\geq a,\qquad
 |n_2-n_3|\leq2\varepsilon a.
 \label{eq:small-section-shear-annulus}
\end{equation}

\begin{proposition}
\label{prop:small-section-reference-slope}
If $0\leq h\leq1/16$ and the preceding conditions hold, then
$\rho\mapsto\Phi_h(Z_\varsigma(\rho))$ is ordinarily
differentiable at every $\rho\in[a,2a]$, and
\begin{equation}
 \frac1{2\sqrt3}
    \leq\frac{\dd}{\dd\rho}\Phi_h(Z_\varsigma(\rho))
    \leq\frac2{\sqrt3}.
 \label{eq:small-section-reference-slope}
\end{equation}
\end{proposition}

\begin{proof}
Let $d=n_2-n_3$, and use the Euclidean norm for vectors in
$\R^2$. Put
\[
 P=(A(h)\varsigma,0),\qquad
 W=(K(h)d,C(h)d).
\]
Then $\sqrt3\,\Phi_h(Z_\varsigma(\rho))=\|\rho P+W\|_2$.
By \eqref{eq:small-section-coefficient-bounds},
$\|P\|_2=A(h)\in[1,2]$ and $\|W\|_2\leq3|d|$.
Consequently,
\[
 3\|W\|_2\leq9|d|
       \leq18\varepsilon a
       \leq a
       \leq\rho\|P\|_2.
\]
The reverse triangle inequality gives
$\|\rho P+W\|_2\geq\rho\|P\|_2-\|W\|_2>0$,
so the norm is differentiable at the point in question.
Cauchy--Schwarz and the triangle inequality show that
\[
 \frac{\dd}{\dd\rho}\|\rho P+W\|_2
   =\frac{P\cdot(\rho P+W)}{\|\rho P+W\|_2}
   \leq\|P\|_2,
\]
whereas
\[
 \frac{P\cdot(\rho P+W)}{\|\rho P+W\|_2}
 \geq
 \frac{\rho\|P\|_2^2-\|P\|_2\|W\|_2}
      {\rho\|P\|_2+\|W\|_2}
 \geq\frac12\|P\|_2.
\]
Division by $\sqrt3$ proves
\eqref{eq:small-section-reference-slope}.
\end{proof}

The reference derivative is thus controlled for both signs of
the shear and for every relative size of the two small walls
in \eqref{eq:small-section-shear-annulus}. The next estimates
control the nonlinear drift over the initial interval of
length $(q/2)\log(1/a)$ and its ordinary derivatives. They will
allow this reference phase to be compared with an actual
core entrance.

\subsection{Nonlinear transport from the small section}
\label{sec:small-section-nonlinear}

The strong wall decays exponentially along the reference orbit.
In logarithmic strong-wall coordinates, the derivative of the
vector field near this orbit is controlled by the decaying wall
and by the size of the three transverse coordinates.
Its time integral can therefore remain small on an
interval whose length grows logarithmically as the initial
transverse size tends to zero. We use this observation to compare
the nonlinear flow with the transfer map $\mathcal T(h)$.
All finite-dimensional spaces in this subsection carry the maximum
norm and its induced operator norms.

\subsubsection{Coordinates and integrated growth}

For $X=(n,s,n_2,n_3)$, put
\[
 \zeta(X)=\sqrt{1-s^2-Q(n,n_2,n_3)}.
\]
The following map records the logarithmic rate of the strong wall
and the three transverse velocities:
\begin{equation}
 \mathcal V(X)=
 \begin{pmatrix}
 Q-1-2\zeta\\
 Qs+\sqrt3(n-n_2-n_3)(n_2-n_3)\\
 n_2(Q-1+\zeta+\sqrt3s)\\
 n_3(Q-1+\zeta-\sqrt3s)
 \end{pmatrix}.
 \label{eq:small-section-rate-map}
\end{equation}
Here $Q=Q(n,n_2,n_3)$ and $\zeta=\zeta(X)$.
The map is smooth on a neighborhood of the signed box
$\|X\|\leq1/16$, by \eqref{eq:small-section-box}, and
\[
 \mathcal V(0)=(-3,0,0,0),\qquad D\mathcal V(0)=0.
\]
The second identity follows directly from
\eqref{eq:small-section-rate-map}: $Q$ and $1-\zeta$ have
vanishing first derivatives at zero, the second row has no
linear term, and each of the last two rows is a coordinate
times a function that vanishes at zero. Compactness and the
mean value theorem now give a constant $B\geq1$ such that
\begin{equation}
 \|D\mathcal V(X)\|\leq B\|X\|,\qquad
 \|D^2\mathcal V(X)\|\leq B
 \quad(\|X\|\leq1/16).
 \label{eq:small-section-compact-derivatives}
\end{equation}

Use the logarithmic coordinate $\ell=\log n$ when $n>0$, and set
\[
 E(\ell,s,n_2,n_3)=(e^\ell,s,n_2,n_3),\qquad
 \mathcal W=\mathcal V\circ E.
\]
The corresponding domain
\[
 \mathcal D=\{(\ell,s,n_2,n_3):
       \ell\leq\log(1/16),\
       |s|,|n_2|,|n_3|\leq1/16\}
\]
is convex. On this domain $\|DE\|\leq1$ and $\|D^2E\|\leq1$.
The chain rule and
\eqref{eq:small-section-compact-derivatives} therefore give a
constant $C\geq32$ such that
\begin{align}
 \|D\mathcal W(y)\|&\leq C\|E(y)\|,
       &\|D^2\mathcal W(y)\|&\leq C,
       \label{eq:small-section-log-derivatives}\\
 \|D\mathcal W(y)-D\mathcal W(\widetilde y)\|
       &\leq C\|y-\widetilde y\|
       &&(y,\widetilde y\in\mathcal D).
       \label{eq:small-section-log-lipschitz}
\end{align}
Choose $C$ also to dominate $B$, and fix it throughout the
section. The second line follows by applying the mean value
theorem to $D\mathcal W$ along the line segment in $\mathcal D$.
The unbounded range of $\ell$ causes no loss in these estimates.

We will repeatedly use the following norm comparison. If
$\Gamma(0)=0$, $\Gamma(t)\geq0$, $\varepsilon\geq0$, and
differentiable functions satisfy
\[
 \|f'(t)\|\leq\Gamma'(t)\|f(t)\|+\varepsilon
 \quad(0\leq t\leq T),
\]
then
\begin{equation}
 \|f(t)\|\leq
       \bigl(\|f(0)\|+\varepsilon t\bigr)e^{\Gamma(t)}.
 \label{eq:small-section-norm-comparison}
\end{equation}
Indeed, for $\delta>0$ compare $\|f(t)\|$ with
\[
 B_\delta(t)=
   \bigl(\|f(0)\|+\delta+\varepsilon t\bigr)
                 e^{\Gamma(t)+\delta t}.
\]
Its initial value is strictly larger, and at any contact
with $\|f(t)\|$ it satisfies
$B_\delta'(t)>\Gamma'(t)B_\delta(t)+\varepsilon$.
The norm comparison principle gives $\|f(t)\|\leq B_\delta(t)$;
letting $\delta$ decrease to zero proves
\eqref{eq:small-section-norm-comparison}. This argument uses
the bound on $\|f'\|$ and remains valid at zeros of $f$.

The signed coordinates used for ordinary differentiation also
have forward solutions. To see this, the multiplicative wall
equations in the proof of Lemma~\ref{lem:forward} give
\[
 |N_i(t)|\leq |N_i(0)|e^t
\]
for any solution on $G=1$, with no sign restriction on the
walls. If $|N_i|\leq M$, the identity
$Q=2\sum_iN_i^2-(\sum_iN_i)^2$ and the constraint give
$p^2+s^2\leq1+9M^2$.
Thus the full state has norm at most $1+3M$.
The same continuation argument proves forward existence,
and every initially positive wall remains positive.

For $h,b>0$, define
\begin{equation}
 \Gamma(t)=C\left(\frac h2(1-e^{-2t})+bt\right),
 \qquad
 \Gamma'(t)=C(he^{-2t}+b).
 \label{eq:small-section-growth-integral}
\end{equation}
The conditions used below are
\begin{equation}
 Ch\leq\frac14,\qquad
 0<b\leq\frac1{16},\qquad
 T\geq0,\qquad CbT\leq\frac18.
 \label{eq:small-section-smallness}
\end{equation}
They imply $h\leq1/128$ and
$0\leq\Gamma(t)\leq1/4$ for $0\leq t\leq T$.

\begin{proposition}
\label{prop:small-section-orbit-control}
Suppose $h>0$ and \eqref{eq:small-section-smallness} holds.
Let $x=(p,s,N_1,N_2,N_3)$ satisfy $G(x)=1$, $p<0$,
$0<N_1\leq h$, and $\|\Pi x\|\leq b/2$.
For $0\leq t\leq T$, the actual orbit satisfies
\begin{equation}
 \begin{split}
 0<N_1(\phi_t x)&\leq he^{-2t},
       \qquad p(\phi_t x)\leq-\frac{15}{16},\\
 \|\Pi\phi_t x\|&\leq
       \|\Pi x\|e^{\Gamma(t)}<b.
 \end{split}
 \label{eq:small-section-orbit-control}
\end{equation}
In particular these conclusions hold for $x=\Xi_h(Z)$ with
$\|Z\|\leq b/2$.
\end{proposition}

\begin{proof}
First consider a time interval on which
\begin{equation}
 p\leq-\frac12,\qquad N_1\leq2h,\qquad
 \|\Pi\phi_t x\|\leq b.
 \label{eq:small-section-control-region}
\end{equation}
Positivity of $N_1$ and $2h\leq1/16$ place the four physical
coordinates in the signed box. The constraint selects its
negative root, so $p\leq-15/16$, and
\eqref{eq:small-section-transverse} gives
$N_1'/N_1\leq-2$. Consequently $N_1(t)\leq he^{-2t}$.

Write $Z(t)=\Pi\phi_t x$ and $n=N_1(t)$.
The last three rows of $\mathcal V(n,0)$ vanish.
Along the segment from $(n,0)$ to $(n,Z(t))$,
\eqref{eq:small-section-compact-derivatives} gives
\[
 \|Z'(t)\|\leq C\max(n,\|Z(t)\|)\|Z(t)\|
      \leq C(n+\|Z(t)\|)\|Z(t)\|.
\]
Thus $\|Z'(t)\|\leq\Gamma'(t)\|Z(t)\|$ on the interval
under consideration. Equation~\eqref{eq:small-section-norm-comparison}
with $\varepsilon=0$ yields the last bound in
\eqref{eq:small-section-orbit-control}, including its strict
inequality because
\[
 \|Z(0)\|e^{\Gamma(t)}\leq\frac b2 e^{1/4}<b.
\]

Initially all three inequalities in
\eqref{eq:small-section-control-region} are strict: the
constraint and the box estimate give $p\leq-15/16$,
while $N_1\leq h<2h$ and $\|Z(0)\|\leq b/2<b$.
On every closed interval where they hold, the preceding
estimates improve them strictly. Continuity therefore
extends such an interval past its right endpoint whenever
that endpoint is smaller than $T$. Taking the supremum of
these intervals proves
\eqref{eq:small-section-control-region} throughout $[0,T]$,
and hence \eqref{eq:small-section-orbit-control}.
The chart $\Xi_h(Z)$ satisfies the required initial conditions
by \eqref{eq:small-section-box}.
\end{proof}

\subsubsection{Ordinary initial derivatives}

For $y=(\ell,s,n_2,n_3)$, let
\[
 L(p,s,N_1,N_2,N_3)=(\log N_1,s,N_2,N_3),\qquad
 \widehat\Xi(y)=(-\zeta(E(y)),s,e^\ell,n_2,n_3).
\]
On the open domain where the initial radicand is positive,
the actual flow exists, and its endpoint has $p<0$ and $N_1>0$,
define
\[
 \Psi_t(y)=L\bigl(\phi_t\widehat\Xi(y)\bigr).
\]
The flow, the chart, and $L$ are jointly $C^2$ there.
The constraint and \eqref{eq:normalized-flow} give the local
identity
\begin{equation}
 \partial_t\Psi_t(y)=\mathcal W(\Psi_t(y)),
 \qquad \Psi_0(y)=y.
 \label{eq:small-section-mixed-flow}
\end{equation}
Because this identity holds on an open neighborhood,
differentiation in $y$ gives the ordinary variational equation
\begin{equation}
 J_v'(t)=D\mathcal W(\Psi_t(y))J_v(t),
 \qquad
 J_v(t)=D_y\Psi_t(y)v,\qquad J_v(0)=v.
 \label{eq:small-section-mixed-variation}
\end{equation}

For initial data on the fixed section, write
\begin{equation}
 U_{h,t}(Z)=\Psi_t(\log h,Z),\qquad
 H_{h,t}(Z)=\Pi\phi_t\Xi_h(Z).
 \label{eq:small-section-nonlinear-maps}
\end{equation}
The last three components of $U_{h,t}$ are $H_{h,t}$.
Their initial values are $(\log h,Z)$ and $Z$ respectively.

\begin{proposition}
\label{prop:small-section-variation-control}
Under \eqref{eq:small-section-smallness}, with $h>0$,
the maps in \eqref{eq:small-section-nonlinear-maps} are
differentiable at every $\|Z\|\leq b/2$ for
$0\leq t\leq T$. For $\|Z\|,\|W\|\leq b/2$,
\begin{align}
 \|D U_{h,t}(Z)\|&\leq e^{\Gamma(t)}\leq e^{1/4}<2,
       \label{eq:small-section-variation-size}\\
 \|U_{h,t}(Z)-U_{h,t}(W)\|
       &\leq e^{1/4}\|Z-W\|,
       \label{eq:small-section-flow-comparison}\\
 \|D U_{h,t}(Z)-D U_{h,t}(W)\|
       &\leq8Ct\|Z-W\|.
       \label{eq:small-section-variation-comparison}
\end{align}
The derivative comparison
\eqref{eq:small-section-variation-comparison} also holds
with $H_{h,t}$ in place of $U_{h,t}$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:small-section-orbit-control} places each
orbit in the open regularity domain of $\Psi$ and gives
\[
 \|E(U_{h,t}(Z))\|\leq he^{-2t}+b,\qquad
 U_{h,t}(Z)\in\mathcal D.
\]
It follows from \eqref{eq:small-section-log-derivatives}
that the coefficient in
\eqref{eq:small-section-mixed-variation} has norm at most
$\Gamma'(t)$. The inclusion $v\mapsto(0,v)$ has norm one,
so \eqref{eq:small-section-norm-comparison} proves
\eqref{eq:small-section-variation-size}. The mean value
theorem on the convex ball $\|Z\|\leq b/2$ gives
\eqref{eq:small-section-flow-comparison}. Ordinary
differentiability at its boundary follows from the same
open regularity domain.

For the final estimate, fix $v\in\R^3$ and put
\[
 J_Z(t)=D U_{h,t}(Z)v,\quad
 J_W(t)=D U_{h,t}(W)v,\quad
 A_Z(t)=D\mathcal W(U_{h,t}(Z)).
\]
Define $A_W$ in the same way. The difference of the two
variational equations is
\[
 (J_Z-J_W)'=A_Z(J_Z-J_W)+(A_Z-A_W)J_W.
\]
Equations \eqref{eq:small-section-log-lipschitz},
\eqref{eq:small-section-flow-comparison}, and
\eqref{eq:small-section-variation-size} imply
\[
 \|A_Z-A_W\|\leq2C\|Z-W\|,\qquad
 \|J_W(t)\|\leq2\|v\|.
\]
The difference starts at zero. Applying
\eqref{eq:small-section-norm-comparison} with
$\varepsilon=4C\|Z-W\|\|v\|$ therefore gives
\[
 \|J_Z(t)-J_W(t)\|
   \leq4Ct\,e^{\Gamma(t)}\|Z-W\|\|v\|
   \leq8Ct\|Z-W\|\|v\|.
\]
Taking the operator norm proves
\eqref{eq:small-section-variation-comparison}.
Projection onto the last three coordinates has norm one,
which gives the assertion for $H_{h,t}$.
\end{proof}

The reference orbit has zero transverse coordinates, so
$H_{h,t}(0)=0$. Its initial derivative is precisely the
map $Y_h(t)$ of \eqref{eq:small-section-flow-differential}.
Define the remainder relative to the limiting transfer by
\begin{equation}
 R_{h,t}(Z)=H_{h,t}(Z)-\mathcal T(h)Z.
 \label{eq:small-section-remainder}
\end{equation}

\begin{proposition}
\label{prop:small-section-nonlinear-remainder}
For $h>0$ satisfying \eqref{eq:small-section-smallness},
$0\leq t\leq T$, and $\|Z\|\leq b/2$, the remainder is
differentiable at $Z$ and satisfies
\begin{align}
 \|R_{h,t}(Z)\|
      &\leq4Ct\|Z\|^2+6he^{-2t}\|Z\|,
      \label{eq:small-section-remainder-value}\\
 \|D R_{h,t}(Z)\|
      &\leq8Ct\|Z\|+6he^{-2t}.
      \label{eq:small-section-remainder-derivative}
\end{align}
\end{proposition}

\begin{proof}
The derivative splits as
\[
 D R_{h,t}(Z)=
   D H_{h,t}(Z)-D H_{h,t}(0)
      +Y_h(t)-\mathcal T(h).
\]
Proposition~\ref{prop:small-section-variation-control}
and \eqref{eq:small-section-reference-tail} prove
\eqref{eq:small-section-remainder-derivative}.
To recover the value, set $g(\theta)=R_{h,t}(\theta Z)$
for $0\leq\theta\leq1$. Then $g(0)=0$ and
\[
 \|g'(\theta)\|
   \leq8Ct\theta\|Z\|^2+6he^{-2t}\|Z\|.
\]
Norm comparison with the scalar polynomial
$4Ct\theta^2\|Z\|^2+6he^{-2t}\theta\|Z\|$
at $\theta=1$ proves \eqref{eq:small-section-remainder-value}.
\end{proof}

\begin{theorem}[Transport at logarithmic time]
\label{thm:small-section-logarithmic-transport}
There exists $h_*>0$ such that, for every $0<h\leq h_*$,
$C_0>0$, and $q>2$, there are $K>0$ and $a_*>0$
with the following property. If $0<a\leq a_*$ and
$\|Z\|\leq C_0a$, put
\[
 T=\frac q2\log(1/a).
\]
The exact flow through $\Xi_h(Z)$ exists at time $T$, and
\begin{equation}
 0<N_1(\phi_T\Xi_h(Z))\leq ha^q,\qquad
 H_{h,T}(Z)=\mathcal T(h)Z+R_{h,T}(Z).
 \label{eq:small-section-logarithmic-transfer}
\end{equation}
The remainder has an ordinary derivative in $Z$ and
\begin{equation}
 \begin{split}
 \|R_{h,T}(Z)\|&\leq Ka^2(1+|\log a|),\\
 \|D R_{h,T}(Z)\|&\leq Ka(1+|\log a|).
 \end{split}
 \label{eq:small-section-logarithmic-remainder}
\end{equation}
Here the derivative is taken with $h$ and $T$ fixed.
\end{theorem}

\begin{proof}
Take $h_*=1/(4C)$ and set $b=2C_0a$.
Since $a|\log a|\to0$ as $a\downarrow0$, there is an
$a_*\leq1$ such that
\[
 2C_0a\leq\frac1{16},\qquad
 C(2C_0a)\frac q2\log(1/a)\leq\frac18
 \quad(0<a\leq a_*).
\]
Thus \eqref{eq:small-section-smallness} holds.
Proposition~\ref{prop:small-section-orbit-control} gives
the wall bound because $e^{-2T}=a^q$.
Proposition~\ref{prop:small-section-nonlinear-remainder}
gives the more explicit estimates
\begin{align*}
 \|R_{h,T}(Z)\|
     &\leq4CC_0^2a^2T+6hC_0a^{q+1},\\
 \|D R_{h,T}(Z)\|
     &\leq8CC_0aT+6ha^q.
\end{align*}
For $a\leq1$ and $q>2$, one has
$a^{q+1}\leq a^2$ and $a^q\leq a$.
Hence \eqref{eq:small-section-logarithmic-remainder}
holds with
\[
 K=\max\{2CC_0^2q+6hC_0,\ 4CC_0q+6h\}>0.
\]
\end{proof}

The theorem controls the full transverse displacement and
its ordinary derivative while the strong wall decreases
from $h$ to at most $ha^q$. For the radial phase, a finer
estimate comes from the cancellation in the transported
quadratic form \eqref{eq:small-section-quadratic-drift}.
We turn next to that scalar estimate before following the
orbit to a core entrance.

\subsection{Radial phase during the initial decay}
\label{sec:small-section-radial}

The radial phase changes less than the full transverse vector.
The rotation visible in
\eqref{eq:small-section-perturbed-equations} makes no
contribution to the Euclidean radius when the strong wall
vanishes. The transported quadratic form retains this
cancellation at positive strong wall. Its drift has an
additional small factor, which removes the logarithmic
loss from the phase estimate and its initial derivative.

For $Z=(s,n_2,n_3)$, write
\[
 v=n_2-n_3,\qquad w=n_2+n_3,\qquad
 \varrho(Z)=\sqrt{s^2+v^2},\qquad
 \mathcal J(n,Z)=\mathcal Q(n;s,v).
\]
The function $\varrho$ is the Euclidean radius in the shear
and wall-difference coordinates. We continue to use maximum
norms for $Z$, for $(n,Z)$, and for their derivatives.

\subsubsection{The vanishing drift coefficients}

Use the coefficients $A,C,K$ of
\eqref{eq:small-section-coefficients} to define
\begin{equation}
 \begin{aligned}
 g(n)&=(A^2,\,2AK,\,K^2+C^2),\\
 k(n)&=(0,\,AK,\,K^2+C^2),\\
 o(n)&=(AK,\,K^2+C^2-A^2,\,-AK).
 \end{aligned}
 \label{eq:radial-coefficient-vectors}
\end{equation}
The coefficients on the right are evaluated at $n$.
Thus $\mathcal J(n,Z)=g(n)\cdot(s^2,sv,v^2)$.
On the negative constraint branch put
\[
 \Delta_Q=v^2-2nw,\qquad
 \Delta_z=\sqrt{\mathcal D_n(Z)}-z(n).
\]
These are the differences in
\eqref{eq:small-section-differences}. Define
\begin{equation}
 \begin{split}
 m(n,Z)={}&n(\Delta_Q-2\Delta_z)g'(n)
               +2\Delta_Qg(n)+2\Delta_zk(n)
               +2\sqrt3\,w\,o(n),\\
 \mathcal L(n,Z)={}&m(n,Z)\cdot(s^2,sv,v^2).
 \end{split}
 \label{eq:radial-drift-coefficients}
\end{equation}
Proposition~\ref{prop:small-section-quadratic-drift} gives
the exact identity
\begin{equation}
 \frac{\dd}{\dd t}\mathcal J(N_1(t),\Pi x(t))
       =\mathcal L(N_1(t),\Pi x(t))
 \label{eq:radial-drift-identity}
\end{equation}
along the constrained flow wherever $p<0$ and $N_1^2<1$.

All coefficient functions in
\eqref{eq:radial-drift-coefficients} are smooth on a
neighborhood of the signed box
$|n|,\|Z\|\leq1/16$. Two identities determine their size:
\begin{equation}
 m(n,0)=0,\qquad Dm(0,0)=0.
 \label{eq:radial-drift-vanishing}
\end{equation}
The first follows from $\Delta_Q=\Delta_z=w=0$ at $Z=0$.
For the second, both differences have zero value and zero
first derivative at the origin, and $o(0)=0$.
In particular, the term linear in $w$ also has zero
first derivative there.

There is a constant $B\geq1$ such that on this box
\begin{equation}
 \begin{split}
 \|m(n,Z)\|&\leq B(|n|+\|Z\|)\|Z\|,\\
 \|Dm(n,Z)\|&\leq B(|n|+\|Z\|),\\
 \|\partial_n m(n,Z)\|&\leq B\|Z\|.
 \end{split}
 \label{eq:radial-coefficient-bounds}
\end{equation}
Indeed, a compact bound on the Hessian makes $Dm$
Lipschitz on the box. Comparing $Dm(n,Z)$ with $Dm(0,0)$
gives the second inequality. Integrating this bound on the
segment from $(n,0)$ to $(n,Z)$ gives the first, by
\eqref{eq:radial-drift-vanishing}. Finally,
$\partial_n m(n,0)=0$; comparing the derivatives at
$(n,0)$ and $(n,Z)$ gives the third.

We may choose the same $B$ so that
\begin{equation}
 \begin{split}
 \|D\mathcal J(n,Z)\|&\leq B\|Z\|,\\
 \|g(n)-g(0)\|&\leq B|n|,\qquad
 \|g'(n)\|\leq B.
 \end{split}
 \label{eq:radial-gram-bounds}
\end{equation}
For the first inequality, $D\mathcal J(n,0)=0$ because
$\mathcal J$ is quadratic in $s,v$. A compact Hessian
bound and the same segment comparison apply. The other
two inequalities follow from a compact derivative bound
for $g$, with $g(0)=(1,0,1)$.

For a coefficient vector $a$, the quadratic polynomial
$a_1s^2+a_2sv+a_3v^2$ has absolute value at most
$2\|a\|(s^2+v^2)$. Its differential, when
$|s|\leq r$, $|v|\leq2r$, $|\delta s|\leq d$, and
$|\delta v|\leq2d$, has absolute value at most
\[
 12\|\delta a\|r^2+24\|a\|rd.
\]
These bounds follow by expanding the three monomials and
using $|sv|\leq s^2+v^2$. Apply them to $a=m(n,Z)$,
and use \eqref{eq:small-section-quadratic-lower}.
For $0\leq n\leq1/16$ and $\|Z\|\leq1/16$ we obtain
\begin{equation}
 \begin{split}
 |\mathcal L(n,Z)|
     &\leq C(n\|Z\|+\|Z\|^2)\mathcal J(n,Z),\\
 \|D_Z\mathcal L(n,Z)\|
     &\leq C(n\|Z\|^2+\|Z\|^3),\\
 |\partial_n\mathcal L(n,Z)|
     &\leq C\|Z\|^3,
 \end{split}
 \label{eq:radial-drift-bounds}
\end{equation}
with $C=36B$. The last line uses the third bound in
\eqref{eq:radial-coefficient-bounds}, keeping the strong-wall
direction separate from the transverse directions.

We also need to compare the transported and Euclidean
radii. The bounds \eqref{eq:small-section-coefficient-bounds}
give $\|g(n)-g(0)\|\leq4n$ for $0\leq n\leq1/16$.
Consequently
\begin{equation}
 \begin{split}
 |\mathcal J(n,Z)-\varrho(Z)^2|
      &\leq8n\varrho(Z)^2,\\
 \tfrac12\varrho(Z)^2
      &\leq\mathcal J(n,Z)\leq2\varrho(Z)^2.
 \end{split}
 \label{eq:radial-quadratic-comparison}
\end{equation}
The lower bound is \eqref{eq:small-section-quadratic-lower}.
For $\varrho(Z)>0$, rationalizing the two square roots gives
\[
 |\sqrt{\mathcal J(n,Z)}-\varrho(Z)|
      \leq8n\varrho(Z).
\]
When $\varrho(Z)=0$, both sides vanish.
If $\|Z\|\leq b$, then $|s|\leq b$, $|v|\leq2b$,
and $\varrho(Z)\leq3b$. Hence
\begin{equation}
 \sqrt{\mathcal J(n,Z)}\leq4b,\qquad
 |\sqrt{\mathcal J(n,Z)}-\varrho(Z)|\leq24nb.
 \label{eq:radial-endpoint-value}
\end{equation}

\subsubsection{The accumulated radial displacement}

Choose $C\geq32$ large enough for
\eqref{eq:radial-drift-bounds},
\eqref{eq:radial-gram-bounds}, and the estimates of
Section~\ref{sec:small-section-nonlinear}, and fix this
constant. We impose
\begin{equation}
 h>0,\qquad Ch\leq\frac14,\qquad
 0<b\leq\frac1{16},\qquad
 T\geq0,\qquad CbT\leq\frac18.
 \label{eq:radial-smallness}
\end{equation}
For $\|Z\|\leq b/2$, write
\begin{equation}
 \begin{split}
 \nu_t(Z)&=N_1(\phi_t\Xi_h(Z)),\qquad
 Z_t=H_{h,t}(Z),\\
 J_t(Z)&=\mathcal J(\nu_t(Z),Z_t),\qquad
 r_t(Z)=\sqrt{J_t(Z)}.
 \end{split}
 \label{eq:radial-observables}
\end{equation}
The height $h$ is fixed in this notation.
In particular, $J_0(Z)=\mathcal J(h,Z)$ and
$r_0(Z)/\sqrt3=\Phi_h(Z)$.

\begin{proposition}
\label{prop:radial-value-control}
Under \eqref{eq:radial-smallness}, for $\|Z\|\leq b/2$
and $0\leq t\leq T$,
\begin{align}
 \tfrac12J_0(Z)&\leq J_t(Z)\leq2J_0(Z),
       \label{eq:radial-nondegeneration}\\
 |r_t(Z)-r_0(Z)|
       &\leq Chb^2+2Cb^3t,
       \label{eq:radial-accumulated-value}\\
 |\varrho(Z_t)-r_0(Z)|
       &\leq Chb^2+2Cb^3t+24hbe^{-2t}.
       \label{eq:radial-full-value}
\end{align}
The value estimates include $\varrho(Z)=0$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:small-section-orbit-control} gives
$0<\nu_t\leq he^{-2t}$ and $\|Z_t\|\leq b$.
By \eqref{eq:radial-drift-identity} and
\eqref{eq:radial-drift-bounds},
\begin{equation}
 |J_t'|\leq
 C(\nu_t\|Z_t\|+\|Z_t\|^2)J_t
 \leq C(he^{-2t}+b)J_t.
 \label{eq:radial-relative-drift}
\end{equation}
In the last step we used $\|Z_t\|\leq b\leq1$.
Multiplying the two differential inequalities by
$e^{-\Gamma(t)}$ and $e^{\Gamma(t)}$, respectively, where
$\Gamma$ is \eqref{eq:small-section-growth-integral}, gives
\[
 J_0e^{-\Gamma(t)}\leq J_t\leq J_0e^{\Gamma(t)}.
\]
Since $\Gamma(t)\leq1/4$ and $e^{1/4}<2$, this proves
\eqref{eq:radial-nondegeneration} without dividing by $J_t$.

If $J_0=0$, the upper bound forces $J_t=0$ throughout,
and \eqref{eq:radial-accumulated-value} follows.
Otherwise the lower bound keeps $r_t>0$, and
\eqref{eq:radial-relative-drift}, before its last
simplification, yields
\[
 |r_t'|=\frac{|J_t'|}{2r_t}
   \leq\frac C2(\nu_tb+b^2)r_t
   \leq2C(\nu_tb^2+b^3).
\]
Here $r_t\leq4b$ follows from
\eqref{eq:radial-endpoint-value}. Comparing with the
primitive
$Chb^2(1-e^{-2t})+2Cb^3t$ proves
\eqref{eq:radial-accumulated-value}.
Finally, \eqref{eq:radial-endpoint-value} at the endpoint
gives $|r_t-\varrho(Z_t)|\leq24hbe^{-2t}$.
The triangle inequality proves \eqref{eq:radial-full-value}.
\end{proof}

\subsubsection{Initial derivatives on a radial annulus}

For differentiation of the radius, assume in addition that
\begin{equation}
 \varrho(Z)\geq cb,\qquad c>0.
 \label{eq:radial-annulus}
\end{equation}
Equations \eqref{eq:radial-quadratic-comparison} and
\eqref{eq:radial-nondegeneration} give
\begin{equation}
 r_t(Z)\geq\frac{cb}{2},\qquad
 \varrho(Z_t)\geq\frac{cb}{4}.
 \label{eq:radial-positive-radii}
\end{equation}
These positive lower bounds provide ordinary neighborhoods
on which both square roots are smooth.

\begin{proposition}
\label{prop:radial-derivative-control}
For every $c>0$ there is $K_c>0$ such that, under
\eqref{eq:radial-smallness} and
\eqref{eq:radial-annulus}, with $\|Z\|\leq b/2$ and
$0\leq t\leq T$,
\begin{align}
 \|D(r_t-r_0)(Z)\|&\leq K_c(hb+b^2t),
       \label{eq:radial-accumulated-derivative}\\
 \|D(r_t-\varrho\circ H_{h,t})(Z)\|
       &\leq K_c\nu_t(Z).
       \label{eq:radial-endpoint-derivative}
\end{align}
All derivatives are ordinary initial derivatives at fixed
$h,t$. The constant $K_c$ is independent of $h,b,T$.
\end{proposition}

\begin{proof}
First recover the strong-wall derivative from its
logarithm. Proposition~\ref{prop:small-section-variation-control}
gives $\|D U_{h,t}(Z)\|\leq2$, and $\log\nu_t$ is its
first component. Since $\nu_t>0$,
\begin{equation}
 \|D\nu_t(Z)\|\leq2\nu_t(Z),\qquad
 \|D H_{h,t}(Z)\|\leq2,\qquad
 \|D(\nu_t,H_{h,t})(Z)\|\leq2.
 \label{eq:radial-state-derivative}
\end{equation}
The last bound uses $\nu_t\leq1$. In the rest of the
proof $D$ denotes differentiation in the initial variable.
Put
\[
 F_t(Z)=\mathcal L(\nu_t(Z),H_{h,t}(Z)),
 \qquad V_t(Z)=\frac{F_t(Z)}{2r_t(Z)}.
\]
The chain rule, \eqref{eq:radial-gram-bounds}, and the
three estimates in \eqref{eq:radial-drift-bounds} give
\begin{equation}
 \begin{split}
 \|D J_t\|&\leq2Cb,\\
 |F_t|&\leq C(\nu_tb+b^2)J_t,\\
 \|D F_t\|&\leq4C(\nu_tb^2+b^3).
 \end{split}
 \label{eq:radial-composed-derivatives}
\end{equation}
For the last inequality the strong-wall contribution is
at most $2C\nu_tb^3$, whereas the transverse contribution
is at most $2C(\nu_tb^2+b^3)$. Since $b\leq1$, their sum
has the stated bound.

Using \eqref{eq:radial-positive-radii}, differentiation of
the square root and of its time rate gives
\begin{equation*}
 D r_t=\frac{D J_t}{2r_t},\qquad
 D V_t=\frac{D F_t}{2r_t}
             -\frac{F_t}{2J_t}D r_t.
\end{equation*}
It follows that, for a constant depending only on $c$,
\begin{equation*}
 \|D r_t\|\leq K_c,\qquad
 \|D V_t\|\leq K_c(\nu_tb+b^2).
\end{equation*}
The actual flow and the positive square root defining
$r_t$ are jointly $C^2$ on an open neighborhood of each
point under consideration. The local time identity
$\partial_t r_t=V_t$ therefore implies, for every fixed
initial direction $u$,
\[
 \frac{\dd}{\dd t}\bigl(D r_t(Z)u\bigr)=D V_t(Z)u.
\]
Compare its absolute derivative with
$K_c\|u\|(hbe^{-2t}+b^2)$.
The primitive
$K_c\|u\|\bigl(hb(1-e^{-2t})/2+b^2t\bigr)$
gives \eqref{eq:radial-accumulated-derivative} after taking
the operator norm.

It remains to compare the two endpoint radii at the
derivative level. Define the quadratic defect
\[
 \mathcal E(n,Z)=\mathcal J(n,Z)-\varrho(Z)^2
       =(g(n)-g(0))\cdot(s^2,sv,v^2).
\]
The quadratic differential estimate used above and
\eqref{eq:radial-gram-bounds} give, for a direction
$(\eta,W)$,
\[
 |D\mathcal E(n,Z)(\eta,W)|
   \leq12C|\eta|\|Z\|^2+24C|n|\|Z\|\|W\|.
\]
Let $S_t(Z)=\varrho(H_{h,t}(Z))^2$.
Composing with the actual state and using
\eqref{eq:radial-state-derivative} yields
\begin{equation}
 \|D(J_t-S_t)\|
    \leq24C\nu_tb^2+48C\nu_tb
    \leq72C\nu_tb.
 \label{eq:radial-defect-derivative}
\end{equation}
Both $J_t$ and $S_t$ are positive by
\eqref{eq:radial-positive-radii}. The exact differential
identity
\begin{equation}
 D(r_t-\sqrt{S_t})
   =\frac{D(J_t-S_t)}{2\sqrt{S_t}}
       +\frac{\sqrt{S_t}-r_t}{2r_t\sqrt{S_t}}D J_t
 \label{eq:radial-root-difference-derivative}
\end{equation}
preserves the small difference of the two radii.
Use \eqref{eq:radial-defect-derivative},
$|r_t-\sqrt{S_t}|\leq24\nu_tb$ from
\eqref{eq:radial-endpoint-value}, and
$\|D J_t\|\leq2Cb$ from
\eqref{eq:radial-composed-derivatives}.
Each term on the right of
\eqref{eq:radial-root-difference-derivative} is bounded
by a constant depending on $c$ times $\nu_t$.
This proves \eqref{eq:radial-endpoint-derivative}, after
enlarging $K_c$ to cover both conclusions.
\end{proof}

Define the phase error
\begin{equation}
 E_{h,t}(Z)=\frac{\varrho(H_{h,t}(Z))}{\sqrt3}-\Phi_h(Z)
          =\frac{\varrho(Z_t)-r_0(Z)}{\sqrt3}.
 \label{eq:radial-phase-error}
\end{equation}
Combining the two parts of
Proposition~\ref{prop:radial-derivative-control}, and using
$\nu_t\leq he^{-2t}$, gives
\begin{equation}
 \|D E_{h,t}(Z)\|
       \leq K_c(hb+b^2t+he^{-2t})
 \label{eq:radial-full-derivative}
\end{equation}
on the annulus \eqref{eq:radial-annulus}. The value estimate
comes from \eqref{eq:radial-full-value}; division by
$\sqrt3>1$ only decreases its right-hand side.

\begin{theorem}[Radial phase approximation]
\label{thm:small-section-radial-approximation}
There exists $h_*>0$ such that for every $0<h\leq h_*$ and
$c_0,C_0>0$ there is a constant $K>0$ with the following
property. For each $q>2$ there is $a_*>0$ such that, if
\[
 0<a\leq a_*,\qquad
 \|Z\|\leq C_0a,\qquad \varrho(Z)\geq c_0a,\qquad
 T=\frac q2\log(1/a),
\]
then the actual flow through $\Xi_h(Z)$ exists at $T$,
$E_{h,T}$ has an ordinary derivative at $Z$, and
\begin{equation}
 |E_{h,T}(Z)|\leq Ka^2,\qquad
 \|D E_{h,T}(Z)\|\leq Ka.
 \label{eq:radial-logarithmic-approximation}
\end{equation}
The derivative is taken with $h,T$ fixed.
The constant $K$ can be chosen before $q$.
\end{theorem}

\begin{proof}
Take $h_*=1/(4C)$, $b=2C_0a$, and $c=c_0/(2C_0)$.
For each fixed $q>2$, the limit $a|\log a|\to0$ allows
us to choose $a_*\leq1$ so that
\begin{equation}
 2C_0a\leq\frac1{16},\qquad
 C(2C_0a)T\leq\frac18,\qquad aT\leq1
 \quad(0<a\leq a_*).
 \label{eq:radial-cutoff-smallness}
\end{equation}
The orbit exists and satisfies all previous estimates.
Since $e^{-2T}=a^q$, its phase value error obeys
\[
 |E_{h,T}(Z)|
   \leq4CC_0^2ha^2+16CC_0^3a^3T
                      +48C_0ha^{q+1}.
\]
The middle term is at most $C_0^2a^2$ by the second
condition in \eqref{eq:radial-cutoff-smallness}, and
$a^{q+1}\leq a^2$. Thus the value constant may be taken
to be
\[
 K_{\mathrm v}=4CC_0^2h+C_0^2+48C_0h.
\]
Equation~\eqref{eq:radial-full-derivative} gives a constant
$K_{\mathrm d}$ depending only on $c_0,C_0$ such that
\[
 \|D E_{h,T}(Z)\|
      \leq K_{\mathrm d}(ha+a^2T+ha^q).
\]
For example,
$K_{\mathrm d}=K_c(2C_0+4C_0^2+1)$ suffices.
Now $aT\leq1$ and $a^q\leq a$, so the last bound is
at most $K_{\mathrm d}(2h+1)a$.
Taking
$K=\max\{K_{\mathrm v},K_{\mathrm d}(2h+1)\}$
proves \eqref{eq:radial-logarithmic-approximation}.
This choice is independent of $q$.
\end{proof}

Return to the curves $Z_\varsigma(\rho)=(\varsigma\rho,n_2,n_3)$
of Section~\ref{sec:small-section-transport}. For
\begin{equation}
 \varsigma\in\{-1,1\},\qquad
 0\leq\varepsilon\leq\frac1{64},\qquad
 0\leq n_2,n_3\leq2\varepsilon a,
 \label{eq:radial-shear-family}
\end{equation}
define the phase after the initial decay by
\[
 f(\rho)=\frac{\varrho(H_{h,T}(Z_\varsigma(\rho)))}{\sqrt3},
 \qquad T=\frac q2\log(1/a).
\]
The time $T$ is fixed along the entire interval $[a,2a]$.

\begin{corollary}
\label{cor:small-section-shear-monotonicity}
For each $0<h\leq h_*$ there is $K>0$ such that, for
every $q>2$, the following holds for all sufficiently
small $a>0$, uniformly over
\eqref{eq:radial-shear-family}. The function $f$ has an
ordinary derivative at every $\rho\in[a,2a]$, and
\begin{equation}
 \begin{split}
 |f(\rho)-\Phi_h(Z_\varsigma(\rho))|&\leq Ka^2,\\
 \left|f'(\rho)
       -\frac{\dd}{\dd\rho}\Phi_h(Z_\varsigma(\rho))\right|
       &\leq Ka,\\
 \frac1{4\sqrt3}\leq f'(\rho)&\leq\frac2{\sqrt3}+1.
 \end{split}
 \label{eq:radial-shear-monotonicity}
\end{equation}
In particular, $f$ is strictly increasing. For
$a\leq x\leq y\leq2a$,
\begin{equation}
 \frac{y-x}{4\sqrt3}
      \leq f(y)-f(x)
      \leq\left(\frac2{\sqrt3}+1\right)(y-x).
 \label{eq:radial-shear-secants}
\end{equation}
\end{corollary}

\begin{proof}
Equation~\eqref{eq:small-section-shear-annulus} gives
$\|Z_\varsigma(\rho)\|\leq2a$ and
$\varrho(Z_\varsigma(\rho))\geq a$.
Apply Theorem~\ref{thm:small-section-radial-approximation}
with $c_0=1$ and $C_0=2$.
Since $Z_\varsigma'=(\varsigma,0,0)$ has maximum norm one,
the chain rule gives the first two inequalities in
\eqref{eq:radial-shear-monotonicity}.
Proposition~\ref{prop:small-section-reference-slope}
bounds the reference derivative between
$1/(2\sqrt3)$ and $2/\sqrt3$.
Reduce the scale threshold so that
$Ka\leq1/(4\sqrt3)\leq1$.
The third line follows, and the mean value theorem gives
strict monotonicity and \eqref{eq:radial-shear-secants}.
\end{proof}

The actual phase after the initial decay thus has a
uniform positive derivative on both shear families.
We next carry its comparison with $\Phi_h$ through the
remaining passage to a core entrance, keeping track of
the arrival time and the entrance coordinates.

\subsection{From the small section to core coordinates}
\label{sec:small-section-projection}

After the initial decay, the shear still has size $a$, whereas
the denominator $1+p$ of the core coordinates has size $a^2$.
The core radius is consequently large. Its reciprocal is the
quantity that remains comparable to the radial phase of the
preceding subsection. To make this comparison also at the level
of derivatives, we retain the small factors in the weak walls
and then rescale the coordinate change by $a$.

Throughout this subsection, finite-dimensional norms are maximum
norms. We enlarge the constant $C\geq32$ from
Sections~\ref{sec:small-section-nonlinear}
and~\ref{sec:small-section-radial} when necessary, and thereafter
keep it fixed.

\subsubsection{Weak-wall factors}

For $X=(n,s,w_2,w_3)$, let
\[
 g_\pm(X)=Q(n,w_2,w_3)-1+\zeta(X)\pm\sqrt3s,
 \qquad \zeta(X)=\sqrt{1-s^2-Q(n,w_2,w_3)}.
\]
These are the two weak-wall rates. They are smooth on a
neighborhood of $\|X\|\leq1/16$ and vanish at zero.
Compact derivative bounds, the mean value theorem, and
$\|DE\|\leq1$ in logarithmic coordinates give
\begin{equation}
 \max\{|g_+(X)|,|g_-(X)|\}\leq C\|X\|,
 \qquad
 \|D(g_\pm\circ E)(y)\|\leq C
 \quad(\|E(y)\|\leq1/16).
 \label{eq:projection-weak-rates}
\end{equation}

\begin{lemma}
\label{lem:small-section-weak-factors}
Suppose $h>0$ and \eqref{eq:small-section-smallness} holds.
For $Z=(s,n_2,n_3)$ with $\|Z\|<b/2$ and $i=2,3$,
there are positive $C^2$ functions
$\mu_i(Z)$, defined on ordinary neighborhoods of these points,
such that
\begin{equation}
 \begin{split}
 N_i(\phi_T\Xi_h(Z))&=n_i\mu_i(Z),\\
 |\log\mu_i(Z)|&\leq\frac14,\qquad
 \frac12<\mu_i(Z)<2,\\
 \|D\log\mu_i(Z)\|&\leq2CT,\qquad
 \|D\mu_i(Z)\|\leq4CT.
 \end{split}
 \label{eq:projection-weak-multipliers}
\end{equation}
For a direction $v=(v_s,v_2,v_3)$ with $v_i=0$,
\begin{equation}
 \bigl|D_Z[N_i(\phi_T\Xi_h(Z))]v\bigr|
       \leq8CT\,|N_i(\phi_T\Xi_h(Z))|\,\|v\|.
 \label{eq:projection-weak-direction}
\end{equation}
\end{lemma}

\begin{proof}
Use the actual logarithmic-coordinate flow $U_{h,t}$ and put
\[
 L_i(Z)=\int_0^T g_i(E(U_{h,t}(Z)))\dd t,
 \qquad \mu_i(Z)=e^{L_i(Z)},
 \qquad g_2=g_+,\quad g_3=g_-.
\]
The scalar wall equation gives the first identity in
\eqref{eq:projection-weak-multipliers}, including at zero or
signed initial walls. The orbit estimate and
\eqref{eq:projection-weak-rates} imply
\[
 |L_i(Z)|\leq C\int_0^T(he^{-2t}+b)\dd t
       \leq\frac{Ch}{2}+CbT\leq\frac14.
\]
Since $e^{1/4}<2$, this gives both multiplier bounds.

The actual flow is jointly $C^2$ on a neighborhood of the
compact time segment. Differentiating its rate integral at
fixed $T$, and using $\|D_ZU_{h,t}\|\leq2$, yields
\[
 \|DL_i(Z)\|\leq\int_0^T 2C\dd t=2CT.
\]
The same regularity permits a second differentiation under
the finite integral, so $L_i$ and $\mu_i$ are $C^2$.
The chain rule gives $\|D\mu_i\|\leq4CT$.
Finally, when $v_i=0$, differentiation of the wall
identity leaves only $n_iD\mu_i\,v$.
Its absolute value is at most $4CT|n_i|\|v\|$.
The lower bound $\mu_i>1/2$ gives
$|n_i|\leq2|N_i(\phi_T\Xi_h(Z))|$ and proves
\eqref{eq:projection-weak-direction}.
\end{proof}

Fix the shear families \eqref{eq:radial-shear-family}, and write
\begin{equation}
 \begin{split}
 T&=\frac q2\log(1/a),\qquad
 x(\rho)=\phi_T\Xi_h(Z_\varsigma(\rho)),\\
 x(\rho)&=(p(\rho),s(\rho),n(\rho),w_2(\rho),w_3(\rho)),\\
 X(\rho)&=(n(\rho),s(\rho),w_2(\rho),w_3(\rho)),
       \qquad a\leq\rho\leq2a.
 \end{split}
 \label{eq:projection-cutoff-state}
\end{equation}
All derivatives in $\rho$ below keep $a,h,q,n_2,n_3$ fixed;
in particular they keep $T$ fixed.
For an arbitrary four-coordinate state $X=(n,s,w_2,w_3)$,
define
\begin{equation}
 \begin{split}
 d(X)&=s^2+Q(n,w_2,w_3)
      =s^2+n^2+(w_2-w_3)^2-2n(w_2+w_3),\\
 \mathcal H(X)&=\frac{d(X)}{1+\sqrt{1-d(X)}}.
 \end{split}
 \label{eq:projection-height}
\end{equation}
When $d(X)<1$, rationalization gives
$\mathcal H(X)=1-\sqrt{1-d(X)}$.
Consequently, on the negative constraint branch,
\[
 \mathcal H(X)=1+p.
\]

\begin{proposition}
\label{prop:small-section-core-coordinates}
There is $h_*>0$ such that, for every $0<h\leq h_*$ and
$q>2$, the following holds for all sufficiently small $a>0$,
uniformly over \eqref{eq:radial-shear-family}.
The state \eqref{eq:projection-cutoff-state} exists, has ordinary
derivatives in $\rho$, and satisfies
\begin{equation}
 \begin{split}
 p&\leq-\frac{15}{16},\qquad
       0<n\leq ha^q,\qquad \|X\|\leq8a,\qquad \|X'\|\leq2,\\
 \frac{3a}{4}&\leq\varsigma s\leq\frac{9a}{4},
       \qquad |n'|\leq2n,\\
 \frac{n_i}{2}&\leq w_i\leq2n_i,\qquad
       |w_i'|\leq8CTw_i\leq\frac{8Cw_i}{a}
       \quad(i=2,3).
 \end{split}
 \label{eq:projection-cutoff-bounds}
\end{equation}
Its height $A=1+p$ is positive, and
\begin{equation}
 \frac{a^2}{4}\leq A\leq6a^2,\qquad |A'|\leq512a.
 \label{eq:projection-height-bounds}
\end{equation}
The actual core coordinates
\[
 Y(\rho)=(M,U,V,W)=\frac{\sqrt3}{A}(s,n,w_2,w_3)
\]
have ordinary derivatives and obey
\begin{equation}
 \begin{aligned}
 \frac1{8a}\leq\varsigma M&\leq\frac{18}{a},
       &0<U&\leq8ha^{q-2},\\
 \frac{n_2}{12a^2}\leq V&\leq\frac{16n_2}{a^2},
       &\frac{n_3}{12a^2}\leq W&\leq\frac{16n_3}{a^2},\\
 0\leq V+W&\leq\frac{64\varepsilon}{a},
       &0\leq VW&\leq\frac{256n_2n_3}{a^4}.
 \end{aligned}
 \label{eq:projection-coordinate-bounds}
\end{equation}
\end{proposition}

\begin{proof}
Choose $h_*$ below the threshold of
Theorem~\ref{thm:small-section-logarithmic-transport} and so
that $Ch_*\leq1/4$ and $h_*\leq1/64$.
Set $b=8a$. By decreasing the threshold for $a$, arrange
\begin{equation*}
 0<a\leq1,\qquad 8a\leq1/16,\qquad
 C(8a)T\leq1/8,\qquad aT\leq1.
\end{equation*}
The initial family has norm at most $2a<b/2$.
Proposition~\ref{prop:small-section-orbit-control} gives the
claims about $p,n$ and the center coordinates, since
$e^{-2T}=a^q$.
The physical-state derivative bound
\eqref{eq:radial-state-derivative} gives $\|X'\|\leq2$
and $|n'|\leq2n$. Lemma~\ref{lem:small-section-weak-factors}
gives the two weak-wall bounds, including when an initial
wall is zero; the last inequality uses $aT\leq1$.

To retain the sign and size of the shear, use the full
transverse approximation of
Theorem~\ref{thm:small-section-logarithmic-transport} with
$C_0=2$. Decrease the threshold again so that its remainder
is at most $a/8$.
Also,
\[
 \|(\mathcal T(h)-I)Z_\varsigma(\rho)\|
       \leq3h\|Z_\varsigma(\rho)\|
       \leq6ha\leq a/8.
\]
Thus the center coordinates at time $T$ differ from
$Z_\varsigma(\rho)$ by at most $a/4$. This proves
$3a/4\leq\varsigma s\leq9a/4$.

The remaining assertions concern the coordinate change.
The preceding bounds, $h\leq1$, and $q>2$ give
\[
 0<n\leq a^2,\qquad
 0\leq w_2,w_3\leq4\varepsilon a\leq a/16.
\]
Since $a\leq1/128$, the expression for $d$ in
\eqref{eq:projection-height} satisfies
\begin{align*}
 d(X)&\geq\frac{9a^2}{16}-\frac{a^3}{4}
             \geq\frac{a^2}{2},\\
 d(X)&\leq\frac{81a^2}{16}+a^4+\frac{a^2}{256}
             \leq6a^2\leq\frac12.
\end{align*}
The denominator of $\mathcal H$ lies between one and two.
This proves the two height bounds.
For a tangent vector $v=(v_n,v_s,v_2,v_3)$, an equivalent
expression for the defect gives
\[
 Dd(X)v=
 2s v_s+4(nv_n+w_2v_2+w_3v_3)
       -2(n+w_2+w_3)(v_n+v_2+v_3).
\]
Hence $|Dd(X)v|\leq32\|X\|\|v\|$.
Along our curve,
\[
 A'=\frac{Dd(X)X'}{2\sqrt{1-d(X)}},
 \qquad |A'|\leq32(8a)2=512a.
\]
This is an ordinary derivative: the negative constraint
branch persists in a neighborhood of each initial point,
so the identity $A=\mathcal H(X)$ holds there as well.
The positivity of $A$ also makes $Y$ differentiable in such
a neighborhood.

Finally, divide the shear and wall estimates by the two
height bounds, using $1\leq\sqrt3\leq2$. For example,
\[
 \frac1{8a}
   =\frac{3a/4}{6a^2}
   \leq\frac{\sqrt3\,\varsigma s}{A}
   \leq\frac{2(9a/4)}{a^2/4}
   =\frac{18}{a}.
\]
The same calculation gives the separate bounds on $U,V,W$.
Adding the bounds on $V,W$ and multiplying them proves
the last line of \eqref{eq:projection-coordinate-bounds}.
\end{proof}

\subsubsection{Rescaling the reciprocal radius}

In core coordinates the radius is
\[
 r(Y)=\sqrt{(M-1)^2+V^2},\qquad Y=(M,U,V,W).
\]
Its reciprocal phase in physical coordinates is
\begin{equation}
 \mathcal P(X)=
 \frac{2\mathcal H(X)}
      {\sqrt{(\sqrt3s-\mathcal H(X))^2+3w_2^2}}.
 \label{eq:projection-phase}
\end{equation}
When $X$ belongs to the negative constraint branch and
$\mathcal H(X)>0$, direct substitution in the core
coordinates gives
\begin{equation}
 \frac2{r(Y)}=\mathcal P(X).
 \label{eq:projection-phase-identity}
\end{equation}
We compare this expression with
$\sqrt{s^2+(w_2-w_3)^2}/\sqrt3$.
Both quantities have size $a$. The numerator of $\mathcal P$
has size $a^2$ and its denominator has size $a$;
rescaling makes their relative orders explicit.

To remove the scale, let $u=(\lambda,\alpha,\beta)\in\R^3$
and $z=(z_1,z_2)\in\R^2$. On the open set where the
square roots below have positive arguments, define
\begin{equation}
 \begin{split}
 X(u,z)&=(\lambda\alpha,\lambda z_1,\lambda z_2,\lambda\beta),\\
 d_*(u,z)&=z_1^2+Q(\alpha,z_2,\beta),\\
 H_*(u,z)&=\frac{d_*(u,z)}
                  {1+\sqrt{1-\lambda^2d_*(u,z)}},\\
 D_*(u,z)&=(\sqrt3z_1-\lambda H_*(u,z))^2+3z_2^2,\\
 F(u,z)&=\frac{2H_*(u,z)}{\sqrt{D_*(u,z)}}
              -\frac{\sqrt{z_1^2+(z_2-\beta)^2}}{\sqrt3}.
 \end{split}
 \label{eq:projection-rescaling}
\end{equation}
Homogeneity gives $d(X(u,z))=\lambda^2d_*(u,z)$ and
$\mathcal H(X(u,z))=\lambda^2H_*(u,z)$.
Thus, on this domain with $\lambda>0$,
\begin{equation}
 \mathcal P(X(u,z))
       -\frac{\sqrt{(\lambda z_1)^2+
                    (\lambda z_2-\lambda\beta)^2}}{\sqrt3}
       =\lambda F(u,z).
 \label{eq:projection-scaled-error}
\end{equation}

The decisive feature of this expression is its vanishing
on the whole slice $u=0$. For $z\ne0$,
\[
 H_*(0,z)=\frac{z_1^2+z_2^2}{2},\qquad
 D_*(0,z)=3(z_1^2+z_2^2),\qquad F(0,z)=0.
\]
Fix $c>0$ and $M_0\geq c$, and restrict $z$ to the compact set
\[
 \mathcal K=\{z:\|z\|\leq M_0,\ |z_1|\geq c\}.
\]
All radicands and denominators in \eqref{eq:projection-rescaling}
are positive at $(0,z)$ for $z\in\mathcal K$. They remain
positive on a neighborhood of this compact slice.
Choose $\delta>0$ so that a closed neighborhood of radius
$\delta$ lies in this smooth domain, and let $B\geq1$
bound both $\|DF\|$ and $\|D^2F\|$ there.
The mean value theorem along the segment from $(0,z)$ to
$(u,z)$ gives
\begin{equation}
 \begin{split}
 |F(u,z)|&\leq B\|u\|,\qquad \|DF(u,z)\|\leq B,\\
 |DF(u,z)(0,\delta z)|&\leq B\|u\|\|\delta z\|
 \quad(z\in\mathcal K,\ \|u\|\leq\delta).
 \end{split}
 \label{eq:projection-scaled-bounds}
\end{equation}
For the last inequality, differentiate $F(0,z)=0$ to obtain
$DF(0,z)(0,\delta z)=0$, and apply the same mean value
estimate to $DF$. In particular,
\begin{equation}
 |DF(u,z)(\delta u,\delta z)|
       \leq B\|\delta u\|+B\|u\|\|\delta z\|.
 \label{eq:projection-separated-derivative}
\end{equation}
This retains the small factor in the directions tangent
to the limiting slice.

We now impose the additional smallness condition
\begin{equation}
 n_3\leq a^P,\qquad P>2.
 \label{eq:projection-small-weak-wall}
\end{equation}
The scaled normal coordinates then tend to zero, while
the shear remains in a fixed compact annulus.

\begin{theorem}
\label{thm:small-section-projected-phase}
There is $h_*>0$ such that for each $0<h\leq h_*$ one
can choose $K>0$ with the following property.
For every $q>2$ and $P>2$, there is $a_*>0$ such that,
whenever $0<a\leq a_*$,
\eqref{eq:radial-shear-family} and
\eqref{eq:projection-small-weak-wall} hold, the actual
phase
\[
 f_{\mathrm p}(\rho)=\frac2{r(Y(\rho))}
 \quad(a\leq\rho\leq2a)
\]
has an ordinary derivative at every point of the interval and
\begin{equation}
 \begin{split}
 |f_{\mathrm p}(\rho)-\Phi_h(Z_\varsigma(\rho))|
       &\leq Ka^2,\\
 \left|f_{\mathrm p}'(\rho)
       -\frac{\dd}{\dd\rho}\Phi_h(Z_\varsigma(\rho))\right|
       &\leq Ka,\\
 \frac1{4\sqrt3}\leq f_{\mathrm p}'(\rho)
       &\leq\frac2{\sqrt3}+1.
 \end{split}
 \label{eq:projection-phase-comparison}
\end{equation}
In particular the reciprocal core radius is strictly
increasing along both shear families.
\end{theorem}

\begin{proof}
Take $h_*$ below the thresholds of
Proposition~\ref{prop:small-section-core-coordinates} and
Corollary~\ref{cor:small-section-shear-monotonicity}, and
also below $1/16$.
For the scaling estimates fix $c=3/4$ and $M_0=8$.
The resulting constants $\delta,B$ are independent of
$h,q,P$.

At the actual state $X(\rho)$, use
\[
 u(\rho)=\left(a,\frac{n(\rho)}a,\frac{w_3(\rho)}a\right),
 \qquad
 z(\rho)=\left(\frac{s(\rho)}a,\frac{w_2(\rho)}a\right).
\]
Then $X(u(\rho),z(\rho))=X(\rho)$ and
$z(\rho)\in\mathcal K$ by
\eqref{eq:projection-cutoff-bounds}.
For $a\leq1$, the assumptions $q,P>2$ give
\[
 n\leq a^2,\qquad 0\leq w_3\leq2n_3\leq2a^2,
 \qquad \|u\|\leq2a.
\]
Choose the scale threshold so that $2a\leq\delta$.
Since $a$ is fixed when differentiating in $\rho$,
\[
 u'=\left(0,\frac{n'}a,\frac{w_3'}a\right),
 \qquad z'=\left(\frac{s'}a,\frac{w_2'}a\right).
\]
The cutoff estimates imply
\begin{equation*}
 \|u'\|\leq16C,\qquad \|z'\|\leq\frac2a.
\end{equation*}
Indeed, $|n'|\leq2n\leq2n/a$ for $a\leq1$, while
$|w_3'|\leq8Cw_3/a$; division by $a$ gives the stated
uniform bound on $u'$.

Let
\[
 e(\rho)=\mathcal P(X(\rho))
       -\frac{\sqrt{s(\rho)^2+(w_2(\rho)-w_3(\rho))^2}}{\sqrt3}.
\]
Equation~\eqref{eq:projection-scaled-error} reads
$e(\rho)=aF(u(\rho),z(\rho))$.
The value and the separated derivative estimates yield
\[
 |e(\rho)|\leq2Ba^2,\qquad
 |e'(\rho)|\leq aB(16C+4).
\]
Thus both errors are bounded by $K_{\mathrm e}a^2$ and
$K_{\mathrm e}a$, respectively, where
$K_{\mathrm e}=B(16C+6)$ is independent of $h,q,P$.

At each initial point the negative constraint branch and
positive height persist on an ordinary neighborhood.
The scaled formula is smooth there as well.
Consequently \eqref{eq:projection-phase-identity} is a
local identity of differentiable functions. It gives
\[
 f_{\mathrm p}(\rho)=e(\rho)
       +\frac{\varrho(H_{h,T}(Z_\varsigma(\rho)))}{\sqrt3},
\]
together with the corresponding derivative identity.
Corollary~\ref{cor:small-section-shear-monotonicity}
compares the second term with $\Phi_h$ with constants
$K_{\mathrm r}a^2$ and $K_{\mathrm r}a$.
Choose $K=K_{\mathrm e}+K_{\mathrm r}$ before choosing
$q,P$. The first two bounds of
\eqref{eq:projection-phase-comparison} follow.

Finally, Proposition~\ref{prop:small-section-reference-slope}
gives the reference derivative between
$1/(2\sqrt3)$ and $2/\sqrt3$.
Decrease $a_*$ so that $Ka\leq1/(4\sqrt3)\leq1$.
This proves the final line, and strict monotonicity follows
from the mean value theorem.
\end{proof}

The reciprocal radius has therefore retained the reference
phase through both the initial evolution and the change to
core coordinates. We next connect the resulting state to
a complete core entrance, using its wall sizes and the
ordinary derivatives established above.

\section{From a remaining core to the next entrance}
\label{sec:remaining-core-entrance}

The section transport can end inside a core, or just before its upward
entrance. In both cases we follow the orbit to the same downward exit
and then to the next entrance. The estimates retain the moving initial
angle and the small wall product. They give the monotone phase and
transverse slope bounds used in
Theorem~\ref{thm:positive-shear-statistical-loss}, which establishes
statistical entrance families for positive shear with the second
weak wall sufficiently small.

\subsection{Initial data and the remaining core passage}
\label{sec:small-section-partial-core}

We first control the core coordinates and their variation along the
shear family, then follow the state to its outgoing section.
Selecting the exit by its downward crossing makes the return smooth
across initial states on the incoming boundary.

\subsubsection{Entrance data and the incoming passage}

For the cutoff state in \eqref{eq:projection-cutoff-state}, write
$Y(\rho)=(M,U,V,W)$ and $P(\rho)=V(\rho)W(\rho)$.
The following bounds hold for both shear signs. As in the
preceding subsection, $\rho$ varies in $[a,2a]$ while the time
$T=(q/2)\log(1/a)$ is fixed.

\begin{proposition}
\label{prop:small-section-coordinate-response}
There are constants $h_*>0$ and $K_0>0$ such that, for
every $0<h\leq h_*$ and $q>2$, all sufficiently small
$a>0$ satisfy the following estimates, uniformly over
\eqref{eq:radial-shear-family}:
\begin{equation}
 \begin{split}
 |M'|&\leq\frac{K_0}{a^2},\\
 |U'|&\leq\frac{K_0U}{a},\qquad
 |V'|\leq\frac{K_0V}{a},\qquad
 |W'|\leq\frac{K_0W}{a},\\
 |P'|&\leq\frac{K_0P}{a}.
 \end{split}
 \label{eq:partial-core-coordinate-response}
\end{equation}
Each positive wall has logarithmic derivative bounded in
absolute value by $K_0/a$. If $n_2,n_3>0$, then
\begin{equation}
 |(\log U)'|+|(\log V)'|+|(\log W)'|
       \leq\frac{K_0}{a}.
 \label{eq:partial-core-log-response}
\end{equation}
If $n_2=0$, then $V=V'=0$; if $n_3=0$, then $W=W'=0$.
In either case $P=P'=0$.
\end{proposition}

\begin{proof}
The height estimates give
\[
 |A'|\leq512a\leq\frac{2048A}{a}.
\]
For nonnegative $f$, positive $g$, and a constant $c\geq0$,
the quotient rule shows that
\[
 |f'|\leq K_f f/a,\quad |g'|\leq K_g g/a
 \quad\Longrightarrow\quad
 \left|\left(\frac{cf}{g}\right)'\right|
       \leq(K_f+K_g)\frac{cf/g}{a}.
\]
This calculation remains valid when $f=0$.
By \eqref{eq:projection-cutoff-bounds}, each physical wall
$n,w_2,w_3$ has relative derivative bounded by $8C/a$.
Applying the quotient estimate with $g=A$, $c=\sqrt3$,
and
\[
 B=8C+2048
\]
gives the three wall inequalities with $B$ in place of $K_0$.
The product rule then gives $|P'|\leq2BP/a$.
Division by a positive wall gives its logarithmic derivative,
so the sum of the three logarithmic bounds is at most $3B/a$.

For the shear, \eqref{eq:projection-cutoff-bounds} gives
$|s'|\leq2$ and $\varsigma s\geq3a/4$. Consequently
\[
 |(\varsigma s)'|\leq\frac{4\varsigma s}{a}.
\]
The same quotient estimate, now followed by
$\varsigma M\leq18/a$, yields
\[
 |M'|\leq(4+2048)\frac{\varsigma M}{a}
             \leq\frac{18(4+2048)}{a^2}.
\]
Thus $K_0=4B+40000$ suffices for all the estimates.
It is chosen before $h$ and $q$.
The vanishing assertions follow first from the value
bounds in \eqref{eq:projection-coordinate-bounds}, and
then from the corresponding relative derivative bounds.
\end{proof}

From now on take the positive shear sign $\varsigma=1$,
and define
\[
 k(\rho)=\sqrt{(M(\rho)-1)^2+V(\rho)^2}.
\]
When $V(\rho)>0$, also define
\[
 z(\rho)=\operatorname{arsinh}
                \frac{1-M(\rho)}{V(\rho)}.
\]
The symbol $z$ here is the actual core angle
\eqref{eq:core-angle-coordinates}.

\begin{proposition}
\label{prop:small-section-core-data}
There are constants $h_*>0$ and $K_1>0$ such that for
every $0<h\leq h_*$ and $q,\ell>2$, all sufficiently
small $a>0$ have the following properties.
For the positive-shear family
\eqref{eq:radial-shear-family} with $n_3\leq a^\ell$,
\begin{equation}
 \begin{split}
 M&>1,\qquad k\geq6,\qquad
       \frac1{16a}\leq k\leq\frac{32}{a},\\
 \frac1{4096a^2}&\leq-k'\leq\frac{1536}{a^2}.
 \end{split}
 \label{eq:partial-core-radius-response}
\end{equation}
The radius has an ordinary derivative. Wherever $V>0$,
the angle also has an ordinary derivative and
\begin{equation}
 |z'|\leq\frac{K_1}{a}.
 \label{eq:partial-core-angle-response}
\end{equation}
If $V\geq1$, then
\begin{equation}
 -\operatorname{arcosh}k\leq z\leq0.
 \label{eq:partial-core-incoming-angle}
\end{equation}
For $q>3$, $\ell>4$, and any $0<\eta\leq10^{-4}$,
one can further decrease the scale threshold so that
\begin{equation}
 U+P\leq\frac{\eta}{k}.
 \label{eq:partial-core-entry-smallness}
\end{equation}
In particular, when $V\geq1$, the actual state belongs
to \eqref{eq:core-closed-region} with $\kappa=k$.
\end{proposition}

\begin{proof}
Take the common threshold of the coordinate and phase
estimates from the preceding subsection, and require
$a\leq1/128$.
Equation~\eqref{eq:projection-coordinate-bounds} gives
\[
 \frac1{8a}\leq M\leq\frac{18}{a},
 \qquad 0\leq V\leq V+W\leq\frac1a.
\]
Thus $M>1$, and
\[
 k\geq M-1\geq\frac1{16a}\geq6,\qquad
 k\leq M+V\leq\frac{32}{a}.
\]
If $V\geq1$, the identity $\cosh z=k/V$ implies
$\cosh|z|\leq k$. Since $M>1$, we have $z\leq0$,
which proves \eqref{eq:partial-core-incoming-angle}.

For the radial derivative use the actual phase $f=2/k$.
The radius bounds give $a/16\leq f\leq32a$, and
Theorem~\ref{thm:small-section-projected-phase} gives
$1/8\leq f'\leq3$.
Hence $k=2/f$ is ordinarily differentiable and
\[
 -k'=\frac{2f'}{f^2},\qquad
 \frac1{4096a^2}\leq\frac{2f'}{f^2}
                    \leq\frac{1536}{a^2}.
\]
These numerical bounds are independent of the phase
comparison constant; its dependence on $h$ only changes
the permitted threshold for $a$.

For $V>0$, direct differentiation gives
\begin{equation*}
 z'=\frac{(M-1)V'-VM'}{kV}.
\end{equation*}
Use $|M-1|\leq k$,
$|V'|\leq K_0V/a$, and
$|M'|\leq K_0/a^2\leq16K_0k/a$.
The factor $V$ cancels in both terms, proving
\eqref{eq:partial-core-angle-response} with $K_1=17K_0$.
No lower bound on a positive $V$ is needed in this estimate.

It remains to obtain \eqref{eq:partial-core-entry-smallness}.
The coordinate bounds and $n_2\leq a$ imply
\[
 0<U\leq32ha^{q-2},\qquad
 0\leq P\leq\frac{2048n_3}{a^3}.
\]
Together with $k\leq32/a$ and $n_3\leq a^\ell$, these give
\begin{equation*}
 k(U+P)\leq
       1024h\,a^{q-3}+65536a^{\ell-4}.
\end{equation*}
Both powers tend to zero for $q>3$ and $\ell>4$.
Choose the scale threshold so that the right-hand side is
at most $\eta$.
At $V\geq1$ the initial radius equals $k$, while
$U,P\leq\eta/k\leq10^{-4}/k$.
These are precisely the remaining inequalities of
\eqref{eq:core-closed-region}.
\end{proof}

\subsubsection{Radius drift from an arbitrary initial angle}

The initial angle need not be the incoming endpoint
$-\operatorname{arcosh}k$. In particular the initial
active wall can be comparable to $k$. The following
version of the radius estimate keeps this possibility.

\begin{lemma}
\label{lem:partial-core-radius-drift}
Let a solution of \eqref{eq:core-angle-system} remain in
\eqref{eq:core-closed-region}, with $\kappa=k\geq6$,
for $z_0\leq z\leq z_1$. Suppose $R(z_0)=k$, and put
$u_0=U(z_0)$ and $P_0=P(z_0)$.
Then
\begin{equation}
 |R(z_1)-k|\leq16\left(u_0+\frac{P_0^2}{k}\right),
 \qquad |R(z_1)^2-k^2|<\frac1{16}.
 \label{eq:partial-core-radius-drift}
\end{equation}
\end{lemma}

\begin{proof}
The contraction estimates \eqref{eq:core-wall-rates} give
\[
 U(z)\leq u_0e^{-k(z-z_0)/4},\qquad P(z)\leq P_0.
\]
Thus
\[
 W(z)\leq P_0,\qquad
 W(z)\leq\frac{P_0\cosh z}{R(z)},\qquad
 V(z)\leq\frac{11k}{10}.
\]
The four integral estimates in the proof of
Lemma~\ref{lem:core-radius-drift} now apply with $V/k$
in place of $V$. Indeed,
$V/k\leq11/10\leq(11/10)e^{z-z_0}$.
Multiplying the resulting first integral by $k$ gives
\begin{equation*}
 \begin{aligned}
 \int_{z_0}^{z_1}UV\dd z&\leq14u_0,
 &\int_{z_0}^{z_1}UW\dd z&\leq\frac{4u_0P_0}{k},\\
 \int_{z_0}^{z_1}\frac{U^2}{R}\dd z
       &\leq\frac{3u_0^2}{k^2},
 &\int_{z_0}^{z_1}\frac{W^2}{R}\dd z
       &\leq\frac{4P_0^2}{k}.
 \end{aligned}
\end{equation*}
The last estimate uses only the endpoint bounds
$\cosh z_0,\cosh z_1\leq11k/10$, which still follow
from $V\geq1$.

Integrating \eqref{eq:core-radius-integrand}, we obtain
\[
 |R(z_1)-k|
 \leq
 \frac{14u_0+4u_0P_0/k+3u_0^2/k^2+4P_0^2/k}
      {999/1000}
 \leq16(u_0+P_0^2/k).
\]
For the last inequality it suffices to use
$4u_0P_0/k\leq u_0$ and $3u_0^2/k^2\leq u_0/2$.
Multiplication by $R(z_1)+k\leq201k/100$ then gives
\[
 |R(z_1)^2-k^2|
 \leq\frac{804}{25}(ku_0+P_0^2)<\frac1{16},
\]
because $ku_0\leq10^{-4}$ and $P_0\leq1/60000$.
\end{proof}

\subsubsection{The first outgoing event}

We formulate the passage for a general initial core
state. This also identifies the event reached by the
small-section family.

\begin{theorem}
\label{thm:partial-core-first-exit}
Let $y_0=(M_0,U_0,V_0,W_0)$ satisfy
\begin{equation}
 \begin{split}
 k&=\sqrt{(M_0-1)^2+V_0^2}\geq6,\\
 V_0&>1\quad\hbox{or}\quad(V_0=1\ \hbox{and}\ M_0\geq1),\\
 0\leq U_0&\leq10^{-4}/k,\qquad
 0\leq P_0:=V_0W_0\leq10^{-4}/k.
 \end{split}
 \label{eq:partial-core-initial-state}
\end{equation}
Lift $y_0$ by \eqref{eq:projective-inverse} and follow
the normalized flow. Write its core coordinates as
\[
 \beta(t)=(M(t),U(t),V(t),W(t)).
\]
There is a first positive time $t_*$ with $V(t_*)=1$.
For $0<t<t_*$ we have $V(t)>1$, and
\begin{equation}
 M(t_*)<1,\qquad z(t_*)>0,\qquad
 \frac{\dd V}{\dd t}(t_*)\leq-\frac{A(t_*)k}{2}<0,
 \qquad t_*\leq2k\log(4k).
 \label{eq:partial-core-exit-event}
\end{equation}
Throughout $0\leq t\leq t_*$, the projective chart is
regular, \eqref{eq:core-closed-region} holds, and
\begin{equation}
 \begin{split}
 A(t)&\geq\frac3{2k^2},\\
 |R(t)-k|&\leq16\left(U_0+\frac{P_0^2}{k}\right),
 \qquad |R(t)^2-k^2|<\frac1{16}.
 \end{split}
 \label{eq:partial-core-prefix-estimates}
\end{equation}
\end{theorem}

\begin{proof}
The initial state lies in \eqref{eq:core-closed-region},
so \eqref{eq:core-chart-clock} makes its inverse chart
regular. The lift has $G=1$ and nonnegative walls, and
hence exists for every forward normalized time.
If $V_0>1$, the active-wall inequality is initially
strict. If $V_0=1$, the radius condition and $M_0\geq1$
place the state on the incoming branch, where
$dV/dt\geq A(0)k/2>0$.

As in the proof of Proposition~\ref{prop:large-core-passage},
continue the actual orbit under the closed conditions
\eqref{eq:core-closed-region} and $A\geq3/(2k^2)$.
The wall equations preserve their zero faces and point
inward at the positive upper faces.
On each closed time segment the quantities $A,V,d$ are
positive. They remain so on an open interval containing
that segment, where the strictly increasing angle gives
a legitimate change of time.
Lemma~\ref{lem:partial-core-radius-drift}, applied on its
angle image, improves the energy bound to $1/16$.
Equation~\eqref{eq:core-chart-clock} improves the height
bound to $3/k^2$.
Thus the closed region continues past every finite
endpoint at which $V>1$.

It cannot contain the forward orbit indefinitely.
On any such segment,
\[
 \frac{t}{k}\leq z(t)-z(0)\leq2\log(4k),
\]
by \eqref{eq:core-chart-clock} and
\eqref{eq:core-angle-range}.
The first boundary encountered is consequently $V=1$,
at some $t_*\leq2k\log(4k)$.
At any return approached from $V\geq1$, the left
derivative of $V$ is nonpositive. The two crossing
alternatives on $V=1$, proved in
Proposition~\ref{prop:large-core-passage}, then give
$M<1$ and $dV/dt\leq-Ak/2$.
In particular an interior touch would immediately
leave $V\geq1$, so no earlier return occurs.
The definition of $z$ gives $z(t_*)>0$.
Applying the radius lemma to every initial segment
proves \eqref{eq:partial-core-prefix-estimates}.
\end{proof}

For a projective state $y$ near an initial state in
\eqref{eq:partial-core-initial-state}, let
$\beta_y(t)$ denote the core coordinates of the
normalized flow starting at its inverse image.
Define $\tau_\downarrow(y)$ to be the first positive
time such that
\[
 V_y(\tau_\downarrow(y))=1,\qquad
 \partial_tV_y(\tau_\downarrow(y))<0,
\]
whenever that time exists. Write its output in radius
and wall coordinates as
\begin{equation}
 \mathcal R_\downarrow(y)=
       (R,U,P)\bigl(\beta_y(\tau_\downarrow(y))\bigr).
 \label{eq:partial-core-oriented-return}
\end{equation}
Since $V=1$ at this event, its third component is
the outgoing weak wall $W$.

\begin{proposition}
\label{prop:partial-core-smooth-exit}
At every state satisfying
\eqref{eq:partial-core-initial-state},
$\tau_\downarrow$ and $\mathcal R_\downarrow$ are defined
and $C^2$ on an ordinary open neighborhood in $\R^4$.
At the stated initial state,
$\tau_\downarrow=t_*$ from
Theorem~\ref{thm:partial-core-first-exit}.
The nearby flow segments up to their moving exit times
remain in the projective chart.
If $V_0>1$, the same event is the first positive
crossing of $V=1$ throughout a sufficiently small
neighborhood.
\end{proposition}

\begin{proof}
The normalized flow and coordinate changes are jointly
$C^2$ on a neighborhood of the compact orbit segment.
At $t_*$ the event function has a strictly negative
time derivative. The implicit function theorem gives
a $C^2$ time $\tau(y)$ and a unique nearby crossing.
Its orientation remains downward by continuity.

To prove that this branch is the first downward crossing,
consider the whole interval $[0,t_*]$.
Near $t_*$ local uniqueness excludes a second crossing.
At each earlier positive time, $V>1$, so continuity
excludes a nearby hit of $V=1$.
At time zero there are two possibilities. If $V_0>1$,
the same avoidance applies. If $V_0=1$, the initial
crossing speed is strictly positive and remains positive
on a neighborhood of that point in state and time.
Any nearby crossing there is therefore upward.
These neighborhoods cover the compact segment.
Taking a finite subcover and using the continuity of
$\tau$ gives one initial neighborhood on which there
is no downward crossing in $0<t<\tau(y)$.
The same argument preserves the flow domain and $A>0$
on the entire moving interval $[0,\tau(y)]$.
Thus $\tau=\tau_\downarrow$ on this neighborhood.
When $V_0>1$, the argument excludes every earlier
crossing, proving the last assertion.

The endpoint depends $C^2$ on $y$. At the endpoint
$V=1>0$, so the radius and product coordinates in
\eqref{eq:partial-core-oriented-return} are smooth.
Their composition proves the asserted regularity of
$\mathcal R_\downarrow$.
\end{proof}

We can now apply these results to the positive-shear
family. Fix $q>3$, $\ell>4$, $0<\eta\leq10^{-4}$, and
$n_3\leq a^\ell$, and choose the common scale threshold
in Proposition~\ref{prop:small-section-core-data}.
Whenever its actual state at time $T$ has $V\geq1$,
it satisfies \eqref{eq:partial-core-initial-state}.
Its first outgoing time, measured from the original
small section, is
\[
 t_{\mathrm{out}}(\rho)
       =T+\tau_\downarrow(Y(\rho))>T.
\]
The group property of the normalized flow identifies
this concatenation with the same original orbit.
The time and endpoint are $C^2$ functions of
the initial coordinates near each such point, with
$T$ fixed. The bounds
\eqref{eq:partial-core-exit-event} and
\eqref{eq:partial-core-prefix-estimates} apply after
translating time by $T$.
Together with the relative wall, radius, and angle
derivatives, this supplies the initial data for
estimating the variation of the remaining core passage.

\subsection{Variation of the remaining core passage}
\label{sec:partial-core-variation}

The initial state now moves in both radius and angle. To follow
its phase to the outgoing section, we keep these two variations
separate until the last crossing. The weighted variational equation
from Section~\ref{sec:core-variation} still has uniformly bounded
growth. Its initial condition acquires an angular correction, and
the integral of its strong component determines the resulting
change in the radial derivative.

For a projective state $y=(M,U,V,W)$ with $V>0$, write
\[
 \mathcal C(y)=(r(y),U,VW),\qquad
 r(y)=\sqrt{(M-1)^2+V^2},\qquad
 z(y)=\operatorname{arsinh}\frac{1-M}{V}.
\]
Let $\mathcal R_\downarrow$ be the actual downward return
defined in \eqref{eq:partial-core-oriented-return}. Denote its
radius component by $\mathcal R_{\downarrow,R}$, and put
\[
 K_v=\exp(2\pi+48\varepsilon_0),\qquad C_p=4096K_v.
\]
Thus $K_v$ is the growth constant in
\eqref{eq:core-variation-growth}.

\begin{theorem}
\label{thm:partial-core-radius-response}
Let $y_0$ satisfy \eqref{eq:partial-core-initial-state}, and set
$k=r(y_0)$, $u_0=U_0$, $P_0=V_0W_0$. For any ordinary
initial direction $w\in\R^4$, define
\[
 v=(v_R,v_U,v_P)=D\mathcal C(y_0)w,\qquad
 \delta z=Dz(y_0)w.
\]
Then
\begin{equation}
 \begin{split}
 |D\mathcal R_{\downarrow,R}(y_0)w-v_R|
 \leq C_p\biggl\{
    |v_U|+\frac{u_0+P_0}{k}(|v_R|+|v_P|)
       +\left(ku_0+\frac{P_0^2}{k}\right)|\delta z|
                       \biggr\}.
 \end{split}
 \label{eq:partial-core-radius-response-general}
\end{equation}
The estimate holds at interior entrances and at the incoming
boundary $V_0=1$, including states with a zero transverse wall.
\end{theorem}

The first two terms measure changes in the initial radius and
wall amplitudes. The last term accounts for moving the starting
point along the core. Its strong-wall coefficient is $ku_0$,
whereas its weak-wall coefficient is quadratic in $P_0$.
We retain this distinction when passing to the reciprocal radius.

\subsubsection{The moving initial angle}

Let $\mathcal Y=(R,U,P)$ along the reference passage, and let
$F(z,\mathcal Y)$ be the angular vector field in
\eqref{eq:core-angle-system}. Write $\alpha=z(y_0)$ and
$\beta=z(t_*)$ for its initial and final angles.
For the initial direction $w$, the variation at fixed
angle is $\xi=\delta\mathcal Y-\delta z\,F$, as in
\eqref{eq:fixed-angle-variation}. At the initial point,
\begin{equation}
 \xi(\alpha)=v-\delta z\,F(\alpha,k,u_0,P_0).
 \label{eq:partial-core-moving-initial}
\end{equation}
Here $v$ and $\delta z$ are derivatives of the actual initial
coordinates. The identity follows by differentiating the smooth
coordinate changes and the actual flow. In particular the
variational equation \eqref{eq:core-variational-equation}
applies to this $\xi$.
In the original time it reads $\dd\xi/\dd t=ARd\,J\xi$;
the angular integrals below use the positive weight
$\dd z=ARd\,\dd t$ along the actual orbit.

At a core point with $R=k$, the field satisfies
\begin{equation}
 |F_R|\leq2\left(ku_0+\frac{P_0^2}{k}\right),\qquad
 |F_U|\leq2ku_0,\qquad |F_P|\leq\frac{4P_0}{k}.
 \label{eq:partial-core-initial-field}
\end{equation}
For the first bound, use the radial integrand estimate
\eqref{eq:core-radius-integrand} at this point.
Since $1\leq V\leq k$ and $W=P_0/V\leq P_0$,
\[
 UV\leq ku_0,\quad UW\leq u_0/60000,\quad
 U^2/k\leq u_0/60000,\quad W^2/k\leq P_0^2/k.
\]
Division by $d\geq999/1000$ gives the stated bound.
The other two follow from the wall factors
$F_U=UL_U$, $F_P=PL_P$ and
\eqref{eq:core-log-rate-bounds}.

Recall $S_k\xi=(\xi_R,k\xi_U,\xi_P)$. As $P_0\leq1$ and
$k\geq6$, \eqref{eq:partial-core-initial-field} implies
\[
 \|S_kF(\alpha,k,u_0,P_0)\|_\infty
       \leq4(k^2u_0+P_0/k).
\]
Introduce the quantity
\begin{equation}
 Q_0=|v_R|+k|v_U|+|v_P|
                     +(k^2u_0+P_0/k)|\delta z|.
 \label{eq:partial-core-variation-size}
\end{equation}
The triangle inequality in
\eqref{eq:partial-core-moving-initial} gives
$\|S_k\xi(\alpha)\|_\infty\leq4Q_0$.
Lemma~\ref{lem:core-variation-growth}, applied on every
initial part of the passage, therefore gives
\begin{equation}
 \|S_k\xi(z)\|_\infty\leq Q,\qquad
 Q=4K_vQ_0,\qquad \alpha\leq z\leq\beta.
 \label{eq:partial-core-variation-growth}
\end{equation}
The radius $k$ in this weighting is fixed at the reference
initial state; it is not differentiated inside the linear
equation.

We first work with any bound $\|S_k\xi\|_\infty\leq Q$
on a part of the core. Set
\[
 x=k\xi_U,\qquad x_0=x(\alpha).
\]
The strong row of \eqref{eq:core-transverse-rows} and the
decay of $U$ give
\begin{equation}
 |x(z)|\leq e^{-k(z-\alpha)/4}
             \bigl(|x_0|+3ku_0Q(z-\alpha)\bigr).
 \label{eq:partial-core-strong-envelope}
\end{equation}
Indeed $x'=B_{UU}x+h$, with $B_{UU}\leq-k/4$ and
$|h|\leq3kUQ$. Multiplication by $e^{k(z-\alpha)/4}$
leaves a nonpositive damping coefficient and forcing at
most $3ku_0Q$. This is the scalar comparison used in
\eqref{eq:core-strong-variation}; it uses only the angle
difference and applies to the present initial point.
Its integral is
\begin{equation}
 \int_\alpha^\beta|x(z)|\dd z
       \leq\frac{4|x_0|+48u_0Q}{k}.
 \label{eq:partial-core-strong-integral}
\end{equation}
The constants follow by integrating $e^{-ks/4}$ and
$s e^{-ks/4}$ over $s\geq0$.

Put $\gamma=(101/99)^2$. The amplitude integrals needed
for the radius row are
\begin{equation}
 \int_\alpha^\beta U\dd z\leq\frac{4u_0}{k},\qquad
 \int_\alpha^\beta W^2\dd z\leq2\gamma P_0^2,\qquad
 \int_\alpha^\beta\frac{W}{kV}\dd z
                  \leq\frac{2\gamma P_0}{k}.
 \label{eq:partial-core-variation-integrals}
\end{equation}
These are the estimates in
\eqref{eq:core-amplitude-integrals}, with the initial
product $P_0$ in place of the entrance weak wall.
For clarity, $P\leq P_0$ and $R\geq99k/100$, while
$V\geq1$ gives
$\cosh\alpha,\cosh\beta\leq101k/100$. Thus the same
endpoint estimate for $\int\cosh^2z\dd z$ yields
$\int V^{-2}\dd z\leq2\gamma$. The last two integrals
follow from $W=P/V$.

\begin{lemma}
\label{lem:partial-core-radial-variation}
On every part of the passage on which
$\|S_k\xi\|_\infty\leq Q$,
\begin{equation}
 |\xi_R(\beta)-\xi_R(\alpha)|
       \leq256\left\{\frac{|x_0|}{k}
                         +\frac{(u_0+P_0)Q}{k}\right\}.
 \label{eq:partial-core-radial-variation}
\end{equation}
\end{lemma}

\begin{proof}
The radius row estimate
\eqref{eq:core-radial-variation-integrand} gives
\[
 \left|\frac{\dd\xi_R}{\dd z}\right|
 \leq
 \left(16U+\frac{8W^2}{k^2}+\frac{8W}{kV}\right)Q
       +3|x|.
\]
Here $2/\cosh z+1/k\leq3$.
Integrating with
\eqref{eq:partial-core-strong-integral} and
\eqref{eq:partial-core-variation-integrals} gives
\[
 \frac{12|x_0|}{k}
 +\frac{208u_0Q}{k}
 +\frac{16\gamma P_0^2Q}{k^2}
 +\frac{16\gamma P_0Q}{k}.
\]
Since $P_0\leq k$ and $\gamma<2$, this is bounded
by the right-hand side of
\eqref{eq:partial-core-radial-variation}.
\end{proof}

The strong contribution here is $|x_0|/k$.
For a complete core passage the incoming condition
$\cosh\alpha=k$ supplies the further factor $1/k$
in \eqref{eq:core-radial-variation}. Keeping the
present estimate allows the starting angle to vary
through the core.

\subsubsection{Projection onto the moving exit}

At the exit set
\[
 r_*=R(\beta),\qquad c_*=-\tanh\beta,\qquad
 f_*=F_R(\beta,\mathcal Y(\beta)).
\]
The endpoint
variation is tangent to $V=1$. The same elimination
as in \eqref{eq:core-exit-projection} gives
\begin{equation}
 D\mathcal R_{\downarrow,R}(y_0)w
       =s_*\xi_R(\beta),\qquad
 s_*=\frac{c_*}{c_*+f_*/r_*}.
 \label{eq:partial-core-exit-projection}
\end{equation}
This identity includes the derivative of the true
exit time. Its contribution is a multiple of the
flow vector, which is removed by the fixed-angle
projection.

At the downward exit, $c_*\leq-1/2$ and $f_*\leq0$.
The exit factor bounds proved in
Section~\ref{sec:core-variation}, together with
$U(\beta)\leq u_0$ and $W(\beta)=P(\beta)\leq P_0$,
give
\begin{equation}
 0<s_*\leq1,\qquad
 |s_*-1|\leq8\left(\frac{u_0}{k}
                              +\frac{P_0^2}{k^2}\right).
 \label{eq:partial-core-exit-factor}
\end{equation}
The use of the initial product follows from $V=1$
at the exit.

\begin{proof}[Proof of Theorem~\ref{thm:partial-core-radius-response}]
The actual return is $C^2$ by
Proposition~\ref{prop:partial-core-smooth-exit}.
Equations \eqref{eq:partial-core-moving-initial} and
\eqref{eq:partial-core-initial-field} imply
\begin{align}
 |\xi_R(\alpha)-v_R|
       &\leq2(ku_0+P_0^2/k)|\delta z|,\notag\\
 |x_0|&\leq k|v_U|+2k^2u_0|\delta z|.
 \label{eq:partial-core-initial-component-bounds}
\end{align}
Write
\[
 N=|v_U|+\frac{u_0+P_0}{k}(|v_R|+|v_P|)
                      +(ku_0+P_0^2/k)|\delta z|.
\]
The core bounds imply $u_0+P_0\leq1$ and $P_0\leq k$.
They yield
\begin{equation}
 \frac{(u_0+P_0)Q_0}{k}\leq2N,\qquad
 \frac{|x_0|}{k}\leq2N,\qquad
 |\xi_R(\alpha)-v_R|\leq2N.
 \label{eq:partial-core-budget-absorption}
\end{equation}
To verify the first inequality, the $k|v_U|$ term
contributes at most $|v_U|$, and
\[
 \frac{u_0+P_0}{k}(k^2u_0+P_0/k)
                  \leq2(ku_0+P_0^2/k).
\]
For this last bound, use $u_0+P_0\leq1$ in the first
product, then $u_0P_0/k^2\leq ku_0$ and
$P_0^2/k^2\leq P_0^2/k$.
The other two inequalities follow from
\eqref{eq:partial-core-initial-component-bounds}.
Also \eqref{eq:partial-core-exit-factor} gives
\[
 |s_*-1|\,|v_R|
       \leq8\frac{u_0+P_0}{k}|v_R|\leq8N.
\]

Use $Q=4K_vQ_0$ in
\eqref{eq:partial-core-radial-variation}.
The first two inequalities in
\eqref{eq:partial-core-budget-absorption} give
\[
 |\xi_R(\beta)-\xi_R(\alpha)|
                    \leq(512+2048K_v)N.
\]
Because $0<s_*\leq1$, the exact exit identity implies
\begin{align*}
 |s_*\xi_R(\beta)-v_R|
 &\leq|\xi_R(\beta)-\xi_R(\alpha)|
       +|\xi_R(\alpha)-v_R|+|s_*-1|\,|v_R|\\
 &\leq(522+2048K_v)N\leq4096K_vN.
\end{align*}
This proves the theorem.
\end{proof}

Let $Y(\rho)$ be an ordinarily differentiable curve of
projective initial states, and set
\[
 k(\rho)=r(Y(\rho)),\quad U(\rho)=Y_U(\rho),\quad
 \Pin(\rho)=Y_V(\rho)Y_W(\rho),\quad z(\rho)=z(Y(\rho)).
\]
Its outgoing radius is
\[
 f(\rho)=\mathcal R_{\downarrow,R}(Y(\rho)).
\]
The following statement is local at the parameter in
question; nearby points need only lie in the ordinary
domain of the downward return.

\begin{proposition}
\label{prop:partial-core-radial-family}
Suppose $Y(\rho)$ satisfies
\eqref{eq:partial-core-initial-state}. Let
$0<a\leq1$ and $K\geq1$, and assume at this parameter
that
\begin{equation}
 \begin{gathered}
 \frac2{Ka}\leq k\leq\frac K a,\qquad
 |k'|\leq\frac K{a^2},\\
 |U'|\leq\frac{KU}{a},\qquad
 |\Pin'|\leq\frac{K\Pin}{a},\qquad
 |z'|\leq\frac K a.
 \end{gathered}
 \label{eq:partial-core-radial-family-input}
\end{equation}
Then $f$ is ordinarily differentiable,
$k/2\leq f\leq2k$, and
\begin{align}
 |f-k|&\leq16K(U+a\Pin^2),\notag\\
 |(f-k)'|&\leq4C_pK^2\,\frac{U+a\Pin}{a^2}.
 \label{eq:partial-core-family-radius-error}
\end{align}
For the reciprocal phase,
\begin{align}
 \left|\frac2f-\frac2k\right|
       &\leq32K^3a^2(U+a\Pin^2),\notag\\
 \left|\left(\frac2f-\frac2k\right)'\right|
       &\leq(8C_pK^4+64K^5)(U+a\Pin).
 \label{eq:partial-core-family-phase-error}
\end{align}
\end{proposition}

\begin{proof}
The chain rule and
Proposition~\ref{prop:partial-core-smooth-exit}
give ordinary differentiability.
The radius bounds and drift in
\eqref{eq:partial-core-prefix-estimates} give
$k/2\leq f\leq2k$ and
\[
 |f-k|\leq16(U+\Pin^2/k)\leq16K(U+a\Pin^2),
\]
where $1/k\leq Ka$.
Apply Theorem~\ref{thm:partial-core-radius-response}
with $w=Y'(\rho)$. Its four input derivatives become
$k'$, $U'$, $\Pin'$ and $z'$ by the chain rule.
Put $B=(U+a\Pin)/a^2$. Since $a,\Pin\leq1$,
\[
 \frac Ua\leq B,\qquad
 \frac{U+\Pin}{a}\leq B,\qquad
 (U+\Pin)\Pin\leq B,\qquad
 \frac U{a^2}+\Pin^2\leq B.
\]
These inequalities and
\eqref{eq:partial-core-radial-family-input} bound each
of the four terms
\[
 |U'|,\quad \frac{U+\Pin}{k}|k'|,\quad
 \frac{U+\Pin}{k}|\Pin'|,\quad
 (kU+\Pin^2/k)|z'|
\]
by $K^2B$. Their sum proves the derivative estimate
in \eqref{eq:partial-core-family-radius-error}.

For the reciprocal error set $e=f-k$ and
$\psi=2/f-2/k$. The exact identities are
\begin{equation*}
 \psi=-\frac{2e}{kf},\qquad
 \psi'=-\frac{2e'}{f^2}
              +\frac{2e(f+k)k'}{k^2f^2}.
\end{equation*}
Both $f$ and $k$ are at least $1/(Ka)$.
Consequently
\[
 |\psi|\leq2K^2a^2|e|,\qquad
 \frac{f+k}{k^2f^2}
       =\frac1{k^2f}+\frac1{kf^2}\leq2(Ka)^3.
\]
The value estimate follows at once. For the derivative,
\[
 |\psi'|\leq2K^2a^2|e'|+4K^4a|e|.
\]
Insert \eqref{eq:partial-core-family-radius-error}
and use
$a(U+a\Pin^2)\leq U+a\Pin$, which follows from $a\leq1$
and $a\Pin\leq1$. This proves
\eqref{eq:partial-core-family-phase-error}.
\end{proof}

\subsubsection{Application to the small section}

\begin{corollary}
\label{cor:small-section-partial-core-response}
There are absolute constants $h_*>0$ and $K\geq1$
such that for every $0<h\leq h_*$, $q>3$ and
$\ell>4$, all sufficiently small scales $a>0$
have the following property.
Consider the positive-shear family
\eqref{eq:radial-shear-family} with $n_3\leq a^\ell$,
at the fixed time $T=(q/2)\log(1/a)$.
At every $\rho\in[a,2a]$ for which its actual core
state $Y(\rho)$ has $V\geq1$, the outgoing radius
$f=\mathcal R_{\downarrow,R}\circ Y$ satisfies
\eqref{eq:partial-core-family-radius-error} and
\eqref{eq:partial-core-family-phase-error}.
These are ordinary derivatives along the original
shear curve, with $h,a,q,n_2,n_3$ fixed.
\end{corollary}

\begin{proof}
Take the common small-$h$ threshold of
Propositions~\ref{prop:small-section-coordinate-response}
and \ref{prop:small-section-core-data}.
Choose
\[
 K=2000+K_0+K_1
\]
before $h,q,\ell$, and take the small-$a$ thresholds
from those propositions, also requiring $a\leq1$.
The radius bounds give
\[
 \frac2{Ka}\leq\frac1{16a}\leq k
      \leq\frac{32}{a}\leq\frac Ka,\qquad
 |k'|\leq\frac{1536}{a^2}\leq\frac K{a^2}.
\]
The wall and angle bounds give the other three
inequalities in
\eqref{eq:partial-core-radial-family-input}.
Choose the entry bound in
\eqref{eq:partial-core-entry-smallness} with
$\eta=\varepsilon_0$. When $V\geq1$, the state
satisfies \eqref{eq:partial-core-initial-state}.
Proposition~\ref{prop:partial-core-radial-family}
now applies, including at $V=1$.
The flow identity at the end of
Section~\ref{sec:small-section-partial-core}
identifies this endpoint with the outgoing event on
the original orbit, at time
$T+\tau_\downarrow(Y(\rho))$.
\end{proof}

Thus the radial and angular derivatives supplied by
the initial decay control the phase at the actual
outgoing section. The remaining derivative estimates
concern the two wall amplitudes. Their multiplier
form will retain the small factors needed to pass
from this exit to the next incoming section.

\subsection{Transverse variation of the remaining core}
\label{sec:partial-core-multipliers}

The radius estimate controls the direction in which an initial
curve reaches the outgoing section. We now compare its two
transverse derivatives with this radial speed. The strong wall
decays exponentially during the remaining passage. The weak
wall needs no comparable contraction: its relative derivative
grows more slowly than the radial speed. Together these estimates
place the outgoing curve in a narrow radial cone.

For an initial state $y_0$ satisfying
\eqref{eq:partial-core-initial-state}, keep the notation
$k,u_0,P_0,\alpha,\beta$ of the preceding subsection. Write
\[
 (r_*,u_*,w_*)=\mathcal R_\downarrow(y_0).
\]
The last coordinate is the outgoing wall $W$, since $V=1$
at the return. Let $L_U,L_P$ be the angular rates in
\eqref{eq:core-logarithmic-rates}. Along the actual orbit, put
$q=dz/dt=ARd$ and define
\begin{equation}
 \mu_j(y)=\exp\left(
   \int_0^{\tau_\downarrow(y)}
       q(t;y)L_j(z(t;y),\mathcal Y(t;y))\dd t\right),
 \qquad j\in\{U,P\}.
 \label{eq:partial-core-multipliers}
\end{equation}
Here $\mathcal Y=(R,U,P)$ and the downward return time is the
one defined in \eqref{eq:partial-core-oriented-return}.
The scalar wall equations give
\begin{equation}
 u_*(y)=U(y)\mu_U(y),\qquad
 w_*(y)=V(y)W(y)\mu_P(y).
 \label{eq:partial-core-multiplier-formula}
\end{equation}

These identities hold on an ordinary neighborhood of $y_0$.
Indeed, the compact base segment has positive $V$, projective
denominator and angular denominator $d$. Continuous dependence
and the smooth return time preserve these inequalities along
every nearby segment. The original flow and the integrands in
\eqref{eq:partial-core-multipliers} are jointly $C^1$ there.
Thus $\mu_U,\mu_P$ and their logarithms are $C^1$ on that
neighborhood, and both multipliers are strictly positive.
This construction includes the incoming boundary $V_0=1$
and zero transverse walls.

\begin{proposition}
\label{prop:partial-core-log-multipliers}
For $w\in\R^4$, let $v=D\mathcal C(y_0)w$,
$\delta z=Dz(y_0)w$, and
\[
 Q_0=|v_R|+k|v_U|+|v_P|+(k^2u_0+P_0/k)|\delta z|.
\]
Then
\begin{align}
 |D\log\mu_U(y_0)w|
     &\leq40K_v\log(4k)Q_0+2k|\delta z|,\notag\\
 |D\log\mu_P(y_0)w|
     &\leq236K_v\frac{\log(4k)}{k^2}Q_0
                              +\frac4k|\delta z|.
 \label{eq:partial-core-log-multipliers}
\end{align}
\end{proposition}

\begin{proof}
Let $\xi$ be the variation at fixed angle. By
\eqref{eq:partial-core-variation-growth},
$\|S_k\xi\|_\infty\leq Q=4K_vQ_0$ throughout the passage.
With $x=k\xi_U$, the rate bounds
\eqref{eq:core-log-rate-variation} give
\[
 |D_{\mathcal Y}L_U\xi|\leq3Q,\qquad
 |D_{\mathcal Y}L_P\xi|
             \leq\frac{9Q}{k^2}+\frac8k|x|.
\]
The angle interval has length at most $2\log(4k)$.
Moreover, \eqref{eq:partial-core-strong-integral} implies
\[
 \frac8k\int_\alpha^\beta|x|\dd z
 \leq\frac{32|x(\alpha)|+384u_0Q}{k^2}
 \leq\frac{33Q}{k^2},
\]
because $|x(\alpha)|\leq Q$ and $u_0\leq1/60000$.
Consequently, for
$I_j=\int_\alpha^\beta D_{\mathcal Y}L_j\xi\dd z$,
\begin{equation}
 |I_U|\leq6\log(4k)Q,\qquad
 |I_P|\leq51\frac{\log(4k)}{k^2}Q.
 \label{eq:partial-core-log-integrals}
\end{equation}

Differentiating the original-time integral in
\eqref{eq:partial-core-multipliers} yields
\begin{equation*}
 D\log\mu_j(y_0)w
   =I_j+L_j(\beta,\mathcal Y_*)D\beta(y_0)w
             -L_j(\alpha,\mathcal Y_0)\delta z.
\end{equation*}
This is the moving-endpoint identity
\eqref{eq:core-moving-multiplier-derivative} with the actual
initial angle. More explicitly, if $\zeta$ is the angle
variation at fixed original time, the identity
\[
 \delta(qL_j)=qD_{\mathcal Y}L_j\xi
                       +\frac{d}{dt}(L_j\zeta)
\]
leaves the lower term $-L_j(\alpha,\mathcal Y_0)\delta z$.
At the upper endpoint,
$\zeta(t_*)+q(t_*)D\tau_\downarrow(y_0)w
=D\beta(y_0)w$.

The exit tangency calculation used in
\eqref{eq:core-moving-angle-bounds} applies to this same
downward branch. It gives
\[
 |D\beta(y_0)w|\leq\frac{2|\xi_R(\beta)|}{k}
                                     \leq\frac{2Q}{k}.
\]
Together with $|L_U|\leq2k$ and $|L_P|\leq4/k$, this bounds
the upper endpoint terms by $4Q$ and $8Q/k^2$, respectively.
The lower terms are bounded by $2k|\delta z|$ and
$4|\delta z|/k$. Combining these estimates with
\eqref{eq:partial-core-log-integrals} and
$\log(4k)\geq1$ gives
\[
 |D\log\mu_Uw|\leq10\log(4k)Q+2k|\delta z|,
 \qquad
 |D\log\mu_Pw|\leq59\frac{\log(4k)}{k^2}Q
                                      +\frac4k|\delta z|.
\]
Substitute $Q=4K_vQ_0$.
\end{proof}

Let $Y(\rho)$ be an ordinarily differentiable family of
projective states. As in
Proposition~\ref{prop:partial-core-radial-family}, write
\[
 k=r(Y(\rho)),\quad U=Y_1(\rho),\quad
 \Pin=Y_2(\rho)Y_3(\rho),\quad z=z(Y(\rho)),\quad
 (f,u_+,w_+)=\mathcal R_\downarrow(Y(\rho)).
\]
Primes in the rest of this subsection denote ordinary derivatives
with respect to $\rho$ at the point under consideration.
The scale $a$ is held fixed.

\begin{proposition}
\label{prop:partial-core-radial-multipliers}
Suppose that $Y(\rho)$ satisfies
\eqref{eq:partial-core-initial-state}, $0<a\leq1$, $K\geq1$,
and
\begin{equation}
 \begin{gathered}
 \frac1k\leq Ka,\qquad k\leq\frac Ka,\qquad
 |k'|\leq\frac K{a^2},\\
 |U'|\leq\frac{KU}{a},\qquad
 |\Pin'|\leq\frac{K\Pin}{a},\qquad |z'|\leq\frac Ka.
 \end{gathered}
 \label{eq:partial-core-multiplier-input}
\end{equation}
Set
\begin{equation}
 A_m=(200K_v+2)K^2,\qquad
 B_m=1180K_vK^4+4K^2,\qquad L=\log(4k).
 \label{eq:partial-core-radial-multiplier-constants}
\end{equation}
The two outgoing walls are nonnegative and ordinarily
differentiable, and their multipliers satisfy
\begin{equation}
 |(\log\mu_U\circ Y)'|\leq\frac{A_mL}{a^2},
 \qquad
 |(\log\mu_P\circ Y)'|\leq B_mL.
 \label{eq:partial-core-radial-log-bounds}
\end{equation}
Moreover,
\begin{align}
 |u_+'|&\leq u_+\left(\frac Ka+\frac{A_mL}{a^2}\right),
 &|w_+'|&\leq w_+\left(\frac Ka+B_mL\right).
 \label{eq:partial-core-radial-wall-bounds}
\end{align}
If $U=0$, then $u_+=u_+'=0$. If $\Pin=0$, then
$w_+=w_+'=0$.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:partial-core-log-multipliers}
with $w=Y'(\rho)$. The input derivatives are
$k',U',\Pin',z'$. Since $kU\leq1$ and $\Pin\leq1$, the five terms in
\[
 Q_0=|k'|+k|U'|+|\Pin'|+k^2U|z'|+\frac \Pin k|z'|
\]
are each at most $K^2/a^2$. Hence $Q_0\leq5K^2/a^2$.
For the strong multiplier,
\[
 40K_vLQ_0+2k|z'|
       \leq(200K_v+2)\frac{K^2L}{a^2}.
\]
For the weak multiplier, use $1/k^2\leq K^2a^2$:
\[
 \frac{236K_vLQ_0}{k^2}+\frac4k|z'|
        \leq1180K_vK^4L+4K^2
        \leq B_mL.
\]
These prove \eqref{eq:partial-core-radial-log-bounds}.

The local identities \eqref{eq:partial-core-multiplier-formula}
give
\[
 u_+'=\mu_U\bigl(U'+U(\log\mu_U\circ Y)'\bigr),\qquad
 w_+'=\mu_P\bigl(\Pin'+\Pin(\log\mu_P\circ Y)'\bigr).
\]
Their factors are positive, so the relative input bounds
in \eqref{eq:partial-core-multiplier-input} prove
\eqref{eq:partial-core-radial-wall-bounds}.
If an input wall is zero, its assumed derivative bound
forces its derivative to vanish as well. The displayed
product identities then give both zero-wall conclusions.
\end{proof}

To obtain a small transverse slope, the initial point must
leave a definite angular interval before the exit. The
positive-shear families from the small section have
$z\leq0$, so they satisfy the following condition with $Z=0$.

\begin{lemma}
\label{lem:partial-core-wall-contraction}
Suppose that $y_0$ satisfies
\eqref{eq:partial-core-initial-state}. If
$Z\geq0$, $2\cosh Z\leq k$ and $\alpha\leq Z$, then
\begin{equation}
 0\leq u_*\leq u_0e^{-k/12},\qquad
 0\leq w_*\leq P_0.
 \label{eq:partial-core-wall-contraction}
\end{equation}
\end{lemma}

\begin{proof}
At the downward exit, $\beta>0$ and
$\cosh\beta=r_*\geq99k/100$. Thus $Z\leq\beta$ and
\[
 \frac{99}{50}\leq\frac{\cosh\beta}{\cosh Z}
                      \leq e^{\beta-Z}.
\]
The second inequality follows from the addition formula
for $\cosh$ and $0\leq\tanh Z\leq1$.
Since $\log x\geq1-1/x$ for $x>0$,
\[
 \beta-\alpha\geq\log(99/50)\geq49/99>1/3.
\]
Integrating the coefficient bounds
$L_U\leq-k/4$ and $L_P\leq0$ proves
\eqref{eq:partial-core-wall-contraction}.
\end{proof}

\begin{theorem}
\label{thm:partial-core-radial-cone}
Assume the hypotheses of
Proposition~\ref{prop:partial-core-radial-family}, and let
$A_m,B_m$ be as in
\eqref{eq:partial-core-radial-multiplier-constants}.
Suppose in addition that, for some $D>0$ and $Z\geq0$,
\begin{equation}
 -k'\geq\frac1{Da^2},\qquad
 2\cosh Z\leq k,\qquad z\leq Z,\qquad
 4C_pK^2(U+a\Pin)\leq\frac1{2D}.
 \label{eq:partial-core-cone-input}
\end{equation}
Then
\begin{equation}
 -f'\geq\frac1{2Da^2},\qquad
 |f'|\leq\frac{K+1/(2D)}{a^2},
 \label{eq:partial-core-cone-radial-speed}
\end{equation}
and $0\leq u_+\leq Ue^{-k/12}$, $0\leq w_+\leq \Pin$.
The transverse derivatives satisfy
\begin{align}
 |u_+'|
   &\leq 2D(K+24A_m)\sqrt U\,\sqrt{u_+}\,|f'|,
       \notag\\
 |w_+'|
   &\leq 2DK(1+B_m)a\sqrt \Pin\,\sqrt{w_+}\,|f'|.
 \label{eq:partial-core-radial-cone}
\end{align}
The zero-wall conclusions of
Proposition~\ref{prop:partial-core-radial-multipliers}
hold as well.
\end{theorem}

\begin{proof}
The derivative error
\eqref{eq:partial-core-family-radius-error} and
\eqref{eq:partial-core-cone-input} give
\[
 |f'-k'|\leq\frac1{2Da^2}.
\]
Combining this with the lower bound for $-k'$ and the
upper bound for $|k'|$ proves
\eqref{eq:partial-core-cone-radial-speed}.
Lemma~\ref{lem:partial-core-wall-contraction} supplies the
two value bounds. The stronger lower radius bound
$2/(Ka)\leq k$ implies $1/k\leq Ka$, so
Proposition~\ref{prop:partial-core-radial-multipliers}
applies.

For the strong wall, take a square root in its value bound:
$\sqrt{u_+}\leq\sqrt U\,e^{-k/24}$.
For $k\geq6$, we have $\log(4k)\leq k$ and
$e^{-k/24}\log(4k)\leq24$. The latter follows from
$xe^{-x}\leq1$ at $x=k/24$.
Since $a\leq1$,
\[
 e^{-k/24}\left(\frac Ka+\frac{A_mL}{a^2}\right)
                   \leq\frac{K+24A_m}{a^2}.
\]
Factor one square root from $u_+$ in
\eqref{eq:partial-core-radial-wall-bounds} to obtain
\[
 |u_+'|\leq\sqrt{u_+}\sqrt U\,\frac{K+24A_m}{a^2}.
\]
For the weak wall, $\sqrt{w_+}\leq\sqrt \Pin$ and
$L\leq k\leq K/a$ give
\[
 |w_+'|\leq\sqrt{w_+}\sqrt \Pin\,\frac{K(1+B_m)}a.
\]
Finally, $1\leq2Da^2|f'|$ converts these two inequalities
into \eqref{eq:partial-core-radial-cone}.
All factors are nonnegative, and no division by a wall
amplitude has been used.
\end{proof}

\begin{corollary}
\label{cor:small-section-partial-core-cone}
The constants $h_*,K$ in
Corollary~\ref{cor:small-section-partial-core-response}
can also be used for the following conclusion.
For $0<h\leq h_*$, $q>3$, $\ell>4$ and sufficiently
small $a>0$, every positive-shear input in that
corollary with $V\geq1$ satisfies
\eqref{eq:partial-core-cone-radial-speed} and
\eqref{eq:partial-core-radial-cone} with $D=4096$.
Its outgoing walls satisfy
$0\leq u_+\leq Ue^{-k/12}$ and $0\leq w_+\leq \Pin$.
These are the walls on the original orbit at its first
$V=1$ event strictly after $T=(q/2)\log(1/a)$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:small-section-core-data} gives
$-k'\geq1/(4096a^2)$, $z\leq0$ and $U+\Pin\leq1/k$.
Use $Z=0$, for which $2\cosh Z\leq k$ follows from $k\geq6$.
The radius bound gives $1/k\leq Ka$, so
$U+a\Pin\leq U+\Pin\leq Ka$. Restrict the scale further to
\[
 a\leq\frac1{8C_pK^3\cdot4096}.
\]
Then $4C_pK^2(U+a\Pin)\leq1/(2\cdot4096)$.
All hypotheses of Theorem~\ref{thm:partial-core-radial-cone}
hold. The orbit and first-event identities follow from
the same time shift as in
Corollary~\ref{cor:small-section-partial-core-response}.
\end{proof}

The two cone coefficients depend on $\sqrt U$ and
$a\sqrt \Pin$, respectively. The exponential decay absorbs
the logarithmic derivative of the strong multiplier.
For the weak wall, the extra factor $a$ comes from
comparing a derivative of order $a^{-1}$ with a radial
speed of order $a^{-2}$. This is the quantitative
transverse control needed to continue the outgoing
curve through the following connection.

\subsection{From the remaining core to the next entrance}
\label{sec:partial-core-connection}

After the downward core crossing, the growing wall determines
the next entrance. The estimates for a long connection apply
once its parameters are expressed in terms of the actual
core exit. We first make this identification, then follow
the radius and its derivative through the connection.
The resulting phase differs from the fractional-linear
expression associated with a radius decrement of two by
an error that retains the initial wall amplitudes.

Let $y_0$ satisfy \eqref{eq:partial-core-initial-state}, and
write
\[
 k=r(y_0),\quad U=U_0,\quad \Pin=V_0W_0,\qquad
 (f,u,w)=\mathcal R_\downarrow(y_0).
\]
The connection parameters are
\begin{equation}
 \pi=(\mu,u,w),\qquad
 \mu=\sqrt{f^2-1}-1,\qquad H(\mu+1,1)=f,
 \label{eq:partial-connection-parameters}
\end{equation}
where $H(a,b)=\sqrt{a^2+b^2}$.
Denote by $T_c(\pi)$ the first $W=1$ time of the
connection in Section~\ref{sec:connection-passage}.
At that event, write the state in the original frame as
$(-m_*,U_*,V_*,1)$. Its core coordinates in the reflected
frame are
\begin{equation}
 \Psi(y_0)=(g,\widehat u,\widehat w)
              =(H(m_*-1,1),U_*,V_*).
 \label{eq:partial-connection-output}
\end{equation}

\begin{proposition}
\label{prop:partial-connection-actual}
Suppose that $Z\geq0$, $2\cosh Z\leq k$,
$z(y_0)\leq Z$, and
\[
 0<\eta\leq\varepsilon_0,\qquad
 0<U,\Pin\leq\eta/k.
\]
Then the connection is defined, and
\begin{equation}
 4\leq\mu,\qquad k/2\leq\mu<k,\qquad
 0<u\leq\frac{\eta}{\mu},\qquad0<w\leq\eta.
 \label{eq:partial-connection-domain}
\end{equation}
More precisely, $u\leq Ue^{-k/12}$ and $w\leq \Pin$.
The parameter map $\pi$, the total time
$\tau_\downarrow+T_c\circ\pi$, and $\Psi$ are locally
$C^2$. With the embeddings and reflection of
Section~\ref{sec:era-accumulation},
\begin{equation}
 \iota_+(\Psi(y_0))
   =\mathsf S\Phi_{\tau_\downarrow(y_0)+T_c(\pi(y_0))}(y_0).
 \label{eq:partial-connection-orbit}
\end{equation}
The connection ends at the first $W=1$ event after the
downward core exit, and $g\geq k/4$.
\end{proposition}

\begin{proof}
At the downward crossing, $V=1$ and $M<1$, so the
actual state is
\[
 (1-\sqrt{f^2-1},u,1,w)=(-\mu,u,1,w).
\]
The core energy bound gives
$|(\mu+1)^2+1-k^2|\leq1/8$. Together with $k\geq6$
and $\mu+1>0$, this implies
$4\leq\mu$, $k/2\leq\mu<k$. For the first two
inequalities, an assumed upper bound
$\mu<4$ or $\mu<k/2$ contradicts the lower energy bound.
For the third, $\mu\geq k$ contradicts the upper bound.

Positivity of the scalar wall multipliers and
Lemma~\ref{lem:partial-core-wall-contraction} give
\[
 0<u\leq Ue^{-k/12}\leq\eta/k\leq\eta/\mu,
 \qquad 0<w\leq \Pin\leq\eta/k\leq\eta.
\]
Thus Proposition~\ref{prop:long-connection-arrival}
applies to the actual exit state. The flow composition
identity gives \eqref{eq:partial-connection-orbit}.
The connection band has $|m_*-\mu|\leq1/2$; hence
$m_*-1\geq\mu-3/2\geq\mu/2\geq k/4$.
It follows that $g=H(m_*-1,1)\geq k/4$ and that
the reflected state belongs to the positive entrance
branch $\iota_+$.

For regularity, $f>1$ makes the change
\eqref{eq:partial-connection-parameters} smooth.
Proposition~\ref{prop:partial-core-smooth-exit}
and Proposition~\ref{prop:long-connection-arrival}
give the $C^2$ time and state maps. Their composition
proves the claim, including at an incoming boundary
point with $V_0=1$.
\end{proof}

Consider a differentiable family $Y(\rho)$ satisfying
the hypotheses of
Proposition~\ref{prop:partial-core-radial-family} at
the parameter under consideration. Use $U,\Pin,k,z$ for
its initial core quantities and
$(f,u,w)=\mathcal R_\downarrow\circ Y$ for the
outgoing quantities. Suppose also that $U,\Pin>0$ and
$z\leq Z$, $2\cosh Z\leq k$ for some $Z\geq0$.
Write $(g,\widehat u,\widehat w)=\Psi\circ Y$.
All primes below are ordinary derivatives in $\rho$,
with the scale $a$ fixed.

The connection error from
\eqref{eq:connection-phase-error-definition}, evaluated
on this curve, is
\begin{equation}
 \Delta=g-f+2.
 \label{eq:partial-connection-error}
\end{equation}
This equality holds on a neighborhood of the base
parameter. Indeed, \eqref{eq:partial-connection-parameters}
there identifies the connection's entrance radius with
$f$, so it can also be differentiated.

\begin{proposition}
\label{prop:partial-connection-phase}
For each $K\geq1$ there is $C_K>0$, depending only
on $K$, such that
\begin{equation}
 |\Delta|\leq C_Ka(U+\Pin^2),\qquad
 |\Delta'|\leq C_K(U+\Pin^2).
 \label{eq:partial-connection-error-bounds}
\end{equation}
Put $E_K=16K+4C_pK^2+C_K$. Then $g\geq k/4$ and
\begin{equation}
 |g-(k-2)|\leq E_K(U+a\Pin^2),\qquad
 |g'-k'|\leq E_K\frac{U+a\Pin}{a^2}.
 \label{eq:partial-connection-radius-bounds}
\end{equation}
The reciprocal phase error
\begin{equation}
 \mathcal E=\frac2g-\frac{2/k}{1-2/k}
 \label{eq:partial-connection-reciprocal-error}
\end{equation}
is differentiable and satisfies
\begin{align}
 |\mathcal E|&\leq8E_KK^2a^2(U+a\Pin^2),\notag\\
 |\mathcal E'|&\leq(8E_KK^2+32E_KK^4)(U+a\Pin).
 \label{eq:partial-connection-reciprocal-bounds}
\end{align}
\end{proposition}

\begin{proof}
Proposition~\ref{prop:partial-connection-actual},
with $\eta=\varepsilon_0$, supplies the connection
and its regularity. In particular $g\geq k/4$.
The preceding radius and multiplier estimates give
\begin{gather*}
 |f'|\leq F_K/a^2,\qquad F_K=K+8C_pK^2,\\
 0<u\leq Ue^{-k/12},\qquad0<w\leq \Pin,\\
 |u'|\leq u\left(\frac Ka+\frac{A_m\log(4k)}{a^2}\right),
 \qquad
 |w'|\leq w\left(\frac Ka+B_m\log(4k)\right).
\end{gather*}
The first estimate follows from
\eqref{eq:partial-core-family-radius-error} and
$U+a\Pin\leq2$. The constants $A_m,B_m$ are those in
\eqref{eq:partial-core-radial-multiplier-constants}.

The exponential decay also removes the extra inverse
scale in the strong derivative. Since $1/a\leq Kk$,
\[
 \frac{e^{-k/12}\log(4k)}a
 \leq K\bigl(e^{-k/24}\log(4k)\bigr)
          \bigl(ke^{-k/24}\bigr)\leq576K.
\]
The two factors in parentheses are each at most $24$.
Using $\log(4k)\leq k\leq K/a$ for the weak wall, we obtain
\begin{equation*}
 a|u'|\leq A_cU,\qquad a|w'|\leq B_c\Pin,\qquad
 A_c=K(1+576A_m),\quad B_c=K(1+B_m).
\end{equation*}

Differentiate $H(\mu+1,1)=f$:
\[
 \chi\mu'=f',\qquad
 \chi=\frac{\mu+1}{H(\mu+1,1)}\geq\frac12.
\]
Thus $|\mu'|\leq2F_K/a^2$.
Also $\mu\geq k/2$ and $k\geq2/(Ka)$ imply
$1/\mu\leq Ka$.
The value bound \eqref{eq:connection-radius-decrement}
therefore yields
\[
 |\Delta|\leq24Ka(U+\Pin^2).
\]
Apply the three ordinary derivative bounds in
\eqref{eq:connection-phase-error-derivatives} to
$(\mu',u',w')$. They give
\begin{align*}
 |\Delta'|
 &\leq50000\left(
   \frac{u+w^2}{\mu^2}|\mu'|
      +\frac{|u'|}{\mu}
      +\frac{u+w}{\mu}|w'|\right)\\
 &\leq50000\bigl(2K^2F_K+KA_c+KB_c\bigr)(U+\Pin^2).
\end{align*}
For the last term, use $(U+\Pin)\Pin\leq U+\Pin^2$, since
$\Pin\leq1$. We may consequently choose
\[
 C_K=1+24K+50000(2K^2F_K+KA_c+KB_c).
\]
This proves \eqref{eq:partial-connection-error-bounds}.

Now use the local identity $g=f-2+\Delta$.
Adding the radius errors, with
$a(U+\Pin^2)\leq U+a\Pin^2$, gives the value estimate in
\eqref{eq:partial-connection-radius-bounds}.
For the derivative, use
$a^2(U+\Pin^2)\leq U+a\Pin$ and
\eqref{eq:partial-core-family-radius-error}.
The single constant $E_K$ bounds both sums.

Finally set $b=k-2$ and $e=g-b$. Since $k\geq6$,
the fractional expression in
\eqref{eq:partial-connection-reciprocal-error} equals
$2/b$ on a neighborhood of the base point. Moreover,
\[
 g,b\geq\frac{k}{4}\geq\frac1{2Ka}.
\]
The reciprocal identities give
\[
 \mathcal E=-\frac{2e}{gb},\qquad
 \mathcal E'=-\frac{2e'}{g^2}
              +\frac{2e(g+b)k'}{g^2b^2}.
\]
They imply
\[
 |\mathcal E|\leq8K^2a^2|e|,\qquad
 |\mathcal E'|\leq8K^2a^2|e'|+32K^4a|e|.
\]
Insert \eqref{eq:partial-connection-radius-bounds}
and use $a(U+a\Pin^2)\leq U+a\Pin$. This proves
\eqref{eq:partial-connection-reciprocal-bounds}.
\end{proof}

We next apply the cone estimate to the same family.
For the positive-shear inputs from the small section,
the outgoing cone can be made arbitrarily narrow before
the connection is taken.

\begin{lemma}
\label{lem:small-section-core-cone-decay}
After decreasing $h_*$ if necessary, for each
$0<h\leq h_*$ there is $C_h>0$, chosen before
$q>3$ and $\ell>4$, with the following property.
For every $\delta>0$ and sufficiently small $a>0$,
the inputs of
Corollary~\ref{cor:small-section-partial-core-cone}
satisfy
\begin{equation}
 E_a=a^{(q-2)/2}+\sqrt{n_3/a},\qquad C_hE_a\leq\delta,
 \label{eq:small-section-core-cone-rate}
\end{equation}
and
\begin{equation}
 |u'|\leq C_hE_a\sqrt u\,|f'|,\qquad
 |w'|\leq C_hE_a\sqrt w\,|f'|.
 \label{eq:small-section-core-cone-decay}
\end{equation}
Here $(f,u,w)=\mathcal R_\downarrow\circ Y$ and $f'<0$.
\end{lemma}

\begin{proof}
The initial core amplitudes obey
$U\leq32h a^{q-2}$ and $\Pin\leq2048n_3/a^3$.
Thus
\[
 \sqrt U\leq\sqrt{32h}\,a^{(q-2)/2},\qquad
 a\sqrt \Pin\leq\sqrt{2048}\sqrt{n_3/a}.
\]
Use \eqref{eq:partial-core-radial-cone} with $D=4096$.
Its two coefficients are bounded by $C_hE_a$ if
\[
 C_h=1+8192(K+24A_m)\sqrt{32h}
                         +8192K(1+B_m)\sqrt{2048}.
\]
Finally $n_3\leq a^\ell$ implies
$\sqrt{n_3/a}\leq a^{(\ell-1)/2}$. Both exponents
are positive, so the further scale restriction
$C_hE_a\leq\delta$ is uniform in the permitted $n_3$.
The sign of $f'$ follows from
\eqref{eq:partial-core-cone-radial-speed}.
\end{proof}

\begin{theorem}
\label{thm:small-section-connection}
There are $h_*>0$ and constants $K\geq1$, $C_K>0$
such that the following holds for $0<h\leq h_*$,
$q>3$, $\ell>4$ and sufficiently small $a>0$.
Take the positive-shear family
\eqref{eq:radial-shear-family}, now with
$0<n_3\leq a^\ell$, and its actual state
$Y(\rho)$ at $T=(q/2)\log(1/a)$.
At every $\rho\in[a,2a]$ with $V(Y(\rho))\geq1$,
the next entrance
$G(\rho)=\Psi(Y(\rho))=(g,\widehat u,\widehat w)$
is on the original orbit, at time
\begin{equation}
 T+\tau_\downarrow(Y(\rho))+T_c(\pi(\rho)),
 \label{eq:small-section-connection-time}
\end{equation}
with the reflected frame.
It satisfies the phase estimates
\eqref{eq:partial-connection-error-bounds}--%
\eqref{eq:partial-connection-reciprocal-bounds}.

The maps $f$ and $G$ are differentiable, $g>0$,
$f',g'<0$, and
\begin{equation}
 \left|\frac{g'}{f'}-1\right|\leq\frac1{4\mu},\qquad
 \frac34\leq\frac{g'}{f'}\leq\frac54.
 \label{eq:small-section-connection-radial-ratio}
\end{equation}
The two walls are positive, and
\begin{equation}
 |\widehat u'|\leq\sqrt{\widehat u}\,|g'|,\qquad
 |\widehat w'|\leq\sqrt{\widehat w}\,|g'|.
 \label{eq:small-section-connection-cone}
\end{equation}
Both reciprocal phase derivatives are positive, and
\begin{equation}
 \frac{(2/g)'}{(2/f)'}
             =\left(\frac fg\right)^2\frac{g'}{f'}>0.
 \label{eq:small-section-connection-phase-ratio}
\end{equation}
\end{theorem}

\begin{proof}
Choose the common small-$h$ threshold for the preceding
small-section estimates. Their $K$ is chosen before
$h,q,\ell$, and
Proposition~\ref{prop:partial-connection-phase} chooses
$C_K$ from $K$ alone.
The actual strong wall is positive because $h>0$.
The sign preservation of $N_3$ and the positive
projective height give $W(Y(\rho))>0$; hence $\Pin>0$.
The other hypotheses of the phase proposition follow
from Corollary~\ref{cor:small-section-partial-core-response}
and $z\leq0$. Take $Z=0$.

For the cone, use the threshold $\varepsilon_\ell$
in \eqref{eq:long-connection-cone-threshold}.
Proposition~\ref{prop:small-section-core-data}, with
entry bound $\eta=\varepsilon_\ell$, and
Proposition~\ref{prop:partial-connection-actual} give
\[
 0<u\leq\varepsilon_\ell/\mu,\qquad
 0<w\leq\varepsilon_\ell.
\]
Apply Lemma~\ref{lem:small-section-core-cone-decay}
with $\delta=1$. The input curve then satisfies
$|u'|\leq\sqrt u\,|f'|$ and
$|w'|\leq\sqrt w\,|f'|$.
Differentiating \eqref{eq:partial-connection-parameters}
shows that its connection tangent is
$v=(\mu',u',w')$ with $\chi\mu'=f'$.
Since $f'<0$, the vector $v/f'$ has unit input
radial derivative and lies in the cone of
Proposition~\ref{prop:long-connection-cone}.

Let $d$ be its image under the connection differential.
Linearity gives $G'=f'd$. That proposition yields
$d_r\geq3/4$ and $|d_r-1|\leq1/(4\mu)$, which prove
\eqref{eq:small-section-connection-radial-ratio}
and $g'<0$. Its transverse bounds imply
\eqref{eq:small-section-connection-cone}.
Positive wall multipliers along both passages give
$\widehat u,\widehat w>0$.
The chain rule for reciprocal functions proves
\eqref{eq:small-section-connection-phase-ratio}.

Finally, the downward event is the first $V=1$
crossing strictly after $T$ by
Corollary~\ref{cor:small-section-partial-core-cone}.
The following connection ends at its first $W=1$
crossing. Applying \eqref{eq:partial-connection-orbit}
after the fixed initial time $T$ gives
\eqref{eq:small-section-connection-time}.
All derivatives refer to these actual event maps,
including when $V(Y(\rho))=1$.
\end{proof}

The same original curve has now reached an upward
core entrance with a controlled phase and a tangent
in the radial cone. The next step is to obtain such an entrance
also when the fixed initial decay ends outside the
core, giving a common section on which to apply the estimates.

\subsection{A common return from the positive shear family}
\label{sec:entrance-common-return}

If the initial decay ends with $0<V<1$, the active wall
must first grow to the incoming core section. This
additional passage preserves the small wall amplitudes
needed for the core estimates. Its endpoint then leads
to the same downward event used in the preceding subsections.
Selecting this event by its direction gives a smooth
return as the intermediate state passes through $V=1$.

We first work with a general projective state
$y=(m,u,v,w)$. Write $r(y)=H(m-1,v)$ and retain
$T_{\rm in}$ and $\mathcal P$ from
Proposition~\ref{prop:incoming-passage}.

\begin{lemma}
\label{lem:entrance-core-smallness}
Suppose that
\begin{equation}
 \begin{split}
 k=r(y)&\geq8,\qquad m\geq1,\qquad0<v<1,\\
 0\leq u,w&\leq\varepsilon_0,\qquad
 0<\eta\leq\varepsilon_0,\qquad
 u+vw\leq\frac{\eta}{2k}.
 \end{split}
 \label{eq:entrance-core-input}
\end{equation}
Let $y_+=\mathcal P(y)$ and $\kappa=r(y_+)$.
Then
\begin{equation}
 \begin{split}
 &\kappa\geq6,\qquad
       \frac{99}{100}k\leq\kappa\leq\frac{101}{100}k,\\
 &(y_+)_V=1,\qquad (y_+)_M>1,\\
 &0\leq(y_+)_U\leq u,\qquad
       0\leq(y_+)_W\leq vw,\\
 &(y_+)_U+(y_+)_W\leq\frac{\eta}{\kappa}.
 \end{split}
 \label{eq:entrance-core-output}
\end{equation}
In particular, $y_+$ belongs to the closed core region
\eqref{eq:core-closed-region}, with reference radius
$\kappa$, and its angle is $-\operatorname{arcosh}\kappa$.
\end{lemma}

\begin{proof}
Proposition~\ref{prop:incoming-passage} applies to $y$.
Its radius band gives the first line of
\eqref{eq:entrance-core-output}, and the arrival is
upward with $(y_+)_M>1$.
Set $L=\log(1/v)>0$. The wall estimates at arrival give
\[
 (y_+)_U\leq u,\qquad
 (y_+)_W\leq vw e^{-L/k}\leq vw.
\]
Since $\kappa\leq2k$,
\[
 (y_+)_U+(y_+)_W
       \leq u+vw\leq\frac{\eta}{2k}
       \leq\frac{\eta}{\kappa}.
\]
At this point the energy difference from its own
reference radius is zero, and $V=1$. These facts give
all the defining core inequalities. Finally
$\cosh z(y_+)=\kappa$ and $z(y_+)<0$, which identify
the incoming angle.
\end{proof}

Recall that $\tau_\downarrow$ selects the first positive
$V=1$ event with negative normalized-time derivative,
and $\mathcal R_\downarrow$ records its radius and walls
as in \eqref{eq:partial-core-oriented-return}.

\begin{proposition}
\label{prop:entrance-downward-identity}
Under \eqref{eq:entrance-core-input}, these maps are
defined and $C^2$ on an ordinary open neighborhood
of $y$. On a possibly smaller neighborhood they satisfy
\begin{equation}
 \begin{split}
 \tau_\downarrow
    &=T_{\rm in}+\tau_\downarrow\circ\mathcal P,\\
 \mathcal R_\downarrow
    &=\mathcal R_\downarrow\circ\mathcal P.
 \end{split}
 \label{eq:entrance-downward-identity}
\end{equation}
The corresponding orbit segments remain in the
projective chart.
\end{proposition}

\begin{proof}
Put $S=T_{\rm in}(y)>0$ and $y_+=\mathcal P(y)$.
Lemma~\ref{lem:entrance-core-smallness} and
Proposition~\ref{prop:partial-core-smooth-exit} give a
first downward time $t_+=\tau_\downarrow(y_+)>0$.
The inverse projective chart at $y_+$ reconstructs
the normalized state reached from $y$ at time $S$.
The group property of the normalized flow therefore gives
\begin{equation}
 \Phi_t(y_+)=\Phi_{S+t}(y),\qquad t\geq0,
 \label{eq:entrance-flow-translation}
\end{equation}
whenever these projective expressions are used along
the passages. The underlying normalized states agree,
so their active-wall rates agree as well.
Thus $S+t_+$ is a downward event for the orbit from $y$.

There is no downward event in $[0,S]$, because the
active-wall rate is strictly positive throughout the
incoming passage. Any downward event at a time $t>S$
corresponds, by \eqref{eq:entrance-flow-translation},
to one at time $t-S$ on the orbit from $y_+$.
The minimality of $t_+$ gives $t-S\geq t_+$.
This proves both identities at $y$.

For nearby initial points, the incoming passage still
has positive height and positive active-wall rate on
its whole moving time interval. This persistence is
part of the ordinary-neighborhood construction in
Proposition~\ref{prop:incoming-passage}.
Its endpoint varies continuously and hence lies in
the ordinary neighborhood on which the first downward
event from $y_+$ is smooth. Shrink the initial
neighborhood also to preserve the positive denominator
of the inverse chart. The same time-translation and
minimality argument now proves
\eqref{eq:entrance-downward-identity} throughout this
neighborhood. Both right-hand sides are $C^2$.
The positive charts on the two compact orbit segments
also persist there, completing the proof.
\end{proof}

Fix the positive shear sign and write the initial
normalized state and its projective image at time $T$ as
\begin{equation}
 \begin{split}
 x_0(n_2,n_3,\rho)&=\Xi_h(\rho,n_2,n_3),\\
 T&=\frac q2\log(1/a),\\
 Y(n_2,n_3,\rho)&=\operatorname{proj}
                      \bigl(\phi_Tx_0(n_2,n_3,\rho)\bigr).
 \end{split}
 \label{eq:positive-shear-joint-family}
\end{equation}
Here $\operatorname{proj}$ is the coordinate map
\eqref{eq:projective-coordinates}, and $T$ is held
fixed when the three initial parameters vary.

\begin{lemma}
\label{lem:small-section-entrance-input}
There is $h_*>0$ such that, for each $0<h\leq h_*$,
$q>3$, $\ell>4$, and $0<\eta\leq\varepsilon_0$,
all sufficiently small $a>0$ have the following
property. Suppose
\begin{equation}
 \begin{split}
 0\leq\varepsilon&\leq1/64,\qquad
       0<n_2\leq2\varepsilon a,\\
 0\leq n_3&\leq2\varepsilon a,\qquad
       n_3\leq a^\ell,\qquad a\leq\rho\leq2a.
 \end{split}
 \label{eq:positive-shear-common-domain}
\end{equation}
If $Y_V<1$, then $y=Y$ satisfies
\eqref{eq:entrance-core-input}, with $y_U>0$.
Its upward arrival has radius
\begin{equation}
 \frac1{32a}\leq\kappa\leq\frac{64}{a}.
 \label{eq:small-section-entrance-radius}
\end{equation}
The choice of the scale threshold is uniform in
$\varepsilon,n_2,n_3,\rho$.
\end{lemma}

\begin{proof}
Apply Proposition~\ref{prop:small-section-core-data}
with $\eta/2$ in place of $\eta$ and require
$a\leq1/512$. At the intermediate state,
\[
 M>1,\qquad \frac1{16a}\leq k\leq\frac{32}{a},
 \qquad U+VW\leq\frac{\eta}{2k}.
\]
In particular $k\geq8$ and $U\leq\varepsilon_0$.
The value bounds \eqref{eq:projection-coordinate-bounds}
give $U>0$ and $V>0$ because $h,n_2>0$.
They also give
\[
 0\leq W\leq\frac{16n_3}{a^2}
             \leq16a^2\leq\varepsilon_0,
\]
where we used $\ell>4$ and $a\leq1$.
Thus all the incoming conditions hold whenever $V<1$.
Lemma~\ref{lem:entrance-core-smallness} gives
$99k/100\leq\kappa\leq101k/100$, which implies
\eqref{eq:small-section-entrance-radius}.
All thresholds used above precede the choice of the
four parameters in
\eqref{eq:positive-shear-common-domain}.
\end{proof}

\begin{theorem}[A common outgoing core crossing]
\label{thm:positive-shear-downward-return}
There is $h_*>0$ such that, for every $0<h\leq h_*$,
$q>3$ and $\ell>4$, all sufficiently small $a>0$
have the following property on
\eqref{eq:positive-shear-common-domain}.
The time
\begin{equation}
 t_{\rm out}=T+\tau_\downarrow(Y)>T
 \label{eq:positive-shear-downward-time}
\end{equation}
is the first time strictly after $T$ at which the
original orbit has $V=1$ with negative normalized-time
derivative. Its core output is
\begin{equation}
 \mathcal R_\downarrow(Y)
       =\mathcal C\bigl(\operatorname{proj}
                                (\phi_{t_{\rm out}}x_0)\bigr),
 \qquad \mathcal C(M,U,V,W)=(H(M-1,V),U,VW).
 \label{eq:positive-shear-downward-state}
\end{equation}
The time and output are $C^2$ functions of
$(n_2,n_3,\rho)$ near each such point.
The conclusion includes $n_3=0$ and intermediate
states with $V=1$.
\end{theorem}

\begin{proof}
Choose a common threshold for
Proposition~\ref{prop:small-section-core-data} and
Lemma~\ref{lem:small-section-entrance-input}, taking
$\eta=\varepsilon_0$.
If $Y_V\geq1$, then $Y_M>1$ and
\eqref{eq:partial-core-initial-state} holds.
Proposition~\ref{prop:partial-core-smooth-exit} gives
the first downward event and its $C^2$ maps.
If $Y_V<1$, use
Proposition~\ref{prop:entrance-downward-identity}.
Both cases select the event defining
$\tau_\downarrow$.

The inverse chart at $Y$ equals $\phi_Tx_0$,
so the normalized flow composition gives
\[
 \Phi_t(Y)=\operatorname{proj}(\phi_{T+t}x_0).
\]
Equality of the normalized states also identifies the
crossing rates. A candidate downward event after $T$
therefore corresponds to one after time zero from $Y$,
with elapsed time reduced by $T$. This proves the
first-event claim and
\eqref{eq:positive-shear-downward-state}.

The radicand of $\Xi_h$ is strictly positive at the
initial state, the normalized flow is smooth near
$(x_0,T)$, and its height at $T$ is positive.
Consequently $Y$ is jointly $C^2$ in all three initial
parameters on an ordinary open neighborhood.
Composition with the ordinary maps
$\tau_\downarrow$ and $\mathcal R_\downarrow$ proves
the stated regularity, also at a zero weak wall.
\end{proof}

For positive $n_3$, the weak wall grows after the core
exit and reaches the next incoming section. Define
$(f,u,w)=\mathcal R_\downarrow(Y)$ and use the same
connection parameters and reflected output as in
\eqref{eq:partial-connection-parameters} and
\eqref{eq:partial-connection-output}:
\begin{equation}
 \begin{split}
 \pi&=(\sqrt{f^2-1}-1,u,w),\qquad
       G=\Psi(Y)=(g,\widehat u,\widehat w),\\
 t_{\rm next}&=T+\tau_\downarrow(Y)+T_c(\pi).
 \end{split}
 \label{eq:positive-shear-common-connection}
\end{equation}

\begin{corollary}
\label{cor:positive-shear-common-connection}
After decreasing the common thresholds in
Theorem~\ref{thm:positive-shear-downward-return},
assume also $n_3>0$. The connection in
\eqref{eq:positive-shear-common-connection} is defined,
ends at the first $W=1$ event after $t_{\rm out}$,
and satisfies
\begin{equation}
 \iota_+(G)
       =\mathsf S\operatorname{proj}(\phi_{t_{\rm next}}x_0).
 \label{eq:positive-shear-common-orbit}
\end{equation}
The maps $\pi,G,2/g,t_{\rm next}$ are jointly $C^2$
in $(n_2,n_3,\rho)$ near every point of the stated
domain. All three coordinates of $G$ are positive.
\end{corollary}

\begin{proof}
For $Y_V\geq1$, apply
Proposition~\ref{prop:partial-connection-actual}
with $Z=0$ and $\eta=\varepsilon_0$; the angle and
wall conditions follow from
Proposition~\ref{prop:small-section-core-data}.

For $Y_V<1$, put $y_+=\mathcal P(Y)$ and
$\kappa=r(y_+)$. Positivity of the wall multipliers
gives $(y_+)_U,(y_+)_W>0$.
Lemma~\ref{lem:entrance-core-smallness} puts this
state on the incoming boundary with total wall
amplitude at most $\varepsilon_0/\kappa$.
Apply Proposition~\ref{prop:partial-connection-actual}
at $y_+$, again with $Z=0$. Its parameters obey
\[
 \mu\geq4,\quad \kappa/2\leq\mu<\kappa,\quad
 0<u\leq\varepsilon_0/\mu,\quad
 0<w\leq\varepsilon_0,
\]
and more precisely
$u\leq(y_+)_Ue^{-\kappa/12}$ and $w\leq(y_+)_W$.
By \eqref{eq:entrance-downward-identity}, these are
exactly the parameters computed from
$\mathcal R_\downarrow(Y)$ in
\eqref{eq:positive-shear-common-connection}.
The time identity in the same proposition and the
group property give
\eqref{eq:positive-shear-common-orbit}.
In both cases the first-arrival statement follows
from the actual connection, and its positive walls
and positive radius give the positivity of $G$.

Finally $f>1$, so the parameter change defining
$\pi$ is smooth. Theorem~\ref{thm:positive-shear-downward-return}
gives its joint $C^2$ dependence.
The connection time and state are $C^2$
functions of $\pi$ by
Proposition~\ref{prop:long-connection-arrival}.
Composing these maps proves the regularity of $G$
and $t_{\rm next}$, and $g>0$ permits division to
obtain $2/g$.
\end{proof}

The same event formulas now apply throughout each
positive-wall shear interval. To control its image
as a radial graph, it remains to estimate the
differential during the additional incoming passage.
The decay in \eqref{eq:incoming-output} will retain
the wall amplitudes in that comparison.

\subsection{Radial directions through the incoming passage}
\label{sec:entrance-radial-direction}

An arbitrarily small active wall can produce a long wait before
the core. The wall derivatives grow with this waiting time, but
the walls themselves decay. Keeping half of that decay gives
uniform estimates for the square-root slopes used by the core
and connection maps. The core radius has a simpler response:
its derivative changes by one power of the small scale less
than its leading radial derivative.

For $y=(m,u,v,w)$ write
\[
 k=r(y)=H(m-1,v),\qquad b=u+w,\qquad
 J=uv+v^2b^2,\qquad L=\log(1/v).
\]
Let $\mathcal P(y)$ be the actual first upward arrival,
and denote its core radius and two walls by
\[
 \kappa(y)=r(\mathcal P(y)),\qquad
 U_+(y)=\mathcal P_U(y),\qquad W_+(y)=\mathcal P_W(y).
\]
The stable radius used in
Sections~\ref{sec:entrance-phase-transport}--\ref{sec:entrance-physical-radius}
will be denoted here by
\[
 r_s(y)=H(P(m,u,w)-1,v).
\]
This notation distinguishes it from the input core radius $r$.

\begin{proposition}
\label{prop:entrance-ordinary-direction}
There are universal constants $C>0$ and
$0<\varepsilon_1\leq\varepsilon_0$ with the following
property. Suppose
\[
 k\geq7/4,\qquad m\geq1,\qquad
 0<u,w\leq\varepsilon_1,\qquad0<v<1.
\]
For an ordinary initial direction
$d=(d_m,d_u,d_v,d_w)$ and a number $D_0\geq0$, assume
\begin{equation}
 |d_m|\leq D_0k^2,\qquad
 |d_u|\leq D_0ku,\qquad |d_v|\leq D_0kv,\qquad
 |d_w|\leq D_0kw.
 \label{eq:entrance-relative-direction}
\end{equation}
Then
\begin{align}
 |\kappa(y)-k|&\leq C\frac{b^2+J}{k},
 \label{eq:entrance-ordinary-radius-value}\\
 |D\kappa(y)d-Dr(y)d|&\leq CD_0(b^2+kJ),
 \label{eq:entrance-ordinary-radius-direction}\\
 |DU_+(y)d|&\leq CD_0k^2\sqrt{uv}\sqrt{U_+(y)},\notag\\
 |DW_+(y)d|&\leq CD_0k\sqrt{wv}\sqrt{W_+(y)}.
 \label{eq:entrance-ordinary-wall-direction}
\end{align}
The derivatives are those of the actual arrival maps
on their ordinary open domains.
\end{proposition}

\begin{proof}
We first compare the two input radii, then use the
arrival columns already proved in the stable radial
coordinates. Put
\[
 c=m-1,\qquad \chi=P(m,u,w)-1,\qquad s=r_s(y).
\]
The incoming radius band gives $m>2$ and
$c,\chi>0$. Choose $A>0$ for the projection estimates
\eqref{eq:entrance-projection-scales}. They imply
\[
 |\chi-c|\leq Ab^2/k,\qquad |s-k|\leq Ab^2/k.
\]
Since $s,k\geq k/2$ and $c/k\leq1$, the identities
\[
 \frac{\chi}{s}-\frac ck
   =\frac{\chi-c}{s}-\frac ck\,\frac{s-k}{s},
 \qquad
 \frac1s-\frac1k=-\frac{s-k}{sk}
\]
give
\begin{equation*}
 \left|\frac{\chi}{s}-\frac ck\right|
       \leq\frac{4Ab^2}{k^2},\qquad
 \left|\frac1s-\frac1k\right|
       \leq\frac{4Ab^2}{k^3}.
\end{equation*}
The same projection bounds, applied to
\eqref{eq:entrance-relative-direction}, give
\[
 |DP(y)d-d_m|
 \leq \frac{Ab^2}{k^2}|d_m|
       +\frac{Ab}{k}(|d_u|+|d_w|)
 \leq2AD_0b^2.
\]
The exact differential comparison is
\begin{equation*}
 \begin{split}
 Dr_s(y)d-Dr(y)d
   ={}&\frac{\chi}{s}\bigl(DP(y)d-d_m\bigr)\\
     &+\left(\frac{\chi}{s}-\frac ck\right)d_m
       +v\left(\frac1s-\frac1k\right)d_v.
 \end{split}
\end{equation*}
Here $\chi/s\leq1$ and $v\leq k$. Substitution yields
\begin{equation}
 |Dr_s(y)d-Dr(y)d|\leq10AD_0b^2,\qquad
 |Dr_s(y)d|\leq(10A+2)D_0k^2.
 \label{eq:entrance-input-radius-response}
\end{equation}
For the second inequality, use
$Dr(y)d=(cd_m+vd_v)/k$, so that
$|Dr(y)d|\leq2D_0k^2$, and $b^2\leq1\leq k^2$.

In the local input coordinates $(r_s,u,v,w)$, let
$F$ be the physical arrival radius of
\eqref{eq:entrance-physical-return}. Its derivative
columns, with the waiting factors bounded by
\eqref{eq:entrance-terminal-clock}, imply
\begin{equation*}
 \begin{split}
 |F-s|&\leq CJ/k,\qquad |F_s-1|\leq CJ/k^2,\\
 |F_u|&\leq C(v+v^2b)/k,\qquad
 |F_v|\leq C(u+vb^2),\\
 |F_w|&\leq C(uv+v^2b)/k.
 \end{split}
\end{equation*}
These are direct weakenings of
Proposition~\ref{prop:entrance-physical-bounds}, after
a universal enlargement of $C$.
The transformed direction is
$e=(Dr_s(y)d,d_u,d_v,d_w)$. Put
$D_1=(10A+2)D_0$. All its components satisfy
\eqref{eq:entrance-relative-direction} with $D_1$ and
with the first component interpreted as radial.
Expanding $DF\,e-e_s$ by its four columns gives
\[
 |DF\,e-e_s|
 \leq CD_1\{J+u(v+v^2b)+kJ+w(uv+v^2b)\}
 \leq4CD_1kJ.
\]
The last inequality uses $u(v+v^2b)\leq J$ and
$w(uv+v^2b)\leq J$, together with $k\geq1$.
The local inverse chart identifies $DF\,e$ with
$D\kappa(y)d$. Combining this estimate with
\eqref{eq:entrance-input-radius-response} proves
\eqref{eq:entrance-ordinary-radius-direction}.
The value estimate follows in the same way from
$|\kappa-r_s|\leq CJ/k$ and $|r_s-r|\leq Ab^2/k$.

For the walls, use the logarithmic arrival columns
\eqref{eq:entrance-three-wall-columns} and
\eqref{eq:entrance-active-wall-columns}. In the same
radial coordinates they give
\begin{align*}
 |D\ell_U\,e|
 &\leq C L|e_s|+(1/u+C)|e_u|
                    +(Ck/v)|e_v|+C|e_w|,\\
 |D\ell_W\,e|
 &\leq (CL/k^2)|e_s|+(C/k^2)|e_u|
                    +(C/v)|e_v|+(1/w+C/k^2)|e_w|.
\end{align*}
The relative wall bounds cancel the inverse input
amplitudes. Using $u,w\leq1$ and $k\geq1$ gives,
after another universal enlargement of $C$,
\begin{equation}
 \begin{split}
 |DU_+(y)d|&\leq CD_0k^2(1+L)U_+(y),\\
 |DW_+(y)d|&\leq CD_0(k+L)W_+(y).
 \end{split}
 \label{eq:entrance-ordinary-log-wall-response}
\end{equation}
The actual decay at arrival is
\[
 U_+\leq uv e^{-kL/3},\qquad
 W_+\leq wv e^{-L/k}.
\]
Taking square roots, while leaving one square-root
factor of each output wall unchanged in
\eqref{eq:entrance-ordinary-log-wall-response},
reduces the remaining time factors to
\begin{equation*}
 (1+L)e^{-kL/6}\leq6,\qquad
 (k+L)e^{-L/(2k)}\leq2k.
\end{equation*}
Indeed, both follow from $(1+x)e^{-x}\leq1$ for
$x\geq0$, with $x=kL/6$ and $x=L/(2k)$ respectively.
This proves \eqref{eq:entrance-ordinary-wall-direction}.
\end{proof}

Return to the positive shear family
\eqref{eq:positive-shear-joint-family}. In this subsection
we assume \eqref{eq:positive-shear-common-domain} with
$n_3>0$. Write
\[
 Y(\rho)=(M,U,V,W),\qquad k(\rho)=r(Y(\rho)),
 \qquad Z(\rho)=\mathcal P(Y(\rho)),
\]
and
\[
 \kappa(\rho)=r(Z(\rho)),\qquad
 U_+(\rho)=Z_U(\rho),\qquad W_+(\rho)=Z_W(\rho).
\]
The incoming maps in these expressions are used at
parameters with $V(\rho)<1$. Derivatives keep
$a,h,q,n_2,n_3$ fixed.

\begin{lemma}
\label{lem:small-section-entrance-directions}
There are $h_*>0$ and $D_*>0$, chosen before $h,q,\ell$,
such that the following holds. For every
$0<h\leq h_*$, $q>3$, $\ell>4$ and
$0<\delta\leq\varepsilon_0$, all sufficiently small
$a>0$ satisfy, at every parameter with $V<1$,
\begin{equation}
 \begin{split}
 &0<U,W\leq\delta,\qquad
       U+VW\leq\frac{\delta}{2k},\\
 &|M'|\leq D_*k^2,\qquad
       |U'|\leq D_*kU,\qquad
       |V'|\leq D_*kV,\qquad |W'|\leq D_*kW.
 \end{split}
 \label{eq:small-section-entrance-directions}
\end{equation}
The radius bounds $1/(16a)\leq k\leq32/a$ and $k\geq8$
also hold, and $Y$ is ordinarily differentiable.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:small-section-entrance-input} with
$\eta=\delta$, and Proposition~\ref{prop:small-section-coordinate-response}.
Their common small-$h$ threshold is independent of
$q,\ell,\delta$. The first lemma gives
$U+VW\leq\delta/(2k)$ and hence $U\leq\delta$.
Require also $a\leq\min\{1,\delta/16\}$. Since
$n_3\leq a^\ell$ and $\ell>4$,
\[
 W\leq16n_3/a^2\leq16a^2\leq16a\leq\delta.
\]
Both walls are positive by their multiplicative
equations and $h,n_3>0$.
The lower radius bound gives $1/a\leq16k$.
Thus the relative derivative estimates
\eqref{eq:partial-core-coordinate-response} imply
\eqref{eq:small-section-entrance-directions} with
$D_*=256K_0$.
\end{proof}

\begin{proposition}
\label{prop:small-section-entrance-radial-speed}
There are constants $h_*>0$ and $B>0$, chosen before
$h,q,\ell$, such that for every $0<h\leq h_*$,
$q>3$, $\ell>4$, and all sufficiently small $a>0$,
the preceding family satisfies, wherever $V<1$,
\begin{equation}
 |\kappa-k|\leq Ba,\qquad
 |\kappa'-k'|\leq B/a,\qquad
 \frac1{8192a^2}\leq-\kappa'\leq\frac{1537}{a^2}.
 \label{eq:small-section-entrance-radial-speed}
\end{equation}
Moreover, for any prescribed $\theta>0$ the scale
threshold can be decreased so that
\begin{equation}
 |U_+'|\leq\theta\sqrt{U_+}\,|\kappa'|,\qquad
 |W_+'|\leq\theta\sqrt{W_+}\,|\kappa'|.
 \label{eq:small-section-entrance-narrow-cone}
\end{equation}
All these are ordinary derivatives, and $U_+,W_+>0$.
\end{proposition}

\begin{proof}
Take $\delta\leq\varepsilon_1$ in
Lemma~\ref{lem:small-section-entrance-directions}.
Proposition~\ref{prop:entrance-ordinary-direction}
applies to $d=Y'(\rho)$ with $D_0=D_*$.
Here $b=U+W\leq1$ and $J=UV+V^2b^2\leq2$.
Using the two radius bounds gives
\[
 |\kappa-k|\leq3C/k\leq48Ca,\qquad
 |\kappa'-k'|\leq CD_*(1+2k)
                         \leq96CD_*/a.
\]
Choose $B=48C+96CD_*+1$. The original radial speed
is bounded by \eqref{eq:partial-core-radius-response}.
If $a\leq1/(8192B)$, then
$B/a\leq1/(8192a^2)$.
Subtracting this error from the lower bound for
$-k'$, and adding it to the upper bound, proves
\eqref{eq:small-section-entrance-radial-speed}.

For the wall slopes, the radius upper bound and the
new lower speed give
\[
 k^2\leq\frac{1024}{a^2}
              \leq2^{23}|\kappa'|.
\]
Let $E=2^{23}CD_*$ and choose
\[
 \delta=\min\{\varepsilon_1,(\theta/E)^2\}.
\]
After decreasing $a$ as required by the preceding
lemma, both $\sqrt{UV}$ and $\sqrt{WV}$ are at most
$\sqrt\delta$, because $V<1$.
Use \eqref{eq:entrance-ordinary-wall-direction} and
$k\leq k^2$ to obtain
\[
 |U_+'|\leq E\sqrt\delta\,\sqrt{U_+}\,|\kappa'|,
 \qquad
 |W_+'|\leq E\sqrt\delta\,\sqrt{W_+}\,|\kappa'|.
\]
Since $E\sqrt\delta\leq\theta$, these are
\eqref{eq:small-section-entrance-narrow-cone}.
Differentiability and positivity follow from the
ordinary arrival map and its positive wall multipliers.
\end{proof}

The first downward event from $Y$ follows a full
core passage from $Z$. To transfer derivatives as well
as states, this identification is needed on a
neighborhood of the parameter.

Put $X=(\kappa,U_+,W_+)$ and let $\mathcal R$ denote
the full core return in radius and wall coordinates.
Near a parameter with $V<1$, the upward arrival
satisfies $Z_V=1$ and $Z_M>1$, so
$Z=\iota_+(X)$. The full core time and the downward
time from this state agree at the reference point.
Both are continuous nearby and solve the same
transverse arrival equation near that time. The local
uniqueness from the implicit function theorem makes
them equal on a neighborhood. Combining this fact
with \eqref{eq:entrance-downward-identity} gives
\begin{equation}
 \mathcal R_\downarrow(Y(\rho))
                   =\mathcal R(X(\rho))
 \quad\hbox{on a neighborhood of the reference parameter}.
 \label{eq:entrance-full-core-identity}
\end{equation}
Consequently their ordinary derivatives agree there.

\begin{proposition}
\label{prop:entrance-core-connection-cone}
For the positive-wall family above, after a common
decrease of the scale thresholds, write
\[
 (f,u,w)=\mathcal R_\downarrow(Y),\qquad
 G=\Psi(Y)=(g,\widehat u,\widehat w),\qquad
 \mu=\sqrt{f^2-1}-1.
\]
At every parameter with $V<1$,
$\kappa',f',g'<0$, and
\begin{align}
 \left|\frac{f'}{\kappa'}-1\right|
       &\leq\frac1{32\kappa},&
 \frac34\leq\frac{f'}{\kappa'}&\leq\frac54,
 \label{eq:entrance-full-core-radial-ratio}\\
 |u'|&\leq\left(1-\frac1{16\kappa}\right)\sqrt u\,|f'|,&
 |w'|&\leq\left(1-\frac1{16\kappa}\right)\sqrt w\,|f'|,
 \label{eq:entrance-full-core-cone}\\
 \left|\frac{g'}{f'}-1\right|
       &\leq\frac1{4\mu},&
 \frac34\leq\frac{g'}{f'}&\leq\frac54,
 \label{eq:entrance-connection-radial-ratio}\\
 |\widehat u'|&\leq\sqrt{\widehat u}\,|g'|,&
 |\widehat w'|&\leq\sqrt{\widehat w}\,|g'|.
 \label{eq:entrance-connection-cone}
\end{align}
Both reciprocal phase derivatives are positive, and
\begin{equation}
 \frac{(2/g)'}{(2/f)'}
                  =\left(\frac fg\right)^2\frac{g'}{f'}.
 \label{eq:entrance-connection-reciprocal-ratio}
\end{equation}
\end{proposition}

\begin{proof}
Choose the core threshold $\varepsilon_c$ from
Proposition~\ref{prop:large-core-cone}.
Use Lemma~\ref{lem:small-section-entrance-directions}
with $\delta=\varepsilon_c$, and
Proposition~\ref{prop:small-section-entrance-radial-speed}
with $\theta=1$.
By Lemma~\ref{lem:entrance-core-smallness}, the upward
arrival has
\[
 \kappa\geq6,\qquad
 0<U_+,W_+\leq\varepsilon_c/\kappa.
\]
Since $\kappa'<0$, the tangent $X'/\kappa'$ has radial
component one and wall components bounded by
$\sqrt{U_+}$ and $\sqrt{W_+}$.
Apply the core cone estimate to this vector.
By linearity and \eqref{eq:entrance-full-core-identity},
the radial component of its image is $f'/\kappa'$.
The estimate \eqref{eq:large-core-cone-margin} gives
\eqref{eq:entrance-full-core-radial-ratio};
in particular $f'<0$.
Multiplying the two wall inequalities by $|\kappa'|$
gives \eqref{eq:entrance-full-core-cone}.

Next choose the long-connection threshold
$\varepsilon_\ell$ of \eqref{eq:long-connection-cone-threshold}.
Apply Lemma~\ref{lem:small-section-entrance-input} with
$\eta=\varepsilon_\ell$. At the ensuing core exit,
Proposition~\ref{prop:partial-connection-actual} gives
\[
 \mu\geq4,\qquad
 0<u\leq\varepsilon_\ell/\mu,\qquad
 0<w\leq\varepsilon_\ell.
\]
The factor in \eqref{eq:entrance-full-core-cone} is
at most one, so the input tangent to this connection
satisfies $|u'|\leq\sqrt u\,|f'|$ and
$|w'|\leq\sqrt w\,|f'|$.
In connection coordinates, set
$\chi=(\mu+1)/H(\mu+1,1)$; differentiation gives
$\chi\mu'=f'$.
Thus $(\mu',u',w')/f'$ has unit physical radial
derivative. Proposition~\ref{prop:long-connection-cone},
followed by multiplication by $f'<0$, proves
\eqref{eq:entrance-connection-radial-ratio} and
\eqref{eq:entrance-connection-cone}, with $g'<0$.
Finally $f,g>0$. Differentiating their reciprocals
gives the positivity and
\eqref{eq:entrance-connection-reciprocal-ratio}.
\end{proof}

\begin{corollary}[The whole positive shear interval]
\label{cor:positive-shear-all-active-cone}
There is $h_*>0$ such that, for every $0<h\leq h_*$,
$q>3$, $\ell>4$, and all sufficiently small $a>0$,
the common return $G=(g,\widehat u,\widehat w)$ of
\eqref{eq:positive-shear-common-connection} satisfies
\begin{equation}
 g'<0,\qquad
 |\widehat u'|\leq\sqrt{\widehat u}\,|g'|,\qquad
 |\widehat w'|\leq\sqrt{\widehat w}\,|g'|,\qquad
 (2/g)'>0
 \label{eq:positive-shear-all-active-cone}
\end{equation}
at every $\rho\in[a,2a]$ under
\eqref{eq:positive-shear-common-domain} with $n_3>0$.
The return and its phase are $C^2$ functions
throughout this interval.
\end{corollary}

\begin{proof}
Take the common thresholds of
Theorem~\ref{thm:small-section-connection} and
Proposition~\ref{prop:entrance-core-connection-cone}.
At a point with $V\geq1$, the former applies; at a
point with $V<1$, the latter applies.
Corollary~\ref{cor:positive-shear-common-connection}
identifies their return with the same $C^2$
map $G$, including at $V=1$.
Thus the derivative bounds hold at every parameter.
The phase is $C^2$ because $g>0$, and its derivative
is $-2g'/g^2>0$.
\end{proof}

The incoming wait has therefore preserved the radial
orientation and supplied the transverse slope control
needed at the next core. The subsequent phase comparison
can now be made along the whole positive shear interval.

\subsection{Phase and amplitude at the next entrance}
\label{sec:small-section-return-phase}

The return constructed above reaches a complete core entrance
from every point of the positive shear family. We now compare
its phase with the reference phase on the original small
section. A bounded change of a radius of order $a^{-1}$
produces a phase change of order $a^2$. For derivatives, the
corresponding estimate follows by combining the radial
responses of the core and the connection before taking
reciprocals. The wall estimates retain the product of the
two initial weak walls through the same passage.

Throughout this subsection we use the family
\eqref{eq:positive-shear-joint-family} under
\eqref{eq:positive-shear-common-domain}, with $n_3>0$,
$q>3$ and $\ell>4$. Write
\[
 Y=(M,U,V,W),\qquad k=r(Y),\qquad
 G=\Psi(Y)=(g,\widehat u,\widehat w),
\]
and set
\begin{equation}
 x=\frac2k,\qquad \xi=\frac2g,\qquad
 F(\rho)=\Phi_h(Z_+(\rho)).
 \label{eq:small-section-return-phases}
\end{equation}
Here $Z_+$ is the positive shear curve on the original
section. All derivatives are ordinary derivatives in
$\rho$, with $a,h,q,n_2,n_3$ fixed. Thresholds for $a$
are uniform in $\varepsilon,n_2,n_3$ and
$\rho\in[a,2a]$ subject to the stated conditions.

At a parameter with $V<1$, let
$(\kappa,U_+,W_+)$ be the coordinates of the preceding
upward arrival, and let $(f,u,w)$ be those of the
following downward arrival. The connection parameter
is $\mu=\sqrt{f^2-1}-1$.

\begin{lemma}
\label{lem:entrance-total-radius-comparison}
There are absolute constants $h_*>0$ and $D>0$ such
that for every $0<h\leq h_*$, $q>3$, $\ell>4$, and
all sufficiently small $a>0$, at every parameter with
$V<1$ one has
\begin{equation}
 k,g\geq\frac1{64a},\qquad
 |g-k|\leq D,\qquad |k'|\leq\frac D{a^2},\qquad
 |g'-k'|\leq\frac D a.
 \label{eq:entrance-total-radius-comparison}
\end{equation}
Both radii are ordinarily differentiable there.
\end{lemma}

\begin{proof}
Choose the common thresholds of the incoming radius
and cone estimates, with the input bound
$\eta=\varepsilon_0$. By
Lemma~\ref{lem:entrance-core-smallness} and
\eqref{eq:entrance-full-core-identity}, the downward
arrival is the full core return from
$(\kappa,U_+,W_+)$. Applying
Proposition~\ref{prop:partial-connection-actual}
at this upward state gives $\mu\geq\kappa/2$.
Put $b=U_++W_+^2$. The full core radius estimate
\eqref{eq:large-core-exit} and the connection
decrement \eqref{eq:connection-radius-decrement} give
\[
 |f-\kappa|\leq\frac{16b}{\kappa},\qquad
 |g-f+2|\leq\frac{24(u+w^2)}{\mu}
                         \leq\frac{48b}{\kappa}.
\]
We used $u\leq U_+$ and $w\leq W_+$ in the second
inequality. Consequently
\begin{equation}
 |g-(\kappa-2)|\leq\frac{64b}{\kappa},\qquad
 1\leq\kappa-g\leq3,\qquad
 \frac\kappa2\leq g\leq\kappa.
 \label{eq:entrance-complete-radius-drop}
\end{equation}
Indeed, $\kappa\geq6$ and
$U_+,W_+\leq\varepsilon_0/\kappa$ make the first
right-hand side at most one; the last pair then
follows from $\kappa-3\geq\kappa/2$.

For the derivative, use the two ratios in
Proposition~\ref{prop:entrance-core-connection-cone}.
Since $\kappa',f'<0$,
\begin{align*}
 |g'-\kappa'|
 &\leq |g'-f'|+|f'-\kappa'|\\
 &\leq\frac{|f'|}{4\mu}
                   +\frac{|\kappa'|}{32\kappa}\\
 &\leq\left(\frac58+\frac1{32}\right)
                         \frac{|\kappa'|}{\kappa}
 \leq\frac{|\kappa'|}{\kappa}.
\end{align*}
The middle step uses $|f'|\leq(5/4)|\kappa'|$
and $\mu\geq\kappa/2$. Together with
\eqref{eq:small-section-entrance-radius} and
\eqref{eq:small-section-entrance-radial-speed}, this
yields
\[
 |g'-\kappa'|\leq\frac{49184}{a},\qquad
 |g'-k'|\leq\frac{49184+B}{a}.
\]
For $a\leq1$, the same estimates imply
\[
 |g-k|\leq3+Ba\leq3+B,\qquad
 |k'|\leq\frac{1537}{a^2}+\frac B a
                         \leq\frac{1537+B}{a^2}.
\]
The lower bounds for $k$ and $\kappa$, followed by
$g\geq\kappa/2$, give those in
\eqref{eq:entrance-total-radius-comparison}.
Thus $D=B+50000$ suffices. Differentiability follows
from the ordinary arrival maps already identified.
\end{proof}

\begin{proposition}
\label{prop:positive-shear-return-phase}
There is $h_*>0$ such that for each $0<h\leq h_*$
one can choose $C_h>0$ before $q$ and $\ell$ with
the following property. For every $q>3$ and $\ell>4$,
all sufficiently small $a>0$ satisfy
\begin{equation}
 |\xi-F|\leq C_ha^2,\qquad
 |\xi'-F'|\leq C_ha,\qquad
 \frac1{8\sqrt3}\leq\xi'\leq C_h
 \label{eq:positive-shear-return-phase}
\end{equation}
at every $\rho\in[a,2a]$ in the positive-wall family.
The phase $\xi$ is a $C^2$ function near
each such parameter, including those with $V=1$.
\end{proposition}

\begin{proof}
The common return is $C^2$ and has $g>0$ by
Corollary~\ref{cor:positive-shear-common-connection}.
Theorem~\ref{thm:small-section-projected-phase}
supplies a constant $K_h>0$, independent of $q,\ell$,
such that
\begin{equation}
 |x-F|\leq K_ha^2,\qquad |x'-F'|\leq K_ha,
 \qquad\frac1{4\sqrt3}\leq x'
                         \leq D_0:=\frac2{\sqrt3}+1.
 \label{eq:return-phase-input-comparison}
\end{equation}
We compare $\xi$ with $x$ in the two possible
locations of $Y$.

If $V<1$, Lemma~\ref{lem:entrance-total-radius-comparison}
gives positive radii $g,k\geq1/(64a)$.
The exact reciprocal identities are
\begin{equation}
 \xi-x=-\frac{2(g-k)}{gk},\qquad
 \xi'-x'=-\frac{2(g'-k')}{g^2}
       +\frac{2k'(g-k)(g+k)}{g^2k^2}.
 \label{eq:return-phase-radius-identities}
\end{equation}
In particular,
\[
 \frac1{gk}\leq64^2a^2,\qquad
 \frac{g+k}{g^2k^2}
       =\frac1{gk^2}+\frac1{g^2k}\leq2\cdot64^3a^3.
\]
Substitution of \eqref{eq:entrance-total-radius-comparison}
therefore gives
\begin{equation*}
 |\xi-x|\leq A_-a^2,\qquad
 |\xi'-x'|\leq A_-a,
 \qquad A_-=2^{13}D+2^{20}D^2.
\end{equation*}
This constant is independent of $h,q,\ell$.

Suppose now that $V\geq1$. Use the constant $K$
from Corollary~\ref{cor:small-section-partial-core-response}
and the associated $E_K$ in
Proposition~\ref{prop:partial-connection-phase}.
Write $P_{\mathrm{in}}=VW$ and
\[
 \mathcal E=\xi-\frac{x}{1-x},\qquad
 Q=\frac{x}{1-x}-x.
\]
The input estimates, with $a\leq1$, give
\[
 U,P_{\mathrm{in}}\leq1,\qquad U+P_{\mathrm{in}}\leq Ka,\qquad
 0\leq x\leq\frac12,\qquad x\leq Ka.
\]
Here the amplitude bound follows from
\eqref{eq:partial-core-entry-smallness} and
$k\geq2/(Ka)$. Since $aP_{\mathrm{in}}^2\leq P_{\mathrm{in}}$
and $aP_{\mathrm{in}}\leq P_{\mathrm{in}}$,
\eqref{eq:partial-connection-reciprocal-bounds}
implies
\begin{equation*}
 |\mathcal E|\leq V_+a^2,\qquad
 |\mathcal E'|\leq A_+a,
 \quad
 V_+=8E_KK^3,\quad
 A_+=(8E_KK^2+32E_KK^4)K.
\end{equation*}
The correction $Q$ has the explicit value and derivative
\[
 Q=\frac{x^2}{1-x},\qquad
 Q'=\frac{x(2-x)x'}{(1-x)^2}.
\]
Thus \eqref{eq:return-phase-input-comparison} gives
\begin{equation*}
 |Q|\leq2K^2a^2,\qquad |Q'|\leq8KD_0a.
\end{equation*}
Since $\xi-x=\mathcal E+Q$ as ordinary functions,
\[
 |\xi-x|\leq(V_++2K^2)a^2,\qquad
 |\xi'-x'|\leq H_+a,\qquad H_+=A_++8KD_0.
\]
The same functions are used at $V=1$: the downward
event and its connection agree on an ordinary
neighborhood with the common return of
Corollary~\ref{cor:positive-shear-common-connection}.

Choose
\[
 C_- = A_-+K_h+D_0+1,\qquad
 C_+ = 1+K_h+V_++2K^2+H_++D_0,
 \qquad C_h=C_-+C_+.
\]
All these constants are chosen before $q,\ell$.
Take the common scale threshold from the preceding
estimates and decrease it so that
\[
 A_-a\leq\frac1{8\sqrt3},\qquad
 H_+a\leq\frac1{8\sqrt3}.
\]
In either case, the derivative differs from $x'$ by
at most $1/(8\sqrt3)$; hence it is at least
$1/(8\sqrt3)$ and at most $D_0+1$.
Finally, adding the value and derivative errors in
\eqref{eq:return-phase-input-comparison} proves
\eqref{eq:positive-shear-return-phase}.
\end{proof}

The connection converts a bound on its incoming weak
wall into a bound on both outgoing walls. This permits
the product $VW$ to control the entire output, even
when the incoming strong wall is much larger.

For connection parameters $(\mu,u,w)$ with
\[
 \mu\geq4,\qquad0<u\leq\varepsilon_0/\mu,
 \qquad0<w\leq\varepsilon_0,
\]
put $L=\log(1/w)\geq0$. The decay estimates
\eqref{eq:connection-output-decay} imply
\begin{equation}
 0<\widehat u\leq ue^{-\mu L/2}\leq w,\qquad
 0<\widehat w\leq we^{-2L/\mu}\leq w,
 \qquad\widehat u+\widehat w\leq2w.
 \label{eq:connection-output-weak-bound}
\end{equation}
Indeed $u\leq1$ and $\mu/2\geq1$, so the first
exponential is at most $e^{-L}=w$.
The connection band also gives
\begin{equation}
 \frac\mu2\leq g\leq2\mu.
 \label{eq:connection-output-radius-band}
\end{equation}
To see this, write $g=H(m_*-1,1)$. From
$|m_*-\mu|\leq1/2$ and $\mu\geq4$ one has
$\mu/2\leq m_*-1\leq\mu$, and hence
$g^2\leq\mu^2+1\leq4\mu^2$.

\begin{proposition}
\label{prop:positive-shear-return-amplitude}
There is $h_*>0$ such that for every $0<h\leq h_*$,
$q>3$, $\ell>4$, and all sufficiently small $a>0$,
the common return satisfies
\begin{equation}
 \frac1{64a}\leq g\leq\frac{64}{a},\qquad
 \widehat u,\widehat w>0,\qquad
 \widehat u+\widehat w\leq\frac{512n_2n_3}{a^4}
 \label{eq:positive-shear-return-amplitude}
\end{equation}
throughout the positive-wall family. This is the
actual reflected arrival at time $t_{\mathrm{next}}>T$
in \eqref{eq:positive-shear-common-orbit}.
\end{proposition}

\begin{proof}
Use the common existence thresholds with the input bound
$\eta=\varepsilon_0$. If $V\geq1$,
Proposition~\ref{prop:partial-connection-actual} gives
$k/2\leq\mu<k$ and $w\leq VW$ at the downward
arrival. The radius bounds
$1/(16a)\leq k\leq32/a$, combined with
\eqref{eq:connection-output-radius-band}, yield
\[
 \frac1{64a}\leq\frac k4\leq g\leq2k\leq\frac{64}a.
\]
If $V<1$, the incoming passage has
$1/(32a)\leq\kappa\leq64/a$ by
\eqref{eq:small-section-entrance-radius}.
Equation~\eqref{eq:entrance-complete-radius-drop}
then gives the same output radius bounds.
For the walls in this case,
Lemma~\ref{lem:entrance-core-smallness} gives
$W_+\leq VW$, and the full core has $w\leq W_+$.
Thus $w\leq VW$ in both cases.

Apply \eqref{eq:connection-output-weak-bound}, followed
by the initial coordinate bound
\eqref{eq:projection-coordinate-bounds}, to obtain
\[
 \widehat u+\widehat w\leq2w\leq2VW
                    \leq\frac{512n_2n_3}{a^4}.
\]
All walls remain positive by their scalar multiplier
equations. The common return has already been
identified with the original orbit in
Corollary~\ref{cor:positive-shear-common-connection};
the positive downward and connection times give
$t_{\mathrm{next}}>T$.
\end{proof}

The passage to the next entrance has thus retained
both the reference phase and a bound in terms of the
initial weak-wall product. Together with the cone
estimate \eqref{eq:positive-shear-all-active-cone},
these bounds describe the size, orientation and
transverse slopes of the returned shear family.

\subsection{Statistical entrance families from the small section}
\label{sec:small-section-statistical-families}

The returned shear curves have a phase with a uniform
positive derivative and two small transverse walls.
To apply the statistical estimates of
Section~\ref{sec:era-radial-families}, we express each
curve as a graph over its output radius. The square-root
cone bounds allow this graph to be extended to all radii
with a fixed amplitude cost. We then verify that the
construction is measurable in the two weak-wall labels.
This makes the excluded set a single Borel
set on the original family of initial conditions.

Fix $h,q,\ell,a,\varepsilon$ as in
Section~\ref{sec:small-section-return-phase}, and put
\begin{equation}
 \begin{split}
 I&=[a,2a],\\
 \Lambda&=\{\nu=(n_2,n_3):
       0<n_2\leq2\varepsilon a,\quad
       0<n_3\leq2\varepsilon a,\quad n_3\leq a^\ell\}.
 \end{split}
 \label{eq:shear-label-domain}
\end{equation}
We display the label by writing
\[
 G_\nu(\rho)=(g_\nu(\rho),\widehat u_\nu(\rho),
                         \widehat w_\nu(\rho)),\qquad
 \xi_\nu(\rho)=2/g_\nu(\rho).
\]
All scale thresholds below are uniform over
$\Lambda\times I$. The time
$T=(q/2)\log(1/a)$ remains fixed when differentiating
in the labels or in $\rho$.

\begin{proposition}
\label{prop:shear-phase-intervals}
Under the thresholds of
Proposition~\ref{prop:positive-shear-return-phase},
for every $\nu\in\Lambda$ and
$a\leq b\leq c\leq2a$, the phase $\xi_\nu$ is
strictly increasing on $[b,c]$ and
\begin{equation}
 \xi_\nu([b,c])=[\xi_\nu(b),\xi_\nu(c)],\qquad
 \frac{c-b}{8\sqrt3}\leq\xi_\nu(c)-\xi_\nu(b)
                            \leq C_h(c-b).
 \label{eq:shear-phase-intervals}
\end{equation}
For every Borel set $A\subset[b,c]$ and every set
$E\subset\R$ with $\xi_\nu(A)\subset E$,
\begin{equation}
 \lambda(A)\leq
       \min\{c-b,\,8\sqrt3\,\lambda(E)\}.
 \label{eq:shear-phase-deleted-length}
\end{equation}
Here $\lambda$ is Lebesgue measure, interpreted as
outer measure for a set $E$ that is not measurable.
\end{proposition}

\begin{proof}
The mean value theorem applied on each subinterval
gives
\[
 \frac{t-s}{8\sqrt3}\leq\xi_\nu(t)-\xi_\nu(s)
                         \leq C_h(t-s)
       \quad(b\leq s\leq t\leq c).
\]
It proves strict monotonicity; continuity and the
intermediate value theorem give the exact interval
image. For the measure estimate, use the
one-dimensional change of variables argument in
\eqref{eq:radial-deleted-length}:
\[
 \frac1{8\sqrt3}\lambda(A)
       \leq\int_A|\xi_\nu'(\rho)|\dd\rho
       =\lambda(\xi_\nu(A))\leq\lambda(E).
\]
Combining this with $A\subset[b,c]$ proves
\eqref{eq:shear-phase-deleted-length}.
\end{proof}

Since $g_\nu'<0$, its image of $I$ is the interval
\begin{equation}
 J_\nu=[l_\nu,r_\nu],\qquad
 l_\nu=g_\nu(2a)<g_\nu(a)=r_\nu.
 \label{eq:shear-output-radius-interval}
\end{equation}
Let $j_\nu:J_\nu\to I$ be its inverse, and define
\begin{equation}
 u_\nu(r)=\widehat u_\nu(j_\nu(r)),\qquad
 w_\nu(r)=\widehat w_\nu(j_\nu(r)).
 \label{eq:shear-radius-graphs}
\end{equation}
Their derivatives on the closed interval, including
one-sided derivatives at its endpoints, are
\begin{equation}
 u_\nu'(r)=
       \frac{\widehat u_\nu'(j_\nu(r))}{g_\nu'(j_\nu(r))},
 \qquad
 w_\nu'(r)=
       \frac{\widehat w_\nu'(j_\nu(r))}{g_\nu'(j_\nu(r))}.
 \label{eq:shear-radius-graph-slopes}
\end{equation}

The radius extends to a $C^1$ function with negative derivative
on a neighborhood of $I$. The inverse function theorem gives
$j_\nu'=1/g_\nu'(j_\nu(r))$ up to both endpoints of $J_\nu$.
Thus the expressions in~\eqref{eq:shear-radius-graph-slopes}
are continuous on the closed interval.

Define $\widetilde u_\nu,\widetilde w_\nu$ by the
explicit square-root extension of
Lemma~\ref{lem:positive-amplitude-extension}, applied
on $J_\nu$ to \eqref{eq:shear-radius-graphs} and
\eqref{eq:shear-radius-graph-slopes}. Put
\begin{equation}
 B_\nu=\frac{800n_2n_3}{a^4},\qquad
 \Gamma_\nu(r)=(r,\widetilde u_\nu(r),
                         \widetilde w_\nu(r)).
 \label{eq:shear-extended-graph}
\end{equation}

\begin{proposition}
\label{prop:shear-radius-extension}
After a common decrease of the preceding scale
thresholds, both extensions are positive $C^1$
functions on $\R$, and
\begin{equation}
 \widetilde u_\nu+\widetilde w_\nu\leq B_\nu,
 \qquad |\widetilde u_\nu'|\leq\sqrt{\widetilde u_\nu},
 \qquad |\widetilde w_\nu'|\leq\sqrt{\widetilde w_\nu}.
 \label{eq:shear-extended-graph-bounds}
\end{equation}
For every $\rho\in I$ they agree with the actual
output in both value and radial derivative:
\begin{gather}
 \Gamma_\nu(g_\nu(\rho))=G_\nu(\rho),\notag\\
 \widetilde u_\nu'(g_\nu(\rho))
             =\frac{\widehat u_\nu'(\rho)}{g_\nu'(\rho)},
 \qquad
 \widetilde w_\nu'(g_\nu(\rho))
             =\frac{\widehat w_\nu'(\rho)}{g_\nu'(\rho)}.
 \label{eq:shear-extended-graph-match}
\end{gather}
In particular $\Gamma_\nu$ is admissible at amplitude
$B_\nu$.
\end{proposition}

\begin{proof}
Divide the two cone inequalities in
\eqref{eq:positive-shear-all-active-cone} by
$|g_\nu'|$. Equations
\eqref{eq:shear-radius-graphs}--\eqref{eq:shear-radius-graph-slopes}
give
\[
 |u_\nu'|\leq\sqrt{u_\nu},\qquad
 |w_\nu'|\leq\sqrt{w_\nu}
       \quad\hbox{on }J_\nu.
\]
The functions are positive, with continuous
one-sided derivatives, and their sum is at most
$512n_2n_3/a^4$ by
\eqref{eq:positive-shear-return-amplitude}.
Lemma~\ref{lem:positive-amplitude-extension}, with
$\theta=1$, gives global positivity and the two
slope bounds. Its amplitude cost is exactly
\[
 \frac{25}{16}\frac{512n_2n_3}{a^4}
                       =\frac{800n_2n_3}{a^4}=B_\nu.
\]
The same lemma preserves values and derivatives on
the whole closed interval. Using
$j_\nu(g_\nu(\rho))=\rho$ proves
\eqref{eq:shear-extended-graph-match}.
These global estimates imply the required
admissibility conditions on $r>2$.
\end{proof}

The intervals $J_\nu$ depend on the labels. We verify
measurability for the explicit extensions just
constructed, so the same graphs can be used for all
labels in the statistical estimate.

\begin{proposition}
\label{prop:shear-extension-measurability}
The map $(\nu,\rho)\mapsto G_\nu(\rho)$ is Borel
on $\Lambda\times I$. The four functions
\begin{equation}
 (\nu,r)\longmapsto
 \widetilde u_\nu(r),\quad\widetilde w_\nu(r),\quad
 \widetilde u_\nu'(r),\quad\widetilde w_\nu'(r)
 \label{eq:shear-extension-measurability}
\end{equation}
are Borel on $\Lambda\times\R$. Extending any of
them by zero outside $\Lambda\times\R$ gives a
Borel function on $\R^2\times\R$.
\end{proposition}

\begin{proof}
The set $\Lambda$ is Borel. The joint $C^2$
regularity from
Corollary~\ref{cor:positive-shear-common-connection}
implies continuity of the restricted map
$(\nu,\rho)\mapsto G_\nu(\rho)$, including at
parameters where $V=1$. In particular it is Borel,
as are the two endpoint functions $l_\nu,r_\nu$.

Consider the Borel map
\[
 H:\Lambda\times I\longrightarrow\Lambda\times\R,
 \qquad H(\nu,\rho)=(\nu,g_\nu(\rho)).
\]
It is injective: equality of its values first fixes
the label, and strict decrease of $g_\nu$ then fixes
$\rho$. Both spaces are standard Borel spaces.
The injective Borel mapping theorem therefore gives
a Borel inverse on its image
\[
 \mathcal J=\{(\nu,r):r\in J_\nu\}.
\]
Transporting $\widehat u_\nu,\widehat w_\nu$ by
this inverse proves that the radius graphs are
jointly Borel on $\mathcal J$. In particular their
values restricted to the interval interiors,
extended by zero elsewhere, are jointly Borel.

We next recover the endpoint values and slopes from
interior samples. This also gives a direct measurable
description of the derivative used in the extension.
Let $v_\nu$ be either radius graph, or its positive
square root, and let $v_\nu'$ be its continuous
one-sided derivative. For $t\in J_\nu$ and
$n\geq0$ set
\begin{equation}
 h_n(\nu,t)=
 \begin{cases}
 (r_\nu-t)/(3(n+1)),&t<r_\nu,\\
 (l_\nu-t)/(3(n+1)),&t=r_\nu.
 \end{cases}
 \label{eq:shear-interior-sampling-step}
\end{equation}
This nonzero step tends to zero, and both $t+h_n$
and $t+2h_n$ lie in $(l_\nu,r_\nu)$. Continuity
and the one-sided derivative imply
\begin{equation}
 \begin{split}
 v_\nu(t)&=\lim_{n\to\infty}v_\nu(t+h_n),\\
 v_\nu'(t)&=\lim_{n\to\infty}
       \frac{v_\nu(t+2h_n)-v_\nu(t+h_n)}{h_n}.
 \end{split}
 \label{eq:shear-interior-sampling-limits}
\end{equation}
For the second identity, write the quotient as
twice the secant from $t$ to $t+2h_n$, minus the
secant from $t$ to $t+h_n$. Each secant tends to
$v_\nu'(t)$.

If $t$ is any Borel selector of $J_\nu$, all the
samples and quotients in
\eqref{eq:shear-interior-sampling-limits} are Borel.
Their pointwise limits are therefore Borel. Apply
this first to $t=l_\nu,r_\nu$. For an arbitrary
$(\nu,r)$ apply it also, on the product label space,
to the selector
\[
 t=\max\{l_\nu,\min\{r,r_\nu\}\}.
\]
Thus the endpoint data and the interior value and
slope are measurable wherever the piecewise extension
uses them. The formulas
\eqref{eq:root-extension-formula}--\eqref{eq:root-curve-extension}
now show that the extended square roots and their
derivatives are jointly Borel. Squaring gives
the amplitudes, and the derivative is twice the
extended root times its derivative. This proves
\eqref{eq:shear-extension-measurability}.

Finally $\Lambda\times\R$ is Borel in the ambient
space. A Borel function on this Borel subspace,
set equal to zero on its complement, is Borel.
\end{proof}

Fix $\eta,J,\sigma$ and the common constants
$B_*,B_{\mathrm{cap}}$ of
Theorem~\ref{thm:era-graph-statistics}, as in
Section~\ref{sec:era-radial-families}. The amplitude
in \eqref{eq:shear-extended-graph} can be placed
below any prescribed positive bound by decreasing
$a$ uniformly in the labels. Indeed, for $a\leq1$,
\begin{equation}
 n_2\leq a,\qquad n_3\leq a^\ell\leq a^4,
 \qquad0<B_\nu\leq800a.
 \label{eq:shear-budget-smallness}
\end{equation}
The first bound uses $2\varepsilon\leq1$.
Choose also $a\leq1/256$. The lower radius bound
then gives $g_\nu\geq4$, so
\begin{equation}
 0<\xi_\nu<1,\qquad
 \xi_\nu'\geq\frac1{8\sqrt3},\qquad
 \Gamma_\nu(2/\xi_\nu(\rho))=G_\nu(\rho).
 \label{eq:shear-statistical-entrance}
\end{equation}
The last identity is
\eqref{eq:shear-extended-graph-match}, since
$2/\xi_\nu=g_\nu$.

\begin{theorem}[Statistical entrances for the first wall ordering]
\label{thm:positive-shear-statistical-loss}
There is $h_*>0$ such that, for every
$0<h\leq h_*$, $q>3$, $\ell>4$, and all
sufficiently small $a>0$, the following holds for
each $0\leq\varepsilon\leq1/64$.
For $\nu\in\Lambda$ define
\begin{equation}
 \mathcal F_\nu=\{\rho\in I:
       (B_\nu,G_\nu(\rho))\notin\mathcal S_{\mathrm{stat}}\}.
 \label{eq:shear-statistical-failure}
\end{equation}
Then $0<B_\nu\leq B_*\leq B_{\mathrm{cap}}$,
each $\mathcal F_\nu$ is Borel, and the family
$\{(\nu,\rho)\in\Lambda\times I:
\rho\in\mathcal F_\nu\}$ is Borel.
For every Borel $A\subset I$ and nonnegative
Borel weight $\omega\leq M$ on $A$, with $M\geq0$,
\begin{equation}
 \int_{A\cap\mathcal F_\nu}\omega(\rho)\dd\rho
 \leq\min\left\{\int_A\omega(\rho)\dd\rho,
                   640\sqrt3\,M B_\nu^\sigma\right\}.
 \label{eq:shear-statistical-weighted-loss}
\end{equation}
For $\rho\in I\setminus\mathcal F_\nu$, the
selected era digits and phases starting at the
returned state $G_\nu(\rho)$ satisfy all
six statistical limits of Theorem~\ref{thm:main}.
\end{theorem}

\begin{proof}
Take the common small-$h$ threshold of the return,
cone and phase estimates. For each $h,q,\ell$ take
their common small-$a$ threshold and require further
\[
 a\leq\min\{1/256,B_*/800\}.
\]
Equation~\eqref{eq:shear-budget-smallness} gives
$0<B_\nu\leq B_*$. The graph is admissible at
this amplitude by
Proposition~\ref{prop:shear-radius-extension}, and
\eqref{eq:shear-statistical-entrance} verifies the
phase and representation hypotheses of
Corollary~\ref{cor:radial-statistics}.
That corollary gives the Borel excluded set and
\eqref{eq:shear-statistical-weighted-loss}, because
\[
 \frac{80M}{1/(8\sqrt3)}B_\nu^\sigma
                         =640\sqrt3\,M B_\nu^\sigma.
\]
It also gives all six limits outside the excluded
set for the same entrance state.

For the joint assertion, $\nu\mapsto B_\nu$ is
Borel by its explicit formula, and
$(\nu,\rho)\mapsto G_\nu(\rho)$ is Borel by
Proposition~\ref{prop:shear-extension-measurability}.
The family in the statement is the inverse image
of the complement of the common Borel set
$\mathcal S_{\mathrm{stat}}$ under
$(\nu,\rho)\mapsto(B_\nu,G_\nu(\rho))$.
\end{proof}

This completes the entrance construction for positive shear under
the wall bounds~\eqref{eq:shear-label-domain}. The factor
$B_\nu^\sigma$ retains both initial weak walls in the measure
estimate, and joint measurability permits integration over their
labels. The next section extends the construction to the other
wall ordering by allowing an additional interval of slow decay.

\section{Slow passage and both weak-wall orderings}
\label{sec:slow-passage}

The other ordering of the weak walls can require a longer wait before
the next core. We first control the phase and its derivative during
this slow interval. The endpoint then enters the core construction
of Section~\ref{sec:remaining-core-entrance}.
Identifying the two returns on their overlap gives one entrance map
for both wall orderings. Reflection of the axes supplies the other
sign of shear. The final statistical estimate thus covers either
choice of the smaller wall, with constants independent of their ratio.

\subsection{Slow wall decay near a Taub point}
\label{sec:small-section-slow-decay}

We now consider positive shear when $n_2$ is very small and
$n_3$ is allowed to be of order $\varepsilon a$.
After the initial decay of $N_1$, the third wall can still be
too large in projective coordinates. Positive shear makes
this wall decrease at a rate of order $a$. Waiting for a time
of order $a^{-1}\log(1/a)$ therefore supplies the additional
decay. The initial size of $n_2$ must allow for its possible
growth during the same interval.

The estimates below keep the three wall rates separate.
Their integrals control the shear displacement and preserve
the quadratic size of the projection height $1+p$ throughout
this longer interval. All times in this subsection are the
original normalized time $t$ of \eqref{eq:normalized-flow}.

Write a state as $(p,s,n,x,y)=(p,s,N_1,N_2,N_3)$.
For $0<a\leq1/256$, consider the region
\begin{equation}
 \begin{gathered}
 G=1,\qquad p\leq-\frac12,\qquad
       \frac a2\leq s\leq3a,\\
 0\leq n\leq a^2,\qquad 0\leq x\leq a^2,
       \qquad 0\leq y\leq\frac a{16}.
 \end{gathered}
 \label{eq:slow-decay-region}
\end{equation}
The different bounds on $x$ and $y$ reflect their different
roles: the wall that can grow starts at the smaller scale.

\begin{lemma}
\label{lem:slow-decay-rates}
On \eqref{eq:slow-decay-region},
\begin{equation}
 \begin{gathered}
 |Q(n,x,y)|\leq\frac{a^2}{128},\qquad
       \frac{a^2}{5}\leq1-p^2\leq10a^2,\\
 -1<p\leq-\frac{15}{16},\qquad
       \frac{a^2}{10}\leq1+p\leq6a^2.
 \end{gathered}
 \label{eq:slow-decay-constraint}
\end{equation}
Writing the wall equations as
$\Dt n=\lambda_1n$, $\Dt x=\lambda_2x$, and
$\Dt y=\lambda_3y$, their rates satisfy
\begin{equation}
 \lambda_1\leq-2,\qquad |\lambda_2|\leq6a,
       \qquad \lambda_3\leq-\frac a2.
 \label{eq:slow-decay-wall-rates}
\end{equation}
The shear velocity satisfies
\begin{equation}
 |\Dt s|\leq3(x^2+y^2)+\frac a4 n.
 \label{eq:slow-decay-shear-rate}
\end{equation}
\end{lemma}

\begin{proof}
Nonnegativity of the walls gives
\[
 |Q(n,x,y)|\leq(n+x+y)^2,
 \qquad n+x+y\leq2a^2+\frac a{16}
                         \leq\frac{9a}{128}.
\]
This proves the first bound in
\eqref{eq:slow-decay-constraint}. The identity
$1-p^2=s^2+Q$ gives the next two bounds. Since $p<0$ and
$a\leq1/256$, these imply $-1<p\leq-15/16$.
Rationalizing
\[
 1+p=\frac{1-p^2}{1-p},\qquad
       \frac53\leq1-p\leq2,
\]
proves the height bounds. This argument also proves
\eqref{eq:slow-decay-constraint} with the weaker initial
assumption $p<0$ in place of $p\leq-1/2$.

On $G=1$, the three rates are
\[
 \lambda_1=-p^2-s^2+2p,\qquad
 \lambda_2=Q-(1+p)+\sqrt3s,\qquad
 \lambda_3=Q-(1+p)-\sqrt3s.
\]
The bounds just obtained, together with
$3/2\leq\sqrt3\leq7/4$, yield
\eqref{eq:slow-decay-wall-rates}.

For the shear equation, retain the factor $s$ multiplying
the strong-wall square. Directly from the curvature polynomial,
\begin{align*}
 |Q(n,x,y)|&\leq n^2+x^2+y^2+2n(x+y),\\
 |-x^2+y^2+nx-ny|&\leq x^2+y^2+n(x+y).
\end{align*}
Using $|s|\leq3a$, $\sqrt3\leq2$, and $6a\leq1$ in
\eqref{eq:normalized-flow} gives
\[
 |\Dt s|\leq3\bigl(x^2+y^2+n(x+y)+an^2\bigr).
\]
Finally, the wall bounds in
\eqref{eq:slow-decay-region} imply
\[
 3(x+y+an)\leq3\left(a^2+\frac a{16}+a^3\right)
                      \leq\frac a4,
\]
which proves \eqref{eq:slow-decay-shear-rate}.
\end{proof}

Suppose an orbit remains in \eqref{eq:slow-decay-region}
for $0\leq t\leq T$ and its initial walls are bounded by
nonnegative numbers $B_n,B_x,B_y$. Scalar comparison gives
\begin{equation}
 n(t)\leq B_ne^{-2t},\qquad
 x(t)\leq B_xe^{6at},\qquad
 y(t)\leq B_ye^{-at/2}.
 \label{eq:slow-decay-envelopes}
\end{equation}
These comparisons also hold when a wall vanishes, by its
multiplicative evolution equation. Inserting them into
\eqref{eq:slow-decay-shear-rate} and integrating yields
\begin{equation}
 \begin{split}
 |s(t)-s(0)|\leq E(t)
   :={}&\frac{3B_y^2}{a}(1-e^{-at})
       +\frac{B_x^2}{4a}(e^{12at}-1)\\
     &+\frac{aB_n}{8}(1-e^{-2t}).
 \end{split}
 \label{eq:slow-decay-drift}
\end{equation}
In particular,
\begin{equation}
 E(t)\leq\frac{3B_y^2}{a}
       +\frac{B_x^2}{4a}e^{12aT}+\frac{aB_n}{8}
       \quad(0\leq t\leq T).
 \label{eq:slow-decay-drift-budget}
\end{equation}
The decaying wall contributes at most $3B_y^2/a$ even when
$T$ is large. This is the bound that keeps the shear in
its original annulus.

\begin{proposition}
\label{prop:slow-decay-persistence}
Let $0<a\leq1/256$, $T\geq0$, and suppose
\begin{equation}
 0\leq B_n<a^2,\qquad
 0\leq B_x,\quad B_xe^{6aT}<a^2,\qquad
 0\leq B_y<\frac a{16}.
 \label{eq:slow-decay-initial-bounds}
\end{equation}
Let $z_0=(p_0,s_0,n_0,x_0,y_0)$ satisfy $G(z_0)=1$,
$p_0<0$, and
\begin{equation}
 \frac{3a}{4}\leq s_0\leq\frac{9a}{4},\qquad
 0\leq n_0\leq B_n,\quad
 0\leq x_0\leq B_x,\quad
 0\leq y_0\leq B_y.
 \label{eq:slow-decay-initial-state}
\end{equation}
Then the actual orbit $\phi_tz_0$ remains in
\eqref{eq:slow-decay-region} for $0\leq t\leq T$.
Throughout this interval it satisfies
\eqref{eq:slow-decay-constraint},
\eqref{eq:slow-decay-envelopes}, and
\eqref{eq:slow-decay-drift}.
\end{proposition}

\begin{proof}
The forward existence and wall-sign argument of
Section~\ref{sec:small-section-nonlinear} applies also to
zero walls. Thus the actual solution exists throughout
$[0,T]$, preserves the constraint, and has nonnegative walls.
The assumptions imply $B_x<a^2$. The constraint calculation
in Lemma~\ref{lem:slow-decay-rates}, using $p_0<0$, gives
$p_0\leq-15/16$. Hence the initial point satisfies strictly
the six inequalities
\[
 p<-\frac12,\qquad \frac a2<s<3a,\qquad
 n<a^2,\qquad x<a^2,\qquad y<\frac a{16}.
\]

On any initial interval where the corresponding non-strict
inequalities hold, the preceding comparison estimates apply.
The bound in \eqref{eq:slow-decay-drift-budget} is at most
\begin{equation*}
 \frac{3a}{256}+\frac{a^3}{4}+\frac{a^3}{8}
       \leq\frac a8.
\end{equation*}
Indeed, $B_y^2\leq a^2/256$ and
$B_x^2e^{12aT}\leq a^4$, while $B_n\leq a^2$.
Consequently,
\[
 \frac{5a}{8}\leq s(t)\leq\frac{19a}{8},
\]
strictly inside the prescribed shear interval.
Equations \eqref{eq:slow-decay-envelopes} and
\eqref{eq:slow-decay-initial-bounds} give strict upper
bounds for all three walls, and the constraint gives
$p(t)\leq-15/16<-1/2$.
Every defining inequality has therefore improved strictly.

The times up to which the closed inequalities hold form
a closed initial interval. If its endpoint were smaller
than $T$, the strict improvements and continuity would
extend it. The interval is thus all of $[0,T]$.
Applying the comparison estimates there proves the result.
\end{proof}

Return to the small section and write its data as
\begin{equation}
 z_\rho=\Xi_h(\rho,\zeta,\nu),\qquad a\leq\rho\leq2a,
 \qquad
 t_0=\frac q2\log(1/a),\qquad
 T=\frac D a\log(1/a).
 \label{eq:slow-decay-section-data}
\end{equation}
Here $\zeta$ is the initially small second wall, whereas
$\nu$ is the third wall that will decay during $[t_0,t_0+T]$.
The duration $T$ is chosen in advance for the whole family.
The identity
\begin{equation}
 e^{caT}=a^{-cD}\qquad(c\in\R)
 \label{eq:slow-decay-time-powers}
\end{equation}
converts the wall estimates into powers of the radial scale.

\begin{theorem}
\label{thm:small-section-slow-decay}
There exists $h_*>0$ such that, for every $0<h\leq h_*$,
$q>2$, $D\geq0$, and $P>6D+2$, the following holds for
all sufficiently small $a>0$, uniformly over
\begin{equation}
 0\leq\varepsilon\leq\frac1{128},\qquad
 0\leq\zeta\leq\min\{a^P,2\varepsilon a\},\qquad
 0\leq\nu\leq2\varepsilon a,\qquad
 a\leq\rho\leq2a.
 \label{eq:slow-decay-label-domain}
\end{equation}
Let
\[
 z(t)=\phi_{t_0+t}z_\rho=(p(t),s(t),n(t),x(t),y(t)),
       \qquad 0\leq t\leq T.
\]
This is the actual orbit $\phi_t(\phi_{t_0}z_\rho)$.
It lies in \eqref{eq:slow-decay-region}, and
\begin{equation}
 \begin{aligned}
 n(t)&\leq ha^q e^{-2t},
       &x(t)&\leq2\zeta e^{6at},
       &y(t)&\leq4\varepsilon a e^{-at/2}.
 \end{aligned}
 \label{eq:slow-decay-actual-walls}
\end{equation}
Moreover,
\begin{equation}
 \begin{split}
 |s(t)-s(0)|&\leq48\varepsilon^2a
          +\zeta^2a^{-12D-1}+\frac h8a^{q+1},\\
 \frac{a^2}{10}&\leq1+p(t)\leq6a^2,\qquad
       0\leq V(t)<1.
 \end{split}
 \label{eq:slow-decay-actual-height}
\end{equation}
At the endpoint, the projective walls satisfy
\begin{equation}
 \begin{split}
 0\leq U(T)&\leq20h a^{q-2},\\
 0\leq V(T)&\leq40\zeta a^{-6D-2},\\
 0\leq W(T)&\leq80\varepsilon a^{D/2-1}.
 \end{split}
 \label{eq:slow-decay-projective-endpoint}
\end{equation}
\end{theorem}

\begin{proof}
Choose $h_*$ as in
Proposition~\ref{prop:small-section-core-coordinates}.
For sufficiently small $a$, that proposition places
$z(0)=\phi_{t_0}z_\rho$ on $G=1$ with $p(0)<0$ and
\[
 \frac{3a}{4}\leq s(0)\leq\frac{9a}{4},\qquad
 0\leq n(0)\leq ha^q,\qquad
 0\leq x(0)\leq2\zeta,\qquad
 0\leq y(0)\leq2\nu\leq4\varepsilon a.
\]
Decrease the common threshold for $a$ so that
\begin{equation*}
 a\leq\frac1{256},\qquad
 ha^{q-2}<\frac12,\qquad
 40a^{P-6D-2}<\frac12.
\end{equation*}
Both exponents are positive. With
\[
 B_n=ha^q,\qquad B_x=2\zeta,
       \qquad B_y=4\varepsilon a,
\]
these inequalities give
\[
 B_n<a^2,\qquad
 B_xe^{6aT}=2\zeta a^{-6D}<\frac{a^2}{40},\qquad
 B_y\leq\frac a{32}<\frac a{16}.
\]
Also $T\geq0$. Proposition~\ref{prop:slow-decay-persistence}
therefore applies to $z(0)$ on the entire interval $[0,T]$.
Uniqueness of the normalized flow gives
$\phi_tz(0)=\phi_{t+t_0}z_\rho$, so all conclusions concern
the original small-section orbit.

The wall and height estimates follow immediately.
Substitution in \eqref{eq:slow-decay-drift-budget}, using
\eqref{eq:slow-decay-time-powers} with $c=12$, gives the
stated shear displacement. Throughout the interval,
$x(t)<a^2/40$; hence
\[
 0\leq V(t)=\frac{\sqrt3x(t)}{1+p(t)}
            \leq\frac{20x(t)}{a^2}<1.
\]

More generally, each nonnegative physical wall $v$ with
upper bound $B$ satisfies
\[
 0\leq\frac{\sqrt3v}{1+p}\leq\frac{20B}{a^2}.
\]
At $t=T$, use $e^{-2T}\leq1$ for the strong wall and
\eqref{eq:slow-decay-time-powers} with $c=6$ and $c=-1/2$
for the other two walls. This proves
\eqref{eq:slow-decay-projective-endpoint}.
\end{proof}

For $D>2$, the last endpoint bound tends to zero, and the
condition $P>6D+2$ makes the second one tend to zero as well.
Thus the longer interval reduces both projective weak walls
while keeping the shear of order $a$ and the height of order
$a^2$. The bound $V<1$ also places this entire interval
before any subsequent upward crossing of $V=1$. To use the
endpoint as a statistical entrance, we next control its
dependence on the original shear coordinate $\rho$.

\subsection{Variation during the slow decay}
\label{sec:small-section-slow-variation}

The interval of slow decay is long enough for the logarithmic
wall derivatives to grow with time. Their effect on the shear
derivative is nevertheless weighted by the small wall
amplitudes. Two time moments of those amplitudes control this
interaction: the zeroth moment bounds direct growth, and the
first moment bounds the contribution of the growing wall
derivatives.

We consider the family in
Theorem~\ref{thm:small-section-slow-decay}, now with
$\zeta,\nu>0$. Write
\[
 z(t,\rho)=\phi_{t_0+t}\Xi_h(\rho,\zeta,\nu)
          =(p,s,n,x,y)(t,\rho),\qquad 0\leq t\leq T.
\]
Derivatives in $\rho$ keep $h,a,q,D,\zeta,\nu$ and $t$ fixed;
in particular, $t_0$ and $T$ are fixed. We use $\Dt$ for
differentiation in normalized time. The walls remain positive,
so their logarithmic derivatives are defined. Set
\begin{equation}
 S=\partial_\rho s,\qquad
 \ell=(\partial_\rho\log n,\partial_\rho\log x,
                         \partial_\rho\log y),\qquad
 L=\|\ell\|_\infty.
 \label{eq:slow-variation-variables}
\end{equation}
Set
\begin{equation}
 b=n^2+x^2+y^2+n(x+y),\qquad
 J_0=\int_0^T b(t)\dd t,\qquad
 J_1=\int_0^T tb(t)\dd t.
 \label{eq:slow-variation-moments}
\end{equation}
We suppress $\rho$ when discussing a fixed orbit.

Let $\delta=\partial_\rho$, $\chi=-p$, and
$H=-x^2+y^2+nx-ny$. Differentiating the constraint and the
two curvature polynomials gives
\begin{align}
 \delta p&=\frac{sS+\delta Q/2}{\chi},
       \label{eq:slow-variation-constraint}\\
 \delta Q&=2\bigl((n-x-y)\delta n+(x-n-y)\delta x
                               +(y-n-x)\delta y\bigr),\notag\\
 \delta H&=(x-y)\delta n+(n-2x)\delta x
                               +(2y-n)\delta y.\notag
\end{align}
The constraint identity holds for nearby chart parameters
and flow times, so its differential is the tangent
constraint for the actual flow.
Differentiating \eqref{eq:normalized-flow}, and using
\eqref{eq:slow-variation-constraint} to eliminate
$\delta p$, yields
\begin{equation}
 \begin{aligned}
 \Dt S&=QS+s\delta Q+\sqrt3\,\delta H,\\
 \Dt\ell_n&=(1+\chi^{-1})\delta Q+2s\chi^{-1}S,\\
 \Dt\ell_x&=(1-(2\chi)^{-1})\delta Q
                            +(-s\chi^{-1}+\sqrt3)S,\\
 \Dt\ell_y&=(1-(2\chi)^{-1})\delta Q
                            +(-s\chi^{-1}-\sqrt3)S.
 \end{aligned}
 \label{eq:slow-variation-equations}
\end{equation}
In the last three equations the wall rate cancels when
the quotient $\delta N_i/N_i$ is differentiated in time.

By definition, $|\delta n|\leq nL$, $|\delta x|\leq xL$,
and $|\delta y|\leq yL$. Nonnegativity of the walls and
$(n+x+y)^2\leq2b$ therefore imply
\begin{equation}
 |Q|\leq2b,\qquad |\delta Q|\leq4bL,
                       \qquad |\delta H|\leq2bL.
 \label{eq:slow-variation-polynomial-bounds}
\end{equation}
For example, each coefficient inside the parentheses in
$\delta Q$ has absolute value at most $n+x+y$.
The bound for $\delta H$ follows by bounding its three
terms by $(x+y)nL$, $(n+2x)xL$, and $(2y+n)yL$.

On the region \eqref{eq:slow-decay-region}, the constraint
gives $p\leq-15/16$ and $|s|\leq1/8$.
Consequently $\chi^{-1}\leq5/4$ and
$|s|\chi^{-1}\leq1/4$.
The coefficients of $\delta Q$ in the last three rows of
\eqref{eq:slow-variation-equations} have absolute value
at most $9/4$, and the coefficients of $S$ at most $2$.
Together with $\sqrt3\leq7/4$, this proves
\begin{equation}
 |\Dt S|\leq2b|S|+4bL,\qquad
 \|\Dt\ell\|_\infty\leq2|S|+9bL.
 \label{eq:slow-variation-inequalities}
\end{equation}

\begin{lemma}
\label{lem:slow-variation-moments}
Suppose $T\geq0$ and an actual orbit remains in
\eqref{eq:slow-decay-region} for $0\leq t\leq T$, with
$0<a\leq1/256$. Write
$f_0=n(0)^2+n(0)(x(0)+y(0))$. Then
\begin{align}
 J_0&\leq\frac23f_0+\frac{y(0)^2}{a}
                    +\frac{x(0)^2}{12a}e^{12aT},
       \label{eq:slow-variation-moment-zero}\\
 J_1&\leq\frac49f_0+\frac{y(0)^2}{a^2}
                    +\frac{Tx(0)^2}{12a}e^{12aT}.
       \label{eq:slow-variation-moment-one}
\end{align}
If also $T=(D/a)\log(1/a)$, $D\geq0$, and
$x(0)e^{6aT}\leq a^2$, then
\begin{equation}
 J_0\leq4a,\qquad J_1\leq\frac1{256}+(2+D)a.
 \label{eq:slow-variation-linear-moments}
\end{equation}
\end{lemma}

\begin{proof}
The wall rates \eqref{eq:slow-decay-wall-rates} show that
\[
 f=n^2+n(x+y)\quad\hbox{satisfies}\quad
 \Dt f\leq-\frac32 f.
\]
Indeed, the rates of $n^2$, $nx$, and $ny$ are respectively
$2\lambda_1$, $\lambda_1+\lambda_2$, and
$\lambda_1+\lambda_3$, all at most $-3/2$.
Also $\frac{d}{dt}y^2\leq-ay^2$.

For any nonnegative differentiable $g$ with
$\Dt g\leq-cg$ and $c>0$, integration gives
\[
 \int_0^T g\dd t\leq\frac{g(0)}c,
 \qquad
 \int_0^T tg\dd t\leq\frac{g(0)}{c^2}.
\]
For the second inequality, differentiate
$(1+ct)g(t)$ to obtain an upper bound $-c^2tg(t)$,
and use its nonnegative endpoint value.
Apply these inequalities to $f$ and $y^2$.
The remaining square satisfies
$x(t)^2\leq x(0)^2e^{12at}$, so
\[
 \int_0^T x(t)^2\dd t
       \leq\frac{x(0)^2}{12a}e^{12aT},\qquad
 \int_0^T tx(t)^2\dd t
       \leq T\frac{x(0)^2}{12a}e^{12aT}.
\]
Since $b=f+y^2+x^2$, these are
\eqref{eq:slow-variation-moment-zero} and
\eqref{eq:slow-variation-moment-one}.

For the simpler bounds, the initial region gives
\[
 f_0\leq3a^3,\qquad
 \frac{y(0)^2}{a}\leq\frac a{256},\qquad
 \frac{y(0)^2}{a^2}\leq\frac1{256}.
\]
The additional growing-wall assumption gives
\[
 \frac{x(0)^2}{12a}e^{12aT}\leq\frac{a^3}{12}.
\]
Moreover, $a\log(1/a)\leq1$, and hence
\[
 T\frac{a^3}{12}
       =\frac{Da}{12}\,a\log(1/a)\leq Da.
\]
Insert these bounds in the two moment estimates and use
$a^3\leq a$. This proves
\eqref{eq:slow-variation-linear-moments}.
\end{proof}

The following estimate explains why the first time moment
is sufficient. It applies directly to
\eqref{eq:slow-variation-inequalities}.

\begin{lemma}
\label{lem:slow-variation-feedback}
Let $T\geq0$, let $S:[0,T]\to\R$ and
$\ell:[0,T]\to\R^3$ be differentiable, and let
$b\geq0$ be continuous.
Suppose \eqref{eq:slow-variation-inequalities} holds,
with $L=\|\ell\|_\infty$. Put $L_0=L(0)$ and define
$J_0,J_1$ by \eqref{eq:slow-variation-moments}. Then,
with
\begin{equation}
 c=e^{9J_0},\qquad
 B=(|S(0)|+4cL_0J_0)e^{2J_0+8cJ_1},
 \label{eq:slow-variation-general-bound}
\end{equation}
one has
\begin{equation}
 |S(t)|\leq B,\qquad L(t)\leq c(L_0+2tB)
       \quad(0\leq t\leq T).
 \label{eq:slow-variation-general-conclusion}
\end{equation}
In particular, if $|S(0)|\leq2$ and
\begin{equation}
 9J_0\leq\log2,\qquad
 2J_0+16J_1\leq\frac12,\qquad L_0J_0\leq\frac1{16},
 \label{eq:slow-variation-small-moments}
\end{equation}
then $|S(t)|\leq5$ and $L(t)\leq2L_0+20t$.
\end{lemma}

\begin{proof}
We use the integral norm comparison
\begin{equation}
 \|u(t)\|\leq
 \left(\|u(0)\|+\int_0^t e(v)\dd v\right)
             \exp\left(\int_0^t k(v)\dd v\right)
 \label{eq:slow-variation-integral-comparison}
\end{equation}
when $\|\Dt u\|\leq k\|u\|+e$ and $k,e$ are
continuous and nonnegative. To verify it also at zeros
of $u$, compare its norm with
\[
 \left(\|u(0)\|+\delta+\int_0^t e(v)\dd v\right)
       \exp\left(\int_0^t k(v)\dd v+\delta t\right),
       \qquad \delta>0.
\]
At any contact this function has strictly larger derivative
than the permitted growth of the norm. Norm comparison
followed by $\delta\downarrow0$ proves
\eqref{eq:slow-variation-integral-comparison}.

Define a nondecreasing envelope
\[
 M(t)=|S(0)|+\int_0^t
             \bigl(2b(v)|S(v)|+4b(v)L(v)\bigr)\dd v.
\]
Then $|S(t)|\leq M(t)$. Apply
\eqref{eq:slow-variation-integral-comparison} to $\ell$.
For $0\leq v\leq t$, $|S(v)|\leq M(t)$, so
\[
 L(t)\leq c\left(L_0+2\int_0^t|S(v)|\dd v\right)
           \leq c(L_0+2tM(t)).
\]
It follows that
\[
 \Dt M(t)\leq(2+8ct)b(t)M(t)+4cL_0b(t).
\]
A second application of
\eqref{eq:slow-variation-integral-comparison}, with
$\int_0^T(2+8ct)b(t)\dd t=2J_0+8cJ_1$, gives
$M(t)\leq B$. Substituting this into the preceding
bound for $L$ proves
\eqref{eq:slow-variation-general-conclusion}.

Under \eqref{eq:slow-variation-small-moments},
$c\leq2$ and $e^{2J_0+8cJ_1}\leq e^{1/2}<2$.
Also $|S(0)|+4cL_0J_0\leq5/2$. Thus $B\leq5$,
which gives the last assertion.
\end{proof}

\begin{theorem}
\label{thm:small-section-slow-variation}
There are constants $C\geq32$ and $h_*>0$ with the
following property. For every $0<h\leq h_*$, $q>2$,
$D\geq0$, and $P>6D+2$, there is $a_*>0$ such that
for $0<a\leq a_*$, uniformly over
\begin{equation}
 \begin{gathered}
 0\leq\varepsilon\leq\frac1{128},\qquad
 0<\zeta\leq\min\{a^P,2\varepsilon a\},\\
 0<\nu\leq2\varepsilon a,
                  \qquad a\leq\rho\leq2a,
 \end{gathered}
 \label{eq:slow-variation-label-domain}
\end{equation}
the actual flow and the derivatives in
\eqref{eq:slow-variation-variables} satisfy
\begin{equation}
 \begin{split}
 L_0&\leq2+4Cq|\log a|,\\
 |\partial_\rho s(t,\rho)|&\leq5,\\
 L(t)&\leq2L_0+20t
             \leq4+8Cq|\log a|+20t
             \quad(0\leq t\leq T).
 \end{split}
 \label{eq:slow-variation-actual-bounds}
\end{equation}
In particular, for each physical wall,
\begin{equation}
 |\partial_\rho N_i(t,\rho)|
       \leq N_i(t,\rho)(2L_0+20t).
 \label{eq:slow-variation-relative-walls}
\end{equation}
The moments satisfy both
\eqref{eq:slow-variation-linear-moments} and
\eqref{eq:slow-variation-small-moments}.
\end{theorem}

\begin{proof}
Take the constant $C$ in the initial transport estimates
large enough that $C\geq32$, and decrease $h_*$ to meet
the hypotheses of
Theorem~\ref{thm:small-section-slow-decay} and
Proposition~\ref{prop:small-section-core-coordinates}.
At $t=0$ in the present coordinates,
\eqref{eq:projection-cutoff-bounds} gives
\[
 |S(0)|\leq2,\qquad
 |\ell_n(0)|\leq2,\qquad
 |\ell_x(0)|,|\ell_y(0)|\leq8Ct_0
                                  =4Cq|\log a|.
\]
Here $a\leq1$ and $t_0=(q/2)\log(1/a)$.
This proves the claimed initial bound for $L_0$.

Theorem~\ref{thm:small-section-slow-decay} keeps the actual orbit in
\eqref{eq:slow-decay-region} throughout $[0,T]$ and
gives $x(0)e^{6aT}<a^2/40$.
Lemma~\ref{lem:slow-variation-moments} therefore yields
\eqref{eq:slow-variation-linear-moments}.
Shrink $a_*$ so that, in addition to the preceding scale
conditions,
\begin{equation*}
 \begin{split}
 36a&\leq\log2,\qquad
       (40+16D)a\leq\frac14,\\
 8a+16Cq|a\log a|&\leq\frac1{16}
       \qquad(0<a\leq a_*).
 \end{split}
\end{equation*}
Such a choice is possible because $a|\log a|\to0$.
The moment bounds give
\[
 2J_0+16J_1\leq\frac1{16}+(40+16D)a\leq\frac12,
\]
and
\[
 L_0J_0\leq(2+4Cq|\log a|)4a
              =8a+16Cq|a\log a|\leq\frac1{16}.
\]
The remaining inequality $9J_0\leq\log2$ follows from
$J_0\leq4a$.

The ordinary flow derivatives satisfy
\eqref{eq:slow-variation-inequalities}, so
Lemma~\ref{lem:slow-variation-feedback} proves
\eqref{eq:slow-variation-actual-bounds}.
Multiplying the logarithmic bounds by the positive walls
proves \eqref{eq:slow-variation-relative-walls}.
All scale choices precede $\varepsilon,\zeta,\nu,\rho$,
which gives the stated uniformity.
\end{proof}

The shear response remains bounded while the logarithmic
wall response grows at most linearly with elapsed time.
For the radial phase, we next retain the cancellation
between the shear and weak-wall equations before
integrating their response.

\subsection{Radial phase through the slow decay}
\label{sec:small-section-slow-radius}

The coupling between the shear and the difference of the
weak walls cancels from the evolution of their Euclidean
radius. The remaining
terms carry the small projection height or the wall
amplitudes, and the same cancellation survives ordinary
differentiation in the initial shear. This gives a quadratic
value error and a linear derivative error over the entire
interval of slow decay.

Use the actual family $z(t,\rho)=(p,s,n,x,y)(t,\rho)$ of
Section~\ref{sec:small-section-slow-variation}, with
$\zeta,\nu>0$, and put
\begin{equation}
 d=x-y,\qquad R=\sqrt{s^2+d^2},\qquad
 A=1+p,\qquad E=n+x^2+y^2.
 \label{eq:slow-radius-quantities}
\end{equation}
All derivatives in $\rho$ keep the original parameters and
both times $t_0,T$ fixed. We first estimate the rate of $R$
and its ordinary differential, then integrate them using
the two time moments of $E$.

On the Einstein constraint, the equations for $s$ and $d$
take the form
\[
 \Dt s=Qs+\sqrt3(n-x-y)d,\qquad
 \Dt d=(Q-A)d+\sqrt3s(x+y).
\]
The terms containing $s(x+y)d$ cancel in
$s\Dt s+d\Dt d$. Since $s>0$ on the region
\eqref{eq:slow-decay-region}, we obtain the smooth identity
\begin{equation}
 \Dt R=\frac{\mathcal N}{R},\qquad
 \mathcal N=QR^2-Ad^2+\sqrt3\,nsd.
 \label{eq:slow-radius-rate}
\end{equation}
In particular, the small height $A$ appears before any
estimate is made on the weak-wall contribution.

\begin{lemma}
\label{lem:slow-radius-rate}
There is an absolute constant $C_R\geq1$ with the following
property. Let $0<a\leq1/256$ and let a state belong to
\eqref{eq:slow-decay-region}. Let $\delta$ be a tangent
direction to $G=1$ such that, for some $L\geq0$,
\[
 |\delta s|\leq5,\qquad
 |\delta n|\leq nL,\qquad |\delta x|\leq xL,
       \qquad |\delta y|\leq yL.
\]
Then
\begin{equation}
 \frac a2\leq R\leq4a,\qquad
 |\Dt R|\leq C_R aE,\qquad
 \left|\delta\!\left(\frac{\mathcal N}{R}\right)\right|
                  \leq C_R E(1+aL).
 \label{eq:slow-radius-rate-bounds}
\end{equation}
Here $\Dt R$ denotes the radius rate in
\eqref{eq:slow-radius-rate}.
\end{lemma}

\begin{proof}
The regional bounds give $a/2\leq s\leq3a$,
$x,y\leq a$, and $|d|\leq2a$. Thus $a/2\leq R\leq4a$.
Also
\begin{equation*}
 0\leq E\leq3a^2,\qquad n\leq E,\qquad
 b\leq3E,
\end{equation*}
where $b$ is defined in \eqref{eq:slow-variation-moments}.
Indeed, $n\leq a^2\leq1$ and $x+y\leq2$, so
$n^2+n(x+y)\leq3n$.
The polynomial estimates
\eqref{eq:slow-variation-polynomial-bounds} consequently give
\[
 |Q|\leq6E,\qquad |\delta Q|\leq12EL
                                      \leq36a^2L.
\]

Write $B=1+aL$. The ordinary differential of the radius is
\begin{equation*}
 \delta R=\frac{s\delta s+d\delta d}{R}.
\end{equation*}
Since $|\delta d|\leq(x+y)L\leq2aL$, its numerator has
absolute value at most $15a+4a^2L$. Division by $R\geq a/2$
therefore gives $|\delta R|\leq40B$.
The tangent constraint gives
\[
 (-p)\delta p=s\delta s+\frac12\delta Q.
\]
Using $-p\geq1/2$ yields
\begin{equation}
 |\delta R|\leq40B,\qquad
 |\delta p|\leq40aB.
 \label{eq:slow-radius-tangent-bounds}
\end{equation}

The numerator in \eqref{eq:slow-radius-rate} retains the
factor $E$. In fact,
\[
 d^2\leq2E,\qquad
 |d\delta d|\leq(x+y)^2L\leq2EL,
 \qquad 0\leq A\leq6a^2.
\]
Together with $R\leq4a$, $n\leq E$, and $|s|\leq3a$,
these inequalities bound $|\mathcal N|$ by an absolute
constant times $a^2E$.
Its differential is
\begin{equation}
 \begin{split}
 \delta\mathcal N={}&(\delta Q)R^2
       +2Q(s\delta s+d\delta d)
       -(\delta p)d^2-2Ad\delta d\\
     &+\sqrt3\bigl((\delta n)sd+n(\delta s)d
                                      +ns\delta d\bigr).
 \end{split}
 \label{eq:slow-radius-numerator-differential}
\end{equation}
Each term is bounded by an absolute constant times $aEB$.
For the second term, use
$|s\delta s+d\delta d|=|R\delta R|\leq160aB$.
For the terms containing wall differentials, retain their
wall factors and use $a^2EL\leq aEB$; the term containing
$\delta p$ is controlled by
\eqref{eq:slow-radius-tangent-bounds} and $d^2\leq2E$.
These estimates account for all terms in
\eqref{eq:slow-radius-numerator-differential}.

Finally,
\[
 \delta\!\left(\frac{\mathcal N}{R}\right)
       =\frac{\delta\mathcal N}{R}
           -\frac{\mathcal N\delta R}{R^2}.
\]
The lower bound $R\geq a/2$ and
\eqref{eq:slow-radius-tangent-bounds} prove both rate
estimates after choosing one absolute constant $C_R$.
\end{proof}

The energy $E$ differs from $b$ only in how it treats the
strong wall. Since $E\leq b+n$ and $\Dt n\leq-2n$,
the dissipative moment estimate used in
Lemma~\ref{lem:slow-variation-moments} gives
\begin{equation}
 \begin{split}
 I_0:=\int_0^T E(t)\dd t&\leq J_0+\frac{n(0)}2\leq5a,\\
 I_1:=\int_0^T tE(t)\dd t&\leq J_1+\frac{n(0)}4
                            \leq\frac1{256}+(3+D)a.
 \end{split}
 \label{eq:slow-radius-moments}
\end{equation}
Here we used \eqref{eq:slow-variation-linear-moments} and
$n(0)\leq a^2$. These estimates hold uniformly for the
actual family and are independent of how small either
positive initial wall is relative to the other.

\begin{proposition}
\label{prop:small-section-slow-radius-transfer}
There exists $h_*>0$ such that, for every $q>2$ and
$D\geq0$, one can choose $K_{q,D}>0$ with the following
property. For every $0<h\leq h_*$ and $P>6D+2$, and for
all sufficiently small $a>0$, uniformly over
\eqref{eq:slow-variation-label-domain}, the function
\[
 F(\rho)=R(T,\rho)-R(0,\rho)
\]
has an ordinary derivative at each $\rho\in[a,2a]$ and
\begin{equation}
 |F(\rho)|+a|F'(\rho)|\leq K_{q,D}a^2.
 \label{eq:slow-radius-transfer}
\end{equation}
The threshold for $a$ may depend on $h,q,D,P$.
\end{proposition}

\begin{proof}
Use the thresholds of
Theorem~\ref{thm:small-section-slow-variation}, and fix a
member of the actual family. With $\delta=\partial_\rho$,
that theorem gives
\[
 |\delta s|\leq5,\qquad
 L(t)\leq2L_0+20t,\qquad
 L_0\leq2+4Cq|\log a|.
\]
Its differential is tangent to $G=1$, since the initial
chart lies on the constraint and the flow preserves it.
Lemma~\ref{lem:slow-radius-rate} therefore yields
\begin{equation}
 |\partial_tR|\leq C_R aE,\qquad
 |\partial_\rho(\mathcal N/R)|
                \leq C_R E(1+2aL_0+20at).
 \label{eq:slow-radius-family-rates}
\end{equation}

These are derivatives of one ordinary smooth family.
Indeed, the initial chart and the normalized flow are
jointly $C^2$ near each $(\rho,t)$ under consideration,
and $s(t,\rho)>0$ keeps the square root defining $R$
smooth there. The constraint and
\eqref{eq:slow-radius-rate} hold on the same ordinary
neighborhood. Equality of mixed derivatives thus gives
\begin{equation}
 \partial_t\partial_\rho R
                  =\partial_\rho(\mathcal N/R).
 \label{eq:slow-radius-mixed-derivative}
\end{equation}
In particular, the time derivative on the left is that of
the actual initial response, including when $\rho$ is an
endpoint of $[a,2a]$.

Integrate the first inequality in
\eqref{eq:slow-radius-family-rates}. By
\eqref{eq:slow-radius-moments},
\[
 |F(\rho)|\leq C_R aI_0\leq5C_Ra^2.
\]
Using \eqref{eq:slow-radius-mixed-derivative} for the second
inequality gives
\begin{equation*}
 |F'(\rho)|\leq C_R\bigl((1+2aL_0)I_0+20aI_1\bigr).
\end{equation*}
For $0<a\leq1$, the inequality $a|\log a|\leq1$ implies
$aL_0\leq2+4Cq$. Also
$I_1\leq4+D$ by \eqref{eq:slow-radius-moments}.
Consequently,
\[
 (1+2aL_0)I_0+20aI_1
                   \leq(105+40Cq+20D)a.
\]
Thus \eqref{eq:slow-radius-transfer} holds, for example,
with $K_{q,D}=C_R(110+40Cq+20D)$.
The constants $C$ and $C_R$ are absolute; in particular
this choice precedes $h$ and $P$.
\end{proof}

Define the physical phase at the end of the slow interval by
\begin{equation}
 f(\rho)=\frac{R(T,\rho)}{\sqrt3},\qquad
 f_0(\rho)=\Phi_h(\rho,\zeta,\nu),
 \label{eq:slow-radius-phase}
\end{equation}
where $\Phi_h$ is the reference phase
\eqref{eq:small-section-reference-phase} on the original
section. At the beginning of the slow interval,
$R(0,\rho)/\sqrt3$ is exactly the physical phase after
the initial decay that was estimated in
Corollary~\ref{cor:small-section-shear-monotonicity}.

\begin{corollary}
\label{cor:small-section-slow-physical-phase}
There exists $h_*>0$ such that, for every $0<h\leq h_*$,
$q>2$, and $D\geq0$, there is $K_{h,q,D}>0$ with the
following property. For every $P>6D+2$ and all
sufficiently small $a>0$, uniformly over
\eqref{eq:slow-variation-label-domain}, the physical phase
$f$ has an ordinary derivative and satisfies
\begin{equation}
 \begin{split}
 |f-f_0|&\leq K_{h,q,D}a^2,\qquad
       |f'-f_0'|\leq K_{h,q,D}a,\\
 \frac1{4\sqrt3}&\leq f'\leq\frac2{\sqrt3}+1.
 \end{split}
 \label{eq:slow-radius-phase-comparison}
\end{equation}
The constant $K_{h,q,D}$ is chosen before $P$.
\end{corollary}

\begin{proof}
Let $g(\rho)=R(0,\rho)/\sqrt3$. Then the exact identity
\[
 f=\frac{F}{\sqrt3}+g
\]
joins the two portions of the same orbit.
Proposition~\ref{prop:small-section-slow-radius-transfer}
bounds the value and derivative of $F/\sqrt3$ by
$K_{q,D}a^2$ and $K_{q,D}a$, respectively.
Corollary~\ref{cor:small-section-shear-monotonicity} bounds
$g-f_0$ and its derivative by $K_ha^2$ and $K_ha$,
with $K_h$ chosen before $q$.
The first two assertions follow with
$K_{h,q,D}=K_{q,D}+K_h$.

Decrease $h_*$ to be at most $1/16$ and then decrease
the threshold for $a$ so that
$K_{h,q,D}a\leq1/(4\sqrt3)$.
The original reference slope satisfies
\[
 \frac1{2\sqrt3}\leq f_0'\leq\frac2{\sqrt3}
\]
by Proposition~\ref{prop:small-section-reference-slope}.
Combining this with the derivative error proves the
last two bounds in \eqref{eq:slow-radius-phase-comparison}.
\end{proof}

The radius has therefore retained the original phase and
its positive response to the initial shear throughout
the additional waiting time. The endpoint wall bounds
\eqref{eq:slow-decay-projective-endpoint} and this phase
control provide the physical data for the subsequent
projection and upward core entrance.

\subsection{Projection after the slow decay}
\label{sec:small-section-delayed-projection}

The physical phase at the end of the longer interval must
now be expressed in the coordinates of the growing core.
The projection divides by a height of order $a^2$.
Its radial response is controlled because the strong wall
and the decaying weak wall have both reached order $a^2$,
and their ordinary derivatives have reached order $a$.
These are precisely the scales needed to reuse the compact
comparison of Section~\ref{sec:small-section-projection}.

We keep the positive-wall family
\eqref{eq:slow-variation-label-domain}, with $q>2$,
$D>2$, and $P>6D+2$. Write its endpoint as
\begin{equation}
 z_T(\rho)=\phi_{t_0+T}\Xi_h(\rho,\zeta,\nu)
                  =(p,s,n,x,y)(\rho),\qquad
 X_T(\rho)=(n,s,x,y)(\rho).
 \label{eq:delayed-projection-state}
\end{equation}
All primes in this subsection denote ordinary derivatives in
$\rho$ with $h,a,q,D,\zeta,\nu$ fixed. In particular,
the two times
\[
 t_0=\frac q2\log\frac1a,\qquad
 T=\frac Da\log\frac1a
\]
are constant along the family.

\begin{proposition}
\label{prop:delayed-projection-endpoint}
There are constants $C\geq32$ and $h_*>0$ such that,
for every $0<h\leq h_*$, $q>2$, $D>2$, and $P>6D+2$,
the following holds for all sufficiently small $a>0$,
uniformly over \eqref{eq:slow-variation-label-domain}.
The endpoint \eqref{eq:delayed-projection-state} belongs
to \eqref{eq:slow-decay-region}, has positive walls and
positive height, and is ordinarily differentiable in
$\rho$. With
\begin{equation}
 B=13+16Cq+40D,
 \label{eq:delayed-projection-response-constant}
\end{equation}
its coordinates satisfy
\begin{equation}
 \begin{gathered}
 0<n\leq a^2,\qquad 0<y\leq a^2,\\
 |s'|\leq B,\qquad |x'|\leq B,\qquad
 |n'|\leq Ba,\qquad |y'|\leq Ba.
 \end{gathered}
 \label{eq:delayed-projection-endpoint-bounds}
\end{equation}
The scale threshold may depend on $h,q,D,P$.
\end{proposition}

\begin{proof}
Use the constant $C$ and the thresholds of
Theorem~\ref{thm:small-section-slow-variation}, decreasing
$h_*$ so that $h_*\leq1$ and
Theorem~\ref{thm:small-section-slow-decay} also applies.
The actual endpoint then has all the asserted geometric
and regularity properties. Its wall bounds give
\begin{equation}
 n\leq ha^qe^{-2T}\leq a^q,
 \qquad y\leq4\varepsilon a^{1+D/2}
                         \leq a^{1+D/2}.
 \label{eq:delayed-projection-wall-powers}
\end{equation}
Both exponents are strictly greater than two.
For any fixed $r>2$, the elementary limit
$a^{r-2}(1+|\log a|)\to0$ as $a\downarrow0$ permits
the common choice
\begin{equation}
 a^q(1+|\log a|)\leq a^2,
 \qquad a^{1+D/2}(1+|\log a|)\leq a^2.
 \label{eq:delayed-projection-log-absorption}
\end{equation}
These inequalities already prove the two wall size bounds.

At the endpoint, let $L$ be the logarithmic wall response
from \eqref{eq:slow-variation-variables}, and put
$K_0=4+8Cq+20D$. Since $aT=D|\log a|$ and $a\leq1$,
\eqref{eq:slow-variation-actual-bounds} implies
\begin{equation*}
 aL\leq K_0(1+|\log a|).
\end{equation*}
Multiplying $|n'|\leq nL$ by $a$ and using
\eqref{eq:delayed-projection-wall-powers} and
\eqref{eq:delayed-projection-log-absorption} gives
$a|n'|\leq K_0a^2$. The same argument applies to $y$.
Thus $|n'|,|y'|\leq K_0a\leq Ba$.

For $x$, the regional bound $x\leq a^2$ gives
\[
 |x'|\leq xL\leq K_0a(1+|\log a|)\leq2K_0,
\]
where $a|\log a|\leq1$ was used in the last step.
Finally $|s'|\leq5$ by the same variation theorem.
The identity $B=2K_0+5$ proves the remaining bounds.
\end{proof}

Let $A=1+p$ at the endpoint, and use the projective
coordinates \eqref{eq:projective-coordinates}. Define
\begin{equation}
 \begin{gathered}
 M=\frac{\sqrt3s}{A},\qquad V=\frac{\sqrt3x}{A},\qquad
 k=\sqrt{(M-1)^2+V^2},\\
 f_{\mathrm p}=\frac2k,\qquad
 g=\frac{\sqrt{s^2+(x-y)^2}}{\sqrt3}.
 \end{gathered}
 \label{eq:delayed-projection-phases}
\end{equation}
Here $g$ is the physical phase already controlled in
Corollary~\ref{cor:small-section-slow-physical-phase}.
The projection error admits the same scaled expression
as in \eqref{eq:projection-scaled-error}.
We use maximum norms and their induced operator norms.

\begin{proposition}
\label{prop:delayed-projection-error}
There is an absolute constant $C_{\mathrm e}\geq1$ such
that, after reducing the scale threshold in
Proposition~\ref{prop:delayed-projection-endpoint}, the
error $e=f_{\mathrm p}-g$ has an ordinary derivative and
\begin{equation}
 |e(\rho)|\leq C_{\mathrm e}a^2,\qquad
 |e'(\rho)|\leq2C_{\mathrm e}Ba
       \quad(a\leq\rho\leq2a).
 \label{eq:delayed-projection-error}
\end{equation}
The constants $C_{\mathrm e}$ and the additional scale
restriction are independent of $h,q,D,P$.
\end{proposition}

\begin{proof}
Use the scaled function $F(u,z)$ from
\eqref{eq:projection-rescaling}, now with the fixed
compact set
\[
 \mathcal K=\{z:\|z\|\leq4,\ |z_1|\geq1/2\}.
\]
The proof of \eqref{eq:projection-scaled-bounds} gives
constants $\delta>0$ and $C_{\mathrm e}\geq1$ on this
set. In particular, the function is smooth near every
$(u,z)$ with $\|u\|\leq\delta$ and $z\in\mathcal K$,
and
\begin{equation}
 \begin{split}
 |F(u,z)|&\leq C_{\mathrm e}\|u\|,\\
 |DF(u,z)(u',z')|
    &\leq C_{\mathrm e}\|u'\|
           +C_{\mathrm e}\|u\|\|z'\|.
 \end{split}
 \label{eq:delayed-projection-compact-bounds}
\end{equation}
The second term retains $\|u\|$ because $F(0,z)$
vanishes on the entire limiting slice.

At the actual endpoint take
\[
 u(\rho)=\left(a,\frac{n(\rho)}a,\frac{y(\rho)}a\right),
 \qquad
 z(\rho)=\left(\frac{s(\rho)}a,\frac{x(\rho)}a\right).
\]
The regional bounds $a/2\leq s\leq3a$ and $x\leq a^2$
place $z$ in $\mathcal K$, while
\eqref{eq:delayed-projection-endpoint-bounds} gives
\begin{equation*}
 \|u\|\leq a,\qquad \|u'\|\leq B,
                         \qquad \|z'\|\leq\frac Ba.
\end{equation*}
Choose $a\leq\delta$. Since $a$ is fixed under
differentiation, \eqref{eq:projection-scaled-error} and
\eqref{eq:delayed-projection-compact-bounds} yield
\[
 \left|\mathcal P(X_T)-g\right|\leq C_{\mathrm e}a^2,
 \qquad
 \left|\frac{\dd}{\dd\rho}
               (\mathcal P(X_T)-g)\right|
     \leq aC_{\mathrm e}\left(B+a\frac Ba\right)
     =2C_{\mathrm e}Ba.
\]

It remains to identify this smooth expression with the
actual projective phase also in its derivative.
At each initial point the chart radicand is positive,
the total time $t_0+T$ is nonnegative, and the endpoint
has $p<0$ and $1+p>0$. The three strict inequalities
persist for nearby chart parameters. The constraint
continues to hold for their actual flow values, so
\eqref{eq:projection-phase-identity} gives
$\mathcal P(X_T)=f_{\mathrm p}$ on an ordinary
neighborhood in those parameters.
The scaled expression is smooth on a neighborhood as
well. Hence this identity transfers both the value and
the ordinary derivative bounds to $e$, including at the
endpoints of $[a,2a]$.
\end{proof}

\begin{theorem}
\label{thm:delayed-projection-phase}
There exists $h_*>0$ such that, for every $0<h\leq h_*$,
$q>2$, and $D>2$, one can choose $K>0$ with the following
property. For every $P>6D+2$ and all sufficiently small
$a>0$, uniformly over \eqref{eq:slow-variation-label-domain},
the actual phase $f_{\mathrm p}$ in
\eqref{eq:delayed-projection-phases} has an ordinary
derivative and satisfies
\begin{equation}
 \begin{split}
 |f_{\mathrm p}(\rho)-\Phi_h(\rho,\zeta,\nu)|
                                  &\leq Ka^2,\\
 \left|f_{\mathrm p}'(\rho)
       -\frac{\dd}{\dd\rho}\Phi_h(\rho,\zeta,\nu)\right|
                                  &\leq Ka,\\
 \frac1{4\sqrt3}\leq f_{\mathrm p}'(\rho)
                                  &\leq\frac2{\sqrt3}+1.
 \end{split}
 \label{eq:delayed-projection-reference-comparison}
\end{equation}
The constant $K$ is chosen before $P$ and the weak-wall
labels; the scale threshold may depend on $h,q,D,P$.
\end{theorem}

\begin{proof}
Choose $h_*$ to meet the preceding propositions and
Corollary~\ref{cor:small-section-slow-physical-phase},
and require $h_*\leq1/16$. Let $K_{\mathrm r}$ be the
constant in that corollary, and put
\[
 K_{\mathrm p}=2C_{\mathrm e}B,\qquad
 K=K_{\mathrm p}+K_{\mathrm r}.
\]
These constants are selected after $h,q,D$ and before
$P$. Since $B\geq1$, Proposition~\ref{prop:delayed-projection-error}
bounds both projection errors by $K_{\mathrm p}a^2$
and $K_{\mathrm p}a$, respectively. The identity
\[
 f_{\mathrm p}-\Phi_h=e+(g-\Phi_h)
\]
and its ordinary derivative prove the first two lines
of \eqref{eq:delayed-projection-reference-comparison}.

For the derivative bounds, compare directly with the
original reference phase. By
Proposition~\ref{prop:small-section-reference-slope},
\[
 \frac1{2\sqrt3}
       \leq\frac{\dd}{\dd\rho}\Phi_h(\rho,\zeta,\nu)
       \leq\frac2{\sqrt3}.
\]
Decrease the common scale threshold so that
$Ka\leq1/(4\sqrt3)\leq1$.
Combining these bounds with the derivative error gives
the last line of
\eqref{eq:delayed-projection-reference-comparison}.
\end{proof}

The extra waiting time has therefore preserved the
reference phase through the subsequent projection.
The projected state still has $V<1$ by
\eqref{eq:slow-decay-actual-height}; its further approach
to the growing core starts from this controlled phase.

\subsection{Projected directions after the slow decay}
\label{sec:small-section-delayed-directions}

The endpoint of the slow interval must also supply controlled
ordinary derivatives in the projective coordinates. The
denominator $A=1+p$ is of order $a^2$, so its relative
derivative requires more information than a bound on the
full physical tangent. The constraint expresses this
derivative through the shear response and the product $bL$.
The latter remains small because the wall energy absorbs
the time growth of the logarithmic response.

We use the positive-wall family of
Theorem~\ref{thm:small-section-slow-variation} and its notation
$z(t,\rho)=(p,s,n,x,y)$, $b$, $L$, and $L_0$.
Throughout this subsection, a prime denotes the ordinary
derivative in $\rho$, with $h,a,q,D,\zeta,\nu$ and both
times $t_0,T$ fixed. Set
\begin{equation}
 Y(t,\rho)=(M,U,V,W)(t,\rho)
             =\frac{\sqrt3}{A(t,\rho)}(s,n,x,y)(t,\rho).
 \label{eq:delayed-projective-family}
\end{equation}
The positive height, shear, and walls make all four
coordinates positive.

\begin{lemma}
\label{lem:delayed-weighted-energy}
Let $C\geq32$ be the absolute constant in
Theorem~\ref{thm:small-section-slow-variation}. For the same
family and sufficiently small $a$, put
$K=13+20Cq+D$. Then, for $0\leq t\leq T$,
\begin{equation}
 \begin{split}
 b(t)&\leq5a^2,\qquad tb(t)\leq(3+D)a,\\
 (L_0+t)b(t)&\leq Ka,\qquad b(t)L(t)\leq20Ka.
 \end{split}
 \label{eq:delayed-weighted-energy}
\end{equation}
\end{lemma}

\begin{proof}
The regional bounds and the wall rates give
\[
 n(t)\leq a^2e^{-2t},\qquad
 x(t)\leq a^2,\qquad y(t)\leq ae^{-at/2}.
\]
Since $n+x+y\leq3a$, it follows that
\begin{equation}
 b(t)\leq3a^3e^{-2t}+a^4+a^2e^{-at}.
 \label{eq:delayed-energy-envelope}
\end{equation}
For $a\leq1$, this is at most $5a^2$.
The elementary bound $u e^{-u}\leq1$ for $u\geq0$ gives
\[
 t(3a^3e^{-2t})\leq\frac32a^3,\qquad
 t(a^2e^{-at})\leq a.
\]
Also, since $t\leq T=(D/a)\log(1/a)$ and
$a\log(1/a)\leq1$,
\[
 ta^4\leq Da^2\,a\log(1/a)\leq Da.
\]
Multiplying \eqref{eq:delayed-energy-envelope} by $t$
proves the second bound in
\eqref{eq:delayed-weighted-energy}.

By \eqref{eq:slow-variation-actual-bounds},
$L_0\leq2+4Cq|\log a|$. Thus
\[
 L_0b(t)\leq5a^2(2+4Cq|\log a|)
                         \leq(10+20Cq)a.
\]
Adding the estimate for $tb(t)$ gives
$(L_0+t)b(t)\leq Ka$. Finally,
$L(t)\leq2L_0+20t\leq20(L_0+t)$, which proves the last
bound.
\end{proof}

\begin{proposition}
\label{prop:delayed-projective-directions}
For each $q>2$ and $D\geq0$, there is a constant
$C_{q,D}>0$, independent of $h,P$ and the weak-wall labels,
such that the following holds under the thresholds of
Theorem~\ref{thm:small-section-slow-variation}.
Throughout $0\leq t\leq T$, the projective family has
ordinary derivatives and
\begin{align}
 |(\log A)'|+|(\log M)'|
       &\leq\frac{C_{q,D}}a,
       \label{eq:delayed-height-shear-log}\\
 |(\log U)'|+|(\log V)'|+|(\log W)'|
       &\leq C_{q,D}\left(\frac1a+L_0+t\right),
       \label{eq:delayed-wall-logs}\\
 |M'|&\leq\frac{C_{q,D}}{a^2}.
       \label{eq:delayed-shear-direction}
\end{align}
\end{proposition}

\begin{proof}
The ordinary physical derivatives and the positive height
give ordinary derivatives of the quotient in
\eqref{eq:delayed-projective-family}. Their logarithms
satisfy the exact identities
\begin{equation}
 \begin{aligned}
 (\log A)'&=\frac{p'}A,
       &(\log M)'&=\frac{s'}s-\frac{p'}A,\\
 (\log U)'&=\frac{n'}n-\frac{p'}A,
       &(\log V)'&=\frac{x'}x-\frac{p'}A,\\
 (\log W)'&=\frac{y'}y-\frac{p'}A.
 \end{aligned}
 \label{eq:delayed-log-identities}
\end{equation}
They hold on an ordinary neighborhood of each initial
parameter, including the endpoints of $[a,2a]$.

The polynomial bound
\eqref{eq:slow-variation-polynomial-bounds} and
Lemma~\ref{lem:delayed-weighted-energy} imply
\[
 |Q'|\leq4bL\leq80Ka.
\]
Differentiating the constraint yields
\[
 (-p)p'=ss'+\frac12Q'.
\]
Use $-p\geq1/2$, $s\leq3a$, and $|s'|\leq5$ to obtain
$|p'|\leq(30+80K)a$. Since $A\geq a^2/10$ and
$s\geq a/2$,
\begin{equation*}
 \left|\frac{p'}A\right|\leq\frac{300+800K}{a},
       \qquad \left|\frac{s'}s\right|\leq\frac{10}{a}.
\end{equation*}
The first two identities in
\eqref{eq:delayed-log-identities} prove
\eqref{eq:delayed-height-shear-log} with a constant depending
only on $q,D$.

Each of $|n'/n|$, $|x'/x|$, and $|y'/y|$ is at most
$L(t)\leq2L_0+20t$. Thus the sum of the last three
logarithmic derivatives is at most
\[
 6L_0+60t+\frac{900+2400K}{a}.
\]
Enlarging the same constant proves
\eqref{eq:delayed-wall-logs}.
Finally, the regional height and shear bounds imply
$0<M\leq60/a$. The identity $M'=M(\log M)'$ therefore
gives \eqref{eq:delayed-shear-direction}, after one more
enlargement of $C_{q,D}$.
\end{proof}

At the endpoint write
\begin{equation}
 \begin{gathered}
 Y(\rho)=Y(T,\rho)=(M,U,V,W)(\rho),\\
 k(\rho)=\sqrt{(M(\rho)-1)^2+V(\rho)^2},\qquad
 \Lambda=1+|\log a|.
 \end{gathered}
 \label{eq:delayed-entrance-family}
\end{equation}
The parameter $k$ is the radius of the growing
core circle. It converts the preceding bounds in inverse
powers of $a$ into the natural scales of the core orbit.

\begin{theorem}
\label{thm:delayed-entrance-inputs}
There exists $h_*>0$ such that, for every $0<h\leq h_*$,
$q>2$, and $D>2$, there is $B>0$ with the following
property. For every $P>6D+2$ and $0<\delta\leq10^{-4}$,
all sufficiently small $a>0$ give, uniformly over
\eqref{eq:slow-variation-label-domain}, an ordinarily
differentiable endpoint family \eqref{eq:delayed-entrance-family}
such that
\begin{equation}
 \begin{gathered}
 \frac1{24a}\leq k\leq\frac{64}{a},\qquad k\geq8,
       \qquad M>1,\qquad 0<V<1,\\
 0<U,W\leq\delta,\qquad \Lambda(U+W)\leq1.
 \end{gathered}
 \label{eq:delayed-entrance-inputs}
\end{equation}
The ordinary directions obey
\begin{equation}
 |M'|\leq Bk^2,\qquad
 |U'|\leq B\Lambda kU,\qquad
 |V'|\leq B\Lambda kV,\qquad
 |W'|\leq B\Lambda kW.
 \label{eq:delayed-entrance-directions}
\end{equation}
The constant $B$ is chosen before $P$ and $\delta$.
\end{theorem}

\begin{proof}
Choose $h_*$ to meet the thresholds of the preceding
results and keep $a\leq1/256$.
The height and shear bounds give
\begin{equation}
 \frac1{12a}\leq M=\frac{\sqrt3s}{A}\leq\frac{60}{a}.
 \label{eq:delayed-shear-scale}
\end{equation}
In particular $M>1$. The bound $0<V<1$ follows from
Theorem~\ref{thm:small-section-slow-decay} and positivity
of the walls. For the core radius,
\[
 M-1\leq k\leq(M-1)+V<M.
\]
Since $1/(24a)\geq1$, the lower bound in
\eqref{eq:delayed-shear-scale} implies $k\geq1/(24a)$.
This is at least $8$ when $a\leq1/256$; the upper bound
gives $k\leq64/a$.

The endpoint wall powers
\eqref{eq:slow-decay-projective-endpoint} imply
\[
 U+W\leq20ha^{q-2}+80a^{D/2-1}.
\]
Both exponents are positive because $q>2$ and $D>2$.
For every $r>0$,
$a^r(1+|\log a|)\to0$ as $a\downarrow0$.
We may therefore decrease the threshold for $a$ so that
\begin{equation}
 \bigl(20ha^{q-2}+80a^{D/2-1}\bigr)\Lambda\leq\delta.
 \label{eq:delayed-entrance-wall-scale}
\end{equation}
It follows that $\Lambda(U+W)\leq\delta\leq1$ and,
since $\Lambda\geq1$, each of $U,W$ is at most $\delta$.
Their positivity follows from the positive initial walls.

It remains to put the derivatives in the core scale.
Let $N=3+4Cq+D$, where $C$ is the absolute constant in
\eqref{eq:slow-variation-actual-bounds}.
The identities $aT=D|\log a|$ and $a\leq1$ give
\begin{equation*}
 \frac1a+L_0+T\leq\frac{N\Lambda}{a}.
\end{equation*}
Indeed, multiply by $a$ and use
$aL_0\leq2a+4Cqa|\log a|\leq2+4Cq|\log a|$.
Proposition~\ref{prop:delayed-projective-directions}
therefore gives
\[
 |M'|\leq\frac{C_{q,D}}{a^2},\qquad
 |(\log U)'|,|(\log V)'|,|(\log W)'|
                       \leq\frac{C_{q,D}N\Lambda}{a}.
\]
Use $1/a\leq24k$ and multiply the logarithmic estimates
by their respective positive coordinates. Choosing $B$
to dominate $24^2C_{q,D}$ and $24C_{q,D}N$ proves
\eqref{eq:delayed-entrance-directions}.
This choice depends only on the already fixed constants
and $q,D$, so it can be made before $P,\delta$ and all
subsequent scale choices.
\end{proof}

The logarithmic factor in the wall directions depends
only on the radial scale $a$. The endpoint estimates
therefore remain uniform as the two positive initial
weak walls become arbitrarily unequal. The smallness in
\eqref{eq:delayed-entrance-wall-scale} preserves room for
this logarithmic factor when the orbit is followed to
the upward core entrance.

\subsection{The phase at the delayed core entrance}
\label{sec:small-section-delayed-entrance}

At the end of the long decay interval, the active wall still lies
below the core section. The remaining incoming passage brings it
to $V=1$. Its effect on the radius is controlled by the small
transverse walls. These same walls absorb the logarithmic factor
in their initial derivatives, so the phase remains close to the
original section phase even when the active wall is arbitrarily small.

Write $\mathcal P$ for the first upward arrival of
Proposition~\ref{prop:incoming-passage}, and use
$r(y)=H(M-1,V)$ for the core radius. We first give the
direction estimate needed to apply this passage to the delayed
family.

\begin{lemma}[Weighted incoming directions]
\label{lem:delayed-weighted-entrance}
There are universal constants $A>0$ and
$0<\delta\leq10^{-4}$ with the following property.
Let $Y=(M,U,V,W)$ be an ordinarily differentiable curve at $\rho$,
and write
\[
 Y(\rho)=(m,u,v,w),\qquad k=r(Y(\rho)).
\]
Suppose that $B\geq0$, $\Lambda\geq1$, and
\begin{gather}
 k\geq8,\qquad m\geq1,\qquad
 0<u,w\leq\delta,\qquad 0<v<1,\qquad
 \Lambda(u+w)\leq1,\notag\\
 |M'|\leq Bk^2,\qquad
 |U'|\leq B\Lambda ku,\quad
 |V'|\leq B\Lambda kv,\quad
 |W'|\leq B\Lambda kw.
 \label{eq:delayed-weighted-entrance-input}
\end{gather}
Then $K=r\circ Y$ and $\kappa=r\circ\mathcal P\circ Y$
are ordinarily differentiable at $\rho$, and
\begin{equation}
 |\kappa(\rho)-k|\leq\frac Ak,\qquad
 |\kappa'(\rho)-K'(\rho)|\leq ABk.
 \label{eq:delayed-weighted-entrance-output}
\end{equation}
\end{lemma}

\begin{proof}
Take the wall threshold from
Proposition~\ref{prop:entrance-ordinary-direction}, and apply that
proposition to $Y'(\rho)$ with direction constant $B\Lambda$.
The $M$ component satisfies the enlarged bound because
$\Lambda\geq1$. With
\[
 b=u+w,\qquad J=uv+v^2b^2,
\]
the proposition gives, for a universal $A_0>0$,
\[
 |\kappa-k|\leq\frac{A_0}k(b^2+J),\qquad
 |\kappa'-K'|\leq A_0B\Lambda(b^2+kJ).
\]
Now $0\leq b\leq1$ and $J\leq b+b^2$. Moreover,
\[
 \Lambda b^2\leq1,\qquad \Lambda J\leq2.
\]
Consequently $b^2+J\leq3$ and
$\Lambda(b^2+kJ)\leq1+2k\leq3k$.
Taking $A=3A_0$ proves both estimates. Differentiability follows
from the ordinary local arrival map and the chain rule.
\end{proof}

Return to the positive shear family with
\begin{gather*}
 q>2,\qquad D>2,\qquad P>6D+2,\qquad
 t_0=\frac q2\log(1/a),\quad T=\frac Da\log(1/a),\\
 0\leq\varepsilon\leq1/128,\qquad
 0<\zeta\leq\min(a^P,2\varepsilon a),\qquad
 0<\nu\leq2\varepsilon a,\qquad a\leq\rho\leq2a.
\end{gather*}
Let $Y(\rho)$ be the projective coordinates of
$\phi_{t_0+T}(\Xi_h(\rho,\zeta,\nu))$, and put
\begin{equation}
 k(\rho)=r(Y(\rho)),\qquad
 \kappa(\rho)=r(\mathcal P(Y(\rho))).
 \label{eq:delayed-entrance-radii}
\end{equation}
All parameters other than $\rho$, including the two elapsed
times, remain fixed in derivatives.

\begin{proposition}[Radius at the upward arrival]
\label{prop:delayed-entrance-radius}
There is $h_*>0$ such that, for each
$0<h\leq h_*$, $q>2$ and $D>2$, there is a constant $C>0$
with the following property. For every $P>6D+2$, all sufficiently
small $a>0$ satisfy the conclusions below uniformly over the
stated labels and $\rho\in[a,2a]$.

The first upward arrival from $Y(\rho)$ exists. Its time and state
are $C^2$ on an ordinary neighborhood of this input. The radii
in~\eqref{eq:delayed-entrance-radii} are ordinarily
differentiable and satisfy
\begin{gather}
 \frac1{48a}\leq\kappa\leq\frac{128}a,\qquad
 k\geq\frac1{48a},\notag\\
 |\kappa-k|\leq Ca,\qquad
 |\kappa'-k'|\leq\frac Ca,\qquad
 |k'|\leq\frac{6144}{a^2}.
 \label{eq:delayed-entrance-radius}
\end{gather}
The constant $C$ is chosen before $P$.
\end{proposition}

\begin{proof}
Choose $A,\delta$ from Lemma~\ref{lem:delayed-weighted-entrance}.
Theorem~\ref{thm:delayed-entrance-inputs}, applied with this
$\delta$, gives
\[
 k\geq8,\qquad \frac1{24a}\leq k\leq\frac{64}a,
 \qquad M>1,\qquad 0<U,W\leq\delta,\quad 0<V<1.
\]
Thus Proposition~\ref{prop:incoming-passage} supplies the actual
arrival and its local $C^2$ time and state maps. Throughout this
incoming passage the radius stays within $k/100$ of $k$; in
particular,
\[
 \frac{99}{100}k\leq\kappa\leq\frac{101}{100}k.
\]
This proves the radius bounds in~\eqref{eq:delayed-entrance-radius}.

The same input theorem gives~\eqref{eq:delayed-weighted-entrance-input}
with $\Lambda=1+|\log a|$ and a constant $B=B_{h,q,D}>0$.
The weighted estimate therefore yields
\[
 |\kappa-k|\leq24Aa,\qquad
 |\kappa'-k'|\leq\frac{64AB}a.
\]
Both constants are independent of $P$.

To bound $k'$, use the projected phase $f=2/k$ from
Theorem~\ref{thm:delayed-projection-phase}. Its bounds give
\[
 f\geq a/32,\qquad |f'|\leq3.
\]
Since $k=2/f$ on an ordinary neighborhood of the parameter,
\[
 |k'|=\frac{2|f'|}{f^2}\leq\frac{6144}{a^2}.
\]
Taking $C=24A+64AB+1$ completes the proof after the common
restriction on $a$.
\end{proof}

Define the phase at this upward arrival by
\begin{equation}
 \Phi(\rho)=\frac2{\kappa(\rho)},\qquad
 f_0(\rho)=\Phi_h(\rho,\zeta,\nu).
 \label{eq:delayed-entrance-phase-definition}
\end{equation}
The small radius displacement in the preceding proposition also
controls its reciprocal derivative. The lower radius bounds are
essential here: both reciprocal factors are of order $a$.

\begin{theorem}[Phase and radial speed at the delayed entrance]
\label{thm:delayed-entrance-phase}
For a sufficiently small universal $h_*>0$ and each
$0<h\leq h_*$, $q>2$ and $D>2$, there is $C=C_{h,q,D}>0$
such that, for every $P>6D+2$ and all sufficiently small $a>0$,
the actual arrival above satisfies
\begin{gather}
 |\Phi-f_0|\leq Ca^2,\qquad
 |\Phi'-f_0'|\leq Ca,\notag\\
 \frac1{4\sqrt3}\leq\Phi'\leq\frac2{\sqrt3}+1.
 \label{eq:delayed-entrance-phase}
\end{gather}
These are ordinary derivatives, and the estimates are uniform
over the stated labels and $\rho\in[a,2a]$. In addition,
\begin{equation}
 \frac1{48a}\leq\kappa\leq\frac{128}a,\qquad
 \frac1{36864a^2}\leq-\kappa'\leq\frac{24576}{a^2}.
 \label{eq:delayed-entrance-speed}
\end{equation}
\end{theorem}

\begin{proof}
Write $B$ for the constant in
Proposition~\ref{prop:delayed-entrance-radius}, and assume $a\leq1$.
Set $e=\kappa-k$ and $f=2/k$. The preceding proposition gives
\[
 |e|\leq B,\qquad |e'|\leq B/a,\qquad
 |k'|\leq6144/a^2,\qquad \kappa,k\geq1/(48a).
\]
The reciprocal identities
\[
 \Phi-f=-\frac{2e}{\kappa k},\qquad
 (\Phi-f)'=-\frac{2e'}{\kappa^2}
       +\frac{2e(\kappa+k)k'}{k^2\kappa^2}
\]
then imply
\begin{equation}
 |\Phi-f|\leq2\cdot48^2Ba^2,\qquad
 |\Phi'-f'|\leq A_1a,\qquad
 A_1=2\cdot48^2B+4\cdot6144\cdot48^3B.
 \label{eq:delayed-entrance-reciprocal-error}
\end{equation}
For the second term in the derivative, use
$(\kappa+k)/(k^2\kappa^2)
=1/(k^2\kappa)+1/(k\kappa^2)\leq2(48a)^3$.

Let $K$ be the phase comparison constant in
Theorem~\ref{thm:delayed-projection-phase}. Adding its value and
derivative errors to~\eqref{eq:delayed-entrance-reciprocal-error}
proves the first two bounds in~\eqref{eq:delayed-entrance-phase}
with $C=A_1+K$. Choose $a$ still smaller so that
$Ca\leq1/(4\sqrt3)$. The reference slope from
Proposition~\ref{prop:small-section-reference-slope} is
\[
 \frac1{2\sqrt3}\leq f_0'\leq\frac2{\sqrt3}.
\]
It gives the asserted bounds on $\Phi'$.

Finally, the radius bounds imply
$a/64\leq\Phi\leq96a$, while the slope bounds imply
$1/8\leq\Phi'\leq3$. Differentiating $\kappa=2/\Phi$ gives
\[
 -\kappa'=\frac{2\Phi'}{\Phi^2}.
\]
Substitution proves the two constants in
\eqref{eq:delayed-entrance-speed}.
\end{proof}

Thus the original shear coordinate parametrizes the actual upward
entrance with a positive phase slope and a decreasing radius.
The latter has the scale $a^{-2}$ needed to compare transverse
wall responses with radial motion through the core.

\subsection{Amplitudes and directions at the delayed entrance}
\label{sec:small-section-delayed-core}

The upward arrival has a nonzero radial response. To continue
through the core, its transverse amplitudes must also be small
relative to the radius, and its tangent must lie in the core
cone. Both properties follow from the wall powers accumulated
during the slow decay. The bound $U+W=o(a)$ supplies the
core amplitude condition, while the square roots of the walls absorb
the logarithmic loss in their derivatives.

Keep the endpoint family $Y=(M,U,V,W)$ and its upward arrival
from the preceding subsection. Write
\begin{equation}
 Z=\mathcal P\circ Y=(M_+,U_+,1,W_+),\qquad
 \kappa=r(Z),\qquad \Lambda=1+|\log a|.
 \label{eq:delayed-core-family}
\end{equation}
The labels satisfy
\begin{equation}
 \begin{gathered}
 0\leq\varepsilon\leq1/128,\qquad
 0<\zeta\leq\min(a^P,2\varepsilon a),\qquad
 0<\nu\leq2\varepsilon a,\\
 a\leq\rho\leq2a,\qquad
 t_0=\frac q2\log(1/a),\quad T=\frac Da\log(1/a).
 \end{gathered}
 \label{eq:delayed-core-labels}
\end{equation}
All derivatives are ordinary derivatives in $\rho$, with the
other parameters fixed.

The endpoint estimates give
\begin{equation}
 U\leq20ha^{q-2},\qquad
 V\leq40\zeta a^{-6D-2},\qquad
 W\leq80a^{D/2-1}.
 \label{eq:delayed-core-wall-powers}
\end{equation}
In the last inequality we have used $\varepsilon\leq1$.
The following two consequences have distinct uses.

\begin{lemma}
\label{lem:delayed-core-wall-smallness}
For $q>2$, $D>2$, and $P>6D+2$, each $\delta>0$
admits a sufficiently small scale threshold such that
\begin{equation}
 \Lambda\sqrt{U+W}\leq\delta.
 \label{eq:delayed-core-weighted-root}
\end{equation}
If $q>3$ and $D>4$, then each $\eta>0$ also admits
a sufficiently small threshold such that
\begin{equation}
 U+VW\leq\frac{\eta a}{128}
                    \leq\frac{\eta}{2k},\qquad k=r(Y).
 \label{eq:delayed-core-incoming-budget}
\end{equation}
The thresholds are uniform over~\eqref{eq:delayed-core-labels}.
\end{lemma}

\begin{proof}
Put $b_a=20ha^{q-2}+80a^{D/2-1}$. For $h\geq0$,
squaring the nonnegative right-hand side verifies
\[
 \sqrt{b_a}\leq(20h+1)a^{(q-2)/2}
                         +80a^{D/4-1/2}.
\]
Both exponents are positive. The limit
$a^r(1+|\log a|)\to0$ for $r>0$ therefore gives
$\Lambda\sqrt{b_a}\leq\delta$ for all sufficiently small
$a>0$. Since $U+W\leq b_a$, this proves
\eqref{eq:delayed-core-weighted-root}.

Under the stronger exponent assumptions,
\[
 \frac{b_a}{a}=20ha^{q-3}+80a^{D/2-2}\longrightarrow0.
\]
Thus $b_a\leq\eta a/128$. Use $V<1$ and
$k\leq64/a$ from Theorem~\ref{thm:delayed-entrance-inputs}
to obtain~\eqref{eq:delayed-core-incoming-budget}.
All bounds used to select the thresholds are independent
of the labels.
\end{proof}

\begin{theorem}
\label{thm:delayed-core-admission}
There is $h_*>0$ such that, for each $0<h\leq h_*$,
$q>3$, $D>4$, $P>6D+2$, $0<\eta\leq10^{-4}$, and
$\theta>0$, all sufficiently small $a>0$ have the
following properties uniformly over~\eqref{eq:delayed-core-labels}.

The actual upward arrival $Z$ lies on the incoming boundary
of the closed core region with reference radius $\kappa$,
and
\begin{gather}
 \kappa\geq6,\qquad M_+>1,\qquad
 z(Z)=-\operatorname{arcosh}\kappa,\notag\\
 0<U_+\leq20ha^{q-2},\qquad
 0<W_+\leq80a^{D/2-1},\qquad
 U_++W_+\leq\frac{\eta}{\kappa}.
 \label{eq:delayed-core-admission}
\end{gather}
For every real $d\leq\min(q-2,D/2-1)$,
\begin{equation}
 U_++W_+\leq(20h+80)a^d.
 \label{eq:delayed-core-common-power}
\end{equation}
The curve $Z$ is ordinarily differentiable, $\kappa'<0$,
and its tangent satisfies
\begin{equation}
 |U_+'|\leq\theta\sqrt{U_+}\,|\kappa'|,\qquad
 |W_+'|\leq\theta\sqrt{W_+}\,|\kappa'|.
 \label{eq:delayed-core-narrow-cone}
\end{equation}
\end{theorem}

\begin{proof}
Take $h_*$ small enough for the endpoint and upward arrival
estimates. The endpoint has $k\geq8$, $M>1$, $0<V<1$,
and $0<U,W\leq10^{-4}$.
Lemma~\ref{lem:delayed-core-wall-smallness} supplies
$U+VW\leq\eta/(2k)$.
Lemma~\ref{lem:entrance-core-smallness} now places $Z$ on
the incoming core boundary, with
\[
 \kappa\geq6,\qquad U_+\leq U,\qquad W_+\leq VW,
 \qquad U_++W_+\leq\eta/\kappa.
\]
It also gives the angle in~\eqref{eq:delayed-core-admission}.
The walls are positive by their multiplicative equations.
Combining these inequalities with
\eqref{eq:delayed-core-wall-powers} proves the amplitude
bounds. For $0<a\leq1$ and the stated $d$, both wall
powers are at most $a^d$, proving
\eqref{eq:delayed-core-common-power} without any additional
restriction depending on $d$.

For the tangent estimate, choose the universal wall threshold
and constant $C$ in
Proposition~\ref{prop:entrance-ordinary-direction}.
Theorem~\ref{thm:delayed-entrance-inputs} supplies its direction
hypotheses with constant $B\Lambda$: the $M$ derivative
bound may be enlarged by $\Lambda\geq1$.
The two output wall estimates give
\begin{align*}
 |U_+'|&\leq CB\Lambda k^2\sqrt{UV}\sqrt{U_+},\\
 |W_+'|&\leq CB\Lambda k\sqrt{WV}\sqrt{W_+}.
\end{align*}
Since $V<1$ and $k\geq8$, both square-root factors
at the input are bounded by $\sqrt{U+W}$, and the
second power of $k$ may replace the first in the second
line. The radial speed from
Theorem~\ref{thm:delayed-entrance-phase} gives
\begin{equation*}
 k^2\leq\frac{64^2}{a^2}
          \leq R_0|\kappa'|,\qquad R_0=64^2\cdot36864.
\end{equation*}
Apply~\eqref{eq:delayed-core-weighted-root} with
$\delta=\theta/(R_0CB)$. Substitution proves both
inequalities in~\eqref{eq:delayed-core-narrow-cone}.
Ordinary differentiability follows by composition with
the $C^2$ arrival map; the sign of $\kappa'$
is already part of Theorem~\ref{thm:delayed-entrance-phase}.
\end{proof}

The amplitude and direction thresholds may therefore be chosen
together. Taking $\eta$ to be a core threshold and $\theta=1$
puts the delayed family directly in the domain of the full
core return and its invariant cone.

\subsection{The return after the slow decay}
\label{sec:small-section-delayed-return}

The delayed entrance now meets the full core hypotheses.
We follow it through the core and the next connection, keeping
the event times on the original normalized orbit. The long decay
interval contains no $V=1$ event, so these crossings can be
identified relative to the original fast cutoff $t_0$.
This identification also allows the core and connection
derivative estimates to act on the same return curve.

Fix $0<h\leq h_*$, $q>3$, $D>4$, and $P>6D+2$.
All conclusions below hold for sufficiently small $a>0$,
uniformly over~\eqref{eq:delayed-core-labels}.
Write
\begin{equation}
 x_0=\Xi_h(\rho,\zeta,\nu),\qquad
 s=t_0+T,\qquad Y=\operatorname{proj}(\phi_sx_0),\qquad
 Z=\mathcal P(Y),\quad\kappa=r(Z).
 \label{eq:delayed-return-data}
\end{equation}
The time $s$ is fixed when the initial labels vary.

Define
\begin{equation}
 t_+=s+T_{\rm in}(Y),\qquad
 t_-=s+\tau_\downarrow(Y).
 \label{eq:delayed-return-crossing-times}
\end{equation}
Here $T_{\rm in}$ is the first upward arrival time and
$\tau_\downarrow$ is the first downward $V=1$ time, both
measured in original normalized time from the indicated state.

\begin{proposition}
\label{prop:delayed-return-events}
The time $t_+$ is the first $V=1$ event after $t_0$ on
the normalized orbit from $x_0$, and its active-wall rate
is positive. The time $t_-$ is the first such event after
$t_0$ with negative active-wall rate. They satisfy
\begin{gather}
 t_0<s<t_+<t_-,\qquad
 t_-=t_++\tau_\downarrow(Z),\notag\\
 Z=\operatorname{proj}(\phi_{t_+}x_0),\qquad
 \mathcal R_\downarrow(Y)=\mathcal R_\downarrow(Z).
 \label{eq:delayed-return-event-identities}
\end{gather}
The downward time and state maps are $C^2$ on an ordinary
neighborhood of $Y$. Their composition with the initial
family is jointly $C^2$ in $(\zeta,\nu,\rho)$.
\end{proposition}

\begin{proof}
Choose the amplitude threshold $\eta=10^{-4}$ in
Theorem~\ref{thm:delayed-core-admission} and its proof.
The endpoint $Y$ satisfies
\eqref{eq:entrance-core-input}. Hence the incoming and
downward passages exist, and
Proposition~\ref{prop:entrance-downward-identity} gives
\[
 \tau_\downarrow(Y)
       =T_{\rm in}(Y)+\tau_\downarrow(Z)>T_{\rm in}(Y)>0
\]
and the state identity, on an ordinary neighborhood.

The height at $s$ is positive and $\phi_sx_0$ satisfies
the constraint. Its inverse projective image is therefore
exactly $\phi_sx_0$. The flow property gives
\begin{equation}
 \Phi_\tau(Y)=\operatorname{proj}(\phi_{s+\tau}x_0),
 \label{eq:delayed-return-flow-identity}
\end{equation}
along the incoming and core passages. The normalized states
agree before projection, so their active-wall rates agree
as well. This proves the orbit and time identities
in~\eqref{eq:delayed-return-event-identities}.

On the preceding interval $[t_0,s]$, the active coordinate
is strictly below one by
Theorem~\ref{thm:small-section-slow-decay}. Thus no crossing
has been omitted there. Any earlier candidate crossing
with $t>s$ corresponds by~\eqref{eq:delayed-return-flow-identity}
to the time $t-s$ from $Y$, with the same direction.
Minimality of $T_{\rm in}(Y)$ proves the assertion for
$t_+$; minimality of $\tau_\downarrow(Y)$ proves the
assertion for $t_-$. The positive rate at $t_+$ follows
from Proposition~\ref{prop:incoming-passage}.
We take $a<1$, so $T>0$ and $t_0<s$.

Finally, the initial chart radicand is positive and the
flow has an ordinary smooth neighborhood at the fixed
time $s$. Its endpoint height is positive. Consequently
$Y$ is jointly $C^2$ in the three initial parameters.
Composition with the ordinary downward time and state
maps proves the asserted regularity.
\end{proof}

Write the downward output and the ensuing connection
parameters as
\begin{equation}
 (f,u,w)=\mathcal R_\downarrow(Y),\qquad
 \pi=(\mu,u,w),\qquad \mu=\sqrt{f^2-1}-1.
 \label{eq:delayed-return-connection-parameters}
\end{equation}
At the first $W=1$ event, the state in the original frame is
$(-m_*,U_*,V_*,1)$. The next incoming
core state in the reflected frame is represented by
\begin{equation}
 G=(g,\widehat u,\widehat w)
      =(H(m_*-1,1),U_*,V_*),\qquad
 t_{\rm next}=t_-+T_c(\pi).
 \label{eq:delayed-return-next-entrance}
\end{equation}

\begin{proposition}
\label{prop:delayed-return-connection}
For each $0<\eta\leq10^{-4}$, a sufficiently small common
scale threshold makes this connection well defined, with
\begin{gather}
 4\leq\mu,\qquad\kappa/2\leq\mu<\kappa,\qquad
 0<u\leq\eta/\mu,\qquad0<w\leq\eta,\notag\\
 u\leq U_+e^{-\kappa/12},\qquad w\leq W_+.
 \label{eq:delayed-return-connection-domain}
\end{gather}
The actual state at $t_-$ is $(-\mu,u,1,w)$, and
$t_{\rm next}$ is the first $W=1$ time after $t_-$.
Moreover,
\begin{equation}
 \iota_+(G)=\mathsf S\operatorname{proj}
                         (\phi_{t_{\rm next}}x_0).
 \label{eq:delayed-return-original-orbit}
\end{equation}
All three coordinates of $G$ are positive. The maps
$\pi,G,2/g,t_{\rm next}$ are jointly $C^2$ in
$(\zeta,\nu,\rho)$ on an ordinary neighborhood of each
input under consideration.
\end{proposition}

\begin{proof}
Apply Theorem~\ref{thm:delayed-core-admission} with the
stated $\eta$. At the upward arrival, $\kappa\geq6$,
$V_+=1$, $z(Z)=-\operatorname{arcosh}\kappa\leq0$, and
\[
 0<U_+,V_+W_+=W_+\leq\eta/\kappa.
\]
Proposition~\ref{prop:partial-connection-actual}, with
angle bound zero, applies from $Z$. It gives
\eqref{eq:delayed-return-connection-domain}, the first
connection event, and its positive output walls.
By~\eqref{eq:delayed-return-event-identities}, its
downward output is exactly $(f,u,w)$ in
\eqref{eq:delayed-return-connection-parameters}.
The identity $H(\mu+1,1)=f$ identifies the actual exit
as $(-\mu,u,1,w)$. Composing its connection with
\eqref{eq:delayed-return-flow-identity} proves
\eqref{eq:delayed-return-original-orbit}.

The downward map is ordinarily $C^2$ near $Y$, and
$f=H(\mu+1,1)>1$. Thus the parameter change defining
$\pi$ is smooth there. The long connection has ordinary
$C^2$ time and state maps at these parameters. Composition
with the joint initial family gives the regularity of
$\pi,G,t_{\rm next}$. The positive radius $g$ gives the
same regularity for $2/g$.
\end{proof}

The core direction estimate applies to the actual downward
map because its identification with the full core return
holds on an ordinary neighborhood. With
$X=(\kappa,U_+,W_+)$, equation
\eqref{eq:entrance-full-core-identity} gives
\begin{equation}
 \mathcal R_\downarrow\circ Y=\mathcal R\circ X
 \quad\hbox{near each reference parameter}.
 \label{eq:delayed-return-full-core-identity}
\end{equation}
Here $Z_V=1$ and $Z_M>1$ persist on the neighborhood of
the arrival map, and the full core and downward times
solve the same transverse event equation. This is the
ordinary identity needed when differentiating the return.

\begin{proposition}
\label{prop:delayed-return-directions}
After a common decrease of the scale threshold, the
ordinary derivatives of the actual family satisfy
$\kappa',f',g'<0$ and
\begin{align}
 \left|\frac{f'}{\kappa'}-1\right|
       &\leq\frac1{32\kappa},&
 \frac34\leq\frac{f'}{\kappa'}&\leq\frac54,
 \label{eq:delayed-return-core-ratio}\\
 |u'|&\leq\left(1-\frac1{16\kappa}\right)\sqrt u\,|f'|,&
 |w'|&\leq\left(1-\frac1{16\kappa}\right)\sqrt w\,|f'|,
 \label{eq:delayed-return-core-cone}\\
 \left|\frac{g'}{f'}-1\right|&\leq\frac1{4\mu},&
 \frac34\leq\frac{g'}{f'}&\leq\frac54,
 \label{eq:delayed-return-connection-ratio}\\
 |\widehat u'|&\leq\sqrt{\widehat u}\,|g'|,&
 |\widehat w'|&\leq\sqrt{\widehat w}\,|g'|.
 \label{eq:delayed-return-output-cone}
\end{align}
Both reciprocal phases $2/f$ and $2/g$ have positive
ordinary derivatives, and
\begin{equation}
 \frac2g-\frac2f=-\frac{2(g-f)}{fg},\qquad
 \frac{(2/g)'}{(2/f)'}=
                  \left(\frac fg\right)^2\frac{g'}{f'}.
 \label{eq:delayed-return-reciprocal-identities}
\end{equation}
\end{proposition}

\begin{proof}
Choose the amplitude threshold $\varepsilon_c$ in
Proposition~\ref{prop:large-core-cone}.
Theorem~\ref{thm:delayed-core-admission}, with
$\eta=\varepsilon_c$ and $\theta=1$, gives
\[
 \kappa\geq6,\qquad
 0<U_+,W_+\leq\varepsilon_c/\kappa,\qquad
 \kappa'<0,\qquad
 |U_+'|\leq\sqrt{U_+}|\kappa'|,\quad
 |W_+'|\leq\sqrt{W_+}|\kappa'|.
\]
Normalize the tangent by $\kappa'$. Its radial component
is one, and it lies in the unit square-root cone.
The core estimate, followed by
\eqref{eq:delayed-return-full-core-identity}, gives
\eqref{eq:delayed-return-core-ratio} and
\eqref{eq:delayed-return-core-cone} by linearity.
In particular $f'<0$.

Choose also the long-connection threshold
$\varepsilon_\ell$ in
\eqref{eq:long-connection-cone-threshold}, and use it
as $\eta$ in Proposition~\ref{prop:delayed-return-connection}.
The output core cone is contained in the unit cone, since
$1-1/(16\kappa)\leq1$. In connection coordinates put
\[
 \chi=\frac{\mu+1}{H(\mu+1,1)}.
\]
The identity $H(\mu+1,1)=f$ gives $\chi\mu'=f'$.
Thus $(\mu',u',w')/f'$ has unit physical radial
derivative and wall components bounded by
$\sqrt u,\sqrt w$.
Proposition~\ref{prop:long-connection-cone} applies to
this vector. Multiplication by $f'<0$ proves
\eqref{eq:delayed-return-connection-ratio} and
\eqref{eq:delayed-return-output-cone}, including $g'<0$.
The regularity proved above ensures that all these are
derivatives of the actual return curve.

Finally $f>1$ and $g>0$. Differentiating their
reciprocals gives the two positive derivatives and
the ratio in~\eqref{eq:delayed-return-reciprocal-identities};
the value identity follows by subtraction.
\end{proof}

The return from the delayed family therefore reaches the next
incoming section as a curve with decreasing radius and controlled
transverse slopes. Its event selection and ordinary regularity
are fixed along the same normalized orbit, allowing the remaining
phase and amplitude estimates to be compared with the original
small-section data.

\subsection{Phase and amplitude after the delayed return}
\label{sec:small-section-delayed-output}

The long decay interval has brought the second weak-wall ordering
to a complete core entrance. We now compare the next entrance with
the original small-section data. The phase comparison uses the
bounded radius displacement through one core and connection.
For the amplitudes, the product of the two weak walls is the useful
quantity: it is nonincreasing throughout the slow interval and
controls both walls at the next entrance.

Use the actual return $G=(g,\widehat u,\widehat w)$ and the
upward radius $\kappa$ from the preceding subsection. Put
\begin{equation}
 \xi=\frac2g,\qquad \Phi=\frac2\kappa,\qquad
 F(\rho)=\Phi_h(\rho,\zeta,\nu).
 \label{eq:delayed-output-phases}
\end{equation}
Throughout this subsection $q>3$, $D>4$, $P>6D+2$, and the
labels satisfy~\eqref{eq:delayed-core-labels}. Derivatives are
ordinary derivatives in $\rho$, with all other parameters fixed.
All scale thresholds are uniform over these labels.

\begin{proposition}
\label{prop:delayed-output-phase}
There is $h_*>0$ such that, for every $0<h\leq h_*$,
$q>3$ and $D>4$, one can choose $C=C_{h,q,D}>0$ before
$P$ with the following property. For every $P>6D+2$ and
all sufficiently small $a>0$, the actual return phase satisfies
\begin{equation}
 |\xi-F|\leq Ca^2,\qquad |\xi'-F'|\leq Ca,
 \qquad \frac1{8\sqrt3}\leq\xi'\leq C.
 \label{eq:delayed-output-phase}
\end{equation}
It is jointly $C^2$ in $(\zeta,\nu,\rho)$ near each input.
\end{proposition}

\begin{proof}
Take the common thresholds for the delayed core and connection.
Their ordinary regularity was proved in
Proposition~\ref{prop:delayed-return-connection}.
At the upward arrival,
$\kappa\geq6$ and $U_++W_+\leq\varepsilon_0/\kappa$.
The full-core and connection estimates used in
\eqref{eq:entrance-complete-radius-drop} therefore apply here
as well. With $b=U_++W_+^2$, they give
\begin{equation}
 |g-(\kappa-2)|\leq\frac{64b}{\kappa},\qquad
 1\leq\kappa-g\leq3,\qquad
 \frac\kappa2\leq g\leq\kappa.
 \label{eq:delayed-output-radius-drop}
\end{equation}
The input smallness makes $64b/\kappa\leq1$.

The two derivative ratios in
Proposition~\ref{prop:delayed-return-directions} give
\begin{align*}
 |g'-\kappa'|
 &\leq \frac{|f'|}{4\mu}+\frac{|\kappa'|}{32\kappa}\\
 &\leq\left(\frac58+\frac1{32}\right)
                         \frac{|\kappa'|}{\kappa}
 \leq\frac{|\kappa'|}{\kappa}.
\end{align*}
Here $|f'|\leq(5/4)|\kappa'|$ and $\mu\geq\kappa/2$.
Combining this with~\eqref{eq:delayed-entrance-speed} yields
\begin{gather*}
 \kappa,g\geq\frac1{96a},\qquad |g-\kappa|\leq3,
 \qquad |\kappa'|\leq\frac{24576}{a^2},\\
 |g'-\kappa'|\leq\frac{1179648}{a}.
\end{gather*}

Apply the reciprocal identities
\eqref{eq:return-phase-radius-identities}, with $\kappa$
in place of $k$. The common lower radius bound gives
\[
 \frac1{g\kappa}\leq96^2a^2,\qquad
 \frac{g+\kappa}{g^2\kappa^2}\leq2\cdot96^3a^3.
\]
Consequently
\begin{equation}
 |\xi-\Phi|\leq2\cdot96^2\cdot3a^2\leq Aa^2,
 \qquad |\xi'-\Phi'|\leq Aa,
 \label{eq:delayed-output-reciprocal-error}
\end{equation}
where the absolute constant
\[
 A=2\cdot96^2\cdot1179648
       +4\cdot24576\cdot96^3\cdot3
\]
is independent of all parameters.

Let $K=K_{h,q,D}$ be the comparison constant in
Theorem~\ref{thm:delayed-entrance-phase}. Adding its value
and derivative errors to~\eqref{eq:delayed-output-reciprocal-error}
gives the first two claims with constant $A+K$.
Decrease the scale threshold so that
\[
 Aa\leq\frac1{8\sqrt3},\qquad Aa\leq1.
\]
The bounds $1/(4\sqrt3)\leq\Phi'\leq2/\sqrt3+1$
then give
\[
 \frac1{8\sqrt3}\leq\xi'\leq\frac2{\sqrt3}+2.
\]
Thus $C=A+K+2/\sqrt3+2$ suffices, and is chosen before
$P$. Joint regularity follows from the ordinary return
already constructed.
\end{proof}

For $0\leq t\leq T$, write
\[
 Y_t=(M_t,U_t,V_t,W_t)
       =\operatorname{proj}(\phi_{t_0+t}x_0),\qquad
 A_t=1+\Sigma_+(\phi_{t_0+t}x_0).
\]
The height is positive on this interval. In the original
normalized time, the product identity
\eqref{eq:energy-identities} reads
\begin{equation}
 \frac{d}{dt}(V_tW_t)
   =-2A_t\bigl[1+U_t(V_t+W_t-U_t)\bigr]V_tW_t.
 \label{eq:delayed-output-product-equation}
\end{equation}
The slow-decay bounds give
\[
 0\leq U_t\leq20ha^{q-2}\leq1
\]
for a sufficiently small $a$, uniformly in $t$.
Since $V_t,W_t\geq0$,
\[
 1+U_t(V_t+W_t-U_t)\geq1-U_t^2\geq0.
\]
It follows that $V_tW_t$ is nonincreasing. At $t=0$,
the fast-segment coordinate estimate
\eqref{eq:projection-coordinate-bounds} gives
\begin{equation}
 0\leq V_TW_T\leq V_0W_0
                    \leq\frac{256\zeta\nu}{a^4}.
 \label{eq:delayed-output-product-bound}
\end{equation}
This argument also applies when either initial weak wall is
zero, since it uses the product equation rather than logarithms.

\begin{proposition}
\label{prop:delayed-output-amplitude}
For a sufficiently small universal $h_*>0$, each
$0<h\leq h_*$ and the stated $q,D,P$ admit a common
scale threshold such that
\begin{equation}
 \frac1{96a}\leq g\leq\frac{128}a,\qquad
 \widehat u,\widehat w>0,\qquad
 \widehat u+\widehat w\leq\frac{512\zeta\nu}{a^4}.
 \label{eq:delayed-output-amplitude}
\end{equation}
These are the coordinates of the actual reflected entrance
at $t_{\rm next}>t_0+T$ in
\eqref{eq:delayed-return-original-orbit}.
\end{proposition}

\begin{proof}
Use the amplitude threshold $\eta=\varepsilon_0$ in
Proposition~\ref{prop:delayed-return-connection}.
The incoming passage and the core give, successively,
\[
 W_+\leq V_TW_T,\qquad w\leq W_+.
\]
The connection estimate
\eqref{eq:connection-output-weak-bound} then yields
\[
 \widehat u+\widehat w\leq2w\leq2V_TW_T
                           \leq\frac{512\zeta\nu}{a^4}.
\]
Both walls are positive along these passages.
The radius bounds follow from
\eqref{eq:delayed-output-radius-drop} and
$1/(48a)\leq\kappa\leq128/a$.
Finally, the downward arrival and the connection each take
positive time after $t_0+T$; their orbit identity was proved in
Proposition~\ref{prop:delayed-return-connection}.
\end{proof}

The delayed return thus has the same phase accuracy and
the same product-dependent amplitude bound as the earlier
weak-wall ordering. Together with its square-root tangent
cone, these estimates provide the local data for placing
both families on admissible statistical graphs.

\subsection{One return for both weak-wall orderings}
\label{sec:small-section-common-return}

The two constructions differ in how long we wait before applying
the core estimates. Their final event is selected in the same way:
the first downward core crossing after the fast decay, followed by
the next connection. We show that the additional waiting interval
can be removed on an ordinary neighborhood of each initial point.
This identifies the derivatives as well as the returned states and
allows both weak-wall orderings to use one smooth map.

Recall that $\Phi_t$ denotes the projective expression of the
flow in original normalized time. The following observation
applies whenever an initial interval stays strictly below the
active-wall section.

\begin{lemma}
\label{lem:downward-prefix-removal}
Let $y$ have positive inverse-chart denominator and let $S\geq0$.
Suppose that the normalized orbit exists on $[0,S]$, with
positive height and
\[
 (\Phi_t(y))_V<1\qquad(0\leq t\leq S).
\]
Suppose also that, near $\Phi_S(y)$, the maps
$\tau_\downarrow$ and $\mathcal R_\downarrow$ are $C^2$
and select the first downward event. Then, on an ordinary
neighborhood of $y$,
\begin{equation}
 \tau_\downarrow(z)
     =S+\tau_\downarrow(\Phi_S(z)),\qquad
 \mathcal R_\downarrow(z)
     =\mathcal R_\downarrow(\Phi_S(z)).
 \label{eq:downward-prefix-removal}
\end{equation}
In particular both maps on the left are ordinarily $C^2$ there.
\end{lemma}

\begin{proof}
The inverse chart reconstructs the normalized state at time $S$.
Uniqueness of the normalized flow gives
\[
 \Phi_t(\Phi_S(y))=\Phi_{S+t}(y),
\]
with the same active-wall rate at corresponding times.
There is no downward crossing in $(0,S]$. Any later candidate
crossing corresponds to one from $\Phi_S(y)$ at time reduced
by $S$. Minimality of the latter event proves both identities
at $y$.

For the neighborhood assertion, the normalized flow is jointly
continuous in its initial point and time along the compact
interval $[0,S]$. Positive height and strict inequality of the
active wall persist on a common neighborhood of $y$, by a
finite covering of this interval. The inverse-chart denominator
remains positive as well. The endpoint map $z\mapsto\Phi_S(z)$
is ordinarily $C^2$ and maps a smaller neighborhood into the
one where the first downward event is defined. The same
minimality argument therefore proves
\eqref{eq:downward-prefix-removal} throughout that neighborhood.
Its right-hand sides are $C^2$.
\end{proof}

The conclusion also permits a continuous choice of waiting time.
If $S>0$ and $\Theta$ is continuous at $y$ with $\Theta(y)=S$,
then, near $y$,
\begin{equation}
 \begin{split}
 \tau_\downarrow(z)
   &=\Theta(z)+\tau_\downarrow(\Phi_{\Theta(z)}(z)),\\
 \mathcal R_\downarrow(z)
   &=\mathcal R_\downarrow(\Phi_{\Theta(z)}(z)).
 \end{split}
 \label{eq:downward-moving-prefix}
\end{equation}
Indeed, parametrize the varying interval by
$t=\Theta(z)v$, $0\leq v\leq1$. Compactness and continuity
preserve positive height and $V<1$ on that interval, and its
endpoint remains in the same event neighborhood. The preceding
minimality argument applies. By comparison with the fixed choice
$S$, both expressions in~\eqref{eq:downward-moving-prefix}
are $C^2$ near $y$ and have the same derivatives as the left-hand
sides. No derivative of $\Theta$ is required.

For initial labels $v=(n_2,n_3,\rho)$ and a fixed time $s$,
write
\begin{equation}
 \begin{split}
 Y_s(v)&=\operatorname{proj}(\phi_s\Xi_h(\rho,n_2,n_3)),\\
 (f_s,u_s,w_s)&=\mathcal R_\downarrow(Y_s(v)),\qquad
 \pi_s=(\sqrt{f_s^2-1}-1,u_s,w_s),\\
 G_s(v)&=\Psi(Y_s(v))=(g_s,\widehat u_s,\widehat w_s),
       \qquad \xi_s(v)=2/g_s(v),\\
 t_s(v)&=s+\tau_\downarrow(Y_s(v))+T_c(\pi_s(v)).
 \end{split}
 \label{eq:common-return-cutoff-maps}
\end{equation}
These expressions are used wherever the downward crossing and
its connection exist. The total time $t_s$ is measured from
the original small section.

\begin{proposition}
\label{prop:delayed-cutoff-independence}
For sufficiently small $h>0$, $q>3$, $D>4$, $P>6D+2$,
and sufficiently small $a>0$, let
\[
 t_0=\frac q2\log(1/a),\qquad T=\frac Da\log(1/a).
\]
At every input in~\eqref{eq:delayed-core-labels}, with
$n_2=\zeta$ and $n_3=\nu$, the four identities
\begin{equation}
 \pi_{t_0}=\pi_{t_0+T},\qquad
 G_{t_0}=G_{t_0+T},\qquad
 \xi_{t_0}=\xi_{t_0+T},\qquad
 t_{t_0}=t_{t_0+T}
 \label{eq:delayed-cutoff-independence}
\end{equation}
hold on an ordinary open neighborhood in $(n_2,n_3,\rho)$.
All four maps are jointly $C^2$ there. Their values and
ordinary radial derivatives therefore satisfy the delayed
return estimates of Sections~\ref{sec:small-section-delayed-return}
and~\ref{sec:small-section-delayed-output} with cutoff $t_0$.
\end{proposition}

\begin{proof}
At the reference input, the entire interval $[t_0,t_0+T]$
has positive height and $V<1$ by
Theorem~\ref{thm:small-section-slow-decay}. Its endpoint
satisfies~\eqref{eq:entrance-core-input} by
Theorem~\ref{thm:delayed-core-admission} and its proof.
Proposition~\ref{prop:entrance-downward-identity} supplies
an ordinary endpoint neighborhood on which the first
downward event persists and is $C^2$. Apply
Lemma~\ref{lem:downward-prefix-removal} to $Y_{t_0}$
with duration $T$.

The initial radicand and the height at $t_0$ are positive.
They remain so on a neighborhood of the initial labels,
where the fixed-time flow and its projection are smooth.
On this neighborhood the exact flow identity is
\[
 \Phi_T(Y_{t_0}(v))=Y_{t_0+T}(v).
\]
Pulling~\eqref{eq:downward-prefix-removal} back to the
labels gives equality of the downward states and a time
difference exactly $T$. The state equality gives the first
three identities in~\eqref{eq:delayed-cutoff-independence}.
For the total time the added $T$ is absorbed into the cutoff:
\[
 t_0+\tau_\downarrow(Y_{t_0})+T_c(\pi_{t_0})
   =t_0+T+\tau_\downarrow(Y_{t_0+T})+T_c(\pi_{t_0+T}).
\]
The delayed maps are jointly $C^2$ by
Proposition~\ref{prop:delayed-return-connection}; the
ordinary neighborhood identities transfer that regularity
and all their radial derivatives to the maps at $t_0$.
\end{proof}

We can now replace the separate smallness conditions on
$n_2$ and $n_3$ by a single condition on their minimum.
Let
\begin{equation}
 \begin{gathered}
 0\leq\varepsilon\leq1/128,\qquad
 0<n_2,n_3\leq2\varepsilon a,\qquad
 \min(n_2,n_3)\leq a^P,\qquad \rho\in[a,2a],\\
 G=G_{t_0},\quad \xi=2/g,\quad t_{\rm next}=t_{t_0},\quad
 F(\rho)=\Phi_h(\rho,n_2,n_3).
 \end{gathered}
 \label{eq:common-shear-domain}
\end{equation}

\begin{theorem}
\label{thm:common-shear-return}
There is $h_*>0$ such that, for each $0<h\leq h_*$,
$q>3$ and $D>4$, there is $C=C_{h,q,D}>0$ with the
following property. For every $P>6D+2$ and all sufficiently
small $a>0$, the same return~\eqref{eq:common-return-cutoff-maps}
is defined throughout~\eqref{eq:common-shear-domain}.
Its parameter, state, phase and total time are jointly $C^2$
near every input. It satisfies
\begin{gather}
 t_{\rm next}>t_0\geq0,\qquad
 \iota_+(G)=\mathsf S\operatorname{proj}
               (\phi_{t_{\rm next}}\Xi_h(\rho,n_2,n_3)),
 \label{eq:common-shear-orbit}\\
 \frac1{96a}\leq g\leq\frac{128}a,\qquad
 \widehat u,\widehat w>0,\qquad
 \widehat u+\widehat w\leq\frac{512n_2n_3}{a^4},
 \label{eq:common-shear-amplitude}\\
 |\xi-F|\leq Ca^2,\qquad |\xi'-F'|\leq Ca,\qquad
 \frac1{4\sqrt3}\leq\xi'\leq C,
 \label{eq:common-shear-phase}\\
 g'<0,\qquad
 |\widehat u'|\leq\sqrt{\widehat u}\,|g'|,\qquad
 |\widehat w'|\leq\sqrt{\widehat w}\,|g'|.
 \label{eq:common-shear-cone}
\end{gather}
The constants and scale threshold are uniform in
$\varepsilon,n_2,n_3,\rho$, and $C$ is chosen before $P$.
\end{theorem}

\begin{proof}
If $n_3\leq a^P$, apply the positive shear return,
phase, amplitude and cone estimates of
Sections~\ref{sec:entrance-common-return}--\ref{sec:small-section-return-phase}
with $\ell=P>4$. Their radius band
$[1/(64a),64/a]$ is contained in the one stated here.
If $n_3>a^P$, the minimum condition gives $n_2\leq a^P$.
Use the delayed return estimates and
Proposition~\ref{prop:delayed-cutoff-independence}.
In both cases the maps are precisely those in
\eqref{eq:common-return-cutoff-maps}, on ordinary
neighborhoods. Thus the two descriptions agree wherever
their domains overlap, and the local regularity applies
also at the boundary between the two cases.

Take the maximum of the two phase constants and the
minimum of the scale thresholds. The first phase constant
depends only on $h$, and the delayed one depends on
$h,q,D$; neither depends on $P$. The orbit identity,
amplitude and cone estimates now hold uniformly.

To obtain the stated phase lower bound, compare once with
the original reference slope. Decrease $h_*$ if necessary
so that $h_*\leq1/16$. Proposition~\ref{prop:small-section-reference-slope}
gives $F'\geq1/(2\sqrt3)$ on the entire family.
Choose $a$ still smaller so that $Ca\leq1/(4\sqrt3)$.
Then
\[
 \xi'\geq F'-|\xi'-F'|
       \geq\frac1{2\sqrt3}-Ca\geq\frac1{4\sqrt3}.
\]
This final restriction changes no constant. The preceding
constructions give a positive initial radicand and a
finite total return time, so the orbit in
\eqref{eq:common-shear-orbit} is defined.
\end{proof}

The long waiting time has served to estimate one part of the
initial family. The resulting return, its smooth dependence on
the initial labels and its phase orientation are common to
both parts.

\subsection{Statistical graphs for either small weak wall}
\label{sec:small-section-common-statistics}

The common return has all the properties used to construct
statistical entrance graphs: a decreasing output radius, a
square-root tangent cone and a bound retaining the initial
weak-wall product. We apply the same explicit graph construction
to the enlarged label set. The uniform phase lower bound then
converts the statistical loss back to the original shear
coordinate with a single constant for both orderings.

Fix $h,q,D,P,a,\varepsilon$ under the thresholds of
Theorem~\ref{thm:common-shear-return}. Write
\begin{equation}
 \begin{split}
 I&=[a,2a],\qquad t_0=\frac q2\log(1/a),\\
 \Lambda_c&=\{\nu=(n_2,n_3):0<n_2,n_3\leq2\varepsilon a,
                         \ \min(n_2,n_3)\leq a^P\},\\
 G_\nu(\rho)&=G_{t_0}(n_2,n_3,\rho),\qquad
 \xi_\nu(\rho)=2/g_\nu(\rho),\qquad
 B_\nu=\frac{800n_2n_3}{a^4}.
 \end{split}
 \label{eq:common-statistical-family}
\end{equation}
In particular $\Lambda_c$ is a Borel subset of $\R^2$.

\begin{proposition}
\label{prop:common-statistical-preparation}
Given any $B_*>0$, a sufficiently small common scale threshold
gives, for every $\nu\in\Lambda_c$, an admissible graph
\[
 \Gamma_\nu(r)=(r,\widetilde u_\nu(r),\widetilde w_\nu(r))
\]
at amplitude $B_\nu$, with $0<B_\nu\leq B_*$.
Its wall functions are positive and $C^1$ on $\R$, and
\begin{gather}
 \widetilde u_\nu+\widetilde w_\nu\leq B_\nu,\qquad
 |\widetilde u_\nu'|\leq\sqrt{\widetilde u_\nu},\qquad
 |\widetilde w_\nu'|\leq\sqrt{\widetilde w_\nu},
 \label{eq:common-statistical-graph-bounds}\\
 \Gamma_\nu(g_\nu(\rho))=G_\nu(\rho),\qquad
 \widetilde u_\nu'(g_\nu(\rho))
      =\frac{\widehat u_\nu'(\rho)}{g_\nu'(\rho)},\qquad
 \widetilde w_\nu'(g_\nu(\rho))
      =\frac{\widehat w_\nu'(\rho)}{g_\nu'(\rho)}
 \quad(\rho\in I).
 \label{eq:common-statistical-graph-match}
\end{gather}
The state $G_\nu(\rho)$ is jointly Borel on $\Lambda_c\times I$,
and the four extended wall and wall-derivative functions are
jointly Borel on $\Lambda_c\times\R$. Moreover,
\begin{equation}
 0<\xi_\nu(\rho)<1,\qquad
 \xi_\nu'(\rho)\geq\frac1{4\sqrt3},\qquad
 \Gamma_\nu(2/\xi_\nu(\rho))=G_\nu(\rho).
 \label{eq:common-statistical-phase}
\end{equation}
\end{proposition}

\begin{proof}
For each label, $g_\nu'<0$ on $I$. Construct its inverse
on $[g_\nu(2a),g_\nu(a)]$ and the two radius graphs as in
\eqref{eq:shear-radius-graphs}. The $C^2$ return
gives the continuous one-sided endpoint derivatives in
\eqref{eq:shear-radius-graph-slopes}.
Dividing~\eqref{eq:common-shear-cone} by $|g_\nu'|$
gives the unit square-root slope bounds for these graphs.
Their sum is at most $512n_2n_3/a^4$.

Use the explicit extension of
Lemma~\ref{lem:positive-amplitude-extension} with $\theta=1$.
It preserves values and derivatives on the closed interval,
and its amplitude cost is $25/16$. Thus
\[
 \widetilde u_\nu+\widetilde w_\nu
   \leq\frac{25}{16}\frac{512n_2n_3}{a^4}=B_\nu.
\]
This proves the graph bounds and matching statements on
the same extended graphs used in
Section~\ref{sec:small-section-statistical-families}.

The measurability argument of
Proposition~\ref{prop:shear-extension-measurability} uses
only a Borel label domain, a jointly Borel return, a strictly
decreasing radius and positive $C^1$ wall graphs. All these
conditions hold here. In detail, joint ordinary regularity
makes the restricted map $G$ continuous, and
$(\nu,\rho)\mapsto(\nu,g_\nu(\rho))$ is an injective
Borel map between standard Borel spaces. Its inverse is
Borel on the varying radius intervals. The interior samples
and adjacent secants in~\eqref{eq:shear-interior-sampling-limits}
recover measurable endpoint values and slopes. Applying the
same explicit extension formulas proves joint measurability
of the four extended functions.

For the amplitude threshold, $2\varepsilon\leq1$ gives
$n_2,n_3\leq a$. At least one of them is at most
$a^P\leq a^4$ when $a\leq1$, since $P>6D+2>4$.
In either case,
\begin{equation*}
 n_2n_3\leq a^5,\qquad 0<B_\nu\leq800a.
\end{equation*}
Require $a\leq B_*/800$ and $a\leq1/384$.
The radius bound $g_\nu\geq1/(96a)$ then gives
$g_\nu\geq4$, hence $0<\xi_\nu<1$.
The lower slope follows from
Theorem~\ref{thm:common-shear-return}. Finally
$2/\xi_\nu=g_\nu$, so the value matching proves
the last identity in~\eqref{eq:common-statistical-phase}.
\end{proof}

Fix admissible $\eta,J,\sigma$ and the constants
$B_*,B_{\mathrm{cap}}$ of
Theorem~\ref{thm:era-graph-statistics}.
Use the same Borel statistical set
$\mathcal S_{\mathrm{stat}}$ throughout the enlarged family.
For $\nu\in\Lambda_c$ define
\begin{equation}
 \mathcal F_\nu
   =\{\rho\in I:(B_\nu,G_\nu(\rho))
                         \notin\mathcal S_{\mathrm{stat}}\}.
 \label{eq:common-statistical-failure}
\end{equation}

\begin{theorem}[Statistical entrances for both wall orderings]
\label{thm:common-shear-statistical-loss}
For sufficiently small $h>0$, every $q>3$, $D>4$,
$P>6D+2$, and all sufficiently small $a>0$, the following
holds uniformly for $0\leq\varepsilon\leq1/128$.
One has $0<B_\nu\leq B_*\leq B_{\mathrm{cap}}$ for
all $\nu\in\Lambda_c$, and the family
\[
 \{(\nu,\rho)\in\Lambda_c\times I:
                                      \rho\in\mathcal F_\nu\}
\]
is Borel. For every Borel $A\subset I$ and nonnegative
Borel weight $\omega\leq M$ on $A$, $M\geq0$,
\begin{equation}
 \int_{A\cap\mathcal F_\nu}\omega(\rho)\dd\rho
   \leq\min\left\{\int_A\omega(\rho)\dd\rho,
                    320\sqrt3\,M B_\nu^\sigma\right\}.
 \label{eq:common-statistical-weighted-loss}
\end{equation}
Outside $\mathcal F_\nu$, the selected era digits and
phases from the returned state $G_\nu(\rho)$
satisfy all six statistical limits of Theorem~\ref{thm:main}.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{prop:common-statistical-preparation}
with the chosen $B_*$. The graph $\Gamma_\nu$ is admissible
at $B_\nu$, and~\eqref{eq:common-statistical-phase}
verifies the phase and representation hypotheses of
Corollary~\ref{cor:radial-statistics} with
$c=1/(4\sqrt3)$. Its weighted bound is
\[
 \min\left\{\int_A\omega(\rho)\dd\rho,
                         \frac{80M}{c}B_\nu^\sigma\right\},
\]
which is~\eqref{eq:common-statistical-weighted-loss}.
The same corollary gives all six limits for the actual
state whenever $\rho\notin\mathcal F_\nu$.

The map $\nu\mapsto B_\nu$ is continuous, and $G$ is
jointly Borel. Hence the family of excluded sets is the
inverse image of $\mathcal S_{\mathrm{stat}}^c$ under
$(\nu,\rho)\mapsto(B_\nu,G_\nu(\rho))$. It is Borel,
as is each of its sections $\mathcal F_\nu$.
\end{proof}

Both orderings now contribute to the same statistical family.
The product $n_2n_3$ remains in the loss bound, and the
minimum with the original mass is retained for integration
over the weak-wall labels.

\subsection{Both shear signs and their physical frames}
\label{sec:small-section-signed-return}

Changing the sign of the initial shear exchanges the roles of
the two weak walls. The exact axis symmetry therefore transfers
the preceding construction to negative shear. Keeping track of
the frame is useful: the final reflection needed for positive
shear is already supplied by the initial axis exchange for
negative shear. Both families reach the same canonical core
chart at a positive time on their original normalized orbit.

For $\varsigma\in\{1,-1\}$ set
\begin{equation}
 x_\varsigma(\rho,n_2,n_3)=\Xi_h(\varsigma\rho,n_2,n_3),
 \qquad
 F_\varsigma(\rho)=\Phi_h(\varsigma\rho,n_2,n_3).
 \label{eq:signed-shear-initial-data}
\end{equation}
The axis exchange $\mathsf S$ of~\eqref{eq:axis-actions}
fixes $p,N_1$, reverses $s$, and exchanges $N_2,N_3$.
In projective coordinates it is
\[
 \mathsf S(M,U,V,W)=(-M,U,W,V).
\]
The curvature polynomial is symmetric in its last two
arguments. Thus the initial radicands agree and
\begin{equation}
 x_-(\rho,n_2,n_3)=\mathsf Sx_+(\rho,n_3,n_2),\qquad
 \phi_t x_-(\rho,n_2,n_3)
       =\mathsf S\phi_t x_+(\rho,n_3,n_2).
 \label{eq:signed-shear-flow-symmetry}
\end{equation}
The maximal time domains agree as well, by equivariance and
uniqueness of the normalized flow.

The same exchange preserves the reference phase as a function
of the full initial data. From
\eqref{eq:small-section-reference-phase},
\[
 3\Phi_h(s,n_2,n_3)^2
   =[A(h)s+K(h)(n_2-n_3)]^2+C(h)^2(n_2-n_3)^2.
\]
Both linear factors change sign when $(s,n_2,n_3)$ is
replaced by $(-s,n_3,n_2)$. Consequently
\begin{equation}
 \Phi_h(-\rho,n_2,n_3)=\Phi_h(\rho,n_3,n_2)
 \label{eq:signed-shear-reference-symmetry}
\end{equation}
as ordinary functions, so their $\rho$ derivatives agree.

For $\nu=(n_2,n_3)\in\Lambda_c$, define
\begin{equation}
 \nu^\varsigma=
 \begin{cases}
 (n_2,n_3),&\varsigma=1,\\
 (n_3,n_2),&\varsigma=-1.
 \end{cases}
 \qquad
 G^\varsigma_\nu(\rho)=G_{\nu^\varsigma}(\rho),\quad
 \xi^\varsigma_\nu=2/g^\varsigma_\nu.
 \label{eq:signed-shear-return}
\end{equation}
Let $t^\varsigma_\nu$ be the total return time
$t_{t_0}(\nu^\varsigma,\rho)$ from
\eqref{eq:common-return-cutoff-maps}.
The label set is invariant under the exchange, and
$B_{\nu^\varsigma}=B_\nu$.

\begin{proposition}[Entrances for both shear signs]
\label{prop:signed-shear-return}
Under the thresholds of Theorem~\ref{thm:common-shear-return},
each $x_\varsigma(\rho,n_2,n_3)$ lies in $\M$ and has
the positive-time entrance
\begin{equation}
 \iota_+(G^\varsigma_\nu(\rho))
   =\begin{cases}
      \mathsf S\operatorname{proj}
                    (\phi_{t^+_\nu}x_+),&\varsigma=1,\\
      \operatorname{proj}
                    (\phi_{t^-_\nu}x_-),&\varsigma=-1.
     \end{cases}
 \qquad t^\varsigma_\nu>t_0\geq0.
 \label{eq:signed-shear-orbit}
\end{equation}
The return parameters, state, phase and total time are jointly
$C^2$ in $(n_2,n_3,\rho)$ for each fixed sign. The radius,
amplitude and tangent bounds
\eqref{eq:common-shear-amplitude} and
\eqref{eq:common-shear-cone} hold for both signs. With the
original signed reference $F_\varsigma$, one also has
\begin{equation}
 |\xi^\varsigma_\nu-F_\varsigma|\leq Ca^2,\qquad
 |(\xi^\varsigma_\nu)'-F_\varsigma'|\leq Ca,\qquad
 \frac1{4\sqrt3}\leq(\xi^\varsigma_\nu)'\leq C.
 \label{eq:signed-shear-phase}
\end{equation}
All derivatives use the positive radial parameter $\rho$.
\end{proposition}

\begin{proof}
The case $\varsigma=1$ is
Theorem~\ref{thm:common-shear-return}. For
$\varsigma=-1$, apply that theorem to $(n_3,n_2)$.
The domain conditions and the product $n_2n_3$ are unchanged.
Its orbit identity, together with
\eqref{eq:signed-shear-flow-symmetry}, reads
\[
 \iota_+(G^-_\nu)
   =\mathsf S\operatorname{proj}
                   (\phi_{t^-_\nu}x_+(\rho,n_3,n_2))
   =\operatorname{proj}(\phi_{t^-_\nu}x_-).
\]
This proves the frame in~\eqref{eq:signed-shear-orbit}.
The positive radicand, the constraint and the three positive
walls put $x_-$ in $\M$, and the symmetry preserves the
time domain.

The label exchange is linear. Composing the jointly $C^2$
positive-shear maps with it gives the stated regularity.
It leaves $\rho$ unchanged, so the radius direction and
the two cone inequalities are transferred without a sign
change in the radial derivative. Finally the reference
identity~\eqref{eq:signed-shear-reference-symmetry}
transfers both phase errors and the slope bound, with the
same constant $C$.
\end{proof}

The statistical graphs and excluded sets have an equally simple
description. For each sign use
\begin{equation}
 \Gamma^\varsigma_\nu=\Gamma_{\nu^\varsigma},\qquad
 \mathcal F^\varsigma_\nu=\mathcal F_{\nu^\varsigma}.
 \label{eq:signed-shear-statistical-data}
\end{equation}
These are Borel families. Their amplitude is $B_\nu$, and
the weighted estimate~\eqref{eq:common-statistical-weighted-loss}
holds on each radial interval with the same coefficient.
This follows by applying
Theorem~\ref{thm:common-shear-statistical-loss} to
$\nu^\varsigma$.

For a radial parameter outside $\mathcal F^\varsigma_\nu$,
the returned state belongs to
$\mathcal S_{\mathrm{stat}}$ at amplitude $B_\nu$.
Equation~\eqref{eq:signed-shear-orbit} identifies its
normalized entrance with a positive-time state of the original
orbit, in frame $\mathsf S$ for positive shear and the identity
frame for negative shear. Corollary~\ref{cor:complete-eras-from-survivor}
therefore supplies successive complete eras on that orbit,
with all six statistical limits and entrance times tending
to infinity.

To integrate the radial estimates near vanishing weak walls,
it is convenient to use logarithmic labels
$\beta_i=-\log n_i$. On the open set where the radicand
is positive, define
\begin{equation}
 \mathcal X_h(s,\beta_2,\beta_3)
       =\Xi_h(s,e^{-\beta_2},e^{-\beta_3}).
 \label{eq:signed-logarithmic-chart}
\end{equation}
This is the same small section, with inverse coordinates
$(\Sigma_-,-\log N_2,-\log N_3)$. In particular
\begin{equation}
 \mathcal X_h(\varsigma\rho,-\log n_2,-\log n_3)
       =x_\varsigma(\rho,n_2,n_3).
 \label{eq:signed-logarithmic-arrival}
\end{equation}
The axis exchange acts on this section by
\begin{equation}
 \mathsf s(s,\beta_2,\beta_3)=(-s,\beta_3,\beta_2),
 \qquad \mathcal X_h\circ\mathsf s
                         =\mathsf S\circ\mathcal X_h.
 \label{eq:signed-logarithmic-reflection}
\end{equation}
These identities follow directly from the chart formulas and
$e^{\log n_i}=n_i$. They express both shear signs in one
section chart while retaining the physical frame of each
statistical entrance.

The entrance construction now covers both shear signs and both
weak-wall orderings under the stated selection bounds. In every
case the excluded parameter measure retains the small wall product.
This is the information needed to integrate the estimate over wall
labels and obtain finite section flux.

\section{Section flux and capture}
\label{sec:flux-and-capture}

The statistical construction leaves an excluded set of finite section
flux. We choose a density for which every positive-time return strictly
increases flux. The recurrent points that stay excluded forever form
a set of finite flux, mapped injectively into itself by the first
return. Strict expansion forces this set to be null. This argument
gives the capture theorem below. We establish its ingredients first
in the region where shear dominates the weak walls.

\subsection{Flux through the small section}
\label{sec:small-section-flux}

The statistical estimate on a shear interval must now be integrated
over the two weak walls. To compare repeated crossings we use
a weighted flux of the normalized flow through the section. In logarithmic wall
coordinates its density stays uniformly comparable to Lebesgue
measure near the Taub point. This leaves two logarithmic factors
to be paid for by the product in the statistical loss estimate.

For $x=(p,s,N_1,N_2,N_3)$, write the constraint as
\[
 \mathcal C(x)=p^2+s^2+Q(N_1,N_2,N_3).
\]
For positive walls put
\begin{equation}
 H(x)=(N_1N_2N_3)^{2/3},\qquad
 \mathcal W(x)=N_1N_2N_3(1+4H(x)).
 \label{eq:section-volume-weight}
\end{equation}
Let $\mathcal V$ be the standard volume form on $\R^5$.
On $\mathcal C=1$ define the four-form
\begin{equation}
 \Omega_x(v_1,v_2,v_3,v_4)
   =\frac{\mathcal V(x/2,v_1,v_2,v_3,v_4)}{\mathcal W(x)},
 \qquad v_i\in\ker d\mathcal C_x.
 \label{eq:constraint-volume-form}
\end{equation}
The quadratic constraint gives $d\mathcal C_x(x/2)=1$.
Thus $x/2$ can be replaced by any vector $X$ satisfying
$d\mathcal C_x(X)=1$: the difference is tangent, and five
vectors in the four-dimensional tangent space have zero
determinant. Contracting $\Omega$ with the normalized vector
field $F$ defines the section flux
$\omega_x(v_1,v_2,v_3)=\Omega_x(F(x),v_1,v_2,v_3)$.

Use the logarithmic chart $\mathcal X_h$ from
\eqref{eq:signed-logarithmic-chart}, on its open domain
\[
 \mathcal D_h=\{(s,\beta_2,\beta_3):
       1-s^2-Q(h,e^{-\beta_2},e^{-\beta_3})>0\}.
\]
Here $p=-\sqrt{1-s^2-Q(h,e^{-\beta_2},e^{-\beta_3})}<0$.
Define
\begin{equation}
 w_h(s,\beta_2,\beta_3)
   =\frac{p^2+s^2-2p}
          {2|p|\,[1+4(he^{-\beta_2-\beta_3})^{2/3}]},
 \qquad
 d\mu_h=\ind_{\mathcal D_h}w_h\dd s\dd\beta_2\dd\beta_3.
 \label{eq:physical-section-measure}
\end{equation}
This is a positive continuous density on $\mathcal D_h$.

\begin{proposition}
\label{prop:physical-section-density}
For $h>0$, the pullback of the signed flux to this chart is
\begin{equation}
 \mathcal X_h^*\omega
        =-w_h\,ds\wedge d\beta_2\wedge d\beta_3.
 \label{eq:physical-section-signed-flux}
\end{equation}
Consequently $\mu_h$ is its absolute flux measure and has
the same null sets as Lebesgue measure restricted to
$\mathcal D_h$.
\end{proposition}

\begin{proof}
Take $X=(2p)^{-1}\partial_p$ as the normalized transverse
vector in~\eqref{eq:constraint-volume-form}. If
$n_i=e^{-\beta_i}$, the three chart tangent vectors have
the form
\[
 (*,1,0,0,0),\qquad (*,0,0,-n_2,0),\qquad
 (*,0,0,0,-n_3).
\]
The determinant with columns $X,F$ and these vectors is
$-F_{N_1}n_2n_3/(2p)$. By~\eqref{eq:normalized-flow},
$F_{N_1}=(-p^2-s^2+2p)h$. Dividing by
$\mathcal W=hn_2n_3(1+4H)$ gives $-w_h$, proving
\eqref{eq:physical-section-signed-flux}. The numerator
$p^2+s^2-2p$ and both denominator factors are strictly
positive on $\mathcal D_h$. Integrating this positive
density proves equivalence of the null sets.
\end{proof}

For use on a radial slice, abbreviate
\begin{equation}
 w_h(\rho;n_2,n_3)=w_h(\rho,-\log n_2,-\log n_3),
 \qquad
 \mu_{h,n_2,n_3}(A)=\int_A w_h(\rho;n_2,n_3)\dd\rho.
 \label{eq:radial-section-flux}
\end{equation}

\begin{lemma}
\label{lem:small-section-flux-bounds}
Suppose $0<h\leq1/8$, $0<a\leq h/8$,
$0\leq\varepsilon\leq1/64$, and
$0<n_2,n_3\leq2\varepsilon a$. Then for
$\rho\in[a,2a]$ the chart radicand is positive and
\begin{equation}
 \frac12\leq w_h(\rho;n_2,n_3)\leq3.
 \label{eq:small-section-flux-bounds}
\end{equation}
In particular $\mu_{h,n_2,n_3}(A)\leq3a$ for every
measurable $A\subset[a,2a]$.
\end{lemma}

\begin{proof}
We have $n_i\leq h/8$, $|\rho|\leq1/8$ and
$h+n_2+n_3\leq5h/4$. Since
$|Q(h,n_2,n_3)|\leq(h+n_2+n_3)^2$, the radicand
is at least $983/1024$. On its negative square-root branch,
\[
 p\leq-15/16,\qquad p^2+\rho^2\leq2.
\]
The uncorrected density is therefore
\[
 \frac{p^2+\rho^2-2p}{2|p|}
       =1+\frac{p^2+\rho^2}{2|p|}\in[1,3].
\]
Also $0\leq(hn_2n_3)^{2/3}\leq h^2\leq1/64$.
Dividing by $1+4(hn_2n_3)^{2/3}$ proves
\eqref{eq:small-section-flux-bounds}. The interval has
length $a$, which gives the last assertion.
\end{proof}

The reflection $\mathsf s(s,\beta_2,\beta_3)
=(-s,\beta_3,\beta_2)$ preserves $\mathcal D_h$ and
$w_h$. Its determinant is $1$: reversing the shear and
exchanging the two wall coordinates each contributes a
minus sign. The change of variables formula consequently gives
\begin{equation}
 \mu_h(\mathsf s E)=\mu_h(E),\qquad
 \mu_h(E\cup\mathsf s E)\leq2\mu_h(E)
 \label{eq:section-reflection-measure}
\end{equation}
for every Borel set $E$. The domain restriction in
\eqref{eq:physical-section-measure} is preserved as well.

The scale in the weak walls disappears from the logarithmic
Jacobian. For $a>0$ define
\begin{equation}
 L_a(\rho,x,y)=(\rho,-\log(ax),-\log(ay)),
 \qquad x,y>0.
 \label{eq:scaled-logarithmic-chart}
\end{equation}
This map is smooth and injective, with derivative
$\operatorname{diag}(1,-1/x,-1/y)$ and determinant
$1/(xy)$.

Let $\Lambda\subset(0,a)^2$ be Borel and let
$\mathcal F_\nu\subset[a,2a]$ have a jointly Borel
membership relation on $\Lambda\times[a,2a]$.
The corresponding set on the logarithmic section is
\begin{equation}
 E=\{(\rho,-\log n_2,-\log n_3):
                \nu=(n_2,n_3)\in\Lambda,
                \ \rho\in\mathcal F_\nu\}.
 \label{eq:logarithmic-radial-family}
\end{equation}
Assume its chart radicand is positive. Then $E$ is Borel
and
\begin{equation}
 \mu_h(E)
   =\int_0^1\!\int_0^1
      \ind_{\Lambda}(ax,ay)
      \frac{\mu_{h,ax,ay}(\mathcal F_{(ax,ay)})}{xy}
           \dd y\dd x.
 \label{eq:logarithmic-radial-flux}
\end{equation}
The integrand is taken to be zero outside the selected label set.

Indeed, the set
\[
 A=\{(\rho,x,y):0<x,y<1,\ (ax,ay)\in\Lambda,
                                  \rho\in\mathcal F_{(ax,ay)}\}
\]
is Borel, and $E=L_a(A)$. A continuous injective map on
this standard Borel domain has Borel image. Applying the
Jacobian formula to $L_a$ gives the integral over $A$ with
density $w_h(\rho;ax,ay)/(xy)$. Tonelli's theorem, with
the radial coordinate integrated first, gives
\eqref{eq:logarithmic-radial-flux}. All integrands are
nonnegative, so this identity requires no prior finiteness
assumption. Finiteness will follow from retaining the
minimum in the radial statistical estimate.

\subsection{Finite flux of the excluded set}
\label{sec:small-section-finite-failure}

There are two bounds for the excluded part of a radial interval:
its total length and the statistical bound proportional to
$(n_2n_3)^\sigma$. Their minimum is integrable against the
logarithmic wall measure. We first compute this integral,
then apply it to the common statistical family and sum over
all sufficiently small shear scales.

\begin{lemma}
\label{lem:clipped-logarithmic-integral}
For $\ell,b,\sigma>0$, put $z=\max\{\log(b/\ell),0\}$.
Then
\begin{align}
 \int_0^1\frac{\min\{\ell,bx^\sigma\}}x\dd x
    &=\frac{\min\{\ell,b\}}\sigma(1+z),
 \label{eq:clipped-logarithmic-one}\\
 \int_0^1\!\int_0^1
        \frac{\min\{\ell,b(xy)^\sigma\}}{xy}\dd y\dd x
    &=\frac{\min\{\ell,b\}}{\sigma^2}
                       \left(1+z+\frac{z^2}2\right).
 \label{eq:clipped-logarithmic-two}
\end{align}
\end{lemma}

\begin{proof}
The integrands are nonnegative. In one variable they are
bounded above by $bx^{\sigma-1}$, which is integrable at
zero. If $b\leq\ell$, clipping never occurs, and direct
power integration proves both formulas.

Suppose $b>\ell$, and set $c=(\ell/b)^{1/\sigma}\in(0,1)$.
For the first formula split at $c$. The integrand equals
$bx^{\sigma-1}$ below $c$ and $\ell/x$ above it. Hence
the integral is $\ell/\sigma+\ell\log(1/c)$, giving
\eqref{eq:clipped-logarithmic-one}.

For the second formula, integrate first in $y$ and divide
by $x$. The resulting function is
\[
 \begin{cases}
  (b/\sigma)x^{\sigma-1},&0<x<c,\\
  (\ell/\sigma-\ell\log c+\ell\log x)/x,&c<x<1.
 \end{cases}
\]
The first part has integral $\ell/\sigma^2$; the second
has integral $-(\ell/\sigma)\log c
+(\ell/2)(\log c)^2$. Each is finite. Substituting
$\log c=-z/\sigma$ proves~\eqref{eq:clipped-logarithmic-two}.
\end{proof}

For $K\geq1$ and $\sigma>0$ define
\begin{equation}
 \begin{split}
 \mathcal L(a;K,\sigma)
   &=\int_0^1\!\int_0^1
       \frac{\min\{a,Ka^{-2\sigma}(xy)^\sigma\}}{xy}
          \dd y\dd x,\\
 C_{\log}(K,\sigma)
   &=\frac{1+k+k^2/2}{\sigma^2},\qquad
       k=\log K+1+2\sigma.
 \end{split}
 \label{eq:logarithmic-layer-cost}
\end{equation}
For $0<a\leq1$, the preceding lemma gives
\begin{equation}
 \mathcal L(a;K,\sigma)
       \leq C_{\log}(K,\sigma)\,
                         a(1+|\log a|)^2.
 \label{eq:logarithmic-layer-bound}
\end{equation}
To see the uniform constant, write $L=1+|\log a|\geq1$.
The logarithm in~\eqref{eq:clipped-logarithmic-two} is
\[
 z=\log K+(1+2\sigma)|\log a|\leq kL.
\]
It follows that $1+z+z^2/2\leq(1+k+k^2/2)L^2$,
which proves~\eqref{eq:logarithmic-layer-bound}.

Use the common label set $\Lambda_c$, amplitude $B_\nu$
and excluded set $\mathcal F_\nu$ from
Section~\ref{sec:small-section-common-statistics}. Make
their dependence on the scale explicit by setting
\begin{equation}
 \begin{split}
 E_a^+&=\{(\rho,-\log n_2,-\log n_3):
               \nu\in\Lambda_c,\ \rho\in\mathcal F_\nu\},\\
 E_a&=E_a^+\cup\mathsf s E_a^+,\qquad
 K_\sigma=640\sqrt3\,800^\sigma.
 \end{split}
 \label{eq:statistical-failure-section}
\end{equation}
Here the return defining $\mathcal F_\nu$ uses the
fixed time $t_0=(q/2)\log(1/a)$. In particular both signs
use the same statistical cap and the same set
$\mathcal S_{\mathrm{stat}}$.

\begin{theorem}[Finite flux on a shear layer]
\label{thm:finite-failure-layer}
Fix admissible statistical parameters $\eta,J,\sigma$
and their cap as in Theorem~\ref{thm:common-shear-statistical-loss}.
There is $h_*>0$ such that, for $0<h\leq h_*$,
$q>3$, $D>4$ and $P>6D+2$, all sufficiently small
$a>0$ have the following properties, uniformly for
$0\leq\varepsilon\leq1/128$. The sets $E_a^+$ and
$E_a$ are Borel and
\begin{align}
 \mu_h(E_a^+)&\leq
       3C_{\log}(K_\sigma,\sigma)a(1+|\log a|)^2,
 \label{eq:positive-failure-flux}\\
 \mu_h(E_a)&\leq
       6C_{\log}(K_\sigma,\sigma)a(1+|\log a|)^2<\infty.
 \label{eq:signed-failure-flux}
\end{align}
For $\nu\in\Lambda_c$, $\rho\in[a,2a]$ and
$\varsigma\in\{1,-1\}$, if
\begin{equation}
 (\varsigma\rho,-\log n_2,-\log n_3)\notin E_a,
 \label{eq:signed-failure-exclusion}
\end{equation}
then the original orbit through $x_\varsigma(\rho,n_2,n_3)$
has successive complete eras satisfying all six statistical
limits of Theorem~\ref{thm:main}, with entrance times
tending to infinity.
\end{theorem}

\begin{proof}
Decrease $h_*$ to at most $1/8$, and the scale threshold
so that $a\leq\min\{h/8,1\}$. All labels satisfy
$0<n_i<a$, and Lemma~\ref{lem:small-section-flux-bounds}
places the entire family inside $\mathcal D_h$.
The joint Borel property from
Theorem~\ref{thm:common-shear-statistical-loss} and
\eqref{eq:logarithmic-radial-family} show that $E_a^+$
is Borel. Its reflection and their union are Borel too.

On each radial interval use
\eqref{eq:common-statistical-weighted-loss} with the
actual density $w_h\leq3$. Together with the total
mass bound $3a$, this gives
\begin{equation*}
 \mu_{h,n_2,n_3}(\mathcal F_\nu)
       \leq3\min\{a,640\sqrt3\,B_\nu^\sigma\}.
\end{equation*}
Under $n_2=ax$, $n_3=ay$, the amplitude bound becomes
\[
 B_{(ax,ay)}=800a^{-2}xy,\qquad
 640\sqrt3\,B_{(ax,ay)}^\sigma
            =K_\sigma a^{-2\sigma}(xy)^\sigma.
\]
Insert this in~\eqref{eq:logarithmic-radial-flux}, and
enlarge the nonnegative integral from the selected labels
to the whole unit square. The result is
$\mu_h(E_a^+)\leq3\mathcal L(a;K_\sigma,\sigma)$.
Since $K_\sigma\geq1$, inequality
\eqref{eq:logarithmic-layer-bound} proves
\eqref{eq:positive-failure-flux}. Reflection invariance
\eqref{eq:section-reflection-measure} proves
\eqref{eq:signed-failure-flux}.

For positive shear, exclusion from $E_a$ implies
$\rho\notin\mathcal F_\nu$. For negative shear it
implies $\rho\notin\mathcal F_{(n_3,n_2)}$, since
\[
 \mathsf s(\rho,-\log n_3,-\log n_2)
           =(-\rho,-\log n_2,-\log n_3).
\]
These are exactly the two excluded sets in
\eqref{eq:signed-shear-statistical-data}. The actual
entrance and complete-era conclusions of
Section~\ref{sec:small-section-signed-return} apply.
\end{proof}

For $0<d\leq1$ let $a_j=d\,2^{-(j+1)}$, $j\geq0$.
The elementary geometric moments
\[
 \sum_{j\geq0}2^{-(j+1)}=1,\qquad
 \sum_{j\geq0}(j+1)2^{-(j+1)}=2,\qquad
 \sum_{j\geq0}(j+1)^2 2^{-(j+1)}=6
\]
give
\begin{equation}
 \begin{split}
 \sum_{j\geq0}a_j(1+|\log a_j|)^2
  &=d\big[(1-\log d)^2+4(1-\log d)\log2
                                      +6(\log2)^2\big]\\
  &\leq11d(1+|\log d|)^2.
 \end{split}
 \label{eq:dyadic-logarithmic-sum}
\end{equation}
For the inequality use $0<\log2\leq1\leq1-\log d$.

\begin{corollary}
\label{cor:dyadic-statistical-failure}
Under the choices of Theorem~\ref{thm:finite-failure-layer},
take $d>0$ below its scale threshold and $d\leq1$.
For fixed $\varepsilon\in[0,1/128]$, form each $E_{a_j}$
with its own cutoff $(q/2)\log(1/a_j)$ and set
$E_d=\bigcup_{j\geq0}E_{a_j}$. Then $E_d$ is Borel and
\begin{equation}
 \mu_h(E_d)\leq\sum_{j\geq0}\mu_h(E_{a_j})
   \leq66C_{\log}(K_\sigma,\sigma)
                    d(1+|\log d|)^2<\infty.
 \label{eq:dyadic-statistical-failure-flux}
\end{equation}
Every selected initial point from any of these layers
outside $E_d$ has the complete-era statistics stated in
Theorem~\ref{thm:finite-failure-layer}.
\end{corollary}

\begin{proof}
Each $a_j$ lies below the common scale threshold.
Countable subadditivity,~\eqref{eq:signed-failure-flux}
and~\eqref{eq:dyadic-logarithmic-sum} prove the flux bound.
A point outside the union is outside its own layer's
excluded set, so the last assertion follows from the
one-layer theorem.
\end{proof}

The two logarithmic wall directions thus leave a finite
total excluded flux after summation over the shear scales.
The next task is dynamical: a positive-measure family that
continues to cross the small section cannot remain confined
to a finite-flux excluded set under strictly expanding returns.

\subsection{Strict expansion of the weighted volume}
\label{sec:strict-volume-expansion}

Expanding section measures provide a useful route to
almost-everywhere statements in homogeneous cosmology~\cite{Brehm}.
For the present argument the expansion must remain strict even
where the curvature polynomial $Q$ is negative. The factor
$1+4H$ in~\eqref{eq:section-volume-weight} achieves this
through a sharp algebraic lower bound for $Q$.

\begin{lemma}
\label{lem:curvature-product-lower-bound}
For $a,b,c>0$,
\begin{equation}
 Q(a,b,c)\geq-3(abc)^{2/3}.
 \label{eq:curvature-product-lower-bound}
\end{equation}
Consequently, on $\M$ the function
\begin{equation}
 \mathcal D(x)=\frac{2[Q(x)+4H(x)]}{1+4H(x)}
       \geq\frac{2H(x)}{1+4H(x)}>0
 \label{eq:positive-corrected-divergence}
\end{equation}
is continuous and strictly positive.
\end{lemma}

\begin{proof}
By symmetry assume $a\geq b\geq c>0$, and put
$r=(abc)^{1/3}$. The identity
\[
 (a+b+c)^3-27abc
  =9c\big[(a-b)^2+(a-b)(b-c)+(b-c)^2\big]
       +(a+b-2c)^3
\]
gives $a+b+c\geq3r$. A second identity is
\begin{equation*}
 \begin{split}
 (a+b+c)(Q+3r^2)
    &=(a-b)^2(a+b-c)+c(a-c)(b-c)\\
    &\quad+3r^2(a+b+c-3r).
 \end{split}
\end{equation*}
Every term on the right is nonnegative. Dividing by
$a+b+c>0$ proves~\eqref{eq:curvature-product-lower-bound}.
Apply this with $a,b,c=N_1,N_2,N_3$ and $r^2=H$.
The denominator in~\eqref{eq:positive-corrected-divergence}
is positive, and $Q+4H\geq H>0$.
\end{proof}

Let $F$ denote the polynomial vector field in
\eqref{eq:normalized-flow}. Its divergence in the five
original coordinates is
\begin{equation}
 \operatorname{div}F=2Q-3S^2,
 \qquad S^2=p^2+s^2.
 \label{eq:ambient-flow-divergence}
\end{equation}
Indeed, the first two diagonal derivatives are $Q,Q$,
and the last three are the three wall rates, whose sum
is $-3S^2$. Along a positive-wall solution,
\begin{equation}
 (N_1N_2N_3)'=-3S^2N_1N_2N_3,\qquad H'=-2S^2H.
 \label{eq:volume-weight-evolution}
\end{equation}
Hence the weight $\mathcal W=N_1N_2N_3(1+4H)$ satisfies
\[
 \frac{\mathcal W'}{\mathcal W}
        =-3S^2-\frac{8S^2H}{1+4H}.
\]
Using $S^2+Q=1$ yields the exact cancellation
\begin{equation}
 \operatorname{div}F-\frac{\mathcal W'}{\mathcal W}
       =2Q+\frac{8S^2H}{1+4H}
       =\mathcal D.
 \label{eq:weighted-divergence-identity}
\end{equation}

For $x\in\M$ and $t\in I(x)$ write
$P_t=D\phi_t(x)$, with derivative taken in the five
original initial coordinates. Set
\begin{equation}
 J(x,t)=\frac{\mathcal W(x)}{\mathcal W(\phi_t x)}
                                      \det P_t.
 \label{eq:weighted-flow-jacobian}
\end{equation}

\begin{proposition}
\label{prop:weighted-flow-expansion}
The multiplier in~\eqref{eq:weighted-flow-jacobian} is
\begin{equation}
 J(x,t)=\exp\left(\int_0^t\mathcal D(\phi_u x)\dd u\right).
 \label{eq:weighted-flow-exponential}
\end{equation}
For every positive time $t$, $J(x,t)>1$. On tangent
vectors to the constraint, the four-form $\Omega$ and
the flux form $\omega$ of Section~\ref{sec:small-section-flux}
obey
\begin{align}
 \Omega_{\phi_t x}(P_tv_1,\ldots,P_tv_4)
       &=J(x,t)\Omega_x(v_1,\ldots,v_4),
 \label{eq:constraint-volume-transport}\\
 \omega_{\phi_t x}(P_tv_1,P_tv_2,P_tv_3)
       &=J(x,t)\omega_x(v_1,v_2,v_3).
 \label{eq:section-flux-transport}
\end{align}
\end{proposition}

\begin{proof}
The ordinary flow differential satisfies
$P_t'=DF(\phi_t x)P_t$ and $P_0=\mathrm{Id}$.
Differentiating the determinant by row multilinearity
gives
\[
 (\det P_t)'=\operatorname{tr}(DF(\phi_t x))\det P_t.
\]
In this calculation, replacing a row by any other row
makes its determinant zero; only the diagonal entries of
$DF$ contribute. Thus the identity also holds without
assuming the matrix is invertible. Differentiating
\eqref{eq:weighted-flow-jacobian} and using
\eqref{eq:weighted-divergence-identity} gives
$J'=\mathcal D(\phi_t x)J$, $J(x,0)=1$.
The scalar integrating factor proves
\eqref{eq:weighted-flow-exponential}. On every compact
positive-time interval the integrand is continuous and
positive, so its integral is strictly positive.

To restrict this multiplier to the constraint, differentiate
the ordinary flow identity $\mathcal C\circ\phi_t=\mathcal C$.
It gives
\[
 d\mathcal C_{\phi_t x}P_t=d\mathcal C_x.
\]
In particular $P_t(x/2)$ is a normalized transverse vector
at $\phi_t x$, and $P_tv_i$ are tangent there. Use this
transverse vector in~\eqref{eq:constraint-volume-form}.
Multilinearity of the ambient determinant gives
\[
 \begin{split}
 \Omega_{\phi_t x}(P_tv_1,\ldots,P_tv_4)
  &=\frac{\det P_t}{\mathcal W(\phi_t x)}
                       \mathcal V(x/2,v_1,\ldots,v_4)\\
  &=J(x,t)\Omega_x(v_1,\ldots,v_4).
 \end{split}
\]
Finally, differentiating the flow identity in its time
shift gives $P_tF(x)=F(\phi_t x)$.
Insert $F(x)$ as the first tangent vector to obtain
\eqref{eq:section-flux-transport}.
\end{proof}

The strict inequality is pointwise in the initial state
and travel time. It will suffice for capture, even when
the multipliers approach one along a sequence of crossings.

\subsection{Flux transported by actual arrivals}
\label{sec:arrival-flux-transport}

An arrival time varies with the initial point. Its derivative
adds a vector in the flow direction to the derivative of the
fixed-time map. In the flux determinant this vector repeats
the direction already contracted into the volume form, so
its contribution vanishes. This observation transfers the
multiplier of the preceding subsection to actual crossings.

Let $\tau$ be $C^1$ near $x\in\M$, and suppose
$\tau(x)\in I(x)$. On a smaller neighborhood the arrival
map $A(y)=\phi_{\tau(y)}y$ is defined. The chain rule gives
\begin{equation}
 DA(x)v=D\phi_{\tau(x)}(x)v
                   +d\tau_x(v)F(A(x)).
 \label{eq:moving-arrival-differential}
\end{equation}
The identity $\mathcal C\circ A=\mathcal C$ shows that
$DA(x)$ preserves constraint tangent spaces. For tangent
vectors $v_1,v_2,v_3$,
\begin{equation}
 \omega_{A(x)}(DA(x)v_1,DA(x)v_2,DA(x)v_3)
       =J(x,\tau(x))\omega_x(v_1,v_2,v_3).
 \label{eq:moving-arrival-flux}
\end{equation}
Indeed, after inserting~\eqref{eq:moving-arrival-differential},
every term containing an added $F(A(x))$ vanishes by
alternation. The remaining term is
\eqref{eq:section-flux-transport}.

Suppose an arrival between the charts $\mathcal X_h$ and
$\mathcal X_k$ has coordinate map $R$, so that on an open
neighborhood of $y\in\mathcal D_h$,
\begin{equation}
 \mathcal X_k(R(v))
       =\phi_{\tau(\mathcal X_h(v))}\mathcal X_h(v),
 \qquad R(v)\in\mathcal D_k.
 \label{eq:arrival-chart-identity}
\end{equation}
Assume $h,k>0$ and $R$ is $C^1$. Applying
\eqref{eq:moving-arrival-flux} to the three chart tangent
vectors and using~\eqref{eq:physical-section-signed-flux}
gives
\begin{equation}
 w_k(R(y))|\det DR(y)|
    =J(\mathcal X_h(y),\tau(\mathcal X_h(y)))w_h(y).
 \label{eq:arrival-coordinate-jacobian}
\end{equation}
All factors on the right are positive. Thus $\det DR(y)\ne0$,
and the weighted coordinate Jacobian
\begin{equation}
 j(y)=\frac{w_k(R(y))|\det DR(y)|}{w_h(y)}
       =\exp\left(\int_0^{\tau(\mathcal X_h(y))}
                      \mathcal D(\phi_u\mathcal X_h(y))\dd u\right)
 \label{eq:arrival-weighted-jacobian}
\end{equation}
is strictly greater than one whenever the arrival time is positive.

\begin{proposition}
\label{prop:local-arrival-measure}
Let $h,k>0$, $y\in\mathcal D_h$ and $t\in I(\mathcal X_h(y))$.
Suppose the orbit at time $t$ satisfies $N_1=k$ and $p<0$.
There are an open neighborhood $U\subset\mathcal D_h$
of $y$, a $C^1$ arrival-time function $\tau$ near
$\mathcal X_h(y)$, and a $C^1$ injective map
$R:U\to\mathcal D_k$ such that
$\tau(\mathcal X_h(y))=t$ and
\eqref{eq:arrival-chart-identity} holds on $U$.
In a neighborhood of $(y,t)$ in the space of initial
coordinates and time, the equation $N_1(\phi_u\mathcal X_h(v))=k$
is equivalent to $u=\tau(\mathcal X_h(v))$.

The function $j$ in~\eqref{eq:arrival-weighted-jacobian}
is positive and continuous on $U$. For every Borel
$A\subset U$, the image $R(A)$ is Borel and
\begin{equation}
 \mu_k(R(A))=\int_A j(y)\dd\mu_h(y).
 \label{eq:local-arrival-change-of-variables}
\end{equation}
In particular $\mu_k(R(A))=0$ if and only if $\mu_h(A)=0$.
If $t>0$, $U$ can be chosen so that all arrival times
are positive, and then
\begin{equation}
 0<\mu_h(A)<\infty
       \quad\Longrightarrow\quad
       \mu_h(A)<\mu_k(R(A)).
 \label{eq:local-arrival-strict-expansion}
\end{equation}
\end{proposition}

\begin{proof}
At the given crossing,
\[
 \frac d{du}N_1(\phi_u\mathcal X_h(y))\bigg|_{u=t}
        =(-p^2-s^2+2p)k<0.
\]
The implicit function theorem applied to $N_1(\phi_u x)-k$
therefore provides a $C^1$ function $u=\tau(x)$ and the
stated local uniqueness in initial state and time. Positivity
of the walls and the constraint persist along the physical
flow. At the endpoint, $p<0$ persists by continuity.
The inverse logarithmic coordinates consequently give a
$C^1$ map $R$ satisfying~\eqref{eq:arrival-chart-identity}
on a neighborhood of $y$.

Equation~\eqref{eq:arrival-coordinate-jacobian} makes its
derivative invertible. The inverse function theorem supplies
a smaller open neighborhood on which $R$ is injective.
Restrict further to retain the domain, endpoint and event
properties. If $t>0$, continuity of
$\tau\circ\mathcal X_h$ also retains positive arrival times.

The quotient defining $j$ is continuous on this neighborhood,
because $R$ is $C^1$ and $w_h,w_k$ are positive continuous
densities on their respective chart domains. A Borel subset
of $U$ has Borel image under the continuous injective map
$R$. The change of variables formula gives
\[
 \begin{split}
 \mu_k(R(A))
   &=\int_A w_k(R(y))|\det DR(y)|\dd y\\
   &=\int_A j(y)w_h(y)\dd y
    =\int_A j(y)\dd\mu_h(y).
 \end{split}
\]
The positivity of $j$ proves equivalence of the null sets.
For positive-time arrivals, $j>1$ throughout $U$.
If $0<\mu_h(A)<\infty$, strict monotonicity of the
nonnegative integral gives
$\int_Aj\dd\mu_h>\int_A1\dd\mu_h=\mu_h(A)$.
\end{proof}

This result concerns any transverse arrival on the negative
$p$ branch. To select the first visit to a prescribed Borel
part of that section, we next organize these local maps into
a countable family and use the order of their actual times.

\subsection{First returns to Borel parts of a section}
\label{sec:measurable-first-returns}

The regions selected by statistical estimates are Borel.
We construct their first-arrival maps from the local crossings just proved.
Local finiteness of transverse crossings guarantees that
the earliest admissible time is attained; a countable
collection of smooth arrivals then gives its measurability.

Let $h,k>0$, let $B\subset\mathcal D_k$, and assume
that for some $\epsilon>0$,
\begin{equation}
 p(\mathcal X_k(z))\leq-\epsilon\qquad(z\in B).
 \label{eq:section-target-transversality}
\end{equation}
For $y\in\mathcal D_h$ and $I\subset[0,\infty)$ define
the set of admissible hitting times
\begin{equation}
 \mathcal H_{B,I}(y)
   =\{t\in I:N_1(\phi_t\mathcal X_h(y))=k,
       \ p(\phi_t\mathcal X_h(y))<0,
       \ \mathcal X_k^{-1}(\phi_t\mathcal X_h(y))\in B\}.
 \label{eq:section-hitting-times}
\end{equation}
The inverse chart in this expression is used at the stated
negative-$p$ crossing, where it is defined.

\begin{lemma}
\label{lem:finite-section-crossings}
For every $T\geq0$, the set
$\mathcal H_{B,I}(y)\cap[0,T]$ is finite.
Every nonempty $\mathcal H_{B,I}(y)$ therefore has a least element.
\end{lemma}

\begin{proof}
Forward existence gives a smooth orbit on $[0,T]$.
The larger set
\[
 K=\{t\in[0,T]:N_1(\phi_t\mathcal X_h(y))=k,
                         \ p(\phi_t\mathcal X_h(y))\leq-\epsilon\}
\]
is compact. At each of its points the derivative of
$N_1$ is at most $-2\epsilon k<0$. The derivative as
a limit of secants makes each such crossing isolated in
$K$. A compact discrete subset of $\R$ is finite, and
$\mathcal H_{B,I}(y)\cap[0,T]\subset K$.

Choose one admissible time $T$. The finite nonempty set
$\mathcal H_{B,I}(y)\cap[0,T]$ has a minimum. Every other
admissible time is larger than $T$, so this is the minimum
of the whole hitting set.
\end{proof}

Consider all pairs $(y,t)$ with $y\in\mathcal D_h$,
$t\in I(\mathcal X_h(y))$, and endpoint $N_1=k$, $p<0$.
Proposition~\ref{prop:local-arrival-measure} gives each
pair an open neighborhood in $\R^3\times\R$ on which
the crossing time is described by one smooth arrival.
Second countability provides a countable subcover of this
crossing relation. Write the corresponding local arrivals
as
\begin{equation}
 U_n,\qquad t_n(y)=\tau_n(\mathcal X_h(y)),\qquad R_n(y),
 \qquad n\geq0.
 \label{eq:countable-arrival-family}
\end{equation}
Every crossing pair occurs in this family with its actual
time: there is $n$ with $y\in U_n$ and $t_n(y)=t$.
This follows from local uniqueness in the space of initial
coordinates and time.

Now suppose $B$ and $I$ are Borel. The eligible set for
branch $n$ is
\[
 A_n=\{y\in U_n:t_n(y)\in I,\ R_n(y)\in B\}.
\]
It is Borel. Extend its time by infinity outside this set:
\begin{equation}
 d_n(y)=\begin{cases}t_n(y),&y\in A_n,\\
                     +\infty,&y\notin A_n,
        \end{cases}
 \qquad d(y)=\inf_{n\geq0}d_n(y).
 \label{eq:borel-first-delay}
\end{equation}
These are Borel functions into $[0,\infty]$. The hitting
domain is the Borel set
\begin{equation}
 H_{B,I}=\{y\in\mathcal D_h:\mathcal H_{B,I}(y)\ne\varnothing\}
                  =\bigcup_{n\geq0}A_n=\{d<\infty\}.
 \label{eq:borel-hitting-domain}
\end{equation}

Under~\eqref{eq:section-target-transversality},
Lemma~\ref{lem:finite-section-crossings} and the covering
property show that $d(y)$ is attained for every $y\in H_{B,I}$.
It is precisely the least admissible time. Break ties by
the least index, and define
\begin{equation}
 P_n=A_n\cap\{d_n=d\}\cap\bigcap_{m<n}\{d_m\ne d\}.
 \label{eq:first-arrival-partition}
\end{equation}
The sets $P_n$ form a disjoint Borel partition of $H_{B,I}$.
On $P_n$ put $R=R_n$ and $\tau=t_n=d$; extend both by
zero outside the hitting domain. Then $R$ and $\tau$
are Borel, and on $H_{B,I}$,
\begin{equation}
 \tau(y)=\min\mathcal H_{B,I}(y),\qquad
 \mathcal X_k(R(y))=\phi_{\tau(y)}\mathcal X_h(y).
 \label{eq:borel-first-arrival}
\end{equation}
Each piece uses a $C^1$ local arrival.

For returns to one section take $k=h$, $I=(0,\infty)$
and define
\begin{equation}
 D_B=B\cap H_{B,(0,\infty)}.
 \label{eq:actual-return-domain}
\end{equation}
Thus a point in $D_B$ starts in $B$ and has a later visit
to $B$. The previously constructed $R$ and $\tau$ select
its first positive return.

\begin{theorem}
\label{thm:borel-first-return-flux}
Let $h>0$ and let $B\subset\mathcal D_h$ be Borel and
satisfy~\eqref{eq:section-target-transversality} for
some $\epsilon>0$. The set $D_B$ is Borel, and its actual
first-return map and time have Borel extensions $R,\tau$
to $\R^3$. The map $R$ is injective on $D_B$.
There is a Borel function $j:\R^3\to[0,\infty)$ such that
\begin{equation}
 1<j(y)=J(\mathcal X_h(y),\tau(y))<\infty
                       \qquad(y\in D_B),
 \label{eq:borel-return-jacobian}
\end{equation}
and, for every Borel $A\subset D_B$, the image $R(A)$
is Borel and
\begin{equation}
 \mu_h(R(A))=\int_A j\dd\mu_h.
 \label{eq:borel-return-change-of-variables}
\end{equation}
\end{theorem}

\begin{proof}
The Borel assertions for $D_B,R,\tau$ follow from the
construction. Suppose $x,y\in D_B$ have the same returned
point, with first-return times $s,t>0$. The chart is
injective, so the physical endpoints agree. If $s<t$,
uniqueness and the flow identity give
\[
 \phi_{t-s}\mathcal X_h(y)=\mathcal X_h(x).
\]
Since $x\in B$ and $0<t-s<t$, this contradicts the
minimality of $t$. The case $t<s$ is symmetric.
Thus $s=t$, and injectivity of the fixed-time flow gives
$x=y$.

On $P_n$, set $j$ equal to the continuous weighted
Jacobian of $R_n$ from~\eqref{eq:arrival-weighted-jacobian},
and extend it by zero elsewhere. This gives a Borel
function, with~\eqref{eq:borel-return-jacobian} on $D_B$.
For a Borel $A\subset D_B$, put $A_n'=A\cap P_n$.
These sets are disjoint and cover $A$; their images under
$R$ are disjoint by the injectivity just proved. Moreover,
$R(A_n')=R_n(A_n')$ is Borel and
\[
 \mu_h(R(A_n'))=\int_{A_n'}j\dd\mu_h
\]
by~\eqref{eq:local-arrival-change-of-variables}.
Countable additivity on the disjoint images and on the
nonnegative integrals proves
\eqref{eq:borel-return-change-of-variables}.
\end{proof}

For the small section used in the statistical construction,
the algebraic estimate in Lemma~\ref{lem:small-section-flux-bounds}
provides the uniform target bound $p\leq-15/16$.
Thus any Borel choice within that section has the first-return
and measure properties above.

\subsection{Capture under recurrent expanding returns}
\label{sec:capture-by-expanding-returns}

Strict expansion prevents a positive-measure family from
remaining forever in a set of finite flux. To apply this
principle to the Einstein flow, we first relate every iterate
of the partial return map to its actual crossing time.
This also identifies the recurrence condition needed for
capture.

Let $B,R,\tau,D_B$ be as in
Theorem~\ref{thm:borel-first-return-flux}. For $n\geq0$ put
\begin{equation}
 T_n(y)=\sum_{i=0}^{n-1}\tau(R^i y),\qquad T_0(y)=0.
 \label{eq:cumulative-section-return-times}
\end{equation}
Every $T_n$ is Borel. Whenever the first $n$ returns are
defined, the flow identity and~\eqref{eq:borel-first-arrival}
give inductively
\begin{equation}
 \mathcal X_h(R^n y)=\phi_{T_n(y)}\mathcal X_h(y).
 \label{eq:section-return-iterate-orbit}
\end{equation}
Each time increment is positive.

\begin{proposition}
\label{prop:return-orbit-recurrence}
For $y\in B$, the following are equivalent:
every iterate $R^n y$ lies in $D_B$; the original orbit
has infinitely many positive visits to $B$; those visits
occur at arbitrarily large times. Under these conditions,
$T_n$ is strictly increasing, $T_n\to\infty$, and
\begin{equation}
 \mathcal H_{B,(0,\infty)}(y)
        =\{T_{n+1}(y):n\geq0\}.
 \label{eq:all-section-hits-enumerated}
\end{equation}
Thus these are all successive visits to $B$ on the original orbit.
\end{proposition}

\begin{proof}
Suppose all iterates are in $D_B$. Equation
\eqref{eq:section-return-iterate-orbit} puts each $T_n$,
$n\geq1$, in the original hitting set, and the positive
increments make these times distinct. If they were bounded,
they would give infinitely many crossings in a bounded
time interval, contrary to
Lemma~\ref{lem:finite-section-crossings}. Therefore
$T_n\to\infty$.

More generally, the same local finiteness shows that an
infinite positive hitting set is unbounded. Conversely,
suppose the hitting times are unbounded. After any finite
sequence of legal returns,~\eqref{eq:section-return-iterate-orbit}
places the current point at time $T_n$ on the original
orbit. A visit at time $t>T_n$ becomes a positive visit
at elapsed time $t-T_n$ from that point. The current point
belongs to $B$ and therefore lies in $D_B$. Induction shows
$R^n y\in D_B$ for every $n$.

The same time shift proves that $T_{n+1}$ is the least
original hitting time strictly after $T_n$: any earlier
candidate would contradict the first-return property
at $R^n y$. For an arbitrary positive hit $t$, choose
the least $m$ with $t\leq T_m$. Such an $m$ exists
because $T_m\to\infty$, and $m\geq1$.
Then $T_{m-1}<t\leq T_m$, while minimality of the
next hit gives $T_m\leq t$. Thus $t=T_m$, proving
\eqref{eq:all-section-hits-enumerated}.
\end{proof}

The decisive measure argument has the following general form.
Let $(X,\mu)$ be a measure space, let $R:X\to X$
and $j:X\to[0,\infty]$ be measurable, and let $D,E$ be
measurable sets. Suppose that $R(A)$ is measurable for
every measurable $A\subset D$, and assume
\begin{equation}
 \mu(E)<\infty,\qquad j(x)>1\quad(x\in D),\qquad
 \mu(R(A))=\int_Aj\dd\mu
 \label{eq:abstract-expanding-return}
\end{equation}
for every measurable $A\subset D$.

\begin{lemma}[Nullity under strict expansion]
\label{lem:finite-failure-capture}
Under~\eqref{eq:abstract-expanding-return}, the set
\begin{equation}
 Z=\bigcap_{n\geq0}(R^n)^{-1}(D\cap E)
 \label{eq:permanent-failure-set}
\end{equation}
is measurable and $\mu(Z)=0$. Consequently, for almost
every $x$, if $R^n x\in D$ for every $n$, then
$R^n x\notin E$ for some $n$.
\end{lemma}

\begin{proof}
The countable intersection is measurable. It satisfies
$Z\subset D\cap E$ and $R(Z)\subset Z$, hence has
finite measure. If $\mu(Z)>0$, then $j>1$ on $Z$
and strict monotonicity of the nonnegative integral gives
\[
 \mu(Z)=\int_Z1\dd\mu
       <\int_Zj\dd\mu
       =\mu(R(Z))\leq\mu(Z),
\]
a contradiction. Outside $Z$, an orbit whose iterates
all belong to $D$ must have an iterate outside $E$.
\end{proof}

Only strict inequality at each point enters this proof.
The total measure of the return domain can be infinite,
and the values of $j$ may have infimum one.

We apply this principle to successive visits to the physical section.

\begin{theorem}[Capture of recurrent points]
\label{thm:recurrent-section-capture}
Let $h>0$ and let $B\subset\mathcal D_h$ be Borel with
$p(\mathcal X_h(z))\leq-\epsilon$ for some
$\epsilon>0$ and every $z\in B$. For every Borel
$E\subset\R^3$ with $\mu_h(E)<\infty$, there is a Borel
set $Z\subset D_B\cap E$, $\mu_h(Z)=0$, such that the
following holds. If $y\in B\setminus Z$ has infinitely
many positive visits to $B$, then for some $n\geq0$,
\begin{equation}
 R^n y\in B\setminus E,\qquad
 \phi_{T_n(y)}\mathcal X_h(y)=\mathcal X_h(R^n y).
 \label{eq:actual-section-capture}
\end{equation}
All its positive visits are the successive crossings
enumerated in~\eqref{eq:all-section-hits-enumerated}.
\end{theorem}

\begin{proof}
Use the Borel extensions and exact change of variables
from Theorem~\ref{thm:borel-first-return-flux}.
They satisfy~\eqref{eq:abstract-expanding-return} for
$\mu=\mu_h$, $D=D_B$. Take $Z$ from
\eqref{eq:permanent-failure-set}.
Lemma~\ref{lem:finite-failure-capture} makes it null.
Infinite visits imply that all iterates lie in $D_B$
by Proposition~\ref{prop:return-orbit-recurrence}.
Outside $Z$, one of these iterates lies outside $E$,
and~\eqref{eq:section-return-iterate-orbit} identifies
it with the claimed state of the original orbit.
\end{proof}

The excluded sets of finite flux from
Section~\ref{sec:small-section-finite-failure} can now
be used in this measure argument. The remaining geometric
work is to cover the required initial positions by statistical
entrance families and to obtain recurrent visits to their
section regions. Once those conditions are established,
the theorem turns finite excluded flux into almost-everywhere
entrance to the statistical set.

\subsection{Covering the region of dominant shear}
\label{sec:small-section-shear-region}

The statistical construction on a shear layer required at
least one weak wall to be smaller than a prescribed power
of the layer scale. The remaining points have both weak
walls bounded below. Their logarithmic coordinates therefore
occupy a finite rectangle, whose area grows only quadratically
in the logarithm of the scale. This gives a finite excluded
flux on the entire region where shear dominates the weak walls.

For $y=(s,\beta_2,\beta_3)$ write $n_i=e^{-\beta_i}$.
Given $a>0$, $\varepsilon\geq0$ and $P\geq0$, set
\begin{equation}
 \begin{split}
 \mathcal L_a^{\mathrm s}
   &=\{y:a\leq|s|\leq2a,\quad n_2,n_3\leq2\varepsilon a\},\\
 \mathcal U_a^{\mathrm s}
   &=\{y\in\mathcal L_a^{\mathrm s}:n_2>a^P,\ n_3>a^P\}.
 \end{split}
 \label{eq:shear-region-unselected}
\end{equation}
Both sets are Borel. Outside $\mathcal U_a^{\mathrm s}$,
a point of $\mathcal L_a^{\mathrm s}$ satisfies
$\min\{n_2,n_3\}\leq a^P$ and hence belongs to one of
the signed families of Section~\ref{sec:small-section-signed-return}.

\begin{lemma}
\label{lem:shear-unselected-flux}
If $0<h\leq1/8$, $0<a\leq h/8$,
$0\leq\varepsilon\leq1/64$ and $P\geq0$, then
$\mathcal L_a^{\mathrm s}\subset\mathcal D_h$ and
\begin{equation}
 \mu_h(\mathcal U_a^{\mathrm s})
       \leq12P^2a|\log a|^2.
 \label{eq:shear-unselected-flux}
\end{equation}
\end{lemma}

\begin{proof}
The chart radicand and density depend on $s$ only through
$s^2$. Lemma~\ref{lem:small-section-flux-bounds}, with
$\rho=|s|$, therefore gives the chart inclusion and
$w_h\leq3$ on the whole layer.

Here $a\leq1$ and $n_i\leq2\varepsilon a\leq1$.
For a point in $\mathcal U_a^{\mathrm s}$, taking
logarithms of $a^P<n_i\leq1$ gives
\[
 0\leq\beta_i\leq P|\log a|.
\]
Thus
\[
 \mathcal U_a^{\mathrm s}
   \subset[-2a,2a]\times[0,P|\log a|]^2.
\]
This box has Lebesgue volume $4P^2a|\log a|^2$.
Multiplication by the density bound proves
\eqref{eq:shear-unselected-flux}.
\end{proof}

For $0<d\leq h/8$ let $a_j=d2^{-(j+1)}$. The same
lemma and~\eqref{eq:dyadic-logarithmic-sum} imply
\begin{equation}
 \mu_h\left(\bigcup_{j\geq0}\mathcal U_{a_j}^{\mathrm s}\right)
   \leq\sum_{j\geq0}\mu_h(\mathcal U_{a_j}^{\mathrm s})
   \leq132P^2d(1+|\log d|)^2.
 \label{eq:shear-unselected-dyadic-flux}
\end{equation}
The union is Borel.

For fixed statistical parameters, say that $x\in\M$
has a statistical entrance if there are $t>0$, an axis
frame $\mathsf A$, and $(B,Y)\in\mathcal S_{\mathrm{stat}}$
such that
\begin{equation}
 \iota_+(Y)=\operatorname{proj}(\mathsf A\phi_t x).
 \label{eq:statistical-entrance}
\end{equation}
Corollary~\ref{cor:complete-eras-from-survivor} then
provides successive complete eras on this orbit, all six
statistical limits, and entrance times tending to infinity.

Define the full region of dominant shear by
\begin{equation}
 \mathcal B^{\mathrm s}(d,\varepsilon)
   =\{y:0<|s|\leq d,\quad n_2,n_3\leq\varepsilon|s|\}.
 \label{eq:shear-region}
\end{equation}
The half-open intervals $(a_j,2a_j]$ partition $(0,d]$.
Indeed, successive powers of $1/2$ place every $|s|/d\in(0,1]$
in exactly one such interval; their endpoint convention
prevents double counting. Consequently the Borel sets
\begin{equation}
 \mathcal B_j^{\mathrm s}
   =\{y:a_j<|s|\leq2a_j,\quad n_2,n_3\leq\varepsilon|s|\}
 \label{eq:shear-region-annuli}
\end{equation}
partition $\mathcal B^{\mathrm s}(d,\varepsilon)$, and
$\mathcal B_j^{\mathrm s}\subset\mathcal L_{a_j}^{\mathrm s}$.

\begin{theorem}
\label{thm:full-shear-region-statistics}
Fix the statistical parameters and cap of
Theorem~\ref{thm:finite-failure-layer}.
There is $h_*>0$ such that, for $0<h\leq h_*$,
$q>3$, $D>4$ and $P>6D+2$, there is $d_*>0$ such
that every $0<d\leq d_*$ and $0\leq\varepsilon\leq1/128$
admit a Borel set $F_d^{\mathrm s}$ with
\begin{equation}
 \mu_h(F_d^{\mathrm s})
  \leq\bigl[66C_{\log}(K_\sigma,\sigma)+132P^2\bigr]
                      d(1+|\log d|)^2<\infty,
 \label{eq:full-shear-region-flux}
\end{equation}
Every $y\in\mathcal B^{\mathrm s}(d,\varepsilon)\setminus
F_d^{\mathrm s}$ lies in $\mathcal D_h$, and
$\mathcal X_h(y)$ has a statistical entrance with the
chosen parameters and cap.
\end{theorem}

\begin{proof}
Choose the height and scale thresholds to satisfy
Corollary~\ref{cor:dyadic-statistical-failure} and
Lemma~\ref{lem:shear-unselected-flux}, with $d\leq h/8$.
Let $E_d$ be the excluded set of that corollary,
and put
\begin{equation*}
 F_d^{\mathrm s}
       =E_d\cup\bigcup_{j\geq0}\mathcal U_{a_j}^{\mathrm s}.
\end{equation*}
The Borel property and~\eqref{eq:full-shear-region-flux}
follow from~\eqref{eq:dyadic-statistical-failure-flux},
\eqref{eq:shear-unselected-dyadic-flux} and subadditivity.

Take $y$ outside this set and choose its annulus
$\mathcal B_j^{\mathrm s}$. Since
$y\notin\mathcal U_{a_j}^{\mathrm s}$, its wall labels
satisfy $\min\{n_2,n_3\}\leq a_j^P$, and both walls
are at most $2\varepsilon a_j$. Write $\rho=|s|$ and
$\varsigma=\operatorname{sign}s$. Then
\[
 y=(\varsigma\rho,-\log n_2,-\log n_3),\qquad
 \rho\in[a_j,2a_j],\quad (n_2,n_3)\in\Lambda_c(a_j).
\]
The small-section bound puts $y$ in $\mathcal D_h$.
Exclusion from $E_d$, together with the signed return
identity~\eqref{eq:signed-shear-orbit} and its statistical
conclusion, gives~\eqref{eq:statistical-entrance} at the
positive actual return time. The frame is $\mathsf S$
for positive shear and the identity for negative shear.
\end{proof}

The remaining section points can have zero shear or shear
comparable to a weak wall. For these points we vary a weak
wall and the shear together. The resulting radial parameter
retains a positive phase derivative even when the shear vanishes.

\section{Angular directions and coverage of the section}
\label{sec:angular-coverage}

The shear families cover the region where both weak walls are small
compared with the shear. Near zero shear, we instead vary the larger
weak wall while fixing the ratio of shear to that wall. These angular
families retain a nonzero phase derivative at zero shear.
Their returns and flux estimates complete the coverage in
Theorem~\ref{thm:whole-small-section-statistics}.

\subsection{Radial families through zero shear}
\label{sec:angular-reference-phase}

Vary the shear and the larger weak wall along the affine rays
\begin{equation}
 Z_{\theta,\zeta}(\rho)=(\theta\rho,\rho,\zeta),
 \qquad |\theta|\leq L,\quad a\leq\rho\leq2a,
 \qquad 0\leq\zeta\leq a/9,
 \label{eq:angular-initial-family}
\end{equation}
where $L\geq0$. The labels $\theta,\zeta$ stay fixed
when differentiating in $\rho$.
Taking $\theta=0$ gives the zero-shear family.
The initial physical state is $\Xi_h(Z_{\theta,\zeta}(\rho))$.

Write $A=A(h)$, $C=C(h)$ and $K=K(h)$ for the
transport coefficients of Section~\ref{sec:small-section-transport}.
The reference phase on~\eqref{eq:angular-initial-family} is
\begin{equation}
 F_{\theta,\zeta}(\rho)
   =\Phi_h(Z_{\theta,\zeta}(\rho))
   =\frac1{\sqrt3}\left|
        \rho(A\theta+K,C)-\zeta(K,C)\right|_2.
 \label{eq:angular-reference-phase}
\end{equation}
Here $|\cdot|_2$ denotes the Euclidean norm in two
dimensions. The following elementary estimate explains why
no division by the shear is needed.

\begin{lemma}
\label{lem:affine-radial-slope}
Let $v,w\in\R^2$, $|v|_2>0$, $\rho>0$ and $\zeta\geq0$.
If $3\zeta|w|_2\leq\rho|v|_2$, then
$r(\rho)=|\rho v-\zeta w|_2$ is differentiable near
$\rho$, and
\begin{equation}
 \frac{|v|_2}{2}\leq r'(\rho)\leq|v|_2.
 \label{eq:affine-radial-slope}
\end{equation}
\end{lemma}

\begin{proof}
Put $P=|v|_2$ and $Q=|w|_2$. Cauchy's inequality,
applied after expanding the squared norm, gives
\[
 0<\rho P-\zeta Q\leq r\leq\rho P+\zeta Q.
\]
Thus the square root is smooth near the point and
\[
 r'=\frac{\rho P^2-\zeta\langle v,w\rangle}{r}.
\]
The numerator is at least $P(\rho P-\zeta Q)$.
Since $\rho P\geq3\zeta Q$, this is at least
$P(\rho P+\zeta Q)/2\geq Pr/2$.
The upper bound follows from
$\langle v,\rho v-\zeta w\rangle\leq Pr$.
\end{proof}

For $0\leq h\leq1/16$, the previously proved coefficient
bounds imply
\[
 1\leq A,C\leq2,\qquad 0\leq K\leq1.
\]
For $v=(A\theta+K,C)$ and $w=(K,C)$, it follows that
\[
 1\leq|v|_2\leq2L+3,\qquad |w|_2\leq3.
\]
The condition $\zeta\leq a/9\leq\rho/9$ verifies the
hypothesis of Lemma~\ref{lem:affine-radial-slope}.
Consequently
\begin{equation}
 \frac1{2\sqrt3}\leq F_{\theta,\zeta}'(\rho)
                   \leq\frac{2L+3}{\sqrt3}.
 \label{eq:angular-reference-slope}
\end{equation}
This includes the direction $A\theta+K=0$, in which
the first component of the reference ray vanishes.
The wall component $C$ supplies its positive length.

On the families~\eqref{eq:angular-initial-family},
\begin{equation}
 \|Z_{\theta,\zeta}(\rho)\|\leq2(L+1)a,
 \qquad \varrho(Z_{\theta,\zeta}(\rho))\geq a/2,
 \qquad \|Z_{\theta,\zeta}'\|\leq L+1.
 \label{eq:angular-initial-annulus}
\end{equation}
The middle inequality follows from
$\varrho(Z)\geq\rho-\zeta\geq8a/9$; the stated
weaker bound will be convenient.
For $q>2$, choose the common time
\[
 T=\frac q2\log(1/a),\qquad
 f(\rho)=\frac{\varrho(H_{h,T}(Z_{\theta,\zeta}(\rho)))}{\sqrt3}.
\]

\begin{proposition}
\label{prop:angular-fast-phase}
There is $h_*>0$ such that, for each $0<h\leq h_*$
and $L\geq0$, one can choose $K_0>0$ before choosing
$q>2$. For all sufficiently small $a>0$, uniformly over
\eqref{eq:angular-initial-family}, the actual orbit exists
at $T$, $f$ has an ordinary derivative on $[a,2a]$, and
\begin{equation}
 \begin{split}
 |f-F_{\theta,\zeta}|&\leq K_0a^2,\qquad
 |f'-F_{\theta,\zeta}'|\leq K_0a,\\
 \frac1{4\sqrt3}\leq f'&\leq\frac{2L+3}{\sqrt3}+1.
 \end{split}
 \label{eq:angular-fast-phase}
\end{equation}
For $a\leq x\leq y\leq2a$,
\begin{equation}
 \frac{y-x}{4\sqrt3}\leq f(y)-f(x)
         \leq\left(\frac{2L+3}{\sqrt3}+1\right)(y-x).
 \label{eq:angular-fast-secants}
\end{equation}
\end{proposition}

\begin{proof}
Apply Theorem~\ref{thm:small-section-radial-approximation}
with $c_0=1/2$ and $C_0=2(L+1)$, using
\eqref{eq:angular-initial-annulus}. Its error constant
is chosen before $q$. Restricting the ordinary initial
derivative to $Z_{\theta,\zeta}'=(\theta,1,0)$ multiplies
its bound by at most $L+1$. Enlarge the constant by this
factor to obtain the first line of~\eqref{eq:angular-fast-phase}.

Reduce the scale threshold so that
$K_0a\leq1/(4\sqrt3)\leq1$.
Comparison with~\eqref{eq:angular-reference-slope}
gives the derivative bounds. The mean value theorem on
each subinterval gives~\eqref{eq:angular-fast-secants}.
Ordinary differentiability at both endpoints follows from
the ordinary derivative in the radial approximation theorem.
\end{proof}

The phase is therefore monotone throughout these families,
including zero shear and the zero weak-wall boundary.
We next express the same states in core coordinates.
The positive active wall keeps the projection denominator
away from zero after rescaling.

\subsection{Core coordinates in the angular region}
\label{sec:angular-core-coordinates}

On the families of the preceding subsection, the second wall
remains comparable to the radial scale throughout the initial
decay. It gives a positive quadratic contribution to the
constraint even when the shear vanishes. We use this
contribution to control the height of the projective chart
and to determine the initial core coordinates.

Keep $\theta$ and $\zeta$ fixed, and write
\begin{equation}
 \begin{split}
 T&=\frac q2\log(1/a),\qquad
 x(\rho)=\phi_T\Xi_h(\theta\rho,\rho,\zeta),\\
 x(\rho)&=(p,s,n,w_2,w_3),\qquad
 X(\rho)=(n,s,w_2,w_3),\qquad M_L=8(L+1).
 \end{split}
 \label{eq:angular-cutoff-state}
\end{equation}
All derivatives below are ordinary derivatives in $\rho$,
with $a,h,q,\theta,\zeta$, and hence $T$, held fixed.
Finite-dimensional norms are maximum norms.

\begin{proposition}
\label{prop:angular-cutoff-state}
There is a constant $C\geq32$ such that, for
$0<h\leq1/(4C)$, $L\geq0$ and $q>2$, the following
holds for all sufficiently small $a>0$.
Uniformly for $|\theta|\leq L$, $0\leq\zeta\leq a^2$
and $a\leq\rho\leq2a$, the state in
\eqref{eq:angular-cutoff-state} exists, has ordinary
derivatives, and satisfies
\begin{equation}
 \begin{aligned}
 p&\leq-15/16,&0<n&\leq ha^q,&\|X\|&\leq M_La\leq1/16,\\
 w_2&\geq a/2,&0\leq w_3&\leq2\zeta,
       &n,w_3&\leq w_2/16,\\
 \|X'\|&\leq2(L+1),&|n'|&\leq\frac{2(L+1)n}{a},
       &|w_3'|&\leq\frac{8C(L+1)w_3}{a}.
 \end{aligned}
 \label{eq:angular-cutoff-bounds}
\end{equation}
Its height $A=1+p$ has an ordinary derivative and obeys
\begin{equation}
 \frac{a^2}{16}\leq A\leq10M_L^2a^2,
 \qquad |A'|\leq64M_L(L+1)a.
 \label{eq:angular-height-bounds}
\end{equation}
\end{proposition}

\begin{proof}
Enlarge the common constant in the orbit, variation and
weak-wall estimates of
Sections~\ref{sec:small-section-nonlinear}--\ref{sec:small-section-projection}.
Set $b=M_La$ and decrease the scale threshold so that
\[
 0<a\leq1/64,\qquad b\leq1/16,\qquad
 CbT\leq1/8,\qquad aT\leq1.
\]
These conditions hold for small $a$, since $a\log(1/a)\to0$.
The initial state satisfies
$\|Z_{\theta,\zeta}(\rho)\|\leq2(L+1)a<b/2$,
and $\zeta\leq a/9$.
The orbit and derivative estimates give
\[
 p\leq-15/16,\qquad 0<n\leq he^{-2T}=ha^q,
 \qquad \|(s,w_2,w_3)\|\leq b,
 \qquad \|X'\|\leq2(L+1).
\]
Here the factor $L+1$ bounds the direction $(\theta,1,0)$.
Also $n\leq a^2\leq a\leq b$, so $\|X\|\leq b$.

By Lemma~\ref{lem:small-section-weak-factors},
$w_2=\rho\mu_2$ and $w_3=\zeta\mu_3$, with
$1/2<\mu_i<2$. Thus $w_2\geq a/2$ and
$0\leq w_3\leq2\zeta\leq2a^2$.
Together with $a\leq1/64$, these inequalities give
$n,w_3\leq w_2/16$.
The strong-wall derivative retains its factor $n$:
$|n'|\leq2(L+1)n\leq2(L+1)n/a$.
The initial third wall is constant along the curve, so
\eqref{eq:projection-weak-direction} gives
\[
 |w_3'|\leq8CT(L+1)w_3
             \leq\frac{8C(L+1)w_3}{a}.
\]
This proves~\eqref{eq:angular-cutoff-bounds}.

For the height, use the defect $d=s^2+Q(n,w_2,w_3)$
of~\eqref{eq:projection-height}. The wall ordering implies
\[
 Q(n,w_2,w_3)=(w_2-n-w_3)^2-4nw_3
       \geq\left(\frac{7w_2}{8}\right)^2
                  -4\left(\frac{w_2}{16}\right)^2
       =\frac{3w_2^2}{4}.
\]
Writing $R=M_La$, we therefore have
\[
 \frac{3a^2}{16}\leq d
       \leq s^2+(n+w_2+w_3)^2\leq10R^2\leq\frac12.
\]
The constraint and $p<0$ give
$A=\mathcal H(X)=d/(1+\sqrt{1-d})$.
Its denominator lies between one and two, yielding the
two bounds on $A$ in~\eqref{eq:angular-height-bounds}.
As in Section~\ref{sec:small-section-projection},
$|Dd(X)v|\leq32\|X\|\|v\|$, and hence
\[
 |A'|=\left|\frac{Dd(X)X'}{2\sqrt{1-d}}\right|
      \leq32R\,2(L+1).
\]
The initial chart radicand is strictly positive and the
negative constraint branch persists on an ordinary
neighborhood. Thus $A=\mathcal H(X)$ is a local identity,
which also establishes the ordinary derivative asserted
at the endpoints of the radial interval.
\end{proof}

Define the actual projective state and its core angle by
\begin{equation}
 Y=(M,U,V,W)=\frac{\sqrt3}{A}(s,n,w_2,w_3),
 \qquad z=\operatorname{arsinh}\frac{1-M}{V}.
 \label{eq:angular-projective-state}
\end{equation}
Since $A>0$ and $w_2>0$, these are smooth coordinate
expressions on an ordinary neighborhood of each state.

\begin{corollary}
\label{cor:angular-projective-bounds}
Under the hypotheses of Proposition~\ref{prop:angular-cutoff-state},
and after decreasing the scale threshold, $Y$ and $z$ have
ordinary derivatives and
\begin{equation}
 \begin{aligned}
 2\leq V,\qquad \frac1{20M_L^2a}&\leq V\leq\frac{32M_L}{a},
       &0<U&\leq32ha^{q-2},\\
 0\leq W&\leq\frac{64\zeta}{a^2},
       &0\leq VW&\leq\frac{2048M_L\zeta}{a^3},\\
 |z|&\leq\operatorname{arsinh}(4M_L).
 \end{aligned}
 \label{eq:angular-projective-bounds}
\end{equation}
\end{corollary}

\begin{proof}
Divide~\eqref{eq:angular-cutoff-bounds} by the height
bounds, using $1\leq\sqrt3\leq2$. In particular,
\[
 \frac{a/2}{10M_L^2a^2}\leq V
       \leq\frac{2M_La}{a^2/16}=\frac{32M_L}{a}.
\]
The lower bound is at least two when
$a\leq1/(40M_L^2)$. The estimates for $U,W$ follow
in the same way, and multiplication gives the one for $VW$.

Since $M_La\leq1/16$, the upper height bound also gives
$A\leq10(M_La)^2\leq M_La$. Therefore
\[
 \left|\frac{1-M}{V}\right|
    =\frac{|A/\sqrt3-s|}{w_2}
    \leq\frac{2M_La}{a/2}=4M_L.
\]
Oddness and monotonicity of $\operatorname{arsinh}$ prove
the angle bound.
\end{proof}

Thus the initial decay places these families at a large
core radius and at an angle bounded in terms of $L$ alone.
The weak product $VW$ retains the factor $\zeta$.
We next compare the reciprocal core radius with the
reference phase, keeping its ordinary radial derivative.

\subsection{The projected phase across zero shear}
\label{sec:angular-projected-phase}

The reciprocal core radius depends on both shear and the
active wall. Its comparison with the physical transverse
radius can therefore be made uniformly across zero shear.
The useful cancellation is the same one encountered in
Section~\ref{sec:small-section-projection}: after rescaling,
the difference vanishes identically when the small wall
amplitudes and the scale vanish. Here the active wall keeps
the limiting state away from zero.

For $X=(n,s,w_2,w_3)$, let
\[
 \mathcal E(X)=\mathcal P(X)
       -\frac{\sqrt{s^2+(w_2-w_3)^2}}{\sqrt3},
\]
where $\mathcal P$ is given by~\eqref{eq:projection-phase}.
We use maximum norms as above.

\begin{lemma}
\label{lem:angular-projection-error}
Fix $c>0$ and $M_0\geq c$. There are $\delta>0$ and
$B\geq1$ such that, whenever
\begin{equation}
 \begin{gathered}
 0<a\leq\delta,\qquad |s|\leq M_0a,\qquad
 ca\leq w_2\leq M_0a,\\
 |n|,|w_3|\leq\delta a,
 \end{gathered}
 \label{eq:angular-projection-error-domain}
\end{equation}
$\mathcal E$ is $C^2$ near $X$, and
\begin{equation}
 |\mathcal E(X)|\leq B(a^2+|n|+|w_3|).
 \label{eq:angular-projection-error-value}
\end{equation}
For every $D\geq0$ and direction $v=(v_n,v_s,v_2,v_3)$
satisfying
\[
 |v_s|,|v_2|\leq D,\qquad
 |v_n|\leq D|n|/a,\qquad |v_3|\leq D|w_3|/a,
\]
the ordinary differential obeys
\begin{equation}
 |D\mathcal E(X)v|
      \leq2BD\left(a+\frac{|n|}{a}+\frac{|w_3|}{a}\right).
 \label{eq:angular-projection-error-derivative}
\end{equation}
\end{lemma}

\begin{proof}
Use the scaled function $F(u,z)$ of
\eqref{eq:projection-rescaling}, now on the compact set
\[
 \mathcal K_{\mathrm a}
    =\{z:|z_1|\leq M_0,\ c\leq z_2\leq M_0\}.
\]
At $u=0$, its three radicands are $1$,
$3(z_1^2+z_2^2)$ and $z_1^2+z_2^2$.
They are strictly positive on this compact slice.
Moreover $F(0,z)=0$. Compact smoothness and the mean
value theorem therefore give $\delta>0$, $B\geq1$ with
\begin{equation*}
 \begin{split}
 |F(u,z)|&\leq B\|u\|,\qquad \|DF(u,z)\|\leq B,\\
 |DF(u,z)(0,\delta z)|&\leq B\|u\|\|\delta z\|
       \quad(z\in\mathcal K_{\mathrm a},\ \|u\|\leq\delta).
 \end{split}
\end{equation*}
For the last bound, the tangential differential vanishes
at $u=0$; integrate its change in the normal direction,
using a bound on $D^2F$ on a compact neighborhood.

For fixed $a>0$, put
\[
 u=(a,n/a,w_3/a),\qquad z=(s/a,w_2/a),\qquad
 b_a=a+|n|/a+|w_3|/a.
\]
The domain conditions give $z\in\mathcal K_{\mathrm a}$
and $\|u\|\leq\delta$, while $\|u\|\leq b_a$.
By~\eqref{eq:projection-scaled-error},
$\mathcal E(X)=aF(u,z)$. Its smoothness and
\eqref{eq:angular-projection-error-value} follow at once.

In direction $v$, the scaled directions are
\[
 \delta u=(0,v_n/a,v_3/a),\qquad
 \delta z=(v_s/a,v_2/a).
\]
Separate these directions before estimating the differential:
\[
 |D\mathcal E(X)v|
    \leq aB\|\delta u\|+aB\|u\|\|\delta z\|
    \leq B(|v_n|+|v_3|)+BDb_a
    \leq2BDb_a.
\]
This is~\eqref{eq:angular-projection-error-derivative}.
\end{proof}

For the state~\eqref{eq:angular-projective-state}, define
\[
 f_{\mathrm p}(\rho)=\frac2{r(Y(\rho))},\qquad
 r(Y)=\sqrt{(M-1)^2+V^2}.
\]
The estimate $V\geq2$ keeps this radius positive
throughout the radial interval.

\begin{theorem}
\label{thm:angular-projected-phase}
There is $h_*>0$ such that for every $0<h\leq h_*$
and $L\geq0$ one can choose $K>0$ before choosing
$q>2$, with the following property. For all sufficiently
small $a>0$, uniformly for $|\theta|\leq L$,
$0\leq\zeta\leq a^2$ and $a\leq\rho\leq2a$,
$f_{\mathrm p}$ has an ordinary derivative and
\begin{equation}
 \begin{split}
 |f_{\mathrm p}-F_{\theta,\zeta}|&\leq Ka^2,\qquad
 |f_{\mathrm p}'-F_{\theta,\zeta}'|\leq Ka,\\
 \frac1{4\sqrt3}\leq f_{\mathrm p}'
       &\leq\frac{2L+3}{\sqrt3}+1.
 \end{split}
 \label{eq:angular-projected-phase-comparison}
\end{equation}
\end{theorem}

\begin{proof}
Take the height threshold below those in
Propositions~\ref{prop:angular-fast-phase}
and~\ref{prop:angular-cutoff-state}, and below $1/16$.
In Lemma~\ref{lem:angular-projection-error}, choose
$c=1/2$ and $M_0=M_L$. Its constants $\delta,B$
depend only on $L$. Put $D=8C(L+1)$.

At time $T$, Proposition~\ref{prop:angular-cutoff-state}
gives $n\leq a^2$, $w_3\leq2a^2$ and all the
directional bounds of the lemma with $v=X'$.
Choose $a$ so that $2a\leq\delta$. Then
$e(\rho)=\mathcal E(X(\rho))$ has an ordinary derivative,
and the lemma yields
\[
 |e|\leq4Ba^2,\qquad |e'|\leq8BDa.
\]
Both are bounded by $K_{\mathrm e}a^2$ and
$K_{\mathrm e}a$, respectively, with
$K_{\mathrm e}=8BD$ chosen before $q$.

The negative constraint branch and positive height persist
on an ordinary neighborhood of each initial point.
Equation~\eqref{eq:projection-phase-identity} therefore gives
the local identity
\[
 f_{\mathrm p}(\rho)=e(\rho)
       +\frac{\varrho(H_{h,T}(Z_{\theta,\zeta}(\rho)))}{\sqrt3}.
\]
It holds for derivatives as well as values.
For $a\leq1/9$, the condition $\zeta\leq a^2$
implies $\zeta\leq a/9$, so
Proposition~\ref{prop:angular-fast-phase} applies to the
second term. Set $K=K_{\mathrm e}+K_0$ to obtain the
two comparison estimates.

Finally decrease the scale threshold so that
$Ka\leq1/(4\sqrt3)$. Comparing the total error directly
with~\eqref{eq:angular-reference-slope} proves the
derivative bounds in~\eqref{eq:angular-projected-phase-comparison}.
\end{proof}

The actual reciprocal core radius is thus strictly increasing
along every radial family, including $\theta=0$ and
$\zeta=0$. The active wall supplies both the positive
reference slope and the regularity of the projection.
These estimates provide the initial radius and direction
for the remaining core passage and the next entrance.

\subsection{The remaining core passage for angular families}
\label{sec:angular-remaining-core}

The active wall places the angular families inside a large core
with a bounded initial angle. A definite part of the core passage
therefore remains after the fixed time $T$. Its contraction makes
the outgoing curves almost radial. We establish the initial
directional estimates and then apply the general core results of
Sections~\ref{sec:small-section-partial-core}--\ref{sec:partial-core-connection}.

Throughout this subsection, retain
\[
 Z_{\theta,\zeta}(\rho)=(\theta\rho,\rho,\zeta),\qquad
 T=\frac q2\log\frac1a,\qquad M_L=8(L+1),\qquad B_L=M_L+1.
\]
Write $Y=(M,U,V,W)$ for the actual projective state at $T$, and put
\begin{equation}
 k=r(Y),\qquad p=VW,\qquad
 z=\operatorname{arsinh}\frac{1-M}{V},\qquad
 Z_L=\operatorname{arsinh}(4M_L).
 \label{eq:angular-core-radial-data}
\end{equation}
Primes always denote ordinary derivatives in $\rho$, with
$a,T,\theta,\zeta$ fixed. We use $p$ for the wall product so that
$P$ can denote the exponent in the restriction $\zeta\leq a^P$.

\begin{proposition}
\label{prop:angular-core-radial-data}
There is $h_*>0$ such that, after fixing $0<h\leq h_*$ and
$L\geq0$, constants $K\geq1$ and $D=4B_L^2$ can be chosen
before $q>3$ and $P>4$. For every $0<\epsilon\leq10^{-4}$,
all sufficiently small $a>0$ have the following properties,
uniformly for $|\theta|\leq L$, $0\leq\zeta\leq a^P$ and
$\rho\in[a,2a]$:
\begin{align}
 &k\geq\max\{6,2\cosh Z_L\},\qquad
   V\geq2,\qquad -\operatorname{arcosh}k\leq z\leq Z_L,
       \notag\\
 &0<U,\quad 0\leq p,\quad U+p\leq\epsilon/k,
       \label{eq:angular-core-smallness}\\
 &\frac2{B_La}\leq k\leq\frac{32}a,\qquad
   \frac1{Da^2}\leq-k'\leq\frac{512(2L+4)}{a^2},
       \label{eq:angular-core-radius-direction}\\
 &\frac2{Ka}\leq k\leq\frac Ka,\qquad
   |k'|\leq\frac K{a^2},\qquad
   |U'|\leq\frac{KU}a,\quad |p'|\leq\frac{Kp}a,
   \quad |z'|\leq\frac Ka.
       \label{eq:angular-core-family-direction}
\end{align}
The state lies in the core region of
Theorem~\ref{thm:partial-core-first-exit}. If $\zeta>0$ then
$p>0$. If $\zeta=0$ then $W=p=W'=p'=0$.
\end{proposition}

\begin{proof}
First take the common height threshold from
Sections~\ref{sec:angular-core-coordinates}
and~\ref{sec:angular-projected-phase}. The affine reference
phase obeys
\[
 a/8\leq F_{\theta,\zeta}\leq M_La.
\]
For the lower bound, its second component has magnitude
$C(\rho-\zeta)\geq a/2$. For the upper bound, use
$\varrho(\Pi_h Z)\leq4\|Z\|$ and
$\|Z\|\leq2(L+1)a$. Here $a$ is small enough that
$\zeta\leq a^2\leq a/9$.

Let $x=2/k$. Theorem~\ref{thm:angular-projected-phase},
after decreasing the scale, gives
\[
 a/16\leq x\leq B_La,\qquad
 1/8\leq x'\leq2L+4.
\]
The identities $k=2/x$ and $-k'=2x'/x^2$ prove
\eqref{eq:angular-core-radius-direction}. In particular $k$
eventually exceeds both $6$ and $2\cosh Z_L$.

We next control the other directions without dividing by a
small wall. Put $D_0=2(L+1)$ and let $C\geq32$ be the
constant in Proposition~\ref{prop:angular-cutoff-state}.
For the physical height $A$, the bounds
in~\eqref{eq:angular-height-bounds} imply
\[
 |A'|\leq32M_LD_0a
       \leq F_0 A/a,\qquad F_0=512M_LD_0.
\]
Each physical wall $v=n,w_2,w_3$ satisfies
$|v'|\leq E_0v/a$ with $E_0=8C(L+1)$.
For the active wall this follows from $|w_2'|\leq D_0$
and $w_2\geq a/2$; the other two bounds were obtained
with their wall factors in Proposition~\ref{prop:angular-cutoff-state}.
Differentiating $\sqrt3v/A$ therefore gives, with
$H_0=E_0+F_0$,
\[
 |U'|\leq H_0U/a,\qquad |V'|\leq H_0V/a,
 \qquad |W'|\leq H_0W/a,
 \qquad |p'|\leq2H_0p/a.
\]

For the angle use its physical expression
$z=\operatorname{arsinh}(b/w_2)$, where
$b=A/\sqrt3-s$. The same estimates, with $M_La\leq1/16$,
give $|b|\leq2M_La$, $|b'|\leq3D_0$,
$a/2\leq w_2\leq M_La$ and $|w_2'|\leq D_0$.
Thus
\[
 |z'|\leq\left|\left(\frac b{w_2}\right)'\right|
      \leq\frac{20M_LD_0}a.
\]
Choose $K$ at least
$1+B_L+32+512(2L+4)+3H_0+20M_LD_0$.
This proves~\eqref{eq:angular-core-family-direction}, with
constants independent of $q,P$.

It remains to check the core amplitude and geometry.
Corollary~\ref{cor:angular-projective-bounds} gives
\begin{equation}
 U\leq32h a^{q-2},\qquad
 p\leq2048M_L\frac\zeta{a^3},\qquad |z|\leq Z_L.
 \label{eq:angular-core-amplitude-budget}
\end{equation}
Consequently
\[
 k(U+p)\leq1024h a^{q-3}+65536M_La^{P-4}\longrightarrow0.
\]
Both exponents are positive, proving the required smallness.
The relation $k=V\cosh z$ and $V\geq2$ give
$|z|\leq\operatorname{arcosh}k$.
The initial core energy equals $k^2$ by definition, and
$U,p\leq10^{-4}/k$; these are precisely the initial-region
conditions in~\eqref{eq:partial-core-initial-state}.
Finally positivity and vanishing of the physical wall multipliers
give the assertions about $\zeta$. The relative derivative bounds
then give $W'=p'=0$ when that wall vanishes.
\end{proof}

Let $\tau_\downarrow(Y)$ be the first positive $V=1$ time
from $Y$, measured in the original normalized time, and write
\[
 (f,u,w)=\mathcal R_\downarrow(Y).
\]
The initial inequality $V\geq2$ separates this event from
the fixed time $T$.

\begin{proposition}
\label{prop:angular-core-exit}
Under the preceding thresholds, $\tau_\downarrow>0$ exists,
is a transverse downward crossing, and is locally $C^2$ in
the initial state. Along each angular family,
\begin{align}
 k/2&\leq f\leq2k,\qquad
 |f-k|\leq16K(U+ap^2),\notag\\
 |f'-k'|&\leq4C_pK^2\frac{U+ap}{a^2},\qquad
 -f'\geq\frac1{2Da^2},
 \label{eq:angular-core-exit-radius}\\
 0&\leq u\leq Ue^{-k/12},\qquad 0\leq w\leq p.
 \label{eq:angular-core-exit-amplitudes}
\end{align}
There is $C_{h,L}>0$, chosen before $q,P$, such that, with
\begin{equation}
 E_a=a^{(q-2)/2}+\sqrt{\zeta/a},
 \label{eq:angular-core-cone-rate}
\end{equation}
\begin{equation}
 |u'|\leq C_{h,L}E_a\sqrt u\,|f'|,\qquad
 |w'|\leq C_{h,L}E_a\sqrt w\,|f'|.
 \label{eq:angular-core-exit-cone}
\end{equation}
The factor $C_{h,L}E_a$ is uniformly smaller than any prescribed
positive number when the scale is sufficiently small.
On the original orbit, $T+\tau_\downarrow$ is the first
$V=1$ event strictly after $T$.
\end{proposition}

\begin{proof}
Apply Theorem~\ref{thm:partial-core-first-exit} and
Proposition~\ref{prop:partial-core-smooth-exit} to
\eqref{eq:angular-core-smallness}. The ordinary radial inputs
have just been checked, so
Proposition~\ref{prop:partial-core-radial-family} gives
the first two radius estimates and the derivative error.
Here $C_p$ is the constant of
\eqref{eq:partial-core-family-radius-error}.
Since $U+p\leq1/k\leq Ka/2$, taking
$a\leq1/(8C_pK^3D)$ ensures
$4C_pK^2(U+ap)\leq1/(2D)$.
Theorem~\ref{thm:partial-core-radial-cone} now applies with
$Z=Z_L$. It gives the negative radial speed and the amplitude
bounds, as well as
\[
 |u'|\leq C_U\sqrt U\sqrt u\,|f'|,
 \qquad |w'|\leq C_Pa\sqrt p\sqrt w\,|f'|,
\]
where $C_U=2D(K+24A_m)$ and $C_P=2DK(1+B_m)$.
Using~\eqref{eq:angular-core-amplitude-budget},
\[
 C_U\sqrt U+C_Pa\sqrt p
 \leq C_U\sqrt{32h}\,a^{(q-2)/2}
       +C_P\sqrt{2048M_L}\sqrt{\zeta/a}.
\]
This proves~\eqref{eq:angular-core-exit-cone}. Its uniform
smallness follows from
$\sqrt{\zeta/a}\leq a^{(P-1)/2}$.

The original flow shifted by $T$ has projective initial
state $Y$. Uniqueness identifies it with the core trajectory
throughout the passage. Since $V>1$ before the downward
exit, translating its first-event property gives the last
assertion. The event identity holds on ordinary neighborhoods;
the local time and output maps used for all derivatives are
therefore the actual first-event maps.
\end{proof}

\subsection{Angular families at the next entrance}
\label{sec:angular-actual-return}

The outgoing angular curves satisfy the amplitude and
radial direction conditions of the long connections already
studied. Their next entrance is therefore an actual event on
the Einstein orbit. We follow its phase and amplitudes together:
the phase remains a regular coordinate, while both returned
walls are controlled by the original weak wall $\zeta$.

We now require $\zeta>0$. Fix $h,L,q,P$ as in
Section~\ref{sec:angular-remaining-core}, and use the same
notation for the core input and exit. Define
\begin{equation}
 \begin{split}
 \pi&=(\mu,u,w),\qquad \mu=\sqrt{f^2-1}-1,\\
 G_{\theta,\zeta}(\rho)&=(g,\widehat u,\widehat w)
             =\mathcal C(\pi),\qquad
 \xi_{\theta,\zeta}(\rho)=2/g,\\
 t_{\mathrm a}(\theta,\zeta,\rho)
       &=T+\tau_\downarrow(Y)+T_c(\pi).
 \end{split}
 \label{eq:angular-actual-return}
\end{equation}
Here $T_c$ is the first $W=1$ time from the downward
core exit, and $\mathcal C$ expresses that exit in the reflected
core frame.

\begin{theorem}
\label{thm:angular-actual-return}
There is $h_*>0$ such that, for each $0<h\leq h_*$ and
$L\geq0$, a constant $C_{h,L}>0$ can be chosen before
$q>3$ and $P>4$. At all sufficiently small scales,
uniformly for $|\theta|\leq L$, $0<\zeta\leq a^P$ and
$a\leq\rho\leq2a$, the return~\eqref{eq:angular-actual-return}
exists and has positive total time. The return state, phase
and total time are jointly $C^2$ on a neighborhood of each
such parameter triple. They satisfy
\begin{align}
 \frac1{2B_La}&\leq g\leq\frac{64}a,
       \qquad \widehat u,\widehat w>0,
       \notag\\
 \widehat u+\widehat w&\leq4096M_L\frac\zeta{a^3},
       \label{eq:angular-return-amplitudes}\\
 g'&<0,\qquad
 |\widehat u'|\leq\sqrt{\widehat u}\,|g'|,
 \qquad |\widehat w'|\leq\sqrt{\widehat w}\,|g'|,
       \label{eq:angular-return-cone}\\
 |\xi-F_{\theta,\zeta}|&\leq C_{h,L}a^2,
 \qquad |\xi'-F_{\theta,\zeta}'|\leq C_{h,L}a,
       \notag\\
 \frac1{8\sqrt3}&\leq\xi'
                 \leq\frac{2L+3}{\sqrt3}+1.
       \label{eq:angular-return-phase}
\end{align}
For $y=(\theta\rho,-\log\rho,-\log\zeta)$, the orbit identity is
\begin{equation}
 \iota_+(G_{\theta,\zeta}(\rho))
   =\mathsf S\operatorname{proj}
       \phi_{t_{\mathrm a}}\mathcal X_h(y).
 \label{eq:angular-return-orbit}
\end{equation}
\end{theorem}

\begin{proof}
Choose the input amplitude threshold in
Proposition~\ref{prop:angular-core-radial-data} below the
long-connection threshold
\eqref{eq:long-connection-cone-threshold}.
Proposition~\ref{prop:partial-connection-actual} gives
\begin{equation*}
 4\leq\mu,\qquad k/2\leq\mu<k,\qquad
 0<u\leq\epsilon/\mu,\quad0<w\leq\epsilon.
\end{equation*}
The preceding core passage and the connection are consecutive
segments of the same orbit. Their composition proves
\eqref{eq:angular-return-orbit}, and both event times are positive.

For the cone, make $C_{h,L}E_a\leq1$ in
\eqref{eq:angular-core-exit-cone}. Since $f'<0$, normalize
the parameter direction by $f'$ before applying
Proposition~\ref{prop:long-connection-cone}.
The connection's radial coordinate satisfies
$H(\mu+1,1)=f$, so the normalized vector has unit incoming
radial component. The two other components have absolute
values at most $\sqrt u$ and $\sqrt w$.
The proposition gives
\[
 \left|\frac{g'}{f'}-1\right|\leq\frac1{4\mu},\qquad
 \frac34\leq\frac{g'}{f'}\leq\frac54,
\]
and the two unit square-root cone inequalities.
Multiplying by $|f'|$ proves~\eqref{eq:angular-return-cone}.

The connection also satisfies
\[
 \mu/2\leq g\leq2\mu,\qquad
 0<\widehat u,\widehat w\leq w.
\]
Indeed, in its exit band $\mu-1/2\leq m_*\leq\mu+1/2$;
apply $g=\sqrt{(m_*-1)^2+1}$ and $\mu\geq4$.
For the walls, write $\ell=\log(1/w)\geq0$.
The exponential estimates~\eqref{eq:connection-output-decay}
give
\[
 \widehat u\leq u e^{-\mu\ell/2}\leq w,
 \qquad \widehat w\leq w e^{-2\ell/\mu}\leq w,
\]
using $u\leq1$ and $\mu/2\geq1$ in the first inequality.
Combine these bounds with $w\leq p$,
\eqref{eq:angular-core-amplitude-budget} and
\eqref{eq:angular-core-radius-direction} to obtain
\eqref{eq:angular-return-amplitudes}.

We turn to the phase comparison. Set $x=2/k$ and
\[
 R=\xi-\frac{x}{1-x},\qquad
 Q=\frac{x}{1-x}-x.
\]
The initial data satisfy every hypothesis of
Proposition~\ref{prop:partial-connection-phase}. Thus, for
constants depending only on the already chosen $K$,
\begin{equation}
 |R|\leq C_Ra^2(U+ap^2),\qquad
 |R'|\leq C_R'(U+ap).
 \label{eq:angular-connection-reciprocal-error}
\end{equation}
The exponents $q>3$, $P>4$ give, for $a\leq1$,
\[
 U+p\leq(32h+2048M_L)a.
\]
As $p\leq1$, the right sides of
\eqref{eq:angular-connection-reciprocal-error} are bounded
by fixed multiples of $a^2$ and $a$.
Also $0<x\leq1/2$, $x\leq B_La$, and
$0<x'\leq(2L+3)/\sqrt3+1$. The elementary identities
\[
 Q=\frac{x^2}{1-x},\qquad
 Q'=\frac{x(2-x)x'}{(1-x)^2}
\]
give $|Q|\leq2B_L^2a^2$ and
$|Q'|\leq8B_L[(2L+3)/\sqrt3+1]a$.
Since $\xi=x+Q+R$, adding
Theorem~\ref{thm:angular-projected-phase} proves the two
errors in~\eqref{eq:angular-return-phase}.
The lower slope follows by making $|\xi'-x'|\leq1/(8\sqrt3)$
and using $x'\geq1/(4\sqrt3)$. For the upper slope, compare
directly with $F'\leq(2L+3)/\sqrt3$ and make the total
derivative error at most one. All these constants are fixed
before $q,P$; only the final scale depends on them.

Finally, the initial polynomial family and the flow at the
fixed time $T$ are jointly smooth on ordinary neighborhoods
of their parameters. The constraint height is positive there.
The first downward crossing has a $C^2$ event germ, since
$V>1$ initially and the exit is transverse. Uniqueness of the
first event identifies that germ with the event in
\eqref{eq:angular-actual-return} on a whole neighborhood.
The map $f\mapsto\sqrt{f^2-1}-1$ is smooth there because
$f>1$. The connection time and state are $C^2$ at their
inputs with strictly positive walls. Composition gives the asserted
joint regularity, including at the radial endpoints.
\end{proof}

To exchange the two small walls, use the section reflection
\[
 \mathsf s(s,\beta_2,\beta_3)=(-s,\beta_3,\beta_2).
\]
It exchanges the two weak walls and commutes with the exact
flow through the axis reflection $\mathsf S$. Consequently
\eqref{eq:angular-return-orbit} also reads
\begin{equation}
 \iota_+(G_{\theta,\zeta}(\rho))
       =\operatorname{proj}
           \phi_{t_{\mathrm a}}\mathcal X_h(\mathsf s y).
 \label{eq:angular-reflected-return-orbit}
\end{equation}
Both original section points therefore reach the same
core coordinates at the same positive time, with the indicated
axis frames. This identity will allow one statistical family
to cover both possible orders of the small walls.

\subsection{Statistics along angular families}
\label{sec:angular-statistical-families}

The phase at the next entrance is strictly increasing along the
angular radial coordinate. We can therefore transfer the
statistical estimate to this coordinate, including at zero
shear. To do so, we first extend each returned curve to an
admissible graph and keep track of its amplitude cost.

For fixed $h,L,q,P,a$ as above, put
\begin{equation}
 I=[a,2a],\qquad
 \Lambda_a=[-L,L]\times(0,a^P],\qquad
 B_{a,\zeta}=6400M_L\frac\zeta{a^3}.
 \label{eq:angular-statistical-labels}
\end{equation}
For $\ell=(\theta,\zeta)\in\Lambda_a$, abbreviate the
returned state and phase by $G_\ell$ and $\xi_\ell$.

\begin{proposition}
\label{prop:angular-statistical-graphs}
There are positive $C^1$ functions
$\widetilde u_\ell,\widetilde w_\ell:\R\to\R$ such that
\begin{equation}
 \widetilde u_\ell+\widetilde w_\ell\leq B_{a,\zeta},\qquad
 |\widetilde u_\ell'|\leq\sqrt{\widetilde u_\ell},\qquad
 |\widetilde w_\ell'|\leq\sqrt{\widetilde w_\ell}.
 \label{eq:angular-extended-graph-bounds}
\end{equation}
The graph $\Gamma_\ell(r)=(r,\widetilde u_\ell(r),
\widetilde w_\ell(r))$ agrees with the actual output:
\begin{equation}
 \Gamma_\ell(g_\ell(\rho))=G_\ell(\rho),\qquad
 \widetilde u_\ell'(g_\ell(\rho))
       =\frac{\widehat u_\ell'(\rho)}{g_\ell'(\rho)},\qquad
 \widetilde w_\ell'(g_\ell(\rho))
       =\frac{\widehat w_\ell'(\rho)}{g_\ell'(\rho)}
 \label{eq:angular-extended-graph-match}
\end{equation}
for all $\rho\in I$. The two extended amplitudes and their
derivatives are jointly Borel in $(\ell,r)$.
For any prescribed $B_*>0$, the scale can be decreased so
that, on all labels and radial parameters,
\begin{equation}
 0<B_{a,\zeta}\leq B_*,\qquad
 g_\ell\geq4,\qquad 0<\xi_\ell<1,
 \qquad \Gamma_\ell(2/\xi_\ell)=G_\ell.
 \label{eq:angular-statistical-preparation}
\end{equation}
\end{proposition}

\begin{proof}
The radius $g_\ell$ is $C^2$ and strictly decreasing on
$I$, with nonzero ordinary derivatives at its endpoints.
It has a continuous inverse $j_\ell$ on
$J_\ell=[g_\ell(2a),g_\ell(a)]$, whose derivative is
$1/g_\ell'\circ j_\ell$, including one-sided derivatives
at the two endpoints. Define on this interval
\[
 u_\ell=\widehat u_\ell\circ j_\ell,\qquad
 w_\ell=\widehat w_\ell\circ j_\ell.
\]
The cone inequalities~\eqref{eq:angular-return-cone} give
$|u_\ell'|\leq\sqrt{u_\ell}$ and
$|w_\ell'|\leq\sqrt{w_\ell}$.
The sum of their amplitudes is at most
$4096M_L\zeta/a^3$. Apply the explicit extension of
Lemma~\ref{lem:positive-amplitude-extension} with cone
constant one. It preserves values and derivatives on the
closed interval, and multiplies the sum bound by $25/16$.
Since $(25/16)4096=6400$, this proves
\eqref{eq:angular-extended-graph-bounds}
and~\eqref{eq:angular-extended-graph-match}.

For measurability, the actual return is jointly $C^2$
on ordinary neighborhoods by
Theorem~\ref{thm:angular-actual-return}. Thus the endpoints
of $J_\ell$ are Borel functions of $\ell$.
The map $(\ell,\rho)\mapsto(\ell,g_\ell(\rho))$
is an injective Borel map between standard Borel spaces,
and its inverse on its image is Borel. The transported
radius graphs are consequently jointly Borel.
The interior-sampling formulas
\eqref{eq:shear-interior-sampling-step}--\eqref{eq:shear-interior-sampling-limits}
apply to these varying intervals: both endpoints are Borel,
the interval lengths are positive, and the one-sided
derivatives are continuous. They give Borel endpoint
values and slopes, as well as the clamped interior values
and slopes. The explicit square-root extension uses only
these data and Borel case distinctions. It follows that
the extensions and their derivatives are jointly Borel,
as claimed. This argument also permits extension by zero
off the Borel label set $\Lambda_a$.

Finally, $P>4$ and $a\leq1$ imply
\[
 B_{a,\zeta}\leq6400M_La^{P-3}\leq6400M_La.
\]
Choose the scale so this is at most $B_*$, and so that
$a\leq1/(8B_L)$. The lower radius bound in
\eqref{eq:angular-return-amplitudes} gives $g_\ell\geq4$.
Taking its reciprocal and using
\eqref{eq:angular-extended-graph-match} proves
\eqref{eq:angular-statistical-preparation}.
\end{proof}

Fix the statistical parameters
\[
 0<\eta\leq\delta,\qquad J\geq20,\qquad
 0<\sigma<1,\qquad 2J\sigma<1,
\]
where $\delta\leq1/40000$ is as in
Theorem~\ref{thm:era-graph-statistics}. Choose its
$B_*,B_{\mathrm{cap}}$ and use that $B_*$ in
Proposition~\ref{prop:angular-statistical-graphs}.
Define
\begin{equation}
 \mathcal F_\ell
   =\{\rho\in I:(B_{a,\zeta},G_\ell(\rho))
                         \notin\mathcal S_{\mathrm{stat}}\}.
 \label{eq:angular-radial-failure}
\end{equation}

\begin{theorem}
\label{thm:angular-radial-statistics}
At all sufficiently small scales, the relation
$\rho\in\mathcal F_\ell$ is jointly Borel on
$\Lambda_a\times I$. For every Borel $A\subset I$,
nonnegative Borel weight $\omega$ and constant $M_\omega\geq0$
with $\omega\leq M_\omega$ on $A$,
\begin{equation}
 \int_{A\cap\mathcal F_\ell}\omega\dd\rho
 \leq\min\left\{\int_A\omega\dd\rho,
                  640\sqrt3 M_\omega B_{a,\zeta}^{\sigma}\right\}.
 \label{eq:angular-radial-statistical-loss}
\end{equation}
For $\rho\in I\setminus\mathcal F_\ell$, each of the two
section points
\[
 y=(\theta\rho,-\log\rho,-\log\zeta),\qquad \mathsf s y
\]
has a statistical entrance at the positive actual time
$t_{\mathrm a}$. Their complete eras obey all six limits
of Theorem~\ref{thm:main}.
\end{theorem}

\begin{proof}
The pair $(B_{a,\zeta},G_\ell(\rho))$ is jointly Borel,
so~\eqref{eq:angular-radial-failure} is the inverse image
of the complement of the common Borel statistical set.
The graph $\Gamma_\ell$ is admissible at amplitude
$B_{a,\zeta}\leq B_*$, and
\eqref{eq:angular-statistical-preparation} identifies it
with the actual entrance on $I$.
Theorem~\ref{thm:angular-actual-return} gives
$\xi_\ell'\geq1/(8\sqrt3)$.
Apply Theorem~\ref{thm:radial-family-statistics}, or its
single-fiber estimate~\eqref{eq:radial-weighted-loss},
with this slope and the excluded phase length
$80B_{a,\zeta}^\sigma$. The coefficient is
$80/(1/(8\sqrt3))=640\sqrt3$.

Outside $\mathcal F_\ell$, the returned state belongs to
$\mathcal S_{\mathrm{stat}}$ by its definition.
Equations~\eqref{eq:angular-return-orbit}
and~\eqref{eq:angular-reflected-return-orbit} give the
two actual statistical entrances. The complete-era and
time-divergence conclusions follow from
Corollary~\ref{cor:complete-eras-from-survivor}.
\end{proof}

In particular,
\begin{equation}
 \lambda(\mathcal F_{\theta,\zeta})
       \leq\min\{a,640\sqrt3 B_{a,\zeta}^{\sigma}\}.
 \label{eq:angular-failed-length}
\end{equation}
The minimum retains the total radial length, which will
control the integral over the angular and weak-wall labels.

\subsection{Flux of the angular excluded set}
\label{sec:angular-failure-flux}

Changing from shear to angle removes one logarithmic factor
from the section measure. The remaining factor comes from
the smaller wall. We use the smaller of the radial loss bound
and the interval length. This bound is integrable against the
remaining factor, and the resulting flux is summable over all
small radial scales.

For $a>0$ introduce
\begin{equation}
 \Xi_a(\rho,\theta,t)
      =(\theta\rho,-\log\rho,-\log(2at)),
       \qquad \rho,t>0.
 \label{eq:angular-logarithmic-coordinates}
\end{equation}
The physical weak-wall label is $\zeta=2at$.
The derivative matrix and its determinant are
\begin{equation}
 D\Xi_a=
 \begin{pmatrix}
   \theta&\rho&0\\ -1/\rho&0&0\\ 0&0&-1/t
 \end{pmatrix},\qquad \det D\Xi_a=-1/t.
 \label{eq:angular-logarithmic-jacobian}
\end{equation}
The factor $\rho$ in the shear coordinate cancels the
radial logarithmic derivative $1/\rho$ exactly.
The map is injective: its second and third coordinates
determine $\rho,t$, and its first then determines $\theta$.
Thus, for any Borel set $A$ in the domain $\rho,t>0$,
its image is Borel and
\begin{equation}
 \Leb(\Xi_a(A))=\int_A\frac1t\dd\rho\dd\theta\dd t.
 \label{eq:angular-coordinate-volume}
\end{equation}
This follows from the injective Borel mapping theorem
and the change of variables formula.

Define the excluded set for the first wall order by
\begin{equation}
 E_a^+=\{(\theta\rho,-\log\rho,-\log\zeta):
       (\theta,\zeta)\in\Lambda_a,
       \ \rho\in\mathcal F_{\theta,\zeta}\}.
 \label{eq:angular-failure-section}
\end{equation}
When $a\leq1$ and $P>4$, every such label has $0<\zeta<2a$.
Consequently $E_a^+=\Xi_a(A_a)$, where
\[
 A_a=\{(\rho,\theta,t): |\theta|\leq L,\ 0<t<1,
       \ (\theta,2at)\in\Lambda_a,
       \ \rho\in\mathcal F_{\theta,2at}\}.
\]
Theorem~\ref{thm:angular-radial-statistics} makes $A_a$
Borel, and hence $E_a^+$ is Borel.

Put
\begin{equation}
 K_{\mathrm a}(L,\sigma)
       =640\sqrt3\,[102400(L+1)]^\sigma,
 \qquad
 C_1(K,\sigma)=\frac{1+\log K+2\sigma}{\sigma}.
 \label{eq:angular-flux-constants}
\end{equation}
For $L\geq0$ and $\sigma>0$, $K_{\mathrm a}\geq1$.
Since $M_L=8(L+1)$,
\begin{equation}
 B_{a,2at}=102400(L+1)a^{-2}t,\qquad
 640\sqrt3 B_{a,2at}^\sigma
                =K_{\mathrm a}a^{-2\sigma}t^\sigma.
 \label{eq:angular-normalized-budget}
\end{equation}

For any $K\geq1$, $\sigma>0$ and $0<a\leq1$, the
one-variable identity~\eqref{eq:clipped-logarithmic-one} gives
\begin{align}
 \int_0^1\frac{\min\{a,Ka^{-2\sigma}t^\sigma\}}t\dd t
   &=\frac a\sigma
        \bigl[1+\log K+(1+2\sigma)|\log a|\bigr]\notag\\
   &\leq C_1(K,\sigma)a(1+|\log a|).
 \label{eq:angular-clipped-logarithm}
\end{align}
Here $Ka^{-2\sigma}\geq a$. For the inequality, expand
$(1+\log K+2\sigma)(1+|\log a|)$; the difference
from the preceding bracket is $2\sigma+\log K\,|\log a|$.

\begin{proposition}
\label{prop:angular-failure-flux}
Choose the statistical parameters and sufficiently small
scales as in Theorem~\ref{thm:angular-radial-statistics}.
If also
\[
 0<h\leq1/8,\qquad a\leq h/16,\qquad 2La\leq1/8,
\]
then
\begin{equation}
 \mu_h(E_a^+)\leq
       6L C_1(K_{\mathrm a},\sigma)a(1+|\log a|).
 \label{eq:angular-positive-failure-flux}
\end{equation}
The Borel symmetric set $E_a=E_a^+\cup\mathsf s E_a^+$
satisfies
\begin{equation}
 \mu_h(E_a)\leq
       12L C_1(K_{\mathrm a},\sigma)a(1+|\log a|).
 \label{eq:angular-two-order-failure-flux}
\end{equation}
Every point of either selected wall order outside $E_a$
has the statistical entrance of
Theorem~\ref{thm:angular-radial-statistics}.
\end{proposition}

\begin{proof}
Use~\eqref{eq:angular-coordinate-volume} and Tonelli's
theorem, integrating first in $\rho$. For a valid label,
\eqref{eq:angular-failed-length} and
\eqref{eq:angular-normalized-budget} bound that integral
by $\min\{a,K_{\mathrm a}a^{-2\sigma}t^\sigma\}/t$.
For an invalid label the integral is zero. Enlarging the
label domain to $[-L,L]\times(0,1)$ therefore gives
\[
 \Leb(E_a^+)\leq
   2L\int_0^1\frac{\min\{a,K_{\mathrm a}a^{-2\sigma}t^\sigma\}}t\dd t.
\]
All integrals are nonnegative, so no finiteness assumption
is needed for this calculation.

On $E_a^+$, $|s|\leq2La\leq1/8$ and both weak walls
are at most $2a\leq h/8$. The density calculation in
Lemma~\ref{lem:small-section-flux-bounds} uses precisely
these smallness bounds and gives $w_h\leq3$ on the chart.
More generally, any Borel set satisfying these bounds
has $\mu_h$-measure at most three times its Lebesgue
measure, since $\mu_h$ is restricted to $\mathcal D_h$.
Multiplying the preceding integral by three and applying
\eqref{eq:angular-clipped-logarithm} proves
\eqref{eq:angular-positive-failure-flux}.

Reflection preserves $\mu_h$ by
\eqref{eq:section-reflection-measure}, giving
\eqref{eq:angular-two-order-failure-flux}.
If $y=(\theta\rho,-\log\rho,-\log\zeta)$ is selected,
membership in $E_a^+$ is equivalent to
$\rho\in\mathcal F_{\theta,\zeta}$, by injectivity of
the coordinate map. Since $\mathsf sE_a=E_a$, a point outside
$E_a$ has its radial parameter outside the corresponding
$\mathcal F_{\theta,\zeta}$ in either wall order. The two orbit identities of
Section~\ref{sec:angular-actual-return} finish the proof.
\end{proof}

For $a_j=d2^{-(j+1)}$ with $0<d\leq1$, the elementary
geometric sums used in~\eqref{eq:dyadic-logarithmic-sum} give
\begin{equation}
 \sum_{j\geq0}a_j(1+|\log a_j|)
       =d(1+|\log d|+2\log2).
 \label{eq:angular-dyadic-logarithm}
\end{equation}
Indeed, $|\log a_j|=|\log d|+(j+1)\log2$, and
$\sum2^{-(j+1)}=1$, $\sum(j+1)2^{-(j+1)}=2$.
Thus the Borel set $E_d^{\mathrm a}=\bigcup_{j\geq0}E_{a_j}$
has finite flux
\begin{equation}
 \mu_h(E_d^{\mathrm a})\leq
   12L C_1(K_{\mathrm a},\sigma)
                   d(1+|\log d|+2\log2).
 \label{eq:angular-dyadic-failure-flux}
\end{equation}
Every scale uses its own fixed time $T_j=(q/2)\log(1/a_j)$
and the same statistical parameters and cap. A single
sufficiently small upper bound on $d$ makes all the
preceding estimates valid at every $a_j$.

\subsection{Statistical entrances on the whole small section}
\label{sec:whole-small-section}

The angular families cover the region where shear is at most
a fixed multiple of the larger weak wall. Points not selected
by the weak-wall power condition occupy a finite logarithmic
strip. Adding that strip to the excluded set gives
coverage of the entire angular region. Together with the
dominant-shear construction, this covers the whole small section.

As before, write $n_i=e^{-\beta_i}$. For $L\geq0$, $a>0$
and $P\geq0$, define
\begin{equation}
 \mathcal U_a^{\mathrm a}
   =\{y:a\leq\max(n_2,n_3)\leq2a,\quad
       |s|\leq L\max(n_2,n_3),\quad a^P<\min(n_2,n_3)\}.
 \label{eq:angular-unselected-region}
\end{equation}
This is a Borel set. Under $h\leq1/8$, $a\leq h/16$
and $2La\leq1/8$, it has flux
\begin{equation}
 \mu_h(\mathcal U_a^{\mathrm a})
               \leq24LP\log2\,a|\log a|.
 \label{eq:angular-unselected-flux}
\end{equation}
To prove this, first suppose $n_2\geq n_3$. Its coordinates lie
in the box
\[
 [-2La,2La]\times[-\log(2a),-\log a]
                       \times[0,P|\log a|].
\]
The first wall interval has logarithmic width $\log2$;
the lower bound on the other wall gives the last interval.
If $n_3\geq n_2$, interchange the two logarithmic coordinates.
Each box has volume $4LP\log2\,a|\log a|$. On
$\mathcal U_a^{\mathrm a}$ both walls are at most $2a\leq h/8$
and $|s|\leq1/8$, so the density estimate in the proof of
Proposition~\ref{prop:angular-failure-flux} gives the factor
three. Summing the two boxes proves
\eqref{eq:angular-unselected-flux}, also when $L=0$.
At the dyadic scales,
\begin{equation}
 \mu_h\left(\bigcup_{j\geq0}\mathcal U_{a_j}^{\mathrm a}\right)
      \leq24LP\log2\,d(|\log d|+2\log2).
 \label{eq:angular-unselected-dyadic-flux}
\end{equation}

The full angular region is
\begin{equation}
 \mathcal B^{\mathrm a}(d,L)
   =\{y:\max(n_2,n_3)\leq d,\quad
                  |s|\leq L\max(n_2,n_3)\}.
 \label{eq:full-angular-region}
\end{equation}
The larger wall is strictly positive, so the half-open
annuli $a_j<\max(n_2,n_3)\leq2a_j$ partition this set.
Outside $\mathcal U_{a_j}^{\mathrm a}$, the smaller wall
is at most $a_j^P$. There are exactly the two representations
needed for the angular families. If $n_2\geq n_3$, set
\[
 \rho=n_2,\qquad \zeta=n_3,\qquad \theta=s/n_2.
\]
Then $y=(\theta\rho,-\log\rho,-\log\zeta)$.
If $n_3\geq n_2$, set
$\rho=n_3$, $\zeta=n_2$, $\theta=-s/n_3$;
then $y=\mathsf s(\theta\rho,-\log\rho,-\log\zeta)$.
In either case $|\theta|\leq L$,
$0<\zeta\leq a_j^P$ and $\rho\in[a_j,2a_j]$.
No division by the shear is used.

\begin{theorem}
\label{thm:full-angular-region-statistics}
There are statistical thresholds $\delta>0$ and, for each
$0<\eta\leq\delta$, $J\geq20$ and
$0<\sigma<1$ with $2J\sigma<1$, a cap
$0<B_{\mathrm{cap}}<1$ and a height $h_*>0$ with the
following property. For $0<h\leq h_*$, $L\geq0$,
$q>3$ and $P>4$, every sufficiently small $d>0$ admits
a Borel set $F_d^{\mathrm a}$ satisfying
\begin{equation}
 \mu_h(F_d^{\mathrm a})\leq
     K_A(L)\,d(1+|\log d|+2\log2),\qquad
 K_A(L)=12L C_1(K_{\mathrm a}(L,\sigma),\sigma)+24LP\log2.
 \label{eq:full-angular-region-flux}
\end{equation}
Every $y\in\mathcal B^{\mathrm a}(d,L)\setminus F_d^{\mathrm a}$
belongs to $\mathcal D_h$, and $\mathcal X_h(y)$ has a
statistical entrance with these parameters and cap.
\end{theorem}

\begin{proof}
Choose the statistical constants from
Theorem~\ref{thm:angular-radial-statistics}. After fixing
$h,L,q,P$, choose $d$ below the common radial threshold,
$h/16$, and $1/[16(L+1)]$. All dyadic scales then satisfy
the conditions of the preceding flux estimates. Put
\[
 F_d^{\mathrm a}=E_d^{\mathrm a}\cup
                         \bigcup_{j\geq0}\mathcal U_{a_j}^{\mathrm a}.
\]
The two unions are Borel. Add
\eqref{eq:angular-dyadic-failure-flux}
and~\eqref{eq:angular-unselected-dyadic-flux}, enlarging
the latter logarithmic factor by one, to obtain
\eqref{eq:full-angular-region-flux}.

For a point outside $F_d^{\mathrm a}$, choose the annulus
of its larger wall and use the representation above.
The actual angular-return theorem places the corresponding
point in the constraint chart. The chart domain is preserved
by $\mathsf s$, so the same holds in the other wall order.
Exclusion from $E_{a_j}$ gives the actual statistical entrance
by Proposition~\ref{prop:angular-failure-flux}.
\end{proof}

The angular and shear constructions may initially select
different upper amplitude caps. They nevertheless use the
same return branches when their statistical parameters
$\eta,J,\sigma$ agree.

\begin{lemma}
\label{lem:statistical-cap-monotonicity}
Fix $\eta,J,\sigma$. If $B_1\leq B_2$, then the survivor
set and the common statistical set for cap $B_1$ are contained
in their counterparts for cap $B_2$. A common initial pair
$(B,Y)$ has the same finite histories, digits and phases
under either cap. In particular a statistical entrance for
cap $B_1$ remains a statistical entrance for cap $B_2$.
\end{lemma}

\begin{proof}
In the definition of a selected input, the cap appears only
in the inequality $B\leq B_{\mathrm{cap}}$. Increasing it
enlarges the domain of each selected input and leaves the actual
branch and amplitude update unchanged. Induction over a
finite word therefore enlarges every prefix domain. Taking
the union over words of each length and then the intersection
over lengths proves the survivor inclusion.

For a common surviving pair, both words of any given length
belong to the prefix domains for cap $\max(B_1,B_2)$.
Uniqueness of the finite history makes those words equal.
Their successive letters, actual return states and reciprocal
radius phases are consequently equal. In particular their
continued fraction codes are identical. Membership of that
code in the fixed Gauss typical set proves the inclusion
of $\mathcal S_{\mathrm{stat}}$.
The time and axis frame of a statistical entrance do not
change, giving the last assertion.
\end{proof}

Define
\begin{equation}
 \mathcal B(d)=\{y:|s|\leq d,\quad\max(n_2,n_3)\leq d\}.
 \label{eq:whole-small-section}
\end{equation}
This is Borel, and
\begin{equation}
 \mathcal B(d)\subset
       \mathcal B^{\mathrm a}(d,128)
         \cup\mathcal B^{\mathrm s}(d,1/128).
 \label{eq:whole-small-section-cover}
\end{equation}
Indeed, either $|s|\leq128\max(n_2,n_3)$, or
$|s|>128\max(n_2,n_3)>0$ and both weak walls are
at most $|s|/128$.
The two regions meet along their common boundary, as shown in
Figure~\ref{fig:section-coverage}. The distinction is between
directions in the same physical section; it determines which
parameter supplies a nondegenerate phase derivative.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.92\textwidth]{figures/section-coverage.pdf}
\caption{The two regions covering the small section. Write
$r=\max(n_2,n_3)>0$ and project the section coordinates to $(s,128r)$.
Above the two boundary rays, $|s|\leq128r$ gives the angular region
$\mathcal B^{\mathrm a}(d,128)$; below them, $r\leq|s|/128$ gives the
shear region $\mathcal B^{\mathrm s}(d,1/128)$.
Both include the boundary rays. The outer restrictions $|s|\leq d$
and $r\leq d$ are omitted to display the relative sizes.
The arrows illustrate variation of $s$ with both walls fixed and
variation of the larger wall with $s/r$ and the smaller wall fixed.
The projection suppresses the smaller wall and its ordering; the
construction treats both orderings.}
\label{fig:section-coverage}
\end{figure}
\FloatBarrier

\begin{theorem}[Statistical entrances on the whole small section]
\label{thm:whole-small-section-statistics}
There is $0<\delta\leq1/40000$ such that, for every
$0<\eta\leq\delta$, $J\geq20$ and $0<\sigma<1$ with
$2J\sigma<1$, one can choose $0<B_{\mathrm{cap}}<1$
and $h_*>0$ as follows. For every $0<h\leq h_*$,
$q>3$, $D>4$ and $P>6D+2$, there are $d_*>0$
and $C>0$ such that every $0<d\leq d_*$ admits a
Borel set $F_d$ with
\begin{equation}
 \mu_h(F_d)\leq C d(1+|\log d|)^2<\infty.
 \label{eq:whole-small-section-failure-flux}
\end{equation}
Every $y\in\mathcal B(d)\setminus F_d$ lies in
$\mathcal D_h$, and $\mathcal X_h(y)$ has a statistical
entrance for the common parameters and cap.
\end{theorem}

\begin{proof}
Take the minimum of the angular and shear statistical
thresholds. For the chosen $\eta,J,\sigma$, let their
caps be $B_A,B_S$ and set
$B_{\mathrm{cap}}=\max(B_A,B_S)<1$.
Take the smaller height threshold and the smaller scale
threshold from Theorems~\ref{thm:full-angular-region-statistics}
and~\ref{thm:full-shear-region-statistics}, with
$L=128$ and $\varepsilon=1/128$.
The exponent condition implies $P>4$, as required for
the angular part. Put $F_d=F_d^{\mathrm a}\cup F_d^{\mathrm s}$.

Let $K_S=66C_{\log}(K_\sigma,\sigma)+132P^2$ be the
coefficient in~\eqref{eq:full-shear-region-flux}.
Since $\log2\leq1$,
\[
 1+|\log d|+2\log2\leq3(1+|\log d|)^2.
\]
Subadditivity gives~\eqref{eq:whole-small-section-failure-flux}
with $C=3K_A(128)+K_S>0$.
For every point outside $F_d$, the cover
\eqref{eq:whole-small-section-cover} selects an angular
or shear statistical entrance. Lemma~\ref{lem:statistical-cap-monotonicity}
places it in the common cap without changing its orbit
or statistical sequence.
\end{proof}

Theorem~\ref{thm:whole-small-section-statistics} supplies
the finite-flux exceptional set needed for the capture
argument of Section~\ref{sec:capture-by-expanding-returns}.
It covers zero shear and arbitrarily unequal positive weak
walls. We next establish repeated visits in the finitely
many axis frames and transfer the capture conclusion to
arbitrary transverse sections.

\section{Recurrence and global era statistics}
\label{sec:global-era-statistics}

It remains to establish the recurrence required for capture and to make
one choice valid for all physical initial sections. Uniform avoidance
of Taub would force bounded era digits, a null possibility by the local
statistics. Deep Taub visits give repeated crossings of a fixed finite
section family. We combine these crossings with capture and then
transport a single exceptional set along the flow.

\subsection{Uniform Taub avoidance and bounded era lengths}
\label{sec:compact-phase-exclusion}

For sufficiently small transverse walls, uniform avoidance of the Taub
points separates core radii from the ends of an era. We use this separation
to continue its finite histories and bound their digits. The local
coding estimates then give a null set of such core entrances.

Write $\mathcal I(r,u,w)$ for the physical state whose projective
coordinates are $\iota_+(r,u,w)$. We say that a physical state has
\emph{uniform Taub avoidance at distance $\epsilon$} if
\begin{equation}
 \dist(\phi_tq,T_i)\geq\epsilon
       \qquad(t\geq0,\ i=1,2,3),
 \label{eq:uniform-taub-avoidance}
\end{equation}
where distance is Euclidean in the normalized variables. This
property is preserved by forward time shifts and by axis permutations.

\begin{lemma}
\label{lem:core-even-separation}
There are $\delta>0$ and $C\geq1$ such that, for each $\epsilon>0$,
one can choose $0<\rho\leq1/16$ with the following property.
If $Y=(r,u,w)$ satisfies
\[
 u,w>0,\qquad u+w\leq\frac{\delta}{1+r},\qquad
 C(u+w)\leq\rho/4,
\]
and $\mathcal I(Y)$ satisfies~\eqref{eq:uniform-taub-avoidance}, then
\begin{equation}
 |r-2n|>\rho/2\qquad(n\geq1).
 \label{eq:core-even-separation}
\end{equation}
\end{lemma}

\begin{proof}
First consider the single-wall orbit starting at radius two. On its
descending part its projective state is
\[
 (1-\sqrt{4-v^2},0,v,0),\qquad v\downarrow0.
\]
The inverse formula~\eqref{eq:projective-inverse} shows that these
states tend to $T_2$. Every positive $v$ on this part is reached in
finite positive original time. Choose one such time at which the
distance is less than $\epsilon$. Continuous dependence of the
physical flow at this fixed time gives $0<\rho\leq1/16$ such that
\begin{equation}
 |r-2|\leq\rho,\quad |u|,|w|\leq\rho
 \quad\Longrightarrow\quad
 \dist(\phi_T\mathcal I(r,u,w),T_2)<\epsilon.
 \label{eq:near-two-finite-visit}
\end{equation}
This comparison uses a neighborhood of the initial state at the
same fixed time $T$.

We next record the amplitude estimate that permits a finite sequence
of reflections to reach this neighborhood. After decreasing $\delta$,
Lemma~\ref{lem:core-reflection-step} applies whenever
$r\geq63/16$ and $b=u+w\leq\delta/(1+r)$. Its core exit radius obeys
$|R-r|\leq1/16$, so $R\geq31/8$. If
$G(Y)=(r',u',w')$ and $b'=u'+w'$, its conclusions give
\[
 3/2\leq r-r'\leq5/2,\qquad
 0<u'\leq u,\quad0<w'\leq w,\quad
 b'\leq e^{-c/r}b.
\]
Since $1-e^{-c/r}\geq(c/r)/(1+c/r)$ and $r\geq2$,
\[
 \frac b r\leq\frac{1+c/2}{c}(b-b').
\]
Thus the same lemma, with a larger $C\geq1$, yields
\begin{equation}
 |r'-(r-2)|\leq C(b-b').
 \label{eq:reflection-paid-phase}
\end{equation}
Each step is an actual positive-time passage, followed by an axis
permutation, so it preserves~\eqref{eq:uniform-taub-avoidance}.

Suppose now that $|r-2n|\leq\rho/2$. Starting from $Y_0=Y$, construct
$Y_{j+1}=G(Y_j)$ for $j<n-1$, and put $b_j=u_j+w_j$.
Induction using~\eqref{eq:reflection-paid-phase} gives
\begin{equation}
 b_j\leq b_0,\quad r_j\leq r_0,\quad
 |r_j-(r_0-2j)|\leq C(b_0-b_j)\leq\rho/4.
 \label{eq:near-even-prefix}
\end{equation}
For each step that must be taken, $j\leq n-2$, and hence
$r_j\geq4-3\rho/4\geq63/16$. Also
$b_j\leq\delta/(1+r_0)\leq\delta/(1+r_j)$. These inequalities
justify the induction.
At $j=n-1$,~\eqref{eq:near-even-prefix} gives
$|r_j-2|\leq3\rho/4$, while $u_j,w_j\leq b_0\leq\rho$.
Equation~\eqref{eq:near-two-finite-visit} contradicts the avoidance
property at this actual point of the orbit. The argument also covers
$n=1$, when no reflection is taken.
\end{proof}

For $N\in\N$ and $0<\gamma<1/4$, define the compact range of radii
\begin{equation}
 \mathcal K_{N,\gamma}
 =\{(r,u,w):2+2\gamma\leq r\leq2N,\quad
             \gamma\leq r/2-\lfloor r/2\rfloor\leq1-\gamma\}.
 \label{eq:compact-era-phase}
\end{equation}
The transverse amplitudes are restricted separately.

\begin{proposition}
\label{prop:avoidance-compact-phase}
For each $\epsilon>0$, there are $N$, $0<\gamma<1/4$ and $B_0>0$
such that every $Y=(r,u,w)$ with
\[
 r\geq2-\gamma/2,\qquad u,w>0,\qquad u+w\leq B_0,
\]
whose physical state satisfies~\eqref{eq:uniform-taub-avoidance},
belongs to $\mathcal K_{N,\gamma}$.
\end{proposition}

\begin{proof}
For $r\geq1$ and $0\leq u,w\leq1/100$, put
$m=1+\sqrt{r^2-1}$ and $D_0=4+m^2+u^2+w^2$. The denominator in
\eqref{eq:projective-inverse} is
$D=D_0-2(u+uw+w)\geq D_0/2>0$, and $D_0\geq r^2$.
Direct substitution gives
\begin{equation*}
 \dist(\mathcal I(Y),T_1)^2
       =\frac{12D_0}{D^2}\leq\frac{48}{r^2}.
\end{equation*}
Thus avoidance implies $r<K:=8/\epsilon$.

Take $\rho,C,\delta$ from Lemma~\ref{lem:core-even-separation}, and set
\[
 \gamma=\rho/4,\qquad N=\lceil K/2\rceil,\qquad
 B_0=\min\{1/100,\delta/(1+K),\rho/(4C)\}.
\]
The assumed lower bound on $r$ is greater than one, so the preceding
estimate applies. The lemma excludes every positive even integer by
a distance greater than $\rho/2$. At $2$ the alternative below
$2-\rho/2$ is incompatible with $r\geq2-\rho/8$; hence
$r\geq2+2\gamma$. Dividing the separation inequalities by two
separates $r/2$ from every positive integer by at least $\gamma$.
Zero and the negative integers are already farther away. Applying
these bounds to $\lfloor r/2\rfloor$ and its successor proves
\eqref{eq:compact-era-phase}.
\end{proof}

\begin{lemma}
\label{lem:compact-histories-survive}
Fix the parameters of the selected era return, $N$, and
$0<\gamma<1/4$. For sufficiently small $B_*>0$, suppose
$0<B\leq B_*$, $u,w>0$, and $u+w\leq B$.
If the endpoint of every existing finite selected history from
$(B,Y)$ belongs to $\mathcal K_{N,\gamma}$, then $(B,Y)$ survives
indefinitely and all its selected digits are at most $N$.
\end{lemma}

\begin{proof}
Choose $B_*\leq B_{\mathrm{cap}}$, $B_*<1$, below the era estimate
threshold and such that
\[
 b^\sigma<\min\{\gamma/4,1/(N+2)\}
                      \qquad(0<b\leq B_*).
\]
At an endpoint $X=(r,u,w)\in\mathcal K_{N,\gamma}$ with amplitude
bound $b$, put $a=\lfloor r/2\rfloor$ and $\beta=b^\sigma$.
Then $1\leq a\leq N$, $a-1<\lfloor1/\beta\rfloor$, and the
entrance inequalities~\eqref{eq:era-selected-entrance} hold.
The actual output phase $y$ satisfies
\[
 |y-(r/2-a)|<\beta/4.
\]
Since $r/2-a\in[\gamma,1-\gamma]$, both
$y-2\beta$ and $1-2\beta-y$ exceed $7\gamma/16$.
Thus the return is selected and its positive output walls have sum
at most $b^{4/3}$.

Starting with the empty history, this extends a history of length
$n$ to one of length $n+1$. Its amplitude is
$B_n=B^{(4/3)^n}\leq B\leq B_*$, and the assumed compactness applies
at its endpoint. Histories therefore exist at every finite length.
The definition~\eqref{eq:era-state-survivors} gives survival, and
uniqueness of selected histories identifies these digits with the
survivor digits. Their bound follows from $a\leq N$ at every step.
\end{proof}

\begin{proposition}
\label{prop:taub-avoiding-core-null}
For each $\epsilon>0$, there is $B_*>0$ such that, for
$0<B\leq B_*$, the set
\begin{equation}
 \mathcal A_{\epsilon,B}
 =\{(x,u,w):0<x<1,\ u,w>0,\ u+w\leq B,
       \ \mathcal I(2/x,u,w)\text{ satisfies }
                  \eqref{eq:uniform-taub-avoidance}\}
 \label{eq:taub-avoiding-core-set}
\end{equation}
has three-dimensional outer Lebesgue measure zero.
\end{proposition}

\begin{proof}
Use Proposition~\ref{prop:avoidance-compact-phase} to choose $N,\gamma$.
Choose $B_*$ below its amplitude threshold and those for the actual
era return and Lemma~\ref{lem:compact-histories-survive}.
Along every existing finite selected history the amplitude bound
decreases. The actual orbit identity preserves avoidance, and the
next radius is greater than two. Induction therefore places each
endpoint in $\mathcal K_{N,\gamma}$. The lemma gives a survivor
with bounded digits.

For any admissible graph, almost every survivor has a Gauss-typical
code, by the coding measure estimate used in
Theorem~\ref{thm:era-graph-statistics}. Such a code cannot have bounded
digits: for every fixed $N$, the limiting frequency of a digit at
least $N+1$ is $\log(1+1/(N+1))/\log2>0$. Consequently the bounded
digit survivors have zero phase length on every admissible graph.

The set of bounded digit survivors in entrance state space is Borel.
Indeed, on the Borel survivor set its defining condition is
$\bigcup_N\bigcap_n\{a_n\leq N\}$, and the digits are Borel by
Proposition~\ref{prop:era-state-coding}. Fixing positive $u,w$ with
$u+w\leq B$ gives the admissible constant graph $r\mapsto(r,u,w)$.
Its phase slice of this Borel set is null. All other slices are
empty after imposing the amplitude conditions. Tonelli's theorem
now gives a null set in $(x,u,w)$ coordinates containing
$\mathcal A_{\epsilon,B}$, as required.
\end{proof}

The nullity follows from the local statistics on continued survivors.
The next two steps use product decay to find such entrances and
transfer this nullity to initial sections.

\subsection{A growing wall away from Taub}
\label{sec:late-wall-entrance}

We now bring a physical orbit into the core coordinates of the preceding
subsection. Throughout this step the orbit is assumed to stay at least
$\epsilon>0$ from every Taub point. Decay of the pairwise wall products
will make the transverse core amplitudes as small as needed.

For $\Delta\geq0$, write
\begin{equation}
 \mathcal P_\Delta(q):\quad
        4N_i(q)N_j(q)\leq\Delta^2\quad(i\ne j).
 \label{eq:small-pairwise-products}
\end{equation}
The constraint immediately gives, when $\Delta\leq1/4$,
\begin{equation}
 p^2+s^2+N_1^2+N_2^2+N_3^2
       \leq1+\tfrac32\Delta^2\leq35/32,
       \qquad |p|<17/16.
 \label{eq:pair-product-state-bound}
\end{equation}

\begin{lemma}[Leaving a dominant wall]
\label{lem:dominant-wall-exit}
Let $0<\nu\leq1/4$ and $0\leq\Delta\leq\nu/8$.
If~\eqref{eq:small-pairwise-products} holds on an interval of length
$5/\nu^2$, then that interval contains a point at which all three
walls are less than $\nu$.
\end{lemma}

\begin{proof}
If the walls are initially below $\nu$, there is nothing to prove.
Otherwise permute axes so that $n=N_1\geq\nu$ initially, and write
$b=N_2$, $c=N_3$. As long as $n\geq\nu$,
\[
 b+c\leq\frac{\Delta^2}{2n}\leq\frac{\nu}{128}
                                      \leq\frac n{16}.
\]
The first shear equation can be written exactly as
\[
 p'=(p-2)n^2+(1+p)(b-c)^2+(1-2p)n(b+c).
\]
Using~\eqref{eq:pair-product-state-bound}, the three terms are bounded
above by $-15n^2/16$, $3n^2/256$, and $n^2/4$, respectively.
Their sum is at most $-n^2/2\leq-\nu^2/2$.
The bound $|p|<17/16$ makes a stay of length $5/\nu^2$ impossible.
There is therefore a time $T$ in the interval with $n(T)<\nu$.

By continuity, between the initial time and $T$ the wall takes the
value $(\nu+n(T))/2\in[\nu/2,\nu)$. At this time the product bounds
give $b+c\leq\Delta^2/\nu<\nu$. All three walls are then strictly
below $\nu$.
\end{proof}

\begin{lemma}[One growing direction]
\label{lem:away-wall-growth-gap}
For each $\epsilon>0$, there are $0<\nu_0\leq1/4$ and $0<c\leq1$
such that every constrained state with $0\leq N_i\leq\nu_0$ and
$\dist(q,T_i)\geq\epsilon$ has exactly one wall rate at least $c$;
the other two are at most $-c$.
\end{lemma}

\begin{proof}
Let $\lambda_i=N_i'/N_i$, interpreted by their polynomial formulas
also when a wall vanishes. On the Kasner circle the rates are
$-1+2p$, $-1-p+\sqrt3s$, and $-1-p-\sqrt3s$.
The circle identity $p^2+s^2=1$ shows that exactly one is positive
and two are negative away from the three Taub points. For example,
if $p>1/2$ the first is positive and
$3s^2<(1+p)^2$ makes the other two negative. If $-1<p<1/2$, the
sign of $s$ distinguishes the other two possibilities.

Define the continuous margin
\[
 m(q)=\max_i\min\bigl(\lambda_i(q),\{-\lambda_j(q):j\ne i\}\bigr).
\]
On the compact constrained set with $0\leq N_i\leq1$ and all Taub
distances at least $\epsilon$, the function
$\max(m,N_1+N_2+N_3)$ is strictly positive. At a point where the
wall sum is zero this follows from the Kasner calculation; elsewhere
it follows from the sum itself. Choose a positive lower bound $d$,
and put $\nu_0=\min(1/4,d/6)$ and $c=\min(1,d)$.
When $N_i\leq\nu_0$, their sum is at most $d/2$, so $m\geq d$.
This proves the assertion. If the compact set is empty, the assertion
is vacuous and any positive sufficiently small constants suffice.
\end{proof}

\begin{proposition}[A transverse fixed-height entrance]
\label{prop:late-fixed-wall-entrance}
Choose $\nu_0,c$ as above. Let $0<\nu\leq\nu_0$ and
$0\leq\Delta\leq\nu/8$. If $q\in\M$ satisfies uniform Taub avoidance
and $\mathcal P_\Delta(\phi_tq)$ for all $t\geq0$, then there are
$s\in[0,5/\nu^2]$, $T>s$, and an axis $i$ such that all walls are
less than $\nu$ at $s$, and $T$ is their first subsequent arrival
at height $\nu$. Only the $i$th wall arrives, and
\[
 N_i'(T)=\lambda_i(T)\nu\geq c\nu>0.
\]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:dominant-wall-exit} supplies $s$. Until the first
height-$\nu$ arrival, Lemma~\ref{lem:away-wall-growth-gap} applies.
Its growing index is constant on every connected time interval:
a change would force one continuous rate to pass through zero,
contrary to the gap. Hence one wall grows at least exponentially
with rate $c$, and the other two decrease strictly.

There must be an arrival in finite time. Indeed, if no wall reached
$\nu$, the same index would remain growing for all future time and
$N_i(t)\geq N_i(s)e^{c(t-s)}$ would contradict $N_i(t)<\nu$.
Continuity of the maximum of the walls gives a first arrival, and
the two decreasing walls remain strictly below their values at $s$.
The rate gap persists at the endpoint, proving transversality.
\end{proof}

\subsection{Late entrances into a compact core range}
\label{sec:late-physical-core}

At the growing-wall entrance just obtained, the other walls are
quadratically small in $\Delta$. A projection preserving the dominant
wall height puts this state near a compact family of exact single-wall
solutions. Continuous dependence on initial data over a finite time
interval then gives a core entrance on the original orbit.

Suppose $q=(p,s,n,b,c)\in\M$, $0<n\leq1/4$, and
$\mathcal P_\Delta(q)$ holds with $\Delta\leq n/8$. Define
\begin{equation}
 \ell=\sqrt{\frac{1-n^2}{p^2+s^2}},\qquad
 \bar q=(\ell p,\ell s,n,0,0).
 \label{eq:single-wall-physical-projection}
\end{equation}
The constraint gives
\[
 0\leq p^2+s^2-(1-n^2)
      =2n(b+c)-(b-c)^2\leq\Delta^2,
 \qquad 15/16\leq p^2+s^2\leq2.
\]
Here nonnegativity follows from $b+c\leq n/128\leq2n$.
Thus $0\leq\ell\leq1$, the projected state has constraint one,
and $1-\ell\leq2\Delta^2$. Since $|p|,|s|\leq2$,
\begin{equation}
 \begin{split}
 |\ell p-p|,\ |\ell s-s|&\leq4\Delta^2,\\
 \dist(\bar q,q)&\leq2\Delta^2/n,\\
 |\lambda_1(\bar q)-\lambda_1(q)|&\leq9\Delta^2.
 \end{split}
 \label{eq:single-wall-projection-errors}
\end{equation}
For the distance bound, each of the four nonzero coordinate errors
is at most $\Delta^2/n$, using $n\leq1/4$ and
$b+c\leq\Delta^2/(2n)$. For the last inequality use the exact identity
\[
 \lambda_1(\bar q)-\lambda_1(q)
       =p^2+s^2-(1-n^2)+2(\ell p-p).
\]

Suppose in addition that $\lambda_1(q)\geq c_0>0$, every Taub
distance is at least $\epsilon$, and
\begin{equation}
 n^2\leq c_0/4,\quad \Delta^2\leq c_0/18,\quad
 n\leq\epsilon^2/32,\quad 2\Delta^2/n\leq\epsilon/2.
 \label{eq:single-wall-reference-smallness}
\end{equation}
Then $\lambda_1(\bar q)\geq c_0/2$ and $\bar p>1/2$.
Order the two stable axes so that the transformed state is
\[
 z=\left(-\frac{\bar p+\sqrt3|\bar s|}{2},
          \frac{\sqrt3\bar p-|\bar s|}{2},0,n,0\right).
\]
Its height $A=1+z_p$ is positive. If its projective coordinates are
$(M,0,v,0)$ and $k^2=(M-1)^2+v^2$, direct substitution gives
\begin{equation}
 (M-1)A=2\bar p-1>0,\qquad
 k^2 A=4A+4\sqrt3|\bar s|.
 \label{eq:ordered-single-wall-identities}
\end{equation}
In particular $k\geq2$. Axis permutations preserve Euclidean
distance. Since $\bar q$ is at least $\epsilon/2$ from all Taub
points and $\dist(z,T_1)^2=2A$, we have $A\geq\epsilon^2/8$.
Also $A\leq2$, and $(3+M^2+v^2)A=6$. These formulas imply
\begin{equation}
 2\leq k<8/\epsilon,\qquad n/2\leq v\leq1/2,
 \qquad (M,0,v,0)=(1+\sqrt{k^2-v^2},0,v,0).
 \label{eq:physical-compact-reference}
\end{equation}
For the upper bound on $v$, use $v=\sqrt3n/A$ and
$n\leq\epsilon^2/32$. For $k$, use $k^2<3+M^2+v^2$.

\begin{lemma}
\label{lem:compact-physical-core}
Fix $K$ and $a>0$. There are $\delta>0$ and $C\geq1$ such that
every constrained physical state within Euclidean distance $e\leq\delta$
of the reference family
\[
 \mathcal Q(k,v)=\operatorname{proj}^{-1}
       (1+\sqrt{k^2-v^2},0,v,0),\qquad
       2\leq k\leq K,\quad a\leq v\leq1/2,
\]
has a first positive upward $V=1$ arrival in this frame, at a time
$T\leq C$. Its endpoint satisfies $A>0$, $M>1$,
\begin{equation}
 |\sqrt{(M-1)^2+1}-k|\leq Ce,
 \qquad N_2\geq n_K:=\frac{\sqrt3}{4+(1+K)^2}.
 \label{eq:compact-physical-core-estimate}
\end{equation}
The arrival is transverse, and its time and state are locally $C^2$
in ordinary physical initial coordinates.
\end{lemma}

\begin{proof}
Each reference solution reaches $V=1$ with $M=1+\sqrt{k^2-1}>1$.
The entrance construction of Sections~\ref{sec:entrance-phase-transport}
and~\ref{sec:entrance-variation} gives a valid first arrival on an
ordinary neighborhood of each reference initial state. Composing
with the smooth projective coordinate maps gives $C^2$ time,
projective endpoint, physical endpoint and radius there.
The reference initial states form a compact set. Cover it by finitely
many smaller balls whose doubled balls remain in these neighborhoods.
Bound the derivatives of these four observables on the larger balls
and apply the mean value estimate along line segments. A common
positive radius and a common constant $C$ then control their values
and their differences from the reference values.

At the reference endpoint $M\geq2$ and
\[
 N_2=\frac{2\sqrt3}{4+(1+\sqrt{k^2-1})^2}\geq2n_K.
\]
Reduce $\delta$ until $C\delta\leq\min(1/2,n_K)$.
The physical wall lower bound and $M>1$ follow. The actual first
arrival, its direction, and positivity of $A$ hold on the same
neighborhoods by their construction. This proves all the assertions
for one and the same event.
\end{proof}

\begin{proposition}
\label{prop:late-small-compact-core}
Fix $\epsilon>0$. There are $N$ and $0<\gamma<1/4$ such that, for
every $B>0$, the following holds. If $q\in\M$ eventually stays at
least $\epsilon$ from all Taub points and
\begin{equation}
 N_i(\phi_tq)N_j(\phi_tq)\longrightarrow0\qquad(i\ne j),
 \label{eq:pair-product-decay}
\end{equation}
then, after every prescribed time $R$, its orbit has a positive-time
upward core entrance in some ordered frame, with
\[
 Y=(r,u,w)\in\mathcal K_{N,\gamma},\qquad
 u,w>0,\quad u+w\leq B.
\]
The physical core state satisfies uniform Taub avoidance at distance
$\epsilon$.
\end{proposition}

\begin{proof}
Choose $N,\gamma,B_0$ from
Proposition~\ref{prop:avoidance-compact-phase}.
Choose the growth constants $\nu_0,c_0$ of
Lemma~\ref{lem:away-wall-growth-gap}, and fix
\[
 0<\nu\leq\min\{\nu_0,c_0/4,\epsilon^2/32\}.
\]
After a sufficiently late time $s_0\geq\max(0,R)$, avoidance holds
and $\mathcal P_\Delta$ holds forever, where $\Delta>0$ may be
chosen arbitrarily small before choosing $s_0$.
Proposition~\ref{prop:late-fixed-wall-entrance} gives a later growing
wall of height $\nu$. Permute it to the first axis.
For sufficiently small $\Delta$, conditions
\eqref{eq:single-wall-reference-smallness} hold. The projection and
ordering above put the actual state within $2\Delta^2/\nu$ of the
compact reference family with $K=8/\epsilon$ and $a=\nu/2$.
Lemma~\ref{lem:compact-physical-core} supplies the actual upward
core, with a radius error at most $C_1\Delta^2$ and $N_2\geq n_K$.

At this core, $V=1$ means $A=\sqrt3N_2$. Consequently
\begin{equation*}
 u+w=\frac{N_1+N_3}{N_2}
       \leq\frac{\Delta^2}{2N_2^2}
       \leq\frac{\Delta^2}{2n_K^2}.
\end{equation*}
Choose $\Delta$ further so that $C_1\Delta^2\leq\gamma/2$ and the
last bound is at most $\min(B,B_0)$. The reference radius is at least
two, so the actual radius is at least $2-\gamma/2$.
The actual endpoint inherits avoidance from the original orbit.
Proposition~\ref{prop:avoidance-compact-phase} now places it in
$\mathcal K_{N,\gamma}$. Both passages have positive elapsed time,
so their final arrival is strictly later than $R$. All frames used
are among the six fixed axis permutations.
\end{proof}

\subsection{Taub recurrence in transverse measure}
\label{sec:taub-recurrence-in-measure}

The late core entrance turns the null set of uniformly avoiding core
states into a statement on every transverse section. We first explain
the measure transfer, since an arbitrary union over arrival times
would not preserve measure zero.

\begin{lemma}
\label{lem:transverse-null-target}
Let $C:U\to\M$ be a $C^1$ transverse chart, with $U\subset\R^3$
open. Let $Z$ be a null set in the coordinates of a core or fixed-wall
section, in any ordered frame. The set of $y\in U$ whose orbit meets $Z$ at a transverse
arrival has outer Lebesgue measure zero. The arrival time may have
either sign, provided it belongs to the maximal interval of the
orbit.
\end{lemma}

\begin{proof}
At any such pair $(y_0,t_0)$, transversality at the target and the
implicit function theorem give a local arrival time $t(y)$ and a
$C^1$ map $R(y)$ to target coordinates. It is a local diffeomorphism.
Indeed, differentiation of the actual arrival gives
\[
 D(C_{\mathrm{target}}\circ R)[v]
  =D\phi_{t(y)}(C(y))DC[v]+F(\phi_{t(y)}C(y))Dt[v].
\]
Contracting the constraint volume with $F$ removes the second term.
The remaining flux is a nonzero multiple of the initial transverse
flux, by~\eqref{eq:section-flux-transport}. Thus $\det DR\ne0$,
as in Proposition~\ref{prop:local-arrival-measure}.
A local $C^1$ inverse sends null sets to null sets, by covering its
domain by countably many compact subsets on which it is Lipschitz.
Hence $R^{-1}Z$ is locally null.

Cover the set of arrival pairs in $U\times\R$ by these open
neighborhoods. Second countability gives a countable subcover.
In each neighborhood the source coordinates of all relevant pairs
belong to the corresponding null set $R^{-1}Z$. Their countable
union contains every source point under consideration.
\end{proof}

We will also use the four-dimensional version of this observation.
If $C:U\subset\R^3\to\M$ is $C^1$ and $Z\subset U$ is null, then
\begin{equation}
 \operatorname{Sat}(C(Z))
   =\{\phi_t(C(z)):z\in Z,\ t\in I(C(z))\}
 \label{eq:full-orbit-saturation}
\end{equation}
is null in every regular four-dimensional chart of $\M$.
The relevant source points lie in $Z\times\R$, a four-dimensional
null set by Tonelli. The orbit map is $C^1$ on its open domain.
For any linear $P:\R^5\to\R^4$, its composition with $P$ therefore
sends this null set to a null set, using a countable local Lipschitz
cover. If $C_4$ is a regular four-dimensional chart, choose $P$ to
be a left inverse of $DC_4$ at a given point. Then $P\circ C_4$ is
a local diffeomorphism, so the chart preimage of the saturation
is locally null. A countable cover proves the assertion.

\begin{proposition}
\label{prop:eventual-avoidance-null}
Fix $\epsilon>0$. The set of $q\in\M$ satisfying
\eqref{eq:pair-product-decay} and eventually remaining at distance
at least $\epsilon$ from all Taub points is null on every $C^1$
transverse section and in every regular four-dimensional chart.
\end{proposition}

\begin{proof}
Choose $B>0$ so that Proposition~\ref{prop:taub-avoiding-core-null}
applies. Proposition~\ref{prop:late-small-compact-core} shows that
each orbit in question reaches, in one of the six frames, a core
whose phase coordinates $(x,u,w)$ belong to
$\mathcal A_{\epsilon,B}$. Its arrival is transverse.

The change from these coordinates to physical core coordinates is
$C^1$ on $0<x<1$ wherever the inverse projective denominator is
nonzero. The actual core points satisfy that condition, since
$A>0$. Hence their images in any core section coordinates form a
null set. Apply Lemma~\ref{lem:transverse-null-target} to each of
the six frames. Their finite union proves the assertion on arbitrary
transverse charts. For four-dimensional charts use
\eqref{eq:full-orbit-saturation} for the same six null sources.
The inverse flow from the core entrance recovers the original point,
so these saturations contain the whole set in the proposition.
\end{proof}

Let $\mathcal G$ consist of the Taub subspaces together with the
eventually uniformly avoiding trajectories:
\begin{equation}
 \begin{split}
 \mathcal G=\mathcal T\ \cup\ \{q\in\M:\;&\text{there exist }
       \epsilon>0,\ R\geq0\text{ such that}\\[-2pt]
       &\dist(\phi_tq,T_i)\geq\epsilon
                         \text{ for every }t\geq R\text{ and }i\}.
 \end{split}
 \label{eq:geometric-exception}
\end{equation}

\begin{theorem}
\label{thm:geometric-exception-null}
The set $\mathcal G$ is Borel and invariant throughout every maximal
existence interval. It is null on every $C^1$ transverse section and
in every regular four-dimensional chart. Every $q\in\M\setminus\mathcal G$
satisfies~\eqref{eq:pair-product-decay}, lies outside all Taub
subspaces, and has arbitrarily late visits to arbitrarily small
neighborhoods of the Taub points.
\end{theorem}

\begin{proof}
The Taub subspaces are closed relative to $\M$ and invariant.
For the first subspace, this also follows from
$\mathcal T_1=\{q:\mathsf S q=q\}$: commutation with the flow and
uniqueness show that the fixed point condition holds at one time
if and only if it holds at every existing time.
The second set in~\eqref{eq:geometric-exception} equals
\begin{equation*}
 \bigcup_{n,m\in\N}\ \bigcap_{t\geq m}\ \bigcap_{i=1}^3
  \{q\in\M:\dist(\phi_tq,T_i)\geq1/(n+1)\}.
\end{equation*}
For fixed $n,m$, the intersection is closed relative to $\M$,
because every positive-time flow map is continuous there.
Only the two outer unions need be countable. This proves Borel
measurability. The eventual condition is unchanged by any fixed
shift of time within a maximal interval, proving invariance.

We verify nullity of $\mathcal T_1$ on a transverse chart $C$.
At a point of this subspace, $s=0$, $N_2=N_3$ and $s'=0$.
If $D(s\circ C)$ vanished, every vector in the determinant defining
the transverse flux, including $q/2$ and $F(q)$, would have zero
$s$ component. The flux would vanish, a contradiction.
Thus each such point lies on a regular level of the scalar function
$s\circ C$. The implicit function theorem and a countable cover
make its zero set null in three dimensions. Repeat in the other
two frames. For four-dimensional nullity, parametrize the ambient
first Taub subspace by $(p,n,b)\mapsto(p,0,n,b,b)$. After any linear
projection to $\R^4$, its image is the smooth image of a null
coordinate hyperplane in $\R^4$. The same local inverse argument
just used for~\eqref{eq:full-orbit-saturation} proves nullity in
every regular chart. Axis permutations give the other two subspaces.

Outside $\mathcal T$, Proposition~\ref{prop:attractor} supplies
\eqref{eq:pair-product-decay}. For each $n$, apply
Proposition~\ref{prop:eventual-avoidance-null} with
$\epsilon=1/(n+1)$. The countable union covers the eventually
avoiding part of $\mathcal G$ outside $\mathcal T$, proving nullity.
Finally, negating eventual avoidance says precisely that for every
$\epsilon>0$ and every $R$ there are $t\geq R$ and $i$ with
$\dist(\phi_tq,T_i)<\epsilon$.
\end{proof}

Recurrence near Taub follows from product decay, the actual core
construction, and the exclusion of bounded digit survivors.

\subsection{A fixed section before a deep Taub visit}
\label{sec:deep-taub-crossings}

We locate a crossing of wall height $h$ before a deep Taub visit
by controlling a transverse radius backwards along the final part
of the approach. The estimate remains valid when the two weak walls
are equal or the shear vanishes.

Write $n=N_1$, $b=N_2$, $c=N_3$, and set
\begin{equation}
 \mathfrak r^2=s^2+(b-c)^2,\qquad
 \mathcal L=\tfrac12(\mathfrak r^2)'
       =ss'+(b-c)(b'-c').
 \label{eq:taub-transverse-radius}
\end{equation}
The zero set of $\mathfrak r^2$ is $\mathcal T_1$.
On the constraint, substitution of the equations gives the polynomial
identity
\begin{equation}
 \begin{split}
 (1-p)\mathcal L={}&-p(b-c)^2\mathfrak r^2\\
 &+n\bigl[(n-2(b+c))((1-p)\mathfrak r^2-(b-c)^2)
                       +(1-p)\sqrt3s(b-c)\bigr].
 \end{split}
 \label{eq:taub-radial-polynomial}
\end{equation}

\begin{lemma}[Backward control of the transverse radius]
\label{lem:taub-radius-backward}
On an orbit interval where $p\leq-1/2$, $n\geq0$ and
$n^2+b^2+c^2\leq2$, the function
$\mathfrak r^2e^{-8n}$ is nondecreasing. If its endpoints are $a\leq b_0$
and $n(a)\leq h\leq1/16$, then
\begin{equation}
 \mathfrak r^2(a)\leq2\mathfrak r^2(b_0).
 \label{eq:taub-backward-factor}
\end{equation}
\end{lemma}

\begin{proof}
Put $A_0=(1-p)\mathfrak r^2-(b-c)^2\geq0$.
The wall bound gives $b+c\leq2$, so $n-2(b+c)\geq-4$.
Also $\sqrt3s(b-c)\geq-\mathfrak r^2$, since the corresponding
quadratic form is nonnegative. Therefore the bracket in
\eqref{eq:taub-radial-polynomial} is at least
$-5(1-p)\mathfrak r^2$. Its first term is nonnegative, and division
by $1-p>0$ yields $\mathcal L\geq-5n\mathfrak r^2$.
The dominant wall rate satisfies
\[
 \lambda_1=-p^2-s^2+2p\leq-5/4.
\]
Consequently
\[
 (\mathfrak r^2e^{-8n})'
   =(2\mathcal L-8\lambda_1n\mathfrak r^2)e^{-8n}\geq0.
\]
Between the endpoints this gives
$\mathfrak r^2(a)\leq\mathfrak r^2(b_0)e^{8(n(a)-n(b_0))}$.
The exponential is at most $e^{1/2}\leq2$, proving the bound.
\end{proof}

\begin{proposition}[Crossing before a deep visit]
\label{prop:deep-taub-crossing}
Let $0<h\leq1/16$, $0<d<h/8$, and $0<\epsilon<d/4$.
Suppose an orbit segment $[a,b_0]$ in $\M$ satisfies
\[
 \mathcal P_{d/4}(\phi_tq)\quad(a\leq t\leq b_0),\qquad
 \mathfrak r^2(\phi_aq)>4\epsilon^2,\qquad
 \dist(\phi_{b_0}q,T_1)\leq\epsilon.
\]
There is $c_0\in(a,b_0)$ with
\begin{align}
 N_1(c_0)&=h,&p(c_0)&<-1/2,&|s(c_0)|&<d,\notag\\
 N_2(c_0),N_3(c_0)&<d,&
 \mathfrak r^2(c_0)&\leq2\mathfrak r^2(b_0),&
 N_1'(c_0)&\leq-5h/4.
 \label{eq:deep-taub-crossing}
\end{align}
\end{proposition}

\begin{proof}
The distance identity
\begin{equation*}
 \dist(q,T_1)^2=(1+p)^2+\mathfrak r^2+n^2+2bc
\end{equation*}
implies at $b_0$ that $p<-1/2$, $n<h$, and
$\mathfrak r^2\leq\epsilon^2$. Consider the last closed interval
$[c_0,b_0]$ on which $p\leq-1/2$ and $n\leq h$. More explicitly,
apply continuity to $f(t)=\max(p(t)+1/2,n(t)-h)$ and take the
left endpoint of its final nonpositive interval. Either $c_0=a$
or $f(c_0)=0$.

Equation~\eqref{eq:pair-product-state-bound} bounds the sum of wall
squares by two throughout the segment. Lemma~\ref{lem:taub-radius-backward}
therefore gives
\[
 \mathfrak r^2(c_0)\leq2\mathfrak r^2(b_0)\leq2\epsilon^2.
\]
The initial radius condition rules out $c_0=a$.
At $c_0$ the constraint reads
\[
 p^2+\mathfrak r^2+n^2-2n(b+c)=1.
\]
If $p=-1/2$, its left side is at most
$1/4+2\epsilon^2+h^2<1$, a contradiction. Thus $p<-1/2$ there,
and the boundary condition forces $n=h$.

The radius bound gives $|s|<d$ and $(b-c)^2\leq2\epsilon^2$.
The product bound gives $4bc\leq d^2/16$. Hence
\[
 (b+c)^2=(b-c)^2+4bc
           \leq2\epsilon^2+d^2/16<d^2.
\]
Both weak walls are less than $d$. Finally
$n'=\lambda_1h\leq-5h/4$, which also makes this a transverse
downward crossing of the fixed main wall.
\end{proof}

\begin{corollary}
\label{cor:late-fixed-axis-crossings}
Suppose $q\in\M$ has $\mathfrak r^2(q)>0$, satisfies
\eqref{eq:pair-product-decay}, and approaches $T_1$ arbitrarily
closely at arbitrarily late times. For every $0<h\leq1/16$,
$0<d<h/8$, $R\in\R$ and $\zeta>0$, there is a time
$c_0>\max(R,0)$ satisfying~\eqref{eq:deep-taub-crossing}, with
$\mathfrak r^2(c_0)<\zeta$.
\end{corollary}

\begin{proof}
Choose $a>\max(R,0)$ so late that $\mathcal P_{d/4}$ holds from $a$
onwards. The radius at $a$ is positive: its zero set is the fixed
point set of $\mathsf S$, and flow uniqueness makes that set invariant
in both time directions. Choose
\[
 0<\epsilon\leq\min\{d/8,\mathfrak r(a)/4,\sqrt\zeta/4\}.
\]
Take $b_0\geq a+1$ with $\dist(\phi_{b_0}q,T_1)<\epsilon$ and apply
Proposition~\ref{prop:deep-taub-crossing}. Its radius estimate is
at most $2\epsilon^2<\zeta$, and its crossing time is greater than
$a$.
\end{proof}

\subsection{Repeated visits to the small section family}
\label{sec:recurrent-axis-sections}

We use three copies of the small section, one for each choice of
dominant wall. This finite family accommodates the Taub point visited
by an orbit without changing the section height or its transverse
size along that orbit.

For $i=1,2,3$, let $A_i$ be the axis permutation interchanging axis
$1$ with axis $i$, with $A_1$ the identity. These are among the six
ordered frames and are involutions. Define
\begin{equation}
 \mathcal X_{i,h}(y)=A_i^{-1}\mathcal X_h(y),\qquad
 E=\mathcal B(d)\cap\mathcal D_h,
 \qquad
 \Sigma_{h,d}=\bigcup_{i=1}^3\mathcal X_{i,h}(E),
 \label{eq:small-axis-section-family}
\end{equation}
where $\mathcal B(d)$ is~\eqref{eq:whole-small-section}.
We retain the label $i$ when using section coordinates, and give the
disjoint coordinate space $\{1,2,3\}\times E$ the measure
\begin{equation}
 \mu_{\mathrm{ax}}(H)=\sum_{i=1}^3\mu_h(H_i),\qquad
 H_i=\{y:(i,y)\in H\}.
 \label{eq:axis-family-measure}
\end{equation}
For $d<h/8$ the physical images are disjoint: in the $i$th image
the $i$th wall is $h$, while both other walls are less than $h$.
Each individual chart is injective, so the labeled chart is injective
as well.

\begin{theorem}[Recurrence of the section family]
\label{thm:small-axis-recurrence}
Let $0<h\leq1/16$ and $0<d<h/8$. Every
$q\in\M\setminus\mathcal G$ meets $\Sigma_{h,d}$ at arbitrarily
late times. More precisely, there is a fixed $i$ such that, for every
$R$ and $\zeta>0$, some $t>\max(R,0)$ has
\[
 \phi_tq=\mathcal X_{i,h}(s,\beta_2,\beta_3),\qquad
 |s|<d,\quad e^{-\beta_2},e^{-\beta_3}<d,
\]
and the squared transverse Taub radius in this frame is less than
$\zeta$. In particular, for $\mu_{\mathrm{ax}}$-almost every point
of the labeled section family, the original flow has infinitely
many future intersections with this family.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:geometric-exception-null}, the orbit has pairwise
product decay and arbitrarily late visits to the union of arbitrarily
small Taub neighborhoods. At least one fixed Taub point has this
property. Otherwise, for each of the three points one could choose
a radius and a starting time after which its neighborhood is never
visited. The minimum of the radii and the maximum of the starting
times would contradict the visits to the union.

Use $A_i$ to send this fixed Taub point to $T_1$. It preserves the
Euclidean metric, permutes the wall products, and commutes with the
flow. The initial transverse radius in this frame is positive,
since $q\notin\mathcal T$. Corollary~\ref{cor:late-fixed-axis-crossings}
gives the asserted crossings in that frame. Their negative shear
coordinate $p$ and the constraint reconstruct exactly the negative
square root in $\mathcal X_h$. Taking
$\beta_j=-\log N_j$ therefore gives the claimed chart coordinates.

Each $\mathcal X_{i,h}$ is a smooth transverse chart on
$\mathcal D_h$. The pullback of $\mathcal G$ is null by
Theorem~\ref{thm:geometric-exception-null}, and remains null for
$\mu_h$, whose density is positive and finite there.
Outside these three null sets, the first part gives unbounded
future hitting times and hence infinitely many intersections.
\end{proof}

This supplies the recurrence required by the capture argument.
The remaining step is to apply capture on the labeled section family,
choose its successful core entrances measurably, and remove one
invariant null set for all initial sections at once.

\subsection{Measurable statistical entrances on the whole section}
\label{sec:measurable-statistical-entrances}

The local constructions give actual statistical entrances together
with their times and axis frames. We now choose these data on the
whole small section. Two details are useful: the initial amplitude
can be made smaller than any prescribed positive bound, and all
successful points use one Borel choice of entrance data.

\begin{lemma}[Restriction of the amplitude cap]
\label{lem:survivor-cap-restriction}
Suppose $(B,Y)$ is a survivor with cap $B_0$, and
$0<B\leq B_1\leq1$. Then it is a survivor with cap $B_1$, with
identical digits, states and phases. In particular, a statistical
survivor remains statistical after this change of cap.
\end{lemma}

\begin{proof}
The selected entrance and return conditions
\eqref{eq:era-selected-entrance}--\eqref{eq:era-selected-return}
depend on the cap only through the upper bound on the amplitude.
At the end of a history of length $n$ that amplitude is
$B^{(4/3)^n}\leq B\leq B_1$. Thus every existing history for cap
$B_0$ is also a history for cap $B_1$, with the same return states.
This proves survival. Uniqueness of selected histories identifies
the digits and phases. Equivalently, compare both histories under
the larger cap, as in Lemma~\ref{lem:statistical-cap-monotonicity}.
\end{proof}

Fix the era parameters in their allowed range. A statistical entrance
datum at a physical state $q$ is a tuple
\begin{equation}
 (A,T,B,Y),\qquad T>0,\quad
 (B,Y)\in\mathcal S_{\mathrm{stat}},\qquad
 \iota_+(Y)=\operatorname{proj}(A\phi_Tq),
 \label{eq:statistical-entrance-data}
\end{equation}
where $A$ is one of the six ordered frames.

\begin{proposition}
\label{prop:borel-small-section-entrance}
There are $B_{\mathrm{cap}}\in(0,1)$ and $h_*>0$ such that, for
each $0<h\leq h_*$ and each $b_*>0$, one can choose $d>0$ with
$d<h/8$, a Borel set $F\subset\mathcal B(d)$ with $\mu_h(F)<\infty$,
and a Borel function $W$ assigning statistical entrance data to every
$\mathcal X_h(y)$ with $y\in\mathcal B(d)\setminus F$.
Its amplitude satisfies $B(y)\leq b_*$.
\end{proposition}

\begin{proof}
Fix the exponents $q=50$, $D=90$, $P=550$ in the small-section
constructions. They satisfy $q>3$, $D>4$, $P>6D+2$.
Take $\varepsilon=1/128$ and $L=128$, and choose a common cap
for the shear and angular statistical sets as in
Theorem~\ref{thm:whole-small-section-statistics}.

We specify a countable partition on which the actual entrance
formulas can be used. In the open section
\[
 \mathcal B^\circ(d)=\{y:|s|<d,\ \max(n_2,n_3)<d\},
 \qquad n_j=e^{-\beta_j},
\]
use shear coordinates when $\max(n_2,n_3)\leq\varepsilon|s|$,
and angular coordinates otherwise. The radial variable is
$r=|s|$ in the first case and $r=\max(n_2,n_3)$ in the second.
Discard the countable set of radial levels
$r=d2^{-j-1}$, and use the unique open interval
$(a,2a)$ with $a=d2^{-j-1}$ containing $r$.
In the shear part the sign of $s$ distinguishes two pieces.
In the angular part take the order $n_2\geq n_3$ on one piece and
$n_3>n_2$ on the other. Their parameters are respectively
\[
 (r,\theta,\zeta)=(n_2,s/n_2,n_3),\qquad
 (r,\theta,\zeta)=(n_3,-s/n_3,n_2).
\]
Here $|\theta|<L$. The negative shear piece uses the reflected
positive shear family, including the exchange of its two wall labels.
These are disjoint Borel pieces with explicit Borel inverses.

On each piece exclude points where the smaller-wall selection
condition $\min(n_2,n_3)\leq a^P$ fails, or where the output
pair $(B,Y)$ is outside the common statistical set. These conditions
are Borel by the joint regularity and measurability proved for the
two families. An excluded point satisfying the selection condition belongs to the
corresponding radial excluded set estimated in
Sections~\ref{sec:small-section-shear-region}
and~\ref{sec:whole-small-section}; an unselected point belongs to
the finite logarithmic regions estimated there. Cap monotonicity
ensures the same containment when the common cap is larger than
the cap used for either estimate.

Add the discarded radial levels and the outer boundary
$\mathcal B(d)\setminus\mathcal B^\circ(d)$ to $F$.
These sets are null in logarithmic coordinates. Each radial level
is contained in the union of the four coordinate levels
$s=\pm a$, $n_2=a$, $n_3=a$; the outer boundary is contained in
the analogous levels with $a=d$. Thus they also have zero $\mu_h$
measure. The regional bounds give
\[
 \mu_h(F)\leq C_h d(1+|\log d|)^2<\infty.
\]
Decrease $d$ so that the whole section lies in $\mathcal D_h$ and
all local constructions apply.

On a successful shear piece the initial amplitude bound is
$800n_2n_3/a^4\leq800a$. On an angular piece it is
$6400M_L\zeta/a^3\leq51200(L+1)a$, with $M_L=8(L+1)$.
Since $a\leq d$, decreasing $d$ once more makes both bounds at
most $b_*$. This does not change the common cap.

The entrance time, state and amplitude are jointly Borel on each
selected parameter domain; the frame takes one of finitely many
values. Compose them with the explicit piece inverses and use the
corresponding formula on each successful piece. A countable Borel
partition makes the resulting function $W$ Borel. Extend it by a
fixed tuple elsewhere. The orbit identities for both shear
signs and both wall orders give~\eqref{eq:statistical-entrance-data}
at every successful point.
\end{proof}

The partition gives a Borel choice of entrance and preserves the
return identities and measure estimates on each piece.

\subsection{Global capture and a common invariant exception}
\label{sec:global-statistical-capture}

Choose $h\leq1/16$ and $d<h/8$ as in
Proposition~\ref{prop:borel-small-section-entrance}. In the labeled
section family~\eqref{eq:small-axis-section-family}, let
\[
 \mathcal F=\{(i,y):y\in E\cap F\},\qquad
 \mathcal H=(\{1,2,3\}\times E)\setminus\mathcal F.
\]
The excluded set has finite measure, since
$\mu_{\mathrm{ax}}(\mathcal F)\leq3\mu_h(F)<\infty$.
Every point of $\mathcal H$ has the Borel statistical entrance
obtained by conjugating $W(y)$ by its axis frame.

\begin{lemma}
\label{lem:axis-family-capture}
For $\mu_{\mathrm{ax}}$-almost every point of the labeled section
family with infinitely many future intersections, some nonnegative
time reaches $\mathcal H$.
\end{lemma}

\begin{proof}
The first-return construction of
Section~\ref{sec:measurable-first-returns} applies to this finite
family. To check this explicitly, choose the source and target
labels in each local arrival relation. There are only nine such
pairs. The negative shear bound on every target is uniform, so the
crossings have no finite-time accumulation, just as in
Lemma~\ref{lem:finite-section-crossings}. Their first positive
arrival is attained. The countable event neighborhoods and the
least-time selection therefore give a Borel first return $R$.

The physical section images are disjoint, so orbit uniqueness makes
this labeled return injective. Axis permutations preserve the
constraint volume and flux. On each local branch its weighted
Jacobian $j$ is consequently the same positive-time multiplier
as in~\eqref{eq:arrival-weighted-jacobian}, and $j>1$.
Partitioning the return domain into countably many Borel branch
pieces gives
\[
 \mu_{\mathrm{ax}}(R(B))=\int_B j\,d\mu_{\mathrm{ax}}
\]
for every Borel subset $B$ of that domain.

Apply the capture argument of
Section~\ref{sec:capture-by-expanding-returns} to $\mathcal F$.
The set whose legitimate iterates all remain in $\mathcal F$ is
forward invariant and has finite measure. Strictness of $j>1$
forces its measure to be zero. Its finite backward iterates are
also null by the change of variables formula.
Finally, infinitely many actual intersections are equivalent to
indefinitely continuing first returns: local finiteness orders
the hitting times, and on a bounded interval permits only finitely
many of them. Thus almost every recurrent point reaches the
successful set, possibly at time zero.
\end{proof}

\begin{lemma}
\label{lem:borel-null-saturation}
If $Z\subset\mathcal D_h$ is Borel and has zero three-dimensional
Lebesgue measure, then
$\operatorname{Sat}(\mathcal X_{i,h}(Z))$ is a Borel invariant subset
of $\M$, null on every transverse section and in every regular
four-dimensional chart.
\end{lemma}

\begin{proof}
The domain of the map
\[
 (y,t)\longmapsto\phi_t(\mathcal X_{i,h}(y))
\]
is open, and the map is locally injective. At time zero its derivative
has the three independent section tangents and the complementary
flow direction; at any other existing time the flow transports
this rank-four property. The inverse function theorem in constraint
coordinates gives local injectivity. Cover the domain by countably
many such open sets. On each, the image of its Borel intersection
with $Z\times\R$ is Borel, by the Borel image theorem for continuous
injective maps between standard Borel spaces. Their union is the
full saturation, so it is Borel.

The maximal-flow composition and inverse identities show that
membership in the saturation is unchanged at every existing time.
It lies in $\M$ because the physical phase space is invariant.
Its transverse nullity follows from
Lemma~\ref{lem:transverse-null-target}, applied to the reverse
arrival from an arbitrary transverse section to $\mathcal X_{i,h}(Z)$.
Its four-dimensional nullity is~\eqref{eq:full-orbit-saturation}.
\end{proof}

\begin{theorem}[Global statistical entrance]
\label{thm:common-global-entrance}
For every prescribed $b_*>0$, there are a Borel invariant set
$\Z\subset\M$, containing $\mathcal G$ and null on all transverse
sections and in all regular four-dimensional charts, and a Borel
choice of statistical entrance data~\eqref{eq:statistical-entrance-data}
for every $q\in\M\setminus\Z$, with amplitude $B(q)\leq b_*$.
\end{theorem}

\begin{proof}
For a labeled section point $z=(i,y)$, consider the property that
pairwise product decay along its orbit implies a nonnegative-time
arrival in $\mathcal H$. Theorem~\ref{thm:small-axis-recurrence}
and Lemma~\ref{lem:axis-family-capture} imply this property almost
everywhere on the section family. For each label choose a Borel
Lebesgue-null set $Z_i\subset E$ containing every point where it
fails. Such a hull exists because the points without such an arrival
have outer measure zero; zero flux and zero coordinate volume agree on $\mathcal D_h$,
where $w_h$ is positive. Define
\begin{equation*}
 \Z=\mathcal G\ \cup\ \bigcup_{i=1}^3
               \operatorname{Sat}(\mathcal X_{i,h}(Z_i)).
\end{equation*}
Theorem~\ref{thm:geometric-exception-null} and
Lemma~\ref{lem:borel-null-saturation} give all its stated properties.

If $q\notin\Z$, Theorem~\ref{thm:small-axis-recurrence} gives a
future intersection $\phi_sq=\mathcal X_{i,h}(y)$, $y\in E$.
This point is outside the saturation of $Z_i$, and hence $y\notin Z_i$.
The orbit has product decay by Proposition~\ref{prop:attractor},
and this condition is unchanged by a finite time shift. By the
defining property outside $Z_i$, a later nonnegative time reaches
$\mathcal H$. Thus every $q\notin\Z$ reaches the same fixed
successful target.

It remains to make the entrance choice Borel in $q$. The time-zero
case is retained. For any physical point reaching $\mathcal H$,
its nonnegative hitting times have an attained least element:
in a compact time interval the uniformly transverse target family
has only finitely many crossings. The local implicit arrival
functions cover its spacetime hitting relation by countably many
event neighborhoods. Restrict each branch to the Borel condition
that its endpoint belongs to $\mathcal H$. Taking their infimum,
and the first branch attaining it, gives a Borel least time
$\tau(q)\geq0$ and Borel arrival state $\phi_{\tau(q)}q$.
This is the construction of
Section~\ref{sec:measurable-first-returns} with an arbitrary
physical source and the finite target family.

The labeled section chart is continuous, injective and Borel on
$\{1,2,3\}\times E$; its inverse on its image is Borel.
It therefore recovers a Borel pair $(i(q),y(q))\in\mathcal H$ from
the arrival state. At that point use $W(y(q))$ from
Proposition~\ref{prop:borel-small-section-entrance}. If it is
$(A_0,T_0,B,Y)$, set
\[
 A=A_0A_{i(q)},\qquad T=\tau(q)+T_0.
\]
The product frame is one of the same six frames, and all these
data are Borel. Commutation with the flow gives
\[
 \mathcal I(Y)=A_0\phi_{T_0}\mathcal X_h(y(q))
             =A_0A_{i(q)}\phi_{\tau(q)+T_0}q.
\]
Thus~\eqref{eq:statistical-entrance-data} holds. The total time is
strictly positive because $T_0>0$, even when $\tau=0$.
The chosen initial amplitude is at most $b_*$.
\end{proof}

\subsection{Proof of the statistical theorem}
\label{sec:proof-statistical-theorem}

The whole-section estimate supplies finite excluded flux, recurrence
supplies repeated visits, and strict expansion gives capture.
Theorem~\ref{thm:common-global-entrance} has combined these results into
a measurable statistical entrance of arbitrarily small amplitude.
We now join its selected returns into one infinite sequence of complete
eras and transfer their statistics to the original trajectory.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $\eta>0$ below the finitely many thresholds in the era,
section and entrance results, with $\eta\leq1/40000$. Set
\[
 J=45,\qquad \sigma=1/400.
\]
These satisfy $J\geq20$ and $2J\sigma<1$.
Choose a positive amplitude cap $b_*<1$ below the thresholds for
the Borel selected return, the actual event itineraries, the
ordinary return-time functions and the absence of finite-time
accumulation in Section~\ref{sec:era-original-time}.
Theorem~\ref{thm:common-global-entrance} gives one invariant null
set $\Z$ and Borel entrance data $(A,T,B,Y)$ on its complement,
with $B\leq b_*$.

The statistical survivor in those data was obtained with the cap
used by the section construction. Apply
Lemma~\ref{lem:survivor-cap-restriction} to replace that cap by $b_*$.
Its digits, states and phases are unchanged. The Borel map
$q\mapsto(B(q),Y(q))$ takes values in this one Borel survivor set.
Proposition~\ref{prop:era-state-coding} therefore gives Borel
digits $a_n(q)$, states $Y_n(q)$ and phases $x_n(q)$.

Starting at the positive original time $T(q)$ in the frame $A(q)$,
Propositions~\ref{prop:era-survivor-physical-orbit}
and~\ref{prop:era-time-frame-borel} assemble these states into one
actual orbit with Borel frames and entrance times. Every selected
return consists of its ordered cores, reflections and terminal
connection, by Proposition~\ref{prop:era-original-events}.
The times are positive and strictly increasing, and they tend to
infinity by Theorem~\ref{thm:era-no-accumulation}.

Delete the first selected era. Each remaining era then has its
preceding terminal connection on this same trajectory, so it is
complete in the sense of Definition~\ref{def:era}.
Corollary~\ref{cor:complete-eras-from-survivor} gives the required
sequences by setting $K_m=a_{m+1}$ and using the corresponding
shifted states, frames and times. At every entrance the state is
$\iota_+(Y_{m+1})$, and its radius is the first coordinate of
$Y_{m+1}$. The selected entrance inequalities give
\[
 K_m=\left\lfloor\frac{Y_{m+1,0}}2\right\rfloor,
 \qquad Y_{m+1,0}>2,
 \qquad x_m=\frac2{Y_{m+1,0}}\in(0,1).
\]
These are precisely~\eqref{eq:count-floor} and the physical
observables~\eqref{eq:era-observables}.

The statistical entrance lies in the common statistical set, so
its selected digits and phases satisfy all six limits in the
theorem. A fixed shift preserves those limits, including the
divergent nonnegative mean, by
Lemma~\ref{lem:era-statistics-finite-shift}. The same limits thus
hold for the complete eras just chosen.

Finally, $\Z$ contains $\mathcal T$ because it contains $\mathcal G$.
Its invariance and its nullity in every transverse and
four-dimensional chart are already part of
Theorem~\ref{thm:common-global-entrance}. Every measure obtained by
putting a nonnegative density on coordinate Lebesgue measure is
absolutely continuous with respect to it. Hence the same $\Z$ is
null for every smooth positive density in the statement. The
statistical set was chosen using all finite cylinders and the
single common Gauss-typical set, before the initial section or
observation function was specified. This proves all assertions on the
same complement of $\Z$.
\end{proof}

\section{Consequences and further questions}
\label{sec:concluding-discussion}

The Gauss law describes a sequence of events on the exact vacuum
Einstein trajectory. In particular, the long-era tail and the
logarithmically growing truncated mean count actual curvature
cores. Almost every physical initial condition, in transverse
or four-dimensional measure, admits such an era tail.
Short eras carry a substantial fraction of the frequency, while
the rare long eras prevent the arithmetic mean from being finite.

The joint distributions describe correlations along each typical orbit.
Corollary~\ref{cor:consequences} gives the adjacent unit-era frequency
$\log(10/9)/\log2$, while the general cylinder formula determines
every finite block. The same scalar distributions occur in the
billiard description~\cite{DL}; the present conclusion obtains
them for the exact normalized flow with a common invariant
exceptional set. The conclusion applies to every initial distribution
that is absolutely continuous in local coordinates.

Two parts of the proof account for its range near the Taub points.
Within an era, phase errors are summed against the loss of transverse
amplitude, so the error bound does not grow with the number of cores.
On the small section, shear and angular families cover complementary
directions, including zero shear and arbitrarily unequal weak walls.
Their remaining excluded set has finite flux. Strict expansion of
that flux and actual recurrence then turn a local statistical
construction into a full-measure statement.

The nearest further questions concern duration and fluctuations:
statistics weighted by the time spent in cores and connections,
and rates of convergence of the empirical frequencies.

The full axis sequence retains information discarded by the scalar
era phase. Its joint statistics, together with extensions to matter
models or nonzero cosmological constant, provide further directions
for research. The exact event construction supplies observables for
these questions.

\section*{Acknowledgments}
OpenAI AI tools were used to explore possible proof strategies,
implement the Lean~4 formalization, and polish the manuscript.
During formalization, these tools suggested proof approaches that
facilitated formal verification. These approaches were incorporated
into the manuscript to keep the written and formalized proofs consistent.
The author checked the assumptions and conclusions of the formalization
and takes responsibility for both the manuscript and the formalized results.

\section*{Statements and Declarations}
\noindent\textbf{Funding.} No funding was received for this research.

\noindent\textbf{Competing interests.} The author has no relevant financial
or non-financial interests to disclose.

\section*{Data availability}
\label{sec:data-availability}
All mathematical results and proofs established in this article,
starting from the normalized vacuum Bianchi IX equations, have been
formalized in Lean~4. The formalization retains exactly two explicit
literature hypotheses: Birkhoff's pointwise ergodic theorem in its
probability-space form~\cite[Corollary~10.1.2]{Walkden}, and the decay
of curvature-wall products obtained from Brehm's attractor
theorems~\cite[Theorems~2--3, pp.~44--45]{Brehm}.
The complete source code and verification instructions are publicly
available at
\url{https://github.com/l46430640-del/ERA-STATISTICS-FORMAL}.

\end{document}